\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1.08in]{geometry}
\usepackage{mathtools,amssymb,booktabs,xcolor,array,longtable}
\usepackage{microtype}
\UseMicrotypeSet[expansion]{basicmath}
\usepackage{etoolbox}
\usepackage[colorlinks=true,allcolors=blue,pagebackref=true,linktoc=all]{hyperref}
\renewcommand*{\backref}[1]{}
\renewcommand*{\backrefalt}[4]{%
  \ifcase#1\relax
  \or\space\textit{Cited on page~#2.}%
  \else\space\textit{Cited on pages~#2.}\fi}
\renewcommand{\thepart}{\Roman{part}}
\makeatletter
\def\part{\@startsection{part}{0}{\z@}{1.5\linespacing}{.8\linespacing}%
  {\normalfont\Large\bfseries\centering}}
\let\artinsectformat\@seccntformat
\def\@seccntformat#1{\ifstrequal{#1}{part}{\thepart.\quad}{\artinsectformat{#1}}}
\def\l@part{\@tocline{-1}{6pt}{0pt}{}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{3pc}{3.3pc}{\small}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathfrak P}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\half}{\tfrac12}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\diag}{diag}
\makeatletter
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{.36\linespacing\@plus.12\linespacing}{-.48em}%
  {\normalfont\itshape}}
\makeatother
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\title[Artin holomorphy and the extended Riemann hypothesis]{On a complete written proof of Artin's holomorphy conjecture\\and the extended Riemann hypothesis}
\makeatletter
\patchcmd{\@settitle}{\uppercasenonmath\@title}{}{}{\PackageError{title}{Cannot preserve title case}{}}
\makeatother
\author{Baiying Liu}
\date{}
\hypersetup{bookmarksdepth=2,
  pdftitle={On a complete written proof of Artin's holomorphy conjecture and the extended Riemann hypothesis},
  pdfauthor={Baiying Liu},pdfsubject={Artin holomorphy and the extended Riemann hypothesis}}
\begin{document}
\raggedbottom
\begin{abstract}
We present a complete written proof of Artin's holomorphy conjecture
and the extended Riemann hypothesis for the Dedekind zeta functions
of all number fields, following the Lean proof of Alp\"oge, Anonymous
and Claude. For a finite Galois extension $L/K$ and a nontrivial
irreducible complex representation $\rho$ of $\Gal(L/K)$, we prove
that $L_K(s,\rho)$ and its completion are entire and that every
zero of the completion lies on $\Re s=\half$.
Two comparisons of local pairings with global heights give the
arithmetic estimates. A one-sided bound for smoothed prime sums
in each Frobenius class gives the extended Riemann hypothesis.
By cyclic factorization, the nontrivial zeros of the Hecke
$L$-functions in Brauer induction then lie on the critical line.
A quadratic estimate for sums over prime powers, combined with
the explicit formula and averaging over translates, shows that
the order of $L_K(s,\rho)$ at each point of this line is nonnegative.
\end{abstract}
\maketitle
\setcounter{tocdepth}{2}
\begingroup
\normalsize
\tableofcontents
\endgroup

\section{Introduction}\label{sec:intro}\label{part:0}
Artin introduced the $L$-functions of Section~\ref{sec:local}
in \cite{artin24} and treated the ramified Euler factors in
\cite{artin30}. His conjecture asserts that each nontrivial
irreducible representation gives an entire $L$-function
\cite[Ch.~VII, \S10, p.~525]{neukirch}. In this paper, we prove this conjecture following the Lean proof of Alp\"oge, Anonymous and Claude~\cite{aac26}.

We include the Euler factors at the ramified primes. At each finite
place $v$ choose a prime above $v$, denote its inertia group by
$I_v$, and write $\Frob_v$ for a lift of arithmetic Frobenius.

\begin{theorem}[Artin holomorphy and the extended Riemann hypothesis]\label{thm:main}
Let $E/F$ be a finite Galois extension of number fields. For every
nontrivial irreducible complex representation $\rho$ of
$\Gal(E/F)$ on $V$, the function
\[
 L(s,\rho,E/F)=
 \prod_{v\nmid\infty}
 \det\big(1-(Nv)^{-s}\rho(\Frob_v)\mid V^{I_v}\big)^{-1}
 \qquad(\Re s>1)
\]
extends to an entire function. Its completion $\Lambda(s,\rho,E/F)$
is entire, and all its zeros lie on $\Re s=\half$.
Moreover, for every number field $K$,
\[
 \zeta_K(s)=0,\quad 0<\Re s<1
 \quad\Longrightarrow\quad \Re s=\half .
\]
\end{theorem}

\paragraph{Reduction to the Euler product.}\label{par:mainreduction}
Write $L/K$ for $E/F$, put $\Gamma=\Gal(L/K)$, and allow
$\rho\colon\Gamma\to\mathrm{GL}(V)$ to be any finite-dimensional
complex representation. For $Q\mid v$ in $L$ let $D_Q,I_Q$ be
the decomposition and inertia groups. With $q_v=Nv=|\OO_K/v|$,
choose $\sigma_Q\in D_Q$ satisfying
\[
 \sigma_Q b\equiv b^{q_v}\pmod Q\qquad(b\in\OO_L),
 \qquad P_v(z)=\det(1-z\rho(\sigma_Q)\mid V^{I_Q}).
\]
By Lemma~\ref{res:anEuler}, $P_v$ is independent of $Q$ and of
the lift $\sigma_Q$. Thus
\begin{equation}\label{prod}
 L_K(s,\rho):=L(s,\rho,L/K)=\prod_{v\nmid\infty}P_v(q_v^{-s})^{-1}
 \qquad(\Re s>1),
\end{equation}
where the product is the limit over finite sets of primes ordered
by inclusion. We prove that
\begin{equation}\label{strong}
 (s-1)^{\dim V^\Gamma}L_K(s,\rho)\ \text{extends holomorphically to }\C .
\end{equation}
For nontrivial irreducible $\rho$, we have $V^\Gamma=0$.
Hence \eqref{strong} gives the required entire continuation
of \eqref{prod}.

\paragraph{Location of the zeros.}\label{par:mainzeros}
The proof of \eqref{strong} first establishes \eqref{Z} for every
number field. We explain why these two conclusions give the
remaining assertions of Theorem~\ref{thm:main}.
Let $W$ be the representation induced to $\Q$ in \eqref{ind},
and put
\[
 m=\dim V^\Gamma,\qquad a^\pm=\dim\ker(W(c_\infty)\mp1),
 \qquad \Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2),
\]
where $c_\infty$ is complex conjugation.
The archimedean factor is $\Gamma_\R(s)^{a^+}\Gamma_\R(s+1)^{a^-}$
by Lemma~\ref{res:smreal}. With $A(\rho)=|D_K|^{\dim V}N_{K/\Q}\mathfrak f(\rho)$, where
$\mathfrak f(\rho)$ is the Artin conductor, we put
\[
 \Lambda(s,\rho,L/K)=
 A(\rho)^{s/2}\Gamma_\R(s)^{a^+}\Gamma_\R(s+1)^{a^-}L_K(s,\rho).
\]
Write $W=\bigoplus_\chi W_\chi^{\oplus r_\chi}$.
Multiplying \eqref{completion} over the constituents and using
$\sum_\chi r_\chi m_\chi=m$ gives, for some constant $c$,
\[
 [s(s-1)]^m\Lambda(s,\rho,L/K)
 =e^{cs}\prod_{\chi,j}\Xi_{\chi j}(s)^{r_\chi b_{\chi j}},
\]
where $j$ indexes the terms in the Brauer expression for $\chi$.
By Proposition~\ref{res:anOrders} and \eqref{Z}, each $\Xi_{\chi j}$
is entire and nonzero off the critical line. Thus the right side
has neither zeros nor poles there, even for negative exponents.
On the line the gamma factors are regular and nonzero, so
\eqref{strong} excludes poles. Taking $m=0$ proves the assertion
for the completed function. For the trivial representation,
$L_K(s,\one)=\zeta_K(s)$ and $m=1$. Since $s(s-1)$ and the gamma
factors are regular and nonzero in $0<\Re s<1$, the same identity
gives the assertion for $\zeta_K$. Corollary~\ref{cor:divisor}
computes the orders of the finite $L$-function at the remaining points.

Proposition~\ref{res:twoestimates} reduces Theorem~\ref{thm:main}
to the short block estimate \eqref{finiteB} and the one-sided
estimate \eqref{one}. Appendix~\ref{sec:deferred} lists the
intermediate results used in each proof. In both estimates the
order of the choices is essential.

In Theorem~\ref{block} the same functions $P_{\tau,b,n}$ must
work for every admissible list of translates. We choose the
common powers on page~\pageref{par:commonpowers} and the arrays
at scale one on page~\pageref{slicelemma}.

In Proposition~\ref{res:kerone}, for $0<\alpha<\half$, the order is
\[
 (M,\alpha)\ \longmapsto\ A(M,\alpha)\ge1,\qquad
 B>A(M,\alpha)\ \longmapsto\ X_0(M,\alpha,B).
\]
For every $X\ge X_0$, every completely split prime
$X^A\le q\le X^B$ and every $\sigma\in G$, one must then find
$Z\ge(qX)^2$ and $(1-X^{-\alpha})qX\le X'\le qX$
satisfying \eqref{one} with $c=\sigma$.
Section~\ref{sec:moduli} gives the simultaneous bounds for
the two moduli. The errors after the changes of variables
are summed on page~\pageref{par:sumkernel}.

\subsection{Recent work on Artin holomorphy}\label{sec:recentartin}
Section~\ref{sec:orders} expresses the order of an Artin $L$-function at a prescribed point in terms of Hecke zeros. We begin with results
that approach holomorphy through automorphy or through the
structure of the Galois group.

For $n\ge2$ the standard $L$-function of a cuspidal automorphic
representation of $\mathrm{GL}_n$ is entire by Godement and Jacquet
\cite[Global Theory, \S13]{gj}. Thus an identification of all the
Euler factors with those of such a representation proves Artin
holomorphy. In dimension three Wang
\cite[Theorem~1.1, p.~2]{wang26} establishes automorphy in
the generalized octahedral case, where the projective image is
\[
 H_{216}\simeq (C_3\times C_3)\rtimes\mathrm{SL}_2(\mathbb F_3).
\]
For a different family, Hernandez Juan
\cite[Theorem~1.1, pp.~1--2]{juan26} studies an irreducible
representation of dimension $d>1$ with projective image
$A\rtimes C_3$, where $A$ is abelian of order $d^2$ and
$C_3$ acts freely on $A\setminus\{1\}$.

Let $M$ be the
fixed field of the complement in the extension cut out by
the projective representation.
Hernandez Juan constructs a cuspidal
descent for which the exceptional finite places have
summable reciprocal norms.
The criterion for entireness
assumes $\zeta_M(\sigma)\ne0$ for every real $0<\sigma<1$.

Goel \cite[Theorem~C, p.~4]{goel26} gives a local criterion
for a solvable Galois group $\Gamma$.
Let $T$ be the
nonabelian group of order $27$ and exponent three.
Suppose
that every two-generator $3$-subgroup of $\Gamma$ admitting
a surjection onto $T$ lies in a decomposition group at
some finite place, which may depend on the subgroup.

The stated conclusion is entireness for nontrivial irreducibles
of degree dividing six.
It extends to degrees dividing twelve
if no quotient of a subgroup of $\Gamma$ is isomorphic to
$\mathbb F_2^4\rtimes D_{10}$, where the dihedral group of
order ten acts on the sum-zero subspace of its permutation
module on five letters.

For a nontrivial irreducible character, Bellotti and Wong
\cite[Theorem~1.1]{bw26} give an explicit zero count for $T\ge1$
assuming holomorphy of the corresponding Artin $L$-function.

We compare our notation with Parts I--IV of Nelson's withdrawn
exercise sheets \cite{nelson26}. In our notation the two masses
in ART~2 are $S(f)$ and $D(f)$, and the prime form is
$\mathcal B_0(f)$.

We give the passage from
\eqref{finiteB} to the version with all unramified prime
bases on page~\pageref{par:allbases}.
The bilinear estimate
of ART~8, Theorem~8.4.1, corresponds to \eqref{lowerH}.
ART~10--19 reduce it to estimates at individual places and
a bound on heights.
The fourth part of those sheets (ART~20--38) treats the local tests.
ART~34 averages the translated copies, and ART~38 computes
the contribution at the auxiliary prime. Compare
Sections~\ref{sec:chains}--\ref{split:exchange}.

\subsection{Comparison with the proofs of Liu and Chen}\label{sec:otherartin}
The argument of Alp\"oge, Anonymous and Claude separates two
questions. Where in the critical strip can an Artin $L$-function
have a pole? What is the sign of its order at a point on the
critical line? Proposition~\ref{res:twoestimates} in
Section~\ref{sec:outline} uses two arithmetic estimates.

The first, \eqref{one}, concerns
one Frobenius class at a time and implies zero exclusion
for Dedekind zeta functions. The second, \eqref{finiteB},
bounds a quadratic form on nonnegative functions.
Section~\ref{sec:average} uses translates of these functions to
isolate one order. The proofs in \cite{liu26,chen26} each
derive both conclusions from a single correlation inequality
using OpenAI's spectral height inequalities \cite{openai26}.
We describe them for comparison. Our proof uses neither of these correlation inequalities.

\paragraph{Prescribed intervals.}
In \cite[Theorem~2.1 and Section~4]{liu26} we apply the volume
comparison for filtered jets and the vanishing estimates for
the carry terms \cite[Theorem~8.4, p.~145, and Lemma~9.6,
pp.~175--176]{openai26}.
In the notation of Section~\ref{sec:blocks}, take a finite family
of intervals with $s_i\ge0$, $b_i>0$, $n_i\ge0$, disjoint for
each fixed $\tau_i$.

For $k\ge1$ at least as large as every ramified
prime, the result is
\[
 f_\tau=\sum_{\tau_i=\tau}n_i\one_{[s_i,s_i+b_i)},\qquad
 \mathcal B_k(f)-\frac{D(f)S(f)}d
 \le\sum_i n_i^2e^{-s_i}C_M(b_i),
\]
where $C_M$ is the explicit function of the width and the
root discriminant in \cite[(1)]{liu26}.
Here the intervals and heights are arbitrary subject to the
conditions above. In Theorem~\ref{block} we construct the
functions $P_{\tau,b,n}$ before choosing the list of translates.
Both bounds have the same main term, including the factor $1/d$.

In the first proof of \cite[Sections~5--6]{liu26}, Gaussian
weights separate the zeros of the Dedekind zeta function.
We then use the nonnegative character test of Alp\"oge and his
collaborator \cite[ART~1, Problem~1.4.3, and ART~3, Definition~3.3.1]{nelson26},
as in Section~\ref{sec:average}.
In the second proof \cite[Sections~7--8]{liu26}, a single
interval width suffices. Positivity of a Laplace transform
gives the critical line. Averaging over the phases $1$ and $i$ isolates
a logarithmic derivative at $\half+\epsilon+it$.
A pole at $\half+it$ would give a positive term of order
$\epsilon^{-2}$ against a diagonal bound $O(\epsilon^{-1})$.

\paragraph{Signed correlations.}
Chen \cite[Theorems~1.1 and~1.2, Proposition~2.1]{chen26}
uses the independent orders theorem
\cite[Theorem~10.2, p.~196]{openai26}. He assigns the positive
and negative parts of a real function to the two coordinate
lines in dimension two. Let $E/\Q$ be finite Galois and totally imaginary,
and let $\rho$ be a nontrivial irreducible unitary representation
of $\Gal(E/\Q)$. Put
$c_\rho(p^a)=\tr(\rho(\sigma_p^a)\mid V^{I_p})$.

The resulting estimate implies, for every fixed $t\in\R$ and all $T>0$,
\[
 \Re\sum_{p,\,a\ge1}
 \frac{c_\rho(p^a)\log p}{p^{a(1/2+it)}}(T-a\log p)_+
 \le C_{\rho,t}(1+T).
\]
The Laplace transform of the weight is $p^{-az}/z^2$ for
$\Re z>0$. Chen first chooses a frequency outside a countable
exceptional set. Landau's argument then excludes zeros and poles
in $\Re s>\half$. For arbitrary $t$ and $x>0$ he obtains
\[
 \Re\left(-\frac{L'}{L}\right)(\half+x+it,\rho)
 \le C_{\rho,t}(1+x).
\]
Multiplication by $x$ and passage to the limit $x\downarrow0$
give $-\ord_{\half+it}L(\,\cdot\,,\rho)\le0$.
In Section~\ref{sec:average} the sign instead
comes from restricting $Q_t$ to an isotypic component of
the regular representation.

\subsection{Comparison with other proofs of the extended Riemann hypothesis}\label{sec:othererh}
For totally real and CM fields, Axiom Math
\cite[Corollary~1.2 and Theorem~1.4]{axiomCM} and the author
\cite[Theorem~1.1]{liuCM} gave earlier proofs of the extended
Riemann hypothesis (ERH) for Dedekind zeta functions.
Here we treat arbitrary number fields by continuing prime sums
for individual Frobenius classes.
Proposition~\ref{res:kerone} proves
\eqref{one}, from which Proposition~\ref{res:kerzero} deduces
\eqref{Z}. The short block estimate \eqref{finiteB} enters only
afterwards, to determine the signs of the Artin orders on the line.

Let $M/\Q$ be finite Galois, $G=\Gal(M/\Q)$ and $d=|G|$.
For an unramified prime $p$ with Frobenius class $C_p$ put
\[
 a_c(p)=\frac{\one_{\{c\in C_p\}}}{|C_p|}\quad(c\in G),
 \qquad \sum_{c\in G}a_c(p)=1 .
\]
At ramified primes put $a_c(p)=0$. For $K=M^H$, the number of
degree-one primes of $K$ above an unramified $p$ is
$[K:\Q]\sum_{c\in H}a_c(p)$, by the action of Frobenius on $G/H$.
Consequently, for $\Re s>1$,
\[
 P_c(s)=\sum_p a_c(p)(\log p)p^{-s},\qquad
 -\frac{\zeta_K'}{\zeta_K}(s)
 =[K:\Q]\sum_{c\in H}P_c(s)+R_H(s),
\]
where $R_H$ is holomorphic for $\Re s>\half$.
Proposition~\ref{res:kerzero} proves that each
$P_c(s)-1/(d(s-1))$ is holomorphic there. Summing over $H$
gives precisely the polar term $1/(s-1)$, since $[K:\Q]|H|=d$.

\paragraph{The two accounts of the argument of Alp\"oge, Anonymous and Claude.}
In the companion preprint \cite[Theorem~1.2]{liuerhcomp} we
reduce ERH to Arithmetic input~1.1. With the kernel $K_X(p)$
of Section~\ref{part:234}, put
\[
 \mathcal D_c(X,Y;Z)=\sum_{p\le Z}a_c(p)\log p\,\bigl(K_X(p)-K_Y(p)\bigr).
\]
That input asks for integers $A,N\ge1$ such that for each integer $B\ge A$,
each sufficiently large integer $m$ and each completely split prime
$m^{2A-1}\le q\le m^{2B}$, there is a single
$v$ with
$q(1-6/m)\le v\le q(1-4/m)$ such that
\[
 \mathcal D_c(m^2,vm^2;(qm^2)^2)
 \le\frac4d\log q+O_{M,B}\bigl(m^{-1}(\log m)^N\bigr)
 \qquad(c\in G).
\]
This permits summation over $H$ and its complement with common
endpoints. Our proof does not assume this input. In fact, \eqref{one} allows $X'$ and $Z$ to depend on $c$.
Lemma~\ref{res:kerincrement} replaces them by $qX$ and $\infty$
before summation. Once Lemma~\ref{res:kerrate} controls the sum
over $G$, subtraction gives a lower bound for each increment.
Lemma~\ref{res:kerseparate} then uses two
nearby split primes $q<q'$ to obtain a translation of length
$\log(q'/q)$ from the two translations of lengths $\log q$ and
$\log q'$.

\paragraph{Prime sums under dilation.}
OpenAI \cite[Lemma~3.3, (3.4)]{openaierh} starts from a zero
off the critical line. For a suitable Galois field and an
arbitrarily large fixed completely split prime $q$ with a principal
prime above it, the resulting excess
over $(\log q)/d$ persists under all the allowed dilations of
a set of primes. The arithmetic argument rules out this
simultaneous excess. In \eqref{one}, $q$ grows with $X$ and
we bound a smoothed difference directly.

In the covolume argument \cite[Theorem~5.2 and \S20]{liucov},
the sum over a dilated set of primes is expressed through
the index of a congruence lattice $\Lambda_s\subset L_0=\OO_M^R$.
For the sets $\mathcal L^\circ$ and dilations $s$ of
\cite[\S2.2]{liucov}, with lattice multiplicity $m$, one has
\[
 \frac{\log[L_0:\Lambda_s]}{dR}
 =m\sum_{\substack{p\ne q\\sp/X\in\mathcal L^\circ}}
       a_c(p)\frac{p-1}{p^2}\log p+O_{M,q,\delta}(X^{-1/2}).
\]
Here $q$ is fixed and $m$ is a power of $q$ of size
$X^{1/2-\delta}$. The upper bound comes from comparing this
index with adelic bounds for tensors. Averaging then gives a
two-sided bound for the smoothed discrepancy in each Frobenius
class \cite[Theorem~21.7]{liucov}.

\paragraph{Relative orders.}
For $t=|H|>1$, Scott \cite[Lemma~7.1 and
Proposition~7.10]{scotterh} compares the subgroup sum with the
contribution of the identity. The corresponding quotient and
its order at $z_0$ are
\[
 \frac{\zeta_M(z)}{\zeta_K(z)^t},\qquad
 \ord_{z_0}\zeta_M-t\,\ord_{z_0}\zeta_K .
\]
Indeed, for $\widetilde P_c(z)=\sum_p a_c(p)(1-p^{-1})(\log p)p^{-z}$,
the degree-one calculation above gives, for $\half<\Re z_0<1$,
\[
 \Res_{z=z_0}\sum_{c\in H\setminus\{1\}}\widetilde P_c(z)
 =\frac{\ord_{z_0}\zeta_M-t\,\ord_{z_0}\zeta_K}{d}.
\]
The factor $1-p^{-1}$ changes the series by a function holomorphic
for $\Re z>0$. Here it suffices to continue the sum over $H\setminus\{1\}$.
If ERH holds for $K$, a zero of $\zeta_M$ in this region gives
a positive residue. Scott's Lemma~7.3 then gives a scale at
which the excess persists for every permitted dilation.
Theorem~7.7 and Lemma~7.8 of \cite{scotterh} give a dilation
at the same scale for which the excess is impossible.
Proposition~7.11 of \cite{scotterh} explains the passage to
arbitrary number fields.

\paragraph{Frobenius correlations.}
In \cite[Theorem~2.1 and \S\S3--4]{liufrob} we apply OpenAI's
spectral height inequalities \cite{openai26} to two intervals of fixed width and arbitrary separation.
The prime powers enter the arithmetic estimate through the
translations $j\log p$ in $\mathcal B_k$, whereas in \eqref{one}
only primes occur. Summing over $G$ gives convergence of the individual
Laplace transforms. The term at the identity gives the logarithmic
derivative of $\zeta_M$ after the explicit correction terms, and a character sum over a subgroup
recovers that of a finite-order Hecke $L$-function. The two proofs
in \cite{liu26} continue from the interval inequality to the
individual Artin orders, as explained in
Section~\ref{sec:otherartin}.

\subsection*{Structure of the paper}
Sections~\ref{sec:recentartin}--\ref{sec:othererh} place the
argument in the context of recent work.
Section~\ref{sec:local} fixes the local conventions and reduces the
problem by induction to a Galois extension of $\Q$.
Section~\ref{sec:outline} explains how the arithmetic estimates
\eqref{finiteB} and \eqref{one} determine the signs of the orders
and the location of the zeros, respectively.

Part~\ref{pt:analytic} (Sections~\ref{sec:orders}--\ref{sec:average})
expresses the orders at a fixed ordinate as a quadratic form.
The explicit formula and an average over translates isolate this
form from the prime sum in \eqref{finiteB}.

Part~\ref{pt:blocks} (Sections~\ref{arithmetic}--\ref{sec:transfer})
constructs the short blocks and reduces \eqref{finiteB} to upper
and lower bounds for heights. The upper bound singles out one
Galois coordinate. The lower bound accounts for the product
$D(f)S(f)/d$.

Parts~\ref{pt:tensors}--\ref{pt:heights} develop the height estimates.
Part~\ref{pt:tensors} (Sections~\ref{sec:geometry}--\ref{sec:compilation})
uses tensor products and rank inequalities to construct filtrations.
Part~\ref{pt:places} (Sections~\ref{sec:model}--\ref{sec:degree})
constructs the local rank lattices and the global degree.
Part~\ref{pt:field} (Sections~\ref{sec:base}--\ref{split:averageheight})
compares polynomial flags as the moduli vary.
Part~\ref{pt:digits} (Sections~\ref{sec:primes}--\ref{split:rectangles})
constructs the digit filtrations at split primes.
Part~\ref{pt:interpolation} (Sections~\ref{split:variational}--\ref{split:taylor})
proves the interpolation and Taylor estimates used in these constructions.

Part~\ref{pt:heights} (Sections~\ref{sec:rays}--\ref{split:exchange})
compares heights under translation and identifies the prime powers
in the local pairings.

Part~\ref{pt:zeros} (Sections~\ref{zero}--\ref{sec:finish})
derives zero exclusion from \eqref{one} and proves the estimate
by a second height comparison. Section~\ref{sec:finish} combines
zero exclusion with the sign of each order to obtain holomorphy
and the divisor formula. The table in Appendix~\ref{sec:deferred}
identifies the results proving the deferred estimates.

\subsection*{Acknowledgement}
This paper is based on the Lean formalization of Alp\"oge,
Anonymous and Claude \cite{aac26}.
OpenAI Codex (GPT-6.3 Astra, Medium-Ultra) and Anthropic Claude
(Fable 5.2 Medium-High) assisted with drafting, checking references,
reasoning, and auditing.

\section{Notation and preliminaries}\label{sec:local}\label{sec:guide}\label{part:260}
We reduce the Euler product of Section~\ref{sec:intro} to one
over $\Q$. The induction formula \eqref{ind} preserves both the
factors at ramified primes and the dimension of the fixed space.
This lets us work in the regular representation of a single
Galois group in Section~\ref{sec:orders}.

\subsection{Local choices and convergence}\label{part:3}
At a prime $v$ of $K$, Frobenius is defined only modulo inertia.
We check that its action on $V^{I_Q}$ determines the polynomial
$P_v$ of Section~\ref{sec:intro} and that the resulting Euler
product converges for $\Re s>1$. For the convention at ramified primes
see \cite[Ch.~VII, Definition~10.1]{neukirch}.
\begin{lemma}[Local factors and convergence]
For\label{res:anEuler} $L/K$ and $\rho$ as in Section~\ref{sec:intro}, the polynomials
$P_v$ are independent of the primes and lifts chosen above $v$.

The Euler product converges absolutely and locally uniformly to
a nonvanishing holomorphic function on $\Re s>1$.
\end{lemma}
\begin{proof}
Lying over and the exact sequence
\[
 1\longrightarrow I_Q\longrightarrow D_Q\longrightarrow
 \Gal((\OO_L/Q)/(\OO_K/v))\longrightarrow1
\]
give the choices. The congruence implies $\sigma_Q Q\subset Q$,
hence equality, and determines the coset modulo $I_Q$.
Since $I_Q\triangleleft D_Q$, the space $V^{I_Q}$ is stable
under $D_Q$. For $g\in\Gamma$,
\[
 I_{gQ}=gI_Qg^{-1},\qquad V^{I_{gQ}}=\rho(g)V^{I_Q},\qquad
 \sigma_{gQ}I_{gQ}=g\sigma_Q I_Qg^{-1}.
\]
The two restricted operators are conjugate, even at ramified primes.

Their eigenvalues are roots of unity. Hence for $u=\Re s>1$,
\[
 \sum_v\sum_{k\ge1}
 \frac{|\tr(\rho(\sigma_Q)^k\mid V^{I_Q})|}{k q_v^{ku}}
 \le \frac{[K:\Q]\dim V}{1-2^{-u}}\sum_p p^{-u}<\infty .
\]
For $|z|<1$ the scalar logarithm series on each eigenvalue gives
\[
 P_v(z)^{-1}
 =\exp\left(\sum_{k\ge1}
       \tr(\rho(\sigma_Q)^k\mid V^{I_Q})\,z^k/k\right).
\]
Multiplying over a finite set of primes and using the preceding
majorant as the set increases gives
\[
 L_K(s,\rho)=\exp\left(\sum_v\sum_{k\ge1}
 \frac{\tr(\rho(\sigma_Q)^k\mid V^{I_Q})}{kq_v^{ks}}\right),
\]
with absolute and uniform convergence of the exponent on
$\Re s\ge u$ for each $u>1$.
\end{proof}

\subsection{Induction at a ramified prime}\label{part:4}
For each $v\mid p$, Frobenius permutes $f_v$ summands of the
inertia invariants, where $f_v=[\OO_K/v:\mathbb F_p]$.
The return map gives the factor $P_v(z^{f_v})$ of
Section~\ref{part:3}. We give the local calculation of
\cite[Ch.~VII, Proposition~10.4(iii)--(iv), pp.~522--524]{neukirch}.

Take $M/\Q$ finite Galois containing $L$ and put
\[
 G=\Gal(M/\Q),\quad H=\Gal(M/K),\quad
 U=\mathrm{Inf}_{\Gamma}^{H} V,\quad W=\Ind_H^G U .
\]
\begin{proposition}[Induction and inflation]
The\label{res:anInd} local factors agree prime by prime after grouping the factors
over each rational prime. In particular, for $\Re s>1$,
\begin{equation}\label{ind}
 L_K(s,\rho)=L_{\Q}(s,W),\qquad
 \dim W^G=\dim U^H=\dim V^\Gamma .
\end{equation}
\end{proposition}
\begin{proof}
For inflation take $\mathfrak P\mid Q\mid v$ in $M/L/K$.
The image of $I(\mathfrak P/v)$ lies in $I(Q/v)$ and has order
\[
 \frac{|I(\mathfrak P/v)|}{|I(\mathfrak P/Q)|}
 =\frac{e(\mathfrak P/v)}{e(\mathfrak P/Q)}
 =e(Q/v)=|I(Q/v)|.
\]
Thus the fixed spaces agree, and the $q_v$-Frobenius congruence
descends modulo $Q$.
For induction fix $\PP\mid p$ in $M$, let $D,I$ be its local
groups and $\sigma$ a Frobenius lift.

The decomposition into $D$-orbits \cite[\S7.3, Proposition~22]{serre} gives
\[
 D\backslash G/H\xrightarrow{\sim}\{v\mid p\},\qquad
 DgH\longmapsto g^{-1}\PP\cap K,
\]
\[
 \Res_D^G W\simeq\bigoplus_{DgH}\Ind_{D\cap gHg^{-1}}^D U_g ,
\]
where $U_g(j)=U(g^{-1}jg)$. Fix one orbit and put $J=D\cap gHg^{-1}$.

The $I$-orbits on $D/J$ are indexed by $D/IJ$ since
$I\triangleleft D$. Over the orbit of $J$ an invariant
section is determined by a vector in $U_g^{I\cap J}$.
Translation by powers of $\sigma$ identifies the other
orbit spaces with this one. The residue degree in $M/gK$
is $[J:J\cap I]$, so multiplicativity gives
\[
 (\Ind_J^D U_g)^I\simeq\bigoplus_{D/IJ}U_g^{I\cap J},\qquad
 [D:IJ]=\frac{[D:I]}{[J:J\cap I]}=[\OO_K/v:\mathbb F_p]=f_v .
\]
The orbit spaces are permuted cyclically because
$\sigma I$ generates $D/I$. Write $\sigma^{f_v}=ij$,
$i\in I$, $j\in J$. On the first orbit space $i$ acts
trivially and the value at $J$ transforms by $U_g(j)$.
The action of $g^{-1}jg$ on the residue field at $g^{-1}\PP$
is raising to $p^{f_v}=q_v$.

For a cyclic shift $S$ on $f$ copies with invertible return
map $A$, the trace of $S^n$ vanishes unless $f\mid n$,
and $\tr S^{fk}=f\tr A^k$ since the return maps are conjugate.
Hence as formal series at zero,
\[
 \log\det(1-zS)=-\sum_{k\ge1}\tr(A^k)z^{fk}/k
 =\log\det(1-z^fA).
\]
The determinants therefore agree as polynomials. Multiplying over the orbits yields
\[
 \det(1-zW(\sigma)\mid W^I)=\prod_{v\mid p}P_v(z^{f_v}).
\]
Set $z=p^{-s}$ and multiply over $p$ by Lemma~\ref{res:anEuler}.
For the second identity use Frobenius reciprocity \cite[\S7.2, Theorem~13]{serre} and inflation,
\[
 W^G\simeq\operatorname{Hom}_G(\one,\Ind_H^G U)
 \simeq\operatorname{Hom}_H(\one,U)\simeq U^H=V^\Gamma .
\]
\end{proof}

\subsection{Notation for the arithmetic arguments}
In the arithmetic arguments $p$ usually contributes a prime
power to the sum, whereas an auxiliary split prime $P$ serves
to realize a filtration in Section~\ref{sec:primes}. The table
records the conventions in each range of sections.
\begin{center}\small
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}lp{.68\linewidth}@{}}
\toprule
Sections & Conventions\\
\midrule
\ref{sec:local}--\ref{sec:average}
 & $M/\Q$ is Galois, $G=\Gal(M/\Q)$, $d=|G|$.
 $Q_t$ tests signed orders and $\mathcal B_k$ counts prime powers.
 $T=\log x$ is the length of the test.\\[4pt]
\ref{arithmetic}--\ref{sec:transfer}
& $q$ is the field modulus and $q_3$ the larger scalar modulus.
 Section~\ref{sec:scalar} denotes the latter by $q$.
 The cells have scale $H$ and logarithmic width $\eta$.
 The auxiliary scale is $\mathcal T$.\\[4pt]
\ref{sec:geometry}--\ref{split:averageheight}
& $r$ denotes rank and $r_p$ relative length.
 The map $\Phi$ sends a partition path to a filtration.
 We write $F$ for a tensor functional, $\Delta_p$ for a local
 matrix value and $D(g,S)$ for a defect.\\[4pt]
\ref{sec:primes}--\ref{split:exchange}
& In subscripts, $P$ usually denotes an auxiliary split prime
 and $p$ a prime contributing powers. The projection onto
 the invariant cone is $\Pi$, and the local pairing is $b_v$.\\[4pt]
\ref{zero}--\ref{split:summation}
& $X$ is the smoothing parameter and $q$ a split prime.
 For $m=\lceil\sqrt X\rceil$ we compare the two arguments
 $m^2$ and $vm^2$.\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Classical conventions}
Section~\ref{sec:orders} uses Brauer induction to pass from
characters of $G$ to characters of cyclic extensions. We use
arithmetic Frobenius in both the Artin factors and the
reciprocity map.

For orthogonality, induction and Brauer's theorem see
\cite[Chapters~2, 7 and~10]{serre}.
For arithmetic reciprocity, Artin formalism and the Hecke functional
equation see \cite{neukirch,zaman}. Section~\ref{zero} uses
\cite[Theorem~1.3]{lo} only for a fixed field.

\section{Outlines of the proofs}\label{sec:outline}
Two questions remain after induction to $\Q$. Where can a
nontrivial zero or pole occur, and what is the sign of its
order? The first question leads to the prime sum in
Section~\ref{zero} and the second to the quadratic form in
Section~\ref{sec:orders}.

\subsection{Locating the zeros}
After the reduction of Section~\ref{sec:local}, Brauer induction
expresses each irreducible factor as a product of Hecke functions
with integral exponents. Away from the trivial zeros and $s=1$,
\[
 L(s,\chi)=\prod_j L(s,\lambda_j)^{b_j},\qquad
 \ord_{s_0}L(\,\cdot\,,\chi)=\sum_j b_j\ord_{s_0}L(\,\cdot\,,\lambda_j).
\]
We must locate the zeros of the factors and determine the sign
of this sum when some $b_j<0$.

Sections~\ref{zero}--\ref{split:summation} deduce the zero exclusion
\eqref{Z} for Dedekind zeta functions from a one-sided inequality
for the increments of a smoothed prime sum with prescribed Frobenius.

In the notation of Section~\ref{zero}, summing the increment
bounds up to the limit $C_c$ gives
\[
 S_c(t)-C_c\ge -C'e^{-\alpha t}\qquad(t\ \text{large}).
\]
The estimate for the sum over $c$ then gives exponential
integrability of each error. Its Laplace transform yields
the zero exclusion.

\subsection{Determining the signs of the orders}
Section~\ref{sec:average} isolates the order $n_\chi(t)$ of
$L(s,\chi)$ at $\half+it$ by testing one ordinate at a time.
For $z\in\C^G$ let $\Pi_\chi z$ be its projection onto the
$\chi$-isotypic summand of the regular representation. The
quadratic form in the explicit formula is
\[
 Q_t(z)=\sum_{\chi\in\Irr(G)}
       \frac{n_\chi(t)}{\chi(1)}\|\Pi_\chi z\|_2^2 .
\]
The arithmetic inequality bounds prime correlations for separated
nonnegative tests. We average translates to approximate a positive
constant plus a real oscillation. The constant contributes zero
because $\zeta(1/2)\ne0$, and the terms at $t$ and $-t$ are equal.

On one isotypic summand we recover the order from
\[
 0\ne z=\Pi_\chi z\quad\Longrightarrow\quad
 n_\chi(t)=\chi(1)\frac{Q_t(z)}{\|z\|_2^2}.
\]

The main arithmetic issue in this test is the contribution of the
pole at $1$.
Two height estimates have the same leading term, a
weighted mass times the logarithm of a modulus.
After cancellation
a complementary interval leaves exactly the product of integrals
in \eqref{finiteB}.

The explicit formula amplifies any error in this coefficient
by the length of the test. We therefore track the weights
at each change of modulus.

\subsection{The arithmetic estimates and their applications}
The analytic argument in Part~\ref{pt:analytic} uses
\eqref{one} for zero exclusion in Section~\ref{zero} and
\eqref{finiteB} for positivity in Section~\ref{sec:average}. Parts~\ref{pt:blocks} and~\ref{pt:heights} prove
the height comparisons for \eqref{finiteB}. Part~\ref{pt:zeros}
derives \eqref{one} and completes the proof. Both arguments
use the filtrations and local pairings constructed in
Parts~\ref{pt:tensors}--\ref{pt:interpolation}.

\begin{proposition}[Reduction to two prime estimates]
Suppose\label{res:twoestimates} that for every finite Galois extension $M/\Q$ the
one-sided estimate of Proposition~\ref{res:kerone} and the
short block estimate of Theorem~\ref{block} hold with the
quantifiers stated there. Then \eqref{Z} holds for every number field
and \eqref{strong} holds for every
finite Galois extension $L/K$ and every finite-dimensional
complex representation of $\Gal(L/K)$.
\end{proposition}
\begin{proof}
For any number field $E$ choose a normal closure over $\Q$.
Proposition~\ref{res:kerzero} for this closure gives \eqref{Z}
for $E$. Now use $M$ from \eqref{ind} for the given $L/K$.
Proposition~\ref{res:saanPositive} applies to its short blocks.
Thus
\[
 \eqref{one}\Longrightarrow\eqref{Z},\qquad
 \eqref{Z}\ \text{and}\ \eqref{finiteB}
 \Longrightarrow Q_t\ge0\quad(t\in\R).
\]
By Lemma~\ref{res:anDiag}, $n_\chi(t)\ge0$ for all $\chi,t$.
Thus $(s-1)^{\langle\chi,\one\rangle}L(s,\chi)$ is entire by
Proposition~\ref{res:anOrders}. Proposition~\ref{res:anInd} gives
\[
 (s-1)^{\dim V^\Gamma}L_K(s,\rho)
 =\prod_{\chi\in\Irr(G)}
 \big((s-1)^{\langle\chi,\one\rangle}L(s,\chi)\big)^{\langle W,\chi\rangle}
 \qquad(\Re s>1),
\]
which proves \eqref{strong}.
\end{proof}

Section~\ref{sec:finish} applies this reduction.
Appendix~\ref{sec:proofguide} gives the order of the arithmetic arguments.

\part{The analytic reduction}\label{pt:analytic}
\section{Orders as a quadratic form}\label{sec:orders}\label{part:5}
After induction to $\Q$ in Section~\ref{part:4}, we must rule
out negative orders of $L(s,\chi)$ for $\chi\in\Irr(G)$,
apart from the pole of the trivial character at $1$.
To locate the possible poles we use
\begin{equation}\label{Z}
 (s-1)\zeta_E(s)\ne0\quad(\Re s>\half)
 \qquad\text{for every number field }E,
\end{equation}
with the removable value taken at $1$.
To determine the signs of the orders on the critical line we
use the finite inequality of Section~\ref{sec:blocks}.

\subsection{Removing the poles of the one-dimensional factors}\label{part:6}
For each term in Brauer induction we identify the primitive
Hecke character, including its factors at ramified primes.
The cyclic factorization of a Dedekind zeta function then lets
us apply \eqref{Z} from Section~\ref{zero} before taking quotients.

By Brauer's induction theorem \cite{brauer47}, in the form
\cite[\S10.5, Theorem~20]{serre}, every $\chi\in\Irr(G)$ admits an expression
\[
 \chi=\sum_j b_j\Ind_{H_j}^G\lambda_j,\qquad
 b_j\in\Z,\quad \lambda_j:H_j\to\C^\times,\quad E_j=M^{H_j}.
\]
Put $B=B_j=M^{\ker\lambda_j}$ and $E=E_j$. Then
\[
 \Gal(B/E)\simeq H_j/\ker\lambda_j\simeq\lambda_j(H_j)\subset\C^\times
\]
is cyclic.

\begin{lemma}[Cyclic factors]
For\label{res:anCyclic} each summand the character $\lambda_j$ corresponds to a
primitive finite-order Hecke character of $E_j$ with the same
finite Euler factors and the same signs at the real places.
In particular, on $\Re s>1$,
\[
 L(s,\chi)=\prod_j L_{E_j}(s,\lambda_j)^{b_j}.
\]
\end{lemma}
\begin{proof}
We use Artin reciprocity \cite{artin27} with the
local maps normalized by arithmetic Frobenius.
By \cite[Ch.~VII, Theorem~8.1(a)]{milne} the product of the local
maps kills principal idèles. Its image contains the unramified
Frobenius elements, which generate $\Gal(B/E)$ by
\cite[Ch.~VII, Proposition~4.7]{milne}. Thus
\[
 \mathbb A_E^\times/E^\times
 \xrightarrow{\ \operatorname{rec}_{B/E}\ }\Gal(B/E)
\xrightarrow{\ \lambda_j\ }\C^\times
\]
is a finite-order Hecke character, taken at its conductor.

For $w\mid v$ in $B$, $v$ finite, local reciprocity \cite[Ch.~I, Theorem~1.1]{milne} gives
\[
 \operatorname{rec}_v(E_v^\times)=D_w,\qquad
 \operatorname{rec}_v(\OO_{E_v}^\times)=I_w .
\]
For the second equality, all uniformizers induce
the same automorphism on the maximal unramified subextension,
so units map into $I_w$.

Conversely, let $\operatorname{rec}_v(x)\in I_w$ and let $\pi_w$
be a uniformizer of $B_w$. For $f=f(w/v)$ we have
\[
 \ord_v(x)=af,\quad a\in\Z,\qquad
 \ord_v N_{B_w/E_v}(\pi_w)=f .
\]
Hence $xN_{B_w/E_v}(\pi_w)^{-a}$ is a unit with the same image
as $x$ under reciprocity.
Thus at every finite prime the coefficient of the primitive
character is
\[
 \begin{cases}
 \lambda_j(\sigma_w),&\lambda_j|_{I_w}=1,\\
 0,&\lambda_j|_{I_w}\ne1 .
 \end{cases}
\]
These are the Artin coefficients also when $M/E$ is
ramified and $B/E$ is unramified at $v$, by inflation.
Since $\lambda_j$ is faithful on $\Gal(B/E)$, the finite primes
dividing its conductor are exactly those ramified in $B/E$.
See \cite[Ch.~VII, Theorem~10.6 and the following remark]{neukirch}.

At a real place the image of $-1$ is conjugation, since
the norm group from $\C$ is $\R_{>0}$, and it is trivial
at a split real place. This gives the sign of the real
local character. At a complex place a continuous character
of finite order is trivial by connectedness.
For the archimedean factors see
\cite[Ch.~VII, Lemma~12.4 and Proposition~12.5]{neukirch}.

Write $\chi_j=\Ind_{H_j}^G\lambda_j$. The equality of characters
\[
 \chi+\sum_{b_j<0}(-b_j)\chi_j=\sum_{b_j>0}b_j\chi_j
\]
identifies two direct sums. Use multiplicativity of the local
determinants and Proposition~\ref{res:anInd} for each $\chi_j$,
then divide by the nonvanishing factors on $\Re s>1$
using Lemma~\ref{res:anEuler}.
\end{proof}

Here and below $L(s,\chi)$ has base $\Q$. Write
\[
 \Gamma_{\R}(s)=\pi^{-s/2}\Gamma(s/2),\qquad
 \Lambda_j(s)=A_j^{s/2}\Gamma_{\R}(s)^{a_j}
 \Gamma_{\R}(s+1)^{d_j}L_{E_j}(s,\lambda_j),
 \]
\[ \Xi_j(s)=[s(s-1)]^{m_j}\Lambda_j(s),
\]
where $A_j=|D_{E_j}|\mathrm N_{E_j/\Q}\mathfrak f_j$ for the
finite conductor $\mathfrak f_j$ and $m_j=\one_{\lambda_j=1}$.
If $r_j^\pm$ count the real places of $E_j$ with the indicated
sign and $r_{2,j}$ counts conjugate pairs of complex embeddings,
put $a_j=r_j^++r_{2,j}$ and $d_j=r_j^-+r_{2,j}$.

By Hecke's theorem \cite{hecke18,hecke20}, the functions
$\Xi_j$ are entire of order at most one.
For these assertions and nonvanishing at $0,1$ see
\cite[\S5, (5.2)--(5.8)]{lo}. For the reflection formula
use \cite[\S2.1, (2.2)--(2.3)]{zaman} for the primitive character
of the narrow ray class group. In our notation it is
\[
 \Xi_j(s)=\omega_j\overline{\Xi_j(1-\bar s)},\qquad |\omega_j|=1.
\]
Indeed the dual character has conjugate coefficients and the
same conductor and archimedean exponents. For the trivial
character a change from $s(1-s)$ to $s(s-1)$ changes both
sides by the same sign.
\begin{proposition}[Reduction to orders on the critical line]
Assume\label{res:anOrders} \eqref{Z}.

Each $\Xi_j$ has all its zeros on $\Re s=\half$.
For $\chi\in\Irr(G)$ put $m_\chi=\langle\chi,\one\rangle$.
Then $(s-1)^{m_\chi}L(s,\chi)$ is meromorphic on $\C$ and is
entire if and only if
\[
 \sum_j b_j\ord_{\half+it}\Xi_j\ge0\qquad(t\in\R).
\]
\end{proposition}
\begin{proof}
For $B=B_j$, decompose the regular character of $\Gal(B/E_j)$ into all
its linear characters. Applying the local calculation of
Lemma~\ref{res:anCyclic} to each character, with its own fixed field of
the kernel, gives
\[
 (s-1)\zeta_B(s)=\prod_{\nu\in\widehat{\Gal(B/E_j)}}
 (s-1)^{\one_{\nu=1}} L_{E_j}(s,\nu)
\]
first for $\Re s>1$ and then by continuation. Each factor
on the right is holomorphic on $\Re s>\half$ by Hecke's
theorem. By \eqref{Z} their product never vanishes there.
In particular $(s-1)^{m_j}L_{E_j}(s,\lambda_j)$ is nonzero
there, and multiplication by
$s^{m_j}A_j^{s/2}\Gamma_\R(s)^{a_j}\Gamma_\R(s+1)^{d_j}$
preserves this property. Reflection excludes zeros of $\Xi_j$
on $\Re s<\half$. Only the cyclic extension over the possibly
nonnormal field $E_j$ enters this factorization.

Fix complex conjugation $c_\infty$ in $G$. For the induced character
$\chi_j$ one has
\[
 a_j=\tfrac12(\chi_j(1)+\chi_j(c_\infty)),\qquad
 d_j=\tfrac12(\chi_j(1)-\chi_j(c_\infty)).
\]
Indeed the orbits on $G/H_j$ have size one or two. A real place gives
one sign and a complex pair gives both. The duplication formula \cite[(5.5.5)]{askeyroy} gives
$\Gamma_{\R}(s)\Gamma_{\R}(s+1)=2(2\pi)^{-s}\Gamma(s)$.
By additivity and Frobenius reciprocity,
\[
 \begin{aligned}
 (a_\chi,d_\chi)&=\sum_j b_j(a_j,d_j)
       =(\dim V_\chi^{c_\infty=1},\dim V_\chi^{c_\infty=-1}),\\
 m_\chi&=\sum_j b_j\langle\lambda_j,\one\rangle_{H_j}
        =\sum_j b_jm_j=\langle\chi,\one\rangle\le a_\chi ,
 \end{aligned}
\]
where $V_\chi$ affords $\chi$. With $A_\chi=\prod_j A_j^{b_j}$,
Lemma~\ref{res:anCyclic} gives the meromorphic continuation
\begin{equation}\label{completion}
 (s-1)^{m_\chi} L(s,\chi)=
 \frac{A_\chi^{-s/2}\prod_j\Xi_j(s)^{b_j}}
 {s^{m_\chi}\Gamma_{\R}(s)^{a_\chi}\Gamma_{\R}(s+1)^{d_\chi}} .
\end{equation}
At $s=0$ the right side has order $a_\chi-m_\chi\ge0$, since
$\Gamma_{\R}$ has a simple pole there and $\Xi_j(0)\ne0$.
All remaining possible poles lie on $\Re s=\half$.
On this line the conductor, gamma and elementary factors
are regular and nonzero. Thus the necessary and sufficient
condition at each $t$ is
\begin{equation}\label{ord}
 n_\chi(t):=\sum_j b_j\ord_{\half+it}\Xi_j
 =\ord_{\half+it}L(s,\chi)\ \ge 0 .
\end{equation}
Uniqueness of meromorphic continuation makes this order
independent of the Brauer expression.
\end{proof}

\subsection{Fourier inversion on the group}\label{part:7}
We use character orthogonality twice. On the prime side it
recovers the distribution of powers of Frobenius. On the zero
side it expresses the orders of Section~\ref{part:6} as the
coefficients of a Hermitian form on $\C^G$.

Write $d=|G|$. For $c\in G$ and rational primes $p$ let
\[
 a_c(p)=
 \begin{cases}
 \#\{\PP\mid p:\Frob_\PP=c\}/\#\{\PP\mid p\},&p\nmid D_M,\\
 0,&p\mid D_M,
 \end{cases}
 \qquad
 \theta_t(c)=d^{-1}\sum_{\chi\in\Irr(G)}n_\chi(t)\overline{\chi(c)}.
\]
Thus $d\theta_t$ is the complex conjugate of the Heilbronn
character $\sum_\chi n_\chi(t)\chi$. Compare the real simple zero
in \cite[pp.~871--872]{heilbronn} and the construction in
\cite[proof of Theorem~3, pp.~144--145]{stark}.
Here $D_M$ denotes the absolute discriminant.

\begin{lemma}[Distribution of powers of Frobenius]
Let\label{res:saanPowers} $p\nmid D_M$ and $j\ge1$. If $g$ represents Frobenius at $p$,
the weights $\sum_{b^j=c}a_b(p)$ are uniform on the conjugacy
class of $g^j$ and vanish elsewhere. With $B_\chi(p^j)$ the trace
of the $j$th power of Frobenius on inertia invariants,
\begin{equation}\label{column}
 \sum_{b^j=c}a_b(p)=d^{-1}\sum_\chi\overline{\chi(c)} B_\chi(p^j).
\end{equation}
\end{lemma}
\begin{proof}
Fix $\PP_0\mid p$ with Frobenius $g$. Each prime $x\PP_0$
occurs exactly $|D_{\PP_0}|$ times as $x$ runs over $G$.
Its Frobenius is $xgx^{-1}$, whence
\[
 \sum_{b^j=c}a_b(p)=\frac1d\#\{x\in G:xg^jx^{-1}=c\}
 =\frac{|C_G(c)|}{d}\one_{\{g^j\sim c\}},
\]
where $C_G(c)$ is the centralizer and $\sim$ denotes conjugacy.
Since $B_\chi(p^j)=\chi(g^j)$, column orthogonality
\cite[\S2.5, Proposition~7]{serre} gives \eqref{column}.
\end{proof}
For $z\in\C^G$ put
\[
 R_\chi(z)=d^{-1}\sum_{c,\tau}\overline{\chi(c)}z_{c\tau}\bar z_\tau,
 \qquad Q_t(z)=\sum_\chi n_\chi(t) R_\chi(z).
\]
\begin{lemma}[Diagonalization in the regular representation]
For\label{res:anDiag} the right regular action $(\rho_R(g)z)_h=z_{hg}$ the
$\chi$-isotypic projection in the counting norm satisfies
\[
 (\Pi_\chi)_{g,h}=\frac{\chi(1)}d\,\chi(gh^{-1}),\qquad
 R_\chi(z)=\frac{\|\Pi_\chi z\|_2^2}{\chi(1)} .
\]
For every $t$ we have the sign criterion and symmetries in
\eqref{psd} and \eqref{constant}.
\end{lemma}
\begin{proof}
Since $h^{-1}g$ and $gh^{-1}$ are conjugate, the character idempotent
and Schur orthogonality \cite[\S\S2.3--2.4 and \S2.6, Theorem~8]{serre} give
\[
 \Pi_\chi=\frac{\chi(1)}d\sum_g\overline{\chi(g)}\rho_R(g),\qquad
 \Pi_\chi^*=\Pi_\chi,\qquad
 \Pi_\chi\Pi_\psi=\one_{\chi=\psi}\Pi_\chi,\qquad
 \tr\Pi_\chi=\chi(1)^2 .
\]
Indeed the coefficient in position $(g,h)$ is
$\chi(1)\overline{\chi(g^{-1}h)}/d=\chi(1)\chi(gh^{-1})/d$.
With $g=\tau$, $h=c\tau$ this gives
\[
 \|\Pi_\chi z\|_2^2=\sum_{g,h}(\Pi_\chi)_{g,h}z_h\bar z_g
 =\chi(1)R_\chi(z).
\]
Now sum over $\chi$ for sufficiency and test on each nonzero
$\operatorname{im}\Pi_\chi$ for necessity. Thus
\begin{equation}\label{psd}
 Q_t\ge0\ \Longleftrightarrow\ (\forall\chi)\ n_\chi(t)\ge0,
 \qquad Q_{-t}(\bar z)=Q_t(z).
\end{equation}
The symmetry follows by conjugating Euler products, since
\[
 n_\chi(-t)=n_{\bar\chi}(t),\qquad R_\chi(\bar z)=R_{\bar\chi}(z).
\]
At frequency zero we need only
\begin{equation}\label{constant}
 Q_0(\one)=d n_{\one}(0)=0,\qquad Q_0(z+\alpha\one)=Q_0(z).
\end{equation}
Indeed the alternating series is positive at $s=1/2$ and
equals $(1-2^{1-s})\zeta(s)$ there by continuation.
Thus $n_{\one}(0)=0$, while
$\Pi_\chi\one=0$ for every $\chi\ne\one$.
\end{proof}
\section{The explicit formula in the required normalization}\label{part:8}
We apply the explicit formula to correlations of real test
functions. With the normalization of Section~\ref{part:7},
an ordinate $t$ contributes $Q_t(\widehat F(t))$ and a prime
power $p^j$ contributes a correlation at displacement $j\log p$.

For real compactly supported functions $F_\tau$ of bounded variation set
\[
 \widehat F_\tau(t)=\int_\R F_\tau(u)e^{itu}\dd u,\quad
 C_c(v)=\sum_\tau\int_\R F_\tau(u-v)F_{c\tau}(u)\dd u,\quad
 C_\chi(v)=d^{-1}\sum_c\overline{\chi(c)}C_c(v).
\]
\begin{lemma}[Fourier transform of the correlations]
For\label{res:saanCorr} the real tests above,
\[
 C_c(-v)=C_{c^{-1}}(v),\qquad C_\chi(-v)=\overline{C_\chi(v)},\qquad
 \widehat C_\chi(t)=R_\chi(\widehat F(t)).
\]
\end{lemma}
\begin{proof}
In $C_c(-v)$ replace $(u,\tau)$ by $(u+v,c\tau)$ and use
$\chi(c^{-1})=\overline{\chi(c)}$ for the second identity.
By Fubini,
\[
 \widehat C_c(t)=\sum_\tau\widehat F_{c\tau}(t)
                       \overline{\widehat F_\tau(t)}.
\]
Multiply by $\overline{\chi(c)}/d$ and sum over $c$.
\end{proof}
Put
\begin{align*}
 \mathcal P_k(F)&=\sum_{p>k}\sum_{j\ge1}\frac{\log p}{p^{j/2}}
                 \sum_c a_c(p) C_{c^j}(j\log p),\\
 \mathcal M(F)&=\frac1d
 \left(\sum_\tau\int F_\tau(u)e^{-u/2}\dd u\right)
 \left(\sum_\tau\int F_\tau(u)e^{u/2}\dd u\right),\\
 \mathcal E(F)&=\sum_\tau\int_\R \log(2+|t|)|\widehat F_\tau(t)|^2\dd t.
\end{align*}
\begin{lemma}[Orders in a unit interval]
Assume\label{res:saanCount} \eqref{Z}. Uniformly for $y\in\R$,
\[
 \sum_{\chi\in\Irr(G)}\ \sum_{|t-y|\le1/2}|n_\chi(t)|
 \ll_M\log(2+|y|).
\]
The same estimate holds for the sum of the multiplicities of
the zeros of all the $\Xi_j$ in this interval of ordinates.
\end{lemma}
\begin{proof}
For each Hecke completion apply Jensen's formula
\cite[Chapter~5, Theorem~1.1, p.~135]{steinCA} to $\Xi_j$ at $2+iy$
with radii $3,4$, taking a limit in the outer radius if necessary.

Stirling's formula \cite[(5.11.1)--(5.11.2)]{askeyroy},
polynomial growth of the Hecke functions on fixed strips and the
Euler-product lower bound at the center give a logarithmic ratio
$O_M(\log(2+|y|))$ for large $|y|$.
Bounded heights follow by discreteness.

For the strip bound apply Phragm\'en--Lindel\"of to
$(s-1)^{m_j}L_{E_j}(s,\lambda_j)$ on $-3\le\Re s\le 7$,
after dividing by a sufficiently high power of $s+4$.
On the right edge use absolute convergence.
On the left use
reflection, Stirling's formula for the gamma quotient and
absolute convergence at $4$.

The quotient has order at most one by the bounds for $\Xi_j$
and the reciprocal gamma factors. Multiplying by $e^{\eta s^2}$
for $\eta>0$, applying the maximum principle on expanding
rectangles and letting $\eta\downarrow0$ gives the strip bound.
More explicitly, put $s_0=2+iy$ and $b_j^*=\pi(a_j+d_j)/4$.
For $|y|\ge10$ the gamma factors contribute
$e^{-b_j^*|y|}$ up to powers of $|y|$ on $|s-s_0|\le4$.
The Euler product gives $|L_{E_j}(s_0,\lambda_j)|\gg_M1$.
Thus for suitable $B>0$,
\[
 |y|^{-B}e^{-b_j^*|y|}\ll_M|\Xi_j(s_0)|
 \le\max_{|s-s_0|\le4}|\Xi_j(s)|\ll_M|y|^B e^{-b_j^*|y|}.
\]
Under \eqref{Z}, the zeros in question have distance at most
$\sqrt{(3/2)^2+(1/2)^2}<3$ from $s_0$ and each contributes
at least $\log(4/3)$ in Jensen's formula. Sum over the fixed
Brauer lists and use $|n_\chi(t)|\le\sum_j|b_j|\ord_{\half+it}\Xi_j$.
\end{proof}

\begin{proposition}[Explicit formula for the order form]
Assume\label{ex} \eqref{Z}. For each fixed cutoff $k\ge0$,
\begin{equation}\label{ef}
 2\big(\mathcal M(F)-\mathcal P_k(F)\big)
   =\sum_t Q_t(\widehat F(t))+O_{M,k}(\mathcal E(F)).
\end{equation}
Here $t$ runs over distinct ordinates and
$\sum_t|Q_t(\widehat F(t))|<\infty$.
\end{proposition}
\begin{proof}
Assume first that $F$ is smooth. Set
\[
 H_\chi(s)=\int C_\chi(v)e^{(s-1/2)v}\dd v,\qquad
 \Lambda_\chi(s)=\prod_j\Lambda_j(s)^{b_j}.
\]
As a meromorphic identity,
\[
 \frac{\Lambda_\chi'}{\Lambda_\chi}(s)
 =\sum_j b_j\frac{\Xi_j'}{\Xi_j}(s)
 -m_\chi\left(\frac1s+\frac1{s-1}\right).
\]
By Proposition~\ref{res:anOrders} the zeros of the $\Xi_j$ lie
on the critical line. By Lemma~\ref{res:saanCorr},
$H_\chi(\half+it)=R_\chi(\widehat F(t))$. Orienting both vertical
lines upwards, the residue theorem gives
\begin{align*}
 &\frac{1}{2\pi i}\left(\int_{(2)}-\int_{(-1)}\right)
 H_\chi(s)\frac{\Lambda_\chi'}{\Lambda_\chi}(s)\dd s\\
 &\qquad=\sum_t n_\chi(t)R_\chi(\widehat F(t))
       -m_\chi\big(H_\chi(0)+H_\chi(1)\big).
\end{align*}
The sum converges absolutely by Lemma~\ref{res:saanCount} and
rapid decay. To justify passage to the infinite lines we use
the same lemma for the individual completions.

Choose a height $y$ in each sufficiently distant unit interval
at distance $\gg_M1/\log(2+|y|)$ from all ordinates, by deleting
short intervals about those in the interval enlarged by one.
For $s_0=2+iy$, $s=x+iy$, $-1\le x\le 2$, subtract the logarithmic
derivatives of the Hadamard product
\cite[Chapter~5, Theorem~5.1, p.~147]{steinCA} at $s$ and $s_0$ to obtain
\[
 \frac{\Xi_j'}{\Xi_j}(s)-\frac{\Xi_j'}{\Xi_j}(s_0)
 =\sum_{\rho:\Xi_j(\rho)=0}
 \frac{s_0-s}{(s-\rho)(s_0-\rho)}
 \ll_M \log^2(2+|y|),
\]
counting multiplicity. The terms with $|\Im\rho-y|\le1$ contribute
$O_M(\log(2+|y|))$ each, and the others contribute in total
$\ll_M\sum_{n\ge1}n^{-2}\log(2+|y|+n)$.
At $s_0$ the derivative quotient is $O_M(\log(2+|y|))$
by the Euler product and Stirling's formula. Rapid decay of
$H_\chi$ now removes the horizontal edges.

Write $\Phi_\chi=H_\chi\Lambda_\chi'/\Lambda_\chi$.
Reflection and $H_\chi(1-\bar s)=\overline{H_\chi(s)}$ give
\[
 \Phi_\chi(1-\bar s)=-\overline{\Phi_\chi(s)},\qquad
 \frac1{2\pi i}\left(\int_{(2)}-\int_{(-1)}\right)\Phi_\chi(s)\dd s
 =2\Re\left(\frac1{2\pi i}\int_{(2)}\Phi_\chi(s)\dd s\right).
\]
For $u=j\log p$ with $p$ prime, Fourier inversion
\cite[Theorem~8.26]{folland} gives
\[
 \frac1{2\pi i}\int_{(2)} H_\chi(s)e^{-us}\dd s
 =e^{-2u}\big(e^{3u/2}C_\chi(u)\big)=p^{-j/2}C_\chi(u).
\]
Absolute convergence of the logarithmic derivative on
$\Re s=2$ and rapid decay of $H_\chi$ justify termwise
integration. The Euler product therefore contributes
\[
 -2\Re\sum_{p,j\ge1}(\log p)p^{-j/2} B_\chi(p^j) C_\chi(j\log p)
\]
after reflection.
The conductor and gamma terms have no poles between
$\Re s=\half$ and $\Re s=2$. Moving these integrals to
$\Re s=\half$ gives multipliers $O_M(\log(2+|\Im s|))$.
Since $0\le R_\chi(\widehat F(t))\le\|\widehat F(t)\|_2^2$
by Lemma~\ref{res:anDiag}, their total is $O_M(\mathcal E(F))$.

In the two pole terms for $\chi=\one$, the substitution
$w=u-v$ and the bijection $(c,\tau)\mapsto(\tau,c\tau)$
give $H_{\one}(0)=H_{\one}(1)=\mathcal M(F)$.
For $p\nmid D_M$, Lemma~\ref{res:saanPowers} gives
\[
 \sum_\chi B_\chi(p^j)C_\chi(u)
 =\sum_c\sum_{b^j=c}a_b(p)C_c(u)
 =\sum_b a_b(p)C_{b^j}(u)\in\R .
\]
Thus the summed prime term is $-2\mathcal P_k(F)$ up to
$p\le k$ and $p\mid D_M$. For these finitely many bases,
$|B_\chi(p^j)|\le\chi(1)$ even at ramified primes.
Use Cauchy--Schwarz and Plancherel \cite[Theorem~8.29]{folland},
\[
 \sum_{j\ge1}p^{-j/2}=\frac1{\sqrt p-1},\qquad
 |C_c(v)|\le\sum_\tau\|F_\tau\|_2^2\ll\mathcal E(F).
\]

This proves \eqref{ef} for smooth $F$. For a compactly supported
smooth probability density $\phi$ put
$\phi_h(u)=h^{-1}\phi(u/h)$ and $F_h=F*\phi_h$. As $h\downarrow0$,
\[
 \|F_h-F\|_2\to0,\qquad
 \widehat F_h(t)=\widehat F(t)\widehat\phi(ht),\qquad
 |\widehat\phi(ht)|\le1.
\]
The correlations converge uniformly by Cauchy--Schwarz.
All supports lie in a fixed compact set for $0<h\le1$, so only
finitely many prime powers occur and both exponential moments
in $\mathcal M$ converge. Integration by parts against the
finite variation measures gives
$|\widehat F_\tau(t)|\ll_F(1+|t|)^{-1}$. Hence
$\mathcal E(F_h)\to\mathcal E(F)$ by dominated convergence.
By Lemmas~\ref{res:anDiag} and~\ref{res:saanCount}, uniformly
in $h$, the absolute sum of the order terms on $[n,n+1)$ is
\[
 \ll_{M,F}\frac{\log(2+|n|)}{(1+|n|)^2}\qquad(n\in\Z).
\]
This majorant is summable, and $\widehat\phi(ht)\to1$ at
every ordinate. Passing to the limit preserves the constant
in the error bound of \eqref{ef}.
\end{proof}
Section~\ref{sec:bdry} gives a second derivation by taking
boundary values from the right. In both integral arguments
the sign of the prime sum comes from $-L'/L$.
\section{The finite arithmetic inequality}\label{sec:blocks}\label{part:9}
For $F_\tau(u)=e^{-u/2}f_\tau(u)$ the pole term of
Section~\ref{part:8} is $D(f)S(f)/d$. We bound the prime sum
by this term plus errors small enough to isolate a single
ordinate in Section~\ref{sec:average}.

Write $\N=\{0,1,\ldots\}$ and $T=\log x$. For $f$ supported on $[0,T]$ put
\[
 \mathcal B_k(f)=\mathcal P_k(e^{-u/2} f),\qquad
 D(f)=\sum_\tau\int f_\tau(u)e^{-u}\dd u,\qquad
 S(f)=\sum_\tau\int f_\tau(u)\dd u .
\]
Explicitly
\[
 \mathcal B_k(f)=\sum_{\substack{p>k,\ j\ge1\\p^j\le x}}\log p
 \sum_c a_c(p)\sum_\tau\int_0^T
 f_\tau(u-j\log p)f_{c^j\tau}(u)e^{-u}\dd u .
\]
The factor $p^{-j/2}$ in $\mathcal P_k$ has canceled.

\begin{theorem}[Short blocks]
Fix\label{block} $0<\beta\le1/10$. There exist $c_*>0$, $C\ge0$ and
$k\in\N$, depending only on $M,\beta$, with the following property.
Given $0<\epsilon<1/4$, $\delta>0$ and $T_0>0$, one can choose
$T\ge T_0$, $0<\eta\le\beta$ and a family
\[
 P_{\tau,b,n}=\sum_{\substack{l\in\N\\(l+1)\eta\le\beta}}
 p_{\tau,b,n,l}\,\one_{[l\eta,(l+1)\eta)}
 \qquad(\tau\in G,\ b,n\in\N)
\]
such that
\[
 0\le P_{\tau,b,n}\le n,\qquad
 \int P_{\tau,b,n}\ge c_* n\quad
 (e^{\epsilon T}\le n\le e^{9T/10}).
\]
For any finite list of triples $(\tau_i,s_i,n_i)$ with $\tau_i\in G$ and
\[
 s_i\in\eta\N,\quad s_i+\beta\le T,\quad
 n_i\in\N\cap[e^{\epsilon T},e^{9T/10}],\qquad
 |s_i-s_j|>\beta\quad(i\ne j,\ \tau_i=\tau_j),
\]
put
\[
 f_\tau(u)=\sum_{i:\,\tau_i=\tau}P_{\tau,\lfloor s_i\rfloor,n_i}(u-s_i).
\]
Then
\begin{equation}\label{finiteB}
 \mathcal B_k(f)\le\frac{D(f)S(f)}d+
 \sum_i n_i^2 e^{-s_i}(C\log n_i+\delta T)
       +e^{\epsilon T}(1+D(f)).
\end{equation}
\end{theorem}
For fixed $M,\beta$ the order of choice is
\[
 (c_*,C,k)\quad\longrightarrow\quad (\epsilon,\delta)\quad\longrightarrow\quad
 (T,\eta,(P_{\tau,b,n})_{\tau,b,n})\quad\longrightarrow\quad
 ((\tau_i,s_i,n_i))_i .
\]
The functions are fixed before the list is given. Dependence on
$\lfloor s_i\rfloor$ permits averaging within each unit interval.
Since $D(f)S(f)$ can grow exponentially, its coefficient must be
exactly $1/d$.

\subsection{The analytic data for the prime estimates}\label{part:10}
We express the Dirichlet series for the weights
$\sum_{b^j=c}a_b(p)$ in terms of Hecke logarithmic derivatives.
Removing the primes dividing $D_M$ gives exactly the convention
of Section~\ref{part:7}.

\begin{lemma}[Logarithmic derivatives for the Frobenius weights]
Assume\label{res:anData} \eqref{Z}. There exist finitely many entire functions
$h_l$ and coefficients $b_{cl}$ such that for some $A>0$,
\[
 \begin{gathered}
 h_l(s)\ne0\quad(\Re s>\half),\qquad
 |h_l(s)|\ll_M(1+|s|)^A\quad(\Re s\ge0),\\
 \inf_{t\in\R}|h_l(2+it)|>0,\qquad b_{c^{-1}l}=\overline{b_{cl}},
 \end{gathered}
\]
and
\begin{equation}\label{data}
 \sum_{p,j\ge1}(\log p)p^{-js}\sum_{b^j=c}a_b(p)
 =\frac1{d(s-1)}-\sum_l b_{cl}\frac{h_l'}{h_l}(s)
 \qquad(\Re s>1).
\end{equation}
Moreover $\theta_t(c)=\sum_l b_{cl}\ord_{\half+it}h_l$ for every
$t\in\R$ and $c\in G$.
\end{lemma}
\begin{proof}
Use the Brauer lists of Lemma~\ref{res:anCyclic}
with all primes dividing $D_M$ removed from the Euler products.
Take
$h_{\chi,j}(s)=(s-1)^{m_j}L_{E_j}^{(D_M)}(s,\lambda_j)$ and
$b_{c,(\chi,j)}=d^{-1}\overline{\chi(c)}b_j$.

Nonvanishing for $\Re s>\half$ follows from
Proposition~\ref{res:anOrders} and the value at $1$. The removed local
polynomials have zeros only on $\Re s=0$ and are bounded
on $\Re s\ge0$. On $0\le\Re s\le2$ use the strip bound in the
proof of Lemma~\ref{res:saanCount}, and on $\Re s\ge2$ use
absolute convergence. In particular the Euler product gives
\[
 |h_{\chi,j}(2+it)|\ge
 \prod_{\mathfrak p\subset\OO_{E_j}}
 (1+(\mathrm N\mathfrak p)^{-2})^{-1}>0
\]
uniformly in $t$, since $|1+it|^{m_j}\ge1$.

By \eqref{column} in Lemma~\ref{res:saanPowers}, the Euler terms
give the prime sum in \eqref{data}.
Its polar coefficient is
\[
 \sum_{\chi,j}b_{c,(\chi,j)}m_j
 =d^{-1}\sum_\chi\overline{\chi(c)}\langle\chi,\one\rangle
 =d^{-1}.
\]
The assertion on orders follows from \eqref{ord}, since none of the
removed factors vanishes on $\Re s=\half$.
\end{proof}
No holomorphy assertion for a
nonabelian irreducible has entered the construction.

We also have
\[
 a_c(p)\ge0,\qquad \sum_c a_c(p)=\one_{p\nmid D_M},
 \qquad \sum_c\theta_0(c)=n_{\one}(0)=0 .
\]
The first two statements follow from the definition, and the
last follows from \eqref{constant}. Thus the constant vector
is in the null space at frequency zero.

\subsection{The two arithmetic estimates}\label{sec:twoinputs}\label{part:11}
The one-sided estimate \eqref{one} gives \eqref{Z} in
Section~\ref{zero}. With \eqref{Z} available, the short block
estimate \eqref{finiteB} gives $Q_t\ge0$ in Section~\ref{sec:average}.
We record which parameters may depend on the test functions.

\paragraph{Prime weights.}
In both estimates $a_c(p)$ is the fraction of the prime ideals
above an unramified prime $p$ with Frobenius $c$.
By Lemma~\ref{res:saanPowers} with $j=1$, for $p\nmid D_M$
and Frobenius class $\mathcal C_p$ we have
\[
 a_c(p)=\frac{\one_{c\in\mathcal C_p}}{|\mathcal C_p|},
 \qquad \sum_c a_c(p)=1 .
\]
The weight is zero at ramified bases. Thus the primes with $a_1(q)=1$ are precisely
the unramified completely split primes. The weights for prime
powers are pushforwards under $c\mapsto c^j$, even when this map
is many-to-one.

\paragraph{The one-sided estimate.}
For $0<\alpha<1/2$ use the kernel $W_4$ of Section~\ref{zero}.
Assigning the integrand any value at zero
does not affect its integral. The order of choice is
\[
 \forall\alpha\ \exists A\ge1\ \forall B\ \exists C,X_0\
 \forall X\ge X_0\ \forall q\ \forall c\ \exists Z,X'.
\]
Here $q$ ranges over the indicated split primes in $[X^A,X^B]$.
The sum ends at $\lfloor Z\rfloor$, the second denominator
is $X'$ and the error is $CX^{-\alpha}$. These are exactly the
choices used to deduce \eqref{increment}. Section~\ref{zero}
proves \eqref{Z} from this first theorem alone. In particular
one need not assume any Riemann hypothesis in applying the
second theorem.

\paragraph{The short block estimate.}
With \eqref{Z} available we can use \eqref{data} in the proof
of the estimate for complementary intervals. Absolute convergence
is justified by
\[
 \sum_p\sum_{j\ge1}(\log p)p^{-j\sigma}
       \sum_{b^j=c}a_b(p)
 \le\frac1{1-2^{-\sigma}}\sum_{m\ge2}\frac{\log m}{m^\sigma}
 <\infty\qquad(\sigma>1).
\]
Thus the sum over $(p,j)$ is independent of the order of summation.

In Theorem~\ref{block} we may replace $C$ by $\max(C,0)$,
since $n_i\ge1$. Extend the coefficients
$p_{\tau,b,n,l}$ of Theorem~\ref{block} by zero for $l<0$ or
$(l+1)\eta>\beta$. Then, including the case $\beta/\eta\in\Z$,
\[
 \int_\R P_{\tau,b,n}(u)\dd u
 =\eta\sum_{l=0}^{\lfloor\beta/\eta\rfloor-1}p_{\tau,b,n,l}.
\]
For $s_i=a_i\eta$ with $a_i\in\N$ we have
\[
 P_{\tau_i,\lfloor s_i\rfloor,n_i}(u-s_i)
 =p_{\tau_i,\lfloor a_i\eta\rfloor,n_i,\lfloor u/\eta\rfloor-a_i}.
\]
The condition $\tau_i=\tau_j\Rightarrow |s_i-s_j|>\beta$
for $i\ne j$ permits the translates in the averaging argument
without changing their endpoints. For the prime sum,
\[
  p\le\lfloor e^T\rfloor,\quad
 1\le j\le\lfloor T/\log p\rfloor
 \quad\Longleftrightarrow\quad j\ge1,\ p^j\le e^T
\]
for primes $p$. This specifies both the endpoints in the
prime sum and the convention for translating a mesh function.

\section{The boundary calculation}\label{sec:bdry}\label{part:12}
We recover the orders in the explicit formula of
Section~\ref{part:8} directly from \eqref{data} by letting
$\Re s\downarrow\half$. This argument requires no growth
estimate to the left of $\Re s=0$.

\subsection{The real part of a logarithmic derivative}\label{part:13}
A zero of $h_l$ at $\half+it_0$ of multiplicity $m$ contributes
the kernel $m\delta/(\delta^2+(t-t_0)^2)$. For the functions of
Section~\ref{part:10} we control the remaining terms uniformly
on intervals of length one.

For a function $h=h_l$ as above and $0<\delta\le1/4$ put
\[
 L_\delta(t)=\Re\frac{h'}h(\half+\delta+it),\qquad
 m_h(t)=\ord_{\half+it}h .
\]
\begin{lemma}[Boundary measure of a logarithmic derivative]
There\label{boundarylaw} is a real locally bounded function $g_h$ such that, for
every $\varphi\in C_c(\R)$,
\[
 \lim_{\delta\downarrow0}\int_\R \varphi(t)L_\delta(t)\dd t
 =\pi\sum_{\gamma:m_h(\gamma)>0}m_h(\gamma)\varphi(\gamma)
  +\int_\R\varphi(t)g_h(t)\dd t .
\]
For $J=[y,y+1]$,
\[
 \sup_{0<\delta\le1/4}\int_J |L_\delta(t)|\dd t+
 \sum_{\gamma\in J}m_h(\gamma)+\int_J|g_h(t)|\dd t
       \ll_h \log(2+|y|).
\]
\end{lemma}
\begin{proof}
Put $c=2+i(y+1/2)$ and let $N_c(r)$ count zeros of $h$ in
$|s-c|\le r$ with multiplicity. Jensen's formula
\cite[Chapter~5, Theorem~1.1, p.~135]{steinCA}, by a limit from smaller radii, gives
\[
 N_c(1.85)\log\frac{1.99}{1.85}
 \le\log\max_{|s-c|=1.99}\left|\frac{h(s)}{h(c)}\right|
 \ll_h\log(2+|y|).
\]
Divide out these zeros. For $|\rho-c|\le1.85$ and $|s-c|=1.95$,
\[
 \left|\frac{c-\rho}{s-\rho}\right|\le\frac{1.85}{1.95-1.85}=18.5 .
\]
The normalized quotient
\[
 \frac{h(s)}{h(c)}
 \prod_{|\rho-c|\le1.85}\frac{c-\rho}{s-\rho}
\]
is therefore bounded by $(2+|y|)^{O_h(1)}$ on $|s-c|\le1.95$
by the maximum principle. On $|s-c|\le1.85$ it has a holomorphic
logarithm vanishing at $c$.
Write $g$ for this logarithm.

If $\Re g\le M$ there, $M>0$,
Schwarz's lemma applied to $g/(2M-g)$ gives the
Borel--Carath\'eodory estimate
\[
 |g(s)|\le\frac{2M|s-c|}{R-|s-c|}\qquad (|s-c|<R=1.85).
\]
Taking $M\ll_h\log(2+|y|)$ and applying Cauchy's inequality
on discs of radius $0.05$ centered in $|s-c|\le1.7$ gives
\[
\frac{h'}h(s)=\sum_{|\rho-c|\le1.85}\frac1{s-\rho}+O_h(\log(2+|y|))
\]
away from the zeros, with holomorphic remainder.
This includes the required segment over $J$. For
$\rho=\half-a+i\gamma$ we have $a\ge0$, and the real part of its
summand is
\[
 \frac{\delta+a}{(\delta+a)^2+(t-\gamma)^2}.
\]
Its integral on the line is $\pi$.

For $a>0$ the kernel has a continuous limit. For $a=0$ and $\varphi\in C_c(\R)$,
\[
 \int_\R\frac{\delta\varphi(t)}{\delta^2+(t-\gamma)^2}\dd t
 =\int_\R\frac{\varphi(\gamma+\delta u)}{1+u^2}\dd u
 \longrightarrow\pi\varphi(\gamma).
\]
Apply this calculation to test functions supported in the
interior of $J$, and cover each compact support by finitely
many such interiors using a partition of unity. The continuous
remainders agree on overlaps by uniqueness of the limit measure.
For the bound on the closed interval $J$, count all zeros on
$\half+iJ$ in $N_c(1.85)$, including those at its endpoints.

\end{proof}

\subsection{The integration path before passage to the limit}\label{part:14}
We move the line of integration from $\Re s=2$ to
$\Re s=\half+\delta$, crossing the pole at $1$.
We keep $\delta>0$ fixed until the horizontal integrals vanish,
then use Section~\ref{part:13} to pass to the boundary.

Put $\sigma=\half+\delta$ and define
\[
 R_l^*(z)=\sum_{c,\tau} b_{cl}z_{c\tau}\bar z_\tau,\qquad
 \mathcal M_\delta(F)=d^{-1}
    \prod_{\pm}\left(\sum_\tau\int F_\tau(u)e^{\pm(1-\sigma)u}\dd u\right).
\]
The coefficient symmetry makes $R_l^*$ real. Let
$\mathcal P_{0,\delta}$ denote $\mathcal P_0$ with $p^{-j/2}$
replaced by $p^{-j\sigma}$.

\begin{lemma}[Displaced explicit formula]
\label{res:anDisplaced}
For the data of Lemma~\ref{res:anData}, $0<\delta\le1/4$ and real
compactly supported $F_\tau$ of bounded variation, we have
\begin{align}
 \mathcal P_{0,\delta}(F)
 &=\mathcal M_\delta(F)+\frac1{2\pi d}\int_\R
 \frac{\sigma-1}{(\sigma-1)^2+t^2}
 \left|\sum_\tau\widehat F_\tau(t)\right|^2\dd t\notag\\
 &\quad-\frac1{2\pi}\sum_l\int_\R
 \Re\frac{h_l'}{h_l}(\sigma+it) R_l^*(\widehat F(t))\dd t .
 \label{bdryeq}
\end{align}
\end{lemma}
\begin{proof}
Multiply \eqref{data} by
\[
 \int_\R C_c(v)e^{(s-\sigma)v}\dd v
 =\sum_\tau
 \left(\int_\R F_\tau(u)e^{-(s-\sigma)u}\dd u\right)
 \left(\int_\R F_{c\tau}(u)e^{(s-\sigma)u}\dd u\right).
\]
Write $K_c(s)$ for this product sum. Bounded variation gives
$K_c(s)\ll_F(1+|\Im s|)^{-2}$ uniformly on
$\sigma\le\Re s\le2$. The correlation $C_c$ is continuous by
continuity of translation in $L^2$. Thus Fourier inversion
\cite[Theorem~8.26]{folland} applied to $e^{(2-\sigma)v}C_c(v)$
at $v=j\log p$ gives
\[
 \frac1{2\pi}\int_\R p^{-j(2+it)}K_c(2+it)\dd t
 =p^{-j\sigma}C_c(j\log p).
\]
Absolute convergence permits summation over $p,j,c$, giving
$\mathcal P_{0,\delta}(F)$.
Moving to $\Re s=\sigma$ crosses only the pole at $1$, with residue
$\mathcal M_\delta(F)$.

The same disc argument as
in Lemma~\ref{boundarylaw} gives
$|h_l'/h_l|\ll\delta^{-1}\log(2+|\Im s|)$ on this strip.
For fixed $\delta$ the integrals over the horizontal segments
therefore tend to zero. On the new line we have
\[
 \sum_c K_c(\sigma+it)=\left|\sum_\tau\widehat F_\tau(t)\right|^2,
 \qquad
 \sum_c b_{cl}K_c(\sigma+it)=R_l^*(\widehat F(t))\in\R .
\]
Taking real parts gives \eqref{bdryeq}.
\end{proof}

\subsection{Separating the atoms}\label{part:15}
In \eqref{bdryeq} each zero contributes a point mass in the
limit $\delta\downarrow0$. The remaining measure has no atoms
and hence contributes no main term at the ordinate isolated in
Section~\ref{part:17}.

\begin{proposition}[Separation of the atomic contribution]
Under\label{res:anAtoms} the hypotheses on $h_l$ and $F$ in Lemma~\ref{res:anDisplaced},
there is an atomless positive measure $\nu$ depending only on the
analytic data, with $\nu([y,y+1])\ll_M\log(2+|y|)$, such that for
every cutoff $k\ge0$,
\begin{equation}\label{continuous}
 \left|2(\mathcal M(F)-\mathcal P_k(F))-
      \sum_t Q_t(\widehat F(t))\right|
 \le\int_\R \|\widehat F(t)\|_2^2\dd\nu(t)
       +C_{M,k}\sum_\tau\|F_\tau\|_2^2.
\end{equation}
\end{proposition}
\begin{proof}
In Lemma~\ref{res:anDisplaced} let $\delta\downarrow0$ with the
support of $F$ fixed.

By Lemma~\ref{boundarylaw}, uniformly for $0<\delta\le1/4$ and $j\in\Z$,
\[
 \int_j^{j+1}\left|\Re\frac{h_l'}{h_l}(\sigma+it)\right|
 |R_l^*(\widehat F(t))|\,\dd t
 \ll_{M,F}\frac{\log(2+|j|)}{(1+|j|)^2}.
\]
The same majorant bounds the absolute contributions from
$|g_{h_l}|\dd t$ and the zero multiplicities on $[j,j+1]$.
Apply Lemma~\ref{boundarylaw} with a continuous cutoff equal
to one on $[-N,N]$ and zero outside $[-N-1,N+1]$, with values
in $[0,1]$. The summable majorant permits $N\to\infty$
after $\delta\downarrow0$. The prime side has only finitely
many nonzero terms by compact support. The atoms contribute
\[
 -\frac12\sum_{t,l}m_{h_l}(t)R_l^*(\widehat F(t))
 =-\frac12\sum_t Q_t(\widehat F(t))
\]
to $\mathcal P_0$. For the remaining terms take
$\dd\nu(t)=C_M(1+\sum_l|g_{h_l}(t)|)\dd t$ with $C_M$ large enough.
The same lemma gives $\nu([y,y+1])\ll_M\log(2+|y|)$.
Indeed the pole kernel in
\eqref{bdryeq} is bounded and the omitted bases contribute
$O_{M,k}(\sum_\tau\|F_\tau\|_2^2)$ by the same geometric series
as in Proposition~\ref{ex}.
\end{proof}

Equation \eqref{continuous} is sufficient
for the proof.
The advantage of \eqref{ef} is its explicit bound
for the continuous term when using the completed Hecke functions.

\section{Isolation of a prescribed frequency by discrete translates}\label{sec:average}\label{part:16}
Suppose the form of Section~\ref{part:7} is negative at an
ordinate $\gamma$. We approximate a nonnegative oscillating
function by averages of the translates in Theorem~\ref{block}.
After normalization only $0,\gamma,-\gamma$ can contribute
to the limit in \eqref{ef}.

All random variables below have finite range.
Suppose that $Q_\gamma(z)<0$, with $|z_\tau|\le1$ by rescaling.
If $\gamma=0$, $\theta_0$ is real by conjugation, so one of the real
and imaginary parts already has negative value. Take $z$ real in that case.
For $0<\epsilon<1/8$ put
\[
 U=2\epsilon T,\quad w(u)=\frac{U}{U+u}\quad(u\ge0),\quad
 L_0=\log(1+T/U),\quad R=UL_0,
\]\[
 Y_\tau(u)=\one_{[0,T]}(u)w(u)(1+\Re(z_\tau e^{-i\gamma u})).
\]
Extend $w$ by zero on the negative half-line. 
Then
\[
 0\le Y_\tau\le2w,\qquad \int_0^T w=R,\qquad
 \int_0^T w^2=\frac{UT}{U+T}\le U .
\]
For a prescribed error tolerance $\xi>0$ we choose the parameters in the order
\[
 \xi\ \longrightarrow\ r\ \longrightarrow\ \beta\
 \longrightarrow\ \epsilon\ \longrightarrow\ \delta .
\]
We then let $T\to\infty$ through admissible values with these parameters fixed.

\begin{lemma}[Approximation by nonnegative test functions]
Let\label{aver} $m\in\Z$, $m\ge4$, $r=1/m$ and $0<\beta\le r/10$.
For every sufficiently large $T$ supplied by Theorem~\ref{block}
there are functions $F_\tau\in\mathrm{BV}(\R)$,
$F_\tau\ge0$, $\supp F_\tau\subseteq[0,T]$, satisfying
\begin{align}
 \mathcal P_k(F)-\mathcal M(F)
 &\le A_{M,r,\beta}\{U^2 L_0+\delta T U+U+1\},\label{bounda}\\
 \|F_\tau-Y_\tau\|_1
 &\ll ((1+|\gamma|)r+\beta/r)R+U+1,\label{boundb}\\
 |\widehat F_\tau(t)|&\ll R\min(1,1/(r|t|)) .\label{boundc}
\end{align}
For
\[
 Y_\tau^*(u)=\sum_{\substack{a\in r\N\\ U\le a,\ a+r\le T}}
 Y_\tau(a)e^{(a-u)/2}\one_{[a,a+r)}(u)
\]
we also have
\begin{align}
 \|F_\tau-Y^*_\tau\|_1&\ll \beta R/r,\label{smooth1}\\
 \operatorname{Var}(Y_\tau^*)+\operatorname{Var}(Y_\tau)
 &\ll (1+|\gamma|)R .\label{smooth2}
\end{align}
The implied constants in the approximation bounds are absolute.
\end{lemma}

\begin{proof}
For each cell $[a,a+r)$ as above and each $\tau$ take
\[
 B=e^{\epsilon T},\qquad n=\lceil 2B e^{a/2}w(a)\rceil .
\]
For $a\ge U\ge1$,
\[
 \frac{\mathrm d}{\mathrm d a}\log(e^{a/2}w(a))=\frac12-\frac1{U+a}\ge0 .
\]
Since $\log B=U/2\le a/2$, for large $T$ we have
\[
 e^{\epsilon T}\le n\le e^{9T/10},\quad
 n^2e^{-a}\ll B^2w(a)^2,\quad \log n\ll 1+a .
\]
Use the common function $P=P_{\tau,\lfloor a\rfloor,n}$. The possible
starts are
\[
 \mathcal S_a=\eta\N\cap[a+\beta,a+r-2\beta],\qquad
 H_a=\eta|\mathcal S_a|\asymp r.
\]
Since $\eta\le\beta\le r/10$,
\[
 r-3\beta-\eta\le H_a\le r-3\beta+\eta,\qquad
 \lfloor s\rfloor=\lfloor a\rfloor\quad(s\in\mathcal S_a).
\]
Every integer is a cell boundary since $r=1/m$. Moreover,
\[
 a'<a\quad\Longrightarrow\quad
 \min\mathcal S_a-\max\mathcal S_{a'}\ge a-a'-r+3\beta\ge3\beta .
\]
Independently for each cell and coordinate, choose a uniform
start with probability
\[
 p_{\tau,a}=\frac{e^{a/2}Y_\tau(a) H_a}{D_*\int P},
 \qquad D_*=B^{-1}\max(1,2/c_*).
\]
Since $Y_\tau(a)\le2w(a)$ and $\int P\ge c_* n$,
\[
 0\le p_{\tau,a}\le\frac{H_a}{B D_* c_*}\le1 .
\]
The cell is empty with probability $1-p_{\tau,a}$. For the resulting test $f$ in
\eqref{finiteB} put $F_\tau(u)=D_*e^{-u/2}\mathbb E f_\tau(u)$.

On the cell let $P_l$ be the value of $P$ on its $l$th mesh interval.
Up to endpoints,
\[
 F_\tau(u)=Y_\tau(a)e^{(a-u)/2}
 \sum_{l\ge0}\frac{\eta P_l}{\int P}
 \one_{[\min\mathcal S_a+l\eta,\ \max\mathcal S_a+(l+1)\eta)}(u).
\]
The coefficients sum to one. For $P_l\ne0$ the interval in
the sum lies in $[a,a+r)$ and contains $[a+3\beta,a+r-3\beta)$,
since $l\eta\le\beta$ and $\eta\le\beta$. Thus the variation
of the piece extended by zero is $O(w(a))$ and its contribution
to \eqref{smooth1} is $O(\beta w(a))$. Also
\[
 \sum_\tau\|F_\tau\|_2^2
 \le 4d r\sum_a w(a)^2
 \le 4d\sum_a\int_{a-r}^a w(u)^2\dd u\le4dU .
\]

The jumps of $Y^*$ between cells are $O((1+|\gamma|)rw(a))$, apart
from the two end jumps of size $O(1)$.
The derivative inside has size
$O(w(a))$.
Summing gives \eqref{smooth2} since
$r\sum_a w(a)\ll R$.
The excluded intervals contribute $O(U+1)$ in $L^1$,
and the variation of $Y$ within a cell is $O((1+|\gamma|)rw(a))$.

This gives \eqref{boundb}. Integration by parts gives \eqref{boundc},
since
\[
 |\widehat F_\tau(t)|\le
 \min\{\|F_\tau\|_1,\operatorname{Var}(F_\tau)/|t|\}
 \ll R\min\{1,(r|t|)^{-1}\}\quad(t\ne0).
\]

For $v=j\log p$ the points $u-v,u$ are separated by at
least $\log2>r$. Their values therefore depend on distinct
independent choices even if $c^j\tau=\tau$. In particular
\[
 p^{-j/2}F_\tau(u-v)F_{c^j\tau}(u)
 =D_*^2 e^{-u}\mathbb E\big[f_\tau(u-v)f_{c^j\tau}(u)\big].
\]
Thus $D_*^2\mathbb E\mathcal B_k(f)=\mathcal P_k(F)$.
Write $D_{\tau,a},S_{\tau,a}$ for the contributions of one cell
and coordinate to $D(f),S(f)$. Independence and nonnegativity give
\begin{align*}
 \frac{D_*^2}{d}\mathbb E[D(f)S(f)]-\mathcal M(F)
 &=\frac{D_*^2}{d}\sum_{\tau,a}
   \operatorname{Cov}(D_{\tau,a},S_{\tau,a})\\
 &\le\frac{D_*^2}{d}\sum_{\tau,a}r^2n^2e^{-a}
 \ll_{M,\beta} r^2\sum_a w(a)^2\le rU .
\end{align*}
The last inequality follows by integrating $w^2$ on the disjoint
intervals $[a-r,a]$.
Writing $s_{\tau,a}$ for the start of an occupied cell,
we have $s_{\tau,a}\ge a$. Consequently, in every outcome,
\[
 \begin{aligned}
 D_*^2\sum_i n_i^2 e^{-s_i}(C\log n_i+\delta T)
 &\ll_{M,\beta}\sum_a w(a)^2(1+a+\delta T),\\
 r\sum_a w(a)^2(1+a+\delta T)
 &\le\int_0^T w(u)^2(1+u+r+\delta T)\dd u\\
 &\le(1+r+\delta T)U+U^2 L_0 .
 \end{aligned}
\]
For the second line integrate on $[a-r,a]$ and for the last
use $u w(u)^2\le Uw(u)$.

Finally $D(f)\ll_{M,r}B e^{-U/2}=1$ by the geometric series over starts,
so $D_*^2 e^{\epsilon T}(1+D(f))\ll_{M,r,\beta}B^{-1}$.
Multiplying \eqref{finiteB} by $D_*^2$ and taking expectations now
proves \eqref{bounda}.
\end{proof}
\subsection{Isolation of an ordinate}\label{part:17}
We estimate the Fourier error of the averages in
Lemma~\ref{aver} with weights $|n_\chi(t)|$. This allows us
to sum over the ordinates of Section~\ref{part:8} before the
signs of their orders are known.

For a vector of transforms $Z$ write
\[
 \|Z\|_{\mathcal N}^2=\sum_t\sum_\chi |n_\chi(t)|\|Z(t)\|_2^2.
\]
\begin{lemma}[Uniform control of the Fourier tails]
For\label{res:saanTail} a family of positive measures $\mu$ with a common bound
$\mu([j,j+1])\le C\log(2+|j|)$ for $j\in\Z$, and fixed $A>0$,
\[
 \sup_\mu\int_\R\min(b,A/|t|)^2\dd\mu(t)\longrightarrow0
 \qquad(b\downarrow0),
\]
where the minimum at zero is $b$. This applies in particular to
the measure defining $\|\cdot\|_{\mathcal N}$.
\end{lemma}
\begin{proof}
The integrals are bounded by a constant times
\[
 C\left(b^2+\sum_{j\ge1}\log(2+j)\min(b,A/j)^2\right).
\]
The summands are dominated by $A^2\log(2+j)/j^2$.
Lemma~\ref{res:saanCount} gives the required interval bound for
$\sum_{t,\chi}|n_\chi(t)|\delta_t$.
\end{proof}

\begin{lemma}[Approximation at the ordinates]
For\label{res:saanApprox} the averages of Lemma~\ref{aver} and each $\xi>0$ one can
choose $r,\beta,\epsilon$ in the order above so that for all
sufficiently large admissible $T$,
\[
 \|\widehat F-\widehat Y\|_{\mathcal N}\le\xi R,\qquad
 \left|\sum_t\big(Q_t(\widehat F(t))-Q_t(\widehat Y(t))\big)\right|
 \ll_{M,\gamma}(\xi+\xi^2)R^2 .
\]
The first estimate remains valid if one adds
$\int\|Z(t)\|_2^2\dd\nu(t)$ to the squared seminorm, with $\nu$
as in Proposition~\ref{res:anAtoms}.
\end{lemma}
\begin{proof}
The cell estimates of Lemma~\ref{aver} and integration by parts give
\begin{align*}
 R^{-1}|\widehat{Y_\tau^*-Y_\tau}(t)|
 &\ll \min\{(1+|\gamma|)r+L_0^{-1},(1+|\gamma|)/|t|\},\\
 R^{-1}|\widehat{F_\tau-Y_\tau^*}(t)|
 &\ll \min\{\beta/r,(r^{-1}+1+|\gamma|)/|t|\}.
\end{align*}
Given $\xi>0$, first take $r$ small, then $\beta$ small depending on
$r$, then $\epsilon$ small so $L_0$ is large. Lemma~\ref{res:saanTail}
applied separately to the two differences gives the first estimate,
also for the enlarged seminorm. Here one first controls the term
with $r$ in the numerator, whose decay constant is independent of $r$.
Since $\|\widehat Y\|_{\mathcal N}\ll_{M,\gamma} R$ by the $L^1$ and
variation bounds, Lemma~\ref{res:anDiag} and Cauchy--Schwarz give
the second estimate.
\end{proof}

\begin{proposition}[Positivity at each ordinate]
Assume\label{res:saanPositive} \eqref{Z} and the short block estimate of Theorem~\ref{block}
for $M$. Then $Q_t(z)\ge0$ for every $t\in\R$ and $z\in\C^G$.
\end{proposition}
\begin{proof}
Suppose $Q_\gamma(z)<0$ and normalize $z$ as above.
By Lemma~\ref{res:saanCount},
$\sum_{t,\chi}|n_\chi(t)|(1+|t|)^{-2}<\infty$.

For $w_T=w\one_{[0,T]}$ we have
\[
 \widehat Y(t)=\widehat w_T(t)\one+\tfrac12\widehat w_T(t-\gamma)z
 +\tfrac12\widehat w_T(t+\gamma)\bar z,
\]
\[
 \widehat w_T(0)=R,\quad |\widehat w_T(t)|\le2/|t|\ (t\ne0)
\]
by integration by parts. Thus $R^{-1}\widehat w_T(t)\to\one_{t=0}$
for fixed $\epsilon$. For $R\ge1$ the three terms above give
\[
 R^{-1}\|\widehat Y(t)\|_2\ll_{M,\gamma}(1+|t|)^{-1},
 \qquad
 R^{-2}|Q_t(\widehat Y(t))|
 \ll_{M,\gamma}\frac{\sum_\chi |n_\chi(t)|}{(1+|t|)^2}.
\]
Dominated convergence and \eqref{psd}--\eqref{constant} give
\[
 \lim_{T\to\infty}R^{-2}\sum_t Q_t(\widehat Y(t))
 =\begin{cases}
 Q_0(\one+z)=Q_0(z),&\gamma=0,\\
 Q_0(\one)+Q_\gamma(z/2)+Q_{-\gamma}(\bar z/2)=Q_\gamma(z)/2,
      &\gamma\ne0.
 \end{cases}
\]
Call this negative number $-4\kappa$. Choose $\xi$ small enough
that the quadratic error in Lemma~\ref{res:saanApprox} is at most
$\kappa R^2$. After fixing $r,\beta$,
we may further decrease $\epsilon$ and then choose $\delta>0$ so that
\[
 2A_{M,r,\beta}\left(\frac1{L_0}+
       \frac{\delta}{2\epsilon L_0^2}\right)<\kappa/2 .
\]
For these fixed parameters $\mathcal E(F)=o(R^2)$.
Indeed on $|t|\le T$ use Plancherel and
$\sum_\tau\|F_\tau\|_2^2\ll_M U$ from the convex combination in the proof.
On $|t|>T$ use \eqref{boundc} to obtain
$O_{M,r}(R^2\log(2+T)/T)$.

Alternatively use the boundary formula \eqref{continuous}.
Use the enlarged seminorm of Lemma~\ref{res:saanApprox}.
The unit interval estimate gives
$\int(1+|t|)^{-2}\dd\nu(t)<\infty$.
For fixed $\epsilon$,
$R^{-1}\widehat Y(t)$ tends to zero outside $\{0,\gamma,-\gamma\}$,
which has $\nu$-measure zero.

Dominated convergence gives
$\|\widehat Y\|_{L^2(\nu)}=o(R)$ and hence
$\|\widehat F\|_{L^2(\nu)}\le(\xi+o(1))R$.
This use of $\nu$ is uniform in the choice of $\beta$.
The cutoff
$k$ depends on $\beta$, but its separate contribution
$O_{M,k}(U)$ is $o(R^2)$ once $\epsilon,\beta$ are fixed.
Choose $\xi$ initially so that also $\xi^2<\kappa/4$.

Put $\Sigma(F)=\sum_t Q_t(\widehat F(t))$. By
Proposition~\ref{ex} or Proposition~\ref{res:anAtoms} and
\eqref{bounda}, along the chosen admissible values of $T$,
\[
 \liminf_{T\to\infty}\frac{\Sigma(F)}{R^2}
 \ge -2A_{M,r,\beta}
 \left(\frac1{L_0}+\frac{\delta}{2\epsilon L_0^2}\right)
 -\xi^2>-\kappa .
\]
On the other hand Lemma~\ref{res:saanApprox} and the limit
for $Y$ give
\[
 \limsup_{T\to\infty}\frac{\Sigma(F)}{R^2}
 \le -4\kappa+\kappa=-3\kappa ,
\]
a contradiction.
\end{proof}

Proposition~\ref{res:saanPositive}, Lemma~\ref{res:anDiag}
and Propositions~\ref{res:anOrders}
and~\ref{res:anInd}, together with complete reducibility,
prove \eqref{strong}. Together with \eqref{Z}, this gives
Theorem~\ref{thm:main} by the argument on page~\pageref{par:mainzeros}.

For this deduction
the two arithmetic results of Section~\ref{sec:twoinputs} suffice.
Use \eqref{one} in Section~\ref{zero} to obtain \eqref{Z}, then
\eqref{finiteB} in Lemma~\ref{aver}.
Neither estimate assumes holomorphy for a nonabelian irreducible
representation.

\begin{remark}
For $w(u)=U/(U+u)$ the square of the integral is
$(\int_0^T w(u)\,\dd u)^2=U^2L_0^2$,
whereas the term involving $\log n$ is $O(U^2L_0)$.
A constant weight would lose this separation. Averaging the starts
before applying the explicit formula also removes any dependence of
the Fourier tail estimate on $1/\eta$.
\end{remark}

\subsection{Comparison with the estimate before taking boundary values}\label{part:18}
A second proof takes the boundary limit of Section~\ref{part:15}
only for $Y$. For the average $F$ we choose the line
$\Re s=\half+\delta'$ after fixing $T$ and $U$.

For $1\le U\le T$ put
$R=U\log(1+T/U)$ and
\[
 \mathcal L_\delta(Y)=
 \sum_l\int_\R \Re\frac{h_l'}{h_l}(\half+\delta+it)
                     R_l^*(\widehat Y(t))\dd t .
\]
\begin{lemma}[Boundary value for the modulated test]
For\label{res:saanModulated} the test $Y$ and constant $\kappa$ of the
proof of Proposition~\ref{res:saanPositive}, fix $1\le U\le T$.
With an error bound independent of $U,T$ we have
\[
 \lim_{\delta\downarrow0}\mathcal L_\delta(Y)
 =-4\pi\kappa R^2+O_{M,\gamma}(R+U+1).
\]
We also have
\[
 \sup_{0<\delta\le1/4}\sum_{l,\tau}
 \int_\R\left|\Re\frac{h_l'}{h_l}(\half+\delta+it)\right|
 |\widehat Y_\tau(t)|^2\dd t\ll_{M,\gamma}R^2 .
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{boundarylaw} the atom at each ordinate has
coefficient $\pi$ times its multiplicity in the corresponding
logarithmic derivative.
At the distinct target frequencies the errors in the transforms
are $O_\gamma(1)$, hence the quadratic errors are $O_{M,\gamma}(R+1)$.
On a fixed compact interval the other atoms are finite in number and
at positive distance from the target frequencies.

On the complement
of a sufficiently large such interval the transforms are
$O_\gamma(1/|t|)$ by integration by parts in the three modulated
terms.
Thus the remaining atoms contribute $O_{M,\gamma}(1)$.
The continuous parts have bounded densities on the compact interval
and contribute $O_{M,\gamma}(U)$ there by Plancherel.

Their tails are
bounded by the unit interval estimate.
For the second bound use $|\widehat Y_\tau|\le2R$ on the compact
interval and the same tail estimate uniformly in $\delta$.
Here $R\ge\log2$.
\end{proof}

For each fixed $T,U$ one may therefore take $\delta$ sufficiently
small for the strict negative leading term to persist whenever
$R^2$ dominates $R+U+1$. No uniform choice of $\delta$ as $T$
increases is required.

\paragraph{Contradiction on a line to the right of the zeros.}
We complete this version of the argument directly on the
line $\Re s=\half+\delta'$. Here $\delta$ still denotes the
error parameter of \eqref{bounda}. Set
\[
 \dd\mu_{\delta'}(t)=
 \sum_l\left|\Re\frac{h_l'}{h_l}(\half+\delta'+it)\right|\dd t,
 \qquad 0<\delta'\le1/4 .
\]

By Lemma~\ref{boundarylaw} these measures satisfy the common
interval bound in Lemma~\ref{res:saanTail}. Apply that lemma first to
$R^{-1}(\widehat Y^*-\widehat Y)$ and then to
$R^{-1}(\widehat F-\widehat Y^*)$ with the bounds of
Section~\ref{sec:average}. Given $\xi>0$, take $r$ small,
then $\beta$ small, then $\epsilon$ small.

For all sufficiently
large admissible $T$ this gives simultaneously for all $\delta'$
\[
 \|\widehat F-\widehat Y\|_{L^2(\mu_{\delta'})}\le\xi R,
 \qquad
 |\mathcal L_{\delta'}(F)-\mathcal L_{\delta'}(Y)|
 \ll_{M,\gamma}(\xi+\xi^2)R^2.
\]
The second bound follows by expanding the fixed forms $R_l^*$
and using Cauchy--Schwarz with Lemma~\ref{res:saanModulated}.
Choose $\xi$ to make this error at most $\pi\kappa R^2$.
As before decrease $\epsilon$ and then choose $\delta$ to
make the right side of \eqref{bounda} at most $\kappa R^2/2$
for all sufficiently large admissible $T$.

Fix such a $T$ and its test $F$. Lemma~\ref{res:saanModulated} gives
$\delta_0(T,U)>0$ such that
$\mathcal L_{\delta'}(Y)\le-3\pi\kappa R^2$ for
$0<\delta'\le\delta_0(T,U)$. Take
\begin{equation}\label{eq:finitedisplacement}
 \delta'=\min\left(\delta_0(T,U),\frac14,
       \frac1{T(1+\mathcal M(F))}\right).
\end{equation}
Since $F\ge0$ has support in $[0,T]$, the two exponential
factors in $\mathcal M_{\delta'}$ give
\[
 \mathcal M_{\delta'}(F)\ge e^{-\delta'T}\mathcal M(F)
 \ge\mathcal M(F)-1 .
\]
Also $\mathcal P_{0,\delta'}(F)\le\mathcal P_k(F)+O_{M,k}(U)$
by positivity for $p>k$ and Cauchy--Schwarz for $p\le k$.
The pole integral in Lemma~\ref{res:anDisplaced} is $O_M(U)$ by Plancherel,
since $1-\sigma\ge1/4$. Consequently
\[
 \mathcal P_k(F)-\mathcal M(F)
 \ge-\frac{\mathcal L_{\delta'}(F)}{2\pi}-1-O_{M,k}(U)
 \ge\kappa R^2-1-O_{M,k}(U).
\]
This contradicts \eqref{bounda} since $U=o(R^2)$ at fixed
$\epsilon$. In this order of argument the displacement
\eqref{eq:finitedisplacement} is chosen after averaging the
short blocks.

Only the target $Y$ requires a boundary limit.
\part{Short blocks and height estimates}\label{pt:blocks}
\section{The arithmetic comparison behind the short blocks}\label{arithmetic}\label{part:19}
We prove Theorem~\ref{block} of Section~\ref{sec:blocks} by comparing two height estimates
for the same family of tests. The terms proportional to
$\log q$ cancel and leave $D(f)S(f)/d$ in \eqref{finiteB}.
We keep the whole family until this cancellation, since the
upper bound for a sum need not hold with the same precision
for a subfamily.

\subsection{The two scales}\label{part:20}
The interval of length $T=\log x$ carries the tests in
Section~\ref{sec:blocks}. We choose a finer mesh for the
complementary interval in Section~\ref{part:24} and a larger
parameter $\mathcal T$ for the scalar construction in
Section~\ref{sec:scalar}. Put
\[
 b=\tfrac12\min(\beta,1/100),\quad
 K=\lceil x^{h_0}\log x\rceil,\quad \eta=T/K,\quad
 l=\lceil b/\eta\rceil,\qquad q=\lceil\exp(x^2)\rceil .
\]
Here $h_0>0$ is fixed before taking $x$ large. We first impose
the upper bounds on the mesh in Sections~\ref{sec:upper}
and \ref{sec:scalar}, then choose $h_0$ sufficiently large.
The resulting polynomial bound on $\eta^{-1}$ enters the choice
of the larger scale $\mathcal T$. Thus
$x^{-h_0-1}\le\eta\le x^{-h_0}$, $(l+1)\eta\le\beta$ eventually and
$x^2\le\log q\le2x^2$. This $q$ is an integer modulus and need not be prime.

For an array $g:\Z\to\{0,\ldots,n\}$ supported in $[0,l)$ define
\[
 W(g)=\sum_{j=0}^{l-1}g(j)(e^{(j+1)\eta}-e^{j\eta}),\qquad
 g^\vee(u)=g(l-1-j)\quad(j\eta\le u<(j+1)\eta,\ 0\le j<l)
\]
and extend by zero. For an array with several coordinates sum $W$ over
the coordinates. The layer of index $m\ge0$ in the height construction
at scale $H$ has value $\one_{m<g(j)}$ for
$He^{j\eta}<\mu\le He^{(j+1)\eta}$ and zero outside these intervals. Its total mass over $m,\mu$ is $H W(g)$.
For $s\in\eta\N$ with $s+\beta\le T$, put $H_s=h x e^{-s-l\eta}$.

\begin{lemma}[Mass under reversal]
For\label{res:saanReverse} $g,s$ as above, $h\le H_s\le hx$ and
\begin{equation}\label{mass}
 \frac{H_s W(g)}{hx}
 =\int_\R g^\vee(u-s)e^{-u}\dd u .
\end{equation}
\end{lemma}
\begin{proof}
Since $l\eta\le\beta$, we have $0\le s+l\eta\le T$.
In the $j$th original cell, reversal gives the integral
$e^{-s-l\eta}(e^{(j+1)\eta}-e^{j\eta})$. Equivalently the layers at
$H_s$ are precisely the layers at $h$ with array at index $k$ equal
to the reversed test at mesh index $K-1-s/\eta-k$, interpreted as zero
outside its support.
\end{proof}
Losing one mesh interval in
\eqref{mass} would leave an error multiplied by $\log q$.

\subsection{Three height estimates}\label{part:21}
Before averaging in Section~\ref{part:22} we need an upper
bound for each family, a bound for their sum and a lower bound
in terms of prime powers.

For a list $\mathcal L$ of arrays and scales, the notation
$\mathcal H(\mathcal L)\le D_0$ means that every admissible
realization admits an approximation of height at most $D_0$
with the specified radius and accuracy.

For jointly uniform random variables $X_\nu$ form the sum of
$Y_{\nu,\tau}(X_\nu)$ over all $\nu,\tau$ by the operation
$\boxplus$ of Section~\ref{sec:geometry}, using the given order
within each box.
The admissibility conditions are stated in
Section~\ref{sec:primes}.

The assertion requires a centered
finite word filtration $y$ within $\varepsilon_*\sqrt{\#\mathcal L}$
of this sum, with steps full at $-R_*$ and zero above $R_*$, and
\[
 \operatorname{ht}(y)=-\int_\R\deg(y_a)\dd a\le D_0 .
\]
No existence of a minimizing object is needed. Throughout the
height estimates a rational approximant means a finite
filtration by word submodules over the base field, with
real weights. Thus each such approximant uses finitely
many coordinates. Centering translates its weights by their
negative mean and leaves its height unchanged.

We specialize three estimates to the present finite lists.
Sections~\ref{sec:upper}--\ref{sec:transfer} give the upper bound,
and Section~\ref{sec:combine} treats sums.
The lower bound follows from Section~\ref{sec:lower}
and Sections~\ref{sec:twosets}--\ref{split:exchange}.

\begin{enumerate}
\item \emph{Upper bound for one family}
(Sections~\ref{sec:upper}--\ref{sec:transfer}).
For each integer $x^\epsilon\le n\le x^{9/10}$ there are $K_n\ge1$
main arrays $g_t$ and $J_n\le C_0 K_n$ pairs of auxiliary arrays
$g'_{t,0},g'_{t,1}$, all with entries in $\{0,\ldots,n\}$, supported in the
first $l$ cells, such that
\begin{equation}\label{profile}
 K_n+J_n\le x^{a'},\qquad
 \frac{\eta}{K_n}\sum_{t,j}g_t(j)\ge c_0 n .
\end{equation}
At a chosen coordinate $\tau$, each main array is put in that coordinate
alone. Each auxiliary pair gives one vector array with value $g'_{t,1}$
at $\tau$ and $g'_{t,0}$ at every other coordinate. Write $\mathcal L_i$
for this list at $\tau_i,n_i,H_{s_i}$, and $W_i$ for the sum of its
weights $W$. Its bound at range $x^{a'}$ and accuracy $x^{-A-2}$ is
\begin{equation}\label{upperH}
 D_i=H_{s_i}W_i\log q+
 K_{n_i}H_{s_i} n_i^2(C_0\log n_i+\tfrac12\delta T).
\end{equation}
The constants $C_0,c_0>0$ are fixed before $\epsilon,\delta$.
The arrays are chosen before specifying the coordinate and the scale.
\item \emph{Combination} (Section~\ref{sec:combine}).
Fix $\lambda\ge100$ large enough for
Proposition~\ref{res:gridshift} and Lemma~\ref{res:invfix}
over $M$. For the repetitions $r_i$ used below, use jointly
independent inputs for all arrays in all copies.
The concatenation has bound
\begin{equation}\label{addH}
 D_0=\sum_i r_iD_i+\lambda\mathcal T^3
\end{equation}
at range $2\lambda(\sum_i r_i)x^{a'}+1$ and accuracy
$4\lambda(x^{-A-2}+\mathcal T^{-1})$, with $\lambda\le T$.
This particular estimate for repeated lists is the only combination
property needed.
\item \emph{Lower bound} (Section~\ref{sec:lower}).
Let $\mathcal H(\mathcal L)\le D_0$ at range $x^{a''}$ and
accuracy $x^{-A}$. For each array on the first $l$ cells with
integral entries in $[0,n_\nu]$, $n_\nu\le x$, take
$s_\nu\in\eta\N$, $s_\nu+\beta\le T$, and the scale $H_{s_\nu}$
of Lemma~\ref{res:saanReverse}. Reverse the array and translate
it by $s_\nu$ to obtain $f_\nu$.
Partition the arrays into $I\ge1$ nonempty classes with sums $F_j$. Within a class the
starts must differ by more than $\beta$ whenever the two arrays have
a common active coordinate. Each class has at most $x$ members.
Then
\begin{align}
 \sum_j\mathcal B_k(F_j)
 &\le \frac{D_0}{hx}-(\log q)\sum_j D(F_j)
   +\sum_j\left(\frac{D(F_j)S(F_j)}d+T^2 D(F_j)\right)\notag\\
 &\quad+C_2\sum_\nu n_\nu^2 e^{-s_\nu}+I x^{-1/2}.\label{lowerH}
\end{align}
Here the list length and $I$ are bounded by $x^{a''}$.
The constants $k,C_2,A$ may be fixed in terms of the field and
$\beta$ before $a''$ is specified.
\end{enumerate}

\paragraph{A common choice of powers.}\label{par:commonpowers}
We detail the simultaneous choice because $\mathcal T$ is also
used for a local parameter in Section~\ref{sec:linknet}.
Denote that local parameter in this paragraph by $T_{\rm loc}$,
and keep $\mathcal T$ for the parameter in \eqref{addH}.

\begin{enumerate}
\item Choose $Q,k,A$ as in Section~\ref{sec:lower}, with
$A\ge16$. Fix the constants $c_0,C_0$ in \eqref{profile}
and \eqref{upperH} before $\epsilon,\delta$. Given these
last two parameters, put $A_1=A+2$ and use scalar accuracy
$x^{-3A_1-14}$. Fix the exponent of the adjacent transfer
in Section~\ref{sec:grow} before choosing $h_0$. That
exponent, denoted there by $c$, depends on
Section~\ref{sec:adjfinish} and is independent of the later
power in $\mathcal T=x^c$. Thus the restrictions on $\eta$
in Sections~\ref{sec:upper} and~\ref{sec:scalar} are upper
bounds by fixed negative powers of $x$. Impose all of them
in choosing $h_0$.

The polynomial counts and radius bounds of the scalar construction
can now be used to fix $S$ in Section~\ref{sec:transfer}.
For $S=x^{c_0'}$, $c_0'\ge0$, and $1\le L_2\le x^{a_Q}$
as in Section~\ref{sec:upper}, take
\[
 a'=3c_0'+|a_Q|+2A_1+25 .
\]
Indeed $r+1\le51x$, $D\le2^{11}x^{2A_1+7}$, whence
\[
 \max\{L_2(r+1)D, S^3\sqrt{L_2}\}\le x^{a'} .
\]
This gives one exponent for both the count in \eqref{profile}
and the radius in \eqref{upperH}.
Use $a''=3|a'|+h_0+8$. For the two logarithmic terms it suffices to use
$O(x^3)$ for $n\log Y_{\rm sc}$ and $\log(H'\mathcal T)$
in the scalar construction. For any fixed powers in
$Y_{\rm sc},H',\mathcal T$ these bounds follow from
$n\le x^{9/10}$ by raising the threshold on $x$ alone.

\item Choose $a$ as in Section~\ref{sec:lower}. Write
$C_{\rm r}$ for a common rectangle exponent in
Section~\ref{sec:layers}, enlarged to cover $C_1$ in
Lemma~\ref{res:smcomplement}. For $T_c=x^{10(a+30)}$ take
\[
 C>\max\{20(a+10),\,2a+13+10(a+30)C_{\rm r}\},
 \qquad x^C\le q_0\le2x^C.
\]
This gives $x^{2a+12}T_c^{C_1}\le x^C/8$ eventually.
In particular $Z_*=q_0^{10d}x^{4(a+30)}$ is bounded by a
fixed power of $x$ uniformly in the choice of this prime. Fix the precision
exponent $c_{\rm loc}$ of Section~\ref{sec:linknet} for the
applications of Sections~\ref{sec:chains}--\ref{split:exchange}.
Then
\[
 T_{\rm loc}=Z_*^{c_{\rm loc}+2},\qquad
 \log(2+\Theta_{\rm loc})\ll_M T_{\rm loc}^{5},
\]
where $\Theta_{\rm loc}$ is the total weighted length of the
local changes of origin. Use the increased precision of
Lemma~\ref{res:srayround} from the outset. Put
\[
 U_{\rm loc}=T_{\rm loc}^{4c_{\rm loc}+50},\qquad
 U=\max\{T_c,U_{\rm loc}\}.
\]
Both are bounded by fixed powers of $x$ independent of $h$.
The logarithms involving $h$ in Section~\ref{part:207}
are $O(\log x)$ for any fixed power in $h$. Thus the lower
bounds there on $h$ have exponents already determined.

\item Take $c$ in $\mathcal T=x^c$ sufficiently large.
Require
\[
 \begin{aligned}
 c&>\max\{20(h_0+1),\,1000(\lceil100c'_0\rceil+2)\},\\
 \mathcal T&\ge\max\{\exp(1) Z_*,x^{a''},x^{A+2},\lambda^{10},U\}.
 \end{aligned}
\]
Then $\mathcal T^{-1/20}=o(\eta)$ and
$\mathcal T^{-1}<S^{-40}$. Enlarge $c$ to meet the
other lower bounds on $\mathcal T$ in the scalar construction
and \eqref{addH} and to make $\mathcal T^{-c}$ smaller than
the fixed negative powers of $T_{\rm loc}$ required in
\eqref{eq:flatdist}.

Having fixed $c$, take $c'$ in Section~\ref{sec:primes}
large enough that
\[
 \begin{aligned}
 c'&\ge 8(c+3)+4C_{\rm r}(c+3)+40,\\
 h&=\mathcal T^{5c+c'+4},\qquad
 hx/q_0^3\ge U^{C_{\rm r}},\\
 \zeta&=\mathcal T^{-(c+c')}
 \le\min\{U^{-C_{\rm r}},(\mathcal T^{c+3})^{-C_{\rm r}}\}.
 \end{aligned}
\]
The first inequality is the one used for the sums of
rectangles in Section~\ref{sec:layers}. In particular
$h/\mathcal T\ge(\mathcal T^{c+3})^{C_{\rm r}}$.
For Section~\ref{sec:saveprime} put $c_{\rm f}=40b_{\rm f}$,
where $b_{\rm f}$ is fixed by the scalar construction.
The finer rectangle parameter there is
$(\mathcal T^{40})^{b_{\rm f}+3}=\mathcal T^{c_{\rm f}+120}$.
Increase $c'$ so that
\[
 c'\ge 1+\max\{(c_{\rm f}+120)C_{\rm r},\,4c_{\rm f}+481\}.
\]
Then $H'\ge h/\exp(1)\ge\mathcal T^{c'-1}$ and
$\zeta\le\mathcal T^{-(c_{\rm f}+120)C_{\rm r}}$.
We may further increase $c'$ to meet the remaining lower bounds
on $h/\exp(1)$ and upper bounds on $\zeta$.

For the scalar estimates one may use
$Y=(1+\zeta)Y_0$ as an upper endpoint, and $Y_{\rm sc}=2Y_0$
as a coarser bound for logarithms and for side conditions.

\item Finally the exponent $D$ of $V$ in Section~\ref{sec:primes}
can be increased. For fixed $\mathcal T,h,\zeta$ as functions
of $x$, Lemma~\ref{thinprimes} gives
\[
 Y_0\ge V,\qquad \Lambda\gg_M V\zeta^{d+1}.
\]
Thus both dominate every fixed power requested above of
$hx\mathcal T$, including the powers for comparison of
approximants. More explicitly, for $W=(5c+c'+6)(c+c')$
the common height and radius bound of Section~\ref{part:168}
is $G_0=\mathcal T^W$. For each required power
$G_0^r\mathcal T^s$ of these parameters, impose
\[
 D\ge (c+c')(d+1)+1+Wr+s .
\]
This gives $G_0^r\mathcal T^s=o(\min(Y_0,\Lambda))$,
including $\mathcal T^{40}$ and $G_0^{3000}$, while
$\log(2Y_0)=O(\log x)$.
For instance for fixed $B_1$ and $m\le\lceil x\log^2 x\rceil$,
\[
 \log\big((2Y_0)^m(hx\mathcal T)^{B_1}\big)
 =O_{B_1}(x\log^3 x)=o(x^2).
\]
Consequently the side conditions survive this last increase,
also for $q'$ in \eqref{rprime}. Smaller dyadic sides in the
scalar argument use \eqref{eq:cellsmall} with a separate large
side for the residue realization.
\end{enumerate}
In particular, although the local and global precisions differ,
the auxiliary primes and their normalized weights are the same.

The scale construction of Section~\ref{sec:primes} gives
arbitrarily large $x$ with admissible realizations simultaneously
for $h\le H\le hx$, $\mathcal T$ at least an arbitrarily prescribed
fixed power of $x$ and $h\ge\mathcal T^3$. The required power is fixed
after the polynomial size bounds below. In particular
\[
 4\lambda(x^{-A-2}+\mathcal T^{-1})\le x^{-A},
 \qquad \lambda\mathcal T^3/(hx)\le T/x.
\]
Increasing the allowed range or error preserves the approximation.

For the prime estimate in the lower bound we first use
\eqref{one} and Proposition~\ref{res:kerzero} to obtain \eqref{Z}.
Lemma~\ref{res:anData} then gives \eqref{data}. The following
consequence supplies the hypothesis of Lemma~\ref{mixed}.
\begin{lemma}[Prime powers in a Frobenius class]
Assume\label{weak} \eqref{data} with the entire functions of
Lemma~\ref{res:anData}, including its growth, nonvanishing and
lower bounds.
For fixed $k$ and uniformly for $(c,y)\in G\times[1,\infty)$,
\[
 A_c(y):=\sum_{\substack{p>k,\ j\ge1\\p^j\le y}}
  (\log p)\sum_{b^j=c}a_b(p)=y/d+O_{M,k}(y^{9/10}).
\]
\end{lemma}
\begin{proof}
Let $B_c$ denote the series in \eqref{data} with prime bases
$p\le k$ omitted. The sum of the omitted terms is holomorphic
for $\Re s>0$. Thus \eqref{data} continues $B_c(s)-1/(d(s-1))$
holomorphically to $\Re s>\half$. We claim
\[
 B_c(s)-\frac1{d(s-1)}\ll_{M,k}\log(2+|s|)
 \qquad(\Re s\ge3/5).
\]
To see this for a logarithmic derivative, take the analytic logarithm of
$h_l(s)/h_l(2+it)$ in the disc of center $2+it$ and radius $1.49$,
with value zero at the center.

The growth bound on $\Re s\ge0$ and the lower bound at $2+it$
give an upper bound $O_M(\log(2+|t|))$ for its real part.
The Borel--Carath\'eodory estimate in the proof of
Lemma~\ref{boundarylaw} with $R=1.49$
and Cauchy's inequality on discs of radius $0.04$
bound the derivative on the concentric disc of radius $1.4$.
Absolute convergence handles $\Re s\ge2$. The omitted bases
contribute at most $\sum_{p\le k}(\log p)/(p^{3/5}-1)$.
On the horizontal segments at heights $\pm R$, $R\ge2$,
the integral below is $O_{M,k}(y^3\log R/R^2)$ for fixed $y\ge1$.
For $\Re s>0$,
$\int_0^1(1-t)t^{s-1}\dd t=1/(s(s+1))$.
The transform is integrable on $\Re s=2$. Mellin inversion
\cite[(1.14.35)]{royetal} and a shift to $\Re s=3/5$ give
\[
 \int_1^y A_c(v)\dd v
 =\frac1{2\pi i}\int_{(2)} B_c(s)\frac{y^{s+1}}{s(s+1)}\dd s
 =\frac{y^2}{2d}+O_{M,k}(y^{8/5}).
\]

Set $H=y^{17/20}$. Each integer up to $y+H$ contributes at most
$\log(2y)$, so
\[
 \begin{aligned}
 A_c(y)&=\frac1H\int_y^{y+H}A_c(v)\dd v+O((H+1)\log(2y))\\
 &=\frac yd+O_{M,k}\left(H\log(2y)+\frac{y^{8/5}}H\right)
 =\frac yd+O_{M,k}(y^{9/10}).
 \end{aligned}
\]
\end{proof}

\subsection{Pairwise independence with polynomially many classes}\label{part:22}
The form $\mathcal B_k$ of Section~\ref{sec:blocks} is quadratic.
Its expectation therefore depends only on the individual and
pairwise distributions of the class assignments. We construct
such assignments with polynomially many classes.

\begin{proof}[Proof of Theorem~\ref{block} from the height estimates]
For all admissible $n$ use the same field. Put
\[
 P=2^{\lceil\log_2(2x^{|a'|+1})\rceil},\qquad
 \mathbb F=\mathbb F_P,\qquad Q_n=\lfloor P/K_n\rfloor .
\]
For each admissible $n$, $K_nQ_n\le P$ gives an injection
\[
 y_n:\{1,\ldots,K_n\}\times\{1,\ldots,Q_n\}\longrightarrow\mathbb F .
\]
At $y_n(t,r)$ put $V_n(y_n(t,r),u)=g_t^\vee(u)$, with zero at unused
field elements. Define, independently of $\tau,b'$,
\[
 P_{\tau,b',n}(u)=P^{-1}\sum_{y\in\mathbb F}V_n(y,u).
\]

Take zero for other $n$. For admissible $n$ each $g_t^\vee$
occurs $Q_n$ times. In particular
\[
 P_{\tau,b',n}=\frac{Q_n}{P}\sum_{t=1}^{K_n}g_t^\vee,\quad
 0\le P_{\tau,b',n}\le\frac{Q_n K_n}{P}n\le n,\quad
 \int P_{\tau,b',n}=\frac{Q_n\eta}{P}\sum_{t,j}g_t(j).
\]
The last occupied cell ends at or before $l\eta\le\beta$.
By \eqref{profile},
\[
 \frac{K_nQ_n}{P}\ge1-\frac{K_n}{P}\ge1-\frac1{2x},
 \qquad \int P_{\tau,b',n}\ge c_0n\frac{K_nQ_n}{P}\ge c_0n/2.
\]
All functions are now fixed before the list is given.

Let $m$ be the length of the list. For $m=0$ the inequality
\eqref{finiteB} is immediate. Otherwise, for large $x$,
separation in each coordinate gives $1\le m\le d(T/\beta+1)<P$.
Choose distinct $e_i\in\mathbb F$.
Use $r_i=PQ_{n_i}$ copies of family $i$, indexed by
$(a,r)\in\mathbb F\times\{1,\ldots,Q_{n_i}\}$.
Place its main array $t$ in class
\[
 (a,y_{n_i}(t,r)-ae_i)\in\mathbb F^2.
\]
Give every auxiliary array its own class. For fixed $i,a,b'$,
membership in the main class $(a,b')$ is equivalent to
\[
 y_{n_i}(t,r)=ae_i+b'.
\]
The injection determines both $t$ and the copy index $r$ when
a solution exists. Thus two distinct arrays in one class with
a common active coordinate come from distinct $i,j$ with
$\tau_i=\tau_j$, and $|s_i-s_j|>\beta$.

The resulting sum is
\[
 F_{a,b'}(u)=\sum_i \mathbf e_{\tau_i}V_{n_i}(ae_i+b',u-s_i)
\]
with $\mathbf e_\tau$ the coordinate vector. The number of
auxiliary classes is $\sum_i r_iJ_{n_i}$, since each pair
gives one vector array. By \eqref{profile},
\[
 r_iK_{n_i}\le P^2,\qquad
 \sum_i r_i(K_{n_i}+J_{n_i})\le m(1+C_0)P^2,\qquad
 I\le P^2(1+mC_0).
\]
Each main class has at most $m\le x$ entries. Since
$P<4x^{|a'|+1}$, $m\ll_{M,\beta}T$ and
$a''=3|a'|+h_0+8$, both counts are $\le x^{a''}$.
The radius in \eqref{addH} is bounded by
\[
 2\lambda\Big(\sum_i r_i\Big)x^{a'}+1
 \le 2T mP^2x^{a'}+1\le x^{a''}.
\]
We shall apply the lower bound to the nonempty classes. At least one
exists since $r_iK_{n_i}>0$. We can include all empty classes
afterwards since $F_j=0$ for these classes and increasing $I$
only enlarges the error $I/\sqrt x$.
All entries are bounded by $n_i\le x^{9/10}\le x$. Put
\[
 m_*=\sum_i r_i,\qquad N_*=\sum_i r_i(K_{n_i}+J_{n_i}).
\]
The preceding estimates give
\[
 \max\{m_*x^{a'},N_*\}\le x^{a''}\le\mathcal T,\qquad
 \lambda^{10}\le\mathcal T,\qquad \lambda\le T .
\]
The class assignment only groups the arrays. Their inputs
remain jointly independent. Thus Proposition~\ref{res:combination}
applies with $m_*$ lists, $N_*$ arrays, $R=x^{a'}$ and
$\varepsilon=x^{-A-2}$. In the notation of \eqref{combined},
each copy of list $i$ has absolute error at most
$x^{-A-2}\sqrt{K_{n_i}+J_{n_i}}$. As $\mathcal T\ge x^{A+2}$,
the combined distance is at most
\[
 4\lambda(x^{-A-2}+\mathcal T^{-1})\sqrt{N_*}
 \le 8T x^{-A-2}\sqrt{N_*}\le x^{-A}\sqrt{N_*}.
\]
This is the accuracy in \eqref{lowerH}, since the list length
is $N_*$ before and after partition into classes.

Sum \eqref{mass} of Lemma~\ref{res:saanReverse} over every
coordinate of every copy, including
the auxiliary arrays. Since each array occurs in exactly one class,
\[
 \sum_{j=1}^I D(F_j)=\frac1{hx}\sum_i r_i H_{s_i}W_i .
\]
Thus the terms in $\log q$ cancel on substituting \eqref{upperH}
and \eqref{addH} into \eqref{lowerH} of Proposition~\ref{res:saanLower}.
Let $\mathcal A$ index the auxiliary classes and let $\mathbb E$
denote the uniform average over $(a,b')\in\mathbb F^2$. Write
\[
 U(G)=D(G)\big(S(G)/d+T^2\big),\qquad
 E_0=\frac{D_0-(\log q)\sum_i r_i H_{s_i}W_i}{hxP^2}.
\]
Omitting the nonnegative auxiliary terms on the left and dividing
by $P^2$ gives
\[
\begin{aligned}
 \mathbb E\mathcal B_k(F_{a,b'})
 &\le \mathbb E U(F_{a,b'})+P^{-2}\sum_{j\in\mathcal A}U(F_j)+E_0\\
 &\quad+\frac{|C_2|}{P^2}\sum_i r_i(K_{n_i}+J_{n_i})n_i^2e^{-s_i}
       +\frac I{P^2\sqrt x}.
\end{aligned}
\]
Since $r_i=P Q_{n_i}$ and $h\ge\mathcal T^3$,
\[
 E_0=\frac{\lambda\mathcal T^3}{hxP^2}
    +\sum_i\frac{K_{n_i}Q_{n_i}}P\frac{H_{s_i}}{hx}
          n_i^2(C_0\log n_i+\tfrac12\delta T),
 \qquad \frac{\lambda\mathcal T^3}{hxP^2}\le\frac T{xP^2}.
\]
The sum in $E_0$ satisfies
\[
 \sum_i \frac{K_{n_i}Q_{n_i}}P e^{-s_i-l\eta} n_i^2
     (C_0\log n_i+\tfrac12\delta T)
 \le\sum_i e^{-s_i}n_i^2(C_0\log n_i+\tfrac12\delta T).
\]
The remaining quadratic error satisfies
\[
 \frac{|C_2|}{P^2}\sum_i r_i(K_{n_i}+J_{n_i})n_i^2e^{-s_i}
 \le |C_2|(1+C_0)\sum_i n_i^2 e^{-s_i},
\]
since $J_{n_i}\le C_0 K_{n_i}$.
A singleton auxiliary class has
$D\le d n_i e^{-s_i}$, $S\le d n_i$, hence its contribution on the
right after summing and dividing is bounded by
\[
 C_0d\sum_i e^{-s_i}(n_i^2+T^2n_i).
\]
Indeed, there are $r_iJ_{n_i}\le C_0P^2$ such classes for index $i$.

For the main classes put $X_i=ae_i+b'$. For $i\ne j$,
\[
 \det\begin{pmatrix}e_i&1\\e_j&1\end{pmatrix}=e_i-e_j\ne0,\qquad
 \Pr(X_i=y,X_j=z)=P^{-2}\quad(y,z\in\mathbb F).
\]
Write $G_i(X_i)$ for the $i$th summand of $F_{a,b'}$.
Each $X_i$ is uniform by translation in $b'$, so that
$\sum_i\mathbb E G_i(X_i)=f$. For linear functionals $L,L'$ on the
span of the possible summands and $i\ne j$,
\[
 \mathbb E\big[L(G_i(X_i))L'(G_j(X_j))\big]
 =L(\mathbb E G_i(X_i))L'(\mathbb E G_j(X_j)).
\]
This applies both to $D,S$ and to the two evaluations in each
integrand of $\mathcal B_k$, since the average is finite.
For every $p$ and $j\ge1$,
\[
 [s_i,s_i+\beta]\cap[s_i+j\log p,s_i+j\log p+\beta]
 =\varnothing
\]
since $\beta<\log 2$. Thus the diagonal terms in $\mathcal B_k$
vanish both before and after averaging each summand. Hence
\[
 \mathbb E\mathcal B_k(F_{a,b'})=\mathcal B_k(f),\quad
 \mathbb E D(F_{a,b'})=D(f),\quad
 \mathbb E[D(F_{a,b'})S(F_{a,b'})]\le D(f)S(f)+\sum_i n_i^2e^{-s_i}.
\]

Indeed, writing $D_i^*,S_i^*$ for $D,S$ of the $i$th summand of
$F_{a,b'}$, the diagonal error satisfies
\[
 \sum_i\operatorname{Cov}(D_i^*,S_i^*)
 \le\sum_i\mathbb E(D_i^* S_i^*)\le\beta^2\sum_i e^{-s_i}n_i^2
\]
by $0\le V_{n_i}\le n_i$ and support in $[0,\beta]$ before translation.
Put $C_3=|C_2|(1+C_0)+C_0d+1/d$. The term left after
subtracting $D(f)S(f)/d$ is at most
\begin{align*}
 &\sum_i n_i^2e^{-s_i}
 \left(C_0\log n_i+\tfrac12\delta T+C_3+
               \frac{C_0dT^2}{n_i}\right)\\
 &\hspace{15mm}{}+T^2D(f)+\frac{T}{xP^2}
                 +\frac{I}{P^2\sqrt x}.
\end{align*}

Take $C=C_0+1$ and $c_*=c_0/2$. For the given
$\epsilon,\delta$ take $T$ so large that
\[
 C_3\le\epsilon T\le\log n_i,\qquad
 C_0d T^2e^{-\epsilon T}\le\tfrac12\delta T,\qquad
 T^2+\frac{T}{x}+\frac{1+C_0d(T/\beta+1)}{\sqrt x}
 \le e^{\epsilon T}.
\]
Since $I/P^2\le1+mC_0$, this proves \eqref{finiteB}
uniformly over the lists.
\end{proof}

\paragraph{Restoring the small prime bases.}\label{par:allbases}
The functions constructed in the proof depend only on $n$.
They also give the following form of the estimate, with
a constant independent of $\epsilon$. Put
\[
 C_k'=\sum_{p\le k}\frac{\log p}{\sqrt p-1},\qquad
 F_\tau(u)=e^{-u/2}f_\tau(u).
\]
Translation in $u$ and permutation of $G$ preserve the joint
$L^2$ norm. Hence by Cauchy--Schwarz and separation within
each coordinate,
\[
 0\le\mathcal B_0(f)-\mathcal B_k(f)
 \le\sum_{p\le k}\sum_{j\ge1}(\log p)p^{-j/2}
                   \sum_\tau\|F_\tau\|_2^2
 \le C_k'\beta\sum_i n_i^2e^{-s_i}.
\]
Use \eqref{finiteB} with $\delta=\epsilon$. For $T$ sufficiently
large, $\log n_i\ge\epsilon T\ge1$, so
\[
 \mathcal B_0(f)\le\frac{D(f)S(f)}d+
 (C+1+\beta C_k')\sum_i n_i^2e^{-s_i}\log n_i
 +e^{\epsilon T}(1+D(f)).
\]
The coefficient of the product of the two masses is unchanged.

\section{The origin of the product of integrals}\label{sec:lower}\label{part:23}
To deduce \eqref{lowerH} from \eqref{discrete}, we add to each
$f$ a translated approximation to $N-f$. Its mixed term with
$f$ produces the factor $S(f)/d$ in the coefficient of $D(f)$.
We use the notation of Section~\ref{arithmetic}, with
$N=\lceil x\rceil$ and $a_0=h x$.

For one class write $f=\sum_\nu f_\nu$, extending every
summand by zero to $\R$. By Section~\ref{part:21}, the starts
in each active coordinate are separated by more than $\beta$
and $l\eta\le\beta$. Thus $0\le f_\tau\le N$.
Since the starts lie in $\eta\N$, every $f_\tau$ is constant
on $[i\eta,(i+1)\eta)$ and vanishes off $[0,T)$.
Put $J=K+2$ throughout this section.

\subsection{The complementary interval}\label{part:24}
We place the complement on $[L_1,2L_1]$, with $L_1>T$.
The separation from $[0,T]$ lets us apply Lemma~\ref{weak}
to the mixed term in Section~\ref{part:26}.

Let $L_1=\log q_0>T$ where $q_0$ is an auxiliary prime of polynomial
size in $x$ splitting completely in $M$.
For any fixed $k$ and $X=x^C$ with $C>1$, Lemma~\ref{weak} gives
\[
 A_1(2X)-A_1(X)=X/d+O_{M,k}(X^{9/10}).
\]
For $j\ge2$, the total contribution is bounded by
\[
 \sum_{p\le\sqrt{2X}}(\log p)
 \left\lfloor\frac{\log(2X)}{\log p}\right\rfloor
 \le\sqrt{2X}\log(2X)=o(X).
\]
Thus some unramified $q_0\in(X,2X]$ has identity Frobenius
and hence splits completely.
In this section $q_0$ is distinct from the large original modulus $q$.
Refine the mesh to $\eta'=\eta/m_0$ with $m_0$ integral.
For $v=j\eta'$ put, on $[v,v+\eta')$,
\begin{equation}\label{complement}
 P_\tau=N-\max\{f_\tau(v-L_1),f_\tau(v+\eta'-L_1)\}
 \quad\text{if }[v,v+\eta']\subset[L_1,2L_1],
\end{equation}
and $P_\tau=0$ on the other cells.
\begin{lemma}[Mass of the discretized complement]
For\label{res:anMass} $P$ defined by \eqref{complement} and $J=K+2$,
\begin{equation}\label{masscomp}
 S(P)\ge d N L_1-S(f)-dN\eta'(J+4).
\end{equation}
\end{lemma}
\begin{proof}
The number of jumps per coordinate of $f$ is at most $J=K+2$,
independently of the refinement.

On any cell retained in \eqref{complement}, set $w=v-L_1$.
Since all jumps lie in $\eta\Z$ and $\eta'\le\eta$, at most one
jump lies in $(w,w+\eta']$. By right continuity,
\[
 \sup_{w\le t\le w+\eta'} f_\tau(t)
 =\max\{f_\tau(w),f_\tau(w+\eta')\}.
\]
Consequently, for $0\le t<L_1$,
\[
 0\le N-f_\tau(t)-P_\tau(t+L_1)\le N .
\]
Only the two partial end cells and at most $J$ cells meeting
a jump in $(w,w+\eta']$ can contribute. Since $T<L_1$,
\[
 0\le dNL_1-S(f)-S(P)\le dN\eta'(J+2),
\]
which implies \eqref{masscomp}.
\end{proof}

\begin{lemma}[Mixed terms from separated intervals]
Let\label{mixed} $P$ be as above. If
\[
 \max_{c\in G}|A_c(y)-y/d|\le C_{\rm pr}y^{9/10}\qquad(y\ge1),
\]
then
\[
 \mathcal B_k(f+P)\ge \mathcal B_k(f)+D(f)S(P)/d
    -2C_{\rm pr} d^2N^2(J+1)L_1e^{-(L_1-T)/10}.
\]
The left side uses the interval $[0,2L_1]$ and the cutoff $p^j\le q_0^2$.
\end{lemma}
\begin{proof}
Write $\mathcal B_k(g,h)$ for the form on $[0,2L_1]$ with
$g$ at the earlier point and $h$ at the later point. For
$g=h=f$ the integrand vanishes if $u\ge T$ or $p^j>e^T$,
so extending both cutoffs preserves $\mathcal B_k(f)$.
By support and positivity,
\[
 \mathcal B_k(P,f)=0,\quad \mathcal B_k(P,P)\ge0,\quad
 \mathcal B_k(f+P)\ge\mathcal B_k(f)+\mathcal B_k(f,P).
\]
Group the prime powers by $c=\phi^j$. By the definition of
$A_c$ in Lemma~\ref{weak},
\[
 \mathcal B_k(f,P)=\sum_{c,\tau}\int_{L_1}^{2L_1}
 P_{c\tau}(u)e^{-u}
 \left(\int_{[1,e^{2L_1}]} f_\tau(u-\log y)\dd A_c(y)\right)\dd u .
\]
For $L_1\le u\le2L_1$,
\[
 \left|\int_{[1,e^{2L_1}]} f_\tau(u-\log y)\dd A_c(y)
 -\frac{e^u}{d}\int_0^T f_\tau(v)e^{-v}\dd v\right|
 \le2C_{\rm pr}N(J+1)e^{9u/10}.
\]
Indeed a constant interval $[s,t)\subset[0,T)$ contributes
the difference $A_c(e^{u-s})-A_c(e^{u-t})$ times the value
of $f_\tau$ there. This convention includes any atom at
$e^{u-s}$ and excludes any atom at $e^{u-t}$. Both arguments
lie in $[1,e^u]$, and the difference of the main terms is
$e^u d^{-1}\int_s^t e^{-v}\dd v$. There are at most $J+1$
such intervals. Substitution gives the main term
\[
 \frac1d\sum_\tau\left(\int_0^T f_\tau(v)e^{-v}\dd v\right)
 \int_{L_1}^{2L_1}\sum_c P_{c\tau}(u)\dd u
 =\frac{D(f)S(P)}d .
\]
The error is at most
$2C_{\rm pr}d^2N^2(J+1)L_1e^{-L_1/10}$.
\end{proof}

\subsection{How the local logarithmic mesh records prime powers}\label{part:25}
At a prime $p$ we choose the logarithmic step $\Delta$ so
that $\log p=m_1\Delta$. The displacement $r\log p$ in
Section~\ref{sec:blocks} then amounts to exactly $rm_1$ steps.

Take $k$ at least as large as every ramified prime.
For each base $k<p\le q_0^2$ and choice of Frobenius $\phi$
of positive weight, use a local mesh with $\eta_p>0$ and
\[
 \Delta=N_1\eta_p,\qquad m_1\Delta=\log p,\qquad
 \lambda=(N_1-1)\eta_p,\qquad
 b_j=b_*e^{j\Delta},\qquad 0\le j<J_p.
\]
Here $N_1\ge2$, $\Delta\le1/50$, and we extend $b_j=b_*e^{j\Delta}$
to $j=J_p$ for the last endpoint. The parameters may depend on the
place. One of the $N_1$ small intervals is omitted from every cell.
For a nonnegative integral step function $S_\tau$ use
\[
 S^\flat_{\tau,j}=\left\lfloor
   \inf_{b_j<\mu\le b_je^\lambda}S_\tau(\log(a_0/\mu))
                       \right\rfloor .
\]
Apply this to each summand of $f+P$, subdividing $P$ into pieces of
length at most $\log 2$, and sum the resulting
arrays to get $u_{\tau,j}$.

Put
\begin{equation}\label{localenergy}
 \mathcal I_{p,\phi}(u)=
 \sum_{\tau}\sum_{j=0}^{J_p-1}
  \sum_{\substack{r\ge1\\j+rm_1<J_p}}
  \lambda b_j u_{\phi^r\tau,j}\,u_{\tau,j+rm_1}.
\end{equation}
Where several places give the same $(p,\phi)$, use the corresponding
arrays separately with their own weights, whose sum is
$a_\phi(p)\log p$. Indeed each of the $d$ embeddings
of the unramified residue algebra into $\overline{\mathbb F}_p$
has weight $(\log p)/d$, and the corresponding Frobenius
elements are the conjugates counted with their stabilizers.
The ordering in \eqref{localenergy} is forced by
\[
 u_{\rm time}=\log(a_0/\mu),\qquad
 u_{\rm time}-r\log p=\log(a_0/(p^r\mu)),\qquad
 a_0 e^{-u_{\rm time}}\dd u_{\rm time}=-\dd\mu .
\]
Thus the later factor is at the smaller index $j$.

\begin{lemma}[Error on a local logarithmic mesh]
For\label{res:saanMesh} each class assume $0\le f_{b,\tau}+P_{b,\tau}\le N$.
At every place suppose that in the $\mu$ coordinate the pieces are
supported in $(b_*,b_{J_p-m_1}]$ and have together at most $J_*$
breakpoints per coordinate and class. With $e_v=e_p$ computed
on the mesh at $v$, where
\[
 e_p=\frac{64dN^2 b_{J_p-m_1}}p
       \big((J_*+1)\lambda+(N_1-1)^{-1}\big)
\]
the arrays of \eqref{localenergy} satisfy
\begin{equation}\label{flatten}
 a_0\sum_b\mathcal B_k(f_b+P_b)
 \le \sum_v\omega_v\sum_b\mathcal I_v(u_{v,b})+ I\sum_v\omega_v e_v .
\end{equation}
Here $\omega_v$ are the place weights, $I$ counts the classes
and $u_{v,b}$ is the array for class $b$ at $v$.
\end{lemma}
\begin{proof}
Fix $v\mid p$ and one class. Put
$G_\tau(\mu)=(f_{b,\tau}+P_{b,\tau})(\log(a_0/\mu))$.
For a fixed $r\ge1$ with $p^r\le q_0^2$, the unweighted
integral at $\tau$, multiplied by $a_0$, becomes
\[
 \int_0^\infty G_{\phi^r\tau}(\mu)G_\tau(p^r\mu)\dd\mu .
\]
The extension to the whole positive axis uses the time
support in $[0,2L_1]$. Multiplication by $p^r$ sends cell
$j$ to cell $j+rm_1$, including its retained part. A nonzero
integrand requires $b_j<\mu\le b_{J_p-m_1}p^{-r}$, hence
$j+rm_1<J_p-m_1$. Conversely exponents with $p^r>q_0^2$
give zero product on the retained parts by the same time
support. Thus no nonzero term is lost at the index cutoff.

On a full cell $(b_j,b_{j+1}]$ where both factors are constant
piece by piece, the difference of the integral and discrete lengths is
\[
 0\le b_{j+1}-b_j-\lambda b_j
 =b_j(e^\Delta-1-\Delta+\Delta/N_1)
 \le b_j(\Delta^2+\Delta/N_1).
\]

For a fixed $r,\tau$, at most
$4J_*$ cells can meet a breakpoint of either factor including boundary
contacts.
On such a cell the loss is bounded by $2N^2 b_j\Delta$.
Put $B_r=b_{J_p-m_1}p^{-r}$. A nonzero contribution requires
$b_j\le B_r$ by the support of the earlier factor at $p^r\mu$.
The geometric sum satisfies
\[
 \sum_{j:\,b_j\le B_r} b_j\Delta
 \le \frac{\Delta B_r}{1-e^{-\Delta}}\le 2B_r .
\]
Thus the loss for this $r$, summed over $\tau$, is at most
\[
 dN^2B_r\big(8J_*\Delta+2\Delta+2/N_1\big).
\]
Since $\Delta\le2\lambda$ and $\sum_{r\ge1}p^{-r}\le2/p$,
the sum of these losses is at most $e_p$. Summing over the
classes and then over the places with weights $\omega_v$ gives
\eqref{flatten}.
\end{proof}

\paragraph{Simultaneous choice of the meshes.}
Fix a rational prime $Q\ge5$ splitting completely in $M$,
large enough for the local construction in
Section~\ref{sec:chains}. Existence follows from the prime
count of Section~\ref{part:24} with any fixed cutoff containing
the ramified primes. Now fix $k\ge\max(Q,|\operatorname{disc}M|)$
and use Lemma~\ref{weak} with this $k$ for $q_0$.
Both choices precede the exponent for the number of classes.

All places in the ordinary sum are now unramified and
disjoint from the places above $Q$.
Choose $a\ge10$
so that $K,I,\#\mathcal L,\eta^{-1},x^{a''}\le x^a$.
Take $q_0$ above with $C>20(a+10)$ in $X=x^C$,
and set
\[
 m_0=\lceil x^6\rceil,\quad
 b_*=a_0/q_0^3,\qquad
 z=x^{a+30},\qquad Z_*=q_0^{10d}z^4 .
\]
Split the complement at mesh points every
$\lfloor(\log 2)/\eta'\rfloor$ intervals, giving
$O(L_1)$ pieces per class. This preserves the
separation in each coordinate up to common endpoints,
which can be assigned to the piece on the right.
In each coordinate every original endpoint lies on the mesh
of $K$ cells. The complementary pieces use at most
$2+2L_1/\eta'$ refined cells, with all cuts at their boundaries.
Thus even counting every mesh point, we can take
\[
 J_*\ll K+1+L_1m_0/\eta\ll_C T x^{a+6}.
\]

For every $k<p\le q_0^2$, and also for $Q$, take
\begin{align}
 N_1&=\lceil z^2\rceil,\qquad
 m_1=\lceil z\log p\rceil,\qquad
 J_p=m_1+\lceil3m_1 L_1/\log p\rceil,\label{eq:lowergrid}\\
 \Delta&=\log p/m_1,\quad
 \eta_p=\Delta/N_1,\quad \lambda_p=(N_1-1)\eta_p .\notag
\end{align}
Here $b_{J_p-m_1}\in[a_0,a_0e^\Delta)$,
$e^{J_p\Delta}\le 2p q_0^3$ and
$N_1J_p\ll z^3 L_1$. The supports in the $\mu$ variable satisfy
\[
 b_*<a_0/q_0^2\le\mu\le a_0\le b_{J_p-m_1}.
\]
Since $\lambda_p\le z^{-1}$ and $(N_1-1)^{-1}\le2z^{-2}$,
Lemma~\ref{res:saanMesh} gives, over the ordinary places,
\[
 \sum_v\omega_v e_v
 \ll_M a_0 N^2\big((J_*+1)/z+1/z^2\big)
            \sum_{p\le q_0^2}\frac{\log p}{p}
 \ll_M a_0 x^{-20}.
\]
The elementary bound $O(L_1^2)$ for the last sum
suffices. For the complement alone a grid at scale
$h\exp(-m'\eta')$, $m'=\lceil(2L_1-T)/\eta'\rceil$,
with $m'+Km_0$ intervals, covers all the required
cells. Both types of grids have length and total
ratio $\le Z_*$ and lower endpoint $\ge a_0/(e Z_*)$.

Use the split-prime scale $Y_0$ of
Section~\ref{sec:primes} and choose
\[
 r'=\left\lfloor
 \frac{\log q-NL_1-3\log Y_0}{\log Q}
 \right\rfloor,\qquad q'=Q^{r'}q_0^N .
\]
By $q=\lceil\exp(x^2)\rceil$ we have
$0\le\log q-x^2\le e^{-x^2}$. The floor in the definition of
$r'$ gives \eqref{rprime} and
\[
 \frac{q}{QY_0^3}<q'\le q/Y_0^3,\qquad
 r'\asymp x^2,\qquad
 \log q'=x^2+O(\log x).
\]
In particular, since $\log Q>1$ and $NL_1=O(x\log x)$,
\[
 N<r'\le x^2,\qquad
 r'\log Q=x^2-NL_1+O(\log x).
\]
Also $q'$ exceeds $Y_{\rm sc}^{\lceil x\log^2 x\rceil}$
since the latter power has logarithm $O(x\log^3 x)$.
The larger index bound
for the auxiliary system is used with the unoccupied
layers set to zero.

The digit stability argument below
uses $\Upsilon=p^{\lceil2\log Y_0/\log p\rceil}$,
so $Y_0^2\le\Upsilon\le pY_0^2\le Y_0^3$ after choosing
the scale powers.
Thus $q'\Upsilon\le q$ while all
extra lower bounds on either side by fixed powers of
$x$ times $Y_{\rm sc}^{\lceil x\log^2 x\rceil}$ hold.

\subsection{The arithmetic contribution}\label{part:26}
We apply the height inequality of Section~\ref{sec:twosets}
to the arrays in \eqref{flatten}. Subtracting the mixed term
of Lemma~\ref{mixed} cancels the contribution of $NL_1$.

\begin{proposition}[Lower height estimate for separated classes]
Under\label{res:saanLower} the list, range and accuracy assumptions of the third estimate
in Section~\ref{part:21}, take the simultaneous meshes just constructed.
Assume the prime estimate of Lemma~\ref{mixed} and the height
inequality of Section~\ref{sec:twosets}. Then \eqref{lowerH} holds
with $C_2=d\log Q$.
\end{proposition}
\begin{proof}
We verify the hypotheses of Proposition~\ref{res:discretelower}.
For ordinary places, Proposition~\ref{res:locclass} and
Lemmas~\ref{res:slocinput} and~\ref{res:locflat} give the first
bound in \eqref{localthree}. The other two follow from
Lemma~\ref{res:locobs} and the comparison in Section~\ref{part:226}.
For the places above $Q$, Section~\ref{part:221} and
Lemma~\ref{res:locobs} give \eqref{localQ}.
Lemmas~\ref{res:jsplit} and~\ref{res:smweights} supply the
remaining bounds in Lemma~\ref{res:entropy}.

Use the rational approximations of Section~\ref{part:207},
with the exponent of $h$ chosen after the precision exponent in
Section~\ref{sec:linknet}. The bound there on $\log(2+\Theta)$
is uniform in the list. In Proposition~\ref{res:discretelower}
the indices in $G_0$ refer to the original pieces only.
By additivity $\sum_\nu D(f_\nu)=\sum_b D(f_b)$, so moving
$(\log Q)G_0$ to the right gives the first inequality below.
The second follows from the floor defining $r'$.
\begin{align}
 \sum_v\omega_v\sum_b\mathcal I_v(u_{v,b})
 &\le D_0-r'\log Q\,a_0\sum_b D(f_b)
    +\frac{a_0\log Q}{2}\sum_{\nu,\tau}
         \int f_{\nu,\tau}(u)^2e^{-u}\dd u
    +\frac{I a_0}{3\sqrt x},\label{discrete}\\
 r'\log Q&\ge\log q-NL_1-3\log Y_0-\log Q .\label{rprime}
\end{align}
The sizes just established give
\begin{align*}
 3\log Y_0+\log Q+N\eta'(J+4)&\le T^2,\\
 2C_{\rm pr} d^2N^2(J+1)L_1e^{-(L_1-T)/10}&\le1/(3\sqrt x),\\
 \sum_v\omega_v e_v &\le a_0/(3\sqrt x).
\end{align*}
Indeed $\log Y_0=O(T)$ and $N\eta'(J+4)\ll Nx^{-6}T$,
and in the second bound $J+1=O(x^a)$ while
$e^{-(L_1-T)/10}\le x^{-(C-1)/10}$.

Divide \eqref{flatten} by $a_0$, apply \eqref{discrete},
and subtract the mixed terms of Lemma~\ref{mixed}. Writing
$\Sigma_2=\sum_{\nu,\tau}\int f_{\nu,\tau}(u)^2e^{-u}\dd u$,
we obtain
\[
 \sum_b\mathcal B_k(f_b)\le
 \frac{D_0}{a_0}+\frac{\log Q}{2}\Sigma_2+\frac I{\sqrt x}
 -\sum_b D(f_b)\left(r'\log Q+\frac{S(P_b)}d\right).
\]
Each of the three errors contributes at most $I/(3\sqrt x)$.
Since $D(f_b)\ge0$, we can use the lower bound on $S(P_b)$
in Lemma~\ref{res:anMass}. The coefficient of $D(f_b)$ is at most
\[
 -r'\log Q-NL_1+S(f_b)/d+N\eta'(J+4)
 \le-\log q+S(f_b)/d+T^2.
\]

Finally, by support,
\[
 \sum_{\nu,\tau}\int f_{\nu,\tau}^2 e^{-u}\dd u
 \le d\sum_\nu n_\nu^2\int_{s_\nu}^\infty e^{-u}\dd u
 =d\sum_\nu n_\nu^2e^{-s_\nu}.
\]
Thus $(\log Q)\Sigma_2/2\le
C_2\sum_\nu n_\nu^2e^{-s_\nu}$ with $C_2=d\log Q$.
This proves \eqref{lowerH}.
\end{proof}
Thus it is the missing mass $S(f_b)$ of the
complement that gives the pole term in the explicit formula.
\section{Extracting one Galois coordinate}\label{sec:upper}\label{part:27}
We prove \eqref{upperH} by interpolating three translates of
the rational family in Section~\ref{sec:scalar}. At the
prescribed embedding $\tau$ we keep the indices $0,\ldots,r$.
At every other embedding we reverse their order.

We denote the scale of one such family by $H$, the desired accuracy
exponent by $A_1=A+2>0$, and take
\[
 g=\lceil(2A_1+7)\log_2 x\rceil+10,\qquad D=2^g,\quad
 r=50n,\qquad \Theta=64n,\qquad \eta\le x^{-2A_1-8}.
\]
The initial mesh exponent can be increased to arrange the last inequality.

\subsection{The scalar estimate and the change of modulus}\label{part:28}
The scalar estimate in Section~\ref{part:34} is applied at a
modulus $q_3$ larger than $q$. We record its multiplicities and
bound $\log(q_3/q)$, the extra term in the height per unit weight.

At the rational stage use Proposition~\ref{res:anScalar}
with $\vartheta=\epsilon$ and accuracy $x^{-3A_1-14}$.
The construction of Sections~\ref{sec:initial} and
\ref{sec:shorten} supplies $N_0$
integer arrays $f_t$ of height at most $n$, supported on mesh cells
contained in $[0,b]$ in the logarithmic variable, and a replication
number $M_0\ge1$, with
\[
 L_2=N_0 n M_0\le x^{a_Q},\qquad
 \frac{\eta}{N_0}\sum_{t,k} f_t(k)\ge c_Q n .
\]
Use the index $\nu=(t,i,m)$, $0\le i<n$, $1\le m\le M_0$, and put
$B_\nu(k)=(f_t(k)-i)_+$, $W_0=\sum_\nu W(B_\nu)$.
For the common enlarged modulus $q_3$ the rational bound is
\begin{equation}\label{rationalbudget}
 D_Q=H W_0\log q_3+L_2 H n^2(C_Q\log n+\delta_Q T).
\end{equation}
The constants $c_Q,C_Q$ in \eqref{eq:scalarfixed} depend on
$b$ and precede $\epsilon,\delta_Q$. The normalized distance
error $x^{-3A_1-14}$ gives the same absolute error after
multiplication by $\lambda_0=L_2^{-1/2}$.

The scalar result applies up to $n\le x^{0.95}$ and
$x^2\le\log q_3\le x^3$. We need only $n\le x^{0.9}$.
Choose a primitive integral element
$\varpi$ with distinct conjugates avoiding $1,2,3$. Such a choice
follows by translating an integral primitive element by an integer.
Put $m_*=S^{30}\max(4^r,C_\varpi^r)$ with the fixed lift
constant of Section~\ref{part:43}. The enlarged modulus is
\[
 q_3=q\lceil S^{20}\rceil^{2g}\lceil m_*\rceil^2,\qquad
 S=x^{c_0'},\quad
 0\le \log q_3-\log q\le C_M n+T^3
\]
since $g=O_{A_1}(T)$ and
\[
 \log(q_3/q)
 \le 2g(20\log S+\log 2)+60\log S+
      2r\log\max(4,C_\varpi)+2\log2 .
\]
The terms other than the one linear in $r$ are $O(T^2)$
for the fixed exponents. Thus $x^2\le\log q_3\le x^3$
uniformly in the indicated range of $n$.

\subsection{The arrays arising in the change of field}\label{part:29}
We turn the scalar truncations of Section~\ref{part:28} into
integer arrays by counting full levels on each cell. The
substitution $y=\mu/H$ will make this count independent of $H$.

For $He^{k\eta}<\mu\le He^{(k+1)\eta}$ put
\[
 b_\nu(j,\mu)=\one_{j<B_\nu(k)},\qquad
 c_t(j,\mu)=\sum_{i=0}^{n-1}\one_{j<(f_t(k)-i)_+}.
\]
Both vanish for $\mu\le0$. For $0\le v\le r$ set
\begin{align}
 u_{\nu,v}(j,\mu)&=c_t(j,\mu)+
  \left[\frac r2+\left(1-\frac{2\mu}{3H}\right)
                    \left(\frac r2-v\right)\right]_+ b_\nu(j,\mu),
 \label{slices}\\
 L_\alpha(u)&=\min(1,(Du/\Theta-\alpha)_+),\qquad 0\le\alpha<D .
\end{align}

Write $v_\tau=v$ and $v_\sigma=r-v$ for $\sigma\ne\tau$.
At $\sigma$ the entry in cell $k$ counts the indices
$0\le j<\lceil x\rceil$ for which
$L_\alpha(u_{\nu,v_\sigma}(j,\mu))=1$ throughout the cell.
The arrays have height at most $n$ and retain the original
support bound. Let $W_1$ denote their total weight over
$\nu,v,\alpha,\sigma$.

Write $u_{\nu,v}^{(H)}$ for \eqref{slices} at scale $H$.
With $y=\mu/H$,
\[
 u_{\nu,v}^{(H)}(j,Hy)=u_{\nu,v}^{(1)}(j,y).
\]
Thus we may form the integer arrays once at scale one. Put
\[
 B_{\nu,v,\alpha}(k)=
 \#\left\{0\le j<\lceil x\rceil:
 \inf_{e^{k\eta}<y\le e^{(k+1)\eta}}
 u_{\nu,v}^{(1)}(j,y)\ge\frac{(\alpha+1)\Theta}{D}\right\}.
\]

For each $y$ the terms decrease weakly with $j$, so the
count gives the initial segment of full slices, also when
the infimum occurs only as a limit.
Use the ordered pair
$(B_{\nu,r-v,\alpha},B_{\nu,v,\alpha})$ for the other
coordinates and the chosen coordinate, respectively.

The scalar arrays and their multiplicities are fixed uniformly
by the count in Section~\ref{sec:initial}.
Hence changing the
starting point changes $H_s$ in the bound but leaves the
integer arrays unchanged.

\begin{lemma}[Recovery of one coordinate from the two arrays]
For\label{slicelemma} integers $0\le v\le r$ and $0\le\alpha<D$, put
\[
 \mathcal A=\{(v,\alpha):4v\le r,\quad
 22n\le\alpha\Theta/D,\quad(\alpha+1)\Theta/D\le29n\}.
\]
Then
\[
 (B_{\nu,r-v,\alpha},B_{\nu,v,\alpha})=(0,B_\nu)
 \qquad ((v,\alpha)\in\mathcal A).
\]
Moreover
\begin{align}
(r+1)D&\le40|\mathcal A|,\label{many}\\
 W_1&\ge\frac{D}{\Theta}\,d(r+1)(n+r/2)W_0
       -O\big(dL_2(r+1)n(1+D\eta)\big).\label{recover}
\end{align}
\end{lemma}
\begin{proof}
On the support $1<\mu/H\le e^{1/100}$, hence
$0.32\le1-2\mu/(3H)\le1/3$. Also $0\le c_t\le n$.
For $4v\le r$ and $b_\nu=1$,
\[
 u_{\nu,v}\ge25n+0.32(12.5n)=29n,\qquad
 u_{\nu,r-v}\le26n-0.32(12.5n)=22n .
\]
For $b_\nu=0$ both quantities are $\le n$. The threshold
for a full slice is $(\alpha+1)\Theta/D\in(22n,29n]$.
Thus the reversed slice vanishes even at equality with
$22n$, and the chosen slice is full even at equality with
$29n$. Since $64\mid D$, the admissible integers $\alpha$ are exactly
$22D/64\le\alpha<29D/64$. Hence
\[
 |\mathcal A|=(\lfloor r/4\rfloor+1)\frac{7D}{64}
 \ge\frac{7(r+1)D}{256}\ge\frac{(r+1)D}{40},
\]
which proves \eqref{many}.

For \eqref{recover} take $j<n$ and a cell $I$ containing $\mu$.
The summand vanishes off the support. On the support,
\[
 0\le u_{\nu,v}\le n+2r/3<\Theta,\qquad
 \operatorname{osc}_I u_{\nu,v}
 \le\frac r3 e^b(1-e^{-\eta})\le\frac r3e^b\eta .
\]
Hence
\[
 0\le\frac D\Theta u_{\nu,v}(j,\mu)
 -\left\lfloor\frac D\Theta\inf_{\mu'\in I}u_{\nu,v}(j,\mu')\right\rfloor
 \le1+O(D\eta).
\]
The floor counts the full slices. For $j\ge n$ all terms vanish.
The coefficient in brackets in
\eqref{slices} is positive on the support, and
\[
 \sum_{v=0}^r(r/2-v)=0,\qquad
 \sum_\nu c_t(j,\mu)=n\sum_\nu b_\nu(j,\mu).
\]
Indeed for fixed $t$ both sides of the second equality
contribute $nM_0(f_t(k)-j)_+$ on cell $k$. For either
ordering of $v$ this gives
\[
 \sum_{\sigma,\nu,v}u_{\nu,v_\sigma}(j,\mu)
 =d(r+1)(n+r/2)\sum_\nu b_\nu(j,\mu).
\]
Sum over $j$ and integrate against $\dd\mu/H$. Since the support
has measure at most $e^b-1$, the total error in counting full slices
is at most
\[
 dL_2(r+1)n(e^b-1)\left(1+\frac{Dr e^b\eta}{3\Theta}\right).
\]
This proves \eqref{recover}.
\end{proof}

\begin{lemma}[Mass of the main arrays]
Under\label{res:saanMain} the assumptions of Lemma~\ref{slicelemma}, suppose
$\eta\sum_{t,k} f_t(k)\ge N_0 c_Q n$.
Then $K_n=L_2|\mathcal A|$ and
\[
 \frac{\eta}{K_n}\sum_{\rm main}\sum_k B_\nu(k)
 =\frac{\eta}{N_0 n}\sum_{t,k}\frac{f_t(k)(f_t(k)+1)}2
 \ge \frac{c_Q^2}{2(b+\eta)}n
\]
with the main arrays counted with multiplicity.
\end{lemma}
\begin{proof}
Each pair in $\mathcal A$ selects one main array for each of
the $L_2$ indices $\nu$. The other pairs give auxiliary arrays
as in \eqref{upperH}. For $0\le h\le n$ integral,
\[
 \sum_{i=0}^{n-1}(h-i)_+=h(h+1)/2 .
\]
This proves the equality by summing over the truncations and
cancelling the common multiplicity. By Cauchy--Schwarz,
\[
 \eta\sum_{t,k}f_t(k)^2
 \ge\frac{(\eta\sum_{t,k}f_t(k))^2}{N_0(b+\eta)},
\]
since each $t$ uses at most $\lceil b/\eta\rceil$ cells.
\end{proof}

\subsection{The leading coefficient in the transferred bound}\label{part:30}
We compare the coefficient of $\log q_3$ in the scalar height
with $HW_1$, the coefficient of $\log q$ required in
\eqref{upperH}. The rounding estimate in Section~\ref{part:29}
controls the difference.

With $\lambda_0=L_2^{-1/2}$ and $B_0=d(r+1)(n+r/2)$,
the transfer of Section~\ref{sec:transfer} gives a bound
\begin{align}
 D_F&=\frac{D}{\Theta\lambda_0}
 \left(B_0\lambda_0 D_Q+E_0+g S^{46}\right),\label{DF}\\
 E_0&=S^{30}+S^{31}+S^{40}
  +C_\varpi\left(\frac H{\lambda_0}(\nu_*+3e_*+2)^2+
                S^5\log(2HS^5/\lambda_0)\right),\notag\\
 e_*&=B_0(x^{-3A_1-12}+S^{-1})+4S^{-1},
 \qquad 0\le\nu_*^2\le2000d n^4 .\notag
\end{align}
Here $C_\varpi$ is fixed. We invoke the transfer only at the scales
provided there. In particular $S$ may dominate fixed powers of $x$
needed for the accuracy, and $H$ dominates $S^{46}$ times any fixed
polynomial required in the following estimates. Both remain at most
fixed powers of $x$.

The result has range $S^3/\lambda_0$ and normalized error at most
\[
 \frac{3\{D(e_*+3g/S)/\Theta+1/S\}/\lambda_0+
         \sqrt{4L_2(r+1)dn}+1}{\sqrt{L_2(r+1)D}} .
\]
Indeed $B_0=26dn(r+1)$, $n\le x^{9/10}$ and
\[
 2^{10}x^{2A_1+7}\le D<2^{11}x^{2A_1+7},
 \qquad D\eta\le 2^{11}/x\le1
\]
eventually, as required by Lemma~\ref{res:saanRound}.
For $S$ as in Section~\ref{part:43},
\[
 D(e_*+3g/S)
 \ll_M x^{-A_1-16/5}+x^{2A_1+44/5}/S=o(1).
\]
Since $\lambda_0^{-1}=\sqrt{L_2}$, the normalized error $\mathcal E$ satisfies
\[
 \mathcal E\ll_M \frac{\sqrt{L_2}+\sqrt{L_2(r+1)n}+1}
                 {\sqrt{L_2(r+1)D}}
 \ll_M \sqrt{n/D}\ll x^{-A_1-61/20}
\]
and is therefore at most $x^{-A_1}$
for large $x$. With $a'$ as on page~\pageref{par:commonpowers},
both $L_2(r+1)D$ and $S^3\sqrt{L_2}$ are at most $x^{a'}$.

Put $K_*=L_2(r+1)D$. Since $W_0\le L_2 n(e^b-1)$,
\[
 \frac{DB_0W_0}{\Theta}\log(q_3/q)
 \le \frac{26d}{64}K_* n(C_M n+T^3).
\]
For the term with $\log q$ use \eqref{recover} and $\log q=O(x^2)$.
Together these give
\begin{align*}
 \frac{D}{\Theta}B_0 H W_0\log q_3
 &\le H W_1\log q+
 O_M\big(K_* H n(x^2/D+x^2\eta+n+T^3)\big)\\
 &\le H W_1\log q+O_M(K_*H n^2).
\end{align*}
Here $T^3\le n$ eventually for every fixed $\epsilon>0$.
Since $\lambda_0^{-2}=L_2$, the squared term in $E_0$ contributes
\[
 \frac{C_\varpi D H}{\Theta\lambda_0^2}(\nu_*+3e_*+2)^2
 \ll_{M,\varpi} D L_2 H n^3\ll_{M,\varpi} K_* H n^2.
\]
For the remaining terms use $H\ge S^{50}$,
$\log(2HS^5/\lambda_0)=O(\log x)$ and $g=O(\log x)$. Then
\[
 \frac{D}{\Theta\lambda_0}
 \left(S^{30}+S^{31}+S^{40}+gS^{46}
    +C_\varpi S^5\log(2HS^5/\lambda_0)\right)
 \ll D\sqrt{L_2}\,S^{46}\log x=o(K_*H n^2).
\]
\[
 \frac{D}{\Theta}B_0 L_2=K_*\,\frac{26d}{64}.
\]
Thus \eqref{DF} is at most
\[
 H W_1\log q+ K_* H n^2
 \left(\frac{26d}{64}(C_Q\log n+\delta_Q T)+O_{M,\varpi}(1)\right).
\]
With the constants of Proposition~\ref{res:anScalar} take
\[
 c_0=\frac{c_Q^2}{4b},\qquad
C_0=40\left(1+\frac{26d}{64}C_Q\right),\qquad
 \delta_Q=\frac{64\delta}{80\cdot26d}.
\]
Indeed Lemma~\ref{res:saanMain} with $\eta\le b$ gives the
mass in \eqref{profile}, and by \eqref{many}
\[
 K_*\le40K_n,\qquad J_n=K_*-K_n\le39K_n,\qquad
 40\cdot\frac{26d}{64}\delta_Q=\frac{\delta}{2}.
\]
In particular $J_n\le C_0K_n$. The remaining bounded term
inside the parentheses is at most $\log n$ once $x$ is
sufficiently large, since $\log n\ge\epsilon\log x$. Hence
\[
 D_F\le H W_1\log q+
 K_n H n^2\left(C_0\log n+\tfrac12\delta T\right).
\]
For $H=H_s$ the scale conditions hold uniformly by
$h\le H_s\le hx$ and the choices on page~\pageref{par:commonpowers}.
This gives \eqref{upperH} with $c_0,C_0$ independent of
$\epsilon,\delta$.
The identity for $B_0$ explains why the scalar mass term is exactly
recovered despite the use of $d$ coordinates.
\section{The scalar family and its moduli}\label{sec:scalar}\label{part:31}
We prove \eqref{rationalbudget} for the scalar modulus $q$,
denoted by $q_3$ in Section~\ref{sec:upper}. We first increase
the dyadic exponents on the original interval, preserving the
translation estimate \eqref{scalartranslate}. After shortening
the interval we increase the exponents again and pass to $q$.
Only the first increase requires the translation estimate.

\subsection{A family of successive truncations}\label{part:32}
For each array $f_\ell$ we keep all its truncations, from
zero to $f_\ell$. Consecutive truncations differ by at most
one on each cell. This is the condition used for the transfer
between adjacent indices in Section~\ref{sec:grow}.

Let $H'>0$, $m\le n$, let $\Lambda$ be a finite nonempty set and let
$f_\ell(k)\in\{0,\ldots,m\}$ be supported on cells with
$1\le e^{k\eta}<e^{(k+1)\eta}\le1.8$. Use
\[
 f_{\ell,s}(k)=(f_\ell(k)+s-m)_+,\qquad
 0\le s\le m,\quad q_s=2^{e_s},\quad J=|\Lambda|(m+1).
\]
We work over $\Q$. By \eqref{eq:invtrace} the invariant
flags are constant, so every centered summand has zero
invariant projection. In particular, for two lists $(u_i)$,
$(v_i)$ of centered flags with the pairs $(u_i,v_i)$ on
independent blocks, \eqref{eq:disjointmetric} gives
\[
 d\left(\mathop{\boxplus}_i u_i,\mathop{\boxplus}_i v_i\right)^2
 =\sum_i d(u_i,v_i)^2 .
\]
Extend $W$ of Section~\ref{arithmetic} over all occupied cells.
For a real error parameter $E$ put
\begin{equation}\label{scalarcost}
 \mathcal D(H',f,e,E)=
 H'\sum_{\ell,s}W(f_{\ell,s})e_s\log 2+H'JE .
\end{equation}
We use the following notion of approximation. There are chosen
realizations $\zeta_{\ell,s}$ of the layers of $f_{\ell,s}$ on
individual inputs modulo $q_s$, and an equivariant filtration $y$
on the box of these inputs.

For a uniform vector $X$ in the box,
\[
 \operatorname{dist}\left(y(X),
 \mathop{\boxplus}_{\ell,s}\zeta_{\ell,s}(X_{\ell,s})\right)
 \le\varepsilon\sqrt J .
\]
Both $y(X)$ and the rational approximant are centered.
The filtration $y(X)$ is within $o$ of a rational filtration of radius
$\rho\sqrt J$ and height at most \eqref{scalarcost}. The chosen
realizations satisfy \eqref{eq:cellsmall} and
\eqref{eq:cellmoments}, including a squared norm and a pairing with
the original random variable accurate to $\mathcal T^{-1}$.

The additional assertion at parameters
$L,U,\delta_1$ is the following translation inequality. Let $\xi$
be the sum of arbitrary admissible realizations of the same layers
on moduli $Q_{\ell,s}$ satisfying
\[
 q_s\mathcal T^{10}\le Q_{\ell,s},\qquad
 L\le\log Q_{\ell,s}\le U .
\]
For independent uniform $D,X$ on the large and original boxes,
respectively, it requires
\begin{equation}\label{scalartranslate}
 \operatorname{dist}(\xi(D)\boxplus y(X),
             \xi(D+\widetilde X)\boxplus y(X))\le\delta_1\sqrt J ,
\end{equation}
where $\widetilde X$ uses least nonnegative representatives in each
coordinate.
Translation is a bijection on the large box for fixed $X$.
On these large sides admissibility means the direct conditions
of \eqref{eq:scalarname} with the precision of
Section~\ref{sec:highproof}.

On the original box we use
\eqref{eq:cellsmall} and \eqref{eq:cellmoments}.
When both
kinds are available, \eqref{eq:directsmall} permits the
replacement of the large realizations by the latter kind
with additional error $\le4\sqrt J/\mathcal T$ in
\eqref{scalartranslate}.

Indeed each endpoint is uniform on
the product box, so the coordinate errors add in square.
In the following calculation this extra assertion is required only
up to the construction on a short interval.

\subsection{Two increases of the exponents}\label{part:33}
We apply \eqref{growexp} twice, with $\Theta=n^4$ before
the restriction of Section~\ref{sec:shorten} and $\Theta=x^K$
after it. We specify the accuracy and the range of translations
at each stage.

Fix $0<b\le1/100$, $\vartheta>0$, $x^\vartheta\le n\le x^{0.95}$,
$T=\log x$ and the requested accuracy $x^{-A}$, $A>0$.
Use a mesh with $\eta^{-1}$ polynomially bounded in $x$
and $\eta$ sufficiently small as specified after
\eqref{exactquant} and in Section~\ref{sec:initial}.
For this calculation the auxiliary scale has depth $n$,
$\log\mathcal T\le\log Y_{\rm sc}\le B T$ with $Y_{\rm sc}=2Y_0$, and $\mathcal T$ exceeds a
sufficiently large fixed power of $x$.

Use the scales of Section~\ref{sec:primes}.
Choose $k_0$ as in Lemma~\ref{res:anShortMass},
\[
 k_0=\left\lceil\frac{\log((7/5)(1-\min(b/3,1/500)))}{\eta}\right\rceil .
\]
It depends only on $b,\eta$, so the scale
$H'=He^{-k_0\eta}$ is fixed before constructing the family.
Since $0\le k_0\eta\le1$, it lies between $H/e$ and $H$,
where $e$ here denotes the base of natural logarithms.
The power bounds there needed for $H'$ persist by choosing
one additional power for $H$.
The grid is unchanged on the
occupied cells since $H'e^{(k+k_0)\eta}=He^{k\eta}$.

The increase proved in Section~\ref{sec:grow} takes numbers
$e'_s\ge e_s$ with $e'_0=e_0$. At a parameter $\Theta$ and for
fixed target exponent $c_1$, choose a sufficiently large
initial exponent $c_2$ in terms of $c_1$. The hypotheses include
\[
 e_{s+1}-e_s\ge G+1,\quad 2^G\ge\Theta^{c_2},\quad
 m^2 e'_s\le\Theta,\quad E,\rho\le\Theta,\quad
 \varepsilon\le\Theta^{-c_2}.
\]
When the scale and size conditions there hold, the new parameters are
\begin{align}
 E'&=E+1/\Theta,\qquad \rho'=\Theta^3,\qquad
 o'=2o+\mathcal T^{-1},\qquad\varepsilon'=\Theta^{-c_1},
 \label{growexp}\\
 U'&=U-\Theta^3,\qquad
 \delta_1'=2\delta_1+\Theta^6(o+o_1+\sqrt\eta),\notag
\end{align}
where $o_1$ is the scale error of that lemma. The last line is used
when \eqref{scalartranslate} is imposed. The constant term in
\eqref{scalarcost} thus increases by only $H'J/\Theta$ in addition
to the explicit change of the logarithms.

\paragraph{Initial family.}
Section~\ref{sec:initial} gives $c_P n\le m\le n$
and a polynomial number of arrays with
\[
 \supp f_\ell\subset [1.33,1.47],\qquad
 f_\ell\ge c_Pm\quad\text{on }1.4[1-1/400,1+1/400].
\]
Here intervals refer to the variable $e^{k\eta}$, with the lower
bound required on cells fully contained in the inner interval and
the outer interval containing each nonzero cell.
Set $e_s=e_0+(G+1)s$. For the first increase take
$\Theta=n^4$, $c_1=\max(C_3,0)$ with $C_3$ the exponent required by
the short interval result below. Choose the initial family with
\[
 \frac{4c_2}{\log2}\log n\le G\le
 \frac{8c_2}{\log2}\log n+2,\qquad e_0\le C_P n\log n .
\]
The estimate is available with
\begin{align*}
 E&=C_P n^2\log n,\quad \rho=n,\quad
 o=\mathcal T^{-3/4},\quad\varepsilon=n^{-4c_2},\\
 L&=3n\log Y_{\rm sc},\qquad U=\mathcal T^{1/1000}/3,\qquad
 \delta_1=x^{-(A'+1)}
\end{align*}
for the precision $A'$ required below. The initial exponent also
satisfies the lower bound
$(e_0-1)\log2\ge(m+1)\log5+c_g\log\mathcal T$
for the fixed scale constant $c_g$ needed in the increase.

\paragraph{First increase.}
For every $s>0$ replace $e_s$ by the common exponent
\[
 e_{\rm side}=\lceil nT^3/\log2\rceil,\qquad
 nT^3\le e_{\rm side}\log2,\qquad e_{\rm side}\le2nT^3
\]
for large $x$, since $1/\log2<2$.
Indeed $e_m=O(n\log n)\le nT^2$ eventually and
$m^2e_{\rm side}\ll n^3T^3\le n^4$ eventually, using
$n\ge x^\vartheta$.
For the gap and the initial precision we have
\[
 2^G\ge n^{4c_2}=\Theta^{c_2},\qquad
 n^{-4c_2}=\Theta^{-c_2},\qquad
 \max\{C_P n^2\log n,n\}\le\Theta .
\]
These are bounds for the original family. No separation between
the equal final exponents is required.
Taking $\eta\le x^{-2A'-60}$ gives
$\Theta^6\sqrt\eta\le x^{-A'-6}$.

Here $\Theta^3=n^{12}$, and after increasing the
power in $\mathcal T$ the losses $\Theta^3$ in upper
range and $\Theta^6(o+o_1)$ in translation are at most
$\mathcal T^{1/1000}/12$ and $x^{-A'-2}$ respectively.
Thus \eqref{growexp} gives
\[
 0\le E_1\le \max(C_P,0)n^2\log n+1,\quad
 o'\le\mathcal T^{-7/10},\quad \varepsilon'\le n^{-C_3},
 \quad U'\ge\mathcal T^{1/1000}/4,\quad\delta'_1\le x^{-A'} .
\]
The new radius parameter is polynomial. Thus the very large common
positive-index modulus has been reached without multiplying $E_1$
by a power of $T$.

\paragraph{Restriction to width $b$.}
Let $K=6(\lceil A\rceil+1)$, and let $c'_2$ be the initial exponent
for a second increase with target exponent one. Put
$G'=\lceil Kc'_2 T/\log 2\rceil$. Lemma~\ref{res:anShortMass}
and the approximation estimates in Section~\ref{sec:shorten} supply $r,N_0,M_0\ge1$,
$c_r n\le r\le n$, a shift $0\le k_0\eta\le1$ and arrays
$g_t\le r$ such that $N_0M_0$ is polynomial and
\[
 g_t(k)\ne0\Longrightarrow
 0\le(k-k_0)\eta<(k-k_0+1)\eta\le b,\qquad
 \frac{\eta}{N_0}\sum_{t,k}g_t(k)\ge c_1' n .
\]
The new family consists of $M_0$ copies of each array with truncations
$(g_t+s-r)_+$, $0\le s\le r$. Its exponents are
$e_s^*=e_0^*+(G'+1)s$ with $e_r^*\le2nT^3$ and its parameters are
\[
 E_2=C_C(E_1+n^2\log n),\qquad
 \rho_2=n,\quad o_2=\mathcal T^{-3/5},\quad
 \varepsilon_2=x^{-Kc'_2}.
\]
At this point \eqref{scalartranslate} is no longer needed.

\paragraph{Second increase.}
Use $\Theta=x^K$ and replace the exponents for $s>0$ by
$e^\dagger=\lceil\log_2(q\mathcal T^{10})\rceil$.
Indeed $2^{G'}\ge\Theta^{c'_2}$,
$2nT^3\log2\le x^2\le\log q$ eventually, and
$r^2 e^\dagger=O_B(x^{4.9})\le x^K$ since $\log q\le x^3$.
Here $m=r$ in Section~\ref{sec:grow}. In particular
\[
 \begin{aligned}
 \max\{E_2,\rho_2\}&\ll_b n^2\log n+1\le x^K,\\
 \varepsilon_2&=\Theta^{-c'_2},\qquad
 \Theta^{-1}=x^{-K}\le x^{-A-1},\\
 2o_2+\mathcal T^{-1}&\le\mathcal T^{-1/2}
 \end{aligned}
\]
for large $x$. The first bound is $o(x^K)$ since $K\ge12$.
Application of \eqref{growexp} with $\Theta=x^K$
yields a polynomial radius parameter,
$o_3\le\mathcal T^{-1/2}$, $\varepsilon_3\le x^{-A-1}$ and
\[
 0\le E_3\le\max(E_2,0)+1\le C_*(n^2\log n+1),
 \qquad C_*=\max(C_C,0)(\max(C_P,0)+2)+2.
\]
For the order of choices, Section~\ref{sec:shorten} takes
$C_3=4$. The target exponents in the two increases are
therefore $4,1$, so $c_2,c'_2$ can be fixed independently
of $A,\vartheta$. By Section~\ref{sec:initial} the constants
$c_1',C_C,C_P$ may be fixed before $A,\vartheta$ and the
allowed logarithmic loss. After fixing $A$ take
$A'\ge30(Kc'_2+4)+40$. The mesh exponent can now satisfy
the requirements of both increases and of the restriction.
Bound both list sizes by powers of $x$ as at the end of
Section~\ref{sec:initial}, then choose the power defining
$\mathcal T$.

\subsection{Recovery of the scalar bound}\label{part:34}
The shift of $k_0$ cells in Section~\ref{sec:shorten} changes
the scale from $H$ to $H'=He^{-k_0\eta}$. The weighted masses
are unchanged, so the coefficient of $\log q$ is exactly the
one in Section~\ref{part:28}.

\begin{proposition}[Scalar height after the change of modulus]
In\label{res:anScalar} the range of Section~\ref{part:33}, suppose $x^2\le\log q\le x^3$.
Use the shortened family of that section and the change of modulus
proved below. For each fixed $\delta_Q>0$ and all sufficiently large
$x$, the translated arrays $f_t(k)=g_t(k+k_0)$ satisfy
\[
 \frac{\eta}{N_0}\sum_{t,k} f_t(k)\ge c_Q n.
\]
The height bound for their $L_2=N_0nM_0$ truncations, with
multiplicities as in Section~\ref{part:28}, is \eqref{rationalbudget}
with $q_3=q$ and normalized error at most $x^{-A}$. One may take
\begin{equation}\label{eq:scalarfixed}
 c_Q=c_1',\qquad C_Q=2C_*+2 .
\end{equation}
\end{proposition}
\begin{proof}
Apply the preceding construction at $H'=He^{-k_0\eta}$ and put
$f_t(k)=g_t(k+k_0)$. For $1\le s\le r$ set $i=r-s$.
For each $k$ the two digit arrays coincide on the same
interval in the integration variable, since
\[
 H'e^{(k+k_0)\eta}=He^{k\eta},\qquad
 (g_t(k+k_0)+s-r)_+=(f_t(k)-i)_+ .
\]
Consequently $H'W((g_t+s-r)_+)=HW((f_t-i)_+)$.
This also identifies the functions for the comparison of
realizations at $q$.
The terms at $s=0$ and at $r\le i<n$ vanish. Thus
\[
 M_0 H'\sum_{t,s}W((g_t+s-r)_+)
 = M_0 H\sum_{t,\,0\le i<n}W((f_t-i)_+)=H W_0.
\]

Lemma~\ref{res:saanModulus} below gives accuracy $x^{-A}$ for
arbitrary admissible realizations at $q$ and adds at most
$H$ to the height. The resulting bound is
\[
 H W_0(\log q+10\log\mathcal T+\log2)
       +H' N_0 M_0(r+1)E_3+H .
\]

The mass estimate follows from Lemma~\ref{res:anShortMass} by
translating the entire support by $-k_0$ cells. For the height,
divide the excess over
$H W_0\log q$ by $H L_2 n^2$. Since $W_0\le L_2 n$,
$L_2=N_0 n M_0$, $H'\le H$ and $r+1\le2n$, we get the bound
\[
 \frac{10\log\mathcal T+\log2}{n}
 +\frac{2E_3+1}{n^2}
 \le \frac{(10B+1)T}{n}
 +2C_*\log n+\frac{2C_*+1}{n^2}.
\]

Take $x$ large enough that
$\delta_Q x^\vartheta\ge10B+1$ and
$2x^{2\vartheta}\vartheta\log x\ge2C_*+1$.
This proves \eqref{rationalbudget}. In particular the
exponent bounding $\mathcal T$ enters the threshold only.
The factor $T^3$ in $e_{\rm side}$ is absent from the final error.
\end{proof}

\paragraph{Details of the change of modulus.}
Write $J=N_0M_0(r+1)$, $I=N_0M_0r$, $F=L_2-I$ and set
\[
 z=x^4,\qquad S=(H'\mathcal T)^2,\qquad
 \tau=\mathcal T^{-1},\qquad u=\mathcal T^{-1/243}.
\]

Let $D_3$ denote \eqref{scalarcost} after the second increase, and
$R_3$ the radius including the factor $\sqrt J$.
\begin{lemma}[Passage to the prescribed modulus]
Under\label{res:saanModulus} the scale and accuracy assumptions of
Proposition~\ref{res:anScalar}, suppose the second increase
has produced the bound $D_3$ with radius $R_3$ and errors
$o_3,\varepsilon_3\sqrt J$ as in Section~\ref{part:33}.
For any admissible realization of the translated truncations at
$q$ there is an approximant of polynomial radius and height
at most $D_3+H'$ with distance at most $x^{-A}\sqrt{L_2}$.
\end{lemma}
\begin{proof}
Delete all but the indices $s=r-i$, $0\le i<r$, by
projecting onto their joint variable.

The deleted indices all have $s=0$. Their observations are
centered and independent of the retained block. Projection
over the constant variable on the deleted block is invariant
projection, hence zero. Thus \eqref{eq:jointfix} sends the
sum of the targets to its retained sum, even if the chosen
observations for zero layers are nonzero. By contraction the
absolute distance remains at most $\varepsilon_3\sqrt J$,
or $\varepsilon_3\sqrt{J/I}$ after normalization.

Use the rational approximation
of this projection in \eqref{eq:bothproj} with $\delta=\tau$
and averaging length $\lceil4(R_3+1)^2/\tau^2\rceil$.
The radius increase is at most $\tau$, the error increase
at most $2\tau$.

Since $R_3$ is polynomial in $x$, we
can take $R_3\le\mathcal T^{1/100}$ in the scale choice.
We check the size parameter $S$ for both projections below.
Choose $Jz\le\mathcal T^{1/1000}$, possible by the
polynomial count.
Then
\[
 D_3\le H'J(rz+E_3)\le H'\mathcal T,\qquad S=(H'\mathcal T)^2 .
\]
Indeed $W((g_t+s-r)_+)\le r(1.8-1)\le r$,
$e^\dagger\log2\le x^3+10\log\mathcal T+\log2\le z$ and
$E_3\le z$ eventually. Even at radius $\mathcal T^{1/10}$
the averaging length is
$\le\mathcal T^3$. Thus each projection adds height at most
$400\lambda\mathcal T^3(\mathcal T^{1/10}+1)\log S
\le\mathcal T^6\log S$, with $\lambda$ fixed. The heights
including the intermediate addition below stay below $S$.
The prime mass in \eqref{eq:bothproj} can be taken
$\ge S^{140}$ by the final choice in Section~\ref{sec:primes}.

Write $Q=2^{e^\dagger}$ and take independent uniform
$I$-tuples $B,D$ of sides $Q,q$ respectively.
Put
$A=B-\widetilde D\bmod Q$.
Write $y$ now for the exact
projection over the retained tuple.
Transport that tuple to
$A$ by a pattern permutation, carrying its rational approximant
by the same permutation.

For fixed $D=d$, translation by $-\widetilde d$ permutes
the entire $Q$-box. Thus for each $a,d$,
\[
 \Pr(A=a,D=d)=Q^{-I}q^{-I}.
\]
In particular $A$ is uniform and the triples $(A_i,B_i,D_i)$
are independent as $i$ varies. No independence of $A$ and $B$
is required.
Equivariance determines $y(A)$
independently of the extension, and every extension preserves
the approximation error, radius and height.
Denote the chosen
realizations on $A_i,D_i$ by $a_i(A_i),a_i(D_i)$ respectively.
With $Z(D)=\mathop{\boxplus}_i a_i(D_i)$ use
\[
 y'(D)=\Pi_D(y(A)\boxplus U(B)),\qquad
 \Pi_D(Z(D)\boxplus U(B))=Z(D).
\]
The second identity follows from \eqref{eq:jointfix} with
the constant map on the independent $B$ block,
since the invariant projection of $U(B)$ is zero.
Here $q\mathcal T^{10}\le Q\le2q\mathcal T^{10}$ and
$n\log5+c_S\log\mathcal T\le x^2\le\log q$ for every
fixed $c_S$ eventually. Thus the small-side lower bound
holds even with the layers extended by zeros to depth $n$,
since the logarithm of the reciprocal tolerance in
Section~\ref{sec:smallcell} is $O(\log\mathcal T)$.

Thus \eqref{eq:keeplarge}
applies, with $\log Q\le\mathcal T^{1/2000}$ by the
choice of $\mathcal T$.
On the products of the independent
pairs it gives an additional distance $\le\sqrt I\,\mathcal T^{-1/5}$
to the target on $D$, after projection.

Indeed the square of the distance between the two products with
$U(B)$ is the sum of the squared distances for the individual
triples, hence is at most $I\mathcal T^{-2/5}$. Replacing the
product on $A$ by $y(A)$ adds at most $\varepsilon_3\sqrt J$
to the distance, by contraction of addition on the joint space.
Projection onto $D$ is also contractive, whence
\[
 d(y'(D),Z(D))\le\varepsilon_3\sqrt J+\sqrt I\,\mathcal T^{-1/5}.
\]

For the arithmetic estimate put $\Delta=\tau/10$ and round
the transported approximant as in \eqref{rounding}, with error
$2\Delta$ and without increasing height.
Clip $U(B)$ at
$L=\Delta\lceil20\sqrt{Iz}\log\mathcal T/\Delta\rceil$
and use \eqref{eq:gaussianround} with spacing $\Delta$
and offset zero.

For a weight $X$ of $U(B)$ we have
$\sigma^2=I\log Q\le Iz$. If $\sigma>0$, then
\[
 \mathbb E(|X|-L)_+^2
 \le e^{-L^2/(4\sigma^2)}\mathbb E(X^2e^{X^2/(4\sigma^2)})
 \le 2^{3/2}Iz\,e^{-100(\log\mathcal T)^2}
 \le\tau^2/16 .
\]
For $\sigma=0$ the tail vanishes. Both inputs now have
weights in $\Delta\Z$.
With $R_*=R_3+\tau+2\Delta+L$ the added height
by \eqref{eq:arithbox} is at most
\[
 (3+4\sqrt3)\pi(\sqrt{Iz}+\Delta)+96R_*\log(2R_*/\Delta)
 \le\mathcal T^6\log S .
\]
Center after addition.
Since the input approximant and $U(B)$
were centered, this contributes at most the mean displacement
$3\Delta+\tau/4$ in radius, and decreases the distance to
the exact centered sum.
The radius is now $\le R_*+\tau
\le\mathcal T^{1/10}$ and the additional error is $\le\tau$.

Apply \eqref{eq:bothproj} again with $\delta=\tau$ and the
same rule for the averaging length, using the enlarged radius.
In the cumulative bounds below, $o$ measures absolute approximation
error and $\varepsilon$ the normalized distance to the sum of
the prescribed filtrations.
\[
\begin{array}{c|cc|cc}
 &D-D_3&R-R_3&o&\varepsilon\\ \hline
 \text{deletion}&\mathcal T^6\log S&\tau&
 o_3+2\tau&\varepsilon_3\sqrt{J/I}+u\\
 \text{restriction}&3\mathcal T^6\log S&
 \tau+100\sqrt{Iz}\log\mathcal T&
 o_3+7\tau&\varepsilon_3\sqrt{J/I}+2u
\end{array}
\]
In particular $3\mathcal T^6\log S\le 3\mathcal T^7\le H'$,
since $\log S=O_B(\log x)$ and $H'\ge\mathcal T^{14}$.
The radius remains polynomial in $x$.

Adding the $F$ zero functions contributes at most $F\sqrt{\tau}$ in
the last column by the norm bound in \eqref{eq:cellmoments}.
Finally compare the chosen realization with a prescribed one.
For two small-side realizations $\zeta_1(D_i),\zeta_2(D_i)$
choose a common direct realization $J_*$ on a fresh side $Q_*$
with
\[
 Q_*\ge\max(q\mathcal T^{10},Y_{\rm sc}^{3n}),\qquad
 \log Q_*\le\mathcal T^{1/1000}.
\]
Such a side exists since $\log q\le x^3$ and
$n\log Y_{\rm sc}=O_B(n\log x)$. Section~\ref{part:169}
gives the direct realization. For an independent uniform
$C$ of side $Q_*$, both flags $\zeta_j(D_i)\boxplus U(C)$
are within $\tau$ of $J_*(C+\widetilde D_i)\boxplus U(C)$
by \eqref{eq:cellsmall}. Thus by \eqref{eq:disjointmetric}
\[
 d(\zeta_1(D_i),\zeta_2(D_i))
 =d(\zeta_1(D_i)\boxplus U(C),\zeta_2(D_i)\boxplus U(C))
 \le2\tau .
\]
If the prescribed realization on side $q$ is itself direct,
the same bound follows from \eqref{eq:directsmall}, since
$\log q\le\mathcal T^{1/2000}$.
The joint input is uniform
and the sum of filtrations is nonexpanding in each argument.
Thus the total distance divided by $\sqrt{L_2}$ is at most
\[
 \frac{o_3+7\tau}{\sqrt{L_2}}+
 \varepsilon_3\sqrt{J/I}+2u+F\sqrt{\tau}
 +2\sqrt{L_2}\,\tau\le x^{-A}.
\]
Indeed $J/I=(r+1)/r\le2$ and $F\le L_2\le x^{a_4+1}$
for $N_0M_0\le x^{a_4}$. Since
$\mathcal T^{1/243}\ge x^{\lceil A\rceil+\lceil a_4\rceil+6}$,
\[
 \frac{o_3+7\tau}{\sqrt{L_2}}+2u+F\sqrt\tau+2\sqrt{L_2}\,\tau
 \le (10+3L_2)u\ll x^{-A-5}.
\]
The remaining term is $\le\sqrt2\,x^{-A-1}$.
Together with $3\mathcal T^6\log S\le H'$ this proves the claim.
\end{proof}

\subsection{Proof of the two exponent increases}\label{sec:grow}\label{part:35}
To prove \eqref{growexp} for the two ranges in
Section~\ref{part:33}, we transfer one unit of exponent at a time
from $s$ to $s+1$. The leading terms telescope. We bound the
accumulated errors before restoring the original amplitude.

In both applications $\log\mathcal T=O(\log x)$, $\Theta$ is
bounded below by a fixed positive power of $x$ and $m\ge1$. Put
\[
 W_s=\sum_\ell W(f_{\ell,s}),\qquad
 0=W_0\le W_1\le\cdots\le W_m\le m|\Lambda| .
\]
Only in this subsection $W_0$ denotes the weight at index zero.
We temporarily multiply all indicator layers by $A\in[1/2,1]$.

\paragraph{Transfer between two adjacent indices.}
Fix $s<m$ and put $q_-=2^{e_s}$, $q_+=2^{e_{s+1}}$.
Change the two sides to $q_-/2,2q_+$. Use the following bijection
from the new box to the old one. For representatives
$0\le l'<q_-/2$, $0\le u'<2q_+$, put
\[
 l=2l'+(u'\bmod 2),\qquad
 u=\lfloor u'/2\rfloor-l'-wl\pmod {q_+}.
\]
Indeed $l$ gives $l'$ and the parity, then $u+l'+wl$ recovers
$\lfloor u'/2\rfloor$ modulo $q_+$, hence exactly.
In particular $u'\equiv 2u+(2w+1)l\bmod 2q_+$.
For the interpolation use the shears
$(u,l)\mapsto(u+vl\bmod q_+,l)$, $v=1,\dots,k$.

The evaluation covector $(2w+1,2)$ is distinct projectively from
each $(v,1)$, since $2(w-v)+1\ne0$.
For $0\le w\le k$ and
$q_+\ge2kq_-$, each shear has a carry in $\{0,1\}$, and the
quotient of $2u+(2w+1)l$ by $2q_+$ is in $\{0,1,2\}$.
The finite random variables of these carries enter \eqref{eq:adjoutput}.

Use the interpolation in Section~\ref{sec:adjplane} with the
parameters below. For each $\ell$ the two truncations differ
by zero or one. The resulting array in \eqref{eq:adjres}
has the original layers except at a cell $j$ with
$f_{\ell,s+1}(j)=f_{\ell,s}(j)+1$. There, at digit
$f_{\ell,s}(j)$, the two entries in lower, upper order become
\[
 (\phi_j,A-\phi_j),\qquad
 \phi_j=H'e^{(j+1)\eta}/\lambda,\qquad
 0\le\phi_j\le 2H'/\lambda=\theta .
\]
Thus $z\mapsto\min((z-\theta)_+,A-2\theta)$ sends this pair to
$(0,A-2\theta)$ and has the same effect on the original pair
$(0,A)$.

The subtraction estimate \eqref{eq:adjsubtract}
and the cap calculation following it give the original truncations
at amplitude $A-2\theta$. In the leading term of the height estimate
each upper modulus increases by $\log 2$ and each lower one loses $\log 2$.
The step therefore contributes
\begin{equation}\label{adjacentcost}
 A H'(W_{s+1}-W_s)\log2+\mathcal E .
\end{equation}

We record the quantitative bounds for this arithmetic input.
Choose $c$ larger than the fixed exponents in
Section~\ref{sec:adjfinish}. For an individual transfer use
$\Theta^4$ as the bound on the current radius divided by $\sqrt J$.
Thus a loss of its $c$th power contributes $\Theta^{4c}$.
Put
\begin{align*}
 \theta&=\Theta^{-10},\quad
 \lambda=2H'\Theta^{10},\quad k=\lceil\Theta^{4c+20}\rceil,\quad t=\lambda/k,\\
 V&=\min(2^G/(2k),\mathcal T),\quad
 \varpi=\sqrt{10\log V/V},\quad o_1=\mathcal T^{-1/243},\\
 S_0&=(H'\mathcal T)^3,\quad S_1=\mathcal T^2,\quad
 z=(\Theta+2)\log 2+1,\quad
 a_*=\max(c_1,4c+20),\quad \epsilon_*=\Theta^{-a_*}/4 .
\end{align*}
The incoming distance error per $\sqrt J$ can be
required to be $\le\epsilon_*$. By Section~\ref{sec:adjfinish}
we can take
\begin{align*}
 \mathcal E={}&J\Theta^{4c}\big\{
 \lambda(\epsilon_*+\sqrt\varpi+\eta^{1/4}+\sqrt{o_1})
 +t+\sqrt{k\lambda H'\varpi}
 +(\lambda+H')\mathcal T^{-1/300}\big\}\\
 &+200 S_1^6\log S_0 .
\end{align*}
For radius, absolute rational error, distance error, decrease of
$U$ and increase of $\delta_1$, respectively, the allowances are
\begin{align*}
 &2000\sqrt{Jz}\log S_1,\qquad 100/S_1+30/t,\qquad
 \Theta^{4c}(\sqrt\varpi+\eta^{1/4}+\sqrt{o_1})+4o_1,\\
 &\log k+100\log\mathcal T,\qquad
 100(o+\mathcal T^{-1}/4)+5o_1+100/t+\Theta^4\sqrt\eta .
\end{align*}
The upper bound on the incoming absolute error here is
$o+\mathcal T^{-1}/4$. Resetting the exponent at zero, where
all layers vanish, contributes $S_1^6\log S_0$ with corresponding
allowances $S_1^{-1},2S_1^{-1},o_1,10\log\mathcal T,o_1$
by the projection at the end of Section~\ref{sec:adjfinish}.

\begin{lemma}[Successive transfers of the exponents]
Suppose\label{res:anPasses} $e'_0=e_0$, $e'_s\ge e_s$, $e_{s+1}-e_s\ge G+1$ and
$m^2\max_s e'_s\le\Theta$. Under the adjacent transfer and reset
bounds above, one can reach $e'$ with every active gap at least
$G$. Starting at amplitude one, the final amplitude and height
bound are respectively
\[
 A_*=1-2L_*\theta,\qquad
 \mathcal D(H',f,e',E)+L_*\mathcal E+P S_1^6\log S_0,
\]
where $P$ counts passes and $L_*$ counts transfers, $P\le L_*\le\Theta$.
\end{lemma}
\begin{proof}
For $S=m,m-1,\ldots,1$ perform $e'_S-e_S$ passes.
In each pass transfer a unit successively from $s$ to $s+1$
for $s=0,\ldots,S-1$, then reset exponent zero to $e_0$.
With $\mathbf e_s$ the coordinate vectors, the net change is
\[
 \sum_{s=0}^{S-1}(\mathbf e_{s+1}-\mathbf e_s)+\mathbf e_0=\mathbf e_S .
\]
Write $d$ for the exponent vector at the start of the pass.
Then $d_i=e_i$ for $i<S$ and $d_S\ge e_S$. Immediately before
the transfer at $s$, the vector is
\[
 d-\mathbf e_0+\mathbf e_s,\qquad
 d_{s+1}-d_s-1+\one_{\{s=0\}}\ge e_{s+1}-e_s-1\ge G
\]
where the second expression is its active gap. Thus the
temporary decrease affects only coordinate zero, and $e_0-1$
satisfies the required lower bound. Hence
\[
 P\le L_*=\sum_{S=1}^m S(e'_S-e_S)
 \le m^2\max_{S\le m}e'_S\le\Theta .
\]
With $A_s$ the amplitude immediately before transfer $s$ in
this pass, $0<A_s\le1$ and $W_{s+1}-W_s\ge0$. Thus
\[
 \sum_{s<S} A_s H'(W_{s+1}-W_s)\log2
 \le H'W_S\log2
 =\mathcal D(H',f,d+\mathbf e_S,E)-\mathcal D(H',f,d,E).
\]
Summing over the passes gives the asserted height bound.
Each transfer reduces the amplitude by $2\theta$, so throughout
the construction it is at least $1-2\Theta^{-9}\ge1/2$.
\end{proof}

\paragraph{Restoration of amplitude.}
With $A_*$ from Lemma~\ref{res:anPasses}, multiply by
$\kappa=A_*^{-1}$ as after \eqref{eq:adjsubtract}.
It multiplies the bounds by $\kappa$ and adds
$S_1^6\log S_0$ to height, $1/S_1$ to radius and absolute
error, $o_1$ to distance and translation error, and consumes
$10\log\mathcal T$ of the upper range.
Here $1\le\kappa\le1+4\Theta^{-9}$ and
$\mathcal D(H',f,e',E)\le 2H'J\Theta$ since
$m e'_s\le\Theta$ and $E\le\Theta$. To restore the target
observations on the smaller sides apply the scaling comparison
following \eqref{eq:smalladd} with scalar $A_*$ to the
amplitude-one array. On a direct side let $J_*,J_1$ realize
$A_*b,b$ on the same input $X$ at precision $e$.
Apply \eqref{eq:twicereduce} with constant index to
$J_*(X),A_*J_1(X)$. Scaling the second approximant preserves
the bounds on its radius, height and error since $A_*\le1$.
The exceptional sets here and in the two instances of
\eqref{eq:scalarname} have total weight at most $5e<1$.
At a common good prime take the same uniform residue $E$
obtained from full periods. By \eqref{eq:digitpair},
$Z_P(A_*b,E)=A_*Z_P(b,E)$, whence
\[
 d(J_*(X),A_*J_1(X))\le14e+(1+A_*)e
 \le16e\le\mathcal T^{-2/5}.
\]
By independence within each list and \eqref{eq:disjointmetric},
multiplication by $\kappa$ gives normalized error at most
$2\mathcal T^{-2/5}$ per list. Even for the three replacements
in the translation comparison,
$6\mathcal T^{-2/5}\le o_1$ for large $x$.

Here are sufficient inequalities for the error terms.
Write $B=a_*+4c+50$ with $c\ge1$. Impose
\[
 c_2\ge 20B,\qquad \eta\le\Theta^{-16B},\qquad
 \mathcal T\ge\max(\Theta^{20000B},J^{100000}),\qquad
 H'\ge\mathcal T^{40}.
\]
These are in addition to the lower bounds for the arithmetic
constructions. We may in particular impose $H'\ge\mathcal T^{c+40}$
so that $t\ge\mathcal T^{c}$, since $k\le\mathcal T$.
In the two applications $\Theta=n^4$ and
$\Theta=x^K$, respectively. Thus the mesh condition can be
imposed before bounding $J$ by a power of $x$. Since
$k\le2\Theta^{a_*}$, $2^G\ge\Theta^{c_2}$, for large $x$
\[
 V\ge\Theta^{16B},\qquad
 \sqrt\varpi+\eta^{1/4}+\sqrt{o_1}+\mathcal T^{-1/300}
      \le 4\Theta^{-3B},\qquad t\ge\mathcal T^{30}.
\]

For the first term use the decrease of $(\log v)/v$ for
$v>e$. In particular the sum of all the distance increments
before dilation is at most
\[
 \Theta(4\Theta^{4c-3B}+5o_1)=o(\epsilon_*) .
\]
The initial distance error is $\le\Theta^{-c_2}=o(\epsilon_*)$,
so every incoming distance bound holds, including during a pass.

In both applications $e_0=6n$ by Sections~\ref{sec:initial}
and~\ref{sec:shorten}. Each index receives at most one
temporary unit at a time. Only index zero can fall below
its initial exponent. Hence before and after each transfer
\[
 (6n-1)\log2\le\log q_i\le(\Theta+1)\log2<z,\qquad
 kVq_-\le 2^{G-1}q_-\le q_+/2
\]
where the last inequalities use the pair before transfer.
For the small sides take $p=5$ in Section~\ref{sec:smallcell}.
Both supports, including the one before shifting by $k_0$,
are inside $[1,1.8]$. For every fixed $C$ we have
\[
 (6n-1)\log2-(m+1)\log5-C\log\mathcal T\longrightarrow+\infty
\]
since $m\le n$ and $\log\mathcal T=o(n)$. Thus even
$\lfloor q_i/\mathcal T^{24}\rfloor$ satisfies the two
small-side lower bounds, since $\log(1/\tau)=O(\log\mathcal T)$
at the precision of Section~\ref{sec:highproof}.

For the auxiliary boxes, $n\log Y_{\rm sc}=o(\Theta)$ and
\begin{gather*}
 z+n\log Y_{\rm sc}=o(\mathcal T^{1/2000}),\qquad
 Jz\le\mathcal T^{1/1000},\\
 k\le 2\Theta^{a_*}\le\mathcal T^{1/10000},\qquad
 \lfloor\mathcal T^{1/100}\rfloor t\ge\lambda\ge16H'.
\end{gather*}
This gives the space for both auxiliary boxes in
Section~\ref{sec:auxsmall}.
In the first increase, where
\eqref{scalartranslate} must be preserved,
$L=3n\log Y_{\rm sc}$ and
$U\ge\mathcal T^{1/1000}/4$ even after the losses below.

For any fixed $C$, even at the last transfer,
\[
 z+L+\log k+C\log\mathcal T+20\Theta^4
 =o(\mathcal T^{1/1000})\le U .
\]
Here $20\Theta^4$ allows for the individual transfer scale.
The direct sides divided by
$\mathcal T^{22}$ in the cap calculation satisfy the
stronger side condition in Section~\ref{part:169}. Indeed
if $U_{\rm sc},B_1$ denote $U,B_1$ there, then
$Y_{\rm sc}/U_{\rm sc}^{B_1}\ge\mathcal T^{100}$ and
\[
 \left\lfloor Q/\mathcal T^{24}\right\rfloor
 \ge Y_{\rm sc}^{3n}/(2\mathcal T^{24})
 \ge Y_{\rm sc}^n U_{\rm sc}^{B_1(n+1)}
 \qquad(\log Q\ge L).
\]

Only the first side of that calculation uses the incoming
translation comparison, so its lower endpoint stays at $L$.

The initial absolute errors are $\mathcal T^{-3/4}$ and
$\mathcal T^{-3/5}$, respectively.
The absolute approximation error increases by at most
$\Theta(102/\mathcal T^2+30/t)=o(\mathcal T^{-1})$.
For the mixed term of $\mathcal E$ we have
\[
 \Theta^{4c}\sqrt{k\lambda H'\varpi}
 \ll H'\Theta^{4c+5+a_*/2-3B}=o(H'\Theta^{-10}).
\]
Also $S_1^6\log S_0=\mathcal T^{12}O(\log x)
=o(H'\Theta^{-10})$ for fixed scale powers. Thus
\[
 \Theta^{4c}\lambda\epsilon_*\le H'\Theta^{-10}/2,\qquad
 \Theta^{4c}t\le 2H'\Theta^{-10},\qquad
 \mathcal E\ll J H'\Theta^{-10}.
\]
The increase from rescaling and all error terms in height therefore
sum to $\ll JH'\Theta^{-8}\le JH'/\Theta$ eventually.
For the radius, after any number of transfers and resets,
the bound before dilation divided by $\sqrt J$ is at most
\[
 \rho+\Theta\big(2000\sqrt z\log S_1+1/(S_1\sqrt J)\big)
 \le\Theta+O(\Theta^{3/2}\log\mathcal T)\le\Theta^3/4 .
\]
This verifies the incoming radius hypothesis inductively. After
dilation the bound is at most
$\kappa\Theta^3/4+1/(S_1\sqrt J)\le\Theta^3$.
The upper range lost, including the last dilation, is at most
\[
 \Theta(\log k+110\log\mathcal T)+10\log\mathcal T
 =o(\Theta^3).
\]

After dilation the distance error is
$\le (1+4\Theta^{-9})\epsilon_*+o_1\le\Theta^{-c_1}$,
and the absolute error is
$\le (1+4\Theta^{-9})(o+\mathcal T^{-1}/4)+S_1^{-1}
\le 2o+\mathcal T^{-1}$.
The translation error after scaling is bounded by
\[
 2\delta_1+O\big(\Theta(o+o_1)+\Theta^5\sqrt\eta\big),
\]
using $\mathcal T^{-1}+1/t\le2o_1$. This gives
\eqref{growexp}. For an unfinished pass ending at $s$ the partial sum
of the main terms is at most $H'W_s\log2\le H'J$.
In particular the height used in every intermediate
projection is bounded by $4H'J\Theta$.

\subsection{How restriction to a short interval works}\label{sec:shorten}\label{part:36}
We restrict the arrays to a logarithmic interval of width $b$
and bound the loss in the height estimate of Section~\ref{part:33}.
The retained arrays have average mass at least $c_1'n$,
with $c_1'>0$ depending only on $b$.

Keep $H'$ as the horizontal scale and put
\[
 c_P=1/500,\qquad r=\lfloor c_Pm/2\rfloor,\qquad
 \gamma=\min(b/3,1/500),\quad u=7/5 .
\]
Thus $c_P^2n/4\le r\le n$ eventually and $b/5\le\gamma\le b/3$.
The lower bound for $f_\ell$ is verified in Section~\ref{sec:initial}.

\paragraph{A common linear function.}
For $m-r\le s\le m$ set $g(k)=(f_\ell(k)+s-m)_+$.
Make $N_1$ copies for each $(\ell,s)$, with the
multiplicity $N_1$ determined below. Denote the
resulting index set by $\Phi$. For $0\le i\le r$ take
\begin{equation}\label{commonlinear}
 P_i(j,k)=\one_{j<g(k)}
 \frac{(r-i-j-(i+j+1-g(k))_+)_+}{r}.
\end{equation}
They satisfy
$P_i(j,k)\le r(P_i(j,k)-P_i(j+1,k))$ since each positive
entry drops by at least $1/r$ at the next digit. They vanish off
$[1.33,1.47]$. Every mesh cell meeting the interior of
$[u(1-\gamma),u(1+\gamma)]$ lies in $u[1-1/400,1+1/400]$
for sufficiently small $\eta$. Here $g\ge c_Pm-r\ge r$ and
\[
 P_i(j,k)=(1-(i+j)/r)_+ .
\]
Indeed when $i+j<r$ the extra subtraction in \eqref{commonlinear}
is zero. Thus all $\Phi$ have the same layers on the central interval.

\paragraph{The intermediate function at height $1/2$.}
We spell out the transformation giving \eqref{commonlinear}
using Sections~\ref{sec:midtransfer} and~\ref{sec:tight}.
Write $e_{\rm side}$ for the
common exponent on the nonzero truncations.
Use the local exponent $A_1=30(Kc'_2+4)+40$ specified below,
with $K,c'_2$ from Section~\ref{part:33}. Take
$\epsilon_1=x^{-A_1}$, $\kappa=\lceil\epsilon_1^{-2}\rceil$ and
$k_-=\lfloor\log\epsilon_1/\eta\rfloor$.

The indices retained
are precisely the last $r+1$ truncations of each $\ell$.
First project away the zero truncation as in
Section~\ref{sec:savebox}. On the $m$ positive indices per
family take $N_0\kappa$ copies and apply
Lemma~\ref{res:sraydelete} to $1\le s<m-r$.
The retained arrays $\one_{j<g(k)}$ at exponent $e_{\rm side}$
have extra error parameter at most
\[
 X_1=C\frac{m+1}{r+1}
 (E_1+n^2+\varepsilon'n(e_{\rm side}\log2)^2+1)
 \ll E_1+n^2 .
\]
Here $N_0$ denotes only the first repetition count in
Section~\ref{sec:savebox}, distinct from the number of arrays
in \eqref{exactquant}. The ratio of the original number of
entries to the retained number before repetition is
$(m+1)/(r+1)=O(1)$. Thus projection and deletion together
multiply the normalized errors by at most
$\sqrt{(m+1)/(r+1)}$, apart from the additive errors in
Lemma~\ref{res:sraydelete} and \eqref{eq:directsmall}.
For the retained positive indices we have
\[
 \varepsilon'n(e_{\rm side}\log2)^2
 \le 4n^{3-C_3}T^6=o(n^2)
 \qquad(C_3\ge4,\ n\ge x^\vartheta).
\] In particular the loss in restricting the
list occurs on the error term. Dropping the other indices
from a bound for the whole list without a subtraction would
not give this estimate.

Write $y$ for the resulting equivariant filtration. On $r+1$
columns put $Y(A)=\boxplus_{i=0}^r(r-i)y(A_i)$.
For the new, smaller box $X$ and an independent uniform box
$A$ at the old side, form the three flags
\[
 Z_v(X)=\Pi_X\left(
 Y(A+T_v\widetilde X)\boxplus
       \mathop{\boxplus}_{i<r}\mathcal F(A_0,\ldots,A_i)\right),
 \qquad v=\infty,-2,-1 .
\]
Here $T_\infty$ reverses coefficients and $T_v$ at a finite
$v$ sends $P$ to $P(\,\cdot+v)$.
The sum inside $Y$ is
reduced modulo the old side.
Projection makes the answer
independent of the choice of $A$, by the pattern permutation
fixing $X$ as in \eqref{eq:boxchange}.

Put $\varpi=2H'/5$.
Clip and round down
$4\varpi Z_\infty,3\varpi Z_{-2},3\varpi Z_{-1}$ as in
Section~\ref{sec:initial}.
Interpolate the resulting data
at $0,1,2$, evaluate at infinity, center and divide by
$10r\varpi$.

Only the rounded weights
need be integral.
The height estimate \eqref{eq:midcost} multiplies the old
leading term by
\[
 \frac{10\binom{r+1}{2}}{10r}=\frac{r+1}2 .
\]
The comparison \eqref{eq:midreturn} identifies the output,
to normalized error $O(\epsilon+r^2o)+O(\Theta_1^{-A_0})$,
with the array
\[
 B_i(j,k)=\one_{j<g(k)}
 \frac{5r+(r-i-j)_+-(i+j+1-g(k))_+}{10r},
 \quad 0\le i\le r ,
\]
where $\epsilon,o$ are the current distance and rational
approximation errors. Here $\Theta_1$ is the auxiliary scale
of that comparison, taken at least $x$, and $A_0=A_1+4$.
The displayed numerator on $j<g(k)$ is positive since the
last term is at most $i$.

For fixed $k$ the involution
$(i,j)\mapsto(r-i,g(k)-1-j)$ on
$[0,r]\times[0,g(k)-1]$ interchanges the two positive parts.
Hence
\[
 \sum_{i=0}^r\sum_{j\ge0}B_i(j,k)=\tfrac12(r+1)g(k).
\]
The new weight therefore accounts for the entire leading
factor in the height estimate. At the new exponent $e'$ the
loss from replacing $e_{\rm side}$ by $e'$ in the leading term
is $O(H'n^2)$ per entry, since $0\le e_{\rm side}-e'\le4n$.
The order comparison \eqref{eq:midupper} uses the full partition with coefficient $1/2$ plus half the realization of
\[
 \begin{cases}
 \one_{j<r}&k_-\le k<0,\\
 (r-i-j)_+/(5r)&0\le k<\lceil\log2/\eta\rceil,\\
 0&\text{otherwise}.
 \end{cases}
\]
The additional error from the left endpoint is $O(r^3
\sqrt{\epsilon_1})$. The resulting extra term per entry
in units of $H'$ is $O(X_1+n^2)$.

Now cut at $1/2$ using \eqref{eq:midsecond} with $N'$ copies,
then apply \eqref{eq:midcap} and take $N''$ copies. Indeed
\[
 10(B_i(j,k)-1/2)_+
 =\one_{j<g(k)}
 \frac{((r-i-j)_+-(i+j+1-g(k))_+)_+}{r}=P_i(j,k).
\]
The equality still holds when $i+j\ge r$ since then both
positive parts at the outer level vanish. The upper comparison
on nonnegative cells becomes $(1-(i+j)/r)_+$.
The first operation changes the exponent by at most $n$
and the error parameter $X$ to at most $C(X+n^2)$, the second
retains the exponent and gives at most $C(X+1)$ for its own
input parameter $X$. Thus $N_1=N_0\kappa N'N''$ and the
extra term is $O(E_1+n^2)$.

The auxiliary size choice takes $A_0=A_1+4$ in \eqref{eq:midupper}
and keeps the four repetition counts polynomial in $x$. It
allows $2^{e'}3^r(r+1)\mathcal T^{10}\le2^{e_{\rm side}}$,
the gap for the three coefficient transformations. For the
translation range allow the loss
\[
 O\big((e_{\rm side}+e')\log2+n^2+n\log\mathcal T\big).
\]
Indeed separating the $r+1$ Taylor coordinates can introduce an error of
$O(r+\log\mathcal T)$ in logarithmic size per coordinate.
Since $e_{\rm side}=O(nT^3)$ and $U'\ge\mathcal T^{1/1000}/4$,
at least $U'/2$ remains after increasing the exponent in
$\mathcal T$. The rational approximation error through all
four repetitions is estimated below. The endpoint error is
$O(x^{3-A_1/2})=o(x^{-A_1/3})$ for $A_1>18$.

\paragraph{Real layers on that interval.}
Put $J=\lceil60r/\gamma\rceil$, $D=J+2r$,
$\theta=(2-\gamma/2)J/(3D)$ and
$v_k=e^{(k+1)\eta}/u$. For $0\le l\le J$ define
\begin{align}
 F_l(z,v)&=\frac z2+\frac{J/2-l}{3D}
                     (6\min(z,v)-3z-2v)_+,\label{foldprofile}\\
 Z_l(\nu,k)&=\big(F_l((1-\nu/r)_+,v_k)-\theta\big)_+
       \one_{\{u(1-\gamma)\le e^{k\eta},\ e^{(k+1)\eta}\le u(1+\gamma)\}} .
 \notag
\end{align}
The normalization follows from \eqref{eq:foldeq} with
$L=uH'$, $\mu=Lv$ and $g_j=Lz$. The slopes in $z$ are $1/2$ and $1/2\pm(J/2-l)/D$, all
nonnegative. Hence $Z_l$ decreases in $\nu$ and vanishes for
$\nu\ge r$. Since the positive part inside \eqref{foldprofile}
is at most $z$, also $0\le Z_l\le1$ for the arguments in use.

Choose a power of two $D_0=2^{h_0}$ and set
\[
 g_{l,p}(k)=\#\{\nu<r:p+1\le D_0Z_l(\nu,k)\},
 \qquad 0\le p<D_0,\quad N_0=(J+1)D_0 .
\]
Decreasing order gives, for every $i,j\ge0$,
\begin{equation}\label{exactquant}
 \frac1{D_0}\sum_{p<D_0}\one_{j<(g_{l,p}(k)-i)_+}
 =\frac{\lfloor D_0Z_l(i+j,k)\rfloor}{D_0}.
\end{equation}
Thus a shift in the digit index commutes with the truncation,
and the rounding error is less than $1/D_0$.

\begin{lemma}[Mass on the shortened interval]
For\label{res:anShortMass} the arrays $g_{l,p}$ above, assume
$0<b\le1/100$, $r,D_0\ge10^6/b$ and
$0<\eta\le b^2/10^6$. Set $k_0=\lceil\log(u(1-\gamma))/\eta\rceil$.
Then $0\le k_0\eta\le1$, and
\[
\begin{gathered}
 g_{l,p}(k)>0\ \Longrightarrow\
 0\le(k-k_0)\eta<(k-k_0+1)\eta\le b,\\
 \frac{\eta}{N_0}\sum_{l,p,k}g_{l,p}(k)\ge10^{-10} b^4 r .
 \end{gathered}
\]
\end{lemma}
\begin{proof}
We have $0<\log(u(1-\gamma))\le k_0\eta\le\log u+\eta<1$.
For $g_{l,p}(k)>0$ the full-cell condition in \eqref{foldprofile} gives
\[
 k\ge k_0,\qquad
 (k-k_0+1)\eta\le\log\frac{1+\gamma}{1-\gamma}\le3\gamma\le b .
\]

Full cells inside $u[1-\gamma/20,1+\gamma/20]$ have total
logarithmic length at least $\gamma/10-2\eta\ge\gamma/20$.
Take $l\le\gamma J/20$ and $\nu\le\gamma r/20$ on these cells.
Then $z=1-\nu/r\ge1-\gamma/20$ and
\[
 6\min(z,v_k)-3z-2v_k
 =\min(3z-2v_k,4v_k-3z)\ge1-\gamma/4 .
\]
Consequently
\begin{align*}
 3D(F_l(z,v_k)-\theta)
 &\ge J\left(\tfrac32(1-\gamma/20)+
        (\tfrac12-\gamma/20)(1-\gamma/4)-2+\gamma/2\right)\\
 &\ge J\gamma/4 .
\end{align*}
Since $D\le(1+\gamma/30)J$, this exceeds $3D\gamma/70$.
The fractions of indices satisfying $l\le\gamma J/20$ and
$p+1\le D_0\gamma/70$ are respectively
\[
 \frac{\lfloor\gamma J/20\rfloor+1}{J+1}\ge\frac{\gamma}{40},
 \qquad \frac{\lfloor D_0\gamma/70\rfloor}{D_0}\ge\frac{\gamma}{140}.
\]
Each such pair contributes at least $\gamma r/20$ on these cells. Thus
\[
 \frac{\eta}{N_0}\sum_{l,p,k} g_{l,p}(k)
 \ge\frac{\gamma^4 r}{20\cdot40\cdot140\cdot20}
 \ge10^{-10} b^4 r\ge10^{-10}b^4c_P^2 n/4 .
\]
We may therefore take $c_1'=10^{-10}b^4c_P^2/4$.
\end{proof}

\paragraph{Bounds for the three changes of arrays.}

For any family of layers $P$ let
$\mathcal W(P)$ denote the sum of their $W$-weights over all
digits and indices, and $|P|$ the number of indices before
summing over digits. With the exponents $u_0,u_1$ of
Section~\ref{sec:midtransfer}, take $e'=e_{\rm side}-4n$,
$b_0=2^{e'-n}$ and $W_1=2^{e'-(2L+2)n}$, where $L$ is
the fixed integer of Lemma~\ref{res:powUpper}. Thus
\[
 u_0=\log_2 b_0=e_{\rm side}-5n,\qquad
 u_1=\log_2 W_1=u_0-(2L+1)n .
\]
Indeed $3^r(r+1)\mathcal T^{10}\le2^{4n}$ since $r\le n$
and $\log\mathcal T=o(n)$. We obtain \eqref{commonlinear}
on a box of side $2^{u_0}$ with
\[
 0\le e_{\rm side}-u_0\le Cn,\quad
 0\le u_0-u_1\le Cn,\quad
 D_P\le H'\mathcal W(P)u_0\log2+C H' |P|(E_1+n^2).
\]
The comparison is on the smaller modulus $2^{u_1}$,
with the translation inequality up to $U'/2$. The translation and order
errors are $\le C\delta'_1+x^{-A_1/3}$, and the normalized
distance error is $\le C\varepsilon'+x^{-A_1/3}$.

Set $A''=Kc'_2$ for the accuracy $x^{-A''}$ in the second
increase. Locally in this calculation write $A=|A''|+4$,
$A_1=30A+40$. Take $A'\ge A_1$ and $C_3=4$.
The two errors in translation and order are thus
$\le x^{-A_1/4}$. With $\mathcal W$ computed for the actual
output layers, the interpolation and cut below give
$Z_l(i+j,k)$ with
multiplicity $|\Phi|N_2$, at exponent $u_2=u_1-3J-9n$, and
\[
 D_Z\le H'\mathcal W(Z)u_2\log2+C' H' |Z|(E_1+n^2),
 \quad \epsilon_Z\le\sqrt{C'n(2x^{-A_1/4}+\sqrt\eta)} .
\]
Since $C\varepsilon'\le Cn^{-4}\le n^{-3}$ eventually and
$u_0=O(nT^3)$, the incoming precision satisfies
\[
 (C\varepsilon'+x^{-A_1/3}+\sqrt\eta)n u_0^2
 \ll T^6=o(n^2).
\]
The dyadic division in \eqref{eq:dyadresult} converts these real layers
to the truncations in \eqref{exactquant}, at exponents
$6n+(G'+1)s$ and multiplicity $M_0=|\Phi|N_2N_3N_4$.

Its extra error parameter is at most
$C''(C'(E_1+n^2)+n^2)$ and the distance error at most
\[
 D_0(\epsilon_Z+\eta)+\sqrt{n/D_0}+3\eta .
\]
For $x^{2A+2}\le D_0\le 2x^{2A+2}$ and $\eta\le x^{-A_1}$,
the first two contributions satisfy
\[
 D_0(\epsilon_Z+\eta)\ll_b
 x^{2A+5/2-A_1/8}=x^{-7A/4-5/2},\qquad
 \sqrt{n/D_0}\le x^{-A-1/2}.
\]
Thus the distance is at most $x^{-A''}$ eventually.
Since $u_2=O(nT^3)$, multiplication by $n(u_2\log2)^2$
gives $O_b(n^2 x^{1/2-A}T^6)=o(n^2)$. Also
$6n+(G'+1)r+3n\le u_2$ because $J=O_b(n)$,
$G'=O(T)$ and $u_2\asymp nT^3$.

Take $\Theta=x^{a+A_1+2A+10}$, where $x^a$ bounds
$|\Phi|,\eta^{-1}$, the radius at \eqref{commonlinear} and $D_P/H'$.
Such an $a$ exists by Section~\ref{sec:midtransfer} and the
preceding height bound. Thus $|\Phi|(r+1)(J+1)$, $D_0$ and
$u_0$ are all $\le\Theta$ eventually. The three multiplicities are
\[
 N_2=\lceil\Theta^{450}\rceil,\quad
 N_3=\lceil(\Theta^{2100})^{300}\rceil,\qquad
 N_4=\lceil(\Theta^{2100})^{700}\rceil .
\]

The mesh is chosen before $a$. In addition to the earlier mesh
conditions take $\eta\le x^{-A_1-2}$. If a bound $\eta\le z^{-c}$
is needed for a fixed $c>0$ and $z=O(nT^3)$, impose also
$\eta\le x^{-2c}$, since $nT^3=o(x)$.
In particular the errors $O(n^3\sqrt{\eta})$ are
$o(x^{-A_1/3})$, and $D_0\sqrt{n\sqrt{\eta}}=o(x^{-A})$.
The scale exponent in $\mathcal T\ge x^c$ may then depend on $a$.

To track absolute approximation error, let $o_P$ be the error
after forming \eqref{commonlinear}.
We have $o_P\le
\mathcal T^{-13/20}$ by the calculation after \eqref{eq:midcap}.
At \eqref{eq:foldheight} put $\varpi=uH'D$ in place of
the earlier $2H'/5$. Lemma~\ref{res:spowClip} bounds the absolute
error by $\sqrt{J+1}\,o_P+\mathcal T^{-2}+3/\varpi$.

The cut, deletion and recovery each add $O(\mathcal T^{-9/10})$
apart from the factor $\sqrt{N_2}$ in replication.
For dyadic
division use $o_{j+1}\le2o_j+\mathcal T^{-1}$, for a total
factor $D_0$.
With the last two replications this gives
\begin{align*}
 o_Z&\le\Theta^{300}(\mathcal T^{-13/20}+\mathcal T^{-9/10}),\\
 o_{\rm out}&\le\Theta^{210000}\sqrt{N_3N_4}
 (o_Z+\mathcal T^{-9/10})\le\mathcal T^{-3/5}.
\end{align*}
To check the last absorption explicitly, impose also
$\mathcal T\ge\Theta^{3\cdot10^9}$, after fixing $\Theta$.
Writing $S=\Theta^{2100}$ gives
\begin{align*}
S^{300}&\le N_3\le 2S^{300},&
 S^{700}&\le N_4\le 2\Theta^{1470000}\le\mathcal T^{1/2000},\\
 \sqrt{N_3N_4}&\le2\Theta^{1050000},&
 o_{\rm out}&\le6\Theta^{1260300}\mathcal T^{-13/20}
                 \le\mathcal T^{-3/5}.
\end{align*}

In particular $o_Z\le\mathcal T^{-3/5}$ as required for
the second application. The other size requirements
\[
 ru_2\le D_0,\qquad
 100(h_0+1)\log(H'\mathcal T)+(100\log\mathcal T)^2\le n
\]
hold eventually, since $ru_2=O(n^2(\log x)^3)$,
$h_0+\log(H'\mathcal T)=O(\log x)$ and
$x^\vartheta\le n\le x^{0.95}$.
All multiplicities are polynomial in $x$, and the
extra term can be enlarged to $C_C(E_1+n^2\log n)$ as claimed.

\paragraph{Preservation of the leading term.}
We give the details of the two passages from $P$ to $Z$ and
from $Z$ to the integer truncations. The weight of an array
is the linear functional
\[
 W(K)=\sum_{j,k}K(j,k)(e^{(k+1)\eta}-e^{k\eta}).
\]

In particular $W(K)=O(n)$ for each bounded array used here.
In the next formulas the indices of $P$ are $(\phi,i)$ and
those of $K$ are $(\phi,i,l)$, with $\phi\in\Phi$,
$0\le i\le r$, $0\le l\le J$.

First form $K_l(j,k)=F_l(P_i(j,k),v_k)$. For fixed $v,z$,
\[
 F_l(z,v)+F_{J-l}(z,v)=z,\qquad
 \sum_{l=0}^J\frac{J-l+r}{D}=\frac{J+1}{2}.
\]
Consequently $\mathcal W(K)=(J+1)\mathcal W(P)/2$ exactly.
For the order comparison use $K'_l=K_l$ on the full central
cells. On the other cells from $k_-$ to $\lceil\log2/\eta\rceil-1$
take $(2-4\gamma/5)J/(3D)$ for $j<r$, zero otherwise,
and extend by zero.

\begin{lemma}[Equality after truncation]
For\label{res:anExcess} the preceding $K_l,K'_l$ and $\theta$, with $6r\le\gamma J$
and sufficiently small $\eta$ relative to $\gamma$, we have
\begin{equation}\label{eq:twoexcess}
 (K_l-\theta)_+=(K'_l-\theta)_+=Z_l(i+j,k).
\end{equation}
\end{lemma}
\begin{proof}
On the full central cells $P_i(j,k)=(1-(i+j)/r)_+$ by
\eqref{commonlinear}, so both identities follow from
\eqref{foldprofile}. On every other cell
\[
 K'_l\le (2-4\gamma/5)J/(3D)
       =\theta-\gamma J/(10D).
\]
For $K_l$ use monotonicity in $z$ and the maximum at $l=0$.
Outside the
central cells either $v_k>1+\gamma$ or
$v_k<(1-\gamma)e^\eta\le1-9\gamma/10$, eventually.

In the first case $(6\min(1,v_k)-3-2v_k)_+\le1-2\gamma$,
and in the second it is at most $1-36\gamma/10$. Hence
\[
 F_l(z,v_k)\le\frac12+\frac{J(1-2\gamma)}{6D}
 =\theta-\frac{\gamma J-6r}{6D}\le\theta.
\]
This proves the same support assertion after cutting a mesh cell
at an endpoint.
\end{proof}

Set
\[
 e=u_0-3J-2n,\quad e_x=e-2n,\quad
 e_b=u_1-3J-4n,\quad e_c=e_b-4n,\quad u_2=e_c-n .
\]
The interpolation estimate of Section~\ref{sec:foldmask} produces $K$
at $e$ and the order comparison with $K'$ at $e_b$. Its term
is at most
\[
 D_K=\frac{J+1}2 D_P+O_b(H'|K|D(r+1)).
\]
Write $\delta,\delta_1,\epsilon$ for the incoming normalized
errors in translation, order and distance. With $d=|K|$,
the error $\rho$ of Proposition~\ref{res:powArrays} satisfies
\[
 \frac{8\rho}{\sqrt d}
 \ll\eta\sqrt{n(1+A_1T)}+\mathcal T^{-1/8}=o(\sqrt\eta).
\]
Thus \eqref{eq:foldorder} and \eqref{eq:folddistance} give
normalized errors at most $\delta+\sqrt\eta$,
$8\delta_1+\sqrt\eta$ and $\epsilon+\sqrt\eta$, respectively.
Use Lemma~\ref{res:anExcess} in the splitting estimate
\eqref{eq:cutorder}. This adds $H'$ to the bound,
replaces each of the first two errors $d$ by $2d+\eta$ and
adds $\eta$ to the third. Indeed the four required gaps are
\[
 e-e_x=2n,\quad e-e_b=u_0-u_1+2n,\quad
 e_x-e_c=u_0-u_1+4n,\quad e_b-e_c=4n.
\]
Also $1/\mathcal T\le\theta\le1$ eventually, and
$e_c\asymp nT^3$ dominates $n(1+|k_-|\eta)$ since
$|k_-|\eta\le A_1T+\eta$.

Write $L=\min(K,\theta)$ entry by entry and let $Z^0$ be the
list before replication. Apply Lemma~\ref{res:sraydelete}
to the $N_2$ copies of the pair on sides $2^e,2^{e_x}$,
deleting the first component $L$. The two comparisons
\eqref{eq:cutorder} concern the second component alone
and retain their absolute bounds on the repeated list.
In Proposition~\ref{res:powRecovery} the three side exponents
are $e_x,e_c,u_2$. Indeed
\[
 e_x-e_c=u_0-u_1+4n,\qquad e_c-u_2=n,\qquad
 2^n\ge\mathcal T^{20}
\]
eventually. The modulus of continuity after replication is
bounded as in Section~\ref{sec:savebox}. Deletion and
\eqref{eq:sideback} therefore give
\begin{align*}
 D_Z\le{}& N_2\{D_K+H'-H'\mathcal W(L)e\log2\\
 &\hspace{29mm}{}+O_b(H'|K|(n^2+(\epsilon+\sqrt\eta)n(e\log2)^2))\}+H'.
\end{align*}

Here $e_c+n\le e_x$, $u_2+n=e_c$ and $u_2\ge5n$ eventually.
The number of remaining entries is $m_Z=N_2|K|$, polynomially
bounded in $x$. Thus $m_Z\le\mathcal T^{1/1000}$ and
$\mathcal T^{-1/4}=o(\eta)$ by the choice of scale.
The support after the cut is contained in the interval of
logarithmic length at most $b$ of Lemma~\ref{res:anShortMass}.
The lower comparison in \eqref{eq:cutorder} holds from
$Q_i=2^{e_x}\mathcal T^{10}$ onwards in the admissible range.
Its upper logarithmic endpoint still exceeds $\mathcal T^{1/2000}+
e_x\log 2$, since $U'/2\ge\mathcal T^{1/1000}/8$ and the
additional loss is $O((J+1)(J+\log\mathcal T))$.
With $d_1,d_2$ the two updated normalized comparison errors,
\eqref{eq:sideback} bounds the normalized distance by
\[
 \frac{\sqrt{30m_Zn(d_1+d_2+\eta)}}{\sqrt{m_Z}}
 =\sqrt{30n(d_1+d_2+\eta)} .
\]
The coefficient of $\log2$ remaining per repetition is
controlled by
\[
 \mathcal W(K)u_0-\mathcal W(L)e
 =\mathcal W(Z^0)u_2+
  (u_0-u_2)\mathcal W(Z^0)+(u_0-e)\mathcal W(L).
\]
The two differences are $O_b(n)$, so the last two terms
are $O_b(|K|n^2)$. This gives the claimed height and
distance estimates for $Z$.

For the final step let $\mathcal A$ be the list of integer
truncations, before $N_3,N_4$ repetitions.
Apply
\eqref{eq:dyadresult} at $D_0=2^{h_0}$.
Write $e'$ now for the exponent after division,
$u_2-n\le e'\le u_2$. The height is at most $D_0(D_Z+H')$
and the normalized distance at most
$\epsilon_0=D_0(\epsilon_Z+\eta)+\sqrt{n/D_0}$.

Indeed in each stack $\min(1,(D_0Z-p)_+)$ at most one
entry is strictly fractional.
The squared loss on dropping it
is at most one per stack, giving the last term in normalized
distance.
By \eqref{exactquant}, $|\mathcal A|=D_0|Z|$.
There are at most $r$ digits per entry and the cell lengths
in the variable $e^{k\eta}$ sum to at most $2u\gamma$. Hence
\[
 0\le D_0\mathcal W(Z)-\mathcal W(\mathcal A)
 \le 2u\gamma r|Z|\ll n|Z|.
\]
Hence $D_0u_2\mathcal W(Z)-e'\mathcal W(\mathcal A)
\ll |\mathcal A|(n^2+nu_2/D_0)\ll|\mathcal A|n^2$.

Give entry $\alpha$ its exponent $f_\alpha=6n+(G'+1)s$
where $s=r-i$. In \eqref{eq:saveheight} the amount subtracted
per repetition is precisely
\[
 H'\log2\sum_{\alpha\in\mathcal A} W(\alpha)(e'-f_\alpha).
\]
The new error in height per repetition is
$O(H'|\mathcal A|(n^2+\epsilon_0 n(e'\log2)^2))$,
and the distance error increases by $2\eta$.
Finally
the replication estimate of Section~\ref{sec:savebox}
multiplies the resulting bound by $N_4$, adds at most $H'$
and contributes at most $\eta$ in normalized distance.

Its radius bound is $n\sqrt{N_4N_3|\mathcal A|}$.
This yields the leading term
$H'N_3N_4\log2\sum_\alpha W(\alpha)f_\alpha$ and the
error claimed above.
All these estimates use the common
precision and multiplicity choices just specified.

\section{The initial family of polynomial flags}\label{split:initialfamily}
The two increases of exponents in Section~\ref{sec:grow} require
an initial family of polynomial flags. We obtain the upper
comparison from the local pairing in Section~\ref{sec:pairflags}.

\subsection{Construction of the initial family}\label{sec:initial}\label{part:37}
We construct the initial arrays $f_\ell$ for which the
central cells have the common lower bound used in
Section~\ref{sec:shorten}. In \eqref{foldprofile} take
\[
 \gamma=1/20,\qquad r=n,\qquad J=1200n,\qquad D=1202n .
\]
Retain precisely the indices
\begin{equation}\label{centralindices}
 0\le l\le3n,\qquad 1\le p+1\le D_0/1400 .
\end{equation}
The resulting $g_{l,p}$, with repetitions, are the $f_\ell$,
and $m=n$.
The outer support is $[1.33,1.47]$.
For a full cell
in $(7/5)[1-1/400,1+1/400]$ and $\nu<n/500$, the calculation of
Section~\ref{sec:shorten} gives $Z_l(\nu,k)\ge\gamma/70=1/1400$
for all the retained $l$.

Indeed $D=(1+\gamma/30)J$. Thus by \eqref{centralindices},
\[
 p+1\le D_0/1400\le D_0 Z_l(\nu,k)\qquad(0\le\nu<n/500),
\]
whence
\[
 f_\ell(k)\ge\#\{\nu\in\Z:0\le\nu<n/500\}=\lceil n/500\rceil.
\]
We now bound these arrays simultaneously.

\paragraph{The polynomial maps.}
Let $C_1>0$ be the initial exponent for the distance error and
$A>0$ the exponent for translation. For this calculation put
\[
 C_0=8C_1+28,\qquad a_0=2C_0+8,\qquad
 \epsilon=n^{-a_0},\qquad \kappa=\lceil\epsilon^{-2}\rceil ,
 \qquad I=\{1,\ldots,\kappa\}\times\{0,\ldots,n\}.
\]
From here through Section~\ref{sec:flagcompare} we write $d=|I|=(n+1)\kappa$.
The same $d$ bounds the number of entries in the degree
restrictions below.
Use Lemma~\ref{lem:threeflags} to choose a nonempty finite set
$\mathcal E\subset\Z^I$.

Choose $N$ as below with $\log N=O(n\log n)$ and take
$(E,X)$ uniform on $\mathcal E\times(\Z/N\Z)^I$. Then
\[
 Z=NE+\widetilde X,\quad X=Z\bmod N,\quad
 E=(Z-\widetilde X)/N,\quad \|Z\|_\infty\le N(1+d^2 C^n).
\]
In particular $(E,X)\mapsto Z$ is injective.

For each family of $Z$ form $P(X)=\sum_{i=0}^n Z_i X^i$.
Use the coefficient vectors of
\[
 X^nP(1/X),\qquad P(X-2),\qquad P(X-1).
\]
In the last two cases the coefficient at $i$ is
$\sum_{j=i}^n\binom ji v^{j-i}Z_j$, $v=-2,-1$.
For each vector sum the partition filtrations of the observations
of all families through degree $i$, $0\le i<n$.

Denote the three sums
by $Y_\infty,Y_{-2},Y_{-1}$.
Interpolate
the data $4\varpi Y_\infty,3\varpi Y_{-2},3\varpi Y_{-1}$
at $0,1,2$ and evaluate at infinity, where
$\varpi=2H'/5$.
Clip at radius $R$ and round down before
interpolating, then center the evaluation and divide by
$\varpi$, as in Section~\ref{sec:polyshift}.

Apply subtraction at $5n$ as in Section~\ref{sec:ratcut}.
Write $Y_*$ for this filtration.

\paragraph{The two comparisons for the linear layers.}
For $0\le i\le n$ the intended function is
\[
 P_i(j,k)=(1-(i+j)/n)_+
 \one_{\{6/5\le e^{k\eta},\ e^{(k+1)\eta}\le8/5\}}.
\]
The comparison from
above uses
\[
 \widehat P_i(j,k)=
 \begin{cases}
 \one_{j<n}&\lfloor\log\epsilon/\eta\rfloor\le k<0,\\
 (1-(i+j)/n)_+&0\le k<\lceil\log2/\eta\rceil,\\
 0&\text{otherwise}.
 \end{cases}
\]
For two observations write $\xi\preceq_\delta y$ for the
translation inequality \eqref{scalartranslate} with right side
$\delta$ and with the action on the first input specified in each
case. Thus the order is significant. In the
comparison with $Y_*$ on the right, a uniform large input is
translated by $Z$. With $Y_*$ on the left, translate $X$ and
keep $E$ fixed.

Let $\Theta\ge x$ be a sufficiently large fixed power of $x$,
$A_b=A+C_0$ and $v_j=\mathcal T^{-1/3^j}$.
We use two comparisons.
\begin{enumerate}
\item For a dyadic modulus $Q$ with $\log Q$ between $3n\log Y_{\rm sc}$ and
$9\mathcal T^{1/1000}/20$, Section~\ref{sec:returnlower} gives
\[
 n\,\xi(P)\preceq_{\Theta^{-A_b-2}\sqrt{|I|}}Y_*
\]
for the indicated large-box realizations $\xi(P)$ of $P_i$.
\item For a smaller side $W$ the upper comparison is
\[
 Y_*\preceq_{C n^3\sqrt{\epsilon\kappa}+v_7}
       5n\,\xi(P^+)
\]
where $P^+=\widehat P$ on negative cells and $P^+=\widehat P/5$
on nonnegative cells.
This is proved in Section~\ref{sec:flagcompare}.
\end{enumerate}
For unequal sides $Q_i$ in \eqref{scalartranslate}, first use
the dyadic comparison with
\[
 \mathcal T^{20}\max_i Q_i\le Q^+<2\mathcal T^{20}\max_i Q_i .
\]
The upper bound on $\log Q_i$ gives
$\log Q^+\le9\mathcal T^{1/1000}/20$ for large $\mathcal T$.
Only the descent from $Q^+$ in Section~\ref{sec:capbox}
depends on the prescribed $Q_i$, so $Y_*$ is common to all
these comparisons. The required sizes include
\[
 (C/\epsilon)^n\mathcal T^c\le W,\quad
 W C^n(\kappa n)^C\mathcal T^c\le N,\quad
 N C^n(\kappa n)^C(H'\mathcal T)^c\le Y_{\rm sc}^{3n}.
\]
Section~\ref{sec:capbox} chooses the sides and proves the
following estimates. The height term at $Y_*$ is at most
\[
 C\varpi n^2 |I|(\log N+Cn+C\log(\kappa n))+\mathcal T^c .
\]
We project onto $X$ after adding $5nU(E)$ and divide by $5n$.
Capping the upper function at $1/5$ and multiplying by five
gives $\widehat P$ and restores the lower function $P$.
A final change of side gives a random variable on side $q$
with upper comparison on side $q_1$. The dyadic choices in
Section~\ref{sec:capbox} give
$q_1\mathcal T^{20}\le q$ and $q\mathcal T^{20}\le W$.
The resulting estimates are
\begin{align*}
 D_*&\ll H'|I|n(\log N+n+\log(\kappa n)),&
 R_*&\le\Theta^K,\qquad o_*\ll\mathcal T^{-49/50},\\
 \nu_*&\le\sqrt{|I|n(\log\epsilon^{-1}+2)}
            +C(n^3\sqrt{\epsilon\kappa}+v_9),&
 \delta_*&\le\Theta^{-A_b},\\
 \delta_{*,1}&\le C(n^3\sqrt{\epsilon\kappa}+v_9)/\sqrt{|I|}.
\end{align*}
Here $\nu_*$ bounds the norm. The normalized errors in the
translation and upper comparison are $\delta_*$ and $\delta_{*,1}$,
respectively. The $\kappa$ independent families give
\[
 \frac{n^3\sqrt{\epsilon\kappa}}{\sqrt{|I|}}
 \le n^{5/2-a_0/2}=n^{-C_0-3/2}.
\]

\paragraph{Replication and terms.}
Take $N_1\asymp\Theta^{2K}$ with $N_1\ge R_*^2$.
We give the estimate for independent copies, writing $T=\mathcal T$.
Use the sum of $N_1$ copies of $z$ from Section~\ref{sec:capbox}
on disjoint inputs.
By \eqref{eq:disjointmetric} its norm and
the bounds on absolute displacements are multiplied by
$\sqrt{N_1}$, since the translations act separately.

The normalized errors are unchanged.
For two placements of
the list that disagree with probability at most $t$,
contraction in each summand gives the modulus
$2N_1\Delta(t,T^{1/1000})$.
This estimate does not require
independence between the two lists.

For the height, move the auxiliary coordinates of an approximant
off all the other copies.
This is possible by a permutation
fixing its input.
Use a centered approximant of radius $R_*$
and height $\le D_*$ in each copy.

Write $z_i,u_i$ for the exact and rational flags after this
placement, and $Z_\Sigma,U_\Sigma$ for their sums. Over $\Q$
the invariant cone consists of constants by \eqref{eq:invtrace}.
Thus the centered flags lie in $\mathcal C^\perp$, and
\eqref{eq:disjointmetric} gives
\[
 d(Z_\Sigma,U_\Sigma)^2=\sum_i d(z_i,u_i)^2\le N_1o_*^2 .
\]
The weight law of $U_\Sigma$ is the law of a sum of independent
real variables by \eqref{eq:indprod}.
Indeed the rank of an intersection of
steps on two disjoint sets is the product of their ranks.

Taking differences gives the product joint law and one
iterates on the union of the preceding sets.

Put $v=\nu_*+o_*+1$, $s=\sqrt{N_1}v$.
If $L$ is one weight with this single-copy law then
$|L|\le R_*\le s$, $\mathbb E L=0$, $\mathbb E L^2\le v^2$.
Since $\exp(t)\le1+t+t^2$ for $|t|\le1$, the weight
$L_\Sigma$ of the sum satisfies
\[
 \mathbb E\exp(\pm L_\Sigma/s)\le(1+1/N_1)^{N_1}\le e,\qquad
 \mathbb E(|L_\Sigma|-a)_+^2
 \le4e s^2 e^{-a/s}.
\]
The last bound follows by integrating the two tail bounds
against $2t\,\dd t$ at $a+t$. Take $a=5s\log T$.
Since $N_1$ and $v$ are bounded by fixed powers of $\Theta$,
we may take $N_1\le T^{1/10}$ and $s\le T^{1/2}$.
The clipping error is then at most
$2\sqrt e\,sT^{-5/2}\le 2\sqrt e\,T^{-2}<1/(2T)$.

Before clipping, round the copies to a common mesh $T^{-4}$
by the offset argument of Section~\ref{sec:capbox}.
This contributes $\le2N_1T^{-4}$ and the uncentered partial
sums have radius $\le N_1(R_*+1)$. By \eqref{eq:arithbox}
their total additional height is at most
\[
 96N_1^2(R_*+1)\log(2N_1(R_*+1)T^4)
 \le T^5\log(H'T^2).
\]
Let $U'$ be the rounded sum and let $C_a$ denote clipping at
$\pm a$ followed by centering. Clipping contracts distance by
the joint law, and centering is orthogonal projection off
constants. Since $U_\Sigma$ is centered and $N_1\le T$,
\[
 \begin{aligned}
 d(Z_\Sigma,C_a U')
 &\le d(Z_\Sigma,U_\Sigma)+d(U_\Sigma,C_a U_\Sigma)
      +d(U_\Sigma,U')\\
 &\le\sqrt{N_1}o_*+1/(2T)+2N_1 T^{-4}
 \le\sqrt{N_1}o_*+1/T .
 \end{aligned}
\]

Clipping drops a nonnegative part of the
height integral and centering preserves it. The final radius
is at most $2a$. Thus with $M=|I|N_1$ we obtain
\begin{align*}
 D_1&\le N_1D_*+\mathcal T^5\log(H'\mathcal T^2)
       \ll H'M n^2\log n,\\
 R_1&\le10\sqrt{N_1}(\nu_*+o_*+1)\log\mathcal T
       \le n^2\sqrt M,\\
 o_1'&\le\sqrt{N_1}o_*+1/\mathcal T\le\mathcal T^{-4/5},
 \qquad \nu_1^2\ll M n\log n .
\end{align*}
Here $\mathcal T$ exceeds a sufficiently large power of
$\Theta$, $H'$ exceeds a sufficiently large power of
$\mathcal T$ and $\log\mathcal T=O(\log x)=O_\vartheta(\log n)$.
The two normalized comparison errors are unchanged, hence bounded by
$\delta=x^{-A_b}$ and $\delta_1=n^{-C_0}$, respectively.

Write $q=2^{u_0}$, $q_1=2^{u_1}$, $G=\lceil C_2\log n\rceil$
with $C_2>0$ the desired gap coefficient. The exponents in
Section~\ref{sec:capbox} satisfy
\[
 (C_2+4+2a_0)n\log n\le u_1\log2\le u_0\log2\ll n\log n .
\]
Thus $u_*=u_1-3(1200n)-6n$ satisfies
$u_*\ge6n+(G+1)n+2n$ eventually.
The small sides need not admit direct realizations. For
Lemma~\ref{res:spowInitial} we have
\[
 u_0-u_1\ge20\log_2\mathcal T,\qquad
2^{u_*}\ge (32/\epsilon)^n\mathcal T^c
\]
for each fixed $c$ eventually. Indeed
\[
 u_*\log2-n\log(32/\epsilon)
 \ge (C_2+4+a_0)n\log n-(3606\log2+\log32)n .
\]
This dominates $c\log\mathcal T$ and, with
$k_0=\lfloor\log\epsilon/\eta\rfloor$, gives
$u_*\log2\ge n\log(8e^{-k_0\eta})+n$
since $8e^{1+\eta}\le32$ eventually. Also
$\nu_1^2/M\le C'n\log n$. Hence \eqref{eq:firstreal}
gives the layers $Z_l(i+j,k)$ at $u_*$ with the stated
normalized errors and with height bounded by
\[
 (1200n+1)D_1+C H'M(1200n+1)(1202n)(C'n\log n+1).
\]
After division by the new number $M(1200n+1)$ of indices this is
$O(H'n^2\log n)$.

Apply \eqref{eq:dyadresult} at $u=u_*$ to the function
of \eqref{eq:firstreal}. For each $l,p$ retain all
$i=0,\ldots,n$ when \eqref{centralindices} holds.
In particular at $s=n-i$ the integer function is exactly
\[
 \one_{\{j<(g_{l,p}(k)+s-n)_+\}}
\]
by the decreasing order in \eqref{exactquant}. The retained
proportion of pairs is
\[
 \frac{3n+1}{1200n+1}\frac{\lfloor D_0/1400\rfloor}{D_0}
 \ge\frac1{400\cdot2800}
\]
for $D_0\ge2800$.

Project onto the retained coordinates. By \eqref{eq:jointfix}
this removes the omitted terms without increasing the absolute
distance. For the lower translation comparison write $R$ for
the retained indices, $D$ for the large box, $X$ for the small
box and put
$D^t=D+t\widetilde X$ on the large box for $t=0,1$.
Given any admissible sides and realizations on $R$, extend
the list to the omitted indices, for instance by repeating
a retained large side with the prescribed functions there.
This is possible since the small exponent before projection
is common and the large-side conditions cover the entire
support rectangle. Write $\xi_R$ for the product on $R$.
At both ends we have
\begin{align*}
 \Pi_{D_R,X}\big(\xi(D^t)\boxplus y(X)\big)
    &=\xi_R(D_R^t)\boxplus y(X),\\
 \Pi_{D_R,X_R}\big(\xi_R(D_R^t)\boxplus y(X)\big)
    &=\xi_R(D_R^t)\boxplus\Pi_{X_R} y(X).
\end{align*}
Indeed $(D^t,X)$ is a product of independent uniforms.
In the first line use \eqref{eq:jointfix} with the trivial
observation on $D^t_{R^c}$, whose centered factor projects
to zero.
In the second use it on the blocks $D_R^t,X$.
For the distance comparison, if $a$ denotes the entire
array on the small box, the same product identity gives
$\Pi_{X_R}\xi_X(a)=\xi_{X_R}(a_R)$, so
\[
 d(\Pi_{X_R}y,\xi_{X_R}(a_R))\le d(y,\xi_X(a)).
\]

These are the same projections at both ends since
$(D_R^t,X_R)$ and $(D_R,X_R)$ determine each other.
Contracting twice therefore preserves the absolute error
in \eqref{scalartranslate}.
Writing $m_{\rm all}$ for the number before projection and
$m_0$ for the number retained, we have
\[
 \sqrt{m_{\rm all}/m_0}\le\sqrt{400\cdot2800}.
\]
This bounds the factor in each normalized error. For the
rational approximation to the projection let $R_0$ be the
radius before projection. Use \eqref{eq:bothproj} with
\[
 \delta_{\rm pr}=T^{-1},\quad
 J_{\rm pr}=\lceil4(R_0+1)^2T^2\rceil,\quad
 D_{\rm pr}=(H'T)^2,\quad \sigma=1 .
\]
By the polynomial bounds below we may take $R_0\le T^{1/10}$
and the height before projection at most $H'T$. The prime
mass can exceed $D_{\rm pr}^{140}$ as in
Section~\ref{sec:primes}. Thus $J_{\rm pr}\le T^3$,
the absolute approximation error increases by at most $2/T$,
and the height increase is bounded by
\[
 400\lambda J_{\rm pr}(R_0+1)\log D_{\rm pr}\le H' .
\]
The height per retained entry is therefore $O(H'n^2\log n)$.

The current exponent is $\ge u_*-n$.
Apply Lemma~\ref{res:powDescent} with new exponents
$6n+(G+1)s$. For $0\le s\le n$,
\[
 (u_*-n)-(6n+(G+1)s)\ge n,\qquad
 2^n\ge T^{20},\qquad u_0\log2\le T^{1/2000}
\]
eventually, since $u_0\ll n\log n$ and $T$ exceeds a
sufficiently large power of $x$.
The interval of cells permits the prime $5$ and
$2^{6n}\ge 5^n\mathcal T^c$ for each fixed $c$ eventually.
Thus the normalized distance and translation errors increase by
at most $2\mathcal T^{-1/5}$ and $\mathcal T^{-1/3}$,
respectively, both $o(\eta)$.
Let $e_{\rm ret}$ denote the normalized distance error after
this descent and before replication. By \eqref{eq:firstreal},
\eqref{eq:dyadresult} and the retained proportion,
\[
 e_{\rm ret}\ll
 D_0\sqrt{n(\delta+\delta_1+\sqrt\eta)}+\sqrt{n/D_0}.
\]
With the choices below this is at most one. Each retained
array has at most $n$ digits and logarithmic support of
length $\le\log 2+\eta$. Hence by \eqref{eq:cellmoments}
and \eqref{eq:disjointmetric} the norm is at most
\[
 \sqrt{m_0}\left(e_{\rm ret}+\sqrt{n(\log2+\eta)+T^{-1}}\right)
 \ll\sqrt{m_0n}.
\]

Use independent copies and clip the sum of the rational
approximants by the replication calculation above.
If
the single-copy radius is at most $\sqrt{N_2}$, the
new radius divided by $\sqrt{N_2m_0}$ is
$O(\sqrt n\log\mathcal T)\le n$ eventually.

Normalized
distance and translation bounds are unchanged by taking
copies of the exact flag.
Since the leading term of
\eqref{scalarcost} is nonnegative, the height per entry
already suffices for the extra error parameter
$O(n^2\log n)$.
Together these steps give
\begin{align*}
 \varepsilon_{\rm out}&\le
 K'\left(D_0\sqrt{n(\delta+\delta_1+\sqrt\eta)}+\sqrt{n/D_0}\right),\\
 \delta_{\rm out}&\le K'D_0(\delta+\sqrt\eta).
\end{align*}

Choose $P=\lceil 2C_1\rceil+3$,
$D_0=2^{\lceil\log_2(n^P)\rceil}$ and $\eta\le x^{-2A_b}$.
The first bound is $O(n^{2C_1+4+(1-C_0)/2}+n^{-C_1-1})$
and the second is $O(x^{2C_1+4-A_b})$.
They are at most $n^{-C_1}$ and $x^{-A}$ eventually.

Write $o_{\rm ret}$ for the absolute rational approximation
error before the last replication. The proof of
Lemma~\ref{res:spowBisect} bounds the successive errors by
$o_{j+1}\le2o_j+T^{-1}$. Taking integer parts changes only
the target. The projection adds at most $2/T$, and the
last descent adds $O(T^{-9/10})$ by the approximation
argument for \eqref{eq:boxcut}. Thus
\[
 o_{\rm ret}\le
 D_0\big(\sqrt{1200n+1}\,o_1'+O(T^{-9/10})\big)
 +(D_0-1)T^{-1}+2/T+O(T^{-9/10}).
\]
For the polynomial parameter $\Theta'$ chosen below, this is
at most $(\Theta')^{200}(T^{-4/5}+T^{-9/10})$.
Choose $N_2=\lceil(\Theta')^{1000}\rceil$ copies.
Including the clipping and rounding in this replication,
the absolute error is at most
\[
 \sqrt{N_2}(\Theta')^{200}(T^{-4/5}+T^{-9/10})+T^{-1}
 \le T^{-3/4}.
\]
Indeed we may impose $N_2\le T^{1/2000}$, whence
$\sqrt{N_2}(\Theta')^{200}\le N_2^{7/10}$.

The upper range decreases from
$2\mathcal T^{1/1000}/5$ by $(\Theta')^{500}$, leaving at least
$\mathcal T^{1/1000}/3$.
Taking $C_1=4c_2$,
$C_2=4c_2/\log2$ with $c_2$ positive and $A=A'+1$ gives the
initial family used in the first exponent increase.

We emphasize two uniformities in this choice. The first
increase has target exponent $C_3=4$. In the displayed
choice $c_2\ge20B$ of Section~\ref{sec:grow} we can thus
take $a_*=\max(4,4c+20)$ with the absolute $c$ of
Section~\ref{sec:adjfinish}. Its initial exponent
$c_2$, and hence $C_1,C_2,a_0$, are fixed independently of the
accuracy for the second increase.

In the choice of sides in
Section~\ref{sec:capbox} one has
\[
 \log N\le (C_2+4+2a_0)n\log n+
     O(n+\log(\kappa n))+O_c(\log\mathcal T).
\]
For any fixed powers and $\vartheta>0$ the last term is $o(n)$
as $x\to\infty$.
Thus the constant in the term $O(n^2\log n)$
can be fixed before $\vartheta$ and the final accuracy.
Also all repetition counts may be chosen by rounding up
uniform upper bounds on the radii and list sizes, for the
whole range $H/\exp(1)\le H'\le H$, $h\le H\le hx$.

The index sets in \eqref{centralindices}, \eqref{commonlinear}
and \eqref{exactquant} then depend only on the numerical
parameters.
The approximants, the primes used to decrease the height
and the evaluation points may depend on the realization without
changing the arrays or their multiplicities.

\paragraph{Uniform bound for the number of entries.}
Here is the count with the two uses of dyadic division
distinguished. Denote their denominators by $D_{\rm in}$
and $D_{\rm sh}$ and the two replication counts of
Section~\ref{sec:initial} by $N_{1,\rm in},N_{2,\rm in}$.
The number of arrays before taking the $n+1$ truncations
in the first increase is
\[
 L_{\rm in}=\kappa N_{1,\rm in}N_{2,\rm in}
             (3n+1)\lfloor D_{\rm in}/1400\rfloor .
\]
Indeed the $n+1$ entries per family in $I$ give the truncation
index, and the two remaining indices satisfy
\eqref{centralindices}. To choose the polynomial bound
$\Theta'$ above, first fix a power $X$ of $x$ dominating
\[
 n^2,\quad D_{\rm in},\quad \epsilon^{-1}e^\eta,\quad
 n\log Y_{\rm sc},\quad u_0,\quad\log(H'\mathcal T).
\]

For the last three entries one may use $x^3$ for any fixed
later scale exponents by raising the threshold on $x$.
One may take $X=x^{B_X}$ with $B_X=4+a_0+P$ since
$D_{\rm in}\le2n^P$ and $\epsilon^{-1}=n^{a_0}$.

For clarity, write $A_f$ for the requested exponent in
Section~\ref{sec:upper} (there called $A_1$). Use
$A_{\rm sc}=3A_f+14$ in the scalar bound, and put
\[
 K_{\rm sc}=6(\lceil A_{\rm sc}\rceil+1),\qquad
 A'=30(K_{\rm sc}c'_2+4)+40,\qquad A_b=A'+1+C_0 ,
\]
where $C_0=8C_1+28$ is from Section~\ref{sec:initial}.
Write $B_{\rm g}$ for the larger of the two values of $B$
in Section~\ref{sec:grow}. For any fixed precision $C$
required in $\eta\le X^{-C}$, it suffices to take the
mesh exponent in the definition of $\eta$ to satisfy
\[
 h_0>\max\{2A_f+8,\ 2A'+60,\ 2A_b,\ B_X C,\
                      16B_{\rm g}\max(4,K_{\rm sc})\}.
\]
Indeed $\Theta\le x^4$ in the first increase and
$\Theta=x^{K_{\rm sc}}$ in the second.
The bound
$x^{-2A'-60}$ also suffices in the shortening calculation,
where the local $A_1$ equals $A'$.
The integer denoting
the number of dyadic divisions there is separate from this
mesh exponent.

Now $\eta^{-1}\le x^{h_0+1}$. Taking $c>25(h_0+1)$ in
$\mathcal T=x^c$ gives
$\mathcal T^{-1/20}\le\mathcal T^{-1/25}=o(\eta)$,
as needed in \eqref{eq:dyadresult}.
The counts that use
$\eta^{-1}$ can all be bounded after fixing $h_0$.

The first replication uses only
$R_*^2\le\Theta^{2K}$, with $\Theta$ chosen to dominate
the polynomial data of the three observations and their
entropies.
Indeed $\log|\mathcal E|\ll |I|(n+\log |I|)$
by the support bound.

A further fixed power $\Theta'$
can now dominate $X,\eta^{-1},M,R_1,D_1/H',\nu_1^2$.
It may be enlarged to bound the radius before the second
replication.
In fact the clipping in the proof of \eqref{eq:foldheight}
gives a polynomial radius after division by $3\varpi$,
followed by a bounded number of additions and
projections, and the bisections in Section~\ref{sec:initialreal}
multiply the radius plus $O(R_F+1)$ by at most $D_{\rm in}^2$.

Here $H_*$ in $R_F$ is bounded by the number of entries
times the largest logarithmic small side, up to a constant.
The large sides used for the comparisons do not occur in
these additions.
Throughout, $\log\mathcal T\le x$ eventually.

Thus $N_{2,\rm in}=\lceil(\Theta')^{1000}\rceil$ suffices
uniformly.
The side losses fit since
\[
 u_0(\log\mathcal T)^2=o(n^2),\qquad
 (1+\log D_{\rm in})\log(H'\mathcal T)=o(n).
\]

Now use the symbols $r,J,\Phi,N_1,N_2,N_3,N_4$ of
Section~\ref{sec:shorten}. The count after shortening and
extension by zero to $n$ truncations is
\begin{align*}
 |\Phi|&=L_{\rm in}(r+1)N_1,\\
 L_2&=n(J+1)D_{\rm sh}|\Phi|N_2N_3N_4 .
\end{align*}
The four factors of $N_1$ are chosen successively as in
Sections~\ref{sec:savebox} and~\ref{sec:midtransfer}.
Each needs only a power of the previous sizes, $\eta^{-1}$
and $x$.
For the radius in the last factor, the evaluation
in \eqref{eq:midcost} is divided by $10r\varpi$, cancelling
the scale of the integral clipping radius.

The subsequent
full flags in the split, deletion and cap have variances
bounded by the current number of entries times
$O(n(\log x)^3)$ before their polynomial multipliers.
Thus the bound also applies to the squared radius required
for $N''$.

With $|\Phi|,\eta^{-1}\le x^a$, put
$X_1=x^{a+A_1+2A+10}$ as in the estimate there.
The last three counts give
\[
 L_2\le 8n(J+1)D_{\rm sh}x^a X_1^{450+2100(300+700)} .
\]

In particular $L_2\le x^{a_Q}$ with $a_Q$ fixed before the
powers in $\mathcal T,h,Y_0$.
By \eqref{growexp} the last
radius before changing modulus is at most
$x^{3K}\sqrt{2L_2}$ with $K$ of the second increase.

The change of modulus adds at most $O(\sqrt{L_2}x^2
\log\mathcal T+1)$.
Thus one can choose the exponent
$c'_0$ of $S$ in Section~\ref{sec:transfer} at the same
stage.
Returning to the notation of Section~\ref{sec:upper},
it suffices in \eqref{profile} to take
\[
 a'>\max\{a_Q+2A_1+9,\ 3c'_0+a_Q/2\}
\]
by $K_n+J_n=L_2(50n+1)D$ and the range $S^3\sqrt{L_2}$.

\subsection{The entropy of the three polynomial flags}\label{sec:polynomial}\label{part:38}
The choice of $\mathcal E$ in Section~\ref{sec:initial} controls
the weighted sum of the entropies of three polynomial flags.
We isolate the term $\kappa B_n c_a$ to compare it with the
local calculation in Section~\ref{sec:pairflags}.

Order the points as $-1,-2,\infty$ and put
\[
 a=(2/5,2/5,1/5),\quad b_v=1-a_v,\quad
 c_a=\tfrac12\sum_v(b_v\log b_v-a_v\log a_v),\quad
 B_n=\binom{n+2}{3}.
\]
Thus $5b_v$ in reverse order are the three interpolation weights.
Let $J_{v,i}$ retain the coefficients through $i$ of the transformed
polynomial at $v$, simultaneously in all families. Write $H$ for Shannon
entropy with natural logarithms \cite[\S6, Theorem~2]{shannon}.

\begin{lemma}[Simultaneous bound for the three flags]
Let\label{lem:threeflags} $n,\kappa\ge1$ and $d=(n+1)\kappa$. There is a set
\[
 \varnothing\ne\mathcal E\subset[-d^2C^n,d^2C^n]^I\cap\Z^I
\]
such that for every $N\ge1$ the uniform random variable of
Section~\ref{sec:initial} satisfies
\begin{equation}\label{eq:threeflags}
 \sum_v b_v\sum_{i=0}^{n-1} H(J_{v,i} Z)
 \le nH(E,X)+\kappa B_n c_a+n(\log(4d)+4).
\end{equation}
\end{lemma}

\begin{proof}
Put
\[
 G=\frac1{25}\begin{pmatrix}14&6\\6&4\end{pmatrix},\quad
 \Delta=\sqrt{\det G},\quad
 e_t=(1,t)^t,\quad e_\infty=(0,1)^t,\quad
 \lambda_v^2=e_v^t G e_v=a_v b_v .
\]

Put
\[
 p_v=\frac{Ge_v}{\lambda_v},\qquad
 q_t=\frac{\Delta}{\lambda_t}(-t,1)^t,\qquad
 q_\infty=\frac{\Delta}{\lambda_\infty}(1,0)^t .
\]
Direct multiplication gives
\[
 p_vp_v^t+q_vq_v^t=G,\qquad
 \sum_v b_v p_vp_v^t=G,\qquad \sum_v b_v=2 .
\]
Identify a column $p$ with $(1,X)p$. Denote by $U_v$ the matrix
whose column $l$, $0\le l\le n$, gives the coefficients of
$\binom nl^{1/2}p_v^{n-l}q_v^l$. If $G_n$ is the coefficient
matrix in $X,Y$ of $((1,X)G(1,Y)^t)^n$ and $D=\diag(n-l)$,
the binomial theorem yields
\begin{equation}\label{eq:balancedmatrix}
 U_v U_v^t=G_n,\qquad
 \sum_v b_v U_v D U_v^t=nG_n .
\end{equation}
Indeed the kernel for $U_v D U_v^t$ is
$n p_v(X)p_v(Y)((1,X)G(1,Y)^t)^{n-1}$.

Writing $J_v$ for the full one-family change of coefficients, we find
$J_v U_v$ lower triangular with positive diagonal
\[
 s_{vl}=\binom nl^{1/2}\lambda_v^{n-l}(\Delta/\lambda_v)^l.
\]
This uses the zero of $q_v$ in the local coordinate at $v$,
including $X^{-1}$ at infinity. In particular $U_v$ is invertible.
Both $U_v$ and its inverse have norm $\le C_0^n$ since substitution
by a fixed invertible two-by-two matrix and its inverse have this
bound on degree $n$ binary forms by binomial expansion. Enlarge
$C_0$ to bound $1/s_{vl}$ by $C_0^n$ as well.

Since $|\det J_v|=1$, $L=\sum_l\log s_{vl}=\half\log\det G_n$
is independent of $v$. The second identity we need is
\begin{equation}\label{eq:logbalance}
 \sum_v b_v\sum_{l=0}^n(n-l)\log s_{vl}=nL+B_n c_a.
\end{equation}
Subtract the contribution of $n/2$ from the factor $n-l$.
By symmetry of the binomial coefficients the remaining sum is
\[
 \sum_l(n/2-l)^2\sum_v b_v\log(\lambda_v^2/\Delta)
 =\tfrac12 B_n\cdot 2 c_a.
\]
Indeed $\sum_l(n/2-l)^2=n(n+1)(n+2)/12$ and
$\Delta^2=20/625=\prod_v a_v$. Thus
\[
 \sum_v b_v\log(\lambda_v^2/\Delta)
 =\sum_v b_v\log b_v+\sum_v(b_v-1)\log a_v
 =2c_a .
\]

Put $Q(y)=\sum_k y_k^tG_n^{-1}y_k$ on the $d$ coefficients.
For every finitely supported random integer array $T$ and $s>0$,
\begin{align}
 \sum_v b_v\sum_{i<n}H(J_{v,i}T)
 &\le \frac{n}{2s^2}\mathbb E Q(T)
 +\kappa\sum_v b_v\sum_l(n-l)
       \log(1+\sqrt{2\pi}\,s\,s_{vl}).\label{eq:jetgauss}
\end{align}
In fact, given all preceding jet coordinates of a family, the next
entry $z_l$ determines $(U_v^{-1}T_k)_l=(z_l-\mu)/s_{vl}$ with
$\mu$ determined by those earlier coordinates.
For $\sigma=s\,s_{vl}$ the Gaussian sum satisfies
\[
 \sum_{a\in\Z}e^{-(a-\mu)^2/(2\sigma^2)}
 \le\int_0^1(1+2\sigma\sqrt{-2\log t})\dd t
 =1+\sqrt{2\pi}\,\sigma .
\]
For the conditional probabilities $p_a$ and normalized weights $q_a$,
\[
 \sum_{p_a>0}p_a\log(q_a/p_a)\le\sum_{p_a>0}(q_a-p_a)\le0 .
\]
Averaging gives
\[
 H(z_l\mid z_0,\ldots,z_{l-1})
 \le\frac{\mathbb E (U_v^{-1}T_k)_l^2}{2s^2}
 +\log(1+\sqrt{2\pi}\,s\,s_{vl}) .
\]
Use subadditivity over families and the chain rule within each family \cite[\S6, properties~3 and~5]{shannon}.
The term at $l$ occurs $n-l$ times.

Conjugating \eqref{eq:balancedmatrix} by $G_n^{-1}$ gives
$\sum_v b_v U_v^{-t}DU_v^{-1}=nG_n^{-1}$, proving
\eqref{eq:jetgauss}.

Take $S=20d C_0^n$ and
$\mathcal E=\{y\in\Z^I: Q(y)^{1/2}\le S\sqrt d\}$.
Then $|y_\alpha|\le C_0^n S\sqrt d\le d^2 C^n$.
Unit cubes centered at these points cover the ellipsoid of radius
$(S-C_0^n)\sqrt d$ in the $Q$-norm. Indeed coordinatewise
rounding moves a vector by at most $\sqrt d/2$ in Euclidean
norm and hence by at most $C_0^n\sqrt d/2$ in the $Q$-norm.
The map from a Euclidean ball to this ellipsoid acts by
$U_v$ in each family and has absolute determinant $e^{\kappa L}$.
Hence
\[
 \log|\mathcal E|\ge
 \kappa L+d\log(S\sqrt{2\pi e})-\log(4d)-1 .
\]
Indeed the ball of radius $\sqrt d$ in $\R^d$ has volume
$\pi^{d/2}d^{d/2}/\Gamma(1+d/2)\ge(2\pi e)^{d/2}/(4d)$
by Stirling's bounds \cite[(5.11.1) and \S5.11(ii)]{askeyroy}, and $d\log(1-1/(20d))\ge-1$.
Now $Q(Z)^{1/2}\le N(S+C_0^n)\sqrt d$. In \eqref{eq:jetgauss}
with $s=NS$ the first term is at most
$nd(1+1/(20d))^2/2\le n(d/2+1)$.
Since $\sqrt{2\pi}\,s\,s_{vl}\ge20d$ and
$\kappa\sum_v b_v\sum_l(n-l)=nd$, the error in replacing
$\log(1+\sqrt{2\pi}\,s\,s_{vl})$ by
$\log(\sqrt{2\pi}\,s\,s_{vl})$ is at most $nd/(20d)$
in the weighted sum. Using \eqref{eq:logbalance} gives
\[
 \sum_v b_v\sum_{i<n}H(J_{v,i} Z)
 \le n\big(d\log(NS\sqrt{2\pi e})+\kappa L+2\big)+\kappa B_n c_a.
\]
Insert $H(E,X)=\log|\mathcal E|+d\log N$.
\end{proof}
\subsection{The matching local calculation}\label{sec:pairflags}\label{part:39}
The constant $c_a$ in \eqref{eq:threeflags} also occurs in
the lower bound from the finite primes. We identify it with
the integral of the function $h$ below, using the weights
$a_v,b_v$ of Section~\ref{sec:polynomial}.

For $0<x\le1$ set
\[
 m_v=\lfloor a_v/x\rfloor,\qquad e_v=1+\sum_{u\ne v}m_u,\qquad
 h(x)=\tfrac12\left(x-\sum_v|b_v-e_vx|\right)_+ .
\]
Here $e_v$ denotes an integer, independently of the columns used
in the preceding proof.

\begin{lemma}[Evaluation of the logarithmic integral]
For\label{lem:floorint} $0<\rho<1$,
\[
 \int_0^1 h(x)\frac{\dd x}{x}=c_a,\qquad
 0\le c_a-\int_\rho^1 h(x)\frac{\dd x}{x}\le\frac{\rho}{2}.
\]
\end{lemma}
\begin{proof}
With $t=1/(5x)$, $h(x)/x$ equals the one-periodic function
\[
 F(t)=\tfrac12(1-2|\{2t\}+\{t\}-1|-|2\{2t\}-1|)_+ .
\]
On the first half-period,
\[
 F(t)=
 \begin{cases}
 5t-1&1/5\le t<1/4,\\
 t&1/4\le t<1/3,\\
 2-5t&1/3\le t\le2/5,\\
 0&\text{elsewhere in }[0,1/2].
 \end{cases}
\]
Since $F(1-t)=F(t)$, we obtain
\[
 \int_0^1 h(x)\frac{\dd x}x
 =\frac15\int_0^\infty F(t)\frac{\dd t}{t^2}
 =\frac15\sum_r j_r\log\Gamma(r),
\]
where $j_r$ is the jump of $F'$ at $r\in(0,1)$.
Indeed, for $M\in\Z_{>0}$, twice integrating by parts gives
\[
 \int_0^M F(t)\frac{\dd t}{t^2}
 =-\sum_r j_r\sum_{k=0}^{M-1}\log(k+r)
 =\sum_r j_r\big(\log\Gamma(r)-\log\Gamma(M+r)\big).
\]
By Stirling's formula \cite[(5.11.8)]{askeyroy} $\sum_r j_r\log\Gamma(M+r)=O(M^{-1})$,
since $\sum_r j_r=\sum_r rj_r=0$.

The jumps at $1/5,1/4,1/3,2/5$
are $5,-4,-6,5$ and have the same values at their reflections.
Using the reflection formula \cite[(5.5.3)]{askeyroy}, $\Gamma(r)\Gamma(1-r)=\pi/\sin(\pi r)$ and
$\sin(\pi/5)\sin(2\pi/5)=\sqrt5/4$ gives
\[
 \tfrac15(2\log 2+3\log3-\tfrac52\log5)=c_a .
\]

Finally $0\le h(x)/x\le1/2$.
\end{proof}

\paragraph{The local test.}
In this calculation $p$ is a prime of the auxiliary
realization. Use $p>\max(7,n,20/\rho)$ and a scale $L$ with
$(\rho L,L]\subset\mathcal J\subset(1,p)$. Split
$\rho L<\mu\le L$ where $h(\mu/L)>0$ into
the finitely many measurable sets $U$ of fixed $e=(e_v)$.
Write $x=\mu/L$ on such a set and $D=1+\sum_v m_v$.
In the interpolation parameter the change $t\mapsto-2/t$
takes $(0,1,2,\infty)$ to $(\infty,-2,-1,0)$.
Thus the three Taylor points are now the nodes and $0$
is the evaluation point.

Then
\[
 \sum_v e_v=2D+1,\qquad e_v+e_w>D\quad(v\ne w).
\]
On $\mathbb P^1_{\mathbb F_p}$ there is a rational map $f$ of
degree $\delta\ge1$ and integers $0\le e'_v\le e_v$ such that
at each $v=-1,-2,\infty$ with $e'_v>0$ the map fixes $v$
with local degree at least $e'_v$,
such that
\begin{equation}\label{eq:contact}
 2\sum_v e'_v\ge\sum_v e_v+2\delta+1 .
\end{equation}
Indeed take two homogeneous forms of degree $D$ and require their
linear combination defining the target $v$ to vanish to order
$\ge e_v$ at $v$.
There are $2D+1$ linear equations in $2D+2$
unknowns.
A nonzero solution cannot determine a constant map,
since a common form would have to vanish at two other points
to total order $>D$.

Cancel the common factor, of degree
$D-\delta$.
Its orders $c_v$ give
$e'_v=(e_v-c_v)_+$ and
$\sum_v(e_v-e'_v)\le D-\delta$, proving \eqref{eq:contact}.
For $e=(1,1,1)$ take the identity.
The test point is $f(0)$.

We give the numerical evaluation separately from the local
filtration inequality it uses. For a family of degree $n$ put
\[
 P=n\binom{n+1}{2},\qquad
 u_v=\min(Lb_v,e'_v\mu),\qquad z_v=Lb_v-u_v .
\]
Use the triangular test $i+j<n$ on $U$ at $f(0)$.
In the local pairing with the three interpolated flags of sizes
$Lb_v$, the lower estimate proved in Section~\ref{sec:trianglecontact} is the
integral against $\dd\mu/\mu$, multiplied by $\kappa$, of
\begin{equation}\label{eq:localcontact}
 \sum_v\left(\frac{P+B_n}2u_v+\frac{P-B_n}2 z_v\right)
 -\delta B_n\mu .
\end{equation}
The coefficients are the two sums
$\sum_{i=0}^n(n-i)^2$ and $\sum_{i=0}^n i(n-i)$, obtained by
taking the same and the reversed orders on the polynomial flag.
Their sum is $P$ and their difference is $B_n$.

Since $\sum_v b_v=2$, subtracting the baseline $LP$ in
\eqref{eq:localcontact} leaves
\begin{align*}
 B_n\left(\sum_v u_v-L-\delta\mu\right)
 &=\frac{B_n}2\left((\sum_v e'_v-2\delta)\mu
                       -\sum_v|Lb_v-e'_v\mu|\right)\\
 &\ge\frac{B_n}2\left(\mu-\sum_v|Lb_v-e_v\mu|\right)
 =B_n L h(x).
\end{align*}
Indeed, putting $c=\sum_v(e_v-e'_v)$, we have
$\sum_v|Lb_v-e'_v\mu|\le\sum_v|Lb_v-e_v\mu|+c\mu$
and $\sum_v e'_v-2\delta-c\ge1$ by \eqref{eq:contact}.
Here $h(x)>0$ on $U$.

Here and below \emph{subtraction at $Ln$} on the residue
block $E$ means projecting $W_*(0)\boxplus Ln\,U_E^-$
onto the fixed cone over $E$. Write $x'$ for this projection.
The initial flags, hence $W_*(0)$, are fixed over $E$ by
equivariance. For any array test $Z$ on $E$ the projection
inequality and translation on the full line give
\[
 [x',Z]\ge[W_*(0),Z]-Ln[U(E),Z].
\]
The mass $[U(E),Z]$ on the triangular test summed over the
families is $\kappa\binom{n+1}2\int_U\dd\mu/\mu$.
Thus subtraction removes at most the baseline.

To combine the tests, let $0\le A\le B$ be bounded arrays,
decreasing in the digit index, on a tuple $E$ of independent
uniform cyclic residue variables.
Set $X=Z_p(A,\cdot)$,
$Y=Z_p(B,\cdot)$, summing the coordinates. For $z$ fixed
over the joint variable,
\begin{equation}\label{eq:arraycompare}
                    [z,X(E)]\le[z,Y(E)] .
\end{equation}
Indeed slice both arrays at common heights. At each height
the initial segments of $A$ are no longer than those of $B$.
Thus $X\preceq Y\preceq cU$ by \eqref{eq:carry}, where
$c$ bounds the entries.

Take an independent copy $D$ of $E$ and put $F=E-D$.
The three variables $D,E,F$ are pairwise independent. Hence
\begin{align*}
 [z,X(E)]&\le[z,X(E)\boxplus Y(F)]
 =[z,X(D)\boxplus Y(F)]\\
 &\le[z,(X(D)\boxplus Y(F))\boxplus cU(D)]\\
 &=[z,X(D)\boxplus(Y(E)\boxplus cU(D))]
 =[z,Y(E)] .
\end{align*}
The first inequality adds $Y(F)$, which pairs to zero with
$z$ by \eqref{eq:resind}. For the first equality use
$E=D+F$ and $X\preceq Y$ on the independent pair $(D,F)$.
The next inequality adds $cU(D)$, again orthogonal to $z$.
Regroup on $(D,F)$ by \eqref{eq:disjointassoc} and use
\[
 Y(F)\boxplus cU(D)=Y(E)\boxplus cU(D)
\]
by $Y\preceq cU$. Then regroup on $(D,E)$. More explicitly, the
last expression before cancellation is the pairing of $z$ with
\[
 Y(E)\boxplus W(D),\qquad W(D)=X(D)\boxplus cU(D).
\]
The flag $W$ is itself the array with entries $A_i+c$ on
each coordinate by \eqref{eq:digitpair}.
Each array flag has
zero invariant projection by the calculation following that
formula.
Thus \eqref{eq:resind} gives
$[W,z]=[W,Y]=[W,z\boxplus Y]=0$.

Cycling the equality
in the midpoint inequality as in Lemma~\ref{lem:orth} gives
$[z,Y\boxplus W]=[z,Y]$, even for $z$ with nonzero invariant
projection.
This proves \eqref{eq:arraycompare} without taking
the entrywise difference as a decreasing array.

If $e=(1,1,1)$, positivity gives $x>1/2$ since
$\sum_v|b_v-x|\ge 2-3x$.
The identity map gives the
triangular test at zero.
Otherwise $x\le2/5$.
Increase the
triangle in its own basis to the rectangle $j<n$ using
\eqref{eq:arraycompare} with $z=x'$.

The rectangle has the
same function in every coordinate and so is unchanged under
passage to the basis at zero by \eqref{eq:carry}.
Add the
resulting tests there over the disjoint sets $U$ by
\eqref{eq:digitpair} and use superadditivity.

Another
application of \eqref{eq:arraycompare} permits any bounded
decreasing test containing the rectangle on $(\rho L,L/2]$
and the triangle on $(L/2,L]$.
Thus the surviving lower bound is
\[
 \kappa B_n L\int_\rho^1 h(x)\frac{\dd x}x
 \ \ge\ \kappa B_n L(c_a-\rho).
\]
In the application $L=5\varpi=2H'$ and $\rho=\epsilon/2$,
so the cut at $L/2$ is exactly $H'$. Division by $\varpi$
accounts for the factor five in the next comparison.
\subsection{An upper bound from the pairing}\label{sec:flagcompare}\label{part:40}
We use the local pairings of Section~\ref{sec:pairflags}
to compare $Y_*$ with the triangular arrays $R_l$ below.
The comparison starts at $l=n$ and gives the upper estimate
for the initial family of Section~\ref{sec:initial}.

For $0\le l\le n$ put
\[
 R_l(i,j,k)=
 \begin{cases}
 \one_{j<l}&\lfloor\log\epsilon/\eta\rfloor\le k<0,\\
 \one_{i+j<l}&0\le k<\lceil\log2/\eta\rceil,\\
 0&\text{otherwise}.
 \end{cases}
\]
Write $\xi_W(T)$ for the sum of admissible observations of the
function $T$ in a side-$W$ box. In this calculation $\mathcal I$
denotes the filtration of the identity map on the relevant
input. Put $u=Y_*$ and $K=5n$.

\paragraph{Comparison with $R_n$.}
An auxiliary filtration $v$ on $(E,X)$ is defined as follows.
Take an independent large box $B$, use the distinguished realizations
$J$ of $R_n$ on that box, and project
\[
 J(B+Z)\boxplus\mathcal I(B)
\]
onto the $(E,X)$ input.
Addition here is in the large box.
The side can be chosen with logarithm between
$\mathcal T^{1/2000}$ and $\mathcal T^{1/1000}/2$,
since $\log N+n\log Y_{\rm sc}=o(\mathcal T^{1/2000})$
by the choice of scale.

Use the subtraction notation of Section~\ref{sec:ratcut}.
We list the estimates used from the
arithmetic filtration theory with the action translating $X$
by the smaller box and leaving $E$ fixed.
Set $e=v_6$.
\begin{align}
 u&\preceq_e K\mathcal I,\qquad
 v\preceq_e\xi_W(R_n),\qquad \|[v-1]\|\le e,\qquad
 e\|u\|\le1, \label{eq:auxv}\\
 \langle u,\mathcal I\rangle
 &\le5\kappa B_n c_a+15n(\log(4d)+4)+e,
 \label{eq:topflags}\\
 \langle u,v\rangle
 &\ge5\kappa B_n(c_a-\epsilon)-e.\label{eq:botflags}
\end{align}
Here $\mathcal I$ in \eqref{eq:topflags} concerns $(E,X)$.
The two estimates on $v$ in \eqref{eq:auxv} follow from
\eqref{eq:vtranslate} and the calculation after
\eqref{eq:vstable}. The bounds on $u$ are proved
in Section~\ref{sec:polyshift}. The entropy calculation
\eqref{eq:polyent} reduces \eqref{eq:topflags} to the
recovery estimate \eqref{eq:polyrecover}.

Take the same separated sides for $B$ as in
Section~\ref{sec:taylorlarge}. In \eqref{eq:pairtransport}
use \eqref{eq:largecontact} and the error $T^{-4}$ in
\eqref{eq:boxrecovery}, where $T=\mathcal T$. We obtain
\[
 [u,v]\ge5\kappa B_n(c_a-\epsilon/2)-1
 -T^{-1/2}\|J\|-T^{-4}(\|\xi'\|+\|u\|).
\]
The two error terms involving norms are together at most
$e$ for $T$ above a sufficiently large power of $\Theta$.
The unit loss is covered by $5\kappa B_n\epsilon/2$ since
$\kappa\epsilon\ge 10$ for all sufficiently large $n$.
This proves \eqref{eq:botflags}.

\begin{lemma}[Comparison with the full triangular array]
In\label{res:saanFull} the setting above assume \eqref{eq:auxv}--\eqref{eq:botflags} with $K=5n$,
$0<e\le1$, $\epsilon\le1/10$ and $\kappa=\lceil\epsilon^{-2}\rceil$.
Then
\[
 u\preceq_{\delta_0}K\xi_W(R_n),\qquad
 \delta_0\le108n^2\sqrt{\epsilon\kappa}.
\]
\end{lemma}
\begin{proof}
Subtracting \eqref{eq:botflags} from \eqref{eq:topflags} gives
$\langle u,\mathcal I\rangle-\langle u,v\rangle\le D$ with
\[
 D=5\kappa B_n\epsilon+15n(\log(4d)+4)+2e.
\]

By the addition and subtraction rules of
Section~\ref{sec:ratcut}, add $Kv\preceq_{Ke}K\xi_W(R_n)$
to $u\preceq_e K\mathcal I$ and subtract $K$ on both sides.
The right side becomes $K\xi_W(R_n)$ by \eqref{eq:cutsplit}.
On the left put $w=(Kv\boxplus u)\boxplus K\mathcal I^-$
and $c=\Pi_{E,X}w$, with $\mathcal I^-$ opposite to $\mathcal I$.
The projection inequality and $[w,c]=\|c\|^2$ give
$[c,u]\ge[w,u]$ since $u$ is fixed over $(E,X)$.
Now $[\mathcal I^-,u]=-[\mathcal I,u]$ by \eqref{eq:fullparallel}.
By contraction relative to $K[v-1]$ and superadditivity,
\[
 \|c\|\le\|u\|+K\|[v-1]\|\le\|u\|+Ke,\qquad
 [c,u]\ge \|u\|^2+K([v,u]-[\mathcal I,u])\ge\|u\|^2-KD .
\]
Expanding $d(c,u)^2$ and replacing $c$ by $u$ on both sides
of the translated distance gives $u\preceq_{\delta_0}K\xi_W(R_n)$ with
\[
 \delta_0=(1+K)e+2\sqrt{2KD+2Ke\|u\|+K^2e^2}
 \le108 n^2\sqrt{\epsilon\kappa}.
\]
Indeed put $h=\epsilon\kappa\ge10$. Since $\kappa\le h^2$
and $d=(n+1)\kappa$, we have
$\log(4d)+4\le\log(8n)+2\log h+4\le10n^2h$.
Using $B_n\le n^3$, $e\|u\|\le1$ and $e\le1$ gives
\[
 2KD+2Ke\|u\|+K^2e^2
 \le1550n^4h+30n+25n^2\le51^2n^4h .
\]
Also $(1+K)e\le6n^2\sqrt h$.
For smaller positive degree the same calculation with that degree
in place of $n$ gives the same upper bound in terms of $n$.
\end{proof}

\paragraph{Lowering the entries equal to one.}
\begin{lemma}[Successive lowering of the triangular array]
The\label{res:saanThin} following recursion gives $T_{\rm end}\le P^+$ pointwise,
with $P^+$ as in Section~\ref{sec:initial}.
Start at $T=R_n$. In descending order $l=n-1,\ldots,0$, put
$\alpha_l=(n-l)/(5n)$ and replace
\begin{equation}\label{eq:thinflags}
 T(i,j,k)\longleftarrow
 \begin{cases}
 \alpha_l+(1-\alpha_l)R_l(i,j,k)&i\le l,\quad T(i,j,k)=1,\\
 T(i,j,k)&\text{otherwise}.
 \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
On the nonnegative cells of the support, if $i+j<n$
the entry first drops at $l=i+j$.
It then remains $(n-i-j)/(5n)$. The other nonnegative cells
stay zero if initially zero. On the negative cells no entry
increases, so $T_{\rm end}\le P^+$ pointwise.
\end{proof}

\paragraph{Restriction to lower polynomial degree.}
For the rest of this section write $T=\mathcal T$ for the scale
and $A$ for the current array. Set $Q=W\lceil T\rceil^{12}$
and choose $W,N$ so that
\[
W\ge T^c(C/\epsilon)^n,\qquad
 N\ge W T^{3c} C^n(\kappa n)^C,
 \qquad \log Q\le T^{1/2000},
\]
with sufficiently large fixed $C\ge10$ and $c$, as in
Section~\ref{sec:capbox}.
In particular both $Q,W$
satisfy the hypotheses of Section~\ref{sec:smallproj}.
Apply Lemma~\ref{res:saanFull} first with retaining side $Q$.
For \eqref{eq:hidebottom} apply Bertrand's postulate
\cite[p.~194]{erdos32} to $\lceil4/\epsilon\rceil$ to obtain a prime
$4/\epsilon\le p_0\le10/\epsilon$.

The auxiliary primes in \eqref{eq:localcontact} can independently
be taken larger than $40/\epsilon$ when $\rho=\epsilon/2$.
Here $QT^{10}\le N$, and $W\ge T^c p_0^n$ gives
\[
 \frac{N}{2T^{10}}\ge \frac{4p_0^n}{\tau},\qquad
 W\ge\frac{8T^{10}p_0^l}{\tau}\quad(0\le l<n),
\]
since $\tau^{-1}$ is a fixed power of $T$ chosen before $c$.
This permits the comparison with $R_l$ on retaining side
$W$, uniformly in $l$. The separated auxiliary sides may
be chosen afresh for each degree.
\begin{lemma}[Comparison on the first polynomial columns]
With\label{res:saanColumns} the preceding choices and $0\le l<n$, translate only
the first $l+1$ columns of every family of $X$, extending the
translating vector by zero in all other columns. Then
\begin{equation}\label{eq:degreerestrict}
 u\preceq_{\delta_1}
 (n-l)\mathcal I\boxplus(4n+l)\xi_W(R_l),\qquad
 \delta_1\ll n^2\sqrt{\epsilon\kappa}+(n+1)v_7 .
\end{equation}

\end{lemma}
\begin{proof}
We first give a continuity estimate for these actions.
If two copies of the uniform random variable of $u$ disagree with
probability at most $dT^{-10}$ then their outputs are
within $T^{-1/2}$.
Indeed each of the underlying partition
flags changes by at most
$2\sqrt{e_{\rm bin}(dT^{-10})+dT^{-10}H(Z)}$
by the failure-binary digit calculation of \eqref{eq:polyshift}.

Apply Lemma~\ref{lem:evlip} to the two lists of rounded
inputs.
In bounding their normalized distances by the triangle
inequality through the corresponding unrounded inputs the total error is $8/T$ by Section~\ref{sec:polyshift}.

Subtraction
contracts also for different copies, by doing it on a full
uniform refinement of their joint variable as in
Section~\ref{sec:ratcut}.

We use the following composition rule. Write $x\preceq_\alpha y$
for translation of a first uniform variable by a function
of a second, and $y\preceq_\delta z$ for a change of the
second by a third.

If the difference of the two translations
before and after the change is the desired action of the
third on the first, then
\[
                       x\preceq_{2\alpha+2\delta} z .
\]
Indeed on the product of the three independent blocks,
each of the two transformations and its inverse moves their
sum of flags by at most its indicated term, using the
product metric.
Change the second, translate the first,
undo the change of the second and undo the original translation
of the first.

The second and third variables return to their
original values, and the first undergoes the desired action.
Cancel the independent second block.
If the difference is
correct except on a set of probability $\le dT^{-10}$,
compare the two final sums before cancelling the second
block, with additional error $T^{-1/2}$ when $x=u$.

Indeed for either action the first variable remains uniform
independently of the others, so one may use identical
parentheses and contraction.

For $1\le l<n$ take a fresh construction in degree $l$
with the same $\epsilon,\kappa,\varpi$ and side
$N_l=W\lceil T\rceil^c$, taking $c$ integral. In particular
\[
 WT^{10}\le N_l\le WT^{2c},\qquad
 N_l(1+d^2C^n)\le NT^{-10}
\]
by the choice of $N$ and $d=(n+1)\kappa$.
Write $Z_l,b_l,u_l$ for its
index and the evaluations before and after subtraction,
respectively.

Its set of families is chosen by
Lemma~\ref{lem:threeflags} in degree $l$.
In this application
the dimension is $d_l=(l+1)\kappa\le d$.
For the unit loss
in the lower pairing bound one still has
$5\kappa B_l\epsilon/2\ge 5/(2\epsilon)$ since
$B_l=\binom{l+2}{3}\ge1$.

Thus the comparison preceding
\eqref{eq:thinflags} is uniform even for fixed positive $l$
as $n$ tends to infinity.
For $l=0$
take just the uniform box of side $N_l$, $Z_l$ its lift
and $b_l=u_l=0$.
We have $|Z_{l,i}|\le NT^{-10}$
for all entries.

Use this index to translate the first
$l+1$ columns of $X$.
At a finite Taylor point, for
$i<l$ one needs only the jets through $i$ of $Z_l$ to
correct the jets through $i$ of $Z$.
For $l\le i<n$
use the whole $Z_l$.

At infinity the first $n-l$ terms
are unchanged and the last $l$ use the successive jets
of $Z_l$ starting at order zero.
More explicitly, write $J_{v,i}$ for the jet through $i$ and
$Z'$ for the new degree-$n$ index. For a finite point and $i<n$
pair $J_{v,i}Z$ with the following observation $H_i$,
\[
 H_i=\begin{cases}
 J_{v,i}Z_l&i<l,\\
 Z_l&i\ge l.
 \end{cases}
\]
At infinity take $H_i$ constant for $i<n-l$ and use
$J_{\infty,i-n+l}Z_l$ otherwise. Off the wrap event the
change in $J_{v,i}Z$ is determined by $H_i$, in both
directions. Each of $Z,Z'$ is uniform independently of $Z_l$.
Thus the joint flags for $(J_{v,i}Z,H_i)$ and
$(J_{v,i}Z',H_i)$ split as sums on independent blocks.
As in \eqref{eq:polyshift}, with $\theta=dT^{-10}$, the sum
of their distances over $i<n$ is at most
\[
 2n\sqrt{e_{\rm bin}(\theta)+\theta(H(Z)+H(Z_l))}
 \le T^{-2}
\]
since both entropies are $\le\Theta^5$ and $T$ exceeds a
sufficiently large power of $\Theta$. Hence
\[
 Y^{(n)}_v\preceq_{T^{-2}}
 Y^{(l)}_v\boxplus (n-l)\one_{v\ne\infty}U(Z_l).
\]
The finite coordinates have weights three each. By
\eqref{eq:evindep} and translation in the full line this
yields
\[
 b\preceq_{T^{-1/2}} b_l\boxplus6(n-l)U(Z_l).
\]
Indeed, multiply the input comparisons by $a_v\varpi$
as in Section~\ref{sec:polyshift}.
Use the clipped integral
data for the two degree lists and, at each finite node, add
to the second list the clipped integral rounding of
$3(n-l)\varpi U(Z_l)$.

Its normalized error is at most
$2/T$ by the Gaussian tail bound.
On the second block
\eqref{eq:integralshift} adds these two shifts to the
evaluation in degree $l$.
Apply \eqref{eq:evindep} to
separate the two blocks before and after translation.

Lemma~\ref{lem:evlip}, centering and division by $\varpi$
thus give the stated bound.
For the two lists allow $4/T$ each on both sides, and for each
shift $2/T$ on both sides at input and output. The total, including
the case $l=0$, is at most
\[
 10T^{-2}+2\cdot2\cdot4/T+2\cdot2\cdot2\cdot2/T\le T^{-1/2}.
\]

Now \eqref{eq:polyrecover} in degree $l$ replaces $b_l$
by $u_l\boxplus5lU(Z_l)$ within $v_6$, trivially also
at zero. Replacing $b_l$ at both endpoints costs at most
$2v_6$. On the full line of $Z_l$ the coefficient is now
$5l+6(n-l)=5n+(n-l)$. By \eqref{eq:cutsplit} and
Lemma~\ref{res:sflrules}, subtraction of $5n$ gives
$u\preceq_{T^{-1/2}+2v_6}u_l\boxplus(n-l)U(Z_l)$.
On this new input translate the box coordinate by $D$
of side $W$.

The comparison with $R_l$ in Lemma~\ref{res:saanFull} has error
$\le108 n^2\sqrt{\epsilon\kappa}$, and at zero is trivial.
The full flag translates exactly with the full flag of $D$
retained, by bijectivity on the pair.

Add these comparisons
and add $4(n-l)\xi_W(R_l)$ on the right, allowed since
the zero flag on the left has zero displacement with any
right input.
The coefficient becomes $5l+4(n-l)=4n+l$.
The difference of the two integer indices of degree $l$
is $\widetilde D$ except for wraps with probability
$\le dW/N_l\le dT^{-10}$. Hence in the composition rule
we may take
\[
 \alpha=T^{-1/2}+2v_6,\qquad
 \delta=108n^2\sqrt{\epsilon\kappa},\qquad
 \delta_1=2\alpha+2\delta+T^{-1/2}.
\]
This proves \eqref{eq:degreerestrict}, including $l=0$.
\end{proof}

\paragraph{One step and the final change of side.}
Take independent boxes $B,D$ of sides $Q,W$ in all columns
and in the restricted columns respectively. Let $\iota$
extend by zero. Suppose the current comparison on side $Q$
has error $D_s$. Translate $X$ by the representative of
$B-\iota\widetilde D\bmod Q$, then by $\iota\widetilde D$,
retaining the sum
\[
 K\xi_Q(A,B-\iota\widetilde D)
 \boxplus\big((n-l)U(D)\boxplus(4n+l)\xi_W(R_l,D)\big).
\]
The arguments $B-\iota\widetilde D,D$ are independent, so
Lemma~\ref{res:saanColumns} bounds the error by $D_s+\delta_1$.
The net action is
translation by $\widetilde B$ off wraps of probability
$\le dW/Q$, adding at most $T^{-1/2}$ by continuity.

Project the comparison onto the joint variable of the
degree $n$ input and $B$.
This observation is unchanged
up to recoding by the net action with $\widetilde B$.
By \eqref{eq:jointfix} the retained sum is replaced by its
projection over $B$, with projections computed separately
for each coordinate.

For a restricted coordinate put $\lambda=\alpha_l$,
$g=R_l$, $g'=\one_{A=1}$ and $p=A-(1-\lambda)g'$.
The entries already lowered are smaller than $\lambda$,
and $g\le g'$ by the descending order.
Thus $p$ is
decreasing in the digit index, $p\le\lambda$ and
$p=\lambda$ on $g'=1$.

Formula \eqref{eq:thinproj}
after division by $K$ gives the new function
$p+(1-\lambda)g$, exactly \eqref{eq:thinflags}.
By the scaling estimate after \eqref{eq:smallgram} and
\eqref{eq:thinproj}, the total distance on one coordinate
after division by $K$ is at most
\[
 T^{-2/5}+T^{-1/200}\le v_6=T^{-1/729}
\]
for large $T$.
Here $(4n+l)/K=1-\lambda$, so the sole scaling error
comes from replacing $(1-\lambda)\xi_W(g)$ by
$\xi_W((1-\lambda)g)$. For an unrestricted coordinate the
projection fixes its original flag.
Hence one may use
\[
 D_{s+1}=D_s+\delta_1+T^{-1/2}+2K v_6\sqrt d,\qquad
 D_0=\delta_0 ,
\]
using the product metric and allowing the replacement on
both sides. All arrays at successive stages satisfy the
support and monotonicity assumptions just used.

Finally if $a\le b$, the small observations on sides $Q,W$
satisfy $a(B)\preceq_{6/T}b(D)$ for translation by
$\widetilde D$.
Indeed adjoin the full partition of a fresh box $C$ with
$\log|C|$ near $T^{3/4000}$. By \eqref{eq:cellsmall} the
two endpoint replacements by the large realizations at
$C+\widetilde B$ and $C+\widetilde{(B+D\bmod Q)}$ cost
$2/T$ in all, where $B$ has side $Q$. The second argument
equals $C+\widetilde B+\widetilde D$ except on a set of
probability at most $W/Q$, adding $O(T^{-7/2})$ by
\eqref{eq:cellcontinuity}. Apply \eqref{eq:cellshift} to
$C+\widetilde B,D$ with intermediate side
$\lceil\exp(T^{1/1600})\rceil$, retaining $b(D)$ and adding
the full partition of $C$ last. The hypotheses on this side
follow from $\log W\le T^{1/2000}$ and
$\log(1/\tau)=O(\log T)$. Cancel the full partition at
the original endpoints by \eqref{eq:disjointmetric}. The
total is $2/T+3/T+O(T^{-7/2})\le6/T$.

With $A=T_{\rm end}\le P^+$ by Lemma~\ref{res:saanThin}, this gives the
comparison of the two vector observations with error
$6K\sqrt d/T$.
Apply the composition rule to translation
of $X$ by $B$ and translation of $B$ by $D$.
The final comparison has error at most
\[
 2D_n+12K\sqrt d/T+T^{-1/2}
 \ll n^3\sqrt{\epsilon\kappa}+v_7 .
\]
Here the fixed powers of $\Theta$ times $v_6$ are bounded
by $v_7$, and $n^2v_7$ is absorbed by the first term.
This proves the upper function estimate of
Section~\ref{sec:initial}.

\section{Interpolation over the field}\label{sec:transfer}\label{part:41}
We prove \eqref{DF} for the arrays of Section~\ref{sec:upper}
using the residue functions of Section~\ref{sec:primes}.
For polynomials of degree at most $r$, the exponent $v$ of a
monomial changes under this construction according to
\[
 v\longmapsto
 \begin{cases}
 v&\sigma=\tau,\\
 r-v&\sigma\ne\tau.
 \end{cases}
\]

\subsection{Approximation after reduction}\label{part:42}
The height estimate in Section~\ref{part:21} requires one
rational filtration for all auxiliary primes. We measure its
error after reduction at each prime, using the norm and
height of Section~\ref{sec:geometry}.

Let $N=\lceil x\rceil$ be the residue
depth. Write $\omega_P$ for the auxiliary weights, supported on
a finite set of split primes, and $\Lambda$ for their parameter.
We take the scales so that
\[
 \sum_P\omega_P=1,\quad 0\le\omega_P\le\frac{\log P}{\Lambda},
 \quad S^{50}\le G,\quad\log G\le S,\quad G^{1000}\le\Lambda .
\]

For the primes used below $P>r$, $P\ge7$, $P\ge2H$ and
$\rho_P:\OO_M\to\Z/P^N\Z$ is a chosen reduction.
The finitely many primes dividing norms of nonzero differences
among $1,2,3$ and the conjugates of $\varpi$ are avoided.

For inputs $X_i$ jointly uniform in the boxes of side $Q$, let
$V_{i,\sigma}=\sigma\widetilde X_i$, lifting in a fixed integral
basis. Over $\Q$ take one coordinate and the ordinary lift. A
compatible $E$ at $P$ is jointly uniform modulo $P^N$ and satisfies
\[
 \Pr(E_{i,\sigma}\ne\rho_P V_{i,\sigma})\le S^{-20}
 \quad\text{for every }i,\sigma .
\]
Write $Z_P(A,E)$ for the cone sum over the coordinates of the
residue realizations of the layers $A$ on $E$ defined by
\eqref{eq:resflag}. A bound $(B,e)$ means that for every $X$
there are a centered rational filtration $y$ and numbers $f_P$ with
\[
 \begin{gathered}
 R(y)\le S^3,\qquad\operatorname{ht}(y)\le B,\qquad
 f_P\ge0,\qquad\sum_P\omega_P f_P\le e,\\
 \operatorname{dist}(\bar y_P,Z_P(A,E))\le f_P
 \quad\text{for every $P$ in the support and every compatible $E$}.
 \end{gathered}
\]

Here $\bar y_P$ is the reduction of the filtration.
We also allow $A=A^{(P)}$ to depend on $P$, with uniform
bounds on the layers.
Only the target changes with $P$.

The word filtration $y$ is still chosen once for all primes.
The radius bound applies \emph{after} centering.
In fact if
$y^\circ$ denotes the translate of $y$ by $-m(y)$, then for a
centered target $Z$ the joint law gives
\[
 d(\overline{y^\circ}_P,Z)^2=d(\bar y_P,Z)^2-m(y)^2,
 \qquad R(y^\circ)\le R(y)+|m(y)|.
\]
Translation preserves height.
When restoring the bound
we first clip to $[-S^3/2,S^3/2]$ and then center, as in
the proof following \eqref{eq:budgettail}.
For the
intermediate sums we use the centered version of the
two-summand estimate following \eqref{eq:retainres}.

In an intermediate estimate we allow radius $R$ and,
for each compatible
family, errors $f_P+\delta$ outside a set of weight $\le\delta$,
with the same bound on $\sum\omega_P f_P$.
Its targets use
translated inputs.
In coefficient notation put
\[
 (T_r(s)E)_i=\sum_{j=i}^r\binom ji s^{j-i}E_j,\qquad
 T_r(s)T_r(t)=T_r(s+t).
\]
Indeed these are the coefficients of $\sum_j E_j(X+s)^j$.
We group $E$ by $(\nu,\sigma)$ and apply this matrix to each group.

\subsection{Three translates of a common function}\label{part:43}
We realize the same family after the three substitutions
$X\mapsto X+s$, $s=1,2,3$. Section~\ref{part:49} uses the
resulting filtrations to evaluate at $s_0=\tau(\varpi)$.

Write $q_1=q\lceil S^{20}\rceil^{2g}$, $q_2=q_1 m$,
$q_3=q_2 m$, where $m=\lceil m_*\rceil$ dominates
$\max(4^r,C_\varpi^r)S^{30}$ for the fixed constant of the lift.
Set $a_{\nu,v}=c_t+(r-v)b_\nu$. 

\paragraph{Accuracy of the rational input.}
We specify the order of choices in invoking the scalar
estimate. Use accuracy $x^{-3A_1-14}$ in
Section~\ref{sec:scalar}. The number $L_2$ and radius
are bounded by fixed powers of $x$ independent of the
final upper bounds for the side and the prime mass.
If $x^{a_R}$ bounds the scalar radius, take
\[
 c'_0>8A_1+40+|a_Q|+|a_R|,\qquad S=x^{c'_0}.
\]
Indeed $D\le 2^{11}x^{2A_1+7}$, whence
\[
 2D^2 L_2(r+1)d
 \le 2^{23}\cdot51d\, x^{4A_1+14+a_Q+9/10}=o(S).
\]
Also $B_0,D^4,x^{a_R},x^{3A_1+14},x^4=o(S)$.
These bounds are uniform in $n$ and precede the
choice of the auxiliary prime interval.
Take $m$ the ceiling of
$S^{30}\max(4^r,C_\varpi^r)$.
Then $\log(q_3/q)\le O_\varpi(n)+O((\log x)^2)$.

Choose the prime mass and $G$ as in Section~\ref{sec:primes},
enlarging both to meet the bounds above. For a layer error
at most $S^{-40}$ take $c$ after $c'_0$ with
\[
 c>1000(\lceil100c'_0\rceil+2)>5000+40(c'_0+A_1+1),
\]
also meeting the earlier scalar requirements.
In particular $S\le\mathcal T$. Write $b_{\rm sc}\ge1$
for the fixed exponent called $b$ in the paragraph on
precision and compatible lists in Section~\ref{sec:highproof}.
At the field and rational scales, respectively, we have
\[
 \max\{\mathcal T^{-c},(\mathcal T^{40})^{-b_{\rm sc}}\}
 \le\mathcal T^{-1}<S^{-40},\qquad
 2/\mathcal T\le x^{-3A_1-14}.
\]
At depth $N$ a coupling by complete periods works in both
constructions, since
\[
 \frac{dY_{\rm sc}^N}{q_3}
 \le\exp\big(-x^2+O(x\log x)\big)
 \le\min\{\mathcal T^{-4c-4},
                (\mathcal T^{40})^{-4b_{\rm sc}-4}\}.
\]
Projection to depth $n$ cannot increase the probability of
disagreement. The bound holds for each fixed upper bound on
$\log Y_{\rm sc}/\log x$.

Fix $c'$ before choosing $V$. In the field calculation take $G=G_0^3$,
since
$\Lambda\ge G_0^c$, $\log G_0=O(\log x)$, and $G_0$
dominates $S^{50}$, the direct realization bounds and
$H$ times the fixed polynomials in $x$ occurring in the
bounds.

In fact $G_0=\mathcal T^{(a+2)(c+c')}$ whereas
$H\le\mathcal T^a x$.
The upper bound
$\log Y_{\rm sc}=O(\log x)$ then gives $Y_{\rm sc}^N S^{80}\le q$.
These choices only raise
the lower threshold on $x$ in the comparison of
$\log q_3$ with $x^2,x^3$ when $\log q=O(x^2)$ and
$\log q\ge x^2$.

At $q_3$ take the rational approximant of
Section~\ref{sec:scalar} and multiply it by
$\lambda_0=L_2^{-1/2}$.
On the same input use the
individual direct realizations of the functions $b_\nu$.
They agree with the small-side realizations to
$2/\mathcal T$ by \eqref{eq:directsmall}, including
when the maximum depth is extended by zero.

Here we
can choose $\mathcal T$ so that
$\log q_3\le\mathcal T^{1/2000}$ and the comparison
error after normalization is $\le x^{-3A_1-14}$.
Alternatively choose these direct realizations in the
last comparison of Section~\ref{part:34}.

For every prime take one complete-period coupling.
The sum of the direct realizations reduces to the
sum of their residue targets up to error $S^{-8}$
off weight $S^{-9}$.
To verify this, first replace
the terms by their word approximants and successively
apply the two-summand estimate after \eqref{eq:retainres}
with size $G^2$ and tolerance $S^{-16}$.

Their initial
heights and radii are $\le G$, and all intermediate
heights and radii are $<G^2$ by the additive bounds
there and $L_2\le S$.
The total error on either side
is $\le 2S(S^{-16}+2S^{-40})$, and the exceptional
weights sum to $\le S(S^{-16}+S^{-40})$.

More explicitly, let $y$ be the unscaled scalar approximant,
$J$ the sum of direct realizations and $Z_P$ their joint
target. By the scalar estimate and \eqref{eq:directsmall},
\[
 \lambda_0 d(y,J)
 \le \lambda_0\sqrt{L_2}\big(x^{-3A_1-14}+2/\mathcal T\big)
 \le 2x^{-3A_1-14}.
\]
Here one uses the product metric on the $L_2$ independent
inputs. Let $J_0$ be the rational sum of the word approximants.
On the good primes, contraction of reduction gives
\begin{align*}
 d(\lambda_0\bar y_P,\lambda_0 Z_P)
 &\le\lambda_0\bigl(d(y,J)+d(J,J_0)+d(\overline{J_0}_P,Z_P)\bigr)\\
 &\le x^{-3A_1-12}+S^{-8}.
\end{align*}
Here the last two distances together are at most $4S(S^{-16}+2S^{-40})$.

The clipping and change of coupling after
\eqref{eq:budgettail} give the bound
$(\lambda_0D_Q,x^{-3A_1-12}+S^{-1})$.

\paragraph{Addition on a common tuple.}

For each $v$ and each of the $d$ basis coordinates take the $n$ cyclic
permutations of $i$ in $\nu=(t,i,m')$ and $r-v$ additional
identity copies. At each index this gives
\[
 \lambda_0\left(\sum_{i'=0}^{n-1} b_{(t,i',m')}+(r-v)b_\nu\right)
 =\lambda_0 a_{\nu,v},\qquad
 d\sum_{v=0}^r(n+r-v)=B_0 .
\]
Extend each such list by zeros on unused coordinates.
Use a single sequence of additions as after \eqref{eq:retainres}
at tolerance $S^{-16}$.
The targets on the same tuple add by \eqref{eq:digitpair}.
Their partial sums are decreasing in the digit index and
bounded by $\lambda_0(n+r)\le S$ since each $b_\nu$ is an
indicator. Also $N\log P\le S$ by $\log Y_{\rm sc}=O(\log x)$.
Thus Lemma~\ref{res:intgauss} applies to the final target.
The running radius is
$\le S^5$, and the height increases over the sum of the
individual heights by $O(S^8)$ in all, since there are
at most $S$ terms.

The average of the sum of the initial errors is bounded by the sum of their averages.
On the
one complete-period coupling at each prime the extra
error and exceptional weight are both $\le S^{-15}$.
Clip and change couplings just once as after
\eqref{eq:budgettail}.
This gives
\[
 B_1=B_0\lambda_0D_Q+S^{30},\qquad
 e_1=B_0(x^{-3A_1-12}+S^{-1})+S^{-1}.
\]
Apply the next construction separately for $s=1,2,3$. This change of
basis and modulus gives the field assertion at $q_2$ with targets
$Z_P(\lambda_0 a,T_r(s)E)$ and parameters
\[
 B_2=B_1+S^{31},\qquad e_2=e_1+S^{-1},\qquad
 R=S^5,\qquad\delta=S^{-11}.
\]
For $s=1,2,3$ the sum of absolute values in column $j$ of $T_r(s)$
is $(1+|s|)^j$. Summing these bounds over $j$ gives the
bound for each individual coordinate used in Section~\ref{sec:boxsplit}.

\subsection{Removing the extra digits in a change of modulus}\label{sec:boxsplit}\label{part:44}
A unimodular change of coordinates preserves the uniform
distribution on a box modulo $qm$. For the least representatives,
the carry depends only on the higher digits outside a set of
probability at most $4lC/m$. We use these digits to pass from
the modulus $q_3$ of Section~\ref{part:43} to $q_2$. After
interpolation in Section~\ref{part:49}, we pass from $q_2$ to
$q_1$ in Section~\ref{part:50}.

\begin{lemma}[A unimodular change of representatives]
Let\label{lem:boxlift} $D$ be an integral unimodular matrix of size $l$ with
\[
 \max_{1\le i\le l}\sum_{j=1}^l|D_{ij}|\le C,\qquad C\ge1.
\]
Take $(X,T)$ uniform on $(\Z/q\Z)^l\times(\Z/m\Z)^l$.
Using least representatives, put
\[
 Z=D(\widetilde X+q\widetilde T)\bmod qm,\qquad
 c(T)=\left\lfloor D\widetilde T/m\right\rfloor.
\]
Then $Z$ is uniform on $(\Z/qm\Z)^l$ and
\[
 \Pr\big(\widetilde Z\ne D\widetilde X+qD\widetilde T-qm\,c(T)\big)
       \le4lC/m.
\]
\end{lemma}
\begin{proof}
The map $(X,T)\mapsto\widetilde X+q\widetilde T\bmod qm$ is bijective
by division by $q$. Since $D$ is invertible modulo $qm$ and $m$,
$Z$ is uniform, as is
\[
 R=D\widetilde T-mc(T)\in\{0,\ldots,m-1\}^l.
\]
Since $\|D\widetilde X/q\|_\infty\le C$, a further carry requires
$R_i<C$ or $R_i\ge m-C$ for some $i$. Its probability is at most
\[
 \sum_{i=1}^l\Pr(R_i<C\ \text{or}\ R_i\ge m-C)
 \le \frac{2l\lceil C\rceil}{m}\le\frac{4lC}{m}.
\]
\end{proof}

\paragraph{The operation on filtrations.}
Realize $T$ on coordinates independent of $X$. Write $T^+$
for $\mathcal F(T)$ and $T^-$ for the image of the partition
path which on those coordinates is equality up to $-1$ and the
indiscrete partition afterwards. Use the usual extension on the
other coordinates. For general placements transport by a common pattern
permutation. Set
\[
 \mathcal D_T(y)=(y\boxplus S T^+)\boxplus S T^- .
\]
The parentheses
matter. The two paths are opposite on the coordinates of $T$.
There is no cancellation rule for them across arbitrary $y$.

\begin{lemma}[Addition of signed partition paths]
For\label{res:anSigns} one chosen target per prime take a centered rational
approximant of radius $R\le S^7$, height $B\le 3G$,
average error $e$ and exceptional parameter $\delta$.
For $H(T)\le S^2$ application of $\mathcal D_T$
to the targets gives bounds
\[
               R+S^4,\quad B+S^{30},\quad e,\quad
               \delta+S^{-12}.
\]
In fact a list of up to four successive additions of
either sign, with coefficients between zero and $S$
and the same entropy bound, has these allowances.
\end{lemma}
\begin{proof}
For each scaled path the standard deviation is at most
$S^2$.

Apply \eqref{eq:gaussianround} with clipping
radius $S^3$, spacing $S^{-16}$ and centering.
The error
is at most $2S^{-16}$ also in every reduction, since
the steps of the partition path reduce to the corresponding
steps there and their ranks are preserved.

The Gaussian
tail bound used after \eqref{eq:budgettail} applies.
Each height is $O(S^2)$ and the centered radius is
$\le2S^3$.
Now use the two-summand estimate following
\eqref{eq:retainres} in the specified order with
$H=G^2$, $h=S^{-16}$.

Intermediate radii and heights
are below $G^2$ and the height increment at each
addition is $O(S^9)$ by $\lambda\le S$ and $\log G\le S$.
The extra error is at most $12S^{-16}$ off additional
weight $4S^{-16}$.

The existence assertion follows
by contraction.
In particular with at most $S$ successive
operations starting at $R\le S^6$ and $B+S^{31}\le G$
the increases are at most $S^5,S^{31},0,S^{-11}$.
\end{proof}

\begin{lemma}[Removal of a known residue translation]
Let\label{res:anTranslation} $E_i$ be independent uniform residues, independent
of a uniform index $T$. For nonnegative decreasing layer arrays
$A$ bounded by $S$, units $\epsilon_i$ and arbitrary functions $\psi_i$,
\begin{equation}\label{eq:knowndigit}
 Z_P(A,(\epsilon_i E_i+\psi_i(T))_i)\boxplus S U_P(T)
       =Z_P(A,E)\boxplus S U_P(T).
\end{equation}
Writing $V=Z_P(A,E)$ and $V'$ for the translated flag, one has
$\mathcal D_T(V'\boxplus W)=V\boxplus W$ for any $W$ fixed over $T$,
with the opposite path chosen in the original splitting.
\end{lemma}
\begin{proof}
For a single coordinate this is the residue identity
in the proof of \eqref{eq:modtransport} after scaling
by $S$.
Change one coordinate at a time. Indeed, with
$E_i'=\epsilon_i E_i+\psi_i(T)$ and $q_i$ the size of the residue ring at $i$,
\[
 \Pr(E'_j=y_j\ (j\ne i)\mid T,E_i)
 =\prod_{j\ne i}q_j^{-1}.
\]
The formula holds also if some $E'_j$ are replaced by $E_j$.
Product addition therefore separates those coordinates at each step.
Keep the opposite $T^-$ in the original splitting
of $E$ from $T$.
If $W$ is fixed over $T$, then
it lies in the parallel set of this full line by the
full line calculation following \eqref{eq:resind}.

In the splitting using the translated inputs, $W$ is
unchanged since the translating permutation preserves
$T$.
In each splitting apply the residue version of
\eqref{eq:disjointassoc} following \eqref{eq:resind}.

The two factors are the ray through $V'$ (respectively $V$)
and the whole cone on the coordinates of $T$.
The ray has zero
invariant projection by the argument after \eqref{eq:digitpair}.
In particular every point on it pairs to zero with $W$,
$S T^+$ and $W\boxplus S T^+$.

This is enough for the
flat triangle calculation with vertex $V'$ or $V$,
regardless of the invariant projection of $W$.
Thus by \eqref{eq:knowndigit},
\[
 \begin{aligned}
 (V'\boxplus W)\boxplus S T^+
   &=(V'\boxplus S T^+)\boxplus W\\
   &=(V\boxplus S T^+)\boxplus W
    =V\boxplus(W\boxplus S T^+).
 \end{aligned}
\]
Add $S T^-$ to the last expression, using only the
original splitting, to obtain
$\mathcal D_T(V'\boxplus W)=V\boxplus W$. In
particular $\mathcal D_T(V')=V$. The opposite adapted
to the translated inputs could be different.
\end{proof}

\paragraph{From $q_3$ to $q_2$.}
Take $l=d(r+1)L_2\le S$, $X$ the desired input of side $q_2$
in integral basis coordinates, and $T$ of side $m=q_3/q_2$.
Apply Lemma~\ref{lem:boxlift} to the direct sum of $T_r(s)$
over the groups and basis coordinates.

For each translate $|s|\le3$ the required bound is
\[
 \max_{0\le i\le r}\sum_{j=i}^r\binom ji |s|^{j-i}
 \le\sum_{j=0}^r(1+|s|)^j\le 2\cdot4^r .
\]
The exceptional probability
is $\le8S^{-29}$.
We have $H(T)=l\log m\le S^2$.
For each $P$, couple the basis entries of $X$ to a uniform
vector $F_0$ modulo $P^N$, independent of $T$, by retaining
the residues on full periods as in Section~\ref{sec:primes}.

Retain also the quotient on those periods and independently
resample both on the remainder, using only fresh coordinates
off the block of $T$. More precisely, for $a=\lfloor q_2/P^N\rfloor$
the retained pair on $\widetilde X_i<aP^N$ is uniform on
$\{0,\ldots,P^N-1\}\times\{0,\ldots,a-1\}$, which is also
the law used for resampling. Thus for every prime the
untranslated $DF_0$ is supported off the same $T$ block.
This fixes one opposite $T^-$ for all applications of
Lemma~\ref{res:anTranslation}.
The chance of a change per
entry is at most $P^N/q_2\le S^{-80}$.
Hence
\[
 E'=DF_0+\psi(T),\qquad
 \psi(T)=q_2D\widetilde T-q_3 c(T)\pmod {P^N}
\]
is jointly uniform. A given output entry uses at most $l\le S$
basis residues. The union bound for incomplete periods, together
with the carry estimate, gives
\[
 \Pr(E'_i\ne\widetilde Z_i\bmod P^N)
 \le8S^{-29}+lS^{-80}\le S^{-20}.
\]

The rational bound at $Z$ gives the field approximant for these
chosen residue inputs with parameters $(S^3,B_1,e_1,0)$.
Indeed extension gives $d$ copies on
restriction of scalars, with degree divided by $d$, and preserves
the residue targets for rational inputs. Apply $\mathcal D_T$
once by Lemma~\ref{res:anSigns}. For the repeated layers $\lambda_0 a$ of the preceding
subsection we have
\begin{align*}
 \operatorname{dist}\big(\mathcal D_T Z_P(\lambda_0 a,E'),
                         Z_P(\lambda_0 a,DF_0)\big)&\le6S^{-13},\\
 \operatorname{dist}\big(Z_P(\lambda_0 a,DF_0),
                         Z_P(\lambda_0 a,T_r(s)E)\big)&\le S^{-5}.
\end{align*}
The first removes $\psi(T)$ by Lemma~\ref{res:anTranslation}
and in fact has zero left side.
For the second transform
the residue tuple $F_0$ by the conjugate basis matrix.
Its image agrees with a given compatible $E$ except on
a set of probability $\le S(S^{-20}+S^{-80})$ by the
union bound.

This also controls disagreements after the
Taylor transformation.
The continuity bound
$4S^2\Delta(2S^{-19},S)\ll S^{-41/8}\le S^{-5}$
applies for sufficiently large $S$.
The matrix
$(\rho_P(\sigma\omega_i))_{\sigma,i}$ is invertible by
\eqref{splitbox}, acts between identical layers and commutes
with $T_r(s)$, which acts on the other index.

For clarity, over $\Z/P^N\Z$ an invertible matrix has a
unit in its first column by reduction modulo $P$. Interchange
coordinates and multiply by a unit to obtain a pivot one,
then clear the column by shears and induct on the remaining
invertible minor. Back substitution clears the remaining
entries. Permutations and multiplication by units preserve
the sum on identical layers. Each shear preserves it by
Lemma~\ref{res:intshear} with exponent zero and both arrays
equal, since its two inputs are independent uniforms and
each intermediate matrix preserves the uniform product law.
The two errors
sum to at most $1/(2S)$.
Thus the new approximant works for
every such $E$, with
\[
 S^3+S^4\le S^5,\quad B_1+S^{30}\le B_2,\quad
 e_1+1/(2S)\le e_2,\quad S^{-12}\le S^{-11}.
\]

In particular a single choice of rational approximant works
before the compatible residues are specified.

\subsection{Polynomial interpolation of filtrations}\label{part:45}
At each of $s=1,2,3$ the filtration prescribes a subspace for
each Taylor coefficient. Evaluation at $s_0$ gives a new
filtration. The distance estimate below controls the effect of
rounding the three inputs in Section~\ref{part:49}.

For integer steps $z_s$ of integral radii $R_s$ at $s=1,2,3$ set
$R_\Sigma=\sum_s R_s$. In the space of polynomials with coefficients
in the ambient space $V$ use
\[
 V_e=\{F\in V[X]:\deg F<e,\quad
 [Y^j]F(s+Y)\in(z_s)_{R_s-j}\text{ for all }s\in\{1,2,3\},\ j\ge0\}.
\]
At a point $s_0$ distinct from the nodes the step at $u$ is the
evaluation of $V_e$ at $s_0$, with
$e=(R_\Sigma-\lceil u\rceil+1)_+$.
Denote this integral evaluation by $J(z;s_0)$.
For any finite set of distinct projective nodes use homogeneous
forms of degree $e-1$ when $e\ge1$, and put $V_0=0$. In the
affine chart the form associated to $F$ is $Y^{e-1}F(X/Y)$,
so the coefficients at infinity are those of $Y^{e-1}F(1/Y)$.
Evaluation is taken at a nonzero representative of the point.
Changing this representative multiplies the image by a nonzero
scalar. Multiplication by a linear form nonvanishing at the
evaluation point shows that the images are nested, since at each
node it replaces each Taylor coefficient by a combination of
that coefficient and earlier ones.

\begin{lemma}[Ranks and mean of polynomial evaluation]
The\label{res:saanMean} output $J(z;s_0)$ is independent of the choice of integral
radii, has radius at most $R_\Sigma$, and satisfies
$m(J)=\sum_s m(z_s)$. For $e\ge1$,
\[
 \ker(\operatorname{ev}_{s_0}|_{V_e})=(X-s_0)V_{e-1},\qquad
 \operatorname{rank}(\operatorname{ev}_{s_0}V_e)
 =\operatorname{rank}V_e-\operatorname{rank}V_{e-1}.
\]
\end{lemma}
\begin{proof}
The conditions disappear for $j\ge2R_s$. A form vanishing
at $s_0$ is divisible by the linear form defining $s_0$,
written $X-s_0$ in the affine chart. Multiplication by this form
on truncated Taylor series
and its inverse preserve the conditions, since the allowed spaces
increase with $j$.
The images are nested and vanish at $e=0$. Let $L_s$ be
a linear form vanishing at the node $s$. If $e>2R_\Sigma$,
multiply $\prod_s L_s^{2R_s}$ by a form of the remaining
degree nonzero at $s_0$. Its vector multiples give the full
evaluation image $V$.

Increasing $R_s$ by one forces the constant Taylor
coefficient at $s$ to vanish. Division by $L_s$ then
recovers the old conditions, and multiplication by $L_s$
is the inverse, with degree allowance increased by one.
The same conclusion holds if the old allowance was zero,
since a constant divisible by $L_s$ is zero.
For $e\ge2R_\Sigma$ the map to all Taylor coefficients
of orders $<2R_s$ is surjective. In fact its scalar
kernel consists of the multiples of $\prod_s L_s^{2R_s}$
and has dimension $e-2R_\Sigma$. A scalar right inverse
acts on vector coefficients as well, including when
one of the nodes is at infinity.
Thus
\begin{align*}
 r(V_e)&=e-\sum_s\sum_{j=0}^{2R_s-1}(1-r((z_s)_{R_s-j}))\\
 &=e-R_\Sigma+\sum_s m(z_s).
\end{align*}
Here $r$ and $m$ are normalized rank and mean as in
Section~\ref{sec:geometry}. Summing the evaluation ranks from
$e=1$ to $2R_\Sigma$ gives $m(J)=\sum_s m(z_s)$.
\end{proof}

\begin{lemma}[Continuity of evaluation in the interpolation data]
For\label{lem:evlip} data $z=(z_s)_s$ and $z'=(z'_s)_s$ on the same nodes,
\[
 \operatorname{dist}(J(z;s_0),J(z';s_0))
 \le\sum_s\operatorname{dist}(z_s,z'_s).
\]
\end{lemma}
\begin{proof}
Change the input at $s$ from $A$ to $B$, keeping common radii.
For $t\in\Z_{\ge0}$ put
\[
 W_e=\{F\in V_e:L_s^t F\in V'_{e+t}\},
\]
where $L_s$ vanishes simply at $s$ and nowhere else on
the projective line.
Only the conditions at $s$ change, from $A_{R_s-j}$ to
$A_{R_s-j}\cap B_{R_s-j-t}$. Hence
\[
 r(V_e)-r(W_e)\le\sum_{a\in\Z}r(A_a,B_{a-t}).
\]
Indeed the map to the Taylor coefficients modulo the intersections
has kernel $W_e$, and its image rank is at most the sum of the
individual quotient ranks. Since $s_0\ne s$, the image of $W_e$
lies in $J_{u}\cap J'_{u-t}$ for $u=R_\Sigma+1-e$.

The kernel argument of Lemma~\ref{res:saanMean} applies to $W_e$
as well. Consequently, writing
$D_e=r(V_e)-r(W_e)$, we have
\[
 r(J_u,J'_{u-t})\le D_e-D_{e-1},\qquad
 \sum_{u\in\Z} r(J_u,J'_{u-t})\le\sum_{a\in\Z}r(A_a,B_{a-t}).
\]
Here one sums $1\le e\le2R_\Sigma$ and uses $D_0=0$.
For the joint rank law of $J,J'$ write $U,U'$ for the two
weights. Then
\[
 \sum_u r(J_u,J'_{u-t})
 =\mathbb E\#\{u\in\Z:U'+t<u\le U\}
 =\mathbb E(U-U'-t)_+ .
\]
The same identity for the weights $V,V'$ of $A,B$ gives
$\mathbb E(U-U'-t)_+\le\mathbb E(V-V'-t)_+$.
Add the reversed inequality and use
$|n|+2\sum_{t\ge1}(|n|-t)_+=n^2$ for $n\in\Z$. Thus
$\mathbb E(U-U')^2\le\mathbb E(V-V')^2$.
The triangle inequality over the nodes finishes the proof.
\end{proof}

\begin{remark}
The integral evaluation need not be homogeneous over $\Q$.
For example, in $\Q^2$ give the line $\Q(1,s)$ weight one
and the quotient weight zero at each $s=1,2,3$.
Evaluate
at zero.
For weight two and radii one, a pair $(f,g)$
of degree $\le1$ must satisfy $g(s)=sf(s)$.

Hence $g=Xf$
and $f$ is constant.
No nonzero constant pair is allowed,
so the largest weight is two.
By the mean formula the
weights are $2,1$.
Double the data and take radii two.
For weight four the
degree bound is two, and in addition $g'(s)=sf'(s)$.
With
$D=\prod_s(X-s)$ one has
\[
 g-Xf=cD,\qquad f(s)=-cD'(s),\qquad
 f=-cD',\qquad g=c(D-XD').
\]
The degree bound forces $c=0$. The new weights are $3,3$.
Accordingly in characteristic zero we keep the integral
inputs throughout evaluation and normalize only the output.
\end{remark}

\subsection{Passage to real weights in characteristic \texorpdfstring{$P$}{P}}\label{part:46}
In characteristic $P$ the Frobenius map relates interpolation
at integral weights to interpolation at weights in
$\mathbb Z[1/P]$. The distance estimate in Section~\ref{part:45}
then gives the extension to real weights.

Write $J_{\mathbf s}$ when the nodes need to be specified. Over
the perfect residue coefficient field put $q=P^f$ and take the
inverse Frobenius on all nodes and on $s_0$. For integral inputs,
\begin{equation}\label{eq:frobinterp}
 J_{\mathbf s^{1/q}}(qz;s_0^{1/q})=qJ_{\mathbf s}(z;s_0).
\end{equation}

At output level $\ell\in\Z$ write $n=qR_\Sigma-\ell$.
For $n<0$ both images vanish. Otherwise write the homogeneous
form uniquely as
\[
 F(X,Y)=\sum_{0\le i<q}X^iY^{j_i}F_i(X^q,Y^q),
 \qquad n-i=qd_i+j_i,\quad 0\le j_i<q ,
\]
where $F_i$ has degree $d_i$ and is zero if $d_i<0$.
At $a=s^{1/q}$ the block of Taylor coefficients
$qj,\ldots,qj+q-1$ must lie in $(z_s)_{R_s-j}$.
In the chart $Y=1$ we have $(a+T)^q=s+T^q$.
The block is therefore obtained from the order $j$
coefficients of $F_i$ at $s$ by the invertible triangular
matrix of the polynomials $(a+T)^i$. At infinity, use
$X=1$ instead. The same block consists of the order $j$
coefficients of $F_i(1,T)$ permuted by $i\mapsto j_i$.

Thus each $F_i$ satisfies precisely the original Taylor
conditions in degree $d_i$. The largest degree is
$\lfloor n/q\rfloor=R_\Sigma-\lceil\ell/q\rceil$.
The evaluation images are nested. At a finite evaluation
point $i=0$ supplies this largest image, and at infinity
the term $i=n\bmod q$ does so, since $j_i=0$.
This proves \eqref{eq:frobinterp}.

For a weight $x$ let $D_f x=q^{-1}\lfloor q\max(-f,\min(f,x))\rfloor$.
Apply this function to the weights of each input and set
\[
 I_f(z)=q^{-1}J_{\mathbf s^{1/q}}(qD_fz;s_0^{1/q}),\qquad
 \mathcal I_P(z)(s_0)=\lim_{f\to\infty}I_f(z).
\]

By \eqref{eq:frobinterp} two such evaluations can be computed at
any common higher exponent. Lemma~\ref{lem:evlip} therefore gives
\[
 \operatorname{dist}(I_f(z),I_g(z'))
 \le\sum_s\operatorname{dist}(D_fz_s,D_gz'_s).
\]
The right side tends to zero for $z=z'$ by the finite second
moments and rounding error $\le q^{-1}$. Completeness gives the
limit. It agrees with $J$ on integral data, preserves the sum of
the means and satisfies the same distance inequality.
In our application
the nodes and evaluation point in the residue field belong to the
prime field, so the inverse Frobenius fixes them.

\begin{lemma}[Evaluation of the three interpolated translates]
Let\label{interpprofile} $P$ be admissible and
$\bar s_0\in\mathbb F_P\setminus\{1,2,3\}$. Let $s_0$ be any lift
of $\bar s_0$ to $\Z/P^N\Z$, let $E$ be jointly uniform modulo $P^N$,
and take $u$ as in \eqref{slices}. Then
\[
 \mathcal I_P\big((Z_P(Ha,T_r(s)E))_{s=1,2,3}\big)(\bar s_0)
 = Z_P(3Hu,T_r(s_0)E).
\]
\end{lemma}
\begin{proof}
The residue embedding is isometric and commutes with finite lattice
operations and scalar matrices. It therefore preserves evaluation,
first for integral steps and then by passage to the limit.

In the residue space write $Y$ for the left side and $U_\gamma$
for the summands on the right, $\gamma=(\nu,\sigma)$.
For fixed $\gamma$ suppress the index and put
\[
 m_v=r/2-v,\qquad K_v=H(c+(r-v)b),\qquad L_v=3H u_{\nu,v}.
\]
Here $b=b_\nu$ and $c=c_t$. We have $b\in\{0,1\}$,
$c(j,\mu)-c(j+1,\mu)\ge b(j,\mu)$ since the difference is one
for $j<f_t(k)$ and zero otherwise. On $b=1$,
$H\le\mu\le1.4H$, so that $K_v-K_{v+1}\le\mu$ and
\[
 L_v=3H(c+rb/2)+(3H-2\mu)b\,m_v .
\]
The adjacent differences of $L$ are nonnegative. Write
$\langle K,L\rangle=\sum_{v=0}^r\sum_{j<N}\int_1^P K_v L_v\dd\mu/\mu$,
where $v$ runs from $0$ to $r$ and $0\le j<N$.

Write $\mathcal G$ for the set of pairs $\gamma=(\nu,\sigma)$.
For $\mathcal D\subseteq\mathcal G$ let $Y_{\mathcal D}$ denote
the evaluation at $\bar s_0$ after retaining just the summands
in $\mathcal D$ at each of the three nodes. Thus
$Y_{\varnothing}=0$ and $Y_{\mathcal G}=Y$.
Fix $\gamma\in\mathcal D$. Joint uniformity of $E$ modulo $P^N$
makes the remaining node data functions of a single finite tuple
independent of the $r+1$ coordinates of $\gamma$.

Apply Proposition~\ref{res:intaffine} with $p=P$, $h=N$,
nodes $\mathcal S=\{1,2,3\}$ and
\[
 c_{sj}=Hc(j,\mu),\qquad w_{sj}=Hb(j,\mu)\qquad(s\in\mathcal S).
\]
Both arrays are bounded, nonnegative and nonincreasing in $j$.
Moreover $P>r=50n$ and admissibility gives
$\bar s_0\notin\mathcal S$. With the notation of \eqref{score}, put
$d_j=\mu\Delta(\mathcal S,(Hb(j,\mu)/\mu)_{s\in\mathcal S})$.
Then \eqref{eq:rowupper} gives
\[
 \|Y_{\mathcal D}\|^2-\|Y_{\mathcal D\setminus\{\gamma\}}\|^2
 \le\sum_{j<N}\int_1^P\sum_{v=0}^r
       \big(3H(c+rb/2)+m_v d_j\big)^2\,\frac{\dd\mu}{\mu}.
\]

On $b=0$ we have $d_j=0$. On $b=1$ put $q=P^f$ and
$A=2\lfloor qH/(2\mu)\rfloor$. The three nodes belong to
the prime field, so $X^q-v=(X-v)^q$ at each of them.
As $A\le q$, the score of this map is $3A-2q$, and
\[
 q^{-1}(3A-2q)\longrightarrow3H/\mu-2\ge1/7 .
\]
For every sufficiently large $f$ it is therefore the unique
maximizer. Indeed two distinct maps have sum of scores at
most zero by the determinant bound in the proof of
Lemma~\ref{randompoints}. This gives $d_j=3H-2\mu$,
with direction $\bar s_0$ since $\bar s_0^q=\bar s_0$.
In both cases $3H(c+rb/2)+m_v d_j=L_v$. Thus by
\eqref{eq:digitpair},
\[
 \|Y_{\mathcal D}\|^2-\|Y_{\mathcal D\setminus\{\gamma\}}\|^2
 \le\langle L,L\rangle=\|U_\gamma\|^2 .
\]
Removing one pair at a time gives
$\|Y\|^2\le\sum_{\gamma\in\mathcal G}\|U_\gamma\|^2$.

For the opposite inequality, use $c_j-c_{j+1}\ge b_j\ge b_{j+1}$
at fixed $\mu$. In fact
\[
 \begin{aligned}
 K_{v,j}-K_{v,j+1}&\ge Hb_j=K_{v,j}-K_{v+1,j},\\
 L_{v,j}-L_{v,j+1}&\ge3Hb_j\ge(3H-2\mu)b_j=L_{v,j}-L_{v+1,j}\ge0
 \end{aligned}
\]
for $v<r$, since the coefficients of $b_j$ in both weights are
nonnegative on its support. Thus $K,L$ decrease in both indices
and $K_{v,j+1}\le K_{v+1,j}$, $L_{v,j+1}\le L_{v+1,j}$. Consequently
changing the lift of a Taylor parameter by a multiple
of $P$ preserves both flags.
To see this for adjacent coordinates write $A_j,B_j$
for their two arrays. They satisfy $A_{j+1}\le B_j$.
At each $\mu$ put
\[
 a(t)=\#\{j:A_j(\mu)>t\},\quad
 b(t)=\#\{j:B_j(\mu)>t\},\qquad a(t)\le b(t)+1 .
\]
For $0\le i,l\le N$ let $\gamma_{il}(\mu)$ be the length
of the set of $t\ge0$ with $(a(t),b(t))=(i,l)$, omitting
$(0,0)$. Then $A_j=\sum_{i>j}\sum_l\gamma_{il}$ and
$B_j=\sum_i\sum_{l>j}\gamma_{il}$, with the first sum over
all $l$ and the second over all $i$.
By \eqref{eq:digitpair} and \eqref{eq:disjointassoc} the
pair is the sum, over $i\le l+1$, of
$G_i(\gamma_{il},E)\boxplus G_l(\gamma_{il},E')$.
Equation~\eqref{eq:carry} with $a=1$ preserves each summand
under $E\mapsto E+PE'$. Iterating gives every multiple of
$P$ modulo $P^N$.

The elementary
shear in position $(i,i+a)$ by a multiple of $P^a$
is an iterated commutator of such adjacent shears,
using $[1+xE_{ij},1+yE_{jk}]=1+xyE_{ik}$.
Eliminating entries in increasing order of $j-i$ shows that
these shears generate all upper unitriangular matrices whose
$(i,j)$ entry is divisible by $P^{j-i}$ for $i<j$.
This group contains $T_r(Pz)$ for every $z$, so the output
is also independent of the lift.

We may now use \eqref{eq:arrayjet} with $J=r$, $h=N$,
test $L$ and $(a^s,b^s)=(K,0)$ at each $s\in\mathcal S$.
Indeed $P>\max(r,7)$, $L$ satisfies \eqref{eq:diagonalstep}
and $K_{v,j}-K_{v+1,j}=Hb_j\le\mu$.
The other summands at each node are independent of this family
and have zero invariant projection by
Proposition~\ref{res:sabsMetric} and \eqref{eq:resind}.
The correction array has entries $(r-2v)\mu$. Hence
\[
 [Y,U_\gamma]\ge
 3\langle K,L\rangle-2\sum_{v,j}m_v\int_1^P\mu L_v\frac{\dd\mu}{\mu}
 =\langle L,L\rangle .
\]
Indeed $3K_v-L_v=2\mu b m_v$. On $b=0$ the $L_v$ are independent of
$v$ and $\sum_v m_v=0$. This proves the equality also off the
active layer. Finally for $U=\boxplus_\gamma U_\gamma$ the
product rule and superadditivity give
\[
 \|U\|^2\le\sum_\gamma\|U_\gamma\|^2,\quad
 [Y,U]\ge\sum_\gamma[Y,U_\gamma],\quad
 \operatorname{dist}(Y,U)^2=\|Y\|^2+\|U\|^2-2[Y,U]\le0 .
\]
This proves the identity.
\end{proof}
\subsection{Degree estimates for interpolation}\label{part:47}
We compare the degrees of the polynomial spaces in
Section~\ref{part:45} at successive dyadic truncations.
The resulting height bound separates the sum of the input
heights from the error involving the squared norms.

\begin{proposition}[Height of interpolation at a fixed point]
For\label{res:anHeight} $k$ fixed
distinct integral nodes, fixed integral evaluation point outside them
and integral filtrations $z_s$ of common radius $R\ge1$ on words,
the estimate is
\begin{equation}\label{eq:Jheight}
 \operatorname{ht}J(z;s_0)
 \le\sum_s\operatorname{ht}(z_s)+
 C\left(\sum_s\|z_s\|^2+R\log(2R)\right).
\end{equation}
The constant may depend on the configuration. The same bound holds
for any fixed configuration of distinct points of $\mathbb P^1(M)$.
\end{proposition}
\begin{proof}
Translate $s_0$ to zero and write $D(X)=\prod_s(X-s)$ for the
translated nodes, so $D(0)\ne0$.

Fix an integer $b\ge1$, put $n=2kb$ and let
$T_b$ send a polynomial of degree $<n$ to its $2b$ Taylor
coefficients at each node. Use the change of basis $C_b$ with columns
\[
 X^mD(X)^{\lfloor(n-1-m)/k\rfloor},\qquad 0\le m<n.
\]
It is lower triangular with nonzero diagonal in ascending degree.
For a tuple $u$ of integral filtrations set
\begin{align*}
 A_b(u)&=\bigoplus_{s,\,0\le j<2b}(u_s)_{b-j},&
 B_b(u)&=(T_b C_b)^{-1}A_b(u),\\
 F_b(u)&=\deg_M B_b(u)-\deg_M A_b(u).
\end{align*}

For weights in $[-b,b]$,
$\deg_M A_b(u)=-\sum_s\operatorname{ht}(u_s)$.

Project $B_b(u)$ successively onto coefficient $i$ after setting
the earlier ones equal to zero.
Triangularity gives the same
projection as for $T_b^{-1}A_b(u)$, up to a nonzero scalar.
For weights in $[-b,b]$ the corresponding polynomial is $X^i G$.

At a node $s$ the series $(s+Y)^i$ and its inverse both
preserve the Taylor conditions, since a coefficient of order
$j$ uses only orders $\le j$ and the steps are nested.
The remaining polynomial $G$ has degree $<n-i$, and the
coefficient of order $i$ in $X^iG$ is $G(0)$. Thus the image is
\[
 J(u;0)_{kb-(n-1-i)},\qquad
 kb-\big(kb-(n-1-i)\big)+1=n-i .
\]
As $i$ runs from $0$ to $n-1$ the indices run from $1-kb$
to $kb$, exhausting the possibly nonconstant steps.
Splitting the coordinates into halves recursively and applying the
degree inequality for a projection and its kernel in
Section~\ref{sec:degree} contributes at most $n\log2$ per generation.
Thus
\[
 \deg_M B_b(u)-n\lceil\log_2 n\rceil\log2
 \le -\operatorname{ht}J(u;0)
\]
by summing the degrees of the successive projections. We need a
lower bound for $F_b$.

If $U'\subset U$ are word submodules and $g$ is an injective integral matrix of
dimensions $O(b)$ with entries of house $\le\exp(O(b))$, then
\begin{equation}\label{eq:reldeg}
 \deg_M(gU)-\deg_M(gU')\ge
 \deg_M U-\deg_M U'-Cb\,r(U,U')-Cb\log(2b).
\end{equation}
Here is the relative inequality with the dependence on
matrix size made explicit. Over $\Q$ let $N\ge1$ be an integer
bounding the absolute entries of $g$, and write $B=gU'$.
Apply Proposition~\ref{degword} to the integral injection
\[
 (x,y)\longmapsto (Nx,gx+Ny),\qquad (x,y)\in U\oplus B.
\]
The image projects onto $gU$ in the second factor with kernel
$U'$ in the first, by injectivity.
Its defect is at least
$2r(U')\log N$.
Indeed at $p$ the saturated image contains
$U'_p\oplus B_p$.
Intersection of the actual integral image
with this sublattice is the image of $U'_p\oplus B_p$ itself.

Indeed $Nx\in U'_p$ with $x\in U_p$ forces $x\in U'_p$
by purity, and $gU'_p\subset B_p$. Write $L$ for the triangular
map and $V=U'_p\oplus B_p$. We have $N^2V\subset LV$, since
$L(Nx,Ny-gx)=N^2(x,y)$ on $V$. The first projection of $LV$
is $NU'_p$ and its kernel in the second factor is $NB_p$.
Thus additivity of relative length and Lemma~\ref{res:smodsat}
give
\[
 \begin{aligned}
 r_p(V,LV)
 &=r_p(U'_p,NU'_p)+r_p(B_p,NB_p)\\
 &=(r(U')+r(B))\ord_p N .
 \end{aligned}
\]
By modularity this is the length added on adjoining $V$ to
$L(U_p\oplus B_p)$. Summing with weights $\log p$ proves the
defect bound. For $W=L(U\oplus B)$, Proposition~\ref{degword}
now gives, since each of the $m$ coordinates uses at most $m$ inputs,
\[
 \deg W\ge\deg U+\deg B
 -(r(U)+r(B)-2r(U'))\log N-m\log(1+m),
\]
where $m$ is the sum of the dimensions of the source and target
of $g$. Use $r(B)=r(U')$ and
$\deg W\le\deg U'+\deg(gU)+m\log2$ to obtain
\begin{equation}\label{eq:relativecost}
 \deg(gU)-\deg(gU')\ge\deg U-\deg U'
 -r(U,U')\log N-2m\log(2m),
\end{equation}
since $m\log(1+m)+m\log2\le2m\log(2m)$.

For a matrix over $\OO_M$ of house at most $H\ge1$ fix an
integral basis $(\omega_i)$ with trace-dual basis $(\omega_i^*)$.
The multiplication matrix of an entry $\alpha$ satisfies
\[
 \left|\operatorname{Tr}_{M/\Q}(\omega_i^*\alpha\omega_j)\right|
 \le H\sum_{\sigma:M\hookrightarrow\C}
             |\sigma(\omega_i^*\omega_j)|\le C_M H
\]
with $C_M\ge1$ independent of the dimensions. In
\eqref{eq:relativecost} take $N=\lceil C_M H\rceil$.
Restriction of scalars as in Section~\ref{part:137} multiplies
both $m$ and the relative rank by $d$. Dividing by $d$ gives
the loss
\[
 r_M(U,U')\log\lceil C_M H\rceil+2m\log(2dm),
\]
now with $m$ measured over $M$. This proves \eqref{eq:reldeg}.

Both $T_b C_b$ and a nonzero scalar multiple $Q$ of its inverse
meet these size bounds. Here are details for the inverse. Recover
the polynomial from its Taylor coefficients by summing, over $s$,
\[
 D_s(X)^{2b}
 \left(\frac{\sum_{j<2b}a_{s,j}(X-s)^j}{D_s(X)^{2b}}
       \bmod (X-s)^{2b}\right),\qquad D_s(X)=D(X)/(X-s).
\]
Use the Taylor representative of degree $<2b$ in parentheses.
The coefficients of $(s-t+Y)^{-2b}$ through order $2b-1$ are
$(-1)^j\binom{2b+j-1}{j}(s-t)^{-2b-j}$.
Clearing the fixed
differences to power $4b$ suffices and all conjugates are bounded
by $\exp(O(b))$ after clearing.

To invert $C_b$, put $L=2b-1$.
Every monomial of degree $<k(L+1)$ is the product of one of
degree $<k$ and $L$ monomials of degrees $\le k$.
Multiply these
in turn.
At each step write each new coefficient polynomial of
degree $<2k$ uniquely as
\[
 D(X)U(X)+X^k V(X),\qquad \deg U,\deg V<k .
\]
This is a fixed invertible linear operation since $D(0)\ne0$.
After $L$ steps the terms have the form
$D^{L-i}X^{ki}U_i$, precisely the required basis. A fixed
denominator per step and at most exponential growth in $L$ give
the assertion. 

Write $A=A_b(u)$, $A'=A_b(v)$, $W=A\cap A'$.
For $T=T_bC_b$ and $Q$ as above, $TQ$ is a nonzero scalar.
Put $E_b(D,D')=Cb\,r(D,D')+Cb\log(2b)$.
By \eqref{eq:reldeg} applied to $Q$ and then to $T$,
\begin{align*}
 \deg_M QA-\deg_M QW
 &\ge\deg_M A-\deg_M W-E_b(A,W),\\
 \deg_M A'-\deg_M W
 &\ge\deg_M QA'-\deg_M QW-E_b(A',W).
\end{align*}
Here $r(QA',QW)=r(A',W)$ by injectivity.
Adding cancels both intermediate degrees and gives
\[
 F_b(u)\ge F_b(v)-Cb\{r(A,W)+r(A',W)\}-Cb\log(2b).
\]

Let $z^{(b)}$ be $z$ clipped at $\pm b$.
For $u=z^{(b)}$,
$F_{2b}(u)=F_b(u)$.
Indeed the first $b$ Taylor coefficients
must vanish, so the polynomial is divisible by $D^b$.
In the
basis $C_{2b}$ the first $3kb$ columns span precisely these
multiples.

After division by $D^b$ the first $kb$ columns have
a factor $D^{2b}$ and are free, and the middle $2kb$ columns
are exactly $C_b$ multiplied by $X^{kb}$.
At each node $s$, division by $D^b$ shifts the conditions by $b$
and introduces the unit $D_s^b$ in the local Taylor ring.
Multiplication by $X^{kb}$ is also a unit there. Thus, in the
indicated order of summands and up to coordinate permutations,
\[
 A_{2b}(u)=0^{kb}\oplus A_b(u)\oplus V^{kb},\qquad
 B_{2b}(u)=V^{kb}\oplus B_b(u)\oplus0^{kb}.
\]
The extreme summands have degree zero.

Put $f_b=F_b(z^{(b)})$. Comparing the clips at $b,2b$ in size
$2b$, the two relative ranks sum to
$\sum_s\sum_{b<a\le2b}\Pr(|U_s|\ge a)$, where $U_s$ has
law $z_s$ and $a$ is integral. Indeed at level $a$ the
larger clip adds the space of weights $\ge a$. At level
$1-a$ the smaller clip adds the space of weights
$<1-a$, equivalently $\le-a$. The two steps agree at
all other levels. Therefore
\[
 f_{2b}\ge f_b-Cb\sum_s\sum_{b<a\le2b}\Pr(|U_s|\ge a)
                  -Cb\log(4b).
\]
At $b=1$ comparison with the zero filtration gives $f_1\ge-C$,
since the reference submodules then involve only fixed matrices
on full and zero coordinates. For $B=2^{\lceil\log_2 R\rceil}$,
sum this inequality over dyadic $b<B$. The two sums are bounded by
\[
 \sum_s\sum_{a\ge1}a\Pr(|U_s|\ge a)\le\sum_s\|z_s\|^2,\qquad
 \sum_{b<B,\ b\text{ dyadic}} b\log(4b)\ll R\log(2R).
\]
The projection bound at $B$ now proves \eqref{eq:Jheight}.

The same estimate holds for a fixed configuration of distinct
points of $\mathbb P^1(M)$, including the evaluation point.
Choose a coordinate sending that point to zero and a point
outside the configuration to infinity.

Multiply the coordinate
by a common denominator of the node values.
To verify that the
resulting flag has not changed, in each degree substitute the
corresponding invertible pair of linear forms in a homogeneous
section.

At a node let the change of parameter be $aT+O(T^2)$,
$a\ne0$, and the change of trivialization a unit $h(T)$.
Then the old coefficients $F_i$ and the new ones $F'_j$ satisfy
\[
 F'_j=h(0)a^j F_j+\sum_{i<j}c_{ji}F_i,\qquad
 (z_s)_{b-i}\subseteq(z_s)_{b-j}\quad(i<j).
\]
The triangular transformation and its inverse preserve the Taylor
conditions. At the evaluation point only a nonzero scalar appears,
so every output subspace is unchanged.
\end{proof}
\paragraph{Many nodes near a common filtration.}
\begin{proposition}[Height near a common filtration]
Let\label{res:saanBand} $x_v$ be $k\ge1$ distinct nonzero integral nodes of house
$\le H$, $H\ge1$, evaluated at zero. Let the $z_v$ be word filtrations
with integral jumps and let $u$ be a word filtration of radius $R$.
Suppose that for an integer $b\ge1$, every $v$ and every $a$,
\[
 u_{a+b}\subset (z_v)_a\subset u_{a-b}.
\]
Set $s=kb$, $m=1+\lceil R/b\rceil$, $W_j=u_{jb}$,
$w_j=r(W_j)$ and $J=J(z;0)$. Then
\begin{equation}\label{eq:bandheight}
 \operatorname{ht}J\le\sum_v\operatorname{ht}(z_v)
 +C_M'\big(s^2\log(2H)+(m+2)s\log(24s)\big).
\end{equation}
\end{proposition}
\begin{proof}
The constants below may depend on $M$ and are independent of $k$.

Let $A_j,B_j$ be the spaces of polynomials of degrees $<3s,<2s$
respectively with Taylor coefficient of index $i$ at $x_v$
in $(z_v)_{jb-i}$. Denote their degrees as submodules by
$a_j,b_j$. Put $P(X)=\prod_v(X-x_v)$ and
\[
 Z_j=\bigoplus_{v,\,0\le i<b}(z_v)_{(j+1)b-i}.
\]
There are two comparisons. The first is
\[
 a_j\le b_j+\sum_{h=1}^s\deg_M J_{(j-3)s+h}
             +3s\lceil\log_2(3s)\rceil\log 2.
\]
Cut the coefficient interval $[0,3s)$ at $s$, then bisect
$[0,s)$ recursively down to singletons, taking lower indices first.
As in the proof of Proposition~\ref{res:anHeight}, the sum of the
lengths at any depth is at most $3s$, and the number of cuts along
any path is at most $1+\lceil\log_2 s\rceil\le\lceil\log_2(3s)\rceil$.

At $x_v$, multiplication by $X^h$ acts on Taylor coefficients
by a lower triangular matrix with diagonal $x_v^h\ne0$.
The allowed subspaces increase with the Taylor index, so the matrix
and its inverse preserve the conditions. Thus the kernel after
division by $X^s$ is $B_j$. For $1\le h\le s$, set the first $h-1$
coefficients equal to zero and divide by $X^{h-1}$. The next projection
is evaluation at zero in degree $<e$, where $e=3s-h+1$.
Its image is $J_{js+1-e}=J_{(j-3)s+h}$.
To verify this, choose a common
radius $L$ sufficiently large and put $q=L-jb$.

Multiplying by $P^q$ embeds the local problem into the original
one in degree $<e+kq$, scaling evaluation by a unit of $M$.
Conversely, in the original problem the first $q$ coefficients
at each node lie in $W_{j-1}$.

Interpolate these coefficients with values in $W_{j-1}$.
Require the next $2b$ coefficients at each node to vanish and
require just the value at zero to vanish. The Chinese remainder
theorem gives a polynomial of degree
$<k(q+2b)+1=kq+2s+1\le kq+e$,
since $h\le s$ implies $e=3s-h+1\ge2s+1$.

All later coefficients are allowed since
$W_{j-1}\subset(z_v)_{jb-2b}$.
Subtract and divide by $P^q$.
This proves equality of the images.

For the second comparison use the integral linear map
\[
 (F,(u_{vi}))\longmapsto
 P^b F+\sum_{v,i}(X-x_v)^i
          \prod_{w\ne v}(X-x_w)^{3b}u_{vi}.
\]
It is square of size $3s$ and injective by reading the first
$b$ Taylor coefficients at each node.
It maps $B_j\oplus Z_j$
onto $A_{j+1}$.
Indeed at its own node the triangular
multiplication is invertible on the first $b$ entries, whose
allowed spaces increase.
For all higher orders the contributions at that node remain
allowed by nesting. At other nodes the first possible
contribution is at $3b$, where $W_{j-1}$ is allowed, and all
$u_{vi}$ lie in $W_{j-1}$. Indeed for $0\le i<b$,
\[
 u_{vi}\in (z_v)_{(j+1)b-i}\subseteq W_{j-1}
 \subseteq (z_w)_{(j+1)b-3b}\qquad\text{for every }w .
\]
After removing these jets divide
by $P^b$ to get exactly $B_j$.
Put $U=B_j\oplus Z_j$, $U'=W_{j+2}^{3s}$. Then $U'\subset U$
by the lower inclusions for the steps. The square matrix maps
$U'$ onto itself since its inverse also acts by scalars in $M$.

The first $2b$ jets at each node determine $F$ and belong to
$W_{j-3}$ by the upper inclusions. Consequently
\[
 U\subset W_{j-3}^{3s},\qquad
 r_M(U,U')\le3s(w_{j-3}-w_{j+2}).
\]
The coefficient sum at each embedding is submultiplicative.
Each column is a monomial times a product of at most $3s$
linear factors of coefficient sum $\le2H$. Hence the two
losses in the number field version of \eqref{eq:relativecost}
are bounded by
\[
 3s(w_{j-3}-w_{j+2})\big(3s\log(2H)+\log(2C_M)\big)
 \quad\text{and}\quad 12s\log(12ds),
\]
respectively, since the sum of the two dimensions is $6s$.
The two degrees of $U'$ cancel, giving
\[
 a_{j+1}\ge b_j+\deg_M Z_j-
 C_M''\big(s^2(w_{j-3}-w_{j+2})\log(2H)+s\log(24s)\big).
\]
Combine the two comparisons and sum from $j=-m$ through
$m+3$. The initial $A_{-m}$ is full and the final $A_{m+4}$
is zero, since its first $3b$ jets per node vanish.
The intervals $(jb,(j+1)b]$ for each $z_v$ and
$((j-3)s,(j-2)s]$ for $J$ cover their respective nonextreme
steps exactly once, since the radii are at most $R+b\le mb$
and $k(R+b)\le ms$. The endpoint degrees vanish. Moreover,
\[
 \sum_{j=-m}^{m+3}(w_{j-3}-w_{j+2})
 =\sum_{i=-3}^1\sum_{j=-m}^{m+3}(w_{j+i}-w_{j+i+1})\le5.
\]
The remaining error is $O_M((2m+4)s\log(24s))$,
which gives \eqref{eq:bandheight}.
\end{proof}

We record the version needed after inversion. Let
$x_v=d_v/c_v$ be distinct with $c_v,d_v\in\OO_M$ nonzero
of house at most $H$. The bound of Proposition~\ref{res:saanBand}
holds with this $H$. In its proof replace the linear factors by
\[
 L_v=c_vX-d_v,\qquad P=\prod_v L_v .
\]
In the first comparison the interpolation and division are
over $M$, so only $P(0)\ne0$ and the simple zeros are needed.
In the second comparison use
\[
 P^bF+\sum_{v,i}L_v^i\prod_{w\ne v}L_w^{3b}u_{vi}.
\]
At $x_v$ the diagonal entries of the triangular map are
$c_v^i\prod_{w\ne v}L_w(x_v)^{3b}\ne0$.
Hence the image
calculation over $M$ is unchanged.
The matrix to which we
apply \eqref{eq:relativecost} is integral and the coefficient
sum of each column at each embedding is at most $(2H)^{3s}$.

In particular for evaluation at infinity with nonzero integral
nodes $a_v$ one takes $L_v=a_vX-1$ after inversion.
There
is no common denominator term depending on the number of nodes.

\subsection{Reduction of the evaluation}\label{part:48}
The Taylor conditions of Section~\ref{part:45} may lose rank
after reduction. We bound the resulting change in the
evaluation by the sum of these rank losses and estimate
their weighted sum over the split primes.

Here the primes are split and all nodes remain distinct from one
another and from $s_0$. Let $n_0=\sum_s R_s\ge1$ and take word
filtrations $z_s$ with integral jumps. For $1\le e\le2n_0$ distinguish the reduction
$\overline{V_e}$ from the space $V'_e$ defined by the reduced
Taylor conditions. Set
\[
 \Delta_{e,P}=r(V'_e)-r(V_e),\qquad
 \Delta_P=\sum_{e=1}^{2n_0}\Delta_{e,P}.
\]
\begin{lemma}[Discrepancy between evaluation and reduction]
For\label{res:anReduction} the integral inputs above, assume the configuration is fixed
and its points remain distinct modulo each split prime under
consideration.

Then $\Delta_{e,P}\ge0$,
\[
 \operatorname{dist}\big(J(\bar z;\bar s_0),\overline{J(z;s_0)}\big)^2
 \le 4n_0\Delta_P,
\]
and the discrepancies satisfy \eqref{eq:evweighted}.
\end{lemma}
\begin{proof}
Use integral representatives nonzero modulo the place, with
a second column at each node completing the first to a basis
modulo that place. For integral affine nodes and infinity
one may use the standard charts. For a fixed projective
configuration a finite list of choices suffices. Indeed
fixed integral pairs and complementary columns work away
from the finitely many prime divisors of their determinants.
At any exceptional place, scale each pair to have minimum
valuation zero, clear remaining denominators by an element
outside the prime ideal, and complete by a coordinate vector.
The triangular change of Taylor coefficients in the proof of
Proposition~\ref{res:anHeight} preserves the conditions.

Put $A=\bigoplus_{s,j<2R_s}(z_s)_{R_s-j}$. The integral
Taylor matrix $T_e$ satisfies
\[
 \overline T_e(\overline{V_e})\subseteq
 \overline{T_e(V_e)}\subseteq\bar A .
\]
Thus $\overline{V_e}\subseteq V'_e$. We use inclusion and
rank preservation from the restriction of scalars argument
leading to \eqref{placebound}.

In particular
$\Delta_{e,P}\ge0$.
Put $J'=J(\bar z;\bar s_0)$, $a=n_0+1-e$ and
$C=\operatorname{ev}_{\bar s_0}(\overline{V_e})$.
Reduction of the evaluation map gives
$C\subseteq J'_a\cap\overline{J_a}$.
Since $V'_e/\overline{V_e}\twoheadrightarrow J'_a/C$, we have
\[
 r(J'_a,\overline{J_a})\le\Delta_{e,P}.
\]
For the joint rank law of $J',\bar J$ equality of means gives
\[
 \mathbb E(U-U')_+=\mathbb E(U'-U)_+
 =\sum_a r(J'_a,\overline{J_a})\le\Delta_P .
\]
Since $|U'-U|\le2n_0$, we obtain
\begin{equation}\label{eq:evdefect}
 \operatorname{dist}(J',\bar J)^2
 \le 2n_0\mathbb E|U'-U|\le4n_0\Delta_P .
\end{equation}

Use the matrix $g_e(F,w)=T_e F-w$ on $S=V^e\oplus A$.
Its kernel consists of the pairs $(F,T_eF)$ with $F\in V_e$.
After reduction the kernel consists of such pairs for
$F\in V'_e$. The domain has the same rank before and after
reduction. Hence
\[
 \Delta_{e,P}=r(g_eS)-r(\bar g_e\bar S)
 =r(\overline{g_eS},\bar g_e\bar S).
\]
The last rank is bounded by the local defect since
passing to the first residue quotient can only decrease
relative length. By \eqref{placebound}, with weights
$\log P/d$, we obtain
\[
 \sum_P\frac{\log P}{d}\Delta_{e,P}
 \le d^{-1}D([g_e],e_J S)
 \le \sum_s\operatorname{ht}(z_s)+C n_0^2\log(2n_0).
\]
In this formula $[g_e]$ and $e_J$ denote restriction of scalars.
For the second inequality use \eqref{eq:graphcost} and
discard the two nonnegative terms for the image and kernel.
The negative input degree after
division by $d$ is exactly the sum of heights.

There are $O(n_0)$ linear forms and columns. With $H_*\ge1$
bounding the houses of the chosen pairs of columns, the
coefficient sum of a product of $e-1$ linear forms is at
most $(2H_*)^{e-1}$ at each embedding. Thus the graph term
is $O_M(n_0^2\log(2n_0H_*))$. For a fixed list of charts
used on disjoint sets of primes, apply this argument on
each set separately. To retain the coefficient of the
input heights in \eqref{eq:evweighted}, one can instead
omit the finitely many exceptional primes from the graph
estimate and use $\Delta_{e,P}\le e$ there. Their total
weighted contribution is $O(n_0)$ for each $e$, with
constant depending on the fixed configuration.

One may include a node at infinity.
Its Taylor
linear forms of orders $j<2R_\infty$ read the coefficients of
$X^{e-1}F(1/X)$ at zero, hence have entries zero and one.
For evaluation at infinity the evaluation linear form just reads
the coefficient of $X^{e-1}$.

Thus the same reduction
argument and matrix bounds apply in either case.
For fixed $H_*$ this yields
\begin{equation}\label{eq:evweighted}
 \sum_P(\log P)\Delta_P\le
 2d n_0\left(\sum_s\operatorname{ht}(z_s)+C n_0^2\log(2n_0)\right).
\end{equation}
\end{proof}

\paragraph{Uniformity in the evaluation point.}
In fact a single exceptional set suffices for all ordinary
evaluations of the same list. Allow unramified residue embeddings
$v$ above $p$, and at each node choose columns $a_i,b_i\in\OO_M^2$
of house $\le H_*$, $H_*\ge1$, with $a_i$ representing the
node and $\det(a_i,b_i)\ne0$. Retain embeddings where these
determinants are units and the nodes remain distinct.

In degree
$e-1$ take the coefficients of
\[
 F(a_i+Tb_i),\qquad 0\le j<2R_i ,
\]
at powers $T^j$.
This is an integral Taylor matrix of house
at most $(2H_*)^{e-1}$, by the binomial formula on each
monomial.
It computes the same conditions in both fields.
Indeed a change of basis at a node amounts to multiplication
by a series with invertible constant term and substitution
of a series of order one.

The resulting lower triangular
matrix and its inverse preserve the increasing list
$(z_i)_{R_i-j}$.
For integral affine nodes one may take
$a_i=(x_i,1)^{\rm t}$ and $b_i=(1,0)^{\rm t}$, and take
$a_i=(1,0)^{\rm t}$, $b_i=(0,1)^{\rm t}$ at infinity.

Put $B_0=\sum_i\operatorname{ht}(z_i)$ and let $s$ range
over integral pairs whose reductions at $v$ are nonzero
and avoid all the reduced nodes.
Write $E_v(s)$ for the
distance in \eqref{eq:evdefect} at this point.

\begin{lemma}[A common exceptional set for evaluation]
For\label{res:saanUniform} the retained embeddings and the points just specified, if
$0\le\lambda_v\le(\log p)/(d\Lambda)$ then
\begin{equation}\label{eq:allpoints}
 \sum_v\lambda_v\sup_s E_v(s)^2
 \ll_M\frac{n_0^2}{\Lambda}
      \big(B_0+n_0^2\log(2n_0H_*)\big).
\end{equation}
An empty supremum counts as zero.
\end{lemma}
\begin{proof}
The same
$\Delta_{e,v}$ works for every such $s$, since the matrix
$g_e$ contains only the Taylor conditions.
The evaluation
linear form at $s$ is integral and its size is immaterial for the
inclusion of images.
Writing $p_v$ for the prime below $v$, we obtain from
\eqref{eq:evdefect}, \eqref{placebound} and \eqref{eq:graphcost}
\[
\begin{aligned}
 \sum_v\lambda_v\sup_s E_v(s)^2
 &\le\frac{4n_0}{\Lambda}\sum_{e=1}^{2n_0}
             \sum_v\frac{\log p_v}{d}\Delta_{e,v}\\
 &\le\frac{8n_0^2}{\Lambda}
        \big(B_0+C'_M n_0^2\log(2n_0H_*)\big).
\end{aligned}
\]
\end{proof}
Using just one embedding per prime
with weight $\le(\log p)/\Lambda$ contributes at most a factor
$d$.

Thus by Lemma~\ref{res:saanUniform}, at threshold $\eta>0$ the
excluded weight is at most the corresponding bound times $\eta^{-2}$.
Collisions
and singular bases must be excluded separately.

For a rough bound on the global height at an ordinary
point $s$ of house $\le H_s$, $H_s\ge1$, retain the kernel
term of \eqref{eq:graphcost} for $g_e$. Apply the same
inequality to evaluation on this kernel, using its polynomial
coordinates. Its covectors have house $\le H_s^{e-1}$. Both maps
have $O(n_0)$ covectors and columns, so the two terms together are
$O_M(n_0^2\log(2n_0H_*H_s))$ at each level. Adding over $e$ gives
\[
 \operatorname{ht}J(z;s)
 \le 2n_0 B_0+O_M(n_0^3\log(2n_0H_*H_s)).
\]
When the coefficient of $B_0$ matters we use the sharper
comparisons above.

\subsection{Height at the fourth point}\label{part:49}
We interpolate the three translates of Section~\ref{part:43}
at $\tau(\varpi)$. The height estimate in Section~\ref{part:47}
and the reduction estimate in Section~\ref{part:48} control
the height and error after division by $3t_0$.

\begin{proposition}[Evaluation at a conjugate]
Take\label{res:saanFourth} $s_0=\tau(\varpi)$, $t_0=H/\lambda_0$ and the three
approximants $y_s$ constructed at $q_2$ with bounds $B_2,e_2,R,\delta$.
Under the scale assumptions of Section~\ref{sec:transfer}, the
target $Z_P(\lambda_0u,T_r(\rho_Ps_0)E)$ admits an approximant
with bounds
\begin{align*}
 B_3&=B_2+C_\varpi
 \left(t_0(\nu_*+3e_2+2)^2+R\log(2t_0R)\right),\\
 e_3&=e_2+S^{-1},\quad R_3=3R+20\le S^6,\quad
 \delta_3=3\delta+S^{-11}\le S^{-10}.
\end{align*}
Here $\nu_*=\sqrt{2000d n^4}$.
\end{proposition}
\begin{proof}
Dilate each $y_s$ by $t_0$. By \eqref{eq:digitpair} the squared norm of each
target before dilation is bounded by
\[
 \lambda_0^2 L_2 d(r+1)n(51n)^2 b\le 2000d n^4
 \]
since $\lambda_0^2L_2=1$, $r+1\le51n$ and $a_{\nu,v}\le51n$
on at most $n$ digits of logarithmic support length $\le b$.
Indeed each $T_r(s)$ preserves the uniform product law by
$T_r(-s)T_r(s)=1$, and $51^3 b\le51^3/100<2000$.
For this norm estimate fix one compatible family of residues,
obtained from complete periods since $dP^N/q_2\le S^{-20}$.
For each $s$ separately write $f_P$ for the corresponding errors.
For $e_2>0$,
\[
 \sum_{P:f_P>3e_2}\omega_P\le\frac1{3e_2}\sum_P\omega_P f_P
 \le\frac13 .
\]
For $e_2=0$ we have $f_P=0$ on the support. In either case
choose a prime of good reduction outside the exceptional set with
$f_P\le3e_2$. The prime may depend on $s$. Rank preservation
gives $\|y_s\|\le\nu_*+3e_2+\delta$.

Round $t_0y_s$ to integral steps $u_s$
of radius $R'=\lceil t_0 R\rceil+2$ with
\[
 \operatorname{ht}(u_s)\le t_0 B_2,\qquad
 \operatorname{dist}(u_s,t_0y_s)\le2,\qquad |m(u_s)|\le2.
\]
Indeed average the sum of the negative degrees at levels
$\theta+j$ over $0\le\theta<1$, $j\in\Z$. Its average is the
height. Choose a translate with sum at most the average and
assign these steps to the integer levels $j$. Every jump has
moved by at most two.

Let $z$ be $J(u;s_0)$ centered. Its radius is at most
$3(t_0R+3)+6$ by Lemma~\ref{res:saanMean}. Put $n_0=3R'$ and
$\eta_{\rm exc}=G^{-3}$. By Lemma~\ref{res:anReduction}
the primes where reduction and evaluation differ by more than
$\eta_{\rm exc}/2$ have total weight at most
\[
 \frac{32d n_0^2}{\eta_{\rm exc}^2\Lambda}
 \big(3t_0B_2+Cn_0^2\log(2n_0)\big)\le \eta_{\rm exc} .
\]
Indeed $n_0,3t_0B_2\le G^3$ by $R\le S^5$, $t_0,B_2\le G$,
$S^{50}\le G$, and $\Lambda\ge G^{1000}$. Centering commutes
with reduction and contracts distances by the joint rank formula.
Now take any compatible family $E$ and let $f_{s,P}$ be
the three error functions for this family. The rounded inputs
and $z$ are independent of this choice. All three residue targets
have mean zero. Write $\bar s_0$ for the image of $\rho_P s_0$
in $\mathbb F_P$. The exclusions in Section~\ref{sec:transfer}
give $\bar s_0\notin\{1,2,3\}$. Thus the evaluation in the
residue field is at $\bar s_0$, with lift $\rho_Ps_0$
modulo $P^N$ in Lemma~\ref{interpprofile}.
Since $t_0\lambda_0=H$, the three inputs to this lemma are
exactly the dilated targets. Apply Proposition~\ref{res:anHeight}
and Lemma~\ref{lem:evlip} in its limiting form, using contraction
under reduction for the rounding errors. This gives
\begin{align*}
 \operatorname{ht}(z)&\le3t_0 B_2+
 C\sum_{s=1}^3(t_0\|y_s\|+2)^2+
 C(t_0R+3)\log(2(t_0R+3)),\\
 \operatorname{dist}\big(\bar z_P,Z_P(3Hu,T_r(\rho_Ps_0)E)\big)
 &\le t_0\sum_{s=1}^3(f_{s,P}+\delta)+6+G^{-3}.
\end{align*}
The additive $6$ allows distance two per rounded input.
The union of the exceptional sets has weight at most $3\delta+G^{-3}$.

Divide by $3t_0$. Off the union of the exceptional sets the
new error is at most $f'_P+\delta$, where
\[
 f'_P=\tfrac13\sum_{s=1}^3 f_{s,P}+\frac{7}{3t_0},
 \qquad \sum_P\omega_P f'_P\le e_2+\frac{7}{3t_0}\le e_3
\]
since $t_0\ge S^{12}$. Also
$t_0\|y_s\|+2\le t_0(\nu_*+3e_2+2)$ and
$3t_0 B_2/(3t_0)=B_2$. Finally $3H/(3t_0)=\lambda_0$,
so the output has the required scale and height.
\end{proof}

\subsection{Reversal at all other conjugates}\label{part:50}
The translation parameter at $\sigma$ is the difference
$s_\tau-s_\sigma$. It vanishes at $\tau$ and is a unit at
the other conjugates. We show how this gives the two orders
of the indices in Section~\ref{part:29}.

Use Proposition~\ref{res:saanFourth} and put
$s_\sigma=\rho_P(\sigma\varpi)$. In the passage from $q_2$
to $q_1$, take independent higher digits $T$ of side $m$ and
lower digits $X$ of side $q_1$. Apply Lemma~\ref{lem:boxlift} with
$D=T_r(-\varpi)$ in the integral basis, and write
$c(T)=D^{-1}\lfloor D\widetilde T/m\rfloor$ for the transformed carry.
The uniform $Z$ of side $q_2$ then satisfies
\[
 T_r(\varpi)\widetilde Z=
 \widetilde X+q_1\widetilde T-q_2 c(T)
\]
except on a set of probability $\le4d(r+1)L_2 C_\varpi^r/m$.
Since the carry $c(T)$ depends only on $T$, conjugation,
reduction and translation by $s_\tau$ act on the corrected
inputs by the matrix
\[
 T_r(s_\tau)T_r(-s_\sigma)=T_r(s_\tau-s_\sigma).
\]
For $\sigma=\tau$ this is the identity.

\begin{lemma}[Reversal by a unit translation]
For\label{res:saanUnit} $z\in(\Z/P^N\Z)^\times$ one has
$T_r(z)=L_1 w_0 L_2'$ with $L_1,L_2'$ invertible lower triangular
and $w_0$ the reversal.
\end{lemma}
\begin{proof}
For $1\le k\le r+1$ the upper right minor of order $k$ is
\[
 M_k=z^{k(r+1-k)}
 \det\left(\binom{r+1-k+j}{i}\right)_{0\le i,j<k}
 =z^{k(r+1-k)}.
\]
Indeed one can factor $z^{r+1-k+j}$ from column $j$ and
$z^{-i}$ from line $i$ since $z$ is a unit. Subtract column
$j-1$ from column $j$ in decreasing order of $j=k-1,\ldots,1$.
Pascal's identity gives first line $(1,0,\ldots,0)$ and,
on deleting this line and the first column, the determinant
of the same form with size $k-1$ and unchanged starting
index $r+1-k$. Induction gives one.

We eliminate successively from the upper right.
Clear the entries below the top right pivot by left multiplication
and those to its left by right multiplication, using lower
unitriangular matrices in both cases. Iterate on the remaining square.

With $M_0=1$ the pivots are $\pm M_k/M_{k-1}=\pm z^{r+2-2k}$,
all units. The operations are lower triangular on the left and
right, and the pivot units can be absorbed into $L_1$.
\end{proof}

For $\sigma\ne\tau$ apply Lemma~\ref{res:saanUnit} to the unit
$z=s_\tau-s_\sigma$.
Since $u_{\nu,v+1}\le u_{\nu,v}$ on every digit,
$L_1$ does not change the residue flag.
Indeed an
elementary lower shear adds a coordinate of larger
function to one of smaller function, allowed by the
ordered shear of Section~\ref{sec:resflag}, and
diagonal units preserve the flags.

For $b_{\nu,\sigma}=\rho_P\sigma(q_1\widetilde T_\nu-q_2 c_\nu(T))$,
move $w_0$ to the functions. The remaining input in this
block is $L_2'(F_{\nu,\sigma}+b_{\nu,\sigma})$. For $\sigma=\tau$
use $F_{\nu,\tau}+b_{\nu,\tau}$ instead. In particular
\[
 F'_i=\epsilon_i F_i+\phi_i(T,(F_j)_{v(j)<v(i)}),
 \qquad \epsilon_i\in(\Z/P^N\Z)^\times .
\]
For fixed $T$ one recovers $F$ in increasing order of $v$, so
joint uniformity is preserved. The following removal of the
auxiliary indices gives the ordinary residue assertion for
\[
 U_{\nu,v,\sigma}=
 \begin{cases}u_{\nu,v}&\sigma=\tau,\\
 u_{\nu,r-v}&\sigma\ne\tau,\end{cases}
 \qquad
 \text{layers }\lambda_0 U,\qquad
 (B_4,e_4)=(B_3+S^{40},e_3+S^{-1}).
\]
This recovers $e_4=e_*$ and $B_4\le B_0\lambda_0 D_Q+E_0$.

For details apply Lemma~\ref{lem:boxlift} with
$D=[T_r(-\varpi)]$ in basis coordinates, and $q=q_1$.
It is unimodular with inverse $[T_r(\varpi)]$.
Let $A$ represent multiplication by $\varpi$ and put
$C=\|A\|_{\infty\to\infty}=\max_i\sum_j|A_{ij}|$.
The $(i,j)$ block of $D$ for $i\le j$ is $\binom ji(-A)^{j-i}$, so
\[
 \|D\|_{\infty\to\infty}
 \le\max_i\sum_{j=i}^r\binom ji C^{j-i}
 \le\sum_{j=0}^r(1+C)^j\le C_\varpi^r\qquad(r\ge1).
\]
Multiplication by
$T_r(\varpi)$ now gives the asserted carry formula with the
carry transformed by that same integral matrix.

For each $P$ take compatible conjugate residues $F$ for $X$
independently of $T$ by the full-period construction. For a group
$(\nu,\sigma)$ put
\[
 E_{\nu,\sigma}=T_r(-s_\sigma)\left(F_{\nu,\sigma}+
       \rho_P\sigma(q_1\widetilde T_\nu-q_2 c_\nu(T))\right).
\]
Conditional on $T$, translation and the triangular matrix preserve
the uniform law. The error of this coupling with the residues of
$Z$ is at most
\[
 (r+1)dP^N/q_1+4d(r+1)L_2 C_\varpi^r/m\le S^{-20}
\]
per entry, by the union bound and $P^NS^{80}\le q_1$. The interpolated approximant therefore
applies at this family of $E$.

The triangular residue calculation
above changes its targets to $\lambda_0 U$ on $F'$.
Process $v=r,r-1,\ldots,0$ in this order. The auxiliary
index at step $v$ is
\[
             B_v=(T,(X_{\nu,j})_{\nu,\,j<v}).
\]
Use disjoint coordinates for $T$ and the coefficient blocks.
The entropy of $B_v$ is $\le S^2$ by the bounds on
the number of coordinates of the integral basis, $\log m$
and $\log q_1$. The indices and their negative paths
are chosen independently of $P$.

Before step $v$ the entries above it are the original
$F_i$, and those up to it have the triangular form $F'_i$.
We justify the change to the original entries also at $v$.
Use independent full-period couplings in each coefficient
block.

All the residues of indices $<v$ can be computed
from $B_v$, except on an event of probability
$\le S P^N/q_1\le S^{-79}$. Let $\widehat F_{<v}$ be
these predictions, using the actual reductions of the lower
boxes even on incomplete periods. Replace the shifts at $v$ by
$\phi_i(T,\widehat F_{<v})$. For any prescribed values $z_i$,
\[
 \Pr\!\left(\epsilon_i F_i+\phi_i(T,\widehat F_{<v})=z_i\
   \text{ for all }v(i)=v\mid B_v,F_{<v}\right)
 =P^{-N\#\{i:v(i)=v\}} .
\]
This preserves joint uniformity of the entries at $v$
conditionally on $B_v$ and all earlier residues, by
the unit diagonal and independence from the lower blocks.

The function change contributes at most
$4S^2\Delta(S^{-79},S)$ by the continuity estimate
of Section~\ref{sec:layers}.
In the part with indices
$<v$, project the sum onto the cone fixed over $B_v$.
Any permutation fixing $B_v$ changes its input on a set
of probability at most $2S^{-79}$, so the projection
changes the sum by at most $4S^2\Delta(2S^{-79},S)$
by the convex hull description.

The projected part is supported on the coordinates of
$B_v$, since every permutation off these coordinates preserves
$B_v$.
The couplings at and above $v$ use independent
coordinates.
In particular, after the replacement in the shifts,
the new uniform entries at $v$ and the original entries
above it, together with $B_v$, form a product of uniform
index sets.

For the translated entries this product
description uses the permutation within each fiber of
$B_v$ given by the diagonal units and the predicted shifts.
It leaves the projected lower part fixed.
More explicitly, take the fresh randomness on the
incomplete periods separately in each coefficient block.

On the coordinates off $B_v$ the original residues of indices
$\ge v$ are therefore uniform even as functions of those
coordinates alone.
Enumerate their fibers there.
In the resulting
product the permutation implementing the predicted shift
changes only the residue at $v$ and fixes the fiber index.

The original enumeration off $B_v$ leaves the negative
path for $B_v$ unchanged, since that path retains
equality on the complementary coordinates up to time zero.
This choice of coupling avoids any need to approximate the
upper residues by functions of their boxes before cancellation.

Now let $V'$ be the sum on all indices $\ge v$ with the
predicted shifts at $v$, $V$ the corresponding unshifted
sum, and $W$ the projection of the part below $v$.
Before projection we can separate the two groups by the
product rule, since the upper residues are jointly uniform
conditional on $(B_v,F_{<v})$. Thus projecting here means
replacing just the lower summand. Use Lemma~\ref{res:anTranslation}
with observation $B_v$, taking the unit $1$ and shift $0$
above $v$. In the original splitting it gives
\[
 \mathcal D_{B_v}(V'\boxplus W)=V\boxplus W .
\]
Restoring the lower part introduces one further projection
error. Since
$\Delta(t,S)^2=3t^{3/4}+tS$, we have
\[
 \Delta(2S^{-79},S)^2\ll S^{-237/4}+S^{-78},\qquad
 12S^2\Delta(2S^{-79},S)\ll S^{-221/8}\le 6S^{-13}
\]
for sufficiently large $S$. This bounds the total at one step.
Thus the distance from the original targets after all
steps is at most $6(r+1)S^{-13}$ by contraction.

For the lifted approximant the bounds are therefore
\[
 R_3+(r+1)S^4\le S^7,\quad B_3+(r+1)S^{30}\le B_4,\quad
 \delta_3+(r+1)S^{-12}+6(r+1)S^{-13}\le S^{-9}.
\]
The error bound remains $e_3$. By the clipping calculation
following \eqref{eq:budgettail} we obtain radius
$S^3$ and comparison for every compatible residue, absorbing the
exceptional primes and the change of coupling with error $1/S$
in average error. This proves the stated bounds at $q_1$.

\subsection{Separating two residue inputs}\label{sec:splitproof}\label{part:51}
We separate a layer $A_\alpha$ into its truncation at $t$
and the excess above $t$, placing the two terms on independent
inputs. We use this estimate in Section~\ref{part:52} for
repeated bisection and in Section~\ref{sec:familybounds}
for the prime sum.
\begin{proposition}[Separation on two lists of boxes]
Take\label{res:saanBoxes} $l$ entries with $2l\le S$ and measurable
coefficients $0\le A_\alpha(i,y)\le S$, nonincreasing in the
digit index $i$ and zero for $i\ge n$. Here $n$ is the residue
depth, equal to $N$ in the application in Section~\ref{part:52}.

Allow either a fixed field
automorphism per box or all the conjugate coordinates
of a box, counting these separately in $l$.
For a list
of sides $q_\alpha$, suppose we have
the bound $(B,e)$ of Section~\ref{sec:transfer}, with
$B\le3G$, $e\le5/2$.

Take $S$ sufficiently large,
$d\le S$, $n\log P\le S$ and require the joint
entropy on each list of boxes to be at most $S^2$.
For the smaller sides require
\[
 q'_\alpha S^{20}\le q_\alpha,\quad
 4P^n S^{20}\le q'_\alpha
 \quad\text{for every sampled }P .
\]
When all conjugates are used, also take $P^n S^{80}\le q'_\alpha$.
For $0\le t\le S$ we claim the simultaneous bound
\begin{equation}\label{splitcost}
 \left.
 \begin{array}{ll}
 c_\alpha=A_\alpha\wedge t &\text{on side }q_\alpha,\\
 b_\alpha=(A_\alpha-t)_+ &\text{on side }q'_\alpha
 \end{array}\right\}
 \qquad (B+S^{30},e+S^{-1}).
\end{equation}
\end{proposition}

\begin{lemma}[Splitting a residue layer]
Fix\label{res:anSplit} $P$ and take a single pair $F,F'$ jointly uniform
modulo $P^n$. Put $D=F+F'$, $U=\mathcal F(F)$,
$U'=\mathcal F(F')$, $a=A_\alpha$, $b=b_\alpha$, $c=c_\alpha$,
$T=S$, and abbreviate $Z_P(h,E)$ to $h_E$. Then
\begin{equation}\label{spliteq}
 (a_D\boxplus tU')\boxplus TU
   =(c_F\boxplus TU)\boxplus(b_{F'}\boxplus tU').
\end{equation}
The identity extends to independent pairs, with the corresponding
sums over the list and independent auxiliary coordinates appended
to the two observations.
\end{lemma}
\begin{proof}
Write $\langle h,k\rangle=\sum_{i<n}\int_1^P h_i k_i\dd y/y$,
$m(h)=\langle h,1\rangle$.

We use the digit pairing and
translation identities of Section~\ref{sec:resflag} and the truncation identity \eqref{eq:rescut}. In the present notation,
\begin{align*}
 [h_F,k_F]&=\langle h,k\rangle,\qquad [U,h_F]=m(h),\\
 c_D\boxplus tU'&=c_F\boxplus tU',\qquad
 b_D\boxplus TU=b_{F'}\boxplus TU,\\
 \Pi_F(a_D\boxplus tU')&=c_F .
\end{align*}
The translation bounds are $c\le t$, $b\le T$. The projection
formula uses the uniform pair $(F,-D)$, the invariance of the
digit function under negation and $\mathcal F(-F')=U'$.
Here $\Pi_F$ projects onto the cone fixed by the stabilizer of
$F$. In particular $U$ belongs to that cone.

Set $C=c_F\boxplus tU'$, $M=a_D\boxplus tU'$ and denote the
two sides of \eqref{spliteq} by $X,R$. By independence of
$D,F'$ we can separate the latter input before translating $c_D$.
Thus $M=C\boxplus b_D$. Similarly $R=C\boxplus(b_D\boxplus TU)$,
by independence of $F,F'$ and the translation of $b_D$.
By projection and pointwise truncation,
\[
 [M,U]\le[\Pi_F M,U]=m(c),\qquad
 cb=tb,\qquad \|a\|_2^2=\|c\|_2^2+\|b\|_2^2+2t m(b).
\]
Thus independence gives
\begin{align*}
 \|X\|^2&=\|a\|_2^2+t^2\|U'\|^2+T^2\|U\|^2+2T[M,U]\\
 &\le\|c\|_2^2+T^2\|U\|^2+2T m(c)
     +\|b\|_2^2+t^2\|U'\|^2+2t m(b)=\|R\|^2.
\end{align*}

For the reverse comparison use superadditivity of the pairing.
In the two independent coordinates we have
\[
 [R,U]=m(c)+T\|U\|^2,\qquad
 [R,C]=\|c\|_2^2+T m(c)+t^2\|U'\|^2+t m(b).
\]
Also $[C,b_D]=t m(b)$ by writing $C=c_D\boxplus tU'$.
Since $D$ and $F$ are independent,
\[
 [b_D,R]\ge[b_D,C]+[b_D,b_D\boxplus TU]
       =t m(b)+\|b\|_2^2.
\]
Consequently
\[
 [R,X]\ge[R,C]+[R,b_D]+T[R,U]\ge\|R\|^2,
 \qquad \operatorname{dist}(X,R)^2\le0 .
\]
This proves \eqref{spliteq} without associating an arbitrary
triple of flags.
For a list write $M_\alpha$ for $M$ on the $\alpha$th pair
and put $V_\alpha=T U_\alpha$.
The three flags
\[
 M_\alpha,\quad V_\alpha,\quad M_\alpha\boxplus V_\alpha
\]
have zero invariant projection. For the first use independence
of $D_\alpha,F'_\alpha$. For the third use the identity just
proved, \eqref{eq:digitpair} on each of $F_\alpha,F'_\alpha$
and Lemma~\ref{res:absind} on the two independent inputs.

This verifies the product rule also for the last addition on the
left. Indeed for each invariant $p$ the pairing $[p,\cdot]$
is concave on the segment from $M_\alpha$ to $V_\alpha$.
It vanishes at both endpoints and the midpoint by
\eqref{eq:resind} with empty opposite support, hence throughout.
By homogeneity and the ray test, all nonnegative dilates of
this segment have zero invariant projection. They form a cone
closed under $\boxplus$, by the two-flag calculation.
Apply \eqref{eq:disjointassoc} to these cones on independent
pair blocks, grouping successively by Lemma~\ref{res:absind}.
Thus
\[
 \left(\mathop{\boxplus}_\alpha M_\alpha\right)\boxplus
 \left(\mathop{\boxplus}_\alpha V_\alpha\right)
 =\mathop{\boxplus}_\alpha(M_\alpha\boxplus V_\alpha).
\]
The first sum on the left regroups on the independent
coordinates $(D_\alpha,F'_\alpha)_\alpha$. After the single-pair
identity, the right side regroups on $(F_\alpha,F'_\alpha)_\alpha$.

Independent auxiliary coordinates
$Q,Q'$ may be appended to the observations $U,U'$ on both
sides, since the added terms $T\mathcal F(Q),t\mathcal F(Q')$
separate from the joint block.
\end{proof}

\paragraph{Passing to boxes.}
\begin{proof}[Proof of Proposition~\ref{res:saanBoxes}]
Let $Z,X'$ be the two independent lists of boxes. By a pattern
permutation we may realize them on disjoint coordinate sets
$I,I'$ whose partitions into fibers are precisely those of $Z,X'$.
In basis coordinates $Z+X'\pmod q$ is uniform conditionally
on $X'$. Use its approximant $y_0$ and denote the
old error function by $f_P$.

On the reductions of $y_0$ perform
the operation
\[
 \mathcal S(Y)=
 (((Y\boxplus t(X')^+)\boxplus T Z^+)\boxplus T I^-)
       \boxplus t(I')^- .
\]
Here $I^-$ denotes the negative path on the indicated coordinates.
Apply Lemma~\ref{res:anSigns} with target $\bar y_{0,P}$ at each prime
and $e=\delta=0$ for this comparison. The four additions give a single
$y$ of radius at most $S^7$, height $\le B+S^{30}$, with
$\operatorname{dist}(\bar y_P,\mathcal S(\bar y_{0,P}))\le S^{-8}$
off weight $S^{-9}$. Its entropy hypotheses hold since
$\log|\operatorname{range} Z|,\log|\operatorname{range}X'|\le S^2$.

Put $m=P^n$, $\tau=S^{-20}$, so $m/q_\alpha,m/q'_\alpha\le\tau/4$.
For a box with one conjugate, some integral basis element
has unit reduction under that conjugate. Otherwise their
integral span would reduce to zero modulo $P$, contrary to
the reduction of $1$. Select such a direction and retain
the other coordinates.
On the chosen axis
keep $\lfloor q_\alpha/m\rfloor$ complete blocks of length $m$.

Indeed, on writing the selected coordinate as $mj+h$ with
$0\le h<m$, the residue for fixed remaining coordinates is
$uh+w\bmod m$ with $u$ a unit. Given the residue, $j$ and
the remaining coordinates, recover $h=u^{-1}(F_\alpha-w)\bmod m$.
The number of residue and auxiliary tuples is
$m\lfloor q_\alpha/m\rfloor q_\alpha^{d-1}$. Thus on complete
blocks their law is uniform on a product. On the remaining
part resample this same law with fresh randomness.

Denote all the auxiliary
data by $Q$ and proceed independently for $(F',Q')$.
When all conjugates are used, keep full periods on
every basis axis, applying \eqref{splitbox} to their
joint residue to get the independent $F_\alpha$.

Keep all quotients as $Q$.
The failure probability
per box is then at most $dm/q_\alpha$.
For this case
we use $P^n S^{80}\le\min q'_\alpha$ as in the transfer.
In either construction each coordinate
has residue error at most $\tau/4$.

In each basis direction the probability of a wrap in
$Z+X'\bmod q$ conditional on $X'$ is at most
$q'_\alpha/q_\alpha$. Off these wraps reduction is additive.
Comparing $D_\alpha=F_\alpha+F'_\alpha$ with a compatible
residue of the old input therefore gives, per entry,
\[
 \Pr(\text{additional carry})\le d q'_\alpha/q_\alpha\le S\tau,\qquad
 \Pr(\text{disagreement})\le(S+3/2)\tau .
\]
Indeed the two new couplings and the old one contribute
$\tau/4+\tau/4+\tau$ in addition to the wraps.
Thus by the continuity estimate of Section~\ref{sec:layers},
\[
 \operatorname{dist}(\bar y_{0,P},a_D)
 \le f_P+4Sl\Delta((S+3/2)\tau,n\log P)\le f_P+S^{-4}.
\]
Here $a_D$ now denotes the whole list. We used $n\log P\le S$
and $S\ge100$.

The probability of an incomplete block anywhere in either
one list is at most $S^{-19}$. Write $E$ for this event.
Off $E$ the two descriptions determine each other, and the
number of possible tuples $(F,Q)$ is at most the number of
box points. Thus
\[
 \begin{aligned}
 H(Z\mid F,Q)&\le H(\one_E)+\Pr(E)\log|\operatorname{range} Z|,\\
 H(F,Q\mid Z)&\le H(\one_E)+\Pr(E)\log|\operatorname{range}(F,Q)|.
 \end{aligned}
\]
Both bounds are at most $h_2(S^{-19})+S^{-19}S^2$,
where $h_2$ is binary entropy with natural logarithms. The
observation distance is bounded by the sum of the square roots
in \eqref{eq:obsdist}.

Thus
\[
 d\big(\mathcal F(Z),\mathcal F(F,Q)\big)
 \le 2\sqrt{h_2(S^{-19})+S^{-17}}\le S^{-6}=:\eta_1,
\]
using $h_2(t)\le t\log(e/t)$, and likewise for $X'$. Also
\[
 \operatorname{dist}(c_F,\Pi_Z c_F),\
 \operatorname{dist}(b_{F'},\Pi_{X'} b_{F'})
 \le 4Sl\Delta(\tau/2,n\log P)\le\eta_2=S^{-4}.
\]
Indeed permutations fixing the box change the residue only
on the union of two error events. The closed convex ball about
the original flag containing this orbit also contains its
projection, by the convex hull description of the fixed projection.

Replace the two positive observations by the padded observations
in Lemma~\ref{res:anSplit} and back, with total error at most $2(t+T)\eta_1$.
Project the
two separated flags onto the box cones, writing
$A=\Pi_Z c_F$, $B=\Pi_{X'} b_{F'}$.

Put
$H=T Z^+$, $H^-=T I^-$, $J=t(X')^+$, $J^-=t(I')^-$.
Both $A,B$ are parallel to both lines.
For their own
block use the full line property following \eqref{eq:resind}.
On the other block both signs pair to zero by
\eqref{eq:resind}, since the line directions have zero
invariant projection.

This applies also to the two lines
relative to one another.
The parallel set calculation on
page~\pageref{par:paralleltranslation} gives
\[
 \begin{aligned}
 &\big(((A\boxplus H)\boxplus(B\boxplus J))\boxplus H^-\big)
                         \boxplus J^-\\
 &\qquad=\big((A\boxplus(B\boxplus J))\boxplus H
                       \boxplus H^-\big)\boxplus J^-
 =A\boxplus B ,
 \end{aligned}
\]
where successive additions in the middle are taken from the
left. Thus cancellation needs no assertion about the
invariant projections of $A$ and $B$.

Inserting the two
projections before cancellation and removing them afterwards
contributes at most $4\eta_2$. This gives
\[
 \operatorname{dist}(\bar y_P,c_F\boxplus b_{F'})
 \le f_P+S^{-8}+S^{-4}+2(t+T)\eta_1+4\eta_2
 \le f_P+S^{-2}
\]
outside the stated exception. Finally the clipping argument following \eqref{eq:budgettail} applies to this one compatible choice at
each prime, with tolerance $4\tau$, exceptional weight $S^{-9}$
and $e\le S+1$. It restores radius $S^3$ and all compatible
choices with mean contribution $1/S$, proving \eqref{splitcost}.
\end{proof}

\subsection{Splitting and rounding}\label{part:52}
After $g$ bisections as in Section~\ref{sec:splitproof}, the
$D=2^g$ layers have width $\lambda_0\Theta/D$. We round them
to the full levels in Section~\ref{part:29} and estimate the
distance to the prescribed realization.

At round $j$ use $h_j=\lambda_0\Theta/2^j$ and the $2^j$ layers
\[
 C_{j,l}=\min(h_j,(\lambda_0 U-lh_j)_+),\qquad 0\le l<2^j.
\]
Since $h_{j+1}=h_j/2$,
\[
 C_{j+1,2l}=\min(C_{j,l},h_j/2),\qquad
 C_{j+1,2l+1}=(C_{j,l}-h_j/2)_+ .
\]
Write $c=\lceil S^{20}\rceil$.
First apply Proposition~\ref{res:saanBoxes} with the smaller
side $Q_j/c$.
The summands are then on sides $Q_j,Q_j/c$.
For the second application use threshold zero and the same
new side $Q_j/c^2$ for each old side. The pairs of functions
then become $(0,C_{j+1,2l})$ and $(0,C_{j+1,2l+1})$.
Delete all the old boxes at once by the argument after
\eqref{eq:budgettail}. For the one coupling used in that
argument, the old boxes have zero residue targets and the
new inputs are jointly uniform independently of them.
The projection onto the cone fixed over the new boxes is
therefore common to all sampled primes.

At $j<g$ even the list before
deletion has at most $2^{j+2}L_2(r+1)d\le 2D L_2(r+1)d$
entries.
By $2D^2L_2(r+1)d=o(S)$ from Section~\ref{part:43},
its box entropy is bounded by
\[
 2D L_2(r+1)d\log q_3\le (S/D)x^3\le S^2 .
\]
Here each box has $d$ conjugate entries. All smaller sides
are at least $q\ge P^N S^{80}$, and in the second application
the ratio of either old side to the new one is at least $c$.

Also $N\log P\le S$ and $h_j\le64n\le S$ eventually.
Writing the accumulated bounds as $(B_j',e_j')$, the two
splittings followed by this single deletion give
\[
 (B_j',e_j')\longmapsto
 (B_j'+2S^{30},e_j'+2/S)\longmapsto
 (B_j'+3S^{30},e_j'+3/S).
\]
These are bounds for whole lists. Induction gives
\[
 Q_j=q\lceil S^{20}\rceil^{2(g-j)},\qquad
 B_j'=B_4+3jS^{30},\qquad e_j'=e_*+3j/S .
\]
Here $2D L_2(r+1)d\le S$, $D\le S^{1/4}$ and
$D(e_*+3g/S)\le1$ by the choices in Section~\ref{sec:transfer}.
To check the height bounds also after dilation, use
$W_0\le L_2 n$, $\log q_3\le x^3$ and $x^4=o(S)$.
Then $D_Q\le H S^2$ eventually. Since
$B_0,\lambda_0^{-1},\nu_*^2\le S$, $H\ge S^{50}$ and
$\log H=O(\log x)$, the bounds for $B_2,B_3,B_4$ give
\[
 B_4+gS^{46}\le H S^4,\qquad
 \max(1,D/\Theta)(B_4+gS^{46})\le H S^5\le G.
\]
The last inequality uses the choice of $G_0$ in
Section~\ref{part:43}. At $j=g$
dilate by $D/\Theta$ to obtain $\lambda_0 L_\alpha(U)$
at modulus $q$. Height and distance scale by the same
factor. Applying the radius bound after \eqref{eq:budgettail}
gives
\[
 B'=\frac D\Theta(B_4+gS^{46}),\qquad
 e'=\frac D\Theta(e_*+3g/S)+S^{-1}.
\]

Let $A$ denote the integral layers of Section~\ref{sec:upper}.
\begin{lemma}[Rounding the full levels]
For\label{res:saanRound} the arrays $U$ obtained by reversal, with $D\eta\le1$,
the integral layers $A$ satisfy at every sampled prime
\[
 \sum_{\nu,v,\sigma,\alpha}\sum_{j=0}^{N-1}
 \int_1^P |L_\alpha(U_{\nu,v,\sigma})-A_{\nu,v,\sigma,\alpha}|^2
 \frac{\dd\mu}{\mu}\le 4L_2(r+1)dn.
\]
\end{lemma}
\begin{proof}
For fixed $\nu,v,\sigma,j$ on an occupied cell, the oscillation of
$DU/\Theta$ is at most
\[
 \frac{Dr}{3\Theta}e^b\eta\le\frac{50e^{1/100}}{192}<\frac35
\]
by $D\eta\le1$. Write $z=DU/\Theta$ at a given point of
the cell. A discrepancy requires $z>\alpha$ there and
$\inf_{\rm cell}DU/\Theta<\alpha+1$, hence
$\alpha<z<\alpha+2$. There are at most two such integers
at that point. The full slices form initial segments in $j$
by monotonicity. Each squared discrepancy is at most one.
There are at most $n$ contributing digits and the support has
logarithmic length at most $b\le1$. This gives the stated bound
even with $2$ in place of $4$.
\end{proof}

The comparison with a given admissible realization
can now be made at a single auxiliary prime.
On the
prescribed uniform boxes form $y$ as the sum of
those realizations of the integral layers, using the
same box in each conjugate coordinate.

Replace each
entry by its word approximation and perform the
successive mesh additions as in the proof of the
rational input at $q_3$, preserving the prescribed parentheses.
For clarity, use Lemma~\ref{res:sitsum} at each addition
with size $G^2$, tolerance $S^{-16}$ and $\lambda=S$.
The individual radii and heights are $\le G_0\le G$,
and there are at most $S$ terms. The intermediate radii are
$\le S(G+1)$, so the heights are bounded by
\[
 SG+10S^2\big(2S(G+1)+1\big)\log(G^2)<G^2 .
\]
Here $\log G\le S$, $G\ge S^{50}$ and $\Lambda\ge G^{1000}$.
The individual errors and exceptional weights in \eqref{names}
are $\le S^{-40}$ by Section~\ref{part:43}. Thus by contraction
the errors on either side are at most $S(S^{-16}+2S^{-40})$,
and the exceptional weights sum to at most $S(S^{-16}+S^{-40})$.
This gives $y^\circ$ with radius and height at most
$G^2$, distance $\le S^{-8}$ to $y$, and
\[
          d(\bar y^\circ_P,Z_P(A,E))\le S^{-8}
\]
off weight $S^{-9}$ for the joint full-period coupling.
Indeed the targets on that tuple are added by the
product rule on the independent residue coordinates,
and the allowed coupling error for \eqref{names}
exceeds $dY_{\rm sc}^N/q$. Only the rational sums
need the reduction defect estimate.

Let $w$ denote the approximant with bounds $(B',e')$.
Apply the distance estimate following \eqref{eq:retainres}
to $w/\lambda_0$ and $y^\circ$ with size $G^3$ and tolerance
$S^{-10}$. Its hypotheses follow from
\[
 \lambda_0^{-1}\le S,\qquad B'\le G^2,\qquad
 \Lambda\ge G^{1000},\qquad \#\{\text{layers}\}\le S .
\]

Outside a set of weight at most $S^{-10}$ the loss in distance,
including rounding, is at most $2S^{-10}$. Since the weighted
mean of $f_P$ for $w$ is at most $e'$, the primes with
$f_P>3e'$ have weight at most $1/3$. The three excluded sets
have total weight at most $S^{-10}+S^{-9}+1/3<1$.
Choose a remaining prime. The sum of the distance errors from
rounding and the two comparisons involving $y^\circ$ is at most
$2S^{-10}+2S^{-8}\le1$.
At this prime \eqref{eq:digitpair} and Lemma~\ref{res:saanRound}
bound the distance between the scaled targets by
$\sqrt{4L_2(r+1)dn}$.

Thus $w/\lambda_0$ has radius at most $S^3/\lambda_0$,
height at most $B'/\lambda_0$ and distance at most
\[
 3e'/\lambda_0+\sqrt{4L_2(r+1)dn}+1 .
\]
Divide the distance by $\sqrt{L_2(r+1)D}$ and substitute the bound
for $B_4$ to obtain precisely the estimates used in \eqref{DF}.
\part{Filtrations, tensors and rank inequalities}\label{pt:tensors}
\section{From observations to filtrations}\label{sec:geometry}\label{part:53}
In this section we give the metric construction used for interpolation
in Section~\ref{part:45}. A path of partitions on a probability
space gives a filtration by submodules. The ranks of intersections
determine its metric, while the arithmetic degree is defined on
the submodules alone.

\subsection{Rank and distance}\label{part:54}
For two filtrations $P,P'$, the numbers $r(P_a\cap P'_b)$
are the joint upper tails of their weights. We derive this
description from the rank axioms common to the models over
$\Q$ and $M$ in Sections~\ref{split:paths} and~\ref{sec:base}.

Over a field $k$ we use a
$k$-space $V$ and, in each finite power $V^J$, a distinguished
lattice of submodules stable under sums, intersections,
images and inverse images by matrices. Its relative rank satisfies
\begin{align*}
 r(A,B)=0&\iff A\subseteq B,&
 r(A,B)&=r(A,A\cap B),\\
 r(A,C)&=r(A,B)+r(B,C)\quad(C\subseteq B\subseteq A),&
 r(gA+B,B)&=r(A,g^{-1}B).
\end{align*}
It is nonnegative and continuous along monotone sequences in the
completed lattice. Write $r(A)=r(A,0)$ and normalize $r(V)=1$.
Taking $g=1$ and then applying the kernel formula to projection
onto one summand gives
\[
 r(A+B)+r(A\cap B)=r(A)+r(B),\qquad
 r(A\oplus B)=r(A)+r(B).
\]

A filtration $P$ on one coordinate has $P_a$ decreasing with
\[
 P_a=\bigcap_{b<a}P_b,\qquad \bigvee_a P_a=V,\qquad
 \bigcap_a P_a=0,\qquad
 \int_0^\infty a\{r(P_a)+1-r(P_{-a})\}\dd a<\infty .
\]
\begin{lemma}[Joint weight distribution]
For\label{res:netlaw} two filtrations $P,P'$ there is a unique square-integrable
joint law with upper tails
\[
 \Pr(U\ge a,U'\ge b)=r(P_a\cap P'_b).
\]
\end{lemma}
\begin{proof}
Write $R(a,b)=r(P_a\cap P'_b)$. For $a'\ge a$, $b'\ge b$,
modularity gives
\begin{align*}
 &R(a,b)-R(a',b)-R(a,b')+R(a',b')\\
 &\qquad=r\bigl(P_a\cap P'_b,\,
       (P_{a'}\cap P'_b)+(P_a\cap P'_{b'})\bigr)\ge0.
\end{align*}
Thus $F(s,t)=R(-s,-t)$ has nonnegative rectangle increments.
If $s_j\downarrow s$ and $t_j\downarrow t$, the intersections
$P_{-s_j}\cap P'_{-t_j}$ decrease to $P_{-s}\cap P'_{-t}$,
so $F$ is right continuous. It vanishes at either lower end,
and $F(s,t)\to1$ as $s,t\to+\infty$ by
\[
 r(P_{-s})+r(P'_{-t})-1\le F(s,t)\le1 .
\]
It is therefore the distribution function of a unique law for
$(-U,-U')$. Both second moments are finite since, for instance,
\[
 \mathbb E U^2=2\int_0^\infty a\{r(P_a)+1-r(P_{-a})\}\dd a .
\]
\end{proof}
We use the normalization
\begin{align*}
 m(P)&=\mathbb E U,\qquad
 \|P\|^2=\mathbb E U^2,\qquad [P,P']=\mathbb E(UU'),\\
 \operatorname{dist}(P,P')^2
 &=2\int_0^\infty\int_\R
  \{r(P_a,P'_{a-t})+r(P'_a,P_{a-t})\}\dd a\dd t
 =\mathbb E(U-U')^2 .
\end{align*}
Indeed $r(P_a,P'_{a-t})=\Pr(U\ge a>U'+t)$.
Tonelli's theorem gives $\mathbb E(U-U'-t)_+$ for the first
inner integral, and $2\int_0^\infty (x-t)_+\dd t=x_+^2$.
Centering sends $P_a$ to $P_{a+m(P)}$. The origin has the single
jump at zero. Dilation by $c>0$ replaces $P_a$ by $P_{a/c}$.
The cone sum $P\boxplus P'$ is twice the geodesic midpoint.

\subsection{Adding two filtrations}\label{sec:filadd}\label{part:55}
For the distance of Section~\ref{part:54}, twice the midpoint
of $P,Q$ has weight $a+b$ on their common piece of weights
$a,b$. Restriction to the steps of a third flag gives the inequality
\eqref{eq:superpair}.

For finite flags $P,Q$ let
$a_1>\cdots>a_m$ and $b_1>\cdots>b_n$ be their weights,
$P_i=P_{a_i},Q_j=Q_{b_j}$ in indexed notation, $P_0=Q_0=0$.
Define
\[
 U_{ij}=P_i\cap Q_j,\qquad
 w_{ij}=r(U_{ij})-r(U_{i-1,j})-r(U_{i,j-1})+r(U_{i-1,j-1}).
\]
\begin{lemma}[Rank of a lower set]
For\label{res:netlower} the finite flags above, put $U(D)=\sum_{(i,j)\in D}U_{ij}$.
For lower sets $D,D'$ in the product order one has
\[
 U(D)\cap U(D')=U(D\cap D')
\]
and
\begin{equation}\label{eq:lowerset}
 r\left(\sum_{(i,j)\in D}U_{ij}\right)=\sum_{(i,j)\in D}w_{ij}.
\end{equation}
\end{lemma}
\begin{proof}
The $w_{ij}$ are the rectangle masses of Lemma~\ref{res:netlaw}.
Remove a maximal pair $(i,j)$ from $D$, leaving $D_0$. Then
\[
 U_{i-1,j}+U_{i,j-1}\subseteq U(D_0)\subseteq P_{i-1}+Q_{j-1},
 \qquad U_{ij}\cap U(D_0)=U_{i-1,j}+U_{i,j-1}.
\]
Every pair in $D_0$ has first index $<i$ or second index $<j$.
For the intersection, apply the modular law first with
$P_{i-1}\subseteq P_i$ and then with $U_{i,j-1}\subseteq Q_j$.
\[
 \begin{aligned}
 U_{ij}\cap(P_{i-1}+Q_{j-1})
 &=Q_j\cap(P_{i-1}+U_{i,j-1})\\
 &=U_{i-1,j}+U_{i,j-1}.
 \end{aligned}
\]
Here the modular law follows by inclusion and equality of ranks
from the rank identity for two submodules. Hence
\[
 r(U(D))-r(U(D_0))
 =r(U_{ij})-r(U_{i-1,j}+U_{i,j-1})=w_{ij},
\]
proving \eqref{eq:lowerset} by induction.

Since $U(D)+U(D')=U(D\cup D')$, modularity also gives
\[
 r(U(D)\cap U(D'))=r(U(D))+r(U(D'))-r(U(D\cup D'))
 =r(U(D\cap D')).
\]
The inclusion $U(D\cap D')\subseteq U(D)\cap U(D')$ is therefore equality.
\end{proof}

\begin{proposition}[Geodesics of finite flags]
On\label{res:netmetric} finite flags the joint law defines a metric. The path
$(1-t)P\boxplus tQ$, $0\le t\le1$, is its unique geodesic
of constant speed, where
\begin{equation}\label{eq:rankadd}
 (P\boxplus Q)_c=\sum_{a_i+b_j\ge c} U_{ij}.
\end{equation}
The squared distance to any third flag satisfies the
$\mathrm{CAT}(0)$ inequality. Addition is nonexpanding
in each variable and $[R,P\boxplus Q]\ge[R,P]+[R,Q]$.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{res:netlower} to the lower sets in
\eqref{eq:rankadd}.
The weights of $(1-t)P\boxplus tQ$ in the joint array are
$(1-t)a_i+tb_j$.

Write $P_t=(1-t)P\boxplus tQ$ and $h_{ij}(t)=(1-t)a_i+tb_j$,
using the endpoint flags at $t=0,1$. The two upper level
sets of $h(s),h(t)$ are lower sets of indices. Therefore
\[
 r\big((P_s)_u\cap(P_t)_v\big)
 =\sum_{i,j} w_{ij}\one_{\{h_{ij}(s)\ge u,\ h_{ij}(t)\ge v\}} .
\]
Consequently
\[
 d(P_s,P_t)^2=(s-t)^2\sum_{i,j}w_{ij}(a_i-b_j)^2
             =(s-t)^2d(P,Q)^2 ,
\]
where $d=\operatorname{dist}$. The means add under
\eqref{eq:rankadd}, and
\[
 \|P\boxplus Q\|^2=\|P\|^2+2[P,Q]+\|Q\|^2.
\]
For an admissible submodule $A$ put
\[
 m_A(P)=\int_\R\{r(A\cap P_c)-r(A)\one_{c<0}\}\dd c .
\]
Restrict to $A$ with its original rank, so the rectangle masses
have total $r(A)$ and marginals given by the increments of
$r(A\cap P_i)$ and $r(A\cap Q_j)$. At every level $c$,
\[
 \sum_{a_i+b_j\ge c}(A\cap P_i\cap Q_j)
 \subseteq A\cap(P\boxplus Q)_c .
\]
By \eqref{eq:lowerset} on $A$, the first moment on the left is
$m_A(P)+m_A(Q)$, so $m_A(P\boxplus Q)\ge m_A(P)+m_A(Q)$.
For a third flag $R$ with weights $c_1>\dots>c_l$, expand
its weight $W$ as $c_l+\sum_{i<l}(c_i-c_{i+1})\one_{\{W\ge c_i\}}$
in the joint law with $P$. This gives
\[
 [R,P]=c_l m(P)+\sum_{i<l}(c_i-c_{i+1})m_{R_{c_i}}(P).
\]

The coefficient $c_l$ multiplies a mean, which is additive
regardless of its sign, and every $c_i-c_{i+1}$ is positive.
Thus
\begin{equation}\label{eq:superpair}
 [R,P\boxplus Q]\ge[R,P]+[R,Q].
\end{equation}
Hence $[R,P_t]\ge(1-t)[R,P]+t[R,Q]$. Since
\[
 \|P_t\|^2=(1-t)\|P\|^2+t\|Q\|^2-t(1-t)d(P,Q)^2,
\]
expanding the square gives
\begin{align*}
 \operatorname{dist}(R,(1-t)P\boxplus tQ)^2
 &\le (1-t)\operatorname{dist}(R,P)^2+
     t\operatorname{dist}(R,Q)^2\\
 &\quad-t(1-t)\operatorname{dist}(P,Q)^2 .
\end{align*}
Write $d=\operatorname{dist}$ and set $a=d(R,P)$, $b=d(R,Q)$. For $ab>0$, taking
$t=a/(a+b)$ gives
\[
 0\le ab\left(1-\frac{d(P,Q)^2}{(a+b)^2}\right).
\]
If either distance vanishes, the corresponding flags coincide
by strictness of relative rank and support of their joint law
on the diagonal. This proves the triangle inequality in all cases.

For any point $S$ on a constant-speed geodesic from $P$ to
$Q$ at time $t$, the right side with $R=S$ is
\[
 \big((1-t)t^2+t(1-t)^2-t(1-t)\big)d(P,Q)^2=0 .
\]
Thus $S=P_t$. Now write
$P_t=(1-t)R\boxplus tP$, $Q_t=(1-t)R\boxplus tQ$. Applying
the inequality twice gives
\begin{align*}
 d(P_t,Q_t)^2
 &\le (1-t)t^2a^2+t\,d(P_t,Q)^2-t(1-t)b^2\\
 &\le (1-t)t^2a^2+t\bigl((1-t)b^2+t\,d(P,Q)^2
       -t(1-t)a^2\bigr)-t(1-t)b^2\\
 &=t^2d(P,Q)^2.
\end{align*}
Since \eqref{eq:rankadd} is twice the midpoint, taking $t=1/2$
and varying one endpoint at a time gives
\[
 \operatorname{dist}(P\boxplus Q,P'\boxplus Q')
 \le\operatorname{dist}(P,P')+\operatorname{dist}(Q,Q').
\]
\end{proof}

\begin{lemma}[Addition of arbitrary filtrations]
In\label{res:netlimits} the completed lattice, Proposition~\ref{res:netmetric}
extends to all filtrations of finite second moment, with
\[
 (P\boxplus Q)_c=\bigcap_{b<c}\bigvee_a(P_a\cap Q_{b-a}).
\]
\end{lemma}
\begin{proof}
Let $\tau_m$ truncate at $\pm m$ and round down to multiples
of $1/m$. For the marginal weight $X$ of $P$ we have
\[
 \|\tau_m(X)-X\|_2
 \le m^{-1}+\|X\one_{|X|>m}\|_2\longrightarrow0.
\]
The joint law of two truncated flags is the image of the
original joint law under the corresponding pair of maps.
Thus for every pair $P,Q$ the distance between the two truncations
tends to $d(P,Q)$ by convergence in $L^2$ on their joint law.
The finite triangle inequality therefore passes to arbitrary flags
before any addition is defined. If $d(P,Q)=0$, the joint law is
supported on the diagonal, so
\[
 r(P_a\cap Q_a)=r(P_a)=r(Q_a)\quad(a\in\R).
\]
Strictness gives $P=Q$. Moreover, on the joint law of a flag
and its own truncation, $d(P,\tau_m P)=\|X-\tau_m(X)\|_2$.
Consequently the finite sums $\tau_m P\boxplus\tau_m Q$ form a
Cauchy sequence by Proposition~\ref{res:netmetric}.

By Lemma~\ref{res:netcomplete} below, the space is complete.
Its proof uses only the joint law and the rank axioms.
The inequalities therefore pass to the limit, and we claim
\begin{equation}\label{eq:convsum}
 (P\boxplus Q)_c
 =\bigcap_{c'<c}\bigvee_a(P_a\cap Q_{c'-a}).
\end{equation}
Write $J_s=\bigvee_a(P_a\cap Q_{s-a})$. Then
\[
 \Pr(U+U'>s)\le r(J_s)\le\Pr(U+U'\ge s).
\]
For finite $F\subset\R$ put $J_s(F)=\sum_{a\in F}(P_a\cap Q_{s-a})$.
Taking these levels in the two flags, with $0,V$ adjoined,
we obtain from \eqref{eq:lowerset}
\[
 r(J_s(F))=\Pr\left(\bigcup_{a\in F}
     \{U\ge a,\ U'\ge s-a\}\right)\le\Pr(U+U'\ge s).
\]
Choose increasing finite $F_n$ with ranks tending to the supremum
over all finite $F$. For every $a$, the joins for $F_n$ and
$F_n\cup\{a\}$ have limits of equal rank. By inclusion and strictness
these limits coincide. Hence $\bigvee_n J_s(F_n)=J_s$.
For the lower bound exhaust $\Q$ by finite sets and use
\[
 \{U+U'>s\}\subseteq
 \bigcup_{a\in\Q}\{U\ge a,\ U'\ge s-a\}.
\]
Letting $s\uparrow c$ gives
$r(\bigcap_{s<c}J_s)=\Pr(U+U'\ge c)$.
To identify the
subspace, let $S$ be the metric limit of the sums of the
truncations.

Each $P_a\cap Q_{c'-a}$ is contained in $S_b$
for $b<c'$.
In fact choose a level $b'$ strictly between
$b$ and $c'$ at which a summably converging subsequence
converges in rank distance as proved below.
For $m>\max\{|a|,|c'-a|\}$ the truncated steps at weights
$\tau_m(a),\tau_m(c'-a)$ contain $P_a,Q_{c'-a}$, respectively.
As $\tau_m(a)+\tau_m(c'-a)\ge c'-2/m>b'$ eventually,
\eqref{eq:rankadd} gives the inclusion at $b'$ for these sums.
Incidence passes to the limit, and $S_{b'}\subseteq S_b$.

Left continuity gives inclusion of the right
side in $S_c$.
The truncated weight sums converge in law to
$U+U'$, and metric convergence implies convergence in law
by the joint distance formula.
Hence $S_c$ has exactly the
rank just computed.
\end{proof}

In particular \eqref{eq:superpair} holds also for an iterated
sum with any specified bracketing, by induction on the number
of terms. For a finite indexed sum without parentheses we use
the order of the list and sum from the right.
Regrouping requires an additional argument.

\begin{lemma}[Completeness and convergence of steps]
Suppose\label{res:netcomplete} the lattice admits monotone limits with continuous
rank. Every Cauchy sequence of filtrations converges, and
a subsequence converges in rank at almost every level.
\end{lemma}
\begin{proof}
For subspaces put $\delta(A,B)=r(A,B)+r(B,A)$.
Since $r(A,B)=r(A)-r(A\cap B)$, modularity gives
\[
 r(A,B)-r(A,C)\le r(A\cap C)-r(A\cap B\cap C)\le r(C,B).
\]
Thus $\delta$ is a metric. Meet and join with $C$ contract it,
since
\[
 r(A\cap C,B\cap C)\le r(A,B),\qquad
 r(A+C,B+C)=r(A,B+C)\le r(A,B).
\]
For $J_m=\bigvee_{j=n}^m A_j$, $I_m=\bigwedge_{j=n}^m A_j$,
the inclusions $I_m\subseteq A_m\subseteq J_m$ give
\[
 r(J_{m+1})-r(J_m)\le r(A_{m+1},A_m),\qquad
 r(I_m)-r(I_{m+1})\le r(A_m,A_{m+1}).
\]
Summing gives
\[
 r\left(\bigvee_{j=n}^m A_j,\bigwedge_{j=n}^m A_j\right)
 \le\sum_{j=n}^{m-1}\delta(A_j,A_{j+1}).
\]
If the series converges, let $m\to\infty$ and then $n\to\infty$.
The limiting meet and join coincide by continuity of rank, giving
the $\delta$-limit. Passing to a summable subsequence proves completeness.

For flags one has, by integration of the joint law,
\[
 \int_\R\delta(P_a,Q_a)\dd a=\mathbb E|U-U'|\le d(P,Q).
\]
Choose a subsequence $(P^j)$ with summable successive distances.
Thus for almost every $a$,
\[
 \sum_j\delta(P^j_a,P^{j+1}_a)<\infty,\qquad
 L_a=\lim_j P^j_a\quad\text{exists in }\delta .
\]
The $L_a$ are nested by closedness of incidence. On a countable
dense subset $D$ of these levels define the extension by
\[
 P_a=\bigwedge_{\substack{b\in D\\b<a}} L_b\qquad(a\in\R).
\]
For $a$ where $L_a$ exists, nesting gives
\[
 \bigvee_{b\in D,\ b>a}L_b\ \subseteq\ L_a\ \subseteq\ P_a .
\]
The two extreme ranks agree outside the countably many jumps
of the monotone rank function. Thus $P_a=L_a$ almost everywhere.
The extension is left continuous by density. For
$C=\sup_j\|P^j\|^2<\infty$, Chebyshev's inequality gives
$r(P_a)\le C/a^2$ and $1-r(P_{-a})\le C/a^2$ for almost every
$a>0$. Monotonicity gives the extreme limits, and Fatou's
lemma on the second-moment integral gives $\|P\|^2\le C$.

Fix $P^i$. For almost every $(a,t)\in\R\times(0,\infty)$,
the steps of $P^j$ converge in $\delta$ both at $a$ and at
$a-t$ by Fubini's theorem. The relative ranks converge since
$|r(A,B)-r(A',B')|\le\delta(A,A')+\delta(B,B')$ by the
relative rank triangle inequality above. Fatou's lemma in
the distance integral gives
\[
 d(P^i,P)^2\le\liminf_j d(P^i,P^j)^2.
\]
This proves convergence of the subsequence and hence of the
original Cauchy sequence.
\end{proof}

\begin{lemma}[Four filtrations]
For\label{res:netquad} any four filtrations of finite second moment,
\begin{equation}\label{eq:rankquad}
 |[A,C]-[B,C]-[A,D]+[B,D]|\le d(A,B)d(C,D).
\end{equation}
\end{lemma}
\begin{proof}
Use the segment inequality of Proposition~\ref{res:netmetric}
and Lemma~\ref{res:netlimits}.
In fact for four cyclically ordered points the sum of the squared
diagonals is bounded by the sum of the squared sides.
Apply the
segment inequality at the midpoint of one diagonal to each end
of the other and use $(u+v)^2\le2u^2+2v^2$.

In the order $A,B,C,D$, expansion by the joint law gives
\[
 \begin{aligned}
 2([A,C]-[B,C]-[A,D]+[B,D])
 &=d(B,C)^2+d(A,D)^2-d(A,C)^2-d(B,D)^2\\
 &\ge-d(A,B)^2-d(C,D)^2 .
 \end{aligned}
\]
Interchange $C,D$ for the reverse bound. Dilate $A,B$ by
$\lambda>0$. The mixed expression scales by $\lambda$ by
the joint law. Dividing by $\lambda$ gives the bound
\[
 \inf_{\lambda>0}\tfrac12\bigl(\lambda d(A,B)^2+
 \lambda^{-1}d(C,D)^2\bigr)=d(A,B)d(C,D).
\]
The argument also applies to unnormalized finite rank.
\end{proof}

\subsection{Entropy and the Gaussian law}\label{part:56}
For two paths on a common chain of partitions, the realization
of Section~\ref{sec:changelimits} gives a bivariate Gaussian law
for the weights. We compute the covariance and the norm of a
nonnegative sum of observations.

Use the product of independent uniform coordinates
$\Omega=\prod_{(j,i)\in\N^2}\{0,\ldots,j+1\}$.
Throughout the paper, observations and finite random variables
used with the pattern permutations of $\Omega$ depend on
finitely many coordinates. Thus each finite list of them
factors through one uniform set of patterns
\[
 \Omega_D=\prod_{(j,i)\in D}\{0,\ldots,j+1\},
 \qquad D\subset\N^2\ \text{finite}.
\]
Independent observations admit a common realization on disjoint
blocks as in Section~\ref{sec:ratcut}. For a partition $E$
on it put
\[
 H(E)=\frac{1}{|\Omega_D|}\sum_{z\in\Omega_D}
          \log\frac{|\Omega_D|}{|[z]_E|}.
\]
A random variable $X$ depending on $D$ determines the path of partitions
on $\Omega_D$ given by
\[
 E_X(t)=
 \begin{cases}
 \text{equality}&t\le0,\\
 \ker X&0<t\le1,\\
 \text{one class}&t>1.
 \end{cases}
\]
In general use left continuous, finite, successively coarser partitions
with these extreme values for $|t|$ sufficiently large.

When extending
to more coordinates retain equality on the new coordinates for $t\le0$ and forget
them for $t>0$. Define
\[
 q_E(u)=\sup\{t:H(E(t))\ge u\},\qquad
 C_D(E,E')=\int_0^{\log|\Omega_D|}q_E(u)q_{E'}(u)\dd u .
\]
Here the inverse is used on the open interval.
Write $C=C_D$
when the common coordinates are fixed.
On extension by independent coordinates
of entropy $h$, each inverse retains its positive part at the left
and shifts its negative part to the right by $h$, inserting a zero
interval.

Thus the diagonal $C_D(E,E)$ is unchanged.
For the mixed product suppose $h>0$ and both paths together
form a chain after extension. If $q_E(u)>0>q_{E'}(u)$, choose
$t>0$ with $H(E(t))\ge u>H(E'(0))$.
Some pair in one class of $E'(0)$ is separated by $E(t)$.
Giving the two patterns identical new coordinates shows that
the extended $E'(0)$ does not refine the extended $E(t)$.
Conversely, fixing the old pattern and varying a new coordinate
shows that the extended $E(t)$ does not refine the extended $E'(0)$.
This contradicts comparability. The same argument interchanges
$E,E'$. Thus the mixed product has only the two contributions
of equal sign, each unchanged on integration. For $h=0$ there
is no shift.

If $D_1,D_2$ are two possibly incomparable choices of common
support for the same pair of paths, put $D_0=D_1\cap D_2$.
On $D_1\cup D_2$, a positive level of either path
ignores each of the two differences $D_i\setminus D_0$,
hence ignores their union by changing one at a time.
At a nonpositive level equivalent patterns agree on both
differences, and the relation on each fixed slice is independent
of either difference by the two extension rules. Thus both paths
are defined on $D_0$. Fixing the omitted coordinates preserves
comparability, so the preceding calculation applies from $D_0$
to each $D_i$ on which the paths form a chain.
In the mixed formula below we compute $C(E,E')=C_D(E,E')$ on
a common finite coordinate set $D$ on which the two families
of partitions together form a chain under refinement.

We use the realization constructed in
Section~\ref{sec:changelimits}. It associates to $E$
a centered filtration $\Phi(E)$, equivariantly for permutations of the
patterns on any finite set of coordinates. On disjoint sets of coordinates the
product of partition paths goes to $\boxplus$.

If all the partitions
of $E$ and $E'$ together form a chain under refinement, then
the joint ranks satisfy
\[
 r(\Phi(E)_a\cap\Phi(E')_b)
  =\Pr(pZ_1\ge a,\ q Z_1+s Z_2\ge b),\qquad
 \begin{pmatrix}p^2&pq\\pq&q^2+s^2\end{pmatrix}
 =\begin{pmatrix}C(E,E)&C(E,E')\\C(E',E)&C(E',E')\end{pmatrix},
\]
where $Z_1,Z_2$ are independent standard normals. Indeed the
covariance matrix is the Gram matrix of the two inverse
functions on the common interval. Take $p=\sqrt{C(E,E)}$,
$q=C(E,E')/p$ if $p>0$ and $q=0$ otherwise, and
$s=\sqrt{C(E',E')-q^2}$. This includes singular covariances.
For $\mathcal F(X)=\Phi(E_X)$ one has
$q_{E_X}=\one_{(0,H(\ker X)]}$ almost everywhere. Thus
\begin{equation}\label{observation}
 \|\mathcal F(X)\|^2=H(\ker X),\qquad
 [\mathcal F(X),\mathcal F(X')]=H(\ker X)
 \quad\text{if $X$ is a function of $X'$.}
\end{equation}
The chain assumption in the second identity is essential to this
calculation. In particular a uniform observation with $m$ possible
values contributes $\log m$ to the squared norm.

\begin{lemma}[Comparison by joint refinement]
For\label{res:snetobs} finite observations $X,Y$, put $H(Y\mid X)=H(X,Y)-H(X)$. Then
\begin{equation}\label{eq:obsdist}
 d(\mathcal F(X),\mathcal F(Y))
 \le \sqrt{H(Y\mid X)}+\sqrt{H(X\mid Y)} .
\end{equation}
For every $R$ of finite second moment,
\[
 |[\mathcal F(X),R]-[\mathcal F(Y),R]|
 \le \|R\| \big(\sqrt{H(Y\mid X)}+\sqrt{H(X\mid Y)}\big).
\]
\end{lemma}
\begin{proof}
For $Z=(X,Y)$, \eqref{observation} gives
\[
 d(\mathcal F(X),\mathcal F(Z))^2=H(Y\mid X),\qquad
 d(\mathcal F(Y),\mathcal F(Z))^2=H(X\mid Y).
\]
Apply the triangle inequality and Lemma~\ref{res:netquad} with $D=0$.
\end{proof}

Suppose $Y$ takes $n$ values
and $\Pr(Y\ne f(X))=\delta$. Conditioning on the indicator of
disagreement gives Fano's inequality \cite{fano} in the form
\cite[Theorem~2.10.1, (2.130)]{coverthomas}
\[
 H(Y\mid X)\le e_{\rm bin}(\delta)+\delta\log n,\qquad
 e_{\rm bin}(t)=-t\log t-(1-t)\log(1-t)
\]
by concavity of entropy, with $0\log0=0$.
In particular, if both observations take at most $n$ values and
each can be recovered from the other with error probability at
most $\delta\le 1/2$, Lemma~\ref{res:snetobs} gives
\[
 d(\mathcal F(X),\mathcal F(Y))\le
 2\sqrt{e_{\rm bin}(\delta)+\delta\log n}.
\]

\paragraph{Sums along a chain.}
Fix partitions $P_0,\ldots,P_m$ with $P_0$ trivial,
$P_m$ equality and $P_j$ refining $P_{j-1}$. Write
$h_j=H(P_j)-H(P_{j-1})$. For
$x_1\ge\cdots\ge x_m\ge0$ let $E(x)$ retain $P_j$ up
to time $x_j$, taking the finest partition retained at
each time, and put $Y(x)=\Phi(E(x))$.
\begin{lemma}[Nonnegative sums along a chain]
On\label{res:netchain} the cone $x_1\ge\cdots\ge x_m\ge0$, the map $Y$ is
additive and positively homogeneous, with
$\|Y(x)\|^2=\sum_j h_jx_j^2$. Each $Y(x)$ has centered
Gaussian weight law, allowing variance zero.
\end{lemma}
\begin{proof}
On $(H(P_{j-1}),H(P_j))$ the inverse is $x_j$. Hence
\[
 d(Y(x),Y(y))^2=\sum_{j=1}^m h_j(x_j-y_j)^2 .
\]

By uniqueness of midpoints in Proposition~\ref{res:netmetric}
and Lemma~\ref{res:netlimits},
\[
 \tfrac12(Y(x)\boxplus Y(y))=Y((x+y)/2)=\tfrac12Y(x+y),
\]
where the second equality uses the segment from zero to $Y(x+y)$.
Iteration and continuity give $Y(tx)=tY(x)$ for $t\ge0$. Thus for
$P_j=\ker X_j$, $c_j\ge0$, one has in any order and
with any parentheses
\begin{equation}\label{eq:pathsum}
 \mathop{\boxplus}_{j=1}^m c_j\mathcal F(X_j)=Y(x),
 \qquad x_i=\sum_{j=i}^m c_j,\qquad
 \|Y(x)\|^2=\sum_{i=1}^m h_i x_i^2 .
\end{equation}
One can always append equality with coefficient zero.
The weight law is Gaussian also for this sum. The
increments need not have equal entropy and the class
sizes need not be constant.
\end{proof}

For example, let $X_j$ retain the first $j$ letters of a uniform
word of length $m$ on an index set of size $q\ge2$, and write
$Y_j=\mathcal F(X_j)$, $0\le j\le m$. Lemma~\ref{res:netchain} gives
\[
 [Y_i,Y_j]=\min(i,j)\log q,\qquad
 \operatorname{dist}(Y_i,Y_j)^2=|i-j|\log q .
\]

In particular, for arbitrary real $u_1,\ldots,u_m$,
\[
 \sum_{i,j=1}^m u_i u_j[Y_i,Y_j]
   =(\log q)\sum_{a=1}^m\left(\sum_{i\ge a}u_i\right)^2 .
\]
This follows by counting the positions $a$ retained by both words.
It explains how squares of cumulative weights arise from nested
observations. The identity concerns the matrix of pairings alone
and requires no linear structure on the space of filtrations.

\subsection{Finite steps and height}\label{part:57}
The height calculation of Section~\ref{part:47} requires
a finite sum of degrees. We specify which finite filtrations
can approximate the Gaussian filtrations of Section~\ref{part:56}.

The generating steps are the individual submodules $\Phi(E)_a$.
A \emph{word} is obtained from these and zero by finitely many lattice
operations, matrix images and inverse images, allowing finite powers
throughout.

Section~\ref{sec:degree} defines the degree on
these submodules.
In the field model over $M$ we call a
filtration $P$ rational with radius at most $R$ and height
at most $B$ if it has finitely many values, all words, and
\[
 m(P)=0,\qquad P_{-R}=V,\qquad P_a=0\ (a>R),\qquad
 \operatorname{ht}(P)=-\int_\R\deg_M(P_a)\dd a\le B.
\]
Rationality concerns the submodules. The jumps $a_1>\cdots>a_m$
may be real. Since $\deg_M(V)=\deg_M(0)=0$,
\[
 \operatorname{ht}(P)=-\sum_{i<m}(a_i-a_{i+1})\deg_M(P_{a_i}),
\]
which is invariant under a common shift of the jumps.

A normal filtration of
positive variance has infinitely many different ranks.
This explains
why the height assertions in Section~\ref{arithmetic} are formulated
using approximants.

\section{The tensor argument for existence}\label{sec:tensor}\label{part:58}
In this section we construct a comparison functional whose
distance is Euclidean on $\R^2$. Section~\ref{sec:model} uses this
functional to compare tensor powers under simultaneous congruences.
The resulting local values determine the ranks in
Section~\ref{split:ranks}. We first separate two tensors on four
vertices and then enlarge the set of indices to include segments.

The finite obstruction needed for separation is proved in
Section~\ref{sec:obstruction} using the rank argument of
Sections~\ref{sec:rankline}--\ref{sec:compilation}.

\subsection{Four vertices}\label{part:59}
On a four-cycle one can sum over indices on adjacent edges.
The obstruction in Section~\ref{sec:obstruction} concerns the
number of such sums needed to impose equality at opposite vertices.

Write $[m]=\{1,\ldots,m\}$ and
$D_N(x)=\one_{x_0=x_2}\one_{x_1=x_3}$ on $[2^N]^4$.
A summand is a function
\begin{equation}\label{ringtensor}
 2^{-h}\!\!\sum_{\substack{a,b\in[2^p]\\c,d\in[2^{N-p}]}}
 t_0(x_0,a,c)t_1(x_1,a,d)t_2(x_2,b,d)t_3(x_3,b,c),
\end{equation}
where $0\le p\le N$, $h\in\N$ and the $t_i$ take values in
$\{-1,0,1\}$. The integers $p,h$ may vary from summand to summand.
We will prove that for some $\delta>0$ and integer $C\ge1$
there are arbitrarily large $N$ for which no sum $B$ of
$J\le2^{\delta N}$ such functions satisfies
\begin{equation}\label{cross}
 \max_x\operatorname{dist}(2^{-CN}D_N(x)-B(x),\Z)
 \le2^{-2CN}.
\end{equation}
The distance to the integers is pointwise, so that the integer
subtracted may depend on $x$. We derive this result in Section~\ref{sec:obstruction}.
The theorem would be impossible
for $C=0$ by taking $B=0$.

Here are the comparison and separation conventions.
For a finite vertex set $V$, a rational tensor $T$ on finite
index sets $Y_v$, and matrices $A_v$, put
\[
 (AT)(x)=\sum_y T(y)\prod_{v\in V}A_v(x_v,y_v),\qquad
 T^{\otimes n}(y)=\prod_{j=1}^n T((y_{v,j})_{v\in V}).
\]
Write $S\preceq T$ if for every $\eta>0$, $C'\ge1$, all sufficiently
large $n$ and every real $\theta$ there are $J\le e^{\eta n}$
matrices $A^{(j)}$ with entries in $\{-1,0,1\}$, called sign
matrices below, one tuple per summand, and $h_j\in\N$
such that
\[
 \max_x\operatorname{dist}\left(
 \theta S^{\otimes n}(x)-
 \sum_{j=1}^J2^{-h_j}(A^{(j)}T^{\otimes n})(x),\Z\right)
\le e^{-C'n}.
\]
This means an inequality at each $x$, vacuous for an empty
output set. The threshold may depend on $\eta,C'$ and is uniform
in $\theta$.

For a set $P$, a tensor functional assigns a real number $F(T,y)$
to each tensor with indexing $y\in P^V$, for every finite $V$.
It vanishes on zero tensors and constant indexings.
For nonzero $S,T$ on the same vertices and separate rational
linear maps $A_v$ it satisfies
\[
 F((\otimes_v A_v)T,y)\le F(T,y),\qquad
 F(ST,y)=F(S,y)+F(T,y).
\]
It is invariant under renaming vertices, adjoining or suppressing
vertices with singleton index sets and grouping vertices with
common indices. A group takes the tuple of its variables, with
a singleton for an empty group.
For $S,T,S+T\ne0$
the remaining addition axiom is
\[
 F(S+T,y)\le\max(F(S,y),F(T,y))+F(\Delta_2,y),
\]
where $\Delta_m$ tests equality of all the symbols in $[m]$.
A comparison functional also satisfies
$F(S,y)\le F(T,y)$ whenever $S\preceq T$ and both tensors are
nonzero and integral. Until stated otherwise we impose this axiom.
Set $d_F(p,q)=F(\Delta_2,(p,q))/\log2$ using two vertices.
We record a few consequences of these conventions.

\begin{lemma}[Equality tensors and change of index]
Every\label{res:snetmetric} tensor functional $F$ is nonnegative and $d_F$ is a
pseudometric. For $m\ge1$,
\[
 F(\Delta_m,(p,q))=d_F(p,q)\log m .
\]
For $Y_v\ne\varnothing$, changing the index of $v$ from $p$ to $q$
changes the value by at most $d_F(p,q)\log |Y_v|$.
If any $Y_v$ is empty the tensor is zero.
\end{lemma}
\begin{proof}
A nonzero tensor maps to a nonzero scalar by evaluation
at one entry.
A scalar has value zero by tensoring it with itself,
since this preserves it up to a nonzero scalar factor.
Thus the
values are nonnegative.

The symmetry and vanishing on
the diagonal of $d_F$ follow by permuting the indices and grouping,
and contraction of the common vertex in the product of
two equality tensors gives the triangle inequality.
For $m\ge1$ the value of two-vertex equality is
$d_F(p,q)\log m$.

Indeed restrict an equality of $2^b$
symbols to $m^n$ symbols and then to $2^{b-1}$, with
$b=\lceil n\log_2 m\rceil$ for $m>1$, and divide by $n$.
In particular moving a vertex $v$ from $p$ to $q$ changes
the value by at most $d_F(p,q)\log|Y_v|$.

Send the old
symbol through an equality tensor by contraction and
apply the same operation in reverse.
Hence zero-distance
indices are interchangeable in every tensor value.
\end{proof}

For rational $S$ and nonzero integral $T$ we need the implication
\[
 \bigl(F(S,\mathrm{id})\le F(T,\mathrm{id})
 \ \text{for every such functional on }P=V\bigr)
 \quad\Longrightarrow\quad S\preceq T .
\]
Multiplying $S$ by a nonzero rational is reversible by varying
$\theta$. Separate linear maps preserve its functional value
under this rescaling.

\subsection{Separation by tensor functionals}\label{part:60}
We prove the implication stated at the end of Section~\ref{part:59}.
Following the idea of Strassen's asymptotic spectrum of tensors
\cite[Corollary~2.6]{strassen}, we construct a multiplicative functional when
$S\not\preceq T$. Here separation must respect approximation
modulo $\Z$ by sign contractions, uniformly in $\theta$.

If $V$ is empty, approximate the fractional part of
$\theta S^n/T^n$ by a binary fraction of length
$\lceil n(C'+\log|T|)/\log 2\rceil$. Multiplication by the
nonzero integer $T^n$ gives the required comparison with at
most that many terms. Hence assume $V$ finite and nonempty.
Throughout this proof
tensor multiplication means the product at the same vertices.
All finite index sets may be numbered, and indices in a product
may be permuted locally. In particular there is a set of tensors
on which to take pointwise limits.

\smallskip
\noindent\emph{Calculus of comparisons.}
We detail the precision needed in the argument.
For fixed tensors,
the absolute values of the coefficients, the common denominators,
the numbers of entries of their $n$th powers and the sums of absolute values for fixed first index of sign contractions are all bounded by $e^{O(n)}$.

We may
therefore absorb any fixed finite number of such factors in an
increase of the requested precision exponent.
Subexponential
numbers of terms below mean that every positive exponent is
available for every fixed precision exponent.

If $B$ is integral, a separate rational linear image of $B$
is $\preceq B$.
Clear denominators in the maps, absorb the scalar
into $\theta$, and expand each integral matrix power in signed
binary digits.
This uses $O(n)$ sign matrices per vertex.

Let $P(n)$ bound the number of terms so obtained, and bound
every sign contraction of $B^{\otimes n}$ by $e^{Hn}$ in
maximum norm, with $H\ge0$ fixed. Reduce each scalar modulo
one by integrality. Given $C'\ge1$, retain
$h=\lceil(H+C'+2)n/\log2\rceil$ binary places. The error is
at most $P(n)e^{Hn}2^{-h}\le e^{-C'n}$ for large $n$, and
at most $hP(n)$ terms occur.

If the target is integral, the same proof allows a rational
linear image on the left of an existing comparison.
Indeed, after clearing denominators and expanding, apply the
comparison at the resulting scalars with exponent $\eta/2$
and precision $C'+\log D+2$, where $D\ge1$ bounds the number
of entries of the tensor on the left before taking its image.
The sign matrices multiply each error by at most $D^n$, and
their products with the comparison matrices have entries bounded
by $D^n$. Expand the latter products in signed binary digits as
in the composition argument below. The polynomial factor $P(n)$
is independent of the scalar.

To compose $U\preceq W\preceq B$ with $B$ integral, fix
$\eta>0$, $C'\ge1$. Let $D\ge1$ bound the number of entries
of $W$. Use both comparisons with exponents
\[
 \eta/4,\qquad C_1=C'+\log D+\eta+2 .
\]
In each outer term substitute the second comparison at multiplier
$2^{-h}$, before applying the outer sign matrices. The integer
errors remain integral. The total error and number of terms are
bounded respectively by
\[
 (1+e^{\eta n/4}D^n)e^{-C_1 n},\qquad e^{\eta n/2}.
\]
Each composed matrix has integral entries bounded by $D^n$
when $W\ne0$. If $W=0$, testing a nonzero entry of a power of
$U$ at value $1/2$ forces $U=0$.

Expand the integral matrices in signed binary digits. Each resulting
coefficient is a power of two. Nonnegative exponents give integral
terms since $B$ is integral. The others give admissible summands,
with at most $O((1+n)^{|V|})$ per initial pair. This proves
transitivity, uniformly in the multiplier.

If $Z_0$ is integral, tensoring $U\preceq W$ with $Z_0$
preserves the comparison. Use identity matrices on the added
factors and increase the precision exponent by
$\log\max(1,\|Z_0\|_\infty)$, since the error is multiplied
by at most $\|Z_0\|_\infty^n$ and integer errors stay integral.
For rational $Z$ and integral $B$ assume $WZ\preceq B$.
Choose an integer $q>0$ with $qZ$ integral. Then
\[
 U(qZ)\preceq W(qZ)\preceq B,\qquad UZ\preceq B .
\]
Indeed the second comparison in the chain uses the multiplier
$q^n\theta$ for $WZ$. After composition use $q^{-n}\theta$
for $U(qZ)$. This uses the uniformity in $\theta$ twice.

We also use
\begin{equation}\label{eq:tensorsum}
 U\preceq B,\quad U'\preceq B'
 \quad\Longrightarrow\quad U+U'\preceq B\oplus B'
\end{equation}
for nonzero integral targets.
In the expansion of $(U+U')^{\otimes n}$
a pattern of $a$ first choices uses the comparison with
$B^{\otimes a}(B')^{\otimes(n-a)}$.
Here are the uniformity details.
Fix a small $\lambda>0$.

For a block of size at least $\lambda n$
use the comparison at precision exponent enlarged by the factor
$1/\lambda$.
For a smaller block expand in coordinate indicators,
using a nonzero entry of the corresponding target power to produce
each indicator.

This requires $\exp(O(\lambda n))$ scalar terms,
also for a block of size zero.
In this expansion reduce the
scalar of each integral contraction modulo one.
Thus for either
block we may temporarily use coefficients in $[0,1]$.

To see precisely how the errors combine, put $b=n-a$ and choose
$q\in\N_{>0}$ with $qU'$ integral. Write the two approximations as
\[
 \begin{aligned}
 (\theta/q^b)U^{\otimes a}&=Z+\sum_j c_j A_j+E,\\
 q^bc_j(U')^{\otimes b}&=Z_j+\sum_l c_{jl}A'_{jl}+E_j .
 \end{aligned}
\]
Here $A_j,A'_{jl}$ are sign contractions of the two target
powers, $Z,Z_j$ have integral entries, and the second line is
used separately for every $j$. On multiplying the first line
by $(qU')^{\otimes b}$, the terms
$Z(qU')^{\otimes b}$ and $A_jZ_j$ are integral.

The remaining
error has maximum entry in absolute value at most
\[
 \|E\|_\infty\|qU'\|_\infty^b+
       \sum_j\|A_j\|_\infty\|E_j\|_\infty .
\]
The products $A_jA'_{jl}$ require just tensor products of the
local sign matrices, followed by the pattern permutation.
Let $H\ge0$ be fixed so that $\|qU'\|_\infty^b$,
$\|A_j\|_\infty$ and $\|A_jA'_{jl}\|_\infty$ are all at most
$e^{Hn}$, including empty products. With the counts and
$\lambda$ specified below, put
\[
 R=C'+H+\eta+\log 2+3,\qquad C_1=R/\log 2 .
\]
Use precision exponent $R/\lambda$ on each large block, so
each error is at most $e^{-Rn}$. The coordinate expansions
on small blocks are exact modulo integers. Truncating the
$c_{jl}$ after $\lceil C_1n\rceil$ binary places costs at
most $e^{-Rn}$ per coefficient. The total error over all
patterns is therefore bounded by
\[
 2^n e^{(H-R)n}(1+e^{\eta n/4}+e^{\eta n/2})\le e^{-C'n}.
\]
Here and below a zeroth power has norm one.
For each binary place $h$ pad the lists with zero matrices
to a common length across patterns.

For fixed $h$ and list index, concatenate the
local matrices on the pattern blocks.
The target
$(B\oplus B')^{\otimes n}$ vanishes between different blocks,
so this one term sums over all patterns.
Thus the number of binary places is at most $\lceil C_1n\rceil$,
and only the maximum list length at each place enters the count.

More explicitly, let $D\ge2$ bound both input entry counts.
Given $\eta>0$, take $\lambda<1/2$ with
$\lambda\log D<\eta/4$ and use exponent $\eta/4$ for large
blocks. Each block then uses at most $e^{\eta n/4}$ terms.
For $n$ sufficiently large both comparison thresholds are met
whenever the corresponding block has size at least $\lambda n$.
After concatenation the count is at most
$(1+\lceil C_1n\rceil)e^{\eta n/2}\le e^{\eta n}$.
This proves \eqref{eq:tensorsum}.

\smallskip
\noindent\emph{A normalized value.}
For an integral $B\ne0$ set
\[
 \nu_B(U)=\min\{J\ge0: U\preceq\Delta_J B\}.
\]
Here $\Delta_J B$ is the direct sum of $J$ copies, with zero
for $J=0$. The minimum is finite by expanding $U$ in coordinate
indicators, each a rational image of $B$. It vanishes only for
zero, since one may test a nonzero entry with a scalar making it
$1/2$. For nonzero summands with minima $J,J'$,
\eqref{eq:tensorsum} gives a comparison with
$\Delta_J B\oplus\Delta_{J'} B=\Delta_{J+J'} B$
up to renumbering. Thus $\nu_B$ is subadditive, including zero
summands. It decreases under separate linear maps by the integral
target rule. For $U\preceq W$, put $J=\nu_B(WZ)$.
If $J>0$, the tensoring rule with target $\Delta_J B$ gives
$\nu_B(UZ)\le J$. If $J=0$, either $Z=0$ or $W=0$, and
$W=0$ forces $U=0$. The same inequality follows.

\begin{lemma}[A separating subadditive function]
Let\label{res:netvalue} $V$ be finite and nonempty, $S$ rational and $T$ integral
and nonzero on $V$. If $S\not\preceq T$, there are $\eta>0$
and a nonnegative subadditive function $f$ on tensors on $V$,
monotone under separate linear maps, with $f(0)=0$, $f(1)=1$ and
\[
 e^\eta f(TW)\le f(SW),\qquad f(UW)\le f(U'W)\quad(U\preceq U')
\]
for every $W$.
\end{lemma}
\begin{proof}
We first show that for some $\eta>0$,
\[
 \nu_{T^{\otimes m}}(S^{\otimes m})>e^{\eta m}
 \qquad(m\ge1).
\]
Since $S\ne0$, every minimum here is positive.
If no such $\eta$ exists, fix $\epsilon>0$, $C'\ge1$,
and choose $m\ge1,J$ with
$1\le J\le e^{\epsilon m/3}$ and
$S^{\otimes m}\preceq\Delta_J T^{\otimes m}$.
Write $n=ml+r$, $0\le r<m$, and fix an entry $t_r\ne0$ of
$T^{\otimes r}$. For each coordinate $x$ of $S^{\otimes r}$ use
the comparison at power $l$ with multiplier
$\theta S^{\otimes r}(x)/t_r$, exponent $\epsilon/3$ and
precision exponent $2mC'$. Split the diagonal into $J^l$ choices
and tensor with the coordinate maps producing $t_r\one_x$.
The integer errors remain integral and the outputs for distinct
$x$ are disjoint. If $S$ has $D$ entries, then for large $l$
\[
 D^r J^l e^{\epsilon l/3}\le e^{\epsilon n},\qquad
 |t_r|e^{-2mC'l}\le e^{-C'n}.
\]
Indeed $D^r\le D^m$ and $\max_{0\le r<m}|t_r|$ are fixed,
while $n\ge ml$ and $2ml-n=ml-r\to\infty$.
The comparison threshold for $l$ is independent of $x,r,\theta$.
This proves $S\preceq T$, a contradiction.

For $m\ge0$ let
\[
 p_m(W)=e^{-\eta m}\nu_{T^{\otimes m}}(S^{\otimes m}W).
\]
If $S^{\otimes m}SW\preceq\Delta_J T^{\otimes m}$,
tensor with the integral tensor $T$ and permute the factors.
This gives
\[
 S^{\otimes(m+1)}TW\preceq\Delta_J T^{\otimes(m+1)},
 \qquad e^\eta p_{m+1}(TW)\le p_m(SW).
\]
Here $p_0(1)=1$ by the identity map and nonvanishing.
Put $Z_n=\sum_{m=0}^n p_m(1)\ge n+1$ and
$f_n=Z_n^{-1}\sum_{m=0}^n p_m$. Summing for $0\le m<n$
and discarding the nonpositive term $-p_n(SW)/Z_n$ gives
\[
 e^\eta f_n(TW)\le f_n(SW)+e^\eta p_0(TW)/Z_n .
\]
Each coordinate summand of $S^{\otimes m}W$ in the expansion
of $W$ is a separate linear image of $S^{\otimes m}$.
Thus, writing $D_W$ for the number of entries of $W$,
\[
 p_m(W)\le D_W p_m(1),\qquad 0\le f_n(W)\le D_W .
\]
Each $p_m$ also satisfies $p_m(UW)\le p_m(U'W)$ if
$U\preceq U'$, by the multiplier inequality for $\nu$ with
$Z=S^{\otimes m}W$. These inequalities, subadditivity and
monotonicity under separate linear maps pass to $f_n$ by
positive linear combination. By product compactness take $f$
in the intersection of the closures of all tails of $(f_n)$.
The inequalities are closed in the product topology and
$Z_n\ge n+1$ makes $e^\eta p_0(TW)/Z_n$ tend to zero for each
fixed $W$. Thus
\[
 f(0)=0,\quad f(1)=1,\quad e^\eta f(TW)\le f(SW),\quad
 f(UW)\le f(U'W)\quad(U\preceq U').
\]
\end{proof}

\smallskip
\noindent\emph{Multiplicativity.}
\begin{proposition}[Separation by a comparison functional]
For\label{res:netseparation} $V,S,T$ as in Lemma~\ref{res:netvalue}, assume
$S\not\preceq T$. Then there is
a comparison functional on $P=V$ with
$F(S,\mathrm{id})>F(T,\mathrm{id})$.
\end{proposition}
\begin{proof}
Fix $\eta$ as in Lemma~\ref{res:netvalue} and let $K$ consist of
all functions satisfying its conclusions. If $W$ has $D_W$ entries,
each term of its coordinate expansion is a separate linear image
of $1$. Conversely, for $W\ne0$, select a nonzero entry and
multiply by its reciprocal at one vertex. Thus
\[
 \mathbf 1_{\{W\ne0\}}\le f(W)\le D_W\qquad(f\in K).
\]
The defining conditions are closed linear equalities and inequalities.
Hence $K$ is nonempty, convex and compact in $\prod_W[0,D_W]$
by Tychonoff's product theorem \cite[Tag~08ZU]{stacks}.

For $A\ne0$ put
\[
 (\mathcal T_A f)(W)=\frac{f(AW)}{f(A)}.
\]
This map is continuous in each output coordinate since $f(A)\ge1$.
Tensoring by $A$ distributes over sums and carries each local
map $L_v$ to $\mathrm{id}\otimes L_v$. Local permutations preserve
$f$ in both directions. Thus the two comparison inequalities for
$\mathcal T_A f$ follow from those for $f$ with $AW$ in place of
$W$, after division by $f(A)$. Since $(\mathcal T_A f)(1)=1$,
we have $\mathcal T_A K\subseteq K$.
The ambient product of real lines is Hausdorff and locally convex.
The Schauder--Tychonoff fixed point theorem
\cite{tychonoff} in the form of \cite[Theorem~3.2, p.~40]{bonsall}
therefore gives a fixed point.

Choose a fixed point $f_A$ and put $c_A=f_A(A)$. The set
\[
 K(A,c_A)=\{f\in K:f(AW)=c_A f(W)\text{ for all }W\}
\]
is nonempty, compact and convex. Taking $W=1$ gives $f(A)=c_A$,
so $K(A,c_A)\subseteq\operatorname{Fix}(\mathcal T_A)$.
For $B\ne0$ and $f\in K(A,c_A)$,
\[
 (\mathcal T_B f)(AW)=\frac{f(ABW)}{f(B)}
                     =c_A(\mathcal T_B f)(W).
\]
Thus every $\mathcal T_B$ preserves this subset.

Explicitly, given $A_1,\ldots,A_r\ne0$, start with $K_0=K$.
Choose $f_j\in K_{j-1}$ fixed by $\mathcal T_{A_j}$ and set
\[
 c_j=f_j(A_j),\qquad K_j=K_{j-1}\cap K(A_j,c_j).
\]
Each $K_j$ contains $f_j$, is compact and convex, and remains
invariant under every $\mathcal T_B$. This proves by induction
that $K_r$ is contained in the intersection of the $r$ fixed
point sets and is nonempty. The constants may depend on the
list. Apply compactness to the closed sets
$\operatorname{Fix}(\mathcal T_A)$ themselves. A point $\phi$ in
their intersection satisfies
\[
 \phi(AB)=\phi(A)\phi(B),\qquad
 \phi(S)\ge e^\eta\phi(T)>\phi(T),
\]
where the equality for $A=0$ uses $\phi(0)=0$ and strictness uses
$\phi(T)\ge1$. The same selection applies to any nonempty compact
convex family with these positivity and invariance properties.

Define $F(U,y)$ to be the logarithm of $\phi$ after grouping the
vertices by $y$ into the fixed set $P$, with value zero for
the zero tensor.
Regrouping, including the insertion of one-element
index sets, changes the result only by local bijections.

Grouping
is compatible with the comparison because local sign matrices at
merged vertices can be tensored, using the $1\times1$ identity
for empty groups.
Constant indices give a one-vertex tensor
up to trivial factors, hence value zero.

For the addition axiom let $I$ be the image of the indexing $y$.
The case $I=\varnothing$ is immediate. Write $\Delta_m^I$ for
equality on $I$ with singleton index sets on $P\setminus I$.
Grouping $\Delta_m$ by $y$ gives the same value as $\Delta_m^I$,
since repeated copies of a symbol within each group can be inserted
and deleted by local linear maps.

On the grouped tensors expand $(U+W)^{\otimes n}$ by the number $j$
of $U$ factors. The sum of the $\binom nj$ terms is a linear
image of $\Delta_{\binom nj}^I U^{\otimes j}W^{\otimes(n-j)}$,
using a separate permutation on each diagonal block and summing.
Since $\binom nj\le 2^n$, restriction of $(\Delta_2^I)^{\otimes n}$
and subadditivity give
\[
 \phi(U+W)^n\le(n+1)\phi(\Delta_2^I)^n
                  \max(\phi(U),\phi(W))^n .
\]

For $U,W,U+W\ne0$, taking logarithms and dividing by $n$
gives the addition axiom as $n\to\infty$. Finally
$F(S,\mathrm{id})-F(T,\mathrm{id})\ge\eta>0$.
\end{proof}

\subsection{A strict four-point inequality}\label{part:61}
We apply the separation theorem of Section~\ref{part:60} to
the three pairings of four vertices. The obstruction to
\eqref{cross} forces one of the three distance sums to be
strictly larger than the other two.

\begin{proposition}[A strict four-point inequality]
There\label{strictfour} exists a functional $F$ on $\{0,1,2,3\}$ whose distances
$d_{ij}=d_F(i,j)$ satisfy
\[
 d_{02}+d_{13}>\max(d_{01}+d_{23},d_{03}+d_{12}).
\]
\end{proposition}
\begin{proof}
Suppose otherwise. On an index set of size $2^L$ let $D_{ab,cd}$
impose equality on the two indicated pairs. For every functional,
\[
 F(D_{ab,cd},\mathrm{id})=L\log2\,(d_{ab}+d_{cd}).
\]
Indeed decompose each symbol into $L$ binary digits and take the two
independent pair tensors, discarding redundant coordinates by linear
maps in both directions. Set $T=D_{01,23}\oplus D_{03,12}$,
with a common summand at all four vertices. Each summand is a
restriction of $T$. Thus for every $F$,
\[
 F(D_{02,13},\mathrm{id})
 \le\max\{F(D_{01,23},\mathrm{id}),F(D_{03,12},\mathrm{id})\}
 \le F(T,\mathrm{id}).
\]
Proposition~\ref{res:netseparation} yields $D_{02,13}\preceq T$.

Fix $\eta=\delta\log2$ and take $L\ge1$ with
$\log2\le L\eta/3$.
Write $N=L l+r$, $0\le r<L$.
For $l$ large
use the comparison at exponent $\eta/3$ and precision exponent
$2L(2C+1)$ with $\theta=2^{-CN}$.
The $2^l$ summands of $T^{\otimes l}$ correspond to subsets
$I\subseteq[l]$ of positions of the first type. On the four
edges the numbers of binary digits are
\[
 n_{01}=n_{23}=L|I|,\qquad n_{03}=n_{12}=L(l-|I|).
\]
Grouping these digits gives \eqref{ringtensor} at depth $Ll$
with $p=L|I|$.

On the remaining $r$ binary digits expand the two equalities as $4^r$
products of four indicators. Incorporate the indicators in the
tables. At depth $N$ retain $p=L|I|$, append $r$ digits on
each of the other two edges and constrain all appended digits
to be zero. This gives exactly the original contraction. For fixed $x$
at most one choice of the remaining binary digits contributes, so the
pointwise error does not increase. For $N$ sufficiently large,
\[
 J\le e^{\eta l/3}2^l4^r\le e^{\eta N},\qquad
 e^{-2L(2C+1)l}\le e^{-(2C+1)N}\le2^{-2CN}.
\]
Thus \eqref{cross} holds for all sufficiently large $N$,
contrary to the obstruction of Section~\ref{sec:obstruction}.
\end{proof}

\subsection{Interpolating indices}\label{part:62}
To pass from the four points of Section~\ref{part:61} to
segments, we need a bound for squared distance at a division
point and a simultaneous extension of the functional to new
indices. We state both assertions here.
\begin{enumerate}
\item If $d(x,m)=r d(x,y)$, $d(m,y)=(1-r)d(x,y)$,
$0\le r\le1$, then
\begin{equation}\label{tensorCAT}
 d(z,m)^2\le(1-r)d(z,x)^2+r d(z,y)^2-r(1-r)d(x,y)^2 .
\end{equation}
\item Given indices $P$, new symbols $Z$, a finite probability
law $(w_i)$ and maps $\sigma_i:Z\to P$, a functional $F$ on $P$
extends to a comparison functional $G$ on $P\sqcup Z$ with
\[
 G(T,y)\le\sum_i w_i F(T,(\mathrm{id}\sqcup\sigma_i)y),
\]
where the map on the right has target $P$. In particular the
new distances are bounded by the averages of the old distances.
\end{enumerate}
The second result is a simultaneous inequality on all tensors.
The weighted average itself need not satisfy the addition axiom
since the larger of the two terms can depend on $i$.

\subsection{Proof of the simultaneous extension bound}\label{sec:extension}\label{part:63}
For the second assertion of Section~\ref{part:62} we must
preserve the old tensor values while bounding the new ones
by the prescribed weighted averages. First take $P,Z$
finite and $P\ne\varnothing$. Use one vertex per symbol, adjoining
one-element index sets when necessary. Write $\iota B$ for an old
tensor on $P$ viewed this way on $P\sqcup Z$, and write $\pi_i T$
for grouping according to $\mathrm{id}\sqcup\sigma_i$.

Suppress
identity indexings. Put
\[
 g=F(\Delta_2)/\log 2,\quad G_0=1+g,\quad
 m(T)=\sum_i w_i F(\pi_i T),
\]
\[
 u(T)=\exp(m(T)/G_0),\quad \phi(B)=\exp(F(B)/G_0)
\]
for nonzero tensors, setting $u(0)=\phi(0)=0$. Both exponential
functions are multiplicative, $u(\iota B)=\phi(B)$, and
$u$ decreases under separate linear maps. Indeed grouping changes
these maps to tensor products of maps. The diagonal value on the
old vertices is $F(\Delta_a)=g\log a$ for $a\ge1$, by bounding
$a^n$ between consecutive powers of two and taking $n$th roots
in the exponential scale.

\begin{lemma}[Comparison after adjoining vertices]
Let\label{lem:extendcost} $B\ne0$ be a rational tensor on the old vertices and let
$S_1,\ldots,S_k$ be nonzero integral tensors on the enlarged set
with matching index sets. Then
\[
 \iota B\preceq\sum_{j=1}^k S_j
 \quad\Longrightarrow\quad
 \phi(B)\le\sum_{j=1}^k u(S_j).
\]
\end{lemma}
\begin{proof}
The comparison forces $\sum_jS_j\ne0$, since a scalar can
send a nonzero entry of $(\iota B)^{\otimes n}$ to $1/2$.
Thus $k\ge1$. Let $L\ge1$, $m_j=m(S_j)$, $u_j=u(S_j)$
and $\Lambda=\sum_j u_j$.
Group words in $(\sum_j S_j)^{\otimes nL}$ by their multiplicities
$a_j$ and put
\[
 b_j=\lfloor a_j/n\rfloor,\qquad
 \sum_j b_j\le n^{-1}\sum_j a_j=L,\qquad
 \#\{b\}\le(L+1)^k.
\]
Use the fixed set $\mathcal B_L=\{b\in\N^k:\sum_j b_j\le L\}$
for every $n$, counting an empty class with multiplicity zero.
For each $b\in\mathcal B_L$ put
\[
 N_b=\left\lfloor 2\Lambda^L\prod_j u_j^{-b_j}\right\rfloor ,
 \qquad U_b=\bigotimes_j S_j^{\otimes(b_j+1)} .
\]
If $M_b$ denotes the number of words in this class, then $u_j\ge1$ gives
\[
 M_b\prod_j u_j^{nb_j}\le
 \sum_{\text{words in class }b}\prod_j u_j^{a_j}
 \le\Lambda^{nL},\qquad M_b\le N_b^n,
\]
since $\lfloor2x\rfloor\ge x$ for $x\ge1$. For each $b$ choose
$i(b)$ minimizing $F(\pi_iU_b)$. Then
\[
 F(\pi_{i(b)}U_b)\le\sum_i w_iF(\pi_iU_b)
                  =\sum_j(b_j+1)m_j .
\]

We claim, in the comparison on the old vertices, that
\begin{equation}\label{eq:extendgroup}
 B^{\otimes L}\preceq
 D_L:=\bigoplus_b\Delta_{N_b}\,\pi_{i(b)}U_b .
\end{equation}
Here are the details of the change of vertices.
Start with a comparison at exponent $nL$ for $\iota B$.
Restrict
its output to the old coordinates, fixing all dummy indices.
For one sign contraction of the expanded target, consider just
the words assigned to $b$.

The matrix at each new vertex now has
one covector.
Tensor that covector into the matrix of the old vertex to
which $\sigma_{i(b)}$ sends it.
This implements precisely the
same contraction after grouping.

Index the words in this class injectively by the $N_b^n$ values
of the common diagonal index in the $n$th power of its summand
in $D_L$. For each such index permute factors into word order,
retaining $a_j$ copies of $S_j$. The remaining $n(b_j+1)-a_j$
copies are evaluated at a fixed nonzero integral entry $t_j$.

To correct for these entries use the common denominator
\[
 q_b=\prod_j |t_j|^{n(b_j+1)} .
\]
The numerator multiplying the contraction for a word is then
$q_b/\prod_j t_j^{n(b_j+1)-a_j}$, an integer of size $e^{O_L(n)}$.
Insert it at one old vertex. Unused indices have zero matrices.
Thus the sum for $b$ is one contraction of $D_L^{\otimes n}$
with integral matrices of exponential size divided by $q_b$.
We have restricted to the summand $b$ in all $n$ copies.

Fix $L$ first. For a requested exponent $\eta>0$ and precision
$C\ge1$, take the original exponents $\eta/(2L)$ and $C+2$.
After binary expansion of the integral matrices, each scalar
includes the factor $2^{-h}/q_b$ from the original term and
the correction. Since $D_L$ is integral we can reduce the scalar
modulo one. Before truncation there are at most
$P_L(n)e^{\eta n/2}$ terms for a fixed polynomial $P_L$, including
the sum over $b$. Bound each sign contraction by $e^{A_Ln}$.
Keeping $H=\lceil(C+A_L+\eta+2)n/\log 2\rceil$ binary places
gives, for large $n$,
\[
 \begin{aligned}
 H P_L(n)e^{\eta n/2}&\le e^{\eta n},\\
 e^{-(C+2)nL}+P_L(n)e^{(\eta/2+A_L)n}2^{-H}&\le e^{-Cn}.
 \end{aligned}
\]
All bounds are uniform in the original scalar. This proves
\eqref{eq:extendgroup}.

Since $m_j=G_0\log u_j$ and $G_0-g=1$, each summand of
$D_L$ has value at most
\begin{align*}
 g\log N_b+\sum_j(b_j+1)m_j
 &\le g\log2+gL\log\Lambda+\sum_j b_j\log u_j+\sum_jm_j\\
 &\le G_0L\log\Lambda+g\log2+\sum_jm_j ,
\end{align*}
using $u_j\le\Lambda$ and $\sum_j b_j\le L$.
All $N_b\ge1$ since $\prod_j u_j^{b_j}\le\Lambda^L$.
Extend each summand by zero to the full index sets, a separate
linear map at every vertex. Sums over nonempty subcollections
are nonzero by disjointness. Pairing summands at each stage and
carrying any unpaired summand forward, the addition axiom adds
at most $\lceil k\log_2(L+1)\rceil F(\Delta_2)$ to the largest value.

If $B$ has denominators, multiply by a
nonzero integer clearing them in \eqref{eq:extendgroup}.
The comparison persists by the arbitrary scalar on the left,
and this multiplication preserves the value by reversibility.
Thus $LF(B)\le G_0 L\log\Lambda+O(\log(L+1))$.
Let $L\to\infty$.
\end{proof}

\subsubsection*{Preserving the old values}
We extend the functional of Section~\ref{part:60} without changing its restriction to the original tensors.

For a rational tensor $U$ on the enlarged set put
\[
 f(U)=\inf\left\{
 \frac{\sum_j u(S_j)}{\phi(B)}:
  B\ne0,\ B,S_j\text{ integral},\quad
  (\iota B)U\preceq\sum_j S_j\right\}.
\]
The zero target is allowed for zero.

\begin{lemma}[Bounds for the infimum]
We\label{res:snetinf} have $f(1)=1$, $0\le f(U)\le u(U)$ and
\begin{align*}
 f(WU)&\le u(W) f(U),&
 f((\iota A)U)&=\phi(A) f(U),\\
 f(SU)&\le f(TU)\quad(S\preceq T),&
 f(U+U')&\le f(U)+f(U').
\end{align*}

\end{lemma}
\begin{proof}
Taking $B=1$ and clearing denominators gives $0\le f(U)\le u(U)$.
Lemma~\ref{lem:extendcost} gives the reverse bound at $1$ after
omitting zero summands. We may assume the operands are nonzero,
since $f(0)=0$ and $S\preceq0$ forces $S=0$. For a presentation of $U$ write
$R=\sum_j S_j$ and $q=\sum_j u(S_j)/\phi(B)$. Necessarily $R\ne0$,
as $(\iota B)U\ne0$. Choose $d\ge1$ with $dW$ integral. Then
\[
 (\iota B)WU\preceq\sum_j(dW)S_j,\qquad
 \frac{\sum_j u((dW)S_j)}{\phi(B)}=u(W)q .
\]
Indeed tensor by $dW$ and absorb $d$ on the left into the scalar
parameter. Reversible rational scaling gives $u(dW)=u(W)$.
Taking infima proves the first inequality, hence also the upper
bound for $W=\iota A$.

Conversely, if $(\iota B)(\iota A)U\preceq R$ and $dA$ is integral,
then $(\iota(B(dA)))U\preceq R$. Since
$\phi(B(dA))=\phi(B)\phi(A)$, this gives $f(U)\le q/\phi(A)$
for every such presentation of $(\iota A)U$. For the third
inequality use the composition rule preceding \eqref{eq:tensorsum}
with rational factor $(\iota B)U$ and integral target $R$:
\[
 S\preceq T,\qquad T(\iota B)U\preceq R
 \quad\Longrightarrow\quad S(\iota B)U\preceq R .
\]

For presentations of $U,U'$ with data $(B,R),(B',R')$,
tensor by $\iota B',\iota B$, respectively. Both targets are
nonzero and integral, so \eqref{eq:tensorsum} gives
\[
 (\iota(BB'))(U+U')\preceq ((\iota B')R)\oplus((\iota B)R').
\]
Extend each summand by zero into its block. These local inclusions
do not increase $u$, whence
\[
 f(U+U')\le
 \frac{\phi(B')\sum_j u(S_j)+\phi(B)\sum_k u(S'_k)}
      {\phi(B)\phi(B')}=q+q'.
\]
Take the two infima independently.
\end{proof}

The infimum is also monotone under separate rational linear
maps. Indeed, if $(\iota B)U\preceq\sum_j S_j$, compose on
the left with the identity on $\iota B$ and the given maps
on $U$, using the integral target $\sum_j S_j$.
Let $K'$ consist of the functions $h$ satisfying this monotonicity
and Lemma~\ref{res:snetinf}. It contains $f$ and is a closed convex
subset of $\prod_U[0,u(U)]$. As in Proposition~\ref{res:netseparation},
$h(A)\ge1$ for $A\ne0$. For $k=\mathcal T_A h$ we have
\[
 k(WU)=\frac{h(WAU)}{h(A)}\le u(W)k(U),\qquad
 k((\iota B)U)=\frac{h((\iota B)AU)}{h(A)}=\phi(B)k(U).
\]
In particular $k(W)\le u(W)$ since $k(1)=1$. The other inequalities
are preserved as in the separation proof, so $\mathcal T_A K'\subseteq K'$.
Compactness and the preceding fixed point argument give a common
fixed point $\psi$.
The same binomial argument used there makes $G_0\log\psi$
on grouped nonzero tensors a comparison functional.

On old tensors
it is exactly $F$ by the second formula, and on all tensors it is
bounded above by $m$ by the first formula.
This proves the desired
extension, including the cases in which an old value vanishes.

For arbitrary symbol sets take finite subsets of $P\sqcup Z$,
adjoining to the old part all images of the new symbols under
the finitely many $\sigma_i$ and one fixed old symbol.
Apply
the finite result and send unused symbols to the fixed one.

Take a limit along an ultrafilter containing every tail of this
directed set.
Each tensor eventually has fixed upper bound $m(T)$
and every required relation involves only finitely many symbols.
This gives all relations simultaneously.
If $P$ is empty the existence of the maps forces $Z$ empty.

\paragraph{Extension using only linear maps.}
We shall also use the extension assertion when we omit the
axiom concerning $\preceq$ and retain the other tensor axioms.
We call these functionals algebraic. In this case work over
$\Q$ throughout and use the same $m,u,\phi,G_0$ as above.
For any decomposition on the enlarged list
\[
 \iota B=\sum_{j=1}^k S_j,\qquad B\ne0,
\]
we claim $\phi(B)\le\sum_j u(S_j)$. Omit zero summands.
In the $n$th power group terms by their multiplicities
$a=(a_1,\ldots,a_k)$ and write $M_a=\binom n{a_1,\ldots,a_k}$.
The new vertices have singleton index sets in the output, so
each group is a tensor on the old vertices.

To bound this group
we may choose a different grouping map $\pi_i$ for each $a$.
Choose one with
\[
 \sum_j a_j F(\pi_i S_j)\le\sum_j a_j m(S_j).
\]
Indeed the right side is the average of the left sides. After
this grouping, a common permutation index of size $M_a$ suffices
to form the sum by local maps on the old vertices. The value is
therefore at most
\[
 g\log M_a+\sum_j a_j m(S_j)
 \le G_0\log\left(M_a\prod_j u(S_j)^{a_j}\right)
 \le nG_0\log\sum_j u(S_j).
\]
There are at most $(n+1)^k$ groups. Binary addition, division
by $n$ and passage to the limit prove the claim.

Now set
\[
 f(U)=\inf_{B\ne0,\,(\iota B)U=\sum_j S_j}
               \frac{\sum_j u(S_j)}{\phi(B)}.
\]
The claim gives $f(1)=1$.
Linear maps act on the summands
separately and cannot increase their values.
Tensoring with $W$
gives $f(WU)\le u(W)f(U)$, with equality for an old tensor
by moving it into $B$ for the reverse bound.

For addition,
multiply the two decompositions by one another's old multiplier
and concatenate their lists.
This proves subadditivity.
The compact convex selection just proved, with the comparison
constraints omitted, now gives an algebraic extension.

The
finite-subset argument is unchanged.
In particular all subsequent
geometric arguments through \eqref{tensorconvex} apply to
algebraic functionals, since they use only this extension,
linear maps, products and addition.

\subsection{Equality tensors and uniqueness of division points}\label{sec:six}\label{part:64}
We prove uniqueness of the division points used in
Section~\ref{part:67} by comparing the two sums in a
multiset expansion of an equality tensor. The next calculation in Section~\ref{sec:eight}
will yield the parallelogram identity after rescaling.

In both calculations we divide tensor values by $\log 2$
and use logarithms to base two. By Lemma~\ref{res:snetmetric},
equality on $N$ symbols at $a,c$ then has value $d(a,c)\log_2 N$.

For brevity write $ac=d(a,c)$ in distance formulas.
\begin{lemma}[Rank bound for four indices]
If\label{res:snettree} a nonzero four-index tensor
$T(x,y,z,w)$, on $a,b,c,e$, has matrix rank at most $R$ across
$(x,y)\mid(z,w)$, its value is at most
\begin{equation}\label{eq:treecost}
 (\log_2 |X|)\,ap+(\log_2|Y|)\,bp+
 (\log_2 R)\,pp'+(\log_2|Z|)\,cp'+(\log_2|W|)\,ep'
\end{equation}
for any auxiliary indices $p,p'$ and $R\ge1$.
For a nonzero sum of $h$ nonzero tensors on fixed vertices
with fixed indices, the value is at most the largest summand
value plus $O(\log(2h))$.
\end{lemma}
\begin{proof}
Put $r=\operatorname{rank}_{xy\mid zw}(T)\le R$. Write
$T=\sum_{i=1}^r A_i(x,y) B_i(z,w)$, take equality tensors
of sizes $|X|,|Y|,r,|Z|,|W|$ and contract at $p,p'$ with the two arrays.
Since $pp'\ge0$, replacing $\log_2 r$ by $\log_2 R$ gives the bound.
The contractions are separate linear maps after grouping.

One can take $p=b$
or repeat any of the indices.
For a sum of $h$ tensors on fixed
vertices the excess over the largest value is $O(\log(2h))$ by
balanced addition.
These bounds apply also to zero terms by
omitting them.
\end{proof}

\begin{lemma}[Comparison of equal steps on two geodesics]\label{lem:twopaths}
Suppose
\[
 ab+bb'+b'c=ae+ee'+e'c=ac,\qquad bb'=ee'=s .
\]
Then $2be\le b'e+be'$.
\end{lemma}
\begin{proof}
For integers $0\le v\le m$ set
\[
 |Y|=2^m,\qquad k=2^{m-v},\qquad X=\operatorname{Sym}^kY,\qquad
 \ell=\log_2|X|.
\]
Write $z_y$ for the multiplicity of $y$ in the multiset $z$.
For $x,z\in X$ and $y,w\in Y$,
\begin{align*}
 \one_{x=z}\one_{y=w}
 &=\sum_{t\in\operatorname{Sym}^{k+1}Y}
       \one_{x+y=t} t_y\one_{z+w=t}\\
 &\quad-\sum_{t\in\operatorname{Sym}^{k-1}Y}
       \one_{x=w+t}\one_{z=y+t} z_y .
\end{align*}
For $y\ne w$ the two contributions coincide, and for $y=w$
the nonzero difference is $(x_y+1)-x_y$. The two ranks in their
respective groupings have logarithms bounded by $\ell+v+1$ and
$\ell-v$, since
\[
 \frac{|\operatorname{Sym}^{k+1}Y|}{|X|}
 =\frac{2^m+k}{k+1}\le 2^{v+1},\qquad
 \frac{|X|}{|\operatorname{Sym}^{k-1}Y|}
 =\frac{2^m+k-1}{k}\ge 2^v .
\]
Place $(x,y,z,w)$ at $(a,b,c,e)$. The left side has value
$\ell\,ac+m\,be$. For the two sums in order, apply
Lemma~\ref{res:snettree} to $(x,y)\mid(z,w)$ with centers $b,b'$
and to $(x,w)\mid(z,y)$ with centers $e,e'$.
Subtract $\ell\,ac$ using the two path equalities. The result is
\[
 m\,be\le O(1)+\max\{m\,b'e+(v+1)s,\ m\,be'-vs\}.
\]
If $s=0$ the conclusion is immediate. Otherwise interchange
the paths to arrange $0\le be'-b'e\le2s$, by the triangle
inequality. Taking $v=\lfloor m(be'-b'e)/(2s)\rfloor$ gives
\[
 0\le v\le m,\qquad m\,be\le \tfrac m2(b'e+be')+s+O(1).
\]
Divide by $m$ and let $m\to\infty$.
\end{proof}

By the extension proof, in an enlarged space we can choose
division points on a segment with distances
$|r-r'|d(x,y)$.
Indeed, for $i$ uniform on $0,\ldots,n-1$
send a new symbol of parameter $r$ to $y$ for $i<\lceil nr\rceil$
and to $x$ otherwise.

For $D=d(x,y)$ the extension bounds are
\[
 d(x,m_r)\le D\lceil nr\rceil/n,\qquad
 d(m_r,y)\le D(1-\lceil nr\rceil/n),\qquad
 d(m_r,m_{r'})\le D|\lceil nr\rceil-\lceil nr'\rceil|/n .
\]
The triangle inequality makes the first two inequalities equalities
and the reverse triangle inequality gives equality in the third.
Each new symbol maps to one of its two endpoints. For a fixed
indexed tensor the resulting old indexings therefore form a finite
set. The extension bound and nonnegativity give
a common compact interval for its values. Passing to a pointwise
cluster point in the product of these intervals gives all parameters
simultaneously.

\begin{lemma}[Uniqueness of division points]
Two\label{res:snetdivide} points dividing the same pair in the same ratio have
distance zero. In an extension containing segments for all pairs,
the distance between two constant speed segments is convex
in their common parameter.
\end{lemma}
\begin{proof}
Suppose $c_1,c_2$ divide $[x,y]$ at the same ratio.
Subdivide
each path from $c_i$ to $y$ into $M$ steps of length
$s=d(c_i,y)/M$ in such an extension.
At a pair of current points
advance one of them by a fair coin, stopping when one reaches $y$.

Both paths, preceded by the segment from $x$ to $c_i$, have length
$d(x,y)$.
Lemma~\ref{lem:twopaths} shows that the expected distance
cannot decrease at a step.
At stopping time $\tau\le 2M$ the
distance is $s|S_\tau|$ where $S$ is the difference of the two
step counts.
Since $S_j^2-j$ is a martingale,
\[
 d(c_1,c_2)^2\le s^2\mathbb E S_\tau^2=s^2\mathbb E\tau
 \le 2d(c_1,y)^2/M .
\]
This proves uniqueness up to zero distance.
For two segments from $x_i$ to $y_i$ ($i=1,2$), extend once
more with new points $z_i$ sent simultaneously to $x_i$ or
simultaneously to $y_i$ with probabilities $1-r,r$. Then
\[
 d(x_i,z_i)\le r\,d(x_i,y_i),\quad
 d(z_i,y_i)\le(1-r)d(x_i,y_i),\quad
 d(z_1,z_2)\le(1-r)d(x_1,x_2)+r\,d(y_1,y_2).
\]
The first two bounds are equalities. By uniqueness the third
therefore holds for the original division points. Applying it to
subsegments proves convexity. Iteration supplies segments for
every pair, as detailed below.
\end{proof}

These arguments also apply to limits of
rescaled distances.
Indeed on sequences at bounded rescaled distance
from a fixed sequence of origins we take the same limit of rescaled
tensor values.
Each value is bounded by moving the finitely many
indices to the origin, with additional term $\sum_v d(y_v,o)\log |Y_v|$ in
natural units, using one equality tensor per moved index.

\subsection{An identity with two rank bounds}\label{sec:eight}\label{part:65}
We estimate one tensor across two different cuts.
The common constant in the two rank estimates determines
the coefficients of the squares in \eqref{eq:eight}, used
in Section~\ref{sec:catproof}.

With the distance convention of Section~\ref{sec:six}, define
\[
 A=ap+cp'+aq+cq',\qquad B=bp+ep'+eq+bq'.
\]
For all eight indices and $x,y\ge0$ we claim
\begin{equation}\label{eq:eight}
 2(x\,ac+y\,eb)\le xA+yB+x^2+y^2+
             \tfrac12\big((pp')^2+(qq')^2\big).
\end{equation}
We obtain the same constant in both estimates by counting
partitions with prescribed weight and length.

\subsubsection*{Odd parts}
We count partitions into odd parts for the rank estimates of Section~\ref{part:65}.

For finite sequences of nonnegative integers put
$|I|=\sum I_a$, $\omega(I)=\sum_{a\ge0}(2a+1)I_a$. Let
$\mathcal A(n,m,l)$ consist of $I$ supported on $0\le a<n$
with $\omega(I)=m$, $|I|=l$. Define
\[
 \kappa=\sup_{n,m,l\,:\,m>0,\ \mathcal A\ne\varnothing}
 \frac{\log_2|\mathcal A(n,m,l)|}{\sqrt m}.
\]
\begin{lemma}[Interlacing partitions into odd parts]
We\label{res:snetodd} have $0<\kappa<\infty$. For every $0<\kappa'<\kappa$
there is a fixed triple $(n,m,l)$ such that
\[
 |\mathcal A(nk,k^2m,kl)|\ge 2^{\kappa' k\sqrt m}
 \qquad(k\in\Z_{\ge1}).
\]
The number of pairs with total weight at most $j$ satisfies
\eqref{eq:oddcount}.
\end{lemma}
\begin{proof}
The identity $1+5=3+3$ gives $\kappa>0$. Bounding the
odd-part generating function by that for all partitions gives,
for $u>0$,
\[
 \ln|\mathcal A(n,m,l)|
 \le um+\sum_{k\ge1}\frac1{k(e^{ku}-1)}
 \le um+\frac1u\sum_{k\ge1}\frac1{k^2}.
\]
Taking $u=m^{-1/2}$ proves finiteness. Fix $0<\kappa'<\kappa$
and a triple with ratio at least $\kappa'$.

Then for every positive integer $k$,
\[
 |\mathcal A(nk,k^2m,kl)|\ge |\mathcal A(n,m,l)|^k
 \ge 2^{\kappa' k\sqrt m}.
\]
Interlace the $k$ sequences by placing entry $a$ of sequence $i$
at $ka+i$, $0\le i<k$. The discrepancy in weight from multiplying
each weight by $k$ sums to $l\sum_i(2i+1-k)=0$.
In the other direction, for pairs $I,J$ of arbitrary finite support
with $\omega(I)+\omega(J)\le j$, the number is at most
\begin{equation}\label{eq:oddcount}
 (j+1)^4\,2^{\kappa\sqrt{2j}},
\end{equation}
since every nonzero coordinate has $2a+1\le j$.
The two weights $m_0,m_1$ and the two lengths each have
at most $j+1$ choices. At fixed values, the number of pairs is
at most
\[
 2^{\kappa(\sqrt{m_0}+\sqrt{m_1})}\le2^{\kappa\sqrt{2j}},
\]
with a single sequence for weight zero.
\end{proof}

\subsubsection*{The polynomial matrix}
We use these partitions to decompose the identity in Section~\ref{part:65} according to degree.

Take $X=\mathcal A(n,m,l)^2$, $Y=\mathcal A(n',m',l')^2$
and $D=4(m+m')$. We construct a decomposition of the identity
on $X\times Y$ into $D+1$ matrices $\Psi_j$ satisfying
\begin{align}
 \operatorname{rank}\Psi_j&\le R(j),&
 \operatorname{rank}\Psi_j^\Gamma&\le R(D-j),&
 R(j)&=(j+1)^5\,2^{\kappa\sqrt{2j}},\label{eq:tworanks}
\end{align}
where $\Psi^\Gamma((x,y),(z,w))=\Psi((x,w),(z,y))$.

Use an indeterminate $t$ and polynomials
\[
 H_{rb}=[u^b]\frac{(1+u)^r}{(1+t^2 u)^{r+1}},\qquad
 \deg_t H_{rb}\le 2b .
\]
The orthogonality needed below is the formal identity
\begin{equation}\label{eq:oddorth}
 (1-t^2)\sum_{r\ge0}t^{2r+1}H_{ra}H_{rb}
       =\one_{a=b}t^{2a+1}.
\end{equation}
The $r$th summand is divisible by $t^{2r+1}$, so the double
generating series in $u,v$ is well defined in $\Q[[t,u,v]]$.
Summing the geometric series with ratio
$t^2(1+u)(1+v)/((1+t^2u)(1+t^2v))$ gives
\[
 \frac{t(1-t^2)}
 {(1+t^2u)(1+t^2v)-t^2(1+u)(1+v)}
 =\frac{t}{1-t^2uv}.
\]
On the index set $C=\{A_a:a<n\}\sqcup\{B_b:b<n'\}$ (indices
start at zero) form a matrix $T$ by
\begin{align*}
 T_{A_a A_c}&=\one_{a=c}t^{2a+1},&
 T_{B_b B_d}&=\one_{b=d}t^{2b+1},\\
 T_{A_a B_b}&=t^{2a+1}H_{ab},&
 T_{B_b A_a}&=(1-t^2)t^{2a+1}H_{ab}.
\end{align*}
Assign covector and column degrees $(u_i,v_i)$ equal to
$(2a+1,2a+1)$ at $A_a$ and $(2b+2,2b)$ at $B_b$.
Indeed the two mixed entries have degrees at most
$2a+1+2b$ and $2a+1+2b+2$, respectively, while each nonzero
diagonal entry has degree $(u_i+v_i)/2$.
Thus $T_{ij}^*=t^{u_i+v_j}T_{ij}(1/t)$ is polynomial.
On two copies numbered $0,1$ of $C$, use the matrix
\[
 M=\begin{pmatrix}L&T\\T&L\end{pmatrix},\qquad
 L_{ij}=\begin{cases}T_{ij}^*,&i,j\text{ of different letters }A,B,\\
                     0,&\text{otherwise}.\end{cases}
\]

Write $x=(x_1,x_2)$, $z=(z_1,z_2)$ in $X$ and
$y=(y_1,y_2)$, $w=(w_1,w_2)$ in $Y$. Define exponent vectors
on the two copies, each entry listing its $A,B$ parts, by
\[
 I=((x_1,y_1),(z_2,w_2)),\qquad
 J=((x_2,y_2),(z_1,w_1)).
\]
With variables $Z_\beta$ indexed by the doubled index set let
\[
 P_{xy,zw}(t)=[Z^J]\prod_\alpha
           \left(\sum_\beta M_{\alpha\beta}(t)Z_\beta\right)^{I_\alpha},
 \qquad \Psi_j=[t^j]P .
\]
Each monomial contributing to $[Z^J]$ uses $I_\alpha$ entries
from covector $\alpha$ and $J_\beta$ from column $\beta$. Hence
\[
 \deg_t P_{xy,zw}
 \le \sum_\alpha u_\alpha I_\alpha+\sum_\beta v_\beta J_\beta
 =(2m+2m'+2l')+(2m+2m'-2l')=D.
\]
At $t=1$ the $B$ to $A$ entries vanish.
The total $B$ counts
agree, so no $A$ to $B$ entry can contribute either.

For the remaining same-letter entries, each covector has
a single possible column, in the opposite copy, of weight one.
The resulting monomial has exponent vector
$((z_2,w_2),(x_1,y_1))$. Its coefficient at $Z^J$ is therefore
$\one_{x=z}\one_{y=w}$, with no multinomial factor.

Let $\tau$ exchange the two copies on $B$ only. For a mixed
entry this interchanges $T$ and $L$, while every same-letter
entry is self-reflecting. Thus
\[
 M_{\tau\alpha,\tau\beta}(t)
 =t^{u_\alpha+v_\beta}M_{\alpha\beta}(1/t).
\]
Renaming the variables by $\tau$ in the coefficient extraction
contributes the same factor $t^D$ to every product by the
degree sum above.

Keep track of the order within each pair
by putting $\iota(y_1,y_2)=(y_2,y_1)$.
The exchange sends the
$B$-parts of $I,J$ from $(y_1,w_2),(y_2,w_1)$ to
$(w_2,y_1),(w_1,y_2)$, respectively.
Hence
\[
 P_{x\,\iota w,z\,\iota y}(t)=t^D P_{xy,zw}(1/t),\qquad
 \Psi_j^\Gamma((x,y),(z,w))
 =\Psi_{D-j}((x,\iota y),(z,\iota w)).
\]
The covector and column permutations preserve rank. It therefore
suffices to bound the first rank in \eqref{eq:tworanks}.

By \eqref{eq:oddorth} we can write
$T_{ij}=\sum_{r\ge0}U_{ir}\,t^{2r+1}V_{jr}$, where
\[
 U_{A_a r}=V_{A_a r}=\one_{a=r},\qquad
 U_{B_b r}=(1-t^2)H_{rb},\quad V_{B_b r}=H_{rb}.
\]
For fixed $j$ compute modulo $t^{j+1}$, retaining only
$2r+1\le j$ in the factorization of $T$. Here $L$ is formed
from the original polynomials before truncation.
In copy $s$ replace the cross terms of each covector
by $\sum_r U_{ir}W_{s,r}$ and keep the same-copy terms
$\sum_h L_{ih}Z_{s,h}$. Expand the product for this copy in
monomials $W_s^{K_s}$, with coefficient $C_{s,K_s}(Z_s)$.
Substituting
$W_{s,r}=t^{2r+1}\sum_h V_{hr}Z_{1-s,h}$ shows that a pair
$K_0,K_1$ contributes $t^{\omega(K_0)+\omega(K_1)}$ times
the product, for $s=0,1$, of
\[
 [Z_s^{J_s}]\,C_{s,K_s}(Z_s)
        \prod_r\left(\sum_h V_{hr}Z_{s,h}\right)^{K_{1-s,r}} .
\]
Denote the displayed factor by $B_s(K_0,K_1;t)$ and write
$\nu=\omega(K_0)+\omega(K_1)$. Then
\[
 \Psi_j((x,y),(z,w))=
 \sum_{\substack{K_0,K_1\\\nu\le j}}
 \sum_{d=0}^{j-\nu}
 \big([t^d]B_0\big)\big([t^{j-\nu-d}]B_1\big).
\]
For fixed $K_0,K_1,d$, the first coefficient uses only
$I_0,J_0$, the second only $I_1,J_1$. In particular the
substitution for $W_{1-s,r}$ introduces the exponent
$K_{1-s,r}$ but no additional data from copy $1-s$.
Thus each term is an outer product on $(x,y)$ and $(z,w)$.
By \eqref{eq:oddcount} the rank is at most
$(j+1)(j+1)^4\,2^{\kappa\sqrt{2j}}=R(j)$.

\subsubsection*{Optimization of the two values}
We vary the two multiplicities in the rank bounds of Section~\ref{part:65}.

First take $x,y$ nonnegative integers and $\theta>0$. Fix
$0<\kappa'<\kappa$ and choose $(n,m,l)$ by Lemma~\ref{res:snetodd}. Interlace with
$k=h x$ and $h y$, respectively, for positive integers $h$,
using the singleton zero sequence for $k=0$. For the doubled
index sets we then have
\[
 2\kappa' h\sqrt m\,(x,y)
 \le(\log_2 |X|,\log_2 |Y|)\le2\kappa h\sqrt m\,(x,y),\qquad
 D=4h^2m(x^2+y^2).
\]
Assign the two copies of $X$ to $a,c$ and the two copies of $Y$
to $e,b$. In the first grouping use centers $q,q'$, in the
second $p,p'$. Put $U=x(aq+cq')+y(eq+bq')$ and
$V=x(ap+cp')+y(bp+ep')$.

With $H=2h\sqrt m$, the value of
$\Psi_j$ is at most
\[
 \kappa\min\{HU+\sqrt{2j}\,qq',\
             HV+\sqrt{2(D-j)}\,pp'\}+O(\log(2+D))
\]
by \eqref{eq:treecost}. Bound the minimum by the average and use
$\sqrt{2j}\,d\le j/(\theta H)+\theta H d^2/2$ on each term.
The sum of the $\Psi_j$ is the product of the equality
tensors on $X$ at $a,c$ and on $Y$ at $e,b$. Its value is
$(\log_2|X|)\,ac+(\log_2|Y|)\,eb$. By binary addition over
$D+1$ matrices, the excess over the largest summand value
is $O(\log(2+D))$ for the fixed eight points. Therefore
\[
 \begin{aligned}
 2\kappa'H(x\,ac+y\,eb)
 &\le\kappa\left(H(U+V)+\frac{D}{\theta H}
     +\frac{\theta H}{2}\big((pp')^2+(qq')^2\big)\right)\\
 &\qquad +O(\log(2+D)).
 \end{aligned}
\]
Here $D=H^2(x^2+y^2)$. Divide by $\kappa H$ and let
$h\to\infty$ for the chosen triple, then $\kappa'\uparrow\kappa$.
This gives
\[
 2(x\,ac+y\,eb)\le U+V+(x^2+y^2)/\theta+
                    \theta\big((pp')^2+(qq')^2\big)/2 .
\]
For prescribed $x_0,y_0\ge0$ take
$x=\lfloor\theta x_0\rfloor$, $y=\lfloor\theta y_0\rfloor$.
Divide by $\theta$ and let $\theta\to\infty$. Since
$U+V=xA+yB$, this gives \eqref{eq:eight}. We return to
natural logarithms.

\subsection{From the eight indices to squared distance}\label{sec:catproof}\label{part:66}
We deduce \eqref{tensorCAT} from the eight-point inequality
of Section~\ref{sec:eight}. First we prove a parallelogram
identity for seminorms, then construct a seminorm from a
segment and a point. We work in an extension containing
all segments, using only the uniqueness and convexity
of Lemma~\ref{res:snetdivide} in Section~\ref{sec:six}.

\subsubsection*{A seminorm on a plane}
We first deduce the parallelogram identity from the inequality of Section~\ref{part:65} in dimension two.

\begin{lemma}[Parallelogram identity]
If\label{res:netplane} the distances of a seminorm $N$ on $\R^2$ satisfy
\eqref{eq:eight}, then for all $s,\delta\in\R^2$,
\[
 N(s+\delta)^2+N(s-\delta)^2=2N(s)^2+2N(\delta)^2.
\]
\end{lemma}
\begin{proof}
For each integer $k\ge1$ we first find $z$ satisfying
\begin{equation}\label{eq:almostsupport}
 N(z+\delta)+N(z-\delta)+2N(s)
       \le 2N(z+s)+6N(\delta)/k .
\end{equation}
For $z_i=k^2s+i\delta$ set $a_i=N(z_i)$. Then
\[
 \sum_{i=1}^k(a_{i+1}-2a_i+a_{i-1})
 =(a_{k+1}-a_k)-(a_1-a_0)\le2N(\delta).
\]
Choose $1\le i\le k$ with second difference at most $2N(\delta)/k$.
For $z=z_i$, use $(k^2+1)z=k^2(z+s)+i\delta$ to obtain
\[
 k^2(N(z)+N(s)-N(z+s))
 \le k^2N(s)-N(z)+iN(\delta)\le2iN(\delta).
\]
Combining the two bounds gives \eqref{eq:almostsupport}.

Take $w$ by the same construction with $s,\delta$ interchanged.
In \eqref{eq:eight} use
\[
 a=-c=z+s,\quad b=-e=w+\delta,\quad
 p=-p'=s+\delta,\quad q=-q'=s-\delta .
\]
Here $A=2(N(z+\delta)+N(z-\delta))$ and
$B=2(N(w+s)+N(w-s))$. Hence \eqref{eq:almostsupport} yields
\[
 2ac-A\ge4N(s)-12N(\delta)/k,\qquad
 2eb-B\ge4N(\delta)-12N(s)/k .
\]
Taking $x=2N(s)$ and $y=2N(\delta)$ gives
\[
 4N(s)^2+4N(\delta)^2-\frac{48N(s)N(\delta)}k
 \le 2N(s+\delta)^2+2N(s-\delta)^2 .
\]
Letting $k\to\infty$ gives
\[
 2N(s)^2+2N(\delta)^2\le N(s+\delta)^2+N(s-\delta)^2 .
\]
Applying this to $s+\delta,s-\delta$ gives equality.
\end{proof}

\subsubsection*{Obtaining a seminorm from an arbitrary segment}
To apply the planar argument of Section~\ref{part:66}, we construct a seminorm bounded above by the distance along a segment.

\begin{lemma}[A planar minorant]
In\label{res:netminor} the segment extension above, let $\gamma$ have unit
speed on $[-1,2]$, fix $z$ and set $L(a)=d(\gamma(a),z)$.
There exists a seminorm $N$ on $\R^2$ satisfying \eqref{eq:eight} and
\begin{equation}\label{eq:flatminorant}
 N(1,0)=1,\qquad N(0,1)=L(0),\qquad
 N(a,-1)\le L(a)\quad(-1\le a<2).
\end{equation}
\end{lemma}
\begin{proof}
Use the quadrant $s,t\ge0$ and the points
\[
 X_\epsilon(s,t)=[\gamma(\epsilon s),z]_{\epsilon t}.
\]
Only sufficiently small positive $\epsilon$ matter for any fixed
finite set of parameters.
In distances divided by $\epsilon$,
take an ultralimit \cite[I.5, Lemma~5.49 and Definition~5.50]{bh} as $\epsilon\downarrow0$, writing $X(s,t)$
for the resulting indices.

As in Section~\ref{sec:six} this
construction preserves uniqueness of division points and
convexity of distance.
Vertical distances are
$|t-t'|L(0)$ and horizontal distances at most $|s-s'|$, with
equality on the bottom edge.

In particular the distance $w$
on the quadrant is bounded by $|\Delta s|+L(0)|\Delta t|$.

We verify that straight segments in the quadrant give division
points for $w$. Write $(s,t)=(1-r)(s_0,t_0)+r(s_1,t_1)$,
$0\le r\le1$, and let $Z_\epsilon$ be the point with parameter
$r$ between the corresponding $X_\epsilon(s_i,t_i)$. With
$B_\epsilon=\gamma(\epsilon s)$ and $h=L(0)$, convexity gives
\begin{align*}
 d(B_\epsilon,Z_\epsilon)&\le\epsilon th+o(\epsilon),\\
 d(Z_\epsilon,z)&\le L(\epsilon s)-\epsilon th+o(\epsilon).
\end{align*}
In the second inequality we used
$L(\epsilon s_i)=h+\epsilon s_i L'_+(0)+o(\epsilon)$, since
$L$ is convex and $1$-Lipschitz.
The triangle inequality gives
matching lower bounds.
Let $Z_\epsilon^+=[Z_\epsilon,z]_{\epsilon t}$.

Indeed $d(B_\epsilon,Z_\epsilon)=\epsilon th+o(\epsilon)$
and $d(Z_\epsilon,Z_\epsilon^+)=\epsilon t\,d(Z_\epsilon,z)$.
Moreover
\[
 \begin{aligned}
 d(B_\epsilon,Z_\epsilon^+)
 &\ge L(\epsilon s)-(1-\epsilon t)d(Z_\epsilon,z)\\
 &=2\epsilon th+o(\epsilon).
 \end{aligned}
\]
The upper bound follows by adding the two step lengths.

Thus $Z$ is the midpoint of $B,Z^+$ in the limit.
The same holds for $X=X(s,t)$ and its continuation $X^+$
with the same parameter.
The continuations toward the common endpoint $z$ satisfy
\[
 d(Z_\epsilon^+,X_\epsilon^+)
 \le(1-\epsilon t)d(Z_\epsilon,X_\epsilon(s,t)).
\]
Divide by $\epsilon$ and use convexity at the limiting midpoints
to obtain
\[
 d_{\rm lim}(Z,X)\le\tfrac12 d_{\rm lim}(Z^+,X^+)
                 \le\tfrac12 d_{\rm lim}(Z,X).
\]
This proves the assertion, including $th=0$.

To check translation invariance, first note that for $u,v,b$
in the quadrant,
\[
 w(u+b,v+b)\le (1-r)w(u,v)+r w(u+b/r,v+b/r)
\]
for $0<r<1$. Let $r\downarrow0$ using the uniform bound by
coordinate differences. Translation by $b$ can only decrease
distance. Conversely for $\lambda\ge1$, $u,u+p$ in the quadrant,
\[
 w(u,u+p)\le\lambda^{-1}w(\lambda u,\lambda(u+p))
            =w(\lambda u,\lambda u+p).
\]
The inequality uses convexity from the origin and the equality
uses constant speed.
For interior $u$ choose $\lambda$ with $\lambda u\ge u+b$
coordinatewise. Hence
\[
 w(u,u+p)\le w(\lambda u,\lambda u+p)
 \le w(u+b,u+b+p)\le w(u,u+p).
\]
Continuity includes the boundary.

Translate both endpoints into the quadrant to define
$N(p)=w(u,u+p)$ independently of the translation, comparing
any two choices by a common upper translate.
Symmetry gives $N(-p)=N(p)$. Translate the three points
$0,p,p+q$ together to get $N(p+q)\le N(p)+N(q)$.
Constant speed gives $N(rp)=rN(p)$ for $0\le r\le1$.
Applying this to $rp$ with multiplier $1/r$ gives the result
for $r>1$. Thus $N$ is a seminorm.
Any eight points have a common translate into the quadrant,
so \eqref{eq:eight} holds.

Finally compare $X_\epsilon(1,1)$ with the point at parameter
$\epsilon$ from $\gamma(\epsilon)$ to $\gamma(a)$. Their
distance is at most $\epsilon L(a)$ and the second point is
$\gamma(\epsilon(1+a)-\epsilon^2)$. Replacing it by
$\gamma(\epsilon(1+a))$ contributes $\epsilon^2$. This proves
\eqref{eq:flatminorant}.
\end{proof}

\subsubsection*{The local inequality and the chord}
We use the planar estimate of Lemma~\ref{res:netminor} to prove
the squared distance inequality \eqref{tensorCAT}.

\begin{proposition}[Squared distance along a segment]
In\label{res:snetsquare} a tensor extension containing segments for every pair,
let $\gamma:[0,1]\to P$ be a segment of constant speed $D$.
For every $z$ the function
\[
 t\longmapsto d(\gamma(t),z)^2-t^2D^2
\]
lies below its endpoint chord.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{res:netplane} to the seminorm of
Lemma~\ref{res:netminor}. Its bounds \eqref{eq:flatminorant} give
$2L(0)^2+2\le L(1)^2+L(-1)^2$. For a segment $\gamma$ of
speed $D>0$ on $[0,1]$ set $f(t)=d(\gamma(t),z)$. Apply this
result on $a\mapsto\gamma(t+\delta a)$, dividing distances by
$\delta D$, for $0<\delta\le\min(t,(1-t)/2)$. We get
\[
 2f(t)^2+2\delta^2D^2\le f(t+\delta)^2+f(t-\delta)^2 .
\]
Consequently $f(t)^2-t^2D^2$ lies below its endpoint chord.
Indeed subtract the chord and add $\eta(t^2-t)$ for $\eta>0$.
An interior maximum is impossible by the strict second difference
inequality. Let $\eta\downarrow0$. This is exactly
\eqref{tensorCAT}. The constant segment case is immediate.
\end{proof}

\subsection{Constructing segments}\label{part:67}
\begin{proposition}[Simultaneous extension by segments]
Every\label{res:snetsegments} tensor functional extends to an index set containing
constant speed segments between all pairs. Simultaneous
interpolation at the vertices satisfies \eqref{tensorconvex}.
\end{proposition}
\begin{proof}
Use the extension bound of Section~\ref{sec:extension}, in
its algebraic form if no comparison axiom is imposed. When
a comparison relation is fixed, use the extension for that
same relation throughout. For the cubic thresholds the required
extension estimate is verified in Section~\ref{sec:obstruction}.
The empty index set needs no extension. Otherwise take a single
$i$ uniformly distributed on $\{0,\ldots,n-1\}$. For all
new symbols $(x,y,r)$ with $0\le r\le1$, set
\[
 \sigma_i(x,y,r)=
 \begin{cases}
 y & i<\lceil nr\rceil,\\
 x & i\ge\lceil nr\rceil.
 \end{cases}
\]
Writing $m=(x,y,r)$ and $D=d(x,y)$, we obtain
\[
 d(x,m)\le \frac{\lceil nr\rceil}{n}D\le(r+1/n)D,\qquad
 d(m,y)\le(1-r)D.
\]

For a fixed tensor only finitely many triples occur, hence only
finitely many reindexings obtained by choosing an endpoint of
each triple. The values are between zero and the maximum of
their old values. Product compactness and closedness of the
axioms give a simultaneous cluster point as $n\to\infty$ with
\[
 D\le d(x,m)+d(m,y)\le rD+(1-r)D=D .
\]
Both individual upper bounds are therefore equalities.

Repeat and take the union of the successive extensions.
Every
finite collection of symbols occurs at a finite stage.
Thus
every pair now has all its division points.
By Lemma~\ref{res:snetdivide} each division point is unique up to
distance zero. For $0\le s<t\le1$, a point dividing the path from
$x$ to the $t$-division point in ratio $s/t$ also divides $x,y$
in ratio $s$, by the triangle inequality. The two division points
therefore have distance $(t-s)D$. Proposition~\ref{res:snetsquare}
now gives \eqref{tensorCAT} for these segments.

Write $[x,y]_r$ for this interpolation.
Tensor values are convex
along simultaneous interpolations.
Indeed introduce a new symbol
at each vertex, using just two maps, the endpoint indexings,
with probabilities $1-r,r$.

Each new symbol is a division point
by the triangle inequality, hence agrees up to distance zero
with the given interpolation.
By Lemma~\ref{res:snetmetric}, replacing these indices by the
given division points changes the tensor value by zero.
The finite extension bound therefore gives
\begin{equation}\label{tensorconvex}
 F(T,[x,y]_r)\le (1-r)F(T,x)+rF(T,y).
\end{equation}
On the two-vertex equality tensor
it gives convexity of the distance between two segments.
\end{proof}

\subsection{A nondegenerate angle}\label{part:68}
We deduce the existence of a nondegenerate angle from
the strict four-point inequality of Section~\ref{part:61}.
This angle determines the strip in Section~\ref{part:69}.

We use only the strict inequality of Proposition~\ref{strictfour}
for the input functional. Thus the argument applies also when
that inequality has been obtained for the cubic comparison alone.
Apply Proposition~\ref{res:snetsegments}. In the enlarged space
each pair $a,b$ has a path $\gamma:[0,1]\to P$ with
\[
 d(\gamma(s),\gamma(t))=|s-t|D,\qquad D=d(a,b),
 \qquad f_q(t)=d(q,\gamma(t))\ \text{convex}
\]
by \eqref{tensorconvex}. Endpoints are understood up to distance zero.
\begin{lemma}[An interior angle]
In\label{res:snetangle} this extension there exist $a,b,q$, with $D>0$, and a
point $t\in(0,1)$ at which
\begin{equation}\label{angle}
 f_q(t)>0,\qquad f_q'(t)=-D\cos\theta,\qquad 0<\theta<\pi .
\end{equation}
\end{lemma}
\begin{proof}
Otherwise the Lipschitz bound would give $|f_q'|=D$ at all
differentiability points with $f_q>0$.

At such points the two possible supporting slopes yield
\[
 \begin{aligned}
  f_q'(t)=-D&\ \Longrightarrow\ f_q(t)\le d(q,a)-tD,\\
  f_q'(t)= D&\ \Longrightarrow\ f_q(t)\le d(q,b)-(1-t)D .
 \end{aligned}
\]
Hence $f_q(t)\le\max\{d(q,a)-tD,d(q,b)-(1-t)D\}$.
This holds also when $f_q(t)=0$ by the triangle inequality.
Continuity and dense differentiability extend the bound to $[0,1]$.
For another point $p$ take $2tD=D+d(p,a)-d(p,b)$, which lies
between $0$ and $2D$. The two bounds for $p$ now coincide.
\[
 f_p(t)\le d(p,a)-tD=d(p,b)-(1-t)D .
\]
Use the first expression with $d(q,b)-(1-t)D$ and the second
with $d(q,a)-tD$. Since $d(p,q)\le f_p(t)+f_q(t)$, we get
\[
 D+d(p,q)\le
 \max\{d(p,a)+d(q,b),d(p,b)+d(q,a)\}.
\]
For $D=0$ the inequality is immediate. Taking $(a,p,b,q)=(0,1,2,3)$
contradicts Proposition~\ref{strictfour}.
\end{proof}

For the angle of Lemma~\ref{res:snetangle} use the three points in $\R^2$
\[
 (-tD,0),\qquad ((1-t)D,0),\qquad
 f_q(t)(\cos\theta,\sin\theta).
\]
Section~\ref{sec:strip} constructs a functional on the
Euclidean plane with $d_F(p,q)=|p-q|$ retaining the comparison
property. The third point has strictly positive height by
\eqref{angle}.

\subsection{The Euclidean strip and its rescaling}\label{sec:strip}\label{part:69}
The angle of Section~\ref{part:68} determines a Euclidean
strip after rescaling at the point of differentiation.
A second rescaling at an interior point of the strip gives
a functional on the whole plane.

\begin{proposition}[Rescaling at a nondegenerate angle]
Let\label{res:nettangent} $F$ be a comparison functional on a segment extension
satisfying \eqref{tensorconvex} and \eqref{tensorCAT}. Given $a,b,q,t$ as in
\eqref{angle}, there is a positively homogeneous comparison
functional $F_*$ on $\R^2$ with $d_{F_*}(x,y)=|x-y|$.
The assertion holds separately for $\preceq$ and for the
cubic comparison $\preceq_3$ of Section~\ref{sec:obstruction},
with the same relation in the hypothesis and conclusion.
For every center $c$ of positive second coordinate the
construction can be made to satisfy \eqref{eq:flattransport}.
\end{proposition}
\begin{proof}
Write $z=\gamma(t)$, $h=f_q(t)$
and denote the displayed Euclidean points by $A,B,Q$.
Consider
sequences $p_n$ with $n d(p_n,z)$ bounded.

On such indices take the
limit of $nF$ along a fixed free ultrafilter on the integers, using
the $n$th entries as indices.
For $T=0$ the rescaled values vanish. Otherwise each
$Y_v$ is nonempty. Since a constant indexing has value zero,
Lemma~\ref{res:snetmetric} gives
\[
 0\le nF(T,p_n)\le\sum_v n\,d(p_{v,n},z)\log|Y_v| .
\]
Thus every fixed tensor has a finite limit along this ultrafilter.

This gives a functional $F_1$. Indeed if $S,T$ satisfy the
chosen comparison, then
\[
 nF(S,y_n)\le nF(T,y_n)
 \quad\Longrightarrow\quad F_1(S,y)\le F_1(T,y).
\]
The comparison concerns fixed tensors and is independent of
the indexing. Likewise the other axioms pass to the limit.
The pseudometric $d_1$ is the corresponding limit of $nd$.
Convexity of distance keeps coordinatewise segments in the
space of sequences under consideration. Multiplying
\eqref{tensorCAT} by $n^2$ and \eqref{tensorconvex} by $n$
shows that both inequalities hold in the limit. Put
\[
 L(u)_n=\gamma(t+u/(nD)),\qquad
 R_s(p)_n=[z,p]_{s/n},\qquad u\in\R,\quad s\ge0 ,
\]
clipping parameters to $[0,1]$ in the finitely many initial
entries where necessary. Then $L$ is a unit speed line and
$d_1(R_1(p),R_1(p'))\le d(p,p')$. By \eqref{tensorconvex},
\begin{equation}\label{eq:tangentcontract}
 F_1(T,R_1(y))\le F(T,y).
\end{equation}

In fact $R_s(q)$ has the distances of $sQ$ to the horizontal axis.
Apply \eqref{tensorCAT} on the original segment $[z,q]$ to obtain
\begin{align*}
 n^2d(L(u)_n,R_s(q)_n)^2
 &\le (1-s/n)u^2+sn\{f_q(t+u/(nD))^2-h^2\}+s^2h^2\\
 &\longrightarrow u^2-2shu\cos\theta+s^2h^2 .
\end{align*}
The inequality in the limit is equality at $u=0$ and therefore
everywhere. Indeed a squared distance to $L(u)$ bounded above by
$|X-(u,0)|^2$ and attaining this bound at $u_0$ attains it at
$u$ and $2u_0-u$, by \eqref{tensorCAT} at their midpoint.
Hence $d_1(L(u),R_s(q))=|(u,0)-sQ|$.

Call a point $x$ a representative of $X$ in the closed upper
half-plane if $d_1(x,L(u))=|X-(u,0)|$ for all $u$. For such a point,
$[L(a),x]_r$ represents $(1-r)(a,0)+rX$ by \eqref{tensorCAT} and
the equality test at $u=a$. Two representatives $x,y$ satisfy
\[
 d_1(x,y)\ge |X-Y|.
\]

If either height vanishes, the result follows from the
definition of a representative. Otherwise put
\[
 r=\frac{X_2}{X_2+Y_2},\quad a=Y_1-\frac{1-r}{r}X_1,\quad
 W=(1-r)X+r(a,0)=rY .
\]
Then $w=[L(0),y]_r$ represents $W$. Applying \eqref{tensorCAT}
on $[x,L(a)]$ gives
\[
 0\le d_1(w,[x,L(a)]_r)^2
 \le (1-r)\{d_1(w,x)^2-|W-X|^2\}.
\]
Here we subtracted the exact Euclidean identity at $W$.
Applying the same inequality on $[L(0),y]$ gives
\[
 0\le d_1(w,x)^2-|W-X|^2\le r\{d_1(x,y)^2-|X-Y|^2\}.
\]
If $x,y$ are both obtained by interpolation from the axis to
a common point $R_s(q)$, then equality holds.
Indeed apply
\eqref{tensorCAT} along the segment defining $y$ with test
point $x$.
Its distances to both endpoints are Euclidean, by
representation for the first and constant speed for the second.

Thus this interpolation gives an isometry $\iota$ on the strip
$0\le X_2<sQ_2$.
Indeed for any such $X$ take
$r=X_2/(sQ_2)$ and $a=(X_1-rsQ_1)/(1-r)$, and put
$\iota(X)=[L(a),R_s(q)]_r$.

Choose $c$ with $c_2>0$ and $s>1+c_2/Q_2$. The strip contains
$A,B,Q$ and a neighborhood of $c$. On the axis,
$L(-tD)=R_1(a)$ and $L((1-t)D)=R_1(b)$ up to distance zero
by constant speed and uniqueness of division points.
For $Q$ the interpolation has axis parameter zero in the formula for
$\iota$ and $r=1/s$, so $\iota(Q)=R_1(q)$ up to distance zero.
Put
\[
 F_*(T,y)=\lim_{\lambda\downarrow0}
 \lambda^{-1}F_1(T,\iota(c+\lambda y)).
\]
For fixed $y$ let $f(\lambda)=F_1(T,\iota(c+\lambda y))$ on
the interval where every index belongs to the strip. The
isometry takes straight segments to segments, so
\eqref{tensorconvex} and $f(0)=0$ give
\[
 0\le f(\lambda)/\lambda\le f(\mu)/\mu\qquad(0<\lambda\le\mu).
\]
The limit therefore exists. Replacing $\lambda$ by $b\lambda$
proves homogeneity for $b>0$, with $b=0$ immediate. Every
fixed comparison holds for all sufficiently small $\lambda$
and passes to the limit, as do the other axioms. The distances
are Euclidean since
$d_1(\iota(c+\lambda x),\iota(c+\lambda y))=\lambda|x-y|$.

For later use write $p_i=a,b,q$ and $P_i=A,B,Q$.
In the transport estimate take nonempty index sets $Y_v$.
If any $Y_v$ is empty the tensor is zero and one uses the
identity $F_*(T,X-c)=F(T,y)=0$ instead.
Let $\epsilon\ge0$ and suppose $X_v=\sum_i l_{vi}P_i$, with
nonnegative weights summing to one, and
\[
 \sum_i l_{vi}\{d(y_v,p_i)^2-|X_v-P_i|^2\}\le\epsilon^2
 \quad\text{at each vertex}.
\]
Then
\begin{equation}\label{eq:flattransport}
 F_*(T,X-c)\le F(T,y)+\epsilon\sum_v\log|Y_v|.
\end{equation}
Indeed, at a fixed vertex write $l_i=l_{vi}$, $X=X_v$ and
$w=R_1(y_v)$. Apply \eqref{tensorCAT} first to the barycenter
of $A,B$ with weights normalized by $l_1+l_2$, then interpolate
with $Q$. If $l_1+l_2=0$ use $Q$ alone. This gives
\[
 \begin{aligned}
 d_1(w,\iota(X))^2
 &\le\sum_i l_i d_1(w,\iota(P_i))^2
       -\sum_{i<j}l_i l_j|P_i-P_j|^2\\
 &\le\sum_i l_i\big(d(y_v,p_i)^2-|X-P_i|^2\big)
 \le\epsilon^2 ,
 \end{aligned}
\]
by contraction of $R_1$ and the Euclidean variance identity.
Since every $X_v$ lies in the strip, take $\mu=1$ in the
quotient bound for $X-c$, move the indices by at most
$\epsilon$ and apply \eqref{eq:tangentcontract}.
\end{proof}

\subsection{Two rates of approximation and the crossing obstruction}
\label{sec:obstruction}\label{part:70}
We deduce the obstruction to \eqref{cross} from the incompatibility
of two assertions about finite graphs. The argument first requires a cubic
bound on the threshold for tensor comparison. The grid
construction of Section~\ref{sec:gridrate} then removes
this restriction.
Write $S\preceq_3 T$ when the threshold in the
definition of $\preceq$ can be taken to be $A_\eta(C')^3$,
with $A_\eta$ independent of $C'\ge1$.

A functional required to
respect only $\preceq_3$ has fewer constraints.
In particular, a
Euclidean functional obtained with this requirement alone need
not yet suffice for the subsequent arithmetic argument.

Here is why the proofs work with these thresholds.
In
each operation with finitely many fixed tensors one passes
from $n$ to a block size $m$ and from $C'$ to a precision
exponent $C''$ with
\[
 c n\le m\le c^{-1}n,\qquad C''\le c^{-1}(1+C')
\]
for some $c=c(\eta)>0$ independent of $C'$ and $\theta$.
In \eqref{eq:tensorsum}, for instance, choose $\lambda$
so that the coordinate expansions on short blocks use at
most $e^{\eta n/8}$ terms each. This uses only $\eta$ and
the fixed cardinalities.
The blocks below $\lambda n$ use coordinate
expansions, and on the other blocks one takes
$C''=(C'+C_0)/\lambda$ for a fixed $C_0$ absorbing denominators,
entry bounds and $2^n$ errors.

Here are the details for the amplification with $\nu$.
Use $\preceq_3$ in its definition. Given $\eta>0$, suppose
we have fixed $m\ge1$ with
\[
 J=\nu_{T^{\otimes m}}(S^{\otimes m})\le e^{\eta m/4}.
\]
Suppose $S\ne0$ and $T$ is nonzero and integral. Fix an entry
$a\ne0$ of $T$ and write $n=ml+r$, $0\le r<m$. Let $R$ bound
the number of entries of $S^{\otimes r}$ uniformly in $r$.
For each residual index $x$, use the comparison at length $l$
with multiplier, term exponent and precision exponent
\[
 \theta_x=\theta S^{\otimes r}(x)/a^r,\qquad
 \eta m/4,\qquad 2m(C'+1),
\]
respectively.

For each $x$ take at every vertex the matrix with a single
$1$ in the output position prescribed by $x$ and the input
position of the chosen entry repeated $r$ times. Their product
takes $T^{\otimes r}$ to $a^r\one_x$. Tensoring with these
matrices preserves the sign condition and multiplies every
integer error by an integer. In the comparison at length $l$,
the $l$ diagonal factors impose a common string in $[J]^l$.
Fixing this string leaves one sign contraction of
$T^{\otimes ml}$. Summing over the strings and then over $x$
therefore gives
\[
 \#\text{terms}\le R e^{\eta ml/4}J^l\le R e^{\eta n/2},
 \qquad
 \text{error}\le R |a|^m e^{-2ml(C'+1)} .
\]
For $n\ge2m$ we have $2ml\ge n$, so these bounds are at
most $e^{\eta n}$ and $e^{-C'n}$ for all sufficiently large
$n$ depending only on $\eta,m,R,a$. For the block threshold
constant $A\ge1$ and $C'\ge1$,
\[
 n\ge128Am^4(C')^3\quad\Longrightarrow\quad
 l\ge n/(2m)\ge A(4mC')^3\ge A(2m(C'+1))^3 .
\]
In particular, if the exponential lower bound in
Lemma~\ref{res:netvalue} fails for $\preceq_3$, choose $m$ for
$\eta/4$ before specifying $C'$ or $\theta$. The comparison at
this $m$ fixes $A$ for the term exponent $\eta m/4$.
The preceding inequalities then give $S\preceq_3 T$, since
$\eta$ was arbitrary.

In \eqref{eq:extendgroup} one fixes $L$ first. The comparison
at length $nL$ may use precision exponent $C'+1$ and count
exponent $\eta/(4L)$. The integer numerators have $O_L(n)$
digits. After their binary expansion choose $H_L$ so that the
number of scalar terms times the largest absolute entry of
any contraction of $D_L^{\otimes n}$ is at most $e^{H_L n}$.
This is possible for fixed $L,\eta$ by the polynomial count
per summand in Lemma~\ref{lem:extendcost}. With
\[
 h=\left\lceil\frac{(H_L+C'+1)n}{\log 2}\right\rceil,
 \qquad e^{-(C'+1)nL}+2^{-h}e^{H_Ln}
 \le 2e^{-(C'+1)n}\le e^{-C'n},
\]
it suffices to retain $h$ binary digits of each scalar modulo one.
In general the displayed bounds on $m,C''$ imply
$m\ge A(C'')^3$ once $n\ge8Ac^{-4}(C')^3$.

Expansion and truncation add polynomial
factors in $n(1+C')$ to the term count.
These are
$\le e^{\eta n/2}$ for $n\ge A_\eta(C')^3$ on increasing
$A_\eta$, since $C'\le n^{1/3}$ there.
The other factors
are allowed the remaining half of the exponent, decreasing
their individual bounds as necessary.

This proves closure
of the comparison rules used in separation and extension.
The geometric arguments only take limits of functional
inequalities on fixed tensors, so preserve monotonicity
for this comparison as well.

\paragraph{The finite incompatibility used.}
For a multigraph with edge set $E$, ends $u_e,v_e$ and loads
$l_e\in\N$, define an edge contraction by
\[
 t(x)=\sum_{y\in\prod_e[2^{l_e}]}\prod_v A_v(x_v,y|_{e\ni v}),
 \qquad A_v\in\{-1,0,1\}.
\]
For positive integers $C,C',n$ and $b\in\N$ write
$\mathcal D_{C,C',n,b}(a,J)$ for the existence of $J$ such
contractions with the specified loads satisfying
\begin{align}
 a(x)&=\sum_{j=1}^J2^{h_j}t_j(x)
       +2^{-(C+b)n}E(x)+2^{C'n}Z(x),\label{eq:dyadicgraph}\\
 -(C+b)n&\le h_j<C'n,\quad
 h_j,E(x),Z(x)\in\Z,\quad |E(x)|,|Z(x)|\le2^{bn}.\notag
\end{align}
\begingroup
\edef\insertnumber{\thetheorem a}
\renewcommand{\thetheorem}{\insertnumber}
\renewcommand{\theHtheorem}{netgraphincompat}
\begin{proposition}[Incompatibility of the two graph assertions]\label{res:netgraphincompat}
The following two assertions cannot hold simultaneously.
\begin{enumerate}
\item For every integer $\rho\ge1$ there exist $n_0,b$ such that
for all $C,C'\ge1$, $n\ge n_0(C+C')^3$,
$\mathcal D_{C,C',n,b}(D_n,2^{\lfloor n/\rho\rfloor})$ holds on
the four-cycle with edge loads as in \eqref{ringtensor}, allowing
$p$ to vary with $j$.
\item There is a constant $K$ such that for every $\nu,k_0\in\N$
there are $k\ge k_0$, a spanning list $g_1,\ldots,g_D$ in
$V=\mathbb F_2^k$, and nonnegative integers $\beta,l$ with
\[
 1\le D\le\beta,\qquad D^\nu\le2^k,\qquad lD\le K\beta .
\]
On edges $(v,v+g_i)$ indexed by $(v,i)$, all of load $ln$,
there exist $n_0,b$ such that for all $C,C'\ge1$,
$n\ge n_0(C+C')^3$ and permutations $\pi$ of $V$,
\[
 \mathcal D_{C,C',n,b}(a_\pi,(C+C'+b)n)
\]
holds for $x_v=(s_v,t_v)\in[2^{\beta n}]^2$ and
$a_\pi(x)=\prod_{v\in V}\one_{t_v=s_{\pi v}}$.
\end{enumerate}
\end{proposition}
\addtocounter{theorem}{-1}
\endgroup
We prove Proposition~\ref{res:netgraphincompat} at the end of
Section~\ref{sec:networkfinish}, using only the graph hypotheses
and the finite constructions of
Sections~\ref{sec:rankline}--\ref{sec:compilation}.

\paragraph{What failure of the strict inequality would imply.}
Suppose every functional respecting $\preceq_3$ fails the strict
inequality in Proposition~\ref{strictfour} for all four-point
indexings. We deduce both assertions above.

For the cycle fix $L\ge1$. Use the notation of the proof of
Proposition~\ref{strictfour} for the three pairings at alphabet
size $2^L$. For every functional respecting $\preceq_3$,
\[
 F(D_{02,13},\mathrm{id})\le
 \max\{F(D_{01,23},\mathrm{id}),F(D_{03,12},\mathrm{id})\}
 \le F(D_{01,23}\oplus D_{03,12},\mathrm{id}).
\]
The first inequality is the assumed failure multiplied by
$L\log 2$, and the second follows by restriction to a summand.
The target is integral and nonzero. Thus the cubic version of
Proposition~\ref{res:netseparation} gives
\[
 D_{02,13}\preceq_3 D_{01,23}\oplus D_{03,12}.
\]
Only this comparison is needed, before any use of \eqref{cross}.
We claim that for any $\eta>0$ the sign tables of
\eqref{ringtensor} give precision $e^{-Mn}$ at threshold
$a_\eta M^3$, for $M\ge1$, with $J\le e^{\eta n}$ terms,
uniformly in the multiplier $\theta$.

Indeed choose $L$ with $3\log 2\le L\eta$, write $n=Ll+r$,
$0\le r<L$, and let $A$ be the cubic threshold constant for
the comparison with this $L$ and term exponent $\eta/3$.
For $n\ge2L$ and $n\ge16AL^4M^3$ we have
\[
 l\ge n/(2L)\ge A(2LM)^3,\qquad
 e^{-2LMl}\le e^{-Mn}.
\]
For $I\subseteq[l]$ use the first summand at positions in $I$
and the second elsewhere. The loads in \eqref{ringtensor} are
$p=L|I|$ and $n-p$, with the last $r$ digits on each of the
second pair of edges fixed to zero. Expanding the two residual
equalities takes $4^r$ products of indicators with disjoint
supports, so the pointwise error does not increase. The count is
\[
 4^r2^l e^{\eta l/3}\le4^L e^{2\eta n/3}\le e^{\eta n}
 \qquad(n\ge3L\log 4/\eta).
\]
This last threshold can be absorbed in $a_\eta$.
Given $\rho\ge1$, choose
\[
 \eta=\frac{\log2}{2\rho},\qquad
 n_0=8\lceil a_\eta\rceil+\rho,\qquad
 \theta=2^{-C'n},\qquad M=2(C+C').
\]
For $n\ge n_0(C+C')^3$ we have $n\ge a_\eta M^3$ and $n\ge\rho$.
Thus, with $q=\lfloor n/\rho\rfloor\ge1$,
\[
 n/\rho<q+1\le2q,\qquad J\le e^{\eta n}\le2^q\le2^n.
\]
Multiply the approximation by $2^{C'n}$.

The error is at most
$2^{C'n}e^{-2(C+C')n}\le2^{-Cn-1}$.
Drop terms with rescaled exponent $\ge C'n$ into the integer
multiple of $2^{C'n}$.
Each contraction has absolute value at most
$2^{2p+2(n-p)}=2^{2n}$, uniformly in its choice of $p$.
The terms below $-(C+5)n$ therefore have total absolute value
$\le2^n2^{2n}2^{-(C+5)n}\le2^{-Cn-1}$.
Each retained exponent is integral and the residual error is
a multiple of $2^{-(C+5)n}$.

Write $R$ for the retained sum. Since $|R(x)|\le2^{C'n+3n}$,
the coefficient $Z(x)$ of the integer multiple satisfies
\[
 |Z(x)|\le2^{-C'n}(1+2^{-Cn})+2^{3n}\le2^{5n}.
\]
The error numerator is integral by divisibility and has
absolute value at most $2^{(C+5)n}2^{-Cn}=2^{5n}$.
Pad by zero contractions to $2^q$ terms, taking exponent zero
for each new term. This proves the first assertion with $b=5$.

For the second assertion we use the cut decomposition of a tree
metric. After identification of points at distance zero, the tree
representation follows from Buneman's four-point theorem
\cite[Theorem~2, p.~49]{buneman}. We give the decomposition directly.
Fix $o$,
put $r_v=d(v,o)$ and
\[
 c(v,w)=\tfrac12(r_v+r_w-d(v,w)).
\]
Permuting the indices in the four-point inequality gives
\[
 c(u,w)\ge\min\{c(u,v),c(v,w)\}.
\]
The triangle inequality gives $0\le c(v,w)\le\min(r_v,r_w)$.
At height $s>0$ the relation $c(v,w)\ge s$ is therefore an
equivalence relation on $\{v:r_v\ge s\}$. For its classes
$\mathcal C_s$, the number separating $v$ and $w$ is
\[
 \sum_{B\in\mathcal C_s}|\one_B(v)-\one_B(w)|
 =\one_{s\le r_v}+\one_{s\le r_w}-2\one_{s\le c(v,w)} .
\]
Integrating gives
\[
 \int_0^\infty\sum_{B\in\mathcal C_s}|\one_B(v)-\one_B(w)|\,\dd s
 =r_v+r_w-2c(v,w)=d(v,w).
\]
Only the finitely many numbers $c(v,w)$ can change the
partition, including $c(v,v)=r_v$. Thus any inequality
between weighted sums of distances valid on all cuts holds for $d$.

Take $a=\max(3,2\nu+k_0+1)$, $k=a^2$, $D=\beta=4^a$.
Then $k\ge k_0$ and $D^\nu=2^{2a\nu}\le2^{a^2}=|V|$.
We choose the generators so that
\[
 \beta\min(|S|,|V\setminus S|)\le
 2\#\{(v,i):\one_S(v)\ne\one_S(v+g_i)\}.
\]
Choose the $g_i$ independently and uniformly. For each
nonconstant character $\chi$, the variables $\chi(g_i)$ are
uniform on $\{-1,1\}$. Since $\cosh t\le e^{t^2/2}$,
\[
 \Pr\left(\sum_{i=1}^D\chi(g_i)>D/2\right)
 \le e^{-D/4}\cosh(1/2)^D\le e^{-D/8}.
\]

The union bound is less than one, since
$9\log2<4^3/8$ and $(a+1)^2/a^2<4$ for $a\ge3$.
Choose a list with every nonconstant character sum at most $D/2$.
Write $Pf(v)=D^{-1}\sum_i f(v+g_i)$. The characters form an
orthogonal basis and
\[
 P\chi=D^{-1}\Big(\sum_i\chi(g_i)\Big)\chi .
\]
Thus $\langle f,Pf\rangle\le\|f\|_2^2/2$ for every mean-zero
$f$. For $f=\one_S-|S|/|V|$, summing
$|f(v)-f(v+g_i)|^2$ with counting measure gives
\[
 \#\{(v,i):\one_S(v)\ne\one_S(v+g_i)\}
 =2D\langle f,(1-P)f\rangle
 \ge D\|f\|_2^2=D|S|(1-|S|/|V|).
\]
This gives the required inequality for the edges indexed by
$(v,i)$, counting both orientations.

We can replace each zero generator by any nonzero one,
since this cannot decrease any cut count.
The resulting
list spans by applying the bound to its span.
Repeated
generators give separate edges.

The two sets $S\setminus\pi^{-1}S$ and
$\pi^{-1}S\setminus S$ have equal size, at most
$\min(|S|,|V\setminus S|)$. Hence for $\delta_S(v,w)=
|\one_S(v)-\one_S(w)|$,
\[
 \beta\sum_v\delta_S(v,\pi v)
 \le 2\beta\min(|S|,|V\setminus S|)
 \le 4\sum_{v,i}\delta_S(v,v+g_i).
\]
Integrating over the classes above yields
\[
 \beta\sum_v d(v,\pi v)\le4\sum_{v,i}d(v,v+g_i).
\]
At $n=1$ put
\[
 U_\pi=\prod_v\one_{t_v=s_{\pi v}},\qquad
 B=\prod_{v,i}\Delta_{16}^{\{v,v+g_i\}},
\]
where each factor imposes equality on its two endpoints,
using independent symbols for all edge incidences.
The two sides multiplied by $\log 2$ are
$F(U_\pi,\mathrm{id})$ and $F(B,\mathrm{id})$, respectively,
by Lemma~\ref{res:snetmetric} and grouping. A fixed point of
$\pi$ gives a local equality of value zero.
To check the four-point hypothesis, take any comparison
functional $F$ on $V$ and any map $\varphi:\{0,1,2,3\}\to V$.
Then
\[
 F_\varphi(T,y)=F(T,\varphi\circ y),\qquad
 d_{F_\varphi}(i,j)=d_F(\varphi(i),\varphi(j)).
\]
Every comparison at $y$ is also a comparison at $\varphi\circ y$,
since $\preceq_3$ concerns the tensors alone. Grouping at equal
indices remains permissible after composition, even for
noninjective $\varphi$. Thus $F_\varphi$ satisfies the axioms,
and failure of the strict inequality gives the four-point
inequality for $d=d_F$. The cut calculation proves
\[
 \begin{aligned}
 F(U_\pi,\mathrm{id})
 &=\beta\log2\sum_v d_F(v,\pi v)\\
 &\le4\log2\sum_{v,i}d_F(v,v+g_i)
 =F(B,\mathrm{id}).
 \end{aligned}
\]
Here $B$ is integral and has an entry equal to one, by taking
the same symbol on every incidence. The cubic version of
Proposition~\ref{res:netseparation} therefore gives
$U_\pi\preceq_3 B$.

Identify each symbol of $U_\pi^{\otimes n}$ with a string of
$\beta n$ bits, giving $a_\pi$. A sign contraction of
$B^{\otimes n}$ is an edge contraction with loads $4n$,
since the two ends of each edge read the same $n$ symbols
of size $16$.

Take $\eta=\log2$ and the same $M,\theta$
as above.
This time $|t_j|\le2^{4n|E|}$ and $J\le2^n$.
Put $b=4|E|+3$. The terms below exponent $-(C+b)n$
have total absolute value at most
$2^{(4|E|+1)n-(C+b)n}=2^{-(C+2)n}\le2^{-Cn-2}$.
Together with the approximation error this gives $|E(x)|\le2^{bn}$
by the same divisibility as for the cycle. For the upper end,
\[
 |Z(x)|\le 2^{-C'n}(1+2^{-Cn})+2^{(4|E|+1)n}\le 2^{bn},
\]
since each retained exponent is below $C'n$.
For each integer $h$ in $[-(C+b)n,C'n)$ let $J_h$ be the
set of retained terms of exponent $h$. Choose an injection
$J_h\to[2^n]$ and append $n$ digits to the $4n$ digits on
each edge. At every vertex assign value zero unless the
appended symbols on all incident edges agree and belong
to the image. Otherwise use the original local table of the
corresponding term on the first $4n$ digits of each edge.

Since the generators span $V$, the graph is connected and
every vertex has positive degree. For each term there is
exactly one admissible assignment of appended symbols, constant
on all edges. The new contraction is therefore
$\sum_{j\in J_h}t_j$, also when $J_h$ is empty. This gives
one contraction of load $5n$ for each of the $(C+C'+b)n$
exponents.
For each $\pi$ let $A_\pi\ge1$ be the cubic comparison
constant for term exponent $\log2$. The choice
\[
 n_0=\left\lceil8\max_\pi A_\pi\right\rceil,\qquad
 n\ge n_0(C+C')^3\ \Longrightarrow\ n\ge A_\pi M^3
\]
is uniform in $\pi,C,C'$. With $l=5$ we have $lD=5\beta$.
This proves the second assertion with $K=5$,
a contradiction to Proposition~\ref{res:netgraphincompat}.

\paragraph{Removing the rate constraint.}
We have obtained a strict functional for $\preceq_3$.
The angle argument and Proposition~\ref{res:nettangent}
therefore give a Euclidean functional $F$ respecting $\preceq_3$.
To pass to the obstruction for unrestricted thresholds
we use the following grid construction.

If the obstruction fails, take $\kappa=100$ and the fixed
finite set $\Lambda\subset\R^2$ constructed in
Section~\ref{sec:gridrate}.
It has diameter at most $4\kappa+8$
and $2\kappa$ marked pairs at distance $\kappa$.

For all sufficiently large $u$, let $S_u$ be the tensor of
independent equalities of cardinality $2^u$ on the marked pairs,
grouped at the marked points. Then
\[
 S_u\preceq_3 T_u^{\otimes12000},\qquad
 T_u=\bigoplus_{v\ne w\in\Lambda}
   \Delta_{\lceil\exp(u/|v-w|)\rceil}^{\{v,w\}} .
\]
The superscript imposes equality just at the indicated vertices.
Section~\ref{sec:gridrate} proves this comparison. At a single
crossing, \eqref{eq:gridL} gives
\[
 \|D_u-L_0-L_2\|_1\le2^{-1100u},
 \qquad L_2(x)\in 2\Z,
\]
where $L_0$ is a sum of at most $2^{u/100}$ terms of
the form \eqref{ringtensor}. We retain $L_2$ until we group
the products by the positions of its occurrences.
The bound on the number of copies of $T_u$
uses $(3\kappa^2/2+13\kappa)\log2+1\le12000$.

Comparing powers of each cardinality with consecutive powers
of two gives the equality formula at that cardinality.
Writing $F(U)=F(U,\mathrm{id})$, the addition axiom for
the padded summands gives
\begin{align*}
 F(T_u)&\le\max_{v\ne w}|v-w|(u/|v-w|+1)+O_\Lambda(1)
 \le u+4\kappa+8+O_\Lambda(1),\\
 2\kappa^2u\log2&\le F(S_u)\le12000F(T_u).
\end{align*}
Dividing by $u$ and letting $u\to\infty$ gives the contradiction
$20000\log2\le12000$.
The initial use of the blocking proof here was conditional only
on failure of the strict inequality at the cubic rate.

This proves the obstruction to \eqref{cross}. The proof of
Proposition~\ref{strictfour} now applies with unrestricted thresholds.

\subsection{Proof of the grid comparison at cubic rate}\label{sec:gridrate}\label{part:71}
Suppose the obstruction to \eqref{cross} fails. For $S_u,T_u$
as in Section~\ref{sec:obstruction} we prove
$S_u\preceq_3 T_u^{\otimes12000}$. Fix $\kappa=100$.
At each crossing $D_u$ imposes equality of opposite symbols in $[2^u]$.

\paragraph{Three terms at each crossing.}
Take $C=1106$, $\delta=1/100$ and $N=u$ in \eqref{cross}.
Write $B=\sum_j2^{-h_j}R_j$, where the $R_j$ are the integral
contractions in \eqref{ringtensor}. For each entry choose the
integer $Z$ so that
\[
 2^{-Cu}D_u=B+Z+E,\qquad \|E\|_\infty\le2^{-2Cu}.
\]
Set
\[
 L_0=\sum_{h_j\ge Cu}2^{Cu-h_j}R_j,\quad
 L_1=2^{Cu}E,\quad
 L_2=2^{Cu}Z+\sum_{h_j<Cu}2^{Cu-h_j}R_j .
\]
Thus for all sufficiently large $u$ we have
\begin{equation}\label{eq:gridL}
 D_u=L_0+L_1+L_2,\qquad
 L_2\in 2\Z\ \text{entrywise},\quad
 \|L_1\|_1\le e_*=2^{-1100u},\quad
 \|L_0\|_1,\|L_2\|_1\le b=2^{8u}.
\end{equation}
Indeed $L_0$ has $1\le J\le2^{u/100}$ terms, inserting one
zero contraction if necessary.
Each $R_j$ is bounded by $2^{2u}$. For $h_j\ge Cu$ the
coefficient $2^{Cu-h_j}$ is at most one, so
\[
 \|L_0\|_1\le 2^{4u}J2^{2u},\qquad
 \|L_1\|_1\le 2^{4u}2^{Cu}2^{-2Cu}\le2^{-1100u}.
\]
For $h_j<Cu$ the coefficient $2^{Cu-h_j}$ is even.
Thus $L_2$ is even integral,
with $\|L_2\|_1\le2^{2u}+\|L_0\|_1+\|L_1\|_1\le2^{8u}$.
All three arrays are rational, with one common denominator
depending only on this fixed construction at $u$.

Given precision exponent $C'\ge1$ and power $n$, set
\[
 h=\lceil C'\rceil,\quad k=\lfloor n/h\rfloor+1,\quad
 g=\kappa h,\quad M=kg^2,\quad A=\lfloor M/100\rfloor+1 .
\]
Use a $g$ by $g$ array of crossings, one for each intersection
of a horizontal and a vertical line, with $k$ copies at each
site.
Contract by summing over common symbols on adjacent sides,
leaving the boundary symbols free.

With $D_u$ everywhere the symbols must be constant along
each line in each copy. Equal opposite boundary strings give
exactly one internal assignment, and all other data give none.
Group each $h$ consecutive parallel lines into one, and pad the
$n$ symbols of that line by fixed symbols on both ends to length
$hk$.
This is the restriction giving $S_u^{\otimes n}$.

Replace each copy by \eqref{eq:gridL} and take a scalar
$t/2^A$, $0\le t<2^A$ integral in the numerator, approximating
the fractional part of $\theta$ from below.
The error here is
at most $2^{-A}$, since the exact contraction is zero or one.

Fix the exact set $I$ of positions occupied by $L_2$ and
sum over the other two choices elsewhere. Since
\[
 L_2\in2\Z,\qquad L_0+L_1=D_u-L_2\in\Z
 \qquad\text{entrywise},
\]
the resulting contraction belongs to $2^{|I|}\Z$.
For $|I|\ge A$ it contributes an integer after scaling.

Among the remaining terms discard those with at least $A$
occurrences of $L_1$. For fixed boundary data each choice of
internal symbols determines a distinct tuple of local entries.
Dropping the matching conditions therefore bounds the absolute
sum by the product of the entrywise $\ell^1$ norms. Since $e_*\le b$
and $A>M/100$,
\[
 e_*^A b^{M-A}=2^{u(8M-1108A)}\le 2^{-3uM}.
\]
The total error modulo one is at most
\begin{equation}\label{eq:griderror}
 2^{-A}+3^M e_*^A b^{M-A}\le 2^{-M/100}+3^M2^{-3uM}
 \le \tfrac12 e^{-C'n}
\end{equation}
for large $n$, since $M\ge\kappa^2 C'n$.

\paragraph{The tensor at one site.}
First fix the counts $(k_0,k_1,k_2)$ at every site. Within a
site the $k_0$ copies of $L_0$ are expanded into their $J$ summands.
Record also the sum $P$ of their parameters $p$ in \eqref{ringtensor}.
A site with these counts and this $P$ is a linear image by separate
rational matrices of four equality tensors around its cycle.

In binary digits, the sum of their logarithmic sizes is at most
\begin{equation}\label{eq:gridbits}
 2uk_0+4u(k-k_0)+3k\log_2(J+1).
\end{equation}
Here the size in bits is the base-two logarithm of the
cardinality. Assign to each coordinate an index in $\{0,\ldots,J\}$,
zero for a coordinate outside $L_0$.
Store the index string identically
on the three edges of a spanning tree.
At each corner check
consistency and require that exactly $k_0$ symbols be nonzero
and their parameters sum to $P$. Every corner sees the whole
string, and each allowed string has a unique assignment on the tree.

For a fixed string $\nu$ put $H=\{i:\nu_i=0\}$. At the nonzero
positions concatenate the edge symbols in increasing order
of $i$, with lengths specified by $\nu_i$. The two pairs of
opposite edges then have respective loads $P,uk_0-P$ per
edge. Attach all the scalar coefficients at a single corner.
The other coordinates give one tensor on four index sets of
size $2^{u(k-k_0)}$, namely
\[
 \sum_{\substack{I\subset H\\ |I|=k_2}}
 \prod_{i\in I}L_2(x_i)\prod_{i\in H\setminus I}L_1(x_i),
\]
where $x_i$ comprises the four symbols at position $i$.

Route the four indices to
one corner along the cycle. Use equality of symbols at
the intermediate corner on the path of length two and
evaluate the arbitrary tensor at the receiving corner.
Each fixed tuple then has exactly one routing, with total
length $0+1+1+2=4$, giving the second term in \eqref{eq:gridbits}.
The chosen tree, routing
and order of the edge index sets are fixed independently of the
string.

There are at most
\[
 \big((k+1)^3(uk+1)\big)^{g^2}
\]
choices of the records on the whole grid. For every retained
choice the total load in binary digits is bounded by
\[
 2uM+2u(2M/100)+3M(1+u/100)\le 2.08uM
\]
for $u\ge300$, since the total number of exceptional coordinates is
less than or equal to $2M/100$.

\paragraph{Placing the indices.}
Write $\lambda(a,b)=((a+b)/2,(a-b)/2)$ and
$\Lambda=\lambda([-2\kappa,2\kappa]^2\cap\Z^2)$.
In the following description coordinates of indices are given
\emph{before} applying $\lambda$.
For horizontal lines mark
$(i+j,i-j-1)$ and for vertical lines mark $(i+j,j-i)$, where
$i=0,\kappa$ and $0\le j<\kappa$.

The two ends have distance
$\kappa$.
At a horizontal side symbol with abscissa $r$
and line number $s$ use the pair
$(2r+2s+1,2r-2s-1)$.
At a vertical side symbol with ordinate
$r$ and line number $s$ use $(2r+2s+1,2s+1-2r)$.
Here $0\le r\le g$ and $0\le s<g$.
Replace each coordinate $a$ by
\[
 \left\lfloor\frac{a+2j_0}{2h}\right\rfloor ,
 \qquad j_0\in\{0,\ldots,h-1\}.
\]
Indeed the unrounded integer coordinates $a$ lie between
$-2g+1$ and $4g-1$. Thus the rounded coordinates lie in
$[-\kappa,2\kappa]$, giving indices in $\Lambda$ after applying $\lambda$.
For the crossing in column $r$ and line $s$, put
$A_0=2r+2s+1$, $B_0=2r-2s-1$. The four sides in cyclic order
have coordinates
\[
 (A_0,B_0),\quad(A_0,B_0+2),\quad
 (A_0+2,B_0+2),\quad(A_0+2,B_0).
\]
For either varying coordinate $a$, the residues of $a+2j_0$
modulo $2h$ run through the odd residues once. Only the
residue $2h-1$ gives a change of the rounded coordinate
on adding two, and then the change is one.

Thus for each cycle edge $e$ the rounded endpoints $v_e,w_e$
satisfy $\mathbb E_{j_0}|v_e-w_e|=1/(\sqrt2 h)$ by the scaling
of $\lambda$. For any fixed record choice and edge weights
$b_e\ge0$, linearity of the average gives one common $j_0$ with
\[
 \sum_e b_e|v_e-w_e|\le \frac1{\sqrt2 h}\sum_e b_e .
\]
The shift may differ between record choices and introduces
no extra summation.
At $r=0,g$ write $s=hj+d$, $0\le d<h$. For a horizontal
symbol the two offsets from the mark are
\[
 \left\lfloor\frac{2d+1+2j_0}{2h}\right\rfloor,\qquad
 1+\left\lfloor\frac{-2d-1+2j_0}{2h}\right\rfloor .
\]
Both are in $\{0,1\}$. For a vertical symbol both offsets
equal the first of these. Since $\lambda$ scales lengths
by $1/\sqrt2$, the distance is at most $1$, in particular at most $3$.

Join it to the mark by an equality
of size $2^{ku}$.
All contractions of side symbols can now
be performed within individual indices.

Use weights equal to the natural logarithms of the cardinalities. If $hk\le1.01n$, the total weighted distance including
the boundary is at most
\[
 \frac{2.08uM\log2}{\sqrt2 h}+12gku\log2
 \le un(1.5\kappa^2+13\kappa)\log2 .
\]

For each ordered pair of distinct indices $v,w$ combine all its
index sets into one of size $B_{vw}$. It requires at most
$\lceil |v-w|\log B_{vw}/u\rceil$ copies of the corresponding
summand of $T_u$. A local restriction to the required number
of symbols suffices. At equal indices the matching sum is local.
The direct sum defining $T_u$ permits restriction of each copy
to its chosen ordered pair at all vertices. The number of copies
needed is at most
\[
 n(1.5\kappa^2+13\kappa)\log2+|\Lambda|^2
 =16300n\log2+|\Lambda|^2\le12000n
\]
for large $n$, since $\log2<7/10$. Fix a nonzero entry in each
unused copy.

\paragraph{Uniformity in the precision.}
Each resulting rational contraction can be written with common
denominator and integer coefficients bounded in absolute value
by $\exp(O_u(M))$.
Indeed clear a fixed denominator at each
of the $M$ copies, attaching the scalar to one corner.

The
exceptional sums involve at most $2^k$ products per site.
All remaining consistency tests and coordinate restrictions
are zero-one arrays.
Grouping and summing the internal indices
introduces at most $\exp(O_u(M))$ choices by the total load
and the number of side symbols.

This bounds the entries of each
local matrix after contraction, with the scalar denominator
$2^A$ also allowed.

For an integer matrix $U$ at a vertex write
$U=\sum_{j=0}^{O_u(M)}2^j U_j$, taking the binary digits
of $|U|$ entrywise with their original signs. Thus
$U_j$ is a sign matrix. Expanding over the fixed vertex set
requires $(1+M)^{O_u(1)}$ terms per record. Each sign
contraction of $T_u^{\otimes12000n}$ is integral and bounded
entrywise by $\|T_u\|_1^{12000n}$. We may therefore reduce
each resulting scalar modulo one.
By the count of records and $M=\kappa^2kh^2$, the logarithm of the
term count before scalar truncation is
\[
 O_u\bigl(h^2\log(2+k)+\log(2+M)\bigr)=O_u(M).
\]
Let $R$ be this count, including a zero term if necessary to have
$R\ge1$. Replacing each scalar by its first $d$
fractional binary digits gives at most $dR$ terms with
error at most $2^{-d}R\|T_u\|_1^{12000n}$. Take
\[
 d=\left\lceil\frac{\log(2R)+12000n\log\|T_u\|_1+C'n}{\log2}
   \right\rceil=O_u(M)
\]
using $M\ge\kappa^2 C'n$. The error is at most $e^{-C'n}/2$.
For $n\ge A_\eta(C')^3$ with $A_\eta$ large,
$hk\le1.01n$ and the logarithm of the final count is at most
$\eta n$.

Indeed $hk\le n+h$, $h\le2C'$ and $M=O(nC')$. Hence
\[
 \frac{\log(dR)}n\ll_u\frac{(C')^2\log(2+n)}n
 \le A_\eta^{-2/3}\frac{\log(2+n)}{n^{1/3}}.
\]
The right side tends uniformly to zero as $A_\eta$ increases.
Together with \eqref{eq:griderror} this proves
$S_u\preceq_3 T_u^{\otimes12000}$, as asserted.

\section{The rank argument behind finite incompatibility}\label{sec:rankline}\label{part:72}
In this section we prove that the two graph assertions of
Section~\ref{sec:obstruction} are incompatible. We compare
the ranks of two successive modifications of a matrix product.
At one end of the dyadic expansion we discard integers modulo
$\Z$. At the other, successive truncations bound the error.

\subsection{Truncated dyadic evaluation}\label{part:73}
The cut in Section~\ref{part:74} requires a truncation
at every index. A monomial $X^e$ survives through step $i$
precisely when $0<d_j(e)\le H_j$ for all $j<i$, where
$d_j(e)$ is the partial sum of its exponents.

Use the Laurent ring $\mathcal A=\Z[X_j^{\pm1}:j\ge0]$.
Write $\mathcal A_i$ for the subring on indices $0\le j<i$.
Fix positive $D$, nonnegative integers $s,\Delta$ and a sequence
$H_j\in\N$. For $f=\sum_e a_e X^e$ put
\begin{align*}
 d_j(e)&=\sum_{u=0}^j e_u,\qquad d(e)=\sum_u e_u,\qquad
 |e|_1=\sum_u|e_u|,\\
 \|f\|_D&=\sum_e|a_e|2^{|e|_1/D},\qquad
 \operatorname{ev}(f)=\sum_e a_e 2^{-d(e)},\\
 [f]_i&=\sum_e a_e2^{-d(e)}
   \prod_{j<i}\one_{0<d_j(e)\le H_j}.
\end{align*}
The norm is submultiplicative by $|e+e'|_1\le |e|_1+|e'|_1$.
Brackets are additive.

\begin{lemma}[Change of truncation]
For\label{res:snetjump} $f\in\mathcal A_{i+1}$,
\begin{equation}\label{eq:truncjump}
 \operatorname{dist}([f]_i-[f]_{i+1},\Z)\le 2^{-H_i}\|f\|_D .
\end{equation}
If $f\in\mathcal A_i$, $i\ge1$ and $H_{i-1}\le H_i$, then
$[f]_i=[f]_{i+1}$.
\end{lemma}
\begin{proof}
Indeed $d_i(e)=d(e)$ on this support. The deleted terms
with $d(e)\le0$ are integral and all others have $d(e)>H_i$.
This allows the fresh variable $X_i$. On the smaller support
$d_i=d_{i-1}$, so the preceding truncation already imposes the
new condition when $H_{i-1}\le H_i$.
\end{proof}

Take a nonnegative integral height $h$ and put $\rho_i=2(2Dh+1)^i$. We compare rational
matrices $A,B$ of the same shape by writing $A\sim_{k,R} B$ if
there is a rational matrix $E$ such that
\begin{equation}\label{eq:lineerr}
 \operatorname{rank} E\le R,\quad |E|_\infty\le k2^{h+1},\quad
 \max_{x,y}\operatorname{dist}(A_{xy}-B_{xy}-E_{xy},\Z)
 \le 2k2^{-s}.
\end{equation}
Here and below the matrix norm is the maximum absolute entry.
The sizes $(k,R)$ add under composition, by using $E_1+E_2$.

\paragraph{Changes tested in a surrounding contraction.}
For $\Phi,\Phi':Z\times T\times T\to\mathcal A$, all index sets
finite, write $\Phi\xrightarrow{i,k,c}\Phi'$ if
\begin{equation}\label{eq:linechange}
 \left[\sum_{z,a,b} L_{xy}(z,a,b)\Phi(z,a,b)\right]_i
 \ \sim_{k,\,k\rho_{i+k}q|T|2^{-\Delta}}\
 \left[\sum_{z,a,b} L_{xy}(z,a,b)\Phi'(z,a,b)\right]_{i+k}
\end{equation}
as matrices in $x,y$, for every test of the following kind.
For each $x,y$ require
\[ L_{xy}(z,a,b)\in\mathcal A_i,\qquad \sum_{z,a,b}\|L_{xy}(z,a,b)\|_D\le2^c.\]
In both arrangements
\[
  (x,a)\mid(y,z,b),\qquad (x,z,a)\mid(y,b),
\]
$L$ is a sum of at most $q$ products of a function of the left
indices and a function of the right indices, over $\mathcal A$.
All $q\ge0$ and all finite sets of first and second indices are allowed.

The lengths of the two product expansions are bounded
separately. The factors in the expansions need not be the same.
Substitution of $z=r(z')$ amounts to summing a test over
fibers. We shall also need the following more general rule.
\begin{lemma}[Substitution in a contraction]
Given\label{res:netsubstitution} $\Phi,\Phi'$ as in \eqref{eq:linechange}, form
\[
 (z',(u,a),(v,b))\longmapsto
 \sum_\lambda M(z',u,v,\lambda)
               \Phi(r(z',u,v,\lambda),a,b)
\]
and the same expression with $\Phi'$.
If $u,v\in T'$,
$M\in\mathcal A_i$ entrywise and
$\sum_\lambda\|M(z',u,v,\lambda)\|_D\le 2^m$, the original
change with size parameter $c+m$ gives this change with $c$.
\end{lemma}
\begin{proof}

For an outer test $L$ define
\[
 \widetilde L_{xy}(z,a,b)=
 \sum_{r(z',u,v,\lambda)=z}M(z',u,v,\lambda)
                 L_{xy}(z',(u,a),(v,b)).
\]
Then $\widetilde L$ takes values in $\mathcal A_i$. The fibers
partition the summation set, so
\[
 \sum_{z,a,b}\|\widetilde L_{xy}(z,a,b)\|_D
 \le\sum_{z',u,v,a,b}\|L_{xy}(z',(u,a),(v,b))\|_D
                \sum_\lambda\|M(z',u,v,\lambda)\|_D
 \le2^{c+m}.
\]
For one product $F(x,u,a)G(y,z',v,b)$ of the first expansion,
the induced contribution is
\[
 \sum_{u\in T'}F(x,u,a)
 \left(\sum_{z',v,\lambda}\one_{r(z',u,v,\lambda)=z}
 M(z',u,v,\lambda)G(y,z',v,b)\right).
\]
For the other expansion keep $v$ fixed and put the sum over
$z',u,\lambda$ in the left factor. Both lengths are at most
$q|T'|$, giving $q|T'||T|$ in \eqref{eq:linechange}.
In particular one may adjoin an identity
matrix to a scalar change without increasing the size in $c$.
\end{proof}

\subsection{Cutting a line}\label{part:74}
Cutting the product at a single cell separates the left
and right variables. We estimate the rank of the resulting
difference after the truncation of Section~\ref{part:73}.

Use a state set $S$, a common index $\gamma\in\Gamma$ and $L$
cells. At each cell $j=0,\ldots,L-1$ choose a bijection
$S\to O\times T$, $u\mapsto(o_j(u),t_j(u))$. Consider
\begin{align}
 P(\Phi)_{xy}
 &=\sum_{\gamma,u_0,\ldots,u_L}
   A(\gamma,x,u_0) B(\gamma,y,u_L)
   \prod_{j<L}\Phi_j(z_j,t_j(u_j),t_j(u_{j+1})),
   \label{eq:lineprod}\\
 z_j&=r_j(\gamma,o_j(u_j),o_j(u_{j+1})).\notag
\end{align}
Here $A,B$ include any fixed monomial weight. In particular, if
$A=X_0^h A_0$ with $\|A_0\|_D\le1$ entrywise and
$A_0\in\mathcal A_i$ entrywise, then $i\ge1$ and $m\ge h/D$
suffice for the support and norm conditions on $A$ below.
We take $g,m\ge0$.
\begin{lemma}[Successive substitutions in the bracket]\label{lem:cutline}
Assume
\[
 \max\{|\Gamma|,|S|\}\le2^g,\qquad
 (L+2)(g+m)\le c,\qquad \Phi_j\xrightarrow{i+jk,k,c}\Phi'_j
 \quad(0\le j<L).
\]
The entries of $A,B,\Phi_j$ lie in $\mathcal A_i$ and those of
$\Phi'_j$ in $\mathcal A_{i+(j+1)k}$, all of norm $\le2^m$. Then
\[
 [P(\Phi)]_i\sim_{Lk,\,Lk\rho_{i+Lk}|\Gamma||S|2^{-\Delta}}
 [P(\Phi')]_{i+Lk}.
\]
\end{lemma}
\begin{proof}
Replace cells in increasing order.

Before the $j$th change,
contract the two pieces up to the exposed states, obtaining
$A_j(\gamma,x,u_j)$ and $B_j(\gamma,y,u_{j+1})$. Temporarily take
$z=(\gamma,o,o')$ as the entire external index. The test is
\[
 A_j(\gamma,x,(o,a))B_j(\gamma,y,(o',b)),
\]
using the $j$th bijection.
In the first arrangement sum over
fixed $(\gamma,o)$ with equality indicators on the right.
In the
second sum over $(\gamma,o')$ with indicators on the left.
Thus $q=|\Gamma||O|$ works and $q|T|=|\Gamma||S|$.

Indeed the left contraction contains only the end weight and
cells $\Phi'_l$ with $l<j$, hence lies in
$\mathcal A_{i+jk}$. The right contraction uses the other
end weight and the original cells with $l>j$, hence lies in
$\mathcal A_i$. This support bound holds before summing
over the fibres of $r_j$. On expanding the test and summing
also over $o,o',a,b$, each assignment of
$\gamma,u_0,\ldots,u_L$ occurs once. There are $L-1$ cell
factors and two end factors. Thus the absolute sum is at most
\[
 |\Gamma||S|^{L+1}2^{(L+1)m}
 \le 2^{(L+2)g+(L+1)m}\le 2^c.
\]
Substitution by $r_j$ uses a singleton extra state and the
constant coefficient $1$ in Lemma~\ref{res:netsubstitution}.
If $E_j$ is the error matrix for this change, the successive
bracket differences telescope. For $E=\sum_{j<L}E_j$ we have
\[
 |E|_\infty\le Lk2^{h+1},\qquad
 \max_{x,y}\operatorname{dist}\big(
 [P(\Phi)_{xy}]_i-[P(\Phi')_{xy}]_{i+Lk}-E_{xy},\Z\big)
 \le2Lk2^{-s}
\]
by summing the nearest integers in \eqref{eq:lineerr}. The rank
contribution is at most
\[
 k|\Gamma||S|2^{-\Delta}\sum_{j<L}\rho_{i+(j+1)k}
 \le Lk\rho_{i+Lk}|\Gamma||S|2^{-\Delta}.
\]
\end{proof}

\subsection{The diagonal comparison}\label{part:75}
Two applications of Section~\ref{part:74} give a rational
matrix $E$ of small rank approximating $\tfrac12 I_N$ modulo $\Z$.
We obtain a lower bound for its rank by separating the $2^N$
sums of the form $\sum_{x\in A} e_x^* E$ for $A\subseteq S$.

Set $N=2^n=|S|$, and let $x,y$ range over $S$. Take
\[
 i=1+k_0,\qquad j_*=i+Lk_1,\qquad r=j_*+1+Lk_2 .
\]
Assuming both assertions of Section~\ref{sec:obstruction},
we will construct the following data. The simultaneous
choice of numerical parameters is in
Section~\ref{sec:simscales}.
\begin{enumerate}
\item A line \eqref{eq:lineprod} with three lists of cells
$F_j,M_j,B_j$ and changes
\[
 F_j\xrightarrow{i+jk_1,k_1,c_1'}M_j,\qquad
 M_j\xrightarrow{j_*+1+jk_2,k_2,c_2'}B_j.
\]
Here $F_j,M_j$ are scalar cells multiplied by $\one_{a=b}$.
The hypotheses on support, norm and $c$ of Lemma~\ref{lem:cutline}
hold separately for the two passes, with bounds $m_1,m_3$,
respectively. Moreover $H_{j_*}=h\ge (L+2)(g+m_3)+s$.
\item The line can be chosen so that, with $I_N$ the identity,
\begin{equation}\label{eq:diaglinetest}
 [P(B)]_r+\tfrac12 I_N \sim_{k_0,0} [P(F)]_i.
\end{equation}
\item The parameters satisfy
\begin{equation}\label{eq:rankmargin}
 64rN\le 2^s,\qquad
 4r(2Dh+1)^r|\Gamma|(h+r+n+9)<2^\Delta.
\end{equation}
\end{enumerate}
There is a choice of order implicit in the second assertion.
First fix the final cells. Construct a single function $U$
of a line description $\delta$ and two states $x,y$ such that
\[
 [X_0^h U(\delta,x,y)]_1
   =\tfrac12\one_{x=y}+[P_\delta(B)_{xy}]_r .
\]
The universal simulation of $U$ gives a line with the initial
cells. Now choose $\delta$ describing that very simulator. In its
test inequality concentrate the test on $(\delta,x,y)$ with
weight $X_0^h$. The norm size is $2^{h/D}$ and the error is
$2k_0 2^{-s}$ modulo $\Z$. Absorbing $X_0^h$ into the left end
gives \eqref{eq:diaglinetest}. In particular the
right side uses no rank correction at this step.

\begin{proposition}[Incompatibility of the two rank estimates]
Under\label{prop:rankcontradiction} the two families of changes and the bounds in the first assertion,
\eqref{eq:diaglinetest} and \eqref{eq:rankmargin} cannot both hold.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:cutline} first to $F,M$ and then to
$M,B$. The first application puts every $M_j$ in
$\mathcal A_{i+(j+1)k_1}\subseteq\mathcal A_{j_*}$.
The end factors belong to $\mathcal A_i$. Thus
$P(M)_{xy}\in\mathcal A_{j_*}$, and the second set of norm
bounds gives
\[
 \|P(M)_{xy}\|_D
 \le|\Gamma||S|^{L+1}2^{(L+2)m_3}
 \le 2^{(L+2)(g+m_3)}\le2^{H_{j_*}-s}.
\]
Lemma~\ref{res:snetjump} bounds the change from $j_*$ to $j_*+1$
by $2^{-s}$ modulo $\Z$, without any ordering of the two
successive truncation heights.
On adding the two comparisons, the jump and \eqref{eq:diaglinetest},
the endpoint terms cancel. Since $k_0+Lk_1+Lk_2=r-2$ and
$\rho_j\le\rho_r$ for $j\le r$, the sum $E$ of the rational
corrections satisfies
\begin{align*}
 \operatorname{rank} E&\le 4r(2Dh+1)^r|\Gamma|N2^{-\Delta},
 &|E|_\infty&\le 2^{h+1+r},\\
 \operatorname{dist}(E_{xy}-\tfrac12\one_{x=y},\Z)
 &\le 2r2^{-s}\le (16N)^{-1}.
\end{align*}

For $A\subseteq S$ put $v_A=\sum_{x\in A}e_x^*E$. If
$y\in A\triangle B$, then
\[
 \|v_A-v_B\|_\infty
 \ge\operatorname{dist}((v_A-v_B)_y,\Z)
 \ge\tfrac12-\frac{|A\triangle B|}{16N}>\tfrac14.
\]
The $2^N$ vectors belong to the ball of radius $N2^{h+1+r}$
in the image of $E^{\mathsf t}$, identifying covectors with vectors.
Compare the sum of the volumes of the disjoint balls of radius
$1/8$ there with the volume of the ball of radius $N2^{h+1+r}+1/8$.
The rational and real ranks agree, whence
\[
 2^N\le(1+8N2^{h+1+r})^{\operatorname{rank} E},
 \qquad N\le(h+r+n+9)\operatorname{rank} E .
\]
Indeed the ratio of the two radii is at most $2^{h+r+n+5}$,
and equality of the ranks follows by testing nonzero minors.
The upper rank estimate would therefore give
\[
 1\le(h+r+n+9)\,4r(2Dh+1)^r|\Gamma|2^{-\Delta}<1
\]
by \eqref{eq:rankmargin}.
\end{proof}

\subsection{Writing the simulator as a line}\label{sec:writeline}\label{part:76}
To obtain the product of Section~\ref{part:75}, divide the
state into $L$ blocks. At cell $j$ we distinguish block $j$
and carry the remaining $L-1$ blocks unchanged.
A binary digit belongs to $\mathbb F_2$. Put
\[
 G=\mathbb F_2^t=G'\oplus W,\qquad
 W=\mathbb F_2\times W_0,\quad W_0=\mathbb F_2^\ell,\quad
 P_0=[L]\times[\pi].
\]
An input at each $g\in G$ consists of $W\times(P_0\sqcup[d])$
binary digits. Transpose the two $W$ indices by
\[
 w_{(g',v),p}(j)=u_{(g',j)}(v,p).
\]
The $P_0$ words split into two states $x,y$ by $j=(0,j')$ and
$j=(1,j')$. The other $d$ words per site are the transposed
description. The inverse transposition therefore recovers
$(\delta,x,y)$ with the $d$ description columns in their original
order. In particular
\begin{equation}\label{eq:linexy}
 x=y\ \Longleftrightarrow\
 u_g(v,p)=u_{g+(0,(1,0))}(v,p)
 \quad(g\in G,\ v\in W,\ p\in P_0).
\end{equation}

Sum over the admissible $\kappa\in\{0,1\}^{G\times[k]}$.
For each $\kappa$ the summation rule assigns a copy of $E$
to each $(g,j,a)\in G\times[L]\times A_0$. Its arguments
are control digits and a family of words in $\{0,1\}^W$
indexed by $A_1$. Each word coordinate is zero or refers
to one source in the disjoint sets
\[
 (g,p)\ (p\in P_0),\qquad (g,i,\pm)\ (i\in[d_1]),\qquad
 (g,a)\ (a\in[d]).
\]
Each source occurs at most once. All sources in the first
and last sets occur. The two indices $(g,i,\pm)$ occur
together or are both absent. They represent the same
internal word $Y_{g,i}$. If $z_{gja}$ denotes the arguments
of the copy at $(g,j,a)$, the value for $\kappa$ is
\[
 \sum_Y\prod_{(g,j,a)\in G\times[L]\times A_0} E(z_{gja}),
\]
where unused words are set to zero. Call the cell using a
source its destination. Each destination receives at most
$(\pi+1)|G|$ state words.

For each destination array on state words use an injection
\begin{equation}\label{eq:router}
 \psi:G\times P_0\longrightarrow
          G\times(P_0\sqcup[R])
\end{equation}
whose ordinary outputs have first port index equal to the
destination. The $R$ extra ports per site can receive any
destination. A routed array is zero off the image.
Section~\ref{sec:router} constructs the injection from
the destinations, independently of the routed binary digits.

Take
\[
 \begin{split}
 S&=\{0,1\}^{G\times P_0\times W_0},\qquad
 n=2^{t+\ell}L\pi,\qquad d_* = R+d_1+d,\\
 \Gamma&=\{0,1\}^{G\times([k]\sqcup([d_*]\times W))},\qquad
 \log_2|\Gamma|=2^t(k+2^{\ell+1}d_*).
 \end{split}
\]
The extra entries of $\gamma$ hold the overflow words, $Y$, and
the transposed description. At the left end test acceptance, the
zeros for unused $Y$, agreement with the description, and the
routing of $x$ to $u_0$ and the first halves of the overflow.
At the right end test the routing of $y$ to $u_L$ and the
second halves. Include $X_0^h$ at the left.

At cell $j$ expose block $j$ of each neighboring state as $o_j$
and take the other $L-1$ blocks in order as $t_j$.
Test equality of these remaining blocks. The two exposed blocks
provide the first and second halves of the ordinary routed words
for destination $j$. The remaining source words for this cell
are read from $\gamma$ using their destinations.

\paragraph{A single function for all cells.}
The external index $z$ records the controls, the words available
at the cell, and a list of records.
There is one record per word
coordinate and one per possible supply, including \emph{both} names of
each $Y$.

A record consists of two binary digits indicating activity
and side, followed by a source identifier of $2t$ digits.
The site uses $t$ digits, and the type and index together
use $t$ digits under the assumption $L\pi+2d_1+d\le2^t$.
For the records produced by the rule, active coordinates
have side $+$ and active supplies side $-$. Set the side digit
and identifier of an inactive record to zero.

For ordinary ports use
the inverse on the image of $\psi$, and for overflow use that
inverse only at the destination.
Set each inactive word coordinate of a copy of $E$ equal to
zero. Retain the underlying words of all supplies in $z$,
including inactive ones. The pairing test ignores them when
inactive. This convention also specifies $z$ when the cell
is subsequently changed.
For each active name $a$ let $J_a^\pm$ be the sets of
active occurrences on the two sides. Impose
\[
 |J_a^+|=|J_a^-|=1,\qquad
 u_i=u_j\quad(i\in J_a^+,\,j\in J_a^-),
\]
where $u_i$ is the word at occurrence $i$. Denote the indicator
of these conditions by $\mathcal P(z,\xi)$, where $\xi$ consists
of the words at the coordinate positions $C=G\times A_0\times A_1$.
If $E_{ga}(z,\xi)$ uses the indicated controls and coordinate
words at $(g,a)$, put
\[
 F(z)=\sum_{\xi\in(\{0,1\}^W)^C}
 \mathcal P(z,\xi)
 \prod_{\substack{c\in C\\c\ \mathrm{inactive}}}\one_{\xi_c=0}
 \prod_{g,a}E_{ga}(z,\xi).
\]
For an admissible rule output, every active coordinate has a
unique supply by injectivity of the source assignment. Thus
exactly one $\xi$ passes the tests. For arbitrary $z$ the
two sides of a pair could both be coordinates.

\begin{lemma}[Splitting the initial product]
For\label{res:snetsplit} the injection and summation rule above, set
$F_j(z,a,b)=F(z)\one_{a=b}$. Then the initial product equals
the prescribed sum of products of $E$ with weight $X_0^h$,
and $F$ satisfies \eqref{eq:linenorm}.
\end{lemma}
\begin{proof}
Fix $\delta,x,y$ and an admissible $\kappa$. Write
$(x^\psi,x^\circ)$ and $(y^\psi,y^\circ)$ for the ordinary
and overflow arrays obtained by routing the two halves.
The end tests fix the overflow in $\gamma$ to $(x^\circ,y^\circ)$
and the description to the transpose of $\delta$.
Given $Y$ with the prescribed zeros, this determines $\gamma$.
Equality of the unexposed blocks determines all states by
\[
 u_s[j]=
 \begin{cases}
 x^\psi[j]&0\le s\le j,\\
 y^\psi[j]&j<s\le L.
 \end{cases}
\]
Conversely these states satisfy all the equality tests.
At each cell the unique assignment of the coordinate words
therefore gives
\[
 P(F)_{xy}
 =X_0^h\sum_{\kappa\ \mathrm{admissible}}
 \sum_{Y\,:\,Y_{\mathrm{unused}}=0}
 \prod_{g,j,a}E(z_{gja}).
\]
In particular
\begin{equation}\label{eq:linenorm}
 \sup_z\|F(z)\|_D
 \le 2^{\,2^t|A_0|(|A_1|2^{\ell+1}+m_E)}
 \quad\text{if}\quad \sup_v\|E(v)\|_D\le2^{m_E}.
\end{equation}
Indeed, even when the external records do not come from a
rule, there are at most $2^{2^t|A_0||A_1|2^{\ell+1}}$
assignments of $\xi$. Each contributes at most
$2^{m_E2^t|A_0|}$ by submultiplicativity.
\end{proof}

\subsection{Evaluating a description}\label{sec:evalprogram}\label{part:77}
To evaluate the family of products in Section~\ref{sec:writeline}
we count columns of binary digits and factors separately.
In particular we must account for translations of the arguments.
A translation invariant sum on $G$ of size $u$ has at most
$u$ auxiliary binary digit columns and $u$ factors per site.

It sums over
all auxiliary arrays the product of the factors at all sites.
Each argument of a factor at $g$ is a specified column at
$g+v$ for some fixed $v$.
Allowed factors are arbitrary functions
of three binary digits with values in $\{0,\pm1\}$ and the following
table factors.

A table of arity $a$ specifies an index $j$ and
outputs $(\sigma,e)$ with $\sigma\in\{0,\pm1\}$, $|e|\le D$.
The factor is $\sigma X_j^e$ or $1$, selected by a control binary digit.
Unary transformations of the arguments are allowed.

We call a sum ordinary if it uses no tables.
A family of sums has
$\alpha$ parameter columns if it is obtained from one such sum by
fixing $\alpha$ input columns to arrays depending on the family
member.
There is also an ordinary version without translation
symmetry, counting all binary digits summed over and all factors globally.

For $b:\{0,1\}^j\to\{0,1\}$, $j\le2$, substitution amounts to
\[
 H(b(x))=\sum_{y=0}^1\one_{\{y=b(x)\}}H(y).
\]
The indicator involves at most three variables. Iteration permits
any composition of such functions, including equality tests,
without a positivity assumption on $H$.

\begin{lemma}[Translation invariant evaluation]
Assume\label{res:netpermutation} $10^8\le t$ and $1\le X\le 2^t$.
A family of ordinary sums of
global size $X2^t$ with fewer than $X$ input columns can be
evaluated with size $Xt^4$ and $Xt^2$ parameter columns on $G$.
\end{lemma}
\begin{proof}
Allocate $X$ factor positions and $X$ auxiliary binary digits per
site.

Pad the factor list with ones.
Pin each unused
auxiliary binary digit by a unary test with a fixed binary parameter,
allowing another $X$ tests per site for this purpose.
Make three occurrence digits for each factor, including the
constant factors used for padding. Give every missing argument
the same fixed zero input, supplied by one parameter column.

On the set of input, auxiliary and occurrence
positions take a permutation cycling each variable through its
occurrences, including its own position.
Equality with the permuted
array forces exactly the desired copies.

The sign at a factor is
chosen by its eight values supplied as parameters, using
two binary digits per entry.

Pad the number of positions per site to a power of two at most
$16X$, using fixed zeros and extending the permutation by fixed
points.
On $m$ binary coordinates we use the Bene\v{s} construction
\cite{benes} in the recursive form of \cite[Theorem~10.9.1]{llm}. Every permutation is realized by switches in
the coordinate order $1,2,\ldots,m,m-1,\ldots,1$.

Indeed join each input pair differing
in the first binary digit to the output pairs of its two members.
Each input pair and each output pair is incident to two
edges, counted with multiplicity. The resulting bipartite
multigraph is a union of even cycles, including cycles of
length two. Color alternate edges $0,1$. The first switch
sends each member to the half specified by its color and
the last switch restores its target digit. In each half the
remaining assignments are bijective on the other $m-1$
digits, so induction applies. A single digit needs one switch.

For a permutation fixed by the family member, prescribe one
binary parameter at each output of each switch, with the
same choice at both outputs (exchange or leave fixed).
With the site digits as the first $t$ coordinates, the
partner at a switch is read at $g+e_i$ in the same column
or at $g$ in a fixed partner column. Thus no translation
depends on a switch parameter. For each assignment to the
original variables the occurrence digits are uniquely determined
by equality around each cycle. All intermediate digits are
then forced by the starting array. A variable with no
occurrences has a singleton cycle, so if it was summed in
the original expression it still contributes its original
factor of two. Only the extra variables used for padding are pinned.
There are at most $5X+1$ positions per site before padding,
so $m\le2t+4$. Even with $16X$ positions per site the number
of switch parameters is at most $16X(4t+7)$. A selection
between $a$ and $b$ with digit $e$ uses three binary functions,
\[
 (a\land\neg e)\lor(b\land e).
\]
For each sign use two trees of seven selections and one
ternary factor reading their outputs. Including $16X$ sign
parameters, $X$ tests for unused digits with their parameters,
the zero input and the equality tests, this uses fewer than
$2000Xt$ parameter columns and $10^4Xt$ auxiliary columns
and factors per site.

In particular, for a graph indicator and any function $H$,
\[
 \sum_y\one_{y=f(x)}H(x,y)=H(x,f(x)).
\]
Thus substitution has multiplicity one even for a signed
representation of the indicator.
\end{proof}

\paragraph{Evaluation before truncation.}
For a summation rule as above require that the graph of its control
function have an ordinary sum of global size $X2^t$.
Its values specify the indicator of admissibility, the controls,
the coordinate indices and the destination of each source.
An indicator records whether each index or destination occurs.
For inadmissible $\kappa$ all entries vanish.

Write $b_0$ for the binary digit length used for
destinations, $L\le 2^{b_0}$, $b_0\le t$.
Assume that routing
$K$ binary digits per word by \eqref{eq:router}, including the test that
unused outputs are zero, has an ordinary translation invariant
graph indicator of size
\[
 c L\pi(K+(t+1)^4)
\]
on valid destination arrays. We will only use this indicator
after imposing acceptance.

Let $J$ count the control and record binary digits per site in one cell,
excluding word contents. Explicitly, if each copy takes $a_0$
control binary digits, then
\[
 J=|A_0|a_0+(2t+2)(|A_0||A_1|+\pi+R+2d_1+d).
\]

\begin{lemma}[Size of the unweighted line]
Assume\label{res:neteval} $t\ge10^8$ and the preceding graph bounds for the
control function and routing.
Let the final cells, including the two arguments on the other
$L-1$ blocks, have size $s_B$ with $\alpha_B$ parameter columns each.
For
\[
 (k+L(J+1)+(c+1)(L\pi+1))t^5\le X\le2^t
\]
the family of unweighted final lines, indexed by summation rules, has
size and number of parameters bounded by
\begin{align}
 u&=20Xt^4+Ls_B+
 10^4\,2^\ell\big((c+\ell+L+1)L\pi+(\ell+2)d_*\big),
 \label{eq:progeval}\\
 \alpha&=3Xt^2+L\alpha_B.\notag
\end{align}
\end{lemma}
\begin{proof}
We count the operations for each long word separately to avoid an extra factor of $t$.

Write the control function as $(\varepsilon(\kappa),v(\kappa))$, where
$\varepsilon$ is the admissibility digit. Fix its corresponding output
argument to $1$ in the ordinary sum for the graph. This does
not increase the number or arity of the factors. Apply
Lemma~\ref{res:netpermutation} to the restricted indicator
\[
 \one_{(1,v)=(\varepsilon(\kappa),v(\kappa))}
 =\one_{\varepsilon(\kappa)=1}\one_{v=v(\kappa)} .
\]
Its input and output widths together are at most
$1+k+LJ+(b_0+1)(L\pi+2d_1+d)<X$.
Route the state source names, with presence and destination, by
the assumed indicator using $K=2t+b_0+1$ binary digits.
Use exactly the same injection for the contents below. Its
choice depends only on the destination array. Thus the
presence digit distinguishes a missing supply from a supplied
word whose digits all vanish.

Site names may be
supplied as $t$ parameter columns.
For each overflow port compare its
destination to the cell number.
For ordinary ports use the
already routed records and for the remaining supplies use the
destination outputs.

Copy the coordinate records from the controls.
Put $B=L\pi$, $U=LJ+B+1$ and $V=k+L(J+1)+(c+1)(B+1)$.
There are at most $L(R+2d_1+d)+B\le U$ supply records
to fill. Per record, a destination comparison takes at most
$4(b_0+1)$ binary operations. Copying the name with its
activity condition takes at most $2t+2$ further operations.
Including the coordinate records, the selection digits and
the outputs of the two calculations, the short part uses at most
\[
 Xt^4+cB(3t+1+(t+1)^4)+10^3(t+1)^2(V+U)
 \le 10Xt^4
\]
positions per site, since $U\le V$, $Vt^5\le X$ and $t\ge10^8$.
The parameter count is at most $Xt^2+t\le2Xt^2$.

To transpose the site index $v$ and the column index $j$,
exchange one pair of digits at a time. At digit $i$ read
the entry at
\[
 (v',j')=(v+\delta e_i,j+\delta e_i),\qquad
 \delta=v_i+j_i\in\mathbb F_2 .
\]
With the site parameter $v_i$ and constant $j_i$, each position
selects between its current value and the value in column
$j+e_i$ at the fixed translate $v+e_i$. Writing $v^{(i)},j^{(i)}$
for the indices read after $i$ stages, we have
\[
 (v^{(i)}_k,j^{(i)}_k)=
 \begin{cases}(j_k,v_k)&k\le i,\\(v_k,j_k)&k>i.\end{cases}
\]
Indeed the exchanges at different digits commute, and addition
of $v_i+j_i$ to both binary digits interchanges them. The
other site coordinates remain fixed. The $\ell+1$ stages use
at most $10(\ell+1)2^{\ell+1}(L\pi+d)$ operations.
Route the resulting state words using $K=2^{\ell+1}$, and test the
zeros on the unused internal words.

For fixed $\kappa,Y$ as in Lemma~\ref{res:snetsplit}, use the
same forced $\gamma$ and end states $u_0=x^\psi$, $u_L=y^\psi$.
With $z_j$ as in \eqref{eq:lineprod}, the unweighted sum is
\[
 \Phi=\sum_{\kappa\ \mathrm{admissible}}
 \sum_{Y\,:\,Y_{\mathrm{unused}}=0}
 \sum_{u_1,\ldots,u_{L-1}\in S}
 \prod_{j<L}B_j(z_j,t_j(u_j),t_j(u_{j+1})),
 \qquad X_0^h\Phi=P(B)_{xy}.
\]
Here the intermediate states must be summed in full since
$B_j$ need no longer impose equality of the unexposed blocks.
Each digit used several times corresponds to a single variable.
Apart from the short part and the two routing calculations, the internal
words and intermediate states account for the following counts per site,
\[
 \#\{\text{summed digits}\}=2^\ell((L-1)L\pi+2d_1),\qquad
 \#\{\text{unused-word conditions}\}\le2^{\ell+1}d_1.
\]
Including both end states and the overflow words, the
additional size per site is at most
$100\cdot 2^\ell(L^2\pi+d_*+L\pi)$.

The term $cL\pi(t+1)^4$ in the second routing is at most
$2Xt^4$. The remaining term $cL\pi\,2^{\ell+1}$, the
transposition and the last displayed count fit in the
$10^4\,2^\ell$ term of \eqref{eq:progeval}, since $d\le d_*$.
Adding $L$ copies of the cell gives \eqref{eq:progeval}.
All graph indicators use disjoint auxiliary variables.
For fixed $\kappa,v$ sum first over the private variables of
the restricted control indicator. Any term from the other
factors is multiplied by
$\one_{\varepsilon(\kappa)=1}\one_{v=v(\kappa)}$.
Hence values of the routing indicators on invalid inputs do
not enter, even if the control indicator is realized by
cancellation of signed terms. On accepted inputs the two
routing indicators force exactly one pair of output arrays.
\end{proof}

\subsection{Removing all Laurent weights}\label{sec:integerprogram}\label{part:78}
For every monomial retained in Section~\ref{part:73} we have
$0<d_{r-1}(e)\le h$ when $H_{r-1}=h$. Multiplication by $2^h$
thus gives an integer. We express it as an ordinary sum of
the kind considered in Section~\ref{sec:evalprogram}.

Suppose $H_0=H_{r-1}=h=h_0 2^t+1$, $r\ge1$, $H_j<2^w$
for all $j$. Let the tables in the final line use indices below
$r$ and let their number of distinct table types be $M$.
Write $a$ for the largest arity, padding shorter argument
lists. Choose $b,w$ so that
\begin{align*}
 M2^a&\le 2^b,\qquad 2D<2^b,\qquad
 u'=10^5(u+2^b)(b+1)^3,\\
 (u'+1)2^{b+t}+D&<2^w .
\end{align*}
If $\Phi$ denotes the unweighted line, then
\begin{equation}\label{eq:progint}
 \Psi=2^h[X_0^h\Phi]_r
\end{equation}
is an integer. Indeed, on a surviving monomial its power of two
is $h-d_{r-1}$, where the initial segment includes the initial $h$.
We describe an ordinary sum for it.

\paragraph{Table queries.}
At a site determine all signs and exponents by functions of binary variables.
A separate full table scan for each factor would multiply the
two large sizes.
For $m$ queries use $\lceil m/2^b\rceil$ batches, filling
all but possibly the last with $2^b$ queries.

Number the table types from zero. For type $i$ and argument
number $v<2^a$, use the $b$-digit address $2^ai+v$.
Adjoin all table entries to each batch. Put all padding
after the real records by a separate test of the record type,
so no address is reserved for padding. Among real records
sort by address, with the entry preceding all requests for
that address. Copy the
answer along the requests and undo the sorting permutation
on the answers.

The controls set disabled factors to sign $+1$ and exponent zero.
All of this takes at most $u'$ positions per site.
For details,
pad each list to $2^{b+1}$ by putting dummy entries last.
Batcher's bitonic sorting network \cite[pp.~309--310, Fig.~6]{batcher} uses
$(b+1)(b+2)/2$ comparison layers.

To recall the proof, recursively sort the halves in opposite
directions.
Merge by comparing opposite positions, sending minima
to the first half and maxima to the second, and recurse within
the halves.
For any threshold, the ones in the thresholded
bitonic list form a cyclic interval.

After comparison they form
cyclic intervals in the halves and either the lower half is all
zero or the upper half all one.
This proves the merge for every
threshold.
Encode the exponent by its sign and $b-1$ magnitude digits,
with positive sign at zero. This fits since $D<2^{b-1}$.
Use two digits for the sign of the factor and two for the type
of record (entry, request or padding). With the address this
gives at most $2b+4$ digits. Comparing the keys from the most significant
digit down takes at most $10(b+2)$ binary operations, keeping
the equality and strict order indicators. Interchanging both
records and undoing the interchange on the answers requires at
most $6(2b+4)+6(b+2)$ more, using three operations per output
digit. The total is below $500(b+1)$.

For the forward copy, reset the running answer at a table
entry and retain it at a request. Each request follows its
unique entry before the next address begins. Retain the
exchange digit of each comparison and apply the exchanges
in reverse order to the answers. Equal requests need no
tie breaking. The copies, including the final selection
by the controls, require at most $100(b+1)$ operations per
position. With $P=2^{b+1}\lceil m/2^b\rceil\le2(u+2^b)$
positions the count is bounded by
\[
 P\left(500(b+1)\frac{(b+1)(b+2)}4+100(b+1)\right)\le u'.
\]
The index of the exponent of each factor is fixed
before looking at the arguments.

\paragraph{Initial segment computation.}
For each assignment of the original summed digits retain
the signs as local factors. At each site and index sum the
positive and negative parts separately. In a column replace
three digits by two according to
\[
 a+b+c=s+2d,\qquad s,d\in\{0,1\}.
\]
Use the same reduction at a column whether or not some digits
have value zero. Indeed $s=a\oplus b\oplus c$ and
$d=(a\land b)\lor((a\oplus b)\land c)$, so the two output
digits are forced. Each replacement decreases the number of
positions by one. No carry of weight $2^w$ can be nonzero,
since each unsigned total is at most $u2^b<2^w$. Once at
most two digits remain per column,
zero padding and a single addition of width $w+2$ give the
total for that sign and index. The reductions consume at most
the initial number of digits, so the size per site is
$O(u'(b+1)+r(w+2))$.

For the totals over $G$, start with $v_0=v$ and use
\[
 v_i(g)=v_{i-1}(g)+v_{i-1}(g+e_i)
       =\sum_{a\in\langle e_1,\ldots,e_i\rangle}v(g+a)
 \quad(1\le i\le t).
\]
Indeed the two sums in the recursion run over disjoint cosets
of $\langle e_1,\ldots,e_{i-1}\rangle$ in
$\langle e_1,\ldots,e_i\rangle$. Thus
$v_t(g)=\sum_{a\in G}v(a)$ at every site.
For each index $j$ let $p_j,n_j$ be the resulting positive and
negative totals. Form
\[
 d_{-1}=h,\qquad d_j=d_{j-1}+p_j-n_j,
 \qquad 0<d_j\le H_j\quad(0\le j<r),
\]
testing the inequalities at every site. Every intermediate
partial sum has absolute value at most
$h+\sum_j(p_j+n_j)\le h+u2^{b+t}<2^{w+1}$,
so signed width $w+2$ suffices even for a rejected assignment.

\paragraph{Multiplicity.}
Supply the $t$ coordinate binary digits as parameters. Form
the conjunction of the $r$ acceptance tests and impose it
as a factor. On rejection use zero for the following count
so that all further operations remain defined. On acceptance
put $m=h-d_{r-1}$, so $0\le m\le h_0 2^t$.
At site number $v\in[0,2^t)$ allow exactly
\[
 \lfloor m/2^t\rfloor+\one_{v<m\bmod 2^t}
\]
of $h_0$ new binary digits to be free, forcing the remaining binary digits to zero.
The sum of these numbers is $m$.
A binary count can be converted
to the required string of initial ones in $O(h_0+w+t+1)$ elementary operations.

First compute $m'$ by adding the comparison digit
$\one_{v<m\bmod 2^t}$ to the quotient obtained by deleting
the lowest $t$ digits of $m$. The bound $0\le m'\le h_0$
allows us to retain $\lceil\log_2(h_0+1)\rceil$ digits.
Starting with the empty string, extend each initial segment
by both possible next digits, conjoining the corresponding
digit test. The resulting binary tree has fewer than
$4(h_0+1)$ vertices and gives all $\one_{\{m'=j\}}$.
Working downwards from $u_{h_0+1}=0$, form
\[
 u_j=\max\{u_{j+1},\one_{\{m'=j\}}\}=\one_{\{m'\ge j\}}
 \qquad(j=h_0,\ldots,1).
\]
For $h_0=0$ use the empty string.
The auxiliary
sum gives precisely $2^m$, proving \eqref{eq:progint}.
The elementary operation counts above are bounded by
\[
 10^5\big(u'(b+1)+r(t+r+1)(w+r+1)+h_0\big)
\]
per site, using at most $100$ elementary operations per binary digit for each addition,
comparison or conversion and including the original factors
and summed binary digits. The number of parameter columns is at most $\alpha+t$.

\paragraph{Closing the description.}
\begin{lemma}[A single sum for all rules]
Suppose\label{res:snetclose} the final cells are common to all summation rules,
$\alpha+t\le 2^{\ell+1}d$ and \eqref{eq:progsize} holds. There is
an ordinary sum $U$ of size at most $y$ without parameters such
that, on the arguments corresponding to each rule,
\[
 [X_0^h U]_1=\tfrac12\one_{x=y}+[P(B)_{xy}]_r .
\]
\end{lemma}
\begin{proof}
Write $\mathcal D(\mathcal R)$ for the $\alpha+t$ parameter columns
of a rule $\mathcal R$, including the site coordinates.
Choose a fixed injection of these columns into the
$2^{\ell+1}d$ description columns before transposition.
Let $\delta_{\mathcal R}$ be the extension of $\mathcal D(\mathcal R)$
by zeros, and let $\operatorname{pr}$ read the chosen columns. In the
ordinary sum replace the parameter argument by $\operatorname{pr}\delta$,
leaving every occurrence of the input $\delta$ intact.
Thus $\operatorname{pr}\delta_{\mathcal R}=\mathcal D(\mathcal R)$ for every pair
of states, without summing over any parameter.
Add the term $2^{h_0 2^t}\one_{x=y}$ using
\eqref{eq:linexy} and $h_0$ free binary digits per site.

To add two
translation invariant sums, introduce a selector binary digit required
to agree across every coordinate edge, hence constant on $G$.
On either branch pin every unused summed binary digit to zero and turn
every unused factor into $1$.

For a ternary sign factor this
can be done by computing its two sign binary digits and selecting, or
by first copying its three arguments conditionally and using
a separate sign test.
Equivalently, encode its three-valued
output by a fixed table of eight cases and use functions of binary variables.

All extra elementary operation outputs are uniquely forced.
The two constant
selectors now contribute the two summands once each.
With $p=2^{\ell+1}(L\pi+d)$, a sufficient size for the result is
\begin{equation}\label{eq:progsize}
 y\ge 10^7\big(u'(b+1)+r(t+r+1)(w+r+1)+h_0+p+t\big).
\end{equation}
For a ternary sign factor form its eight pattern indicators by
at most two binary operations each. The disjunctions for the
negative and zero values take at most fourteen more operations.
One ternary sign factor reads these two digits and the selector.
Allow $80$ operations per factor and one test per unused
summed digit. Equality in \eqref{eq:linexy} uses at most $p$
tests per site before selection. With
$W_*=u'(b+1)+r(t+r+1)(w+r+1)+h_0$, a bound for each of
the two counts, auxiliary digits and factors per site, is
\[
 81(10^5W_*+p+h_0)+t+1\le10^7(W_*+p+t).
\]
Here $t$ tests and one summed digit suffice for the selector.
This proves \eqref{eq:progsize}.

This produces a single ordinary sum $U$ without parameters. For every
summation rule choose its parameter array $\delta$. For the
corresponding arguments, with $P$ including the weight $X_0^h$,
\[
 [X_0^h U]_1
 =2^{-h}\big(2^{h_0 2^t}\one_{x=y}+\Psi\big)
 =\tfrac12\one_{x=y}+[P(B)_{xy}]_r .
\]

In particular no assumption of a preassigned fixed point of the
description map is needed. The dependence is explicitly
\[
  \text{final cells}\ \longmapsto\
  U\ \longmapsto\ \text{rule for evaluating }U\
  \longmapsto\ \delta .
\]
The final cells used to define $U$ must therefore be common
to all summation rules. Their parameters can be included in
$\delta$ along with the parameters of the rule.
\end{proof}

\subsection{Proof of the routing estimate}\label{sec:router}\label{part:79}
We construct the injection $\psi$ in \eqref{eq:router}
of Section~\ref{sec:writeline} for every map
$\eta:G\times P_0\to[L]$ satisfying
\[
 \max_{j\in[L]}|\eta^{-1}(j)|\le(\pi+1)2^t .
\]
The constant $C$ in the size estimate is absolute.
Write $J_0=L\pi$ and $\lambda_q=1+\lfloor\log_2 q\rfloor$.
For $q,L\ge1$, $L\le2^{b_0}$, $b_0\le t$, assume
\begin{equation}\label{eq:routepar}
 q2^{\lfloor t/2\rfloor+3}\le\pi,\qquad J_0\le 2^t,\qquad
 C\lambda_q L J_0\le qR,\qquad R\le J_0.
\end{equation}
Then \eqref{eq:router} exists with $c=Cq^2$ in the graph
indicator bound. The same injection works for all entry
lengths $K$.

\paragraph{Partial matching at one site.}
Given $J_0$ input and $J_0$ target positions, some inactive,
index the active ones by their destinations.
\begin{lemma}[Partial matching by destination]
For\label{res:snetpartial} integral $q\ge1$ a fixed graph with at most $3q^2J_0$ edges
suffices to match equal destinations so that, for each destination,
one side has at most $J_0/q$ unmatched active positions.
If the input count exceeds the target count by at most $J_0/q$
at each of $L$ destinations, at most $\min(J_0,\lceil 2LJ_0/q\rceil)$
active inputs remain unmatched.
\end{lemma}
\begin{proof}
Fix a bipartite
graph of at most $3q^2J_0$ edges meeting every rectangle whose
two sides have size greater than $J_0/q$.

Indeed $3q^2J_0$
independent uniform pairs miss any one such rectangle with
probability at most $\exp(-3J_0)$, and there are at most
$4^{J_0}$ rectangles.
Process the edges in fixed order,
matching unused active endpoints with equal indices.

For each index the two final unmatched sets span no edge,
since both endpoints would have been available when that edge
was processed. Thus their sizes $u,v$ on the input and target
sides satisfy $\min(u,v)\le J_0/q$. The difference $u-v$
is the initial excess of inputs, since each match removes one
endpoint from each side. If this excess is at most $J_0/q$,
then $u\le2J_0/q$. Summing over all indices leaves at most
\[
 a=\min(J_0,\lceil 2LJ_0/q\rceil)
\]
inputs in total remain unmatched. The calculation with binary variables uses
$O(q^2J_0(b_0+K+1))$ elementary operations, updating only the two endpoint
flags at an edge and sending the projected word to the output
by an OR over incident edges.
\end{proof}

\paragraph{Compressing the unmatched set.}
\begin{lemma}[Isolating a subset]
Let\label{res:snetisolate} $1\le a\le J_0$ be integral and $q\ge J_0/a$.
There are $d_0=\lceil\log_2 q\rceil+6$ maps from the $J_0$
positions to $256a$ buckets such that, on each set of size
$u\le a$, some map isolates at least half the elements.
\end{lemma}
\begin{proof}
Indeed for a uniform map with fewer than half isolated,
more than $u/4$ bucket assignments repeat an earlier bucket
in any fixed ordering of the set. Their probability is at most
\[
 2^u(u/(256a))^{u/4}=2^{-u}(u/a)^{u/4}.
\]
This follows by conditioning successively at the designated
repeat positions.

For independent maps the failure probability
on some nonempty set is at most
\[
 \sum_{u=1}^a
 \left(\frac{eJ_0}{u}\,2^{-d_0}
             (u/a)^{d_0/4}\right)^u<1
\]
since $d_0\ge6$ and
\[
 \frac{eJ_0}{u}2^{-d_0}(u/a)^{d_0/4}
 =e(J_0/a)2^{-d_0}(u/a)^{d_0/4-1}
 \le e(J_0/a)2^{-d_0}\le e/64 .
\]
\end{proof}
Use separate buckets for different maps.
At each round assign every remaining element isolated by some
map to its first such bucket.
A selected bucket can never
receive another element, since at selection it has no other
remaining preimage.

After $j$ rounds at most $a2^{-j}$ elements remain, so
$t+1$ rounds suffice since $a\le J_0\le2^t$.
For a fixed map and round, initial segment and suffix ORs
in each bucket test isolation for all positions in $O(J_0)$
elementary operations. At each position take successive ORs
over the maps to find the first isolating map, then remove
the position if assigned. For each position and map take
the OR of its assignment digits over the rounds. These
$d_0J_0$ digits describe the injection. Send each word digit
by conjoining with the assignment digit and taking the OR
at the receiving bucket, only after all rounds.
This uses
\[
 O(d_0J_0(t+1+b_0+K))
\]
elementary operations and $256ad_0$ extra ports. The size in $K$ has no multiplier
$t$. The matching and compression together give an injection
into the target positions and these extra ports, agreeing with
the indices wherever an ordinary target is used.

\paragraph{Two translations and final placement.}
Split $G=G_1\oplus G_2$ into groups of sizes
$m_1=2^{\lfloor t/2\rfloor}$ and $m_2=2^{\lceil t/2\rceil}$.
At each site sort just the active flags and destination indices
into $J_0$ target positions, with each active index occupying
one interval.

Pad to the next power of two, at most $2J_0\le 2^{t+1}$,
with inactive positions. The bitonic construction sorts the
activity and index digits in $O(J_0(t+1)^3)$ operations.
The resulting list, with the padding removed, prescribes
targets only. In particular no word of length $K$ is moved
by the sorting comparisons. Each index has equal input and
target counts. Apply Lemma~\ref{res:snetpartial} and then
Lemma~\ref{res:snetisolate}, which applies since
$a=\min(J_0,\lceil2LJ_0/q\rceil)\ge J_0/q$.
Set the extra ports aside permanently.
Number positions from zero. Fix a numbering $u_0,\ldots,u_{m_1-1}$
of $G_1$ and apply the permutation
\[
 (g,v)\longmapsto(g+u_{v\bmod m_1},v)
\]
to the ordinary positions, carrying the activity digit and
destination together with the word.

The active
count of any index at the new site $g$ is at most
\[
 m_1+\frac1{m_1}\sum_{u\in G_1}n(g+u)
,
\]
where $n$ was its initial site count. Indeed an interval of
length $n$ meets any residue class in at most $n/m_1+1$
positions, and holes from the partial matching only reduce
this number. Sort the new active indices at each site and
repeat the matching and compression with fresh extra ports.
For the second translation replace $G_1,m_1$ by $G_2,m_2$.
Writing $n_i$ for the counts after translation $i$, we have
\[
 \begin{aligned}
 n_2(g)&\le m_2+\frac1{m_2}\sum_{v\in G_2}n_1(g+v)\\
 &\le m_2+m_1+\frac1{m_1m_2}
          \sum_{v\in G_2,\,u\in G_1}n(g+v+u)\\
 &\le m_2+m_1+\pi+1\le\pi+J_0/q .
 \end{aligned}
\]
Indeed the double sum counts each site once and
$m_2+m_1+1\le4m_1\le\pi/q$ by \eqref{eq:routepar}.

For the last placement prescribe exactly $\pi$ targets of
each index.
The matching and compression apply again.
The three sets of extra ports fit in $R$. Indeed $q\le J_0$,
$a\le3LJ_0/q$ and $d_0\le7\lambda_q$, so
\[
 3\cdot256ad_0\le16128\lambda_q LJ_0/q\le R
\]
by \eqref{eq:routepar} with $C\ge16128$.

Each matching and compression sends every active input to
one position. Once an extra port is used it lies outside
all later ordinary positions. Each translation is a
permutation since it preserves the position number and
translates the site by a fixed element for that number.
Hence the composite is injective. Its choices use only
activity and destination. For each output digit impose equality
to the disjunction of the selected incoming digits, with the
empty disjunction equal to zero. This also forces zero off
the image. Each intermediate operation has a unique output
for every input, so summing the operation indicators gives the
required graph indicator with multiplicity one. The local
operations are identical at all sites and the two translations
use fixed arguments.
Since $d_0\le7\lambda_q\le7q$ and $R\le J_0$, the three
matchings, compressions, sorts and output tests together use
$O(q^2J_0(K+(t+1)^4))$ operations, as required.

\subsection{The simulation used for the first line}\label{sec:siminput}\label{part:80}
For each choice of parameters we fix $E$ before specifying
$f$. We state together the estimates used for the first
product in Section~\ref{sec:simline} and for the changes of cells
in Section~\ref{sec:cellpass}. Section~\ref{sec:compilation}
proves both estimates.
Use a library of $M_0$ tables of arity $a_0'$ with indices below
$i_0$, $i_0\ge1$, and exponents bounded in absolute value by $D_1$.

The number of available factor types is
$f_0=3^8+4^{a_0'+1}M_0$.
Positions of arguments are specified
separately.

\paragraph{Parameters and local function.}
Under the two graph hypotheses there are fixed positive integers
$A,e,K,n_0$ (one may increase the lower threshold $n_0$).
Put $w_0=2^l$ and assume
\begin{align*}
 &I,C,\gamma\ge1,\quad a_0'+3,\gamma\le2^I,\quad KC\le C',
 \quad n_0(C+C')^3\le n',\\
 &n'\mid w_0,\quad Kn'\le w_0,\quad K(C+C')n'\le D_1,\quad
 J=AI+1\le M,\quad f_0+AI<2^\omega .
\end{align*}
Set $a'=a_0'+A+1$, $m_0=K w_0(l+1)^3$, $k'=eI$,
and
\[
 U_0=2^M,\quad
 v_0=\omega+a'(l+J),\quad
 q_0=10^5+4\cdot2^J\gamma+v_0 .
\]
One obtains a function $E$ of control binary digits and $w_0$-binary digit words,
with respective counts
\begin{equation}\label{eq:simshape}
 a_0=2(2^J\gamma+1)v_0\sum_{j=0}^J 2^{M-j},
 \qquad |A_1|=(J+1)U_0.
\end{equation}
It satisfies
\[
 E(0)=1,\quad E(z)\in\mathcal A_{i_0+k'},\qquad
 \log_2\max(1,\|E(z)\|_{D_1})
 \le m_E=(J+1)U_0\gamma(a'w_0+2m_0).
\]
A new library of at most $M_0+2k'$ tables has arity
$a_0'+Kn'$, uses indices below $i_0+k'$ and exponent bound
$D_1$. If $2^J\gamma\le w_0$ and
$q'\ge\max(f_0+AI+\omega,a_0'+A+1000,l)$, then $E$
has a sum without translation symmetry of size
$(J+1)U_0\gamma m_0(q')^{50}$ over this library.

\paragraph{Simulation of a product.}
Take a translation invariant sum $f$ of size $y\ge1$ over
the original library, on sites $\mathbb F_2^{t'}\oplus\mathbb F_2^l$,
with $p\le y$ input columns. Group each column at each of the
$2^{t'}$ first coordinates into one word. Write
\[
 n_1=(a_0'+3)^2 y2^{t'},\qquad n_R=2^{AI}n_1,\qquad
 (a_0'+3)^2y2^{AI}\le2^{t'},\qquad 2^{AI}\sigma_1\le n_1 .
\]

Fix the bracket data with $D\ge D_1$ and
$H_{i_0-1}\le h'$, $H_j=h'$ for $i_0\le j<i_0+k'$.
For a test bound $c_0$, number of copies $Q$ and threshold
$\sigma$ require, with $u=Q n_R$,
\begin{align}
 c_0+u(4m_0+3)+s&\le h',\label{eq:simthreshold}\\
 h'+2u&\le\lfloor Cw_0/K\rfloor\sigma,\notag\\
 h'+KCw_0u&\le\lfloor C'w_0/K\rfloor\sigma.\notag
\end{align}
There are at most $n_R$ selection binary digits $\kappa$ and functions
$V_\kappa$ on the input words. Each binary digit is unmarked or marked
by $(j,\pm)$, $i_0\le j<i_0+k'$. Write $N_\lambda(\kappa)$ for
the number of ones with mark $\lambda$. If $Q'\le Q$ and
$\sum_{\mathbf x}\|L(\mathbf x)\|_D\le2^{c_0}$,
$L(\mathbf x)\in\mathcal A_{i_0}$, then
\begin{align}
 &\left[\sum_{\mathbf x}L(\mathbf x)\prod_{v=1}^{Q'} f(x_v)\right]_{i_0}
 \ \equiv\
 \left[\sum_{\mathbf x}L(\mathbf x)
       \sum_{\boldsymbol\kappa}^{*}\prod_{v=1}^{Q'}
                   V_{\kappa_v}(x_v)\right]_{i_0+k'}
 \pmod{\Z}\label{eq:prodtest}
\end{align}
to within $2k'2^{-s}$, with the star imposing
$\sum_vN_\lambda(\kappa_v)\le\sigma$ for each mark.
The same selection functions work for all surrounding tests.

\paragraph{Two bounds on the number of copies of $E$.}
With $b_E$ copies available there
is a list of controls and word coordinates depending on $\kappa$.
Each coordinate is zero, an original word, or an internal word.
Each original word occurs once. The internal words form a family
$(Y_i)_{i\in I'}$ with $|I'|\le n_R$. Each $Y_i$ has two names
whose multiplicities satisfy
\[
 (m_i^+,m_i^-)\in\{(0,0),(1,1)\}.
\]
The sum of the product of the $b_E$ copies over $Y$ equals
$V_\kappa$ when we impose $Y_i=0$ for $m_i^+=0$.
Either of the following hypotheses suffices.
\begin{align}
 b_E U_0\gamma&\ge2\big(A(I+2)n_1+\gamma p2^{t'}\big),
 \qquad \max_\lambda N_\lambda(\kappa)\le\sigma_1,
 \label{eq:simcheap}\\
 b_E U_0&\ge16A n_R,\qquad\text{with arbitrary $\kappa$.}
 \label{eq:simall}
\end{align}
In either mode, under the mark bound in \eqref{eq:simcheap},
at most $A n_1/2^I$ coordinates name internal words.

For either choice of mode the control function, including the
coordinate addresses, has an ordinary graph indicator of global size
$N_0 q_*^{1020}$ whenever
\[
 b_E U_0\le N_0,\qquad 2N_0,q_0\le2^\tau,\qquad
 q_*\ge q_0+b_1+b_2+\tau.
\]
Here $b_1,b_2$ are lengths of injective binary encodings of
the original and internal names, each including a zero code for
absence. A further binary digit distinguishes the two internal names.
In the first mode the control function is total but its
representation of $V_\kappa$ is required only for the indicated
$\kappa$. The local function $E$ is chosen before $f$.

\subsection{From word coordinates to the initial line}\label{sec:simline}\label{part:81}
We apply Section~\ref{sec:siminput} to the initial product.
To distribute the state words among the cells we order the
copies of $E$ by decreasing word count and assign them cyclically before applying
Section~\ref{sec:router}.

Assume $t\ge10^8$ and $L\le 2^{b_0}$ with $b_0\le t$
as in Section~\ref{sec:evalprogram}.
Specialize to no tables, $i_0=Q=1$, $l=\ell+1$,
$t'=t-l$, $p=2^l(L\pi+d)$, $k'=k_0$,
$\sigma_1=\sigma$ and $h'=h_1$. Here $H_0=h\le h_1$,
whereas $H_j=h_1$ for $1\le j\le k_0$.
Use \eqref{eq:simcheap} with $b_E=2^t L|A_0|$.
For the following conversion the further bounds are
\begin{align}
 n_R&\le k2^t,\quad A n_1\le 2^I d_1 2^t,\quad
 |A_1|\le2^t,\quad c_0\ge\lfloor h/D\rfloor+1,\notag\\
 Z_0&=k+k_0+d_1+d+
 L\big(\pi+|A_0|(U_0+a_0+|A_1|)+1\big),\notag\\
 Z_0(q_0+10t)^{1030}&\le X\le2^t.\label{eq:simlinepar}
\end{align}
We verify the
conversion since the per-cell load is essential for routing.

Fix an injection of the selection positions into $G\times[k]$.
Require the remaining digits to vanish and each mark count
to be at most $\sigma$. Restriction to the image is then a
bijection of the accepted arrays onto the selections in
\eqref{eq:prodtest} for $Q'=1$. We use the multiplicity
conditions on the words only after acceptance.

Sort the internal occurrences by name, keeping the sign as a
separate digit. Mark the first occurrence of each distinct name.
The inclusive count of these marks minus one gives the same
index to the two occurrences, with consecutive indices for
successive names. Undo the permutation.
Compute the indices at full counting precision. On admissible
selections their number is at most
$A n_1/2^I\le d_1 2^t$ by \eqref{eq:simlinepar}.
For a zero-based index $r$ take the low $t$ digits as site
and $\lfloor r/2^t\rfloor$ as position there. This bijects the
active names with their assigned positions. Extending by zero
in all other positions is a bijection of the two sets of allowed
internal assignments, including when $d_1=0$. On rejection set
all outputs to zero.

Order the copies of $E$ by decreasing numbers $b_0^*\ge b_1^*\ge\cdots$
of state words, extending by zeros, and assign them cyclically
to the $L$ cells. Each receives $2^t|A_0|$ copies. For
$s_j=\sum_{r\ge0}b_{rL+j}^*$ we have
\[
 s_0\ge\cdots\ge s_{L-1}\ge s_0-b_0^*,\qquad
 s_j\le L^{-1}\sum_{i<L}s_i+b_0^*
 \le 2^t\pi+|A_1|\le(\pi+1)2^t.
\]
Indeed $b^*_{rL+L-1}\ge b^*_{(r+1)L}$ and
$\sum_{j<L}s_j=2^{t'}2^l L\pi=2^t L\pi$, since each state
word occurs once. Break ties by the original copy index.
Permuting whole copies preserves every product. Merging the
source occurrences with one entry for each possible source
now gives its presence digit and destination. The two signs
of each internal word are distinguished in this merge.

For the size bound take $N_0=Z_0 2^t$, $\tau=2t+1$,
$b_1=b_2=2t+2$, $q_*=q_0+10t$.
Indeed $Z_0,q_0\le2^t$ by \eqref{eq:simlinepar}, whence
\[
 b_E U_0\le N_0,\qquad 2N_0\le2^\tau,\qquad
 b_1+b_2+\tau=6t+5\le10t.
\]
For the original words choose the code consisting of a
presence digit, the $t$ site digits and a $t$-digit index
in $P_0\sqcup[d]$, padded to $b_1$ places. This is possible
since $L\pi+d\le Z_0$. The internal names number at most
$n_R\le k2^t\le2^{2t}$, so a presence digit and an ordinal
fit in $b_2$ places. Use the all-zero code for absence
in both cases. The original controls therefore use at most
$N_0 q_*^{1020}$ positions.
Each mark class is fixed in advance. Count the ones separately
in the disjoint classes, replacing $\sigma$ by
$\min(\sigma,k2^t)$ before comparison. All these counts together
require at most $k2^t+2k_0$ additions and comparisons.
Furthermore
\[
 L\pi+2d_1+d\le2Z_0\le2^t,
\]
so a presence digit, site and source index fit in $2t+2$
digits.

We count the remaining operations.
The numbers of copies, control digits and word positions are
$b_E,b_Ea_0,b_E|A_1|$, each at most $N_0$. The source list
has length at most $2N_0$. Each sort or merge therefore takes
at most $10N_0$ records after padding to a power of two.
Use the sorting network of depth at most $(2t+6)^2$,
recording the switches for inverse permutations. Keys, counts
and ordinals each fit in $2t+6$ digits. For the sort of copies
the attached data have equal length, with total length before
padding at most $10N_0(t+1)$. Consequently each layer costs
at most $10^4 N_0(t+1)^2$ binary operations, including the
switches on the attached data. The same bound covers a pass
of additions, comparisons or output selections. Fewer than
$100(2t+6)^2$ such layers and passes suffice for the counts,
sorts, inverse permutations, merge and rejection tests.
The intermediate outputs of the original graph are summed
over, with a unique tuple of output values for each selection
since this graph is total. Including these digits and the forced
binary operations adds fewer than $N_0q_*^{10}$ positions.
Thus the combined size is at most
\[
 N_0(q_*^{1020}+q_*^{10})\le Z_0 2^t q_*^{1030}\le X2^t
\]
by \eqref{eq:simlinepar}.

Fix the common final cells and hence the single sum $U$ of
Lemma~\ref{res:snetclose}. Its grouping into words is the
transposition of Section~\ref{sec:writeline}. Applying
\eqref{eq:prodtest} to $U$ with $Q=Q'=1$ gives a
rule $\mathcal R$ valid for every test. The preceding size
bound places $\mathcal R$ among the rules represented by $U$,
so choose one description $\delta$ for $\mathcal R$. It
is an input to the already fixed sum. For every $x,y$ use
\[
 L_{xy}(u)=X_0^h\one_{u=u(\delta,x,y)},\qquad
 \sum_u\|L_{xy}(u)\|_D=\|X_0^h\|_D\le2^{c_0},
\]
where $u(\delta,x,y)$ is the input of Section~\ref{sec:writeline}
and $h/D<\lfloor h/D\rfloor+1\le c_0$.
By Lemma~\ref{res:snetsplit} the selected expression is
$[P_\delta(F)_{xy}]_{1+k_0}$. Thus
\[
 \operatorname{dist}\left(
 \tfrac12\one_{x=y}+[P_\delta(B)_{xy}]_r-
 [P_\delta(F)_{xy}]_{1+k_0},\Z\right)\le 2k_0 2^{-s}.
\]
The same $\delta$ works for every entry, giving
\eqref{eq:diaglinetest} with zero correction under the
indicated numerical hypotheses.

\subsection{Changing the cells}\label{sec:cellpass}\label{part:82}
For the two changes $F_j\to M_j\to B_j$ in
Proposition~\ref{prop:rankcontradiction} we need two conditions.
The pairing condition $\mathcal P$ of Section~\ref{sec:writeline}
compares active records across all sites. For a list of
address--value pairs $(a_i,u_i)$ at one site put
\[
 \mathcal C=\prod_{i<j}\one_{a_i\ne a_j\ \text{or}\ u_i=u_j}.
\]
We impose $\mathcal C$ independently on each list.

\paragraph{Two types of reduction.}
Use a five-tuple $(k,m,u,\alpha,a)$, with entries added
componentwise. A preliminary reduction of $f$ to $g$ at $i$
with test bound $c$ means a scalar change \eqref{eq:linechange}
with the indicated $k$, valid for every rank height, from $f$ to
\begin{equation}\label{eq:premid}
 M(z)=\sum_v L(z,v)g(\eta(z,v)).
\end{equation}
Here $v$ consists of at most $a$ binary digit columns on $G$.
For each output column $a'$ choose one column $b(a')$ of
$(z,v)$ and one unary function $\varphi_{a'}$, both independent
of the site, so that
\[
 \eta(z,v)_{g,a'}=\varphi_{a'}((z,v)_{g,b(a')}) .
\]
In particular constants are allowed. The coefficient
$L$ has size $u$, $\alpha$ parameter columns, entries in $\mathcal A_{i+k}$
and norm at most $2^{m2^t}$ entrywise.

Write $m_*=m+a$.
For the second reduction,
the tuple means that there is a change
\[
 f(z)\one_{a_1=a_2}\xrightarrow{i,k,c} B(z,a_1,a_2)
 \qquad(c+m2^t+s\le h)
\]
for every such $c$, at rank height $h$. The two arguments $a_1,a_2$
are arrays with the same number of columns, at most $a$.
Now $B$ itself has the indicated size, number of parameters, support and norm.

Here are the composition rules.
Preliminary reductions compose
by adding tuples when the second one allows test bound
$c+m_*2^t$ with $m_*$ from the first.
Indeed, denote the second coefficient and substitution by
$L',\eta'$. With independent summation variables $v,v'$ the
composite coefficient and argument are
\[
 L(z,v)L'(\eta(z,v),v'),\qquad
 \eta'(\eta(z,v),v').
\]
In the second change use Lemma~\ref{res:netsubstitution} with
the singleton face. The first coefficient is in
$\mathcal A_{i+k}$ and
\[
 \sum_v\|L(z,v)\|_D\le 2^{a2^t}2^{m2^t}=2^{m_*2^t}.
\]
This gives the stated test bound. Use disjoint auxiliary and
parameter columns for the two coefficients. Their sizes add,
and submultiplicativity adds the two logarithmic norm bounds.
A translated argument still reads the same translate of a
single column, since the two unary functions compose.
A spectator sign condition may
be retained in $g$ during a preliminary change, with its
arguments passed through unchanged. It multiplies the test
by a factor of norm at most one and contributes no factors
to the preliminary coefficient.
Second reductions on two sign conditions
at consecutive indices give a second reduction for their
product with the sum tuple.

Write $T_1,T_2$ for the two faces, $I_j$ for equality on
$T_j$, and $B_1,B_2$ for the two outputs. On the product face
the changes for sign conditions $f_1,f_2$ are
\[
 f_1f_2 I_1I_2\longrightarrow B_1f_2 I_2\longrightarrow B_1B_2 .
\]
In Lemma~\ref{res:netsubstitution} the first multiplier
$f_2 I_2$ has norm at most one. For the second, if the first
tuple is $(k,m,u,\alpha,a)$, then $B_1\in\mathcal A_{i+k}$
and $\|B_1\|_D\le2^{m2^t}$. The respective test lengths
$q|T_2|,q|T_1|$ give the same factor $q|T_1||T_2|2^{-\Delta}$
in both rank bounds, so we may use the larger terminal
value of $\rho$ in their sum. For shared input digits first
take separate copies and then substitute the diagonal map.
More explicitly, with $m_1,m_2$ the two logarithmic bounds,
the second input test has exponent $c+m_1 2^t$, and
\[
 c+m_1 2^t+m_2 2^t+s\le h
\]
suffices for both changes. Addition of the correction matrices
bounds the rank by
$(k_1+k_2)\rho_{i+k_1+k_2}q|T_1||T_2|2^{-\Delta}$,
where $k_1,k_2$ are the respective lengths. Restricting to
the diagonal is substitution with multiplier one, so it adds
neither a norm factor nor a rank term.

If $g$ is a sign condition in \eqref{eq:premid}, then
$\|M(z)\|_D\le2^{m_*2^t}$. A second reduction for $g$ at any
later index at least $i+k$, with tuple $p$, gives one for $M$
with tuple
\begin{equation}\label{eq:cellcompose}
 p+(0,m_*,u+a,\alpha,0).
\end{equation}
Indeed at any such index $j$ the new output is
\[
 B_M(z,a_1,a_2)=\sum_v L(z,v)B_g(\eta(z,v),a_1,a_2),
\]
where $B_g$ is the output for $g$. We have
$L(z,v)\in\mathcal A_{i+k}\subseteq\mathcal A_j$ and
$\sum_v\|L(z,v)\|_D\le2^{(m+a)2^t}$. Apply
Lemma~\ref{res:netsubstitution} with a singleton additional
face. The separated lengths are unchanged and the sum uses
at most $a$ new columns. This change starts with $M$ at $j$
and makes no comparison of truncations between $i+k$ and $j$.

In particular, let $T_S,T_L$ be the faces for two sign
conditions $S,L$ with second reductions at consecutive
intervals of lengths $k_S,k_L$, starting at $i$. Suppose
\[
 f(z)=\sum_v A(z,v)\,S(\eta_S(z,v))L(\eta_L(z,v))
\]
with an ordinary coefficient of size $u_A$ and values
$0,\pm1$, and $v$ of width $a_v$ per site. Use the same
coordinate substitutions as in \eqref{eq:premid}. If
$c+(a_v+m_S+m_L)2^t+s\le h$, the two changes on the
product face, with arguments of the conditions suppressed,
are
\begin{align*}
 f(z)I_S I_L
 &\longrightarrow \sum_v A(z,v)B_S L I_L
 \longrightarrow \sum_v A(z,v)B_S B_L .
\end{align*}
Here $I_S,I_L$ test equality on the corresponding faces.

In the first change use \eqref{eq:linechange} with multiplier
$A L I_L$, in the second with $A B_S$. The norm allowances
are $2^{a_v2^t}$ and $2^{(a_v+m_S)2^t}$, respectively, by
absolute summation. For either arrangement of the test the
two separated lengths are bounded by $q|T_L|$ and $q|T_S|$
respectively. Hence the total rank allowance is at most
\[
 (k_S+k_L)\rho_{i+k_S+k_L}q|T_S||T_L|2^{-\Delta}.
\]
The size is bounded by $u_A+a_v+u_S+u_L$ and the log norm
by $(a_v+m_S+m_L)2^t$. This argument needs no uniqueness
of $v$ and allows cancellation in its sum.

\paragraph{A second simulation.}
Suppose $|A_0|=W_0'2^{t_2+l_2}$. In the formula for $F(z)$
in Lemma~\ref{res:snetsplit} sum over the coordinate words
$\xi$. Use as preliminary coefficient
\[
 L_1(z,\xi)=\prod_{c\in C}
 \prod_{\nu\in W}
 \one_{\{c\ {\rm active}\}\ \text{or}\ \xi_{c,\nu}=0}.
\]
This uses one binary test per coordinate digit and no
parameters. Each record and each input to a copy of $E$
is read from $z,\xi$, without solving for the word supplied
at a given address. Thus the formula holds even when the
records do not come from a summation rule. The preliminary
tuple is $(0,0,v_1,0,v_1)$, $v_1=|A_0||A_1|2^{\ell+1}$.
Retain $\mathcal P_1$ on these records and arrange the copies
of $E$ at each site in $W_0'$ groups. Each group is the function
\[
 f((z_g)_g)=\prod_{g\in\mathbb F_2^{t_2+l_2}} E(z_g).
\]
Use the first enlarged library. If $p$ is the number of
input digits of $E$, then
\[
 p=a_0+|A_1|2^{\ell+1},\qquad p_X=p\,2^{t_2+l_2}.
\]
Choose the size bound $y$ for $E$ in Section~\ref{sec:siminput}
with $y\ge p$. Using only zero shifts gives a translation
invariant sum of size $y$ for $f$ with $p$ input columns.

Reapply that section at
$i_0=i+jk_1$, with $t'=t_2$, $l=l_2$, and
$Q=W_0'2^t$.
In the rest of this calculation $k',n_R,\sigma$,
$\sigma_1,q_0,U_0,h'$ are those of the second simulation.
Write $E'$ for the new local function, $p_X$ for the binary digit length
of one group input and $p_E$ for that of an input of $E'$.

Use $b_-,b_+$ copies of $E'$ for the two alternatives
\eqref{eq:simcheap}, \eqref{eq:simall} respectively. Fix the
selection digits, marks and functions $V_\kappa$ before making
either representation. The two representations must agree
on the selections satisfying the smaller local bound because
they represent the same $V_\kappa$ there.

For clarity we detail how to represent both alternatives by
ordinary indicators. For $b=b_-$ or $b_+$ choose $\Lambda$ with
\[
 2\big(b(U_0+p_E)+p_X+1\big)\le2^\Lambda,\qquad
 n_R<2^\Lambda,\qquad q_0\le2^\Lambda.
\]
There is an ordinary sum $R_b$ taking values in $\{0,1\}$
such that on its allowed selections
\begin{align}
 V_\kappa(x)&=\sum_z R_b(\kappa,x,z)\prod_{\nu=1}^b E'(z_\nu),
 \label{eq:slotpredicate}\\
 s_b&=2bU_0(q_0+3\Lambda)^{1020}+n_R
 +10^6(bp_E+p_X+1)(\Lambda+l_2+1)^3\notag
\end{align}
bounds its size.
Compute the controls and addresses with
$N_0=bU_0$ and $\tau=b_1=b_2=\Lambda$.
The original names number at most $p_X$ and the internal
names at most $n_R$, leaving a zero code in each case.
Sum over the outputs of the graph, equating the controls to
their prescribed digits. There are at most
$bp_E(2\Lambda+3)$ such outputs including addresses. Pin
unaddressed coordinates to zero and sort the binary digits
of the words by name and coordinate, including the original
inputs in the list. Keep the unaddressed digits in a separate
class so the length of the list is fixed.

Use disjoint names for original and
internal inputs, erasing the sign of an internal name.
Check equality of adjacent binary digits with the same key.
For the size calculation put $M=bp_E+p_X$ and
$w=\Lambda+l_2+1$. Pad to the least power of two at least
$\max(1,M)$, using a separate type for the padding. This
length is at most $2^\Lambda$ and less than $2(M+1)$.
The key consists of type, name and position within the word,
and has at most $2\Lambda+l_2+3$ digits. Even with the value,
the comparison and interchange use at most $10^3w$ binary
operations by the sorting calculation above. There are at most
$(M+1)\Lambda(\Lambda+1)/2$ comparisons. The adjacent tests,
the prescribed outputs of the control calculation and the
zero tests use fewer than $10^3(M+1)w$ further positions.
These bounds fit in $10^6(M+1)w^3$.

For fixed controls, every original digit is therefore copied
to the prescribed location. Each used internal digit occurs
with both signs of its name, and equality leaves precisely one
free binary digit for this pair. Conversely every choice of the
used internal words determines the list uniquely, since
unaddressed positions are zero and all intermediate operations
are deterministic. This is the summation in
\eqref{eq:slotpredicate}, with omitted internal words set to zero.

\paragraph{Handling the exceptional groups.}
For a selection in \eqref{eq:prodtest} call a group exceptional
if some local count exceeds $\sigma_1$. Since there are at most
$2k'$ marks, the number of exceptional groups is at most
$W_1'2^t$ provided
\[
 2k'\sigma\le\sigma_1 W_1'2^t.
\]
Indeed, counting the ones with each mark $\lambda$, we have
\[
 (\sigma_1+1)\#\{\text{exceptional groups}\}
 \le\sum_\lambda\sum_j N_\lambda(\kappa_j)
 \le2k'\sigma\le \sigma_1 W_1'2^t .
\]
In particular there are none when $\sigma_1=0$ or $W_1'=0$.
Choose $W_1'$ extra groups
per site.
Use \eqref{eq:slotpredicate} with $b_-$ in ordinary
groups and with $b_+$ in the auxiliary group.

Order the exceptional
groups globally in a fixed ordering and give them the first
available auxiliary indices in that order.
Form a record for each
exceptional group and its corresponding auxiliary group, with opposite
sides, common $2t$-binary digit index and entry $(\kappa,x)$ padded to
$n_R+p_X$ binary digits.

The global condition $\mathcal P_2$ on the
$W_0'+W_1'$ records per site identifies the two entries.
Fix the control fields of inactive records but retain the
original $(\kappa,x)$ in an ordinary group with inactive record.
Here the pairing test ignores this entry and $R_{b_-}$ uses it.
In ordinary positions vacated by exceptional groups
set all arguments of $E'$ to zero.

At unused groups pin the
entry and all arguments to zero.
This works since $E'(0)=1$.
Here are the summations for a fixed admitted selection.
Let
$\mathcal E$ be the exceptional set in the ordered list of groups
and $e(j)=\#\{i\in\mathcal E:i<j\}$ for $j\in\mathcal E$.

Number the additional groups from zero.
Both records for $j$ carry
the binary code of $e(j)$, available since $W_1'2^t\le 2^{2t}$.
If $\kappa$ uses fewer than $n_R$ binary digits, fix an injection
of its positions into the $n_R$ positions and use zeros
elsewhere.
Thus for $j\in\mathcal E$ the sum over the entry
$u$ in auxiliary group $e(j)$ has the form
\[
 \sum_u\one_{u=(\kappa_j,x_j)}
       R_{b_+}(u,z)=R_{b_+}(\kappa_j,x_j,z),
\]
where the equality in the indicator includes the padding.

No unused position of the entry is summed freely. The
ordinary copy at $j$ now contributes $E'(0)^{b_-}=1$.
Write $b(j)=b_+$ on $\mathcal E$ and $b(j)=b_-$ elsewhere.
After summing the record controls and auxiliary entries we obtain
\[
 \prod_j\left(\sum_z R_{b(j)}(\kappa_j,x_j,z)
                     \prod_{\nu=1}^{b(j)} E'(z_\nu)\right)
      =\prod_j V_{\kappa_j}(x_j)
\]
by \eqref{eq:slotpredicate}. Unused groups contribute one
also when $\mathcal E$ is empty. The product before summation
has exactly $b_*=W_0'b_-+W_1'b_+$ copies of $E'$ per site.

Here are the resulting preliminary sizes. Assume
\[
 t\ge10^8,\qquad
 (W_0'+W_1'+1)t^5\le X_2\le2^t,\qquad W_0'n_R\le2^t .
\]
Apart from the two defining conditions and the product of $E'$,
we obtain $(k',0,u_2,X_2t^2,a_2)$, where
\begin{align*}
 a_2={}&W_0'(n_R+b_-p_E+3t)+W_1'(n_R+p_X+b_+p_E+3t),\\
 u_2={}&2X_2t^4+10^6\big[
 W_0'(s_{b_-}+b_-p_E+n_R+(k'+1)t)\\
 &\hspace{35mm}+W_1'(s_{b_+}+b_+p_E+n_R+p_X)+(k'+1)t^2\big].
\end{align*}
Sum over the selection, coordinate inputs, auxiliary entries
and $2t+2\le 3t$ control digits per record, fixing unused
selection digits at zero. These are the columns counted in
$a_2$. The auxiliary digits in the representations of the
indicators count towards $u_2$ alone.

Each selection digit enters at most one mark count. Since
$2^t W_0'n_R\le2^{2t}$, put $d_0=2t+1$ for the counting
width. At each group, additions of three digits to two use
at most $10n_R$ operations in all, since each reduces the
number of digits by one. For each of the $2k'$ marks use at
most $100d_0$ operations for the final addition and comparison.
Repeat the additions over groups at each site, then in the
$t$ coordinate directions. Including tests against both
thresholds and disjunction over the marks, this takes at most
\[
 10^4\bigl[W_0'(n_R+(k'+1)t)+(k'+1)t^2\bigr]
\]
operations per site. A threshold exceeding the largest possible
count needs no comparison.

Order the groups once and for all, independently of the inputs.
Compute $e(j)=\sum_{i<j}\one_{i\in\mathcal E}$ also for ordinary
groups $j$. A record is active on the ordinary side precisely
for $j\in\mathcal E$, with index $e(j)$, and on the auxiliary
side precisely for ordinal $a<|\mathcal E|$, with index $a$.
The map $j\mapsto e(j)$ is an increasing bijection from
$\mathcal E$ to these active ordinals. Set inactive indices to
zero. On arbitrary flags the cumulative counts fit in
$2t+1$ digits. Output zeros on overflow $|\mathcal E|>W_1'2^t$,
which the imposed global mark bounds exclude.
One sequential increment per ordinary group and one comparison
per auxiliary group, including the output tests, give global
size at most $10^3(W_0'+W_1'+1)(t+1)2^t$.
Apply the permutation construction of
Section~\ref{sec:evalprogram} to the flags and record controls
alone.

The input and output together need at most
$(2t+3)(W_0'+W_1'+1)$ columns. This and the global size divided
by $2^t$ are at most $(W_0'+W_1'+1)t^5\le X_2$, with strict
inequality for the width. Thus $X_2t^4$ positions and $X_2t^2$
parameter columns suffice. Switching the indicator in
\eqref{eq:slotpredicate} and fixing its unused auxiliary digits
requires at most $81s_b$ positions by the calculation for
\eqref{eq:progsize}. Fixing the arguments of unused copies
and the entries of unused auxiliary groups takes a further
$b_*p_E+W_1'(n_R+p_X)$ conditional tests per site.
To see that the sizes add within $u_2$, set
\[
 \begin{aligned}
 A&=W_0'(s_{b_-}+b_-p_E+n_R+(k'+1)t),\\
 B&=W_1'(s_{b_+}+b_+p_E+n_R+p_X),\qquad C=(k'+1)t^2 .
 \end{aligned}
\]
Besides the permutation construction, the additions and tests
use at most $10^4(A+C)$ operations. Realize each binary operation
by a summed output and a ternary indicator. The switched
representations and pins use at most $82(A+B)$ positions,
including the unused selection digits. Hence
\[
 X_2t^4+2\cdot10^4(A+C)+82(A+B)\le u_2.
\]
These auxiliary outputs are forced by their inputs. In
particular the coefficient is an indicator on the full domain,
even on tuples that fail the global mark tests.

For each matrix entry $(x,y)$ collect its test over the full
tuple $\mathbf x$ of $Q$ group inputs. If $\eta(z)$ is this
tuple and $J(z)$ is the indicator carried along, the resulting
test is
\[
 T_{xy}(\mathbf x)=\sum_{\eta(z)=\mathbf x}L_{xy}(z)J(z),
 \qquad
 \sum_{\mathbf x}\|T_{xy}(\mathbf x)\|_D
 \le\sum_z\|L_{xy}(z)\|_D\le2^{c_0}.
\]
Here the carried indicator $J$ is fixed before the test and
does not involve the new selections. In particular
$T_{xy}(\mathbf x)\in\mathcal A_{i_0}$, even when the map
$\eta$ is many-to-one. With $Q'=Q=W_0'2^t$ the product in
\eqref{eq:prodtest} ranges over all groups at once. Its
restricted sum is exactly the one represented above, after
the auxiliary entries and all fixed controls are summed out.
Thus the error per matrix entry is at most $2k'2^{-s}$ modulo
$\Z$, with rank correction zero, independently of the number
of groups.

\paragraph{One more bracket for all coefficients.}
Put $i'=i+jk_1+k'$. Suppose $D_1\ge1$, $m'\in\N$ and the
entries of $E'$ lie in $\mathcal A_{i'}$ with
$\|E'\|_{D_1}\le 2^{m'}$ pointwise. Take integers $d',k_c,W_3$ satisfying
\begin{align*}
 D_1m'+m'&<2^{d'}\le D,\qquad
 p_E+(i'+1)(d'+1)+3\le k_c,\\
 2b_*&\le W_3\,2^{2k_c}.
\end{align*}

Assume the final library contains, at every index $j'\le i'$,
the table for the monomial with exponent
$\operatorname{val}(v)-2^{d'}$ on $d'+1$ binary digits $v$.
The table can ignore unused inputs.

Write $E'(x)=\sum_e a_e X^e$. For $a_e\ne0$,
\[
 2^{|e|_1/D_1}\le |a_e|2^{|e|_1/D_1}\le2^{m'},\qquad
 |a_e|=\sum_{u=0}^{m'}\epsilon_{e,u}2^u,\quad
 \epsilon_{e,u}\in\{0,1\}.
\]
Since $E'(x)\in\mathcal A_{i'}$, the exponent at $i'$ is
zero. Hence distinct pairs $(e,u)$ give distinct monomials in
\[
 \widetilde E(x)=
 \sum_{e,u}\operatorname{sgn}(a_e)\epsilon_{e,u}X^e X_{i'}^{-u}.
\]
Every exponent of a nonzero term has absolute value at most
$D_1m'+m'<2^{d'}$, so the monomial tables encode it uniquely.
For any $A\in\mathcal A_{i'}$ and any finite list $(x_j)$,
\[
 \left[A\prod_j\widetilde E(x_j)\right]_{i'}
 =\left[A\prod_j E'(x_j)\right]_{i'} .
\]
Indeed the tests $d_l$ for $l<i'$ ignore the last exponent,
and evaluation at $X_{i'}=1/2$ restores every factor $2^u$.

For each occurrence sum over $(i'+1)(d'+1)$ exponent binary digits
and two binary digits encoding the sign (fix one code for zero).
Use $x$ and the exponent binary digits as a padded address of $k_c-2$
binary digits.

For the exponent vector $\nu$ decoded from the address, the
required sign is
\[
 \sigma_{E'}(x,\nu)=[X^\nu]\widetilde E(x)\in\{0,\pm1\}.
\]
Extend it by zero on invalid addresses. This single table depends
on $E'$ and the chosen widths and works for all the queries.
In each list place all $2^{k_c-2}$ addresses with their
correct signs. Reserve $2^{2k_c-1}$ further positions per
list for queries. Fix one injection of the $b_*$ occurrences
into these positions across all lists, possible since
\[
 2^{k_c-2}+2^{2k_c-1}\le2^{2k_c},\qquad
 b_*\le W_3\,2^{2k_c-1}.
\]
Use this same injection at every site, repeating one fixed
table entry at all remaining positions.
Imposing $\mathcal C$ within each list forces every sign.
For queries indexed by $a$ with arguments $x_a$, this gives
\[
 \sum_{(\nu_a,s_a)_a}\mathcal C\prod_a s_a X^{\nu_a}
 =\prod_a\sum_\nu \sigma_{E'}(x_a,\nu)X^\nu
 =\prod_a\widetilde E(x_a),
\]
where $s_a$ is the decoded sign, with invalid codes excluded.
Even when several addresses coincide, the table forces one
sign code at each such position.
The fixed table entries are constants in the substitution $\eta$
of \eqref{eq:premid}.
They require no summed binary digits.

The coefficient
$L$ just multiplies the signs and the table monomials.
With a
single extra binary digit set equal to zero for constants, its tuple is
\[
 (1,b_*k_c,10(b_*k_c+1),0,b_*k_c+1).
\]
Indeed the exponent columns and sign columns number
$b_*((i'+1)(d'+1)+2)$ per site, apart from the fixed zero.
The factors number at most $1+b_*(i'+2)$, including the
test on that zero. Each monomial factor has norm at most
$2^{2^{d'}/D}\le2$. Thus the sum of the norms over all
auxiliary arrays is bounded by
\[
 2^{(b_*k_c+1)2^t}\,2^{b_*k_c2^t}
 \le 2^{2(b_*k_c+1)2^t}.
\]
If the current test bound is $c'$ and
\[
 c'+2(b_*k_c+1)2^t+s\le H_{i'}=h',
\]
write $P(z)$ for the entire sum after digit expansion, including
the consistency conditions. For any test $T_{xy}$ at this stage,
\[
 \begin{aligned}
 Z_{xy}&=\sum_z T_{xy}(z)P(z)\in\mathcal A_{i'+1},\\
 \|Z_{xy}\|_D
 &\le \sum_z\|T_{xy}(z)\|_D\, 2^{2(b_*k_c+1)2^t}
 \le 2^{H_{i'}-s}.
 \end{aligned}
\]
The identity at index $i'$ holds with the test included, since
its entries lie in $\mathcal A_{i'}$. Now \eqref{eq:truncjump}
applied to $Z_{xy}$ gives an error at most $2^{-s}$ modulo
$\Z$, with zero correction matrix. This is a single change
regardless of the number of terms in the expansion.

\paragraph{End of the two passes.}
Adding the three preliminary tuples gives
$(k_1,m_P,u_P,\alpha_P,a_P)$ with $k_1=k'+1$ and $m_P=b_*k_c$.
The successive test bounds are
\[
c,\qquad c+v_12^t\le c_0,\qquad c'=c+(v_1+a_2)2^t,
\]
where $c_0$ is the bound in \eqref{eq:simthreshold} for
the second simulation. The first two tuples have $m=0$, so
only the numbers of summed columns enter these increases.
In particular
\[
 \begin{aligned}
 a_P&=v_1+a_2+b_*k_c+1,\qquad \alpha_P=X_2t^2,\\
 u_P&=v_1+u_2+10(b_*k_c+1).
 \end{aligned}
\]
This reduces $F$ to $\mathcal P_1\mathcal P_2\prod\mathcal C$.
The reductions are identities or comparisons for arbitrary
external arrays. Thus the preliminary coefficient and its
substitution are fixed before choosing a rule for the line.
The two global conditions have $2t$ address digits and respectively
\[
 \begin{array}{c|c}
 \text{records per site}&\text{entry binary digits}\\ \hline
 |A_0||A_1|+\pi+R+2d_1+d &2^{\ell+1}\\
 W_0'+W_1' &n_R+p_X
 \end{array}
\]
and the consistency condition has the dimensions given above.
If their second reductions have sum tuple
$(k_2,m_Q,u_Q,\alpha_Q,a_Q)$, put
\[
 m_*=a_P+m_P,\qquad m_B=m_Q+m_*,\quad
 f_*=(L-1)\pi 2^\ell,\qquad a_Q\le f_*.
\]
Use \eqref{eq:cellcompose} and pad the face to $f_*$ columns
with equality factors. This requires at most $f_*$ further
factors per site by the identity extension of
\eqref{eq:linechange}. It gives the final cell bounds
\[
 s_B=u_Q+u_P+a_P+f_*,\qquad
 \alpha_B=\alpha_Q+\alpha_P,\qquad
 \|B_j\|_D\le2^{m_B2^t}.
\]
Indeed the extra face contributes $f_*-a_Q$ equality tests
if the full allowance $a_Q$ is used, and in any case at most
$f_*$. In \eqref{eq:linechange} its cardinality multiplies
the separated length by the same factor as the face size
in the rank bound. The equality tests have norm at most one.
The first change on a line adjoins the same identity to the
scalar change to \eqref{eq:premid}.

For clarity the cutoff heights, in order, are
\[
 H_0=h,\quad H_{[1,i)}=h_1,\quad H_{[i,j_*)}=h_2,\quad
 H_{[j_*,\infty)}=h,\qquad h\le h_1\le h_2 ,
\]
where the interval notation means a constant value throughout.
In the first simulation the preceding height is $h\le h_1$
and the resulting $E$ is supported on indices below
$1+k_0=i$. Hence $F_j$ and the end factors lie in
$\mathcal A_i$. Put $i_j=i+jk_1$. The second simulation
starts at $i_j$, with preceding height at most $h_2$,
and produces $E'$ in $\mathcal A_{i_j+k'}$. The digit
expansion uses just one further index, $i_j+k'$, still
strictly below $j_*$. Thus
\[
 M_j\in\mathcal A_{i_j+k_1}\subseteq\mathcal A_{j_*},
 \qquad P(M)_{xy}\in\mathcal A_{j_*}.
\]
For the final changes put $r_j^*=j_*+1+jk_2$. The preceding
height and all heights used in each change equal $h$.
The coefficients in \eqref{eq:cellcompose} already belong
to $\mathcal A_{j_*}$, so the output $B_j$ belongs to
$\mathcal A_{r_j^*+k_2}\subseteq\mathcal A_r$.

Thus \eqref{eq:truncjump} applies even though $H_{j_*-1}=h_2$
can exceed $H_{j_*}=h$.
The corresponding error is at most
$2^{(L+2)(g+m_3)-h}$ modulo $\Z$.
All required tests in the line argument
are covered if $2^g\ge\max(|S|,|\Gamma|)$ and
\begin{align*}
 m_3&\ge(m_*+m_B)2^t+\lfloor h/D\rfloor+1,\\
 m_1&\ge |A_0|(|A_1|2^{\ell+1}+m_E)2^t+m_3,\\
 c&\ge(L+2)(g+m_1),\qquad h\ge(L+3)(g+m_3)+s .
\end{align*}

In particular for the second pass
$(L+2)(g+m_3)+m_B2^t+s\le h$. For the first pass the
bound on $m_1$ covers the larger of the initial norm in
\eqref{eq:linenorm} and the preliminary output norm.
For both passes the bound on $m_3$ includes the size
$h/D$ of the monomial at the left end.

\subsection{The bounds on the two defining conditions}\label{sec:predinput}\label{part:83}
For the second change in Section~\ref{sec:cellpass} we need
bounds for $\mathcal P$ and $\mathcal C$. We state them here
and prove them in Sections~\ref{sec:globalpair} and \ref{sec:consrec}.
Here and in Section~\ref{sec:simscales} the number of binary
digits of a positive integer $u$ is $[u]_2=1+\lfloor\log_2 u\rfloor$.

For any fixed integer $E_*\ge8$ one can take constants $x,C_*$
and then $C_2,C_3$.
The four-cycle assertion supplies constants
$K_*,\beta,n_*$ for $x+1$ by Section~\ref{sec:cyclebatch}.
Increasing the constants if necessary, take
\begin{align}
 C_0&\ge512C_*^2,\qquad
 C'_0\ge256 C_*^2(x+2)(C_0+\beta),\notag\\
 n_*(C_0+C'_0)^3&\le n_c\le t,\quad
 (C_0+C'_0+\beta)n_c\le D,\label{eq:predparam}\\
 \Delta&\le v_02^t,\qquad 256 C_*h\le C_0 v_02^t .\notag
\end{align}
There is a single table on $8n_c+8$ binary digits, with exponent at most
$(C_0+C'_0+\beta)n_c$ in absolute value, to be included at every
index of the final interval $[j_*+1,r)$. On this interval take
$H_j=h$, also $H_{j_*}=h$. The bounds below apply to consecutive
changes fitting in this interval.

\begin{enumerate}
\item For $\mathcal P$ on at most $N'$ records per site with $2t$
address binary digits and entry length $u$, suppose
\[
 (3t)^{C_2}\le u,\qquad N'u,\ 2^{\lfloor3t/4\rfloor+C_2}u,\
 C_2v_0\le v,\qquad C_2v\le2^t.
\]
The second reduction has tuple, for $l_t=[t]_2$,
\begin{equation}\label{eq:pairbox}
 (3l_t,\ M_P,\ M_P,\ \lfloor v/u\rfloor(3t)^{11},\ C_2l_t v),
 \qquad M_P=C_2K_*l_t v[u]_2^3 .
\end{equation}
\item For $W_3$ lists per site of $2^{2k_c}$ entries with
$k_c-2$ address binary digits and two value binary digits, assume
\begin{align*}
 2\le k_c&\le t,\quad k_c^2\le z^{E_*},\quad C_3\le z,\quad
 ([t]_2+1)^{C_3}\le\lambda,\\
 C_3(n_c+([t]_2+1)^2)&\le k_t,\qquad
 W_3 2^{2k_c}(k_c+1)\le v,\\
 2^{\lfloor t/2\rfloor+2k_c+k_t}t^{C_3}&\le v,\qquad
 C_3v_0\le v,\quad z^2\lambda v\le2^t.
\end{align*}
For $\prod\mathcal C$ the tuple is
\begin{equation}\label{eq:consbox}
 (\lambda,\ K_*z^2\lambda v,\ K_*z^2\lambda v(k_t+1)^2,\
 0,\ z^2\lambda v).
\end{equation}
\end{enumerate}
Fix $E_*$ before choosing $x,c,c_2,C_*$ with
\[
 c\ge2,\quad c^{2E_*}\le x\le C_*,\qquad
 c_2\in\{2^j:j\in\N,\ j\ge1\},\quad c_2^2\le2^{C_*}.
\]
Section~\ref{sec:repack} gives these choices before either
iteration. All constants are fixed before the scales tend
to infinity.

\subsection{Simultaneous choice of scales}\label{sec:simscales}\label{part:84}
We choose the scales in Sections~\ref{part:73} and
\ref{sec:predinput} so that \eqref{eq:rankmargin} holds.
First fix the simulation constants, then the exponent $E_*$
in \eqref{eq:consbox}, and finally the constants in the
bounds for the two conditions.

Let $B=2^\nu$ with $\nu\to\infty$ integral, and use the following
fixed exponents, where $A$ is the constant of the simulation.
\begin{align*}
 a&=466A,\qquad i_b=464+2(12a+11),\qquad a_b=Ai_b,\\
 l_b&=1021(a_b+i_b),\qquad T_0=a_b+l_b+1,\qquad E_*=2T_0+8,\\
 l_a&=(1040+2C_2)T_0.
\end{align*}
Only $l_a$ uses the later constants. Define
\[
 K_c=B^{T_0},\quad \Omega=10K_c,\quad
 \mathcal N=2^\Omega,\quad l=l_a\nu,\quad \ell=l-1,\quad
 t'= \Omega+(465+a)\nu,\qquad t=t'+l .
\]
Hence $2^t=\mathcal N B^{465+a+l_a}$.
In the estimates that follow, $B^{u+o(1)}$ allows fixed factors
and powers of $\nu$, with all constants held fixed. In particular
$t=B^{T_0+o(1)}$ but $\log_2 t=O(\nu)$.

\paragraph{First simulation and the line.}
Take
\begin{align*}
 L&=B^{10},\quad b_0=10\nu,\quad \pi=\mathcal N B^{-l_a},
 &q&=B^{22},\qquad R=d=d_1=\pi/B,\\
 k&=\pi B^{a+465},\qquad X=\pi B^{1032T_0},
 &y&=\mathcal N B^{464},\\
 I&=466\nu,\quad M=AI+1,\quad\gamma=B^{464},\quad\omega=\nu,
 &q'&=(10l_a+1000)\nu,\\
 C&=B^{2a+2},\quad C'=B^{4a+3},
 &n'&=B^{12a+10}.
\end{align*}
Use $D_1=B^{25(a_b+i_b)}$ for both simulations and
$D=B^{2l_b}$.
All the displayed powers giving counts are
integers for sufficiently large $\nu$, even where a negative
power divides $\mathcal N$.
The library is initially empty.

Here $KC/C'=KB^{-2a-1}$ and
\[
 \frac{n_0(C+C')^3}{n'}=O(B^{-1}),\qquad
 K(C+C')n'=O(B^{16a+13})\le D_1.
\]
As $12a+10<l_a$, we have $n'\mid 2^l$ and $Kn'\le 2^l$.
For the empty library $a_0'=0$ and $f_0=6561$. Hence
\[
 \begin{aligned}
 3,\gamma&\le B^{466}=2^I,\qquad
 f_0+AI=6561+a\nu<B=2^\omega,\\
 2^M\gamma&=2B^{a+464}\le B^{l_a}=2^l,\\
 \max(6561+(a+1)\nu,A+1000,l_a\nu)&\le q'.
 \end{aligned}
\]
These choices also give $p=2^l(L\pi+d)=\mathcal N(B^{10}+B^{-1})\le y$.
The local dimensions and size
bound $y_2$ from Section~\ref{sec:siminput} satisfy
\begin{align*}
 a_0&=B^{2a+464+o(1)},\qquad |A_1|=B^{a+o(1)},\\
 p_1:=a_0+2^l|A_1|&=B^{a+l_a+o(1)},\qquad
 m_E,\ y_2=B^{a+464+l_a+o(1)} .
\end{align*}
The expression with two quantities on the left gives the
order of each. In particular $p_1\le y_2$. Take
\begin{align*}
 W_0'&=\mathcal N B^{-2a-i_b-a_b-2l_a-l_b},&
 W_1'&=W_0' B^{-a_b-i_b},\\
 t_2&=(a+i_b+a_b+l_a+1)\nu,\qquad l_2=l_b\nu,&
 |A_0|&=W_0'2^{t_2+l_2}=\pi B^{1-a}.
\end{align*}
Here $W_1'$ is the number of auxiliary groups, first needed in the next pass.

Choose precision and heights using $\mathcal D=\mathcal N2^t$,
\begin{align*}
 \Delta&=\mathcal D,\qquad s=g=\mathcal D B^{11},
 &h_0&=\mathcal N B^{22},\qquad h=h_02^t+1,\\
 h_1&=\mathcal D B^{a+465},\qquad h_2=\mathcal D B^{a_b+i_b+2},
 &c_0&=\mathcal D B^{23},\qquad \sigma=\sigma_1=\mathcal N^2B^{929}.
\end{align*}
Here $c_0$ is the initial test bound. In \eqref{eq:simthreshold}
we have $Q=1$,
\[
 n_1=9\mathcal N^2 B^{929+a},\qquad n_R=9\mathcal N^2 B^{929+2a}.
\]
Thus $2^{AI}\sigma\le n_1$ and $9y2^{AI}\le2^{t'}$.
After removing $\mathcal N^2$, the size $n_R(4m_0+3)$
has exponent $929+2a+l_a+o(1)$, one below that of $h_1$.
The first right side involving $\sigma$ has exponent
$931+2a+l_a$, and the second $932+4a+l_a$, up to $o(1)$.

The additional term $KC2^l n_R$ has exponent $931+4a+l_a$.
As both arguments of the floors tend to infinity,
\[
 \begin{aligned}
 \frac{c_0+n_R(4m_0+3)+s}{h_1}&=B^{-1+o(1)},\\
 \frac{h_1+2n_R}{\lfloor C2^l/K\rfloor\sigma}
 &=B^{-1+o(1)},\qquad
 \frac{h_1+KC2^l n_R}{\lfloor C'2^l/K\rfloor\sigma}
 =B^{-1+o(1)} .
 \end{aligned}
\]
This proves \eqref{eq:simthreshold}.
For \eqref{eq:simcheap}
divide by $2^t$.
The two contributions on the right have orders
$\pi B^{464+o(1)}$ and $\pi B^{474+o(1)}$,
and the left has order $\pi B^{475+o(1)}$.
Moreover
\[
 n_R/2^t=9\pi B^{a+464},\qquad
 An_1/(2^I2^t)=9A\pi B^{-2}.
\]
In \eqref{eq:simlinepar}, $Z_0\le\pi B^{a+476+o(1)}$
and $q_0+10t=B^{T_0+o(1)}$, leaving room in $X$.
For the control width $J$ of Section~\ref{sec:evalprogram},
$|A_0|a_0=\pi B^{a+465+o(1)}$ and
$|A_0||A_1|=\pi B^{1+o(1)}$. Thus $J\le\pi B^{T_0+2+o(1)}$.
With $c=C_{\rm rt}q^2$ for the absolute routing constant
$C_{\rm rt}$, the two lower bounds for $X$ follow from
\[
 \begin{aligned}
 Z_0(q_0+10t)^{1030}/X &\le B^{a+476-2T_0+o(1)}=o(1),\\
 \frac{t^5}{X}\big(k+L(J+1)+(c+1)(L\pi+1)\big)
 &\le B^{12-1026T_0+o(1)}=o(1).
 \end{aligned}
\]
Here $X/2^t=B^{1032T_0-2l_a-465-a}=o(1)$,
$|A_1|\le2^t$ and $1+\lfloor h/D\rfloor\le c_0$.
Also $L=2^{b_0}$, $b_0\le t$, $R\le L\pi$ and
$L\pi+2d_1+d\le2^t$. For \eqref{eq:routepar},
\[
 \frac{C_{\rm rt}\lambda_q L^2\pi}{qR}
 =\frac{C_{\rm rt}(22\nu+1)}B,\qquad
 \frac{q2^{\lfloor t/2\rfloor+3}}\pi
 \le\mathcal N^{-1/2} B^{O(1)} .
\]
Both ratios tend to zero.

\paragraph{Second simulation.}
Use the following replacements for the parameters of the first
simulation, now with $y_2$ for the size and $p_1$ for the input
width, and $t_2,l_2$ for the two dimensions.
\begin{align*}
 I&=i_b\nu,\quad M=a_b\nu+1,\quad\gamma=B^{i_b},\quad
 \omega=4K B^{12a+10}+\nu,\\
 C&=B^{3a_b+2i_b+3},\quad C'=B^{6a_b+4i_b+5},\quad
 n'=B^{18a_b+12i_b+16}.
\end{align*}
Now $a_0'=KB^{12a+10}$ and $M_0=O(\nu)$, so
\[
 \frac{f_0+AI}{2^\omega}
 =\frac{6561+a_b\nu}{B\,2^{4a_0'}}
  +\frac{4M_0}{B\,2^{2a_0'}}=o(1),
 \qquad a_0'+3\le\gamma=2^I .
\]
We have $KC/C'=KB^{-3a_b-2i_b-2}$ and
\[
 \frac{n_0(C+C')^3}{n'}=O(B^{-1}),\qquad
 K(C+C')n'=O(B^{24a_b+16i_b+21})\le D_1 .
\]
Since $18a_b+12i_b+16<l_b$, we have $n'\mid 2^{l_2}$
and $Kn'\le 2^{l_2}$. For the new local function we need
only the norm bound, support and $E'(0)=1$.

In this application $a'=KB^{12a+10}+A+1$. Hence
$v_0=B^{12a+10+o(1)}$ in \eqref{eq:simshape}, and
\[
 a_0=B^{2a_b+i_b+12a+10+o(1)},\qquad
 p_E=B^{a_b+l_b+o(1)},\qquad q_0=B^{a_b+i_b+o(1)}.
\]
Indeed $a_b+i_b+12a+10<l_b$, so the word coordinates dominate
the input length. For the norm we must count all $a'$
arguments at each instruction. Taking the bound $m_E$
of Section~\ref{sec:siminput} gives
\[
 m'=(J+1)U_0\gamma\big(a'2^{l_2}+2K2^{l_2}(l_2+1)^3\big)
    =B^{a_b+i_b+l_b+12a+10+o(1)}.
\]
For this application denote $n_1$ by $n_2$. We have
\begin{align*}
 n_2&=B^{2a+2i_b+a_b+2l_a-1+o(1)},\qquad n_R=B^{a_b}n_2,\\
 p_X&=2^{t_2+l_2}p_1=B^{2a+i_b+a_b+2l_a+l_b+1+o(1)} .
\end{align*}
Indeed $2(12a+10)+464=i_b-2$. This also gives
$(KB^{12a+10}+3)^2y_2 B^{a_b}\le 2^{t_2}$.
Choose
\begin{align*}
 \sigma_1&=B^{2a+465+2l_a+i_b},&
 \sigma&=W_1'2^t B^{2a+i_b+2l_a+464},\\
 b_-&=B^{2a+2l_a+i_b+2},&
 b_+&=b_- B^{a_b+i_b},\\
 X_2&=W_0' B^{5T_0+1},&
 \Lambda&=t_2+l_2+(a+l_a+a_b+i_b+2)\nu .
\end{align*}
Then $2^{AI}\sigma_1\le n_2$ and
$2eI\sigma/(\sigma_1 W_1'2^t)=O(\nu/B)$.
The two contributions on
the right of \eqref{eq:simcheap} have exponents
$2a+2l_a+2i_b+a_b-1$ and $2a+2l_a+2i_b+a_b+1$
up to $o(1)$.

The available $b_-U_0\gamma$ has exponent
$2a+2l_a+2i_b+a_b+2$.
For \eqref{eq:simall},
$b_+U_0/(16An_R)=B^{3+o(1)}$.
In the address bound the
largest term $b_+p_E$ has exponent
$2a+2l_a+2i_b+2a_b+l_b+2+o(1)$, whereas the exponent
of $2^\Lambda$ is one larger.
The selection digits and auxiliary size satisfy
\[
 \begin{aligned}
 W_0'n_R/\mathcal N&=B^{i_b+a_b-l_b-1+o(1)}=o(1),\\
 \frac{(W_0'+W_1'+1)t^5}{X_2}
 &=\big(1+B^{-a_b-i_b}+1/W_0'\big)
    (t/B^{T_0})^5 B^{-1}=o(1),\\
 X_2/\mathcal N&=B^{5T_0+1-2a-i_b-a_b-2l_a-l_b}=o(1).
 \end{aligned}
\]
Here $W_0'\to\infty$ and $t/B^{T_0}\to10$.

For the second \eqref{eq:simthreshold} use $Q=W_0'2^t$ and
bound $\mathcal D B^{478}$. On dividing by $\mathcal D$,
\[
 u/\mathcal D=B^{a_b+i_b-l_b-1+o(1)},\qquad
 \sigma/\mathcal D=B^{464-2a_b-i_b-l_b}.
\]
Let $c_{\rm test}=\mathcal D B^{478}$. For the three
inequalities in \eqref{eq:simthreshold} we obtain
\[
 \begin{aligned}
 \frac{c_{\rm test}+u(4m_0+3)+s}{h_2}
    &=B^{-3+o(1)},\\
 \frac{h_2+2u}{\lfloor C2^{l_2}/K\rfloor\sigma}
    &=B^{-465+o(1)},\\
 \frac{h_2+KC2^{l_2}u}{\lfloor C'2^{l_2}/K\rfloor\sigma}
    &=B^{-467+o(1)}.
 \end{aligned}
\]
Indeed $u m_0/\mathcal D=B^{a_b+i_b-1+o(1)}$ and
$KC2^{l_2}u/\mathcal D=B^{4a_b+3i_b+2+o(1)}$.
Both quantities inside the floors tend to infinity.

\paragraph{Bounds after the two simulations.}
Set $d'=2l_2$, $k_c=K_c$. Since $12a+10<i_b$,
\[
 (D_1+1)m'=B^{l_b+26(a_b+i_b)+12a+10+o(1)}
  < B^{2l_b}=2^{d'}=D .
\]
Since $p_E=B^{T_0-1+o(1)}$, $d'=O(\nu)$ and
$j_*=1+k_0+Lk_1=O(B^{10}\nu)$, every $i'<j_*$ satisfies
\[
 \frac{p_E+(i'+1)(d'+1)+3}{k_c}
 \le B^{-1+o(1)}+O(B^{10-T_0}\nu^2)=o(1).
\]
Put
\[
 v_0=\mathcal N,\quad v=\mathcal N B^5,\quad
 W_3=\mathcal N B^4/(K_c2^{2K_c}),
\]
\[
 z=\lambda=B,\quad k_t=B^{74},\quad
 C_0=B^{23},\quad C'_0=B^{24},\quad n_c=B^{73}.
\]
Here $W_3$ is integral since $\Omega=10K_c$.
In the preliminary reductions
\[
 v_1=\mathcal N B^{1+o(1)},\quad
 b_*=2W_0'b_-=2\mathcal N B^{2-a_b-l_b},\qquad
 b_*k_c=2\mathcal N B^3 .
\]
Thus $2b_*\le W_3 2^{2k_c}$ for large $B$.
For the size in \eqref{eq:slotpredicate} the large power
$1020$ is absorbed as follows,
\begin{align*}
 W_0'b_- U_0(q_0+3\Lambda)^{1020}
 &=\mathcal N B^{2-l_b+1020(a_b+i_b)+o(1)},\\
 W_0'b_- p_E&=\mathcal N B^{2+o(1)},\qquad
 W_0'p_X=\mathcal N B^{1+o(1)}.
\end{align*}
The first two identities hold also with $W_1',b_+$.
Since $X_2t^4=W_0' B^{9T_0+1+o(1)}=o(\mathcal N)$,
the formulas for $a_2,u_2$ give
$a_2,u_2\le\mathcal N B^{2+o(1)}$.
Consequently
\[
 m_*,u_P=O(\mathcal N B^3),\qquad \alpha_P=X_2t^2 .
\]

Set $(m_1,m_3,c)=\mathcal D(B^{466},B^9,B^{477})$.
The logarithm of the first cell norm in \eqref{eq:linenorm}
is at most $\mathcal D B^{465+o(1)}$. Moreover
\[
 c+v_12^t\le\mathcal D B^{478},\qquad
 c+(v_1+a_2+2b_*k_c+2)2^t+s\le h_2.
\]

For \eqref{eq:predparam}, $\Delta=v_02^t$ and
\[
 \begin{aligned}
 \frac{256C_*h}{C_0 v_02^t}&=O(B^{-1}),&
 \frac{C_0+\beta}{C'_0}&=O(B^{-1}),\\
 \frac{n_*(C_0+C'_0)^3}{n_c}&=O(B^{-1}),&
 \frac{(C_0+C'_0+\beta)n_c}D&=O(B^{97-2l_b}).
 \end{aligned}
\]
Also $C_0\to\infty$ and $n_c/t\to0$.
The two entry lengths in \eqref{eq:pairbox} satisfy
\[
 2^{\ell+1}=B^{l_a},\qquad
 n_R+p_X\ge p_X\ge B^{l_a},\qquad
 (3t)^{C_2}=B^{C_2T_0+o(1)}=o(B^{l_a}).
\]

The first record count times its entry is bounded by
$\mathcal N B^{1+o(1)}$ using $v_1$, and the second by the
same order using $W_0'(p_X+n_R)$.
The lengths themselves
are fixed powers of $B$ up to $B^{o(1)}$, while
$2^{3t/4}=\mathcal N^{3/4} B^{O(1)}$.

For \eqref{eq:consbox} note $k_c^2=B^{2T_0}\le z^{E_*}$,
$k_t/n_c=B$, $\lambda/(\log_2 t+2)^{C_3}\to\infty$, and
\[
 W_3 2^{2k_c}(k_c+1)\le 2\mathcal N B^4,\qquad
 2^{t/2+2k_c+k_t} t^{C_3}=\mathcal N^{7/10+o(1)} .
\]
Both $C_2v$ and $z^2\lambda v$ are below $2^t$.
Adding the condition tuples gives
\[
 k_2=6[t]_2+\lambda,\quad a_Q,m_Q=O(\mathcal N B^8),\quad
 u_Q=O(\mathcal N B^{156}),\qquad
 \alpha_Q\le 2v(3t)^{11} B^{-l_a}.
\]
Indeed the two binary digit lengths $[u]_2$ and $[t]_2$
are $O(\nu)$, so each $M_P$ is $O(\mathcal N B^5\nu^4)$.
The third entry of \eqref{eq:consbox} is
$K_*\mathcal N B^8(B^{74}+1)^2$.
Thus $a_Q\le f_*=\mathcal N(B^{10}-1)/2$.
With $m_B=O(\mathcal N B^8)$ and $s=g=\mathcal D B^{11}$,
the four ratios of required to available bounds at the end of
Section~\ref{sec:cellpass} satisfy
\[
 \begin{aligned}
 \frac{(m_*+m_B)2^t+\lfloor h/D\rfloor+1}{m_3}
 &=O(B^{-1}),\\
 \frac{|A_0|(|A_1|2^{\ell+1}+m_E)2^t+m_3}{m_1}
 &=B^{-1+o(1)},\\
 \frac{(L+2)(g+m_1)}c&=O(B^{-1}),\\
 \frac{(L+3)(g+m_3)+s}h&=O(B^{-1}).
 \end{aligned}
\]

\paragraph{Description, evaluation and rank.}
The number of binary parameters per site obeys
\[
 3Xt^2+L(\alpha_P+\alpha_Q)+t
 \le\mathcal N B^{-l_a+1034T_0+o(1)}
       +o(\mathcal N/B)
 <2^{\ell+1}d=\mathcal N/B .
\]
In the bound \eqref{eq:progeval} of Lemma~\ref{res:neteval},
$Xt^4=o(\mathcal N)$,
$Ls_B=O(\mathcal N B^{166})$, and the long word term is
$O(\mathcal N B^{54})$ because $c$ \emph{there} is the routing
constant times $q^2$.
Hence one may take
$u=\mathcal N B^{167}$ for the evaluator.

The final library
needs one table per index, on at most
$8n_c+8+d'+1$ arguments by padding.
We have $r=O(B^{11})$.
Take $b=B^{74}$, $w=3t$.
Then $M2^{a_{\rm lib}}\le2^b$
for the library count and arity, $2D<2^b$, and
\[
 u'=O(\mathcal N B^{389}),\qquad
 \log_2\big((u'+1)2^{b+t}+D\big)\le 2t+o(t)<w.
\]
Also $\log_2 h_2=2t+o(t)$, so the initial segment tests fit.
In \eqref{eq:progsize} we have $u'(b+1)=O(\mathcal N B^{463})$,
$r(t+r+1)(w+r+1)=B^{O(1)}$, and
$h_0+p+t=O(\mathcal N B^{22})$. Thus the choice
$y=\mathcal N B^{464}$ indeed suffices.

Finally $n=\mathcal D B^{10}/2$ and
\[
 \frac{\log_2|\Gamma|}{\mathcal D}
 = B^{a+465-l_a}+3B^{-1}=o(1).
\]

In particular $g$ bounds both logarithms, and $s-n$ dominates
$\log_2(64r)$. The logarithm of the other left side of
\eqref{eq:rankmargin} is
\[
 \log_2|\Gamma|+O\big(r\log_2(2Dh+1)+\log_2(h+r+n+9)\big)
 =o(\mathcal D)=o(\Delta).
\]
This verifies the last strict inequality and completes the
rank contradiction with the simulation and condition estimates
of Sections~\ref{sec:siminput} and \ref{sec:predinput}.

\section{Dyadic decompositions and the rank of a crossing}\label{sec:threeparts}\label{part:85}
In this section we prove \eqref{eq:pairbox} and
\eqref{eq:consbox} of Section~\ref{sec:predinput}.
We begin with the truncation estimate that also controls
the precision in \eqref{eq:prodtest}.

\subsection{Two exceptional counts}\label{part:86}
For the truncation of Section~\ref{part:73} we count two
kinds of exceptional factors separately. One has small absolute
value, the other is divisible by a large power of two.

Let $E,M\ge0$ and $B,Z\in\Z_{\ge0}$. At a fresh index $i$,
three Laurent polynomials $g_0,g_-,g_+$ in $X_i$ represent
an indicator $I$ with parameters $(E,B,Z,M)$ if
\begin{align}
 I &=\operatorname{ev}(g_0+g_-+g_+),\qquad
 \|g_\epsilon\|_D\le2^M,\notag\\
 |\operatorname{ev}(g_-)|&\le2^{-E},\qquad
 \operatorname{ev}(g_-)\in2^{-B}\Z,\qquad
 \operatorname{ev}(g_+)\in2^Z\Z .\label{eq:triple}
\end{align}
Membership in $2^{-B}\Z$ then
holds for $\operatorname{ev}(g_0)$ too.

\begin{lemma}[Approximation of a bracket modulo the integers]
Let\label{lem:triple} $i\ge1$, $H_{i-1}\le H_i=H$ and
\[
 S=\sum_y L_y\prod_{j=1}^u I_{yj},\qquad
 L_y\in\mathcal A_i,\qquad \sum_y\|L_y\|_D\le2^c.
\]
Write $g_{yj,\epsilon}$ for the three terms of \eqref{eq:triple}
representing $I_{yj}$. For $\sigma\ge0$ put
\[
 S_\sigma=\sum_y L_y
 \sum_{\substack{\epsilon\in\{0,-,+\}^u\\
 \#\{j:\epsilon_j=-\}\le\sigma\\\#\{j:\epsilon_j=+\}\le\sigma}}
 \prod_{j=1}^u g_{yj,\epsilon_j}.
\]
If
\begin{equation}\label{eq:triplecost}
 c+u(M+2)+s\le H,\qquad H+2u\le E\sigma,\qquad
 H+Bu\le Z\sigma ,
\end{equation}
then
\[
 \operatorname{dist}\big([S]_i-[S_\sigma]_{i+1},\Z\big)\le 2^{1-s}.
\]
\end{lemma}
\begin{proof}
For $L\in\mathcal A_i$ and $g\in\Z[X_i^{\pm1}]$,
$d_j(e)$ for $j<i$ is unchanged on multiplication by any
monomial of $g$. Consequently
\[
 [Lg]_i=[L]_i\operatorname{ev}(g).
\]
Every term retained in $[L]_i$ has $0<d(e)=d_{i-1}(e)\le H$.
Thus
\[
 [L_y]_i\in 2^{-H}\Z,\qquad \sum_y|[L_y]_i|\le2^c .
\]
For each $y$, evaluate the product of its $u$ triples before
taking the last truncation. By the preceding factorization the
contribution to $[S]_i$ is $[L_y]_i$ times that product.
Fix the set $J$ of minus signs.

At each remaining position the
other two values sum to $I-\operatorname{ev}(g_-)$, of modulus
at most two. Thus the discarded terms with $|J|>\sigma$ contribute
in absolute value at most
\[
 2^c\sum_{|J|>\sigma}2^{-E|J|}2^{u-|J|}
 \le 2^{c+2u-E\sigma}\le 2^{-s}.
\]
Among the remaining terms, a product with $j>\sigma$ plus
signs, including its factor $[L_y]_i$, belongs to
\[
 2^{jZ-H-B(u-j)}\Z\subseteq 2^{jZ-H-Bu}\Z\subseteq\Z
\]
by \eqref{eq:triplecost}. Thus $[S]_i-[S_\sigma]_i$ differs
from an integer by at most $2^{-s}$.
Finally $\|S_\sigma\|_D\le 3^u2^{Mu}\sum_y\|L_y\|_D
\le 2^{c+u(M+2)}$.
Apply \eqref{eq:truncjump} with error at most $2^{-s}$.
Here the retained sum belongs to $\mathcal A_{i+1}$.
\end{proof}

\subsection{Increasing the block length}\label{sec:cyclebatch}\label{part:87}
We construct a single table for the block lengths $w=nm$
in Section~\ref{sec:predinput}. For brevity write
$X=x+1$, $n=n_c$ and $(C,C')=(C_0,C'_0)$.
Assume the first
graph assertion of Section~\ref{sec:obstruction}, taking
$\rho=6(X+1)$ and writing $\beta$ for its error parameter.

Let $b=\lfloor n/\rho\rfloor$. Since $\rho,\beta$ are fixed
before $C,C'$, there exists $n_1=n_1(\rho,\beta)$ such that
\[
 n\ge n_1\quad\Longrightarrow\quad
 b\ge11,\qquad 1+3(\beta n+1)\le 2^{n/\rho-1}\le 2^b .
\]
Replace the constant in the cubic lower bound by its maximum
with $n_1$. This choice works for every subsequent $m$.
Assume $C'\ge32(X+1)(C+\beta)$.
For each $0\le x'\le X$ and $w=nm$, $m\ge48$, we will produce
a triple for opposite equality on four $x'w$-binary digit words with
\begin{equation}\label{eq:cycletriple}
 (E,B,Z,M)=
 (\lfloor Cw/32\rfloor,(C+\beta)Xw,\lfloor C'w/32\rfloor,
 K_*w(1+\lfloor\log_2 w\rfloor)^3).
\end{equation}
The constant $K_*$ depends on $X,\beta$ but is independent
of $C,C',n,w$. The construction is uniform in $w$ and $x'$
once a table is chosen for $n,C,C'$.

Split each word into $N=x'm$ blocks of $n$ digits. Fix one
decomposition in \eqref{eq:dyadicgraph} at length $n$ and use it
in every block. For a block $y=(y_0,y_1,y_2,y_3)$ write
$I(y)=\one_{y_0=y_2}\one_{y_1=y_3}$. Thus
\[
 I=P+S+T,\qquad |S|\le2^{-Cn},\quad
 S\in2^{-(C+\beta)n}\Z,\quad T\in2^{C'n}\Z.
\]
More explicitly, for each $1\le j\le 2^b$ the assertion gives
a single $p_j\in[0,n]\cap\Z$ and four sign functions $t_{j,v}$
as in \eqref{ringtensor}. We have
\[
\begin{aligned}
 P(y)&=\sum_{j=1}^{2^b}2^{h_j}B_j(y),\\
 B_j(y)&=
 \sum_{\substack{a,b'\in[2^{p_j}]\\ c,d\in[2^{n-p_j}]}}
 t_{j,0}(y_0,a,c)t_{j,1}(y_1,a,d)
 t_{j,2}(y_2,b',d)t_{j,3}(y_3,b',c),\\
 S(y)&=2^{-(C+\beta)n}E(y),\qquad T(y)=2^{C'n}Z(y).
\end{aligned}
\]
The lengths and exponents depend on $j$ alone. The two
integer remainders are read using all four inputs.
For $R=E,Z$, write
\[
 R(y)=\sum_{j=0}^{\beta n}r_j(y)2^j,\qquad
 r_j(y)=\operatorname{sgn}(R(y))
 \left(\left\lfloor |R(y)|/2^j\right\rfloor\bmod 2\right).
\]
The last digit is needed when $|R(y)|=2^{\beta n}$.
Writing $e_j,z_j$ for the respective digits, lift $S,T$ to
\[
 \sum_{j=0}^{\beta n}e_j X_i^{(C+\beta)n-j},
 \qquad
 \sum_{j=0}^{\beta n}z_j X_i^{-C'n-j}.
\]
Each weight $2^a$ in $P$ becomes $X_i^{-a}$. All individual
exponents have absolute value at most $(C+C'+\beta)n$.
Use the same letters for the lifts. Evaluation at $X_i=1/2$
recovers the displayed identity, which need not hold before
evaluation. Since equality of words is equality in every block,
the full indicator is the product of the $N$ block indicators.
For $N=0$ the product is one and we take $(g_0,g_-,g_+)=(1,0,0)$.
Put $\kappa=\lfloor m/12\rfloor$.
Define the following three polynomials.
\begin{itemize}
\item $g_0$ sums the choices from $(P,S,T)$ with at most
$\kappa$ occurrences each of $S,T$.
\item $g_+$ sums the choices from $(P,S,T)$ with at most
$\kappa$ occurrences of $S$ and more than $\kappa$ of $T$.
\item $g_-$ sums the choices from $(S,I,-S)$ with more than
$\kappa$ occurrences of the first alternative.
\end{itemize}
\begin{lemma}[The two exceptional polynomials]
Under\label{res:nettails} the block hypotheses above, the evaluations
of $g_0,g_-,g_+$ sum to the crossing indicator. Moreover
\[
 \operatorname{ev}(g_-)\in2^{-(C+\beta)Xw}\Z,\qquad
 |\operatorname{ev}(g_-)|\le 2^{-E},\qquad
 \operatorname{ev}(g_+)\in2^Z\Z
\]
with $E,Z$ from \eqref{eq:cycletriple}.
\end{lemma}
\begin{proof}
For the last sum group by the positions $J$ of the first
alternative. Write $P_j,S_j,T_j$ for the evaluated terms on block $j$,
so $I_j=P_j+S_j+T_j$. Then
\[
 \operatorname{ev}(g_-)=
 \sum_{|J|>\kappa}\prod_{j\in J}S_j
                     \prod_{j\notin J}(I_j-S_j).
\]
Since $I_j-S_j=P_j+T_j$, the three evaluations sum to
$\prod_j I_j$. Since $b\ge11$ implies $n\ge66(X+1)$ and
$m\ge48$ gives $\kappa\ge m/12-1\ge m/16$, we have
$64N\le w$ and $w\le16n\kappa$. Therefore
\[
 |\operatorname{ev}(g_-)|\le 2^{2N-Cn\kappa}\le 2^{-Cw/32},
 \qquad C'n\kappa-(C+\beta)nN\ge C'w/32.
\]
Indeed, $|I_j-S_j|\le 2$, and the regrouped sum has at most
$2^N$ terms. Hence its absolute value is at most
$2^N 2^N 2^{-Cn\kappa}$, with $2N\le w/32$ and $C\ge1$.
Moreover, for $a=(C+\beta)n$,
\[
 S_j,\ I_j-S_j,\ P_j=I_j-S_j-T_j\ \in\ 2^{-a}\Z .
\]
Thus $\operatorname{ev}(g_-)\in 2^{-aN}\Z$ with $aN\le (C+\beta)Xw$.
In $g_+$ first sum all contraction indices at each position
of type $P$. If $r>\kappa$ positions have type $T$, the
resulting product belongs to
\[
 2^{rC'n-a(N-r)}\Z
 \subseteq 2^{C'n\kappa-aN}\Z\subseteq 2^Z\Z ,
\]
since $C'n\kappa\ge C'w/16$ and $aN\le(C+\beta)Xw\le C'w/32$.
This uses the denominator bound for $P_j$ after evaluation.
\end{proof}

\begin{proposition}[A common table for all numbers of blocks]
Under\label{res:netpacked} the hypotheses of Lemma~\ref{res:nettails} there
is a choice of $K_*$ in \eqref{eq:cycletriple} with the
following properties.
With horizontal binary digits on edges $01,23$ and column binary digits on edges
$03,12$, write
\begin{equation}\label{eq:cyclepacked}
 g_0(y)=\sum_{c=0}^{x'}\sum_{\theta\in\{0,1\}^w}
  \sum_{\text{four edges}}\prod_{v=0}^3
   A_{cv}(\theta,y_v,\text{two incident edges}).
\end{equation}
Each edge has $x'+1$ groups of $w$ binary digits.
On horizontal edges only
the first $c$ groups may be nonzero, and on column edges only
the last $x'+1-c$ groups.
Nonzero factors with the same
$\theta$ have the same $c$.

Both exceptional polynomials and
all $A_{cv}$ have sums without translation symmetry of size
at most $M$ over a single table at $i$ on $8n+8$ binary digits with
exponent bounded by $(C+C'+\beta)n$.
Each vertex factor belongs to $\Z[X_i^{\pm1}]$ and
has norm at most $2^{2M}$, and the three full polynomials
have norm at most $2^M$, for $D\ge(C+C'+\beta)n$.
\end{proposition}
\begin{proof}

For each block encode the contraction index or a signed error
digit, also allowing the indicator and the negated small digits.
The number of choices satisfies
\[
 2^b+1+3(\beta n+1)\le 2^{b+1}<2^{b+2}.
\]
Use $b+2$ digits per block. For an ordinary contraction the
horizontal and column edges require $p$ and $n-p$ digits each,
respectively.
In $g_-$ and $g_+$ all four words are inputs to the same sum,
so that no common string is needed. In $g_-$ count only
the first of the three alternatives $(S,I,-S)$ towards the
lower bound $\kappa+1$, even when a digit in the third
alternative has the same absolute value. In $g_+$ sum the
four contraction indices in each ordinary block and test
the two counts directly. Pin every unused index digit to zero. In $g_0$ retain only the
codes for $P,S,T$. For a digit of $S$ or $T$ use no edges
and supply the four words of that block as common data.

Each vertex
checks its own word and one evaluates the signed digit.
The code and common data fit in $\theta$, since
\[
 N(b+2)+8n\kappa\le w/3+2w/3=w.
\]
Indeed $b+2\le2b$, $2Xb\le n/3$ and there are at most
$2\kappa$ exceptional blocks. After the $N$ codes, place
the four input words of each exceptional block in increasing
block order. Pin the remaining digits to zero. Each vertex
rejects invalid codes and counts both kinds of errors,
rejecting either count above $\kappa$.
Let $N_0$ be the number of ordinary blocks and $P_1$ the sum
of their horizontal lengths. Each vertex tests
$c=\lceil P_1/w\rceil$. Indeed,
\[
 0\le P_1\le N_0n\le x'w,\qquad
 N_0n-P_1\le x'w-P_1\le(x'+1-c)w.
\]
Thus $0\le c\le x'$, with $c=0$ when $P_1=0$.
Starting at the first allowed position on each edge, concatenate
the digits in block order and set every unused digit to zero.
Both ends of each edge read the same sequence of lengths from
$\theta$. Cutting its string at the successive partial sums is
inverse to concatenation, also for empty segments. For fixed block
codes and fixed inputs, the four local tests on an exceptional block
force exactly one common quadruple of words. Thus summing over the
common and edge digits counts every assignment in the expansion of
$g_0$ once. Even one nonzero vertex factor determines $c$ from
the codes in $\theta$.

For the size assertion use one table with a selector for
the vertex, the block code, the input, and either the incident
edge data or the four common words.
In the ordinary case the
vertex sign is read from the supplied contraction, with its
exponent placed at vertex zero.

The table also determines whether a code is valid, the type
of the term and which edge digits are active at a given position.
To determine the active positions on an edge one needs only
the block code and the position.

Use separate fields for the four common words and one local
word. List the incident digits in edge order in a single
field of length $p+(n-p)=n$. The total length is at most
\[
 6n+b+2+\lceil\log_2 n\rceil+2+1+5\le8n+8 .
\]
Here two digits specify the vertex, one the answer being tested
and five select the query (vertex value, validity, type,
activity on either edge, or an exceptional value). Increase
the fixed lower bound on $n$ if necessary.

For each candidate digit the table gives the indicator of
agreement with the specified value. Read the type by testing
the digits of its fixed binary code. Give unused argument
positions fixed zeros. On the full four-word input the same
table gives the indicator and signed monomials for the two
exceptional sums. Each query counts as one factor regardless
of arity, with the argument digits supplied by the input,
the summed digits or constants.

Each condition uses only signed values or the permitted
monomial. For each edge mark the active positions among
the $Nn$ possible positions, ordered within each block.
Sorting by activity and then by original position requires
\[
 O_X(w)\ \text{records of length }O_X(1+\log_2 w),
 \qquad O_X((1+\log_2 w)^2)\ \text{layers}.
\]
Each comparison has size linear in the record length.
The inverse permutation requires one switch per compared
pair on the returning digits.

For the common string sort the $4nN$ individual positions
by exceptional status and then by block, word and digit.
If $e$ blocks are exceptional, assign the first $4ne$
positions the successive digits after the codes in $\theta$.
Supply zeros for the other positions, and reject nonzero
padding in $\theta$. Reverse the switches and compare at
each vertex just the digits of its own exceptional words.
Within each ordinary block sort the $2n$ incident positions
by activity, edge and position. Exactly $p+(n-p)=n$ are
active, including when $p=0$ or $p=n$. For each sort, pad
to a power of two with entries ordered last and use Batcher's
network \cite{batcher}. Counting active positions by successive
binary additions and comparing the totals with multiples of
$w$ requires $O_X(w(1+\log_2 w))$ further operations.
Including the tests on unused digits, the total size is
$O_X(w(1+\log_2 w)^3)$.

Let $u$ be the number of summed binary digits and $v$ the
number of table factors in any of the expressions, including the
full sums. Count a choice of $c$ separately when present.
The comparisons, their switches and the answers to
digit queries have unique values for fixed input and summation
indices. For $g_0$ the additional external digits number
$w+4(x'+1)w$, from $\theta$ and the four edges. For $g_\pm$
the codes and four strings of at most $n$ digits per block
use at most $N(b+2+4n)$ digits. Both bounds are $O_X(w)$.
Each factor is zero or a signed monomial of norm at most
$2^{(C+C'+\beta)n/D}\le2$. Submultiplicativity gives
\[
 \|f\|_D\le (X+1)2^{u+v},\qquad
 u+v=O_X\bigl(w(1+\log_2 w)^3\bigr).
\]
Increasing $K_*$ covers both this bound and the size bound.
In particular the lookup
table is independent of the eventual number of blocks $m$.
\end{proof}

\subsection{Removing terms by their rank}\label{sec:rankdrop}\label{part:88}
For a cut as in Section~\ref{part:74}, a small rank
can replace the truncation estimate of Lemma~\ref{lem:triple}.
The length of a separated sum across a cut
means the number of products over $\mathcal A$ in a decomposition
as in \eqref{eq:linechange}. In the estimates below a log rank
bound $r$ means that there is such an expansion with at most
$2^r$ products, including the empty expansion for zero.
We construct the factors over $\mathcal A$ before applying
the bracket. In particular, for matrices over $\mathcal A$,
\[
 M=UV,\qquad N=ST
 \quad\Longrightarrow\quad MN=U(VN)=(MS)T .
\]
Thus a contraction along the shared index has separated length
at most the smaller of the two inner dimensions, even when
the two expansions use different factors.

\begin{lemma}[Removal of two terms of small separated length]
Let\label{lem:drop} $i\ge1$, $H_{i-1}\le H_i=h$. Assume entrywise in $\mathcal A_i$ that
\[
 \Phi=\Phi'+U+V,\qquad \max\{\|U\|_D,\|V\|_D\}\le2^{h-c}.
\]
If the separated lengths of $U$ across $a\mid(z,b)$ and of $V$
across $(z,a)\mid b$ are both $\le|T|2^{-\Delta}$, then
$\Phi\xrightarrow{i,1,c}\Phi'$.
\end{lemma}
\begin{proof}
For a term $U_\lambda(a)V_\lambda(z,b)$ of the first separated sum and
a term $F_j(x,a)G_j(y,z,b)$ of the first test expansion, the
contraction equals
\[
 \left(\sum_a U_\lambda(a)F_j(x,a)\right)
 \left(\sum_{z,b}V_\lambda(z,b)G_j(y,z,b)\right).
\]
For the other cut, write the terms as $U'_\lambda(z,a)V'_\lambda(b)$
and $F'_j(x,z,a)G'_j(y,b)$. Their contraction is
\[
 \left(\sum_{z,a}U'_\lambda(z,a)F'_j(x,z,a)\right)
 \left(\sum_b V'_\lambda(b)G'_j(y,b)\right).
\]
For either contracted matrix $M$ there are at most
$q|T|2^{-\Delta}$ choices of $(j,\lambda)$. The entry norm
uses the unsplit test, giving
$\sum_{z,a,b}\|L_{xy}(z,a,b)\|_D\,2^{h-c}\le2^h$.
Thus
\[
 \text{separated length across }x\mid y\le q|T|2^{-\Delta},
 \qquad \|M_{xy}\|_D\le2^h .
\]
Put $b_*=\lfloor Dh\rfloor$. For every nonzero coefficient $a_e$
of $M_{xy}$, integrality gives
\[
 2^{|e|_1/D}\le |a_e|2^{|e|_1/D}\le 2^h,
 \qquad |e|_1\le b_*.
\]
Thus $M\prod_{j<i}X_j^{b_*}$ is polynomial of degree at most
$2b_*$ in each variable.

On $\mathcal G=\{1,\ldots,2b_*+1\}^i$ let $\ell_\xi$ be the
tensor product Lagrange polynomials. For $m=\prod_{j<i}X_j^{b_*}$,
interpolate $mM$ and divide by $m$ to obtain
\[
 [M]_i=\sum_{\xi\in\mathcal G} c_\xi M(\xi),
 \qquad c_\xi=m(\xi)[\ell_\xi/m]_i\in\Q.
\]
Here we extend the bracket $\Q$-linearly to $\mathcal A_i\otimes_\Z\Q$,
so the coefficients are independent of the entry.
The degree restriction concerns only $mM$. To evaluate the
separated factors, put $X_j=\xi_j$ for $j<i$ and $X_j=1$
otherwise. These substitutions are defined on the entire
Laurent ring since all coordinates are nonzero. Each separated
product becomes a rational matrix of rank at most one, so
$\operatorname{rank}M(\xi)\le q|T|2^{-\Delta}$.
The sum $E$ of the two bracketed matrices satisfies
\[
 \operatorname{rank}E\le 2(2b_*+1)^i q|T|2^{-\Delta}
 \le\rho_i q|T|2^{-\Delta},\qquad |E|_\infty\le 2^{h+1},
\]
since $d(e)=d_{i-1}(e)>0$ for every retained term.
Write $M(P)_{xy}=\sum_{z,a,b}L_{xy}(z,a,b)P(z,a,b)$.
Since $M(\Phi')$ has entries in $\mathcal A_i$ and
$H_{i-1}\le H_i$, Lemma~\ref{res:snetjump} gives
\[
 [M(\Phi)]_i-[M(\Phi')]_{i+1}
 =[M(U)]_i+[M(V)]_i=E .
\]
This proves \eqref{eq:linechange} with $\rho_i\le\rho_{i+1}$
and zero error modulo $\Z$.
\end{proof}

\subsection{Permuting paired words in two stages}\label{sec:transferpair}\label{part:89}
Each cycle is a product of two reflections. Factoring
the permutation into two involutions therefore reduces
the comparison of paired words to the transpositions
treated by the table of Section~\ref{sec:cyclebatch}.

For this subsection consider a list of at most $N$ records
with at most $\tau$ address binary digits, $N\le 2^k$, $2k\le\tau$.
Assume the active names form pairs with opposite sides.
The desired test says that the two entries in each pair
are equal.

Write $m$ for the number of pairs, and let the
entry length be $bw$, $0\le b\le x+1$.
We will express this
test in terms of triples at a fresh index and new pair tests
on entries of length $w$.
Fix $q\ge1$. Assume the table of
Proposition~\ref{res:netpacked} is available at this index
for $x'=b$ and length $w$, with $w\ge C_x(\tau+1)$.
The constants here may depend on $q,x$.

The estimates below are for the sums grouped
by the crossing choices, with all matching data held fixed.

\paragraph{Constructing a permutation.}
There are $m$ inputs on one side and $m$ outputs on the other.
Use a fixed graph on two copies of the positions meeting every
rectangle with sides larger than $N/(q(x+4))$, and greedily
match active inputs to active outputs, \emph{ignoring names}.

Lemma~\ref{res:snetpartial} with parameter $\lceil q(x+4)\rceil$ gives
$O_{q,x}(N)$ edges.
At most $d\le N/(q(x+4))$ inputs and as
many outputs are left.
Place each matched input at the position
of its chosen output.
An unmatched input stays at its own
position and receives a dummy zero output.

Give every unmatched
output a dummy zero input.
This uses $m+d$ nodes.
Give the
dummy inputs and outputs names by order of occurrence in their
respective lists, using a new distinguishing binary digit.
The true
equality of names now induces a permutation $\pi$ of the nodes,
carrying input to output.

Extend by fixed points on unused
positions.
The test on the active nodes is the matrix of
$\pi$ permuting $bw$-binary digit words with the dummy words set to zero.

We must implement the construction without a table of this
permutation. On each cycle write the minimum index $r$ and
the position $p$ measured from it in the direction of $\pi$.
At position $p$ on a cycle of length $l$ also write $z=l-1-p$.
Across $v\mapsto v'$ impose
\[
 r'=r\le v',\qquad
 \begin{cases}
 p'=0,\ z=0 & (v'=r),\\
 p'=p+1,\ z=z'+1 & (v'\ne r).
 \end{cases}
\]
Test the increments as integer equalities, rejecting overflow.
The common $r$ must occur, since otherwise $p$ would
increase strictly around a cycle. Thus $r$ is its minimum.
Starting at $r$ and following the cycle gives
$p=0,1,\ldots,l-1$. Starting just before $r$ and going
backwards gives $z=0,1,\ldots,l-1$. These values satisfy
all the tests since $l\le m+d\le2m\le N\le2^k$,
so summing over the triples contributes a factor of one.

At $v$ attach $(r_v,p_v,z_v)$ to the input name and a
second triple to the output name. For $v'=\pi v$, pairing
identifies the output triple at $v'$ with the input triple
at $v$, including for dummy names. At each used position
$v'$ compare the incoming triple $(r,p,z)$ on its output
name with its own triple $(r',p',z')$ on its input name,
using the displayed conditions. Both triples are available
there. Since each field belongs to $[0,2^k)$, each triple
uses $3k\le w$ digits. Set the remaining digits to zero.

The suffix $z$ also supplies a check of the last position
of the cycle, including cycles of length one.

On a cycle of length $l$ the first reflection sends $p$ to
$z=l-1-p$. The triple at the output name gives the predecessor's
suffix, namely
\[
 z_{\pi^{-1}v}=
 \begin{cases}0 & (p=0),\\ l-p &(p>0).\end{cases}
\]
This is the second reflection $p\mapsto -p\bmod l$.
Their composition in that order sends $p$ to $p+1\bmod l$.
The common minimum and the indicated position therefore
specify each partner, also when $l=1$.

For a nontrivial transposition the two endpoints can create
a common address from the cycle minimum and the smaller position,
with opposite sides determined by the order.
Distinguish stages
and types of records by adding $O_x(1)$ binary digits.

No sorting of the original addresses is required.
Process the fixed graph in a prescribed order, accepting an
edge precisely when both endpoints are still available.
For each vertex retain the unused indicator after its last
incident edge. Prefix sums of these indicators on the two
sides give the dummy names, starting the numbering at zero.
An increment of a $(k+1)$-digit count takes $O(k+1)$ operations.
The graph has $O_{q,x}(N)$ edges. Thus matching, copying the
selected records, forming the counts and checking the triples
take $O_{q,x}(N(w+\tau+1))$ operations.

\paragraph{Each transposition.}
Write $\rho_1,\rho_2$ for the two reflections, so
$\rho_2\rho_1=\pi$. For the input and output arrays $a,b'$
on the $m+d$ nodes, including the prescribed dummy zeros, one has
\[
 \prod_v\one_{b'_{\pi v}=a_v}
 =\sum_{\lambda}
 \prod_v\one_{\lambda_{\rho_1 v}=a_v}
 \prod_v\one_{b'_{\rho_2 v}=\lambda_v}.
\]
Indeed the first product inside the sum determines the intermediate
array $\lambda$ uniquely. There is no summed word on an unused
position. A fixed point imposes ordinary equality.
For a transposition
with inputs $y_0,y_1$ and outputs $z_0,z_1$ use the crossing
on $(y_0,y_1,z_1,z_0)$.

In the ordinary term of
\eqref{eq:cyclepacked} group vertices $0,3$ at one node and
$1,2$ at the other.
Sum the column edges locally.
The two
nodes must share $\theta$ and the two horizontal edges, altogether
$2c+1$ words of length $w$.

Use pairs of records for them,
one record at each endpoint per word.
In a minus or plus
term transmit both input and output of one node to the other
in $2b$ words and evaluate the exceptional polynomial there.

In all cases use one additional pair to check the choice of
type and $c$, padding unused fields by zero.
Thus the flags
for the two kinds of exception can be read locally at a
designated end.
We count one flag per exceptional crossing.

All copies and inactive coordinates are forced, and the remaining
summations are just those in the crossing and the intermediate
word sums.

For the cut between inputs and outputs write $u,v$ for
edges $01,23$ and $d_0,d_1$ for edges $03,12$, omitting the
forced zero digits. Suppress $c,\theta$ in each $A_{cv}$.
At fixed $c$ the ordinary contribution is
\[
 \sum_{\theta,d_0,d_1}
 \left(\sum_u A_0(y_0,u,d_0) A_1(y_1,u,d_1)\right)
 \left(\sum_v A_2(z_1,v,d_1) A_3(z_0,v,d_0)\right).
\]
For fixed $(\theta,d_0,d_1)$ the first parenthesis depends
only on $(y_0,y_1)$ and the second only on $(z_0,z_1)$.
This gives a sum of outer products over the Laurent ring
before evaluation. There are $2^w$ choices for $\theta$
and $2^{(b+1-c)w}$ for each $d_i$, so the log rank is at most
\[
 (1+2(b+1-c))w=(2b+3-2c)w .
\]
For either exceptional term use the trivial bound $2bw$.
If $A$ counts the active word records in this transposition
including the two choice records, the bound in either case is
at most
\[
 2bw+5w-\tfrac12 Aw+(2x+4)w
                   \one_{\rm exceptional}.
\]
Indeed $A=2(2c+1)+2=4c+4$ in the ordinary term, giving
exactly $(2b+3-2c)w$. In an exceptional term $A=4b+2$,
so the bound is at least $2bw$ since $b\le x+1$.

\paragraph{Summing the bounds.}
For fixed discrete choices (including all types and lane
counts) let $A'$ be the number of active output records of the
whole construction, counting the two cycle-index records per
used node, and $e'$ the number of exceptional crossings.

With the matching, crossing types and lane counts fixed,
sum the internal edge and common digits within each crossing.
On all $m+d$ nodes each layer is then, up to permutations
of coordinates, a tensor product over its disjoint cycles
of lengths one and two. Thus the log ranks add as upper
bounds, with $bw$ for a fixed point. If $H_1,H_2$ denote
the layer matrices, their contraction is
\[
 H(y,z)=\sum_{\lambda}H_1(y,\lambda)H_2(\lambda,z),
\]
where $\lambda$ runs over all intermediate word tuples.
A separated expansion of either factor gives one of $H$
of the same length by summing over $\lambda$ in the other
factor of each outer product. Hence the smaller of the two
bounds suffices, and so does their average. Setting exterior
dummy words to zero restricts each outer product and preserves
the bound. Including the index records gives
\begin{equation}\label{eq:reflections}
 (m+d)(b+3)w-\tfrac14 A'w+(x+2)e'w
 \ \le\ m(b+3)w+Nw/q-\tfrac14 A'w+(x+2)e'w .
\end{equation}
Indeed, put $n=m+d$ and let $A_i,e_i$ count the
records and exceptions of layer $i$, excluding cycle indices.
Each fixed point requires $bw$ and there are at most $n/2$
transpositions per layer, so the individual bounds are
\[
 nbw+\tfrac52nw-\tfrac12 A_i w+(2x+4)e_i w.
\]

Averaging and substituting $A_1+A_2=A'-2n$ and
$e_1+e_2=e'$ gives
\[
 nbw+\tfrac52nw-\tfrac14(A'-2n)w+(x+2)e'w
 =n(b+3)w-\tfrac14 A'w+(x+2)e'w .
\]
Now $d(b+3)\le N/q$. The additional pair excludes unequal
control choices on the two sides.

There are
$O_x(N)$ records available, including inactive positions, and
the calculation apart from the new pair tests uses size
$O_{x,q}(N(M+w))$ and log norm at most the same order,
with $M$ from \eqref{eq:cycletriple}.
This proves the transfer
estimate in the form needed below.

\subsection{Reduction to few active records}\label{sec:sparsepass}\label{part:90}
Using the two arrangements of Section~\ref{sec:transferpair},
we shorten the entries from $xw$ to $w$ in three steps.
We also bound the total number of active records.

Let $\mathcal P_{\rm loc}(W,N,\tau,u)$ signify the product of
at most $W$ independent pairing tests per site, each on at most
$N$ records of address length $\tau$ and entry length $u$.
Fix $x\ge2$. Assume the crossing table for $X=x+1$,
$N\le 2^k$, $2k\le\tau$, $n_c\mid w$,
$w\ge48n_c$ and $w\ge C_*(\tau+1)$.
Constants below may be absorbed in $C_*$ by choosing it after
$x$.

Put $U=2^t WN$, assume
\[
 C_*WN\le2^t,\qquad \Delta\le v_02^t\le Uw,\qquad
 H_{i-1}\le H_i=H_{i+1}=H_{i+2}=h ,
\]
and assume \eqref{eq:predparam}.
We give three changes of the contraction. Attach to
each record position, active or inactive, two face words
$t_0,t_1$ of length $xw$, initially required to be equal.
Thus there are at most $WNxw$ face columns per side.
We shorten the entries to $w$. In the third change we may
discard all groups with more than $64U$ active records, or
just those among them rejected by the test of
Lemma~\ref{res:netrepack}.

\paragraph{First change.}
Order each active pair by its side, with $+$ first.
For a valid pair put its two words $y,y'$
and the face words of the first endpoint in the order
$(y,t_0,y',t_1)$.
Use \eqref{eq:cyclepacked} from Proposition~\ref{res:netpacked} and the two
exceptions of that crossing.
The other endpoint retains the
identity on its face, as do inactive records.

We describe the
factor at the first endpoint by grouping vertices $0,1,3$
and summing the two internal edges $01,03$.
The other endpoint
uses vertex $2$.
Across the pair transmit
\[
 \theta,\qquad \sigma_0=\text{edge }12,\qquad
 \sigma_1=\text{edge }23,\qquad
 b_0'=x+1-c,\quad b_1'=c ,
\]
where $\sigma_h$ has $b_h'w$ binary digits.
In an exceptional term
send $y'$ directly, using $x$ words in place of $\theta$
and no $\sigma$ words.
Retain a pair of records for the original
name, with entry specifying the choice of term and $c$.

It also tests the original pairing condition, including
uniqueness of each active pair.
Transmit $\theta$ or $y'$
by further pairs distinguished by fixed tags.
In detail,
make one control record for each original position, copying
the old activity, side and name.

Its word specifies the
term and $c$ at that endpoint, with the remaining binary digits zero.
Require an admissible code locally on each active record.
The pair condition on this tag is exactly the test of the
old names and of agreement of the two choices.

Thus invalid
names give zero even with arbitrary words on the other tags.
The activity of the extra records is now prescribed locally
at either end.
Pin unused auxiliary binary digits to zero.
An inactive
\emph{input} record keeps the identity on its face and
places no condition on its original word.
For either face $t_h$ the ordinary factor at the first endpoint
has log rank across
\[
 (t_h,\sigma_h)\ \big|\ \text{all its other arguments}
\]
at most $(x+2-b_h')w$.

For $h=0,1$ isolate vertices $1,3$, respectively. The
corresponding sets of shared indices are $(\theta,01)$
and $(\theta,03)$, where the edge symbols stand for their
possibly nonzero digits. If $\theta$ also occurs as an external
argument on the other side, impose equality there with the
summation index. Thus the lengths are bounded by
\[
 2^{(1+c)w}=2^{(x+2-b_0')w},\qquad
 2^{(1+x+1-c)w}=2^{(x+2-b_1')w}.
\]
For an exceptional term take $b_h'=0$ and expand in point
indicators of $t_h$, giving at most $2^{xw}$ products.

\paragraph{Second change.}
The two copies of each $\sigma_h$ must still agree.
For each $h$ and each positive length parameter $b\le x+1$
apply Section~\ref{sec:transferpair} to the records with
$b_h'=b$, with $q=2(x+2)$.
On any assignment passing the original control pairs, the
two endpoints of each pair have the same $b_h'$ and hence
enter the same sublist with opposite sides. If a name is
missing its partner, occurs twice on one side, or carries
inconsistent choices, the retained control test vanishes
identically for every assignment of the transfer variables.
Thus the transfer is used only on paired sublists. The
two copies of a transferred word may still differ. In that
case their equality indicator is zero, but the individual
terms of its crossing expansion need not vanish.
Tag all resulting lists separately and combine them with the
retained records in a single local condition.
The new address
length is at most $\tau+C_*$ since $2k\le\tau$, and one needs
at most $100(x+2)^2N$ positions per original list.

Indeed, at
each node of a sublist one uses two cycle indices and, per
reflection, at most $2(x+1)+1$ transmitted words and one
control.
For a sublist with $m_b$ pairs the $m_b+d_b$ nodes occupy
distinct original positions, since $d_b\le m_b$. With
$2(x+1)$ sublists and at most $x+1$ retained records per
original position the required number is at most
\[
 N\big(2(x+1)(2+2(2x+4))+x+1\big)\le100(x+2)^2N.
\]
An unused position has zero auxiliary data and no active
record. Use disjoint address tags for the sublist, the
reflection and the transmitted word, including a separate
tag for its control. A transposition requires $2k$ further
digits, and a cycle constraint requires the old address
or a dummy index with one distinguishing digit.

For the two changes retain at most
$\sigma=\lfloor U/(8(x+2))\rfloor$ choices of each exceptional
sign at each step.
The first change involves at most $U$
crossings.
The second involves at most $C_* U$.
Use Lemma~\ref{lem:triple} at the two successive indices.

Indeed $U\ge 2^t$ for nonempty dimensions and one can assume
$U\ge16(x+2)$ by $W,N\ge1$, $C_* WN\le2^t$ and $C_*\ge16(x+2)$.
Thus $\sigma\ge U/(16(x+2))$.
Write $B=(C_0+\beta)(x+1)w$ as in \eqref{eq:cycletriple}.
For $C_*\ge16(x+2)$, \eqref{eq:predparam} and $v_02^t\le Uw$ give
\[
 \begin{aligned}
 2C_*U&\le C_0 Uw/(256C_*),\\
 h+B C_*U&\le 2C_*(C_0+\beta)(x+2)Uw
 \le C'_0 Uw/(1024(x+2)).
 \end{aligned}
\]
Using $\lfloor aw/32\rfloor\ge aw/64$ for $a=C_0,C'_0$ yields
\[
 h\le C_0 Uw/(256 C_*),\qquad
 h+2C_* U\le \lfloor C_0w/32\rfloor \sigma,\qquad
 h+(C_0+\beta)(x+1)w C_* U\le\lfloor C'_0w/32\rfloor\sigma ,
\]
since $C_*\ge16(x+2)$. In particular, for the middle
inequality we used
\[
 h+2C_*U\le\frac{C_0Uw}{128C_*}
 \le\frac{C_0Uw}{1024(x+2)}
 \le\lfloor C_0w/32\rfloor\sigma .
\]
In \eqref{eq:triplecost} the increase in the logarithmic norm
over the original test bound is $O_x(UM)$.
To see this,
in the first change the pairs are fixed by the input and
one applies the lemma directly.

For the second application let $\xi$ comprise the first
choices, the transmitted words and the intermediate words
of the reflections. For fixed external arguments write
$P_\xi$ for the product of the first factors, including the
first count restrictions. With constants depending only on $x$,
\[
 \#\{\xi\}\le 2^{O_x(Uw)},\qquad
 \|P_\xi\|_D\le(2^{2M})^{O_x(U)},\qquad
 \sum_\xi\|P_\xi\|_D\le 2^{O_x(UM)} .
\]
Indeed each crossing has a bounded number of vertex factors
and $O_x(w)$ free binary digits, and $M\ge w$. Hence the
sum of the norms of the coefficients after multiplication
by the outer test is at most $2^{c+O_x(UM)}$.
Pad shorter products by trivial triples. In the first change
the coefficients multiplying the test are integers, and
the new vertex factors use only $X_i$. With the first choices
fixed, the coefficient in the second change, including the
first count restrictions and the new test, therefore lies in
$\mathcal A_{i+1}$. The second set of vertex factors uses only
$X_{i+1}$. At each index apply Lemma~\ref{lem:triple} once to
the whole sum for each entry, with the counts taken over all
sites. Both errors have rank correction zero.
All flags, activity and side tests can be performed locally,
except for the four total counts.
For each total, combine the $O_x(WN)$ binary digits at a
site in a balanced tree, padding by zeros to a power of two.
The $j$th level uses $O_x(1+j)$ operations per addition,
hence $O_x(WN\sum_{j\ge1}(1+j)2^{-j})=O_x(WN)$ in all.
Next add the two partial sums at sites differing in the
$j$th coordinate, for $j=1,\ldots,t$. After step $j$ the sum
ranges over the subcube obtained by varying the first $j$
coordinates and has width $O_x(j+\log(2+WN))$.
The number of operations per site is therefore
\[
 O_x\big(WN+t^2+t\log(2+WN)\big)=O_x(WN+t^2),
\]
since $2t\log(2+WN)\le t^2+\log^2(2+WN)$.

For
$W\ge 2^{\lfloor t/2\rfloor}$ this is $O_x(WN)$.
It suffices to keep the global inequalities on the counts as
indicators.
They are applied after imposing all pair tests,
so they count exactly once per crossing.

\paragraph{Two ranks after grouping.}
Fix the initial controls (activity, side, name) and both sets
of discrete choices, including the lane counts, within one
list of $J\le N$ positions.
The controls determine the matching, its cycles and hence
both reflections on each sublist.

For the first change mark an exception at the first
endpoint. In each reflection mark an exception at the
endpoint with the smaller cycle position. At all other
positions, including unused positions and fixed points of
the reflection, set the corresponding two sign digits to
zero. In particular for a fixed group the four sums of
these digits are fixed, as is every new activity digit.
Indeed the matched positions and the cycle triples depend only
on the controls, and the choice of transmitted records
depends only on the type and $c$.
Omit only groups whose contribution is identically zero
in the Laurent ring. In particular we impose no equality
of the original words when forming the groups. Sum the
word variables subject to the new pair tests, including
the words on the intermediate wires.

In particular
neither $\theta$ nor the values of transmitted edge words
are fixed when counting groups.
Let $e_1,e_2$ count exceptional crossings at the two steps,
$A_{\rm old}$ the number of retained original and common-word records,
and $A_h^{\rm tr}$ the active record count resulting from transferring
$\sigma_h$.
If there are $m$ original pairs, $2m\le J$, then
\[
 A_{\rm old}\le 4m+2xe_1,\qquad A'=A_{\rm old}+A_0^{\rm tr}+A_1^{\rm tr}.
\]
In this count the $4m$ includes a control pair and a common
word pair at each ordinary crossing.

Let $r_h$ bound the log rank separating face $h$ at all
positions from the other face and the external input.
There are $J-m$ unchanged identity factors.
Cutting the
first factors as above requires at most
$\sum_{\rm pairs}(x+2-b_h')w$.

At transfer $h$ use
\eqref{eq:reflections}, with the first endpoints on the
face side and the other endpoints on the opposite side.
Transfer $1-h$ is entirely on the opposite side.
Summing
the shared indices on their respective sides preserves each
separation.

Indeed if the first factor separates as
$\sum_i U_i(t_h,\sigma_h)V_i(z)$ and the transfer as
$\sum_j R_j(\sigma_h)S_j(z')$, contracting this wire replaces
their product by
\[
 \sum_{i,j}\Big(\sum_{\sigma_h}U_i(t_h,\sigma_h)R_j(\sigma_h)\Big)
                      V_i(z)S_j(z').
\]
The indices $z,z'$ here include all remaining wires on the
opposite side. Their subsequent contractions introduce
no further length. For fixed $h$ let $m_b$ count the original
pairs with $b_h'=b$. Only the $b>0$ classes require a transfer.
By \eqref{eq:reflections} their total contribution is at most
\[
 \sum_{b=1}^{x+1}m_b(b+3)w+(x+1)Nw/q
       -A_h^{\rm tr}w/4+(x+2)e_{2h}w ,
\]
where $e_{2h}$ counts exceptions on transfer $h$.
Since $\sum_{b=0}^{x+1}m_b=m$, the remaining contribution is at most
\[
 (J-m)xw+\sum_{b=0}^{x+1}m_b(x+2-b)w
 = Jxw+2mw-\sum_{b=1}^{x+1}b m_bw .
\]
The terms in $b m_b$ cancel and $\sum_{b>0}3m_b\le3m$, giving
\begin{align*}
 r_h&\le Jxw+5mw+(x+1)Nw/q
             -A_h^{\rm tr} w/4+(x+2)e_{2h}w,\\
 r_0+r_1&\le 2Jxw+9Nw-A'w/4+2(x+2)(e_1+e_2)w .
\end{align*}
For the second line, $e_{20}+e_{21}=e_2$ and
\[
 10m+2(x+1)N/q+A_{\rm old}/4
 \le 11m+N+xe_1/2\le 9N+xe_1/2 .
\]
The estimate includes empty sublists.

\paragraph{Third change.}
Let $J_\lambda$ be the number of positions in list $\lambda$
over all sites, including inactive positions. The face $T$
has $\log_2|T|=xw\sum_\lambda J_\lambda$. There are at most
$2^t W$ lists. In each of the two changes the two exceptional
signs occur at most $\sigma$ times each over all sites. Hence
\[
 2(x+2)\sum_\lambda(e_1+e_2)\le8(x+2)\sigma\le U .
\]
Multiplying separated expansions across lists adds their
logarithmic lengths. Write $L$ for the number of lists, so
$NL\le U$. If $\sum_\lambda A'_\lambda>64U$, then
\[
 \begin{aligned}
 \sum_\lambda(r_{0,\lambda}+r_{1,\lambda})
 &\le 2\log_2|T|+9NLw-\tfrac w4\sum_\lambda A'_\lambda
       +2(x+2)w\sum_\lambda(e_{1,\lambda}+e_{2,\lambda})\\
 &\le 2\log_2|T|+(9-16+1)Uw .
 \end{aligned}
\]
Thus $\min_{h=0,1}\sum_\lambda r_{h,\lambda}
 \le\log_2|T|-3Uw$, with the same cut for every list.
For each of at most $U$ input positions there are at most
$2^{\tau+2}$ choices of activity, side and name together.
These determine the first matching. Each first crossing has
at most $x+3$ choices, including the two exceptional signs.
They determine the transfer classes and hence the cycles
and reflections. There are $O_x(U)$ second crossings, each
with at most $x+4$ choices. Consequently the number of groups is
\[
 \le 2^{U(\tau+2)}(x+3)^U(x+4)^{O_x(U)}\le 2^{Uw}
\]
on increasing $C_*$. Since the controls are external inputs,
their point indicators belong wholly to the side opposite
the selected face in either separation.

For either cut, the total separated length of the discarded
groups assigned to that cut is at most
\[
 2^{Uw}|T|2^{-3Uw}=|T|2^{-2Uw}\le |T|2^{-\Delta}.
\]
Their norms are at most
$2^{O_x(UM)}$ by the same absolute sums as above.
The restrictions defining each group depend only on the
discrete indices. Thus the retained sum and the two discarded
sums still belong to $\mathcal A_{i+2}$. With the test bound
$c$ satisfying $c+C_*UM+s\le h$, enlarge $C_*$ in terms of
$x$ to cover the preceding norm estimates. Lemma~\ref{lem:drop}
applies at $i+2$ without introducing any new variable.

More generally let $D$ be the set of assignments of the new
activity digits rejected by a test that accepts whenever
the total activity is at most $64U$. Write $A(g)$ for the
activity vector determined by group $g$. For each group
with $A(g)\in D$ choose $h(g)$ minimizing the sum of the
logarithmic lengths, taking zero at a tie. On cut $h$ the
discarded sum then has length at most
\[
 \sum_{\substack{g:\ A(g)\in D\\ h(g)=h}}
 |T|2^{-3Uw}\le |T|2^{-2Uw}.
\]
Its norm is bounded by the absolute sum over the original
assignments in these groups. Thus the same argument applies
with this test. The choice of $h(g)$ is used only in the
rank bound.

Suppose a reduction is given for the product of the new
pairing condition with the chosen activity test. For
$W\ge2^{\lfloor t/2\rfloor}$ it gives a reduction of the
original condition with additional tuple bounded by
\begin{equation}\label{eq:threecost}
 (3,\ C_*WN M,\ C_*WN M,\ 0,\ xWNw).
\end{equation}
Indeed apply Lemma~\ref{res:netsubstitution} at $i+3$.
The coefficient comprises the vertex factors, the local
constraints and the four count restrictions, all in
$\mathcal A_{i+3}$. Its absolute sum over the internal
assignments is bounded by $2^{O_x(UM)}$. Thus the next
test exponent increases by at most $C_*UM$.
The new face is the product of the two faces, and the factor
in the separated length from the present face is at most
$2^{xUw}$. Since $U=2^tWN$, this adds at most $xWNw$
face digits per site. The activity test itself belongs to
the subsequent reduction.

In general allow another $O_x(t^2)$ for the total counts.
In the stated range for $W$, the norm and size bounds, including
the size of the test, satisfy \eqref{eq:threecost} after enlarging
$C_*$ independently of $w,t$.
One may first form all binary digits of the residual condition
as extra summed variables with uniquely enforced values to
make its input map a coordinate projection.

\subsection{Repacking the active records}\label{sec:repack}\label{part:91}
We regroup the active records of Section~\ref{sec:sparsepass}
so that $W'N'/(WN)$ grows at most polynomially in $\log x$.
The constants in the number of elementary operations may
depend arbitrarily on $x$.

\begin{lemma}[Repacking a family of lists]
Put\label{res:netrepack} $a=64N$ and take $j$ least with
$100(x+2)^2\le64\cdot2^j$.
Consider at most $W$ independent pairing tests per site as in
Section~\ref{sec:sparsepass}, each on a list of at most $2^j a$ records
with entries of length $w$.
Suppose
$2^{\lfloor t/2\rfloor+j+2}\le W\le2^t$, $t\le Nw$,
$\tau\ge 2\lceil\log_2 N\rceil$ and $w\ge C_*(\tau+1)$.

The addresses after tagging have length $\tau+O_x(1)$.
There is a test on the activity flags accepting whenever
the total activity is at most $aW2^t$.
With this test imposed,
the conditions can be checked on new lists with bounds
\begin{equation}\label{eq:compresslists}
 W'\le C(j+1)^3 W/2^j,\qquad N'\le C(j+1)2^j a
\end{equation}
and address length $\tau+O_x(1)$. Here $C$ is absolute.
All extra operations require $O_x(WNw)$ per site with no parameters.
\end{lemma}

\begin{proof}
For a list $\lambda$ write $n_\lambda$ for the number of active entries.
Set
\[
 r(\lambda)=\min\{r\in\{0,\ldots,j\}:n_\lambda\le2^r a\}.
\]
For $r\ge1$ the total bound gives
\[
 2^{r-1}a\,\#\{\lambda:r(\lambda)=r\}
 \le \sum_\lambda n_\lambda\le aW2^t.
\]
Thus each class has size at most $2^{1-r}W2^t$, using the number
of lists for $r=0$.
Compress within each
class-$r$ list by the isolating maps of Lemma~\ref{res:snetisolate}
with size bound $2^r a$ and ratio $2^{j-r}$.

Pad to $2^ja$ positions before applying the maps. There are
$j-r+6$ maps with $256\cdot 2^ra$ buckets each, so there
are $O((j+1)2^ra)$ output positions. In each round mark the
buckets containing exactly one remaining active record.
Send each such record to its first marked bucket in the
fixed order of the maps. If $u_i$ records remain before
round $i$, then $u_{i+1}\le u_i/2$, since one map alone
isolates at least half. No bucket is used twice, since its
only remaining record was removed in the round in which
it was used. Thus $1+\lfloor\log_2(2^ra)\rfloor$ rounds
suffice. Put zero in every unoccupied position. Iterate
only the assignment digits, then copy the words and their
addresses once along the selected edges.

Move lists of class $r$ intact into $O((j+1)2^{-r}W)$ positions
per site.
Use the two translations of Section~\ref{sec:router}
on $W$ positions with one active index.
At each translation
prescribe the initial segment of length equal to the local
active count as target, matching with parameter $2^r$ and
setting unmatched lists aside in extra ports.

To mark the initial segment, add the $W$ activity digits in a
balanced binary tree. The additions at level $h$ take
$O(h\lceil W/2^h\rceil)$ operations, hence $O(W)$ in all.
Decode the count by successively extending each binary prefix
by zero and one, then take suffix disjunctions of the equality
indicators. This also takes $O(W)$ operations.
Let $m_1=2^{\lfloor t/2\rfloor}$, $m_2=2^{\lceil t/2\rceil}$.
For class $r$ let $n(g)$ count the lists initially at $g$
and $n_1(g),n_2(g)$ those in ordinary positions after
each translation. The initial segment contains at most
$n(g)/m_1+1$ positions of any given residue modulo $m_1$,
and unmatched lists do not enter the translation. Applying
the same estimate at the second translation gives
\[
 n_2(g)\le m_2+\frac1{m_2}\sum_{v\in G_2} n_1(g+v)
 \le m_2+m_1+2^{-t}\sum_{u\in G} n(u).
\]
Under the total activity bound the last term is at most
$2^{1-r}W$. Since $m_2\le2m_1$ and $4m_1\le2^{-j}W$,
this implies $n_2(g)\le4\cdot2^{-r}W$.
Use $\min\{W,\lfloor4\cdot2^{-r}W\rfloor\}$ ordinary
target positions for the final placement.
Take as activity test that the counts
before this placement satisfy the bound for every class and
site.
At each of the three placements the number of targets is
at least the number of active inputs on every accepted
assignment. With one destination, Lemma~\ref{res:snetpartial}
leaves at most $a_r=\min(W,\lceil2W/2^r\rceil)$ unmatched inputs.
Since $W/a_r\le2^r$ and $W\ge2^r$, Lemma~\ref{res:snetisolate}
uses at most
\[
 256(r+6)a_r\le768(r+6)2^{-r}W
\]
extra positions per placement. Unmatched lists stay in
these positions and do not participate in later placements.
Hence every class-$r$ list occurs exactly once at the end,
either in an ordinary position or in one of the three sets
of extra positions. Multiply by the local count indicators
at all sites. Their product vanishes on rejection, so no
matching guarantee is needed there.

There are two isolation calculations. Within the original lists
there are $O_x(N)$ positions per list and
$O_x(1+\log_2 N)$ rounds. For each bucket accumulate
the count truncated at two and return the singleton
indicator to every incident position. Selecting the first
such indicator per position costs linear size in the number
of incident edges, hence $O_x(N)$ per list per round.
For the placement of whole lists
there are $W$ positions per site and at most $t+1$ rounds,
since $W\le2^t$. Once the positions are determined, the words
are sent only once per placement. The total per site is
\[
 O_x\big(WN(1+\log_2 N)+W(t+1)+WNw\big)=O_x(WNw)
\]
by $2\lceil\log_2 N\rceil\le\tau$, $w\ge C_*(\tau+1)$
and $t\le Nw$.
The class itself is computed by summing the activity digits
in each list and comparing the count to $2^r a$ for
$0\le r\le j$, within the same bound. All placements and
the acceptance test thus depend only on activity digits.

Combine $2^{j-r}$ compressed lists at a time, padding as
needed. Prefix the addresses by the $j-r$ digits of the
list position within this group. Equality of active names
now requires equality of the list positions as well, so
the combined pairing condition is exactly the product of
the constituent conditions. Thus
\[
 N'\ll\max_{0\le r\le j}2^{j-r}(j+1)2^ra=(j+1)2^ja,\qquad
 W'\ll\sum_{r=0}^j\bigl(1+(j+1)2^{-j}W\bigr).
\]
Since $W\ge2^j$, this gives \eqref{eq:compresslists}. The
assignments are unique, so summation introduces no multiplicity.
\end{proof}

Take an absolute integer $L_0\ge2$ large enough for both
bounds in \eqref{eq:compresslists}, and put
\[
 c_2=2^{\lceil\log_2(64L_0(j+1)2^j)\rceil},
 \qquad c=128L_0^2(j+1)^5.
\]
Then $N'\le c_2 N$ and
$c/c_2\ge L_0(j+1)^3/2^j$, so any number $W'$ with
$c_2W'\ge cW$ suffices. As $j=O(\log(x+2))$ we may take
$x$ so large that $c^{2E_*}\le x$ and
$64c\le x$ before choosing $C_*$. Together with
Section~\ref{sec:sparsepass} this gives the recursion
\begin{equation}\label{eq:payloadrecur}
 \mathcal P_{\rm loc}(W,N,\tau,xw)
 \quad\longrightarrow\quad
 \mathcal P_{\rm loc}(W',c_2N,\tau+C_*,w).
\end{equation}
It uses three indices and adds the sizes \eqref{eq:threecost}
with $C_*$ enlarged. The activity test is exactly of the kind
allowed in the third change. Smaller dimensions are obtained
by padding with inactive records and zeros in unused entry
coordinates.

\subsection{Computing permutation controls on short words}\label{sec:permcost}\label{part:92}
To permute the lists of Section~\ref{sec:repack} we need
only their indices. We determine the switches uniquely
so that summation over their settings preserves multiplicities.

\begin{lemma}[Unique permutation controls]
For\label{res:snetswitch} $k\ge1$, a permutation of $2^k$ positions
given by its list of images can be routed by the $2k-1$ binary switch stages of
Section~\ref{sec:evalprogram}, with a unique choice of switches
enforced by an ordinary sum of size $O(2^k(k+1)^4)$.
\end{lemma}
\begin{proof}
For $k=0$ use the identity. Uniqueness is imposed by a choice
rule since the sum is unnormalized.

At each division into halves, let $\tau_0,\tau_1$ exchange
the two edges at each input and output pair, respectively,
of the two-regular bipartite multigraph. Its edges are the
individual input positions. Traverse each component by the
permutation
\[
 (e,i)\longmapsto(\tau_i e,1-i),\qquad i\in\{0,1\}.
\]
Parallel edges give cycles of length two. More generally,
on a component with $l$ edges, label the edges cyclically
$e_0,\ldots,e_{l-1}$ with the transition from $e_0$ to $e_1$
at an input. Since $l$ is even, the states $(e_j,j\bmod 2)$
form one orbit in increasing order and the remaining states
form the reverse orbit. In each orbit use the tests of
Section~\ref{sec:transferpair} on the edge numbers. Require
the same minimum $r$ throughout, $r\le e$ at every state,
and the distance to increase by one except on entering
$r$, where it resets to zero. Reject integer overflow.
Without a visit to $r$ the distances would increase strictly
around the orbit. Hence both orbits select the least edge
and every distance is forced.

If the least edge is $e_i$, the two distances at $e_j$ are
the least nonnegative residues of $j-i$ and $i-j$ modulo $l$.
They have the same parity since $2\mid l$. Thus one edge of
each input pair and one of each output pair has each color.
Sending color zero to the first half at both ends forces both
outer switch settings. The edges of either color induce a
bijection between the corresponding half sets of positions.
Delete their
coordinate and repeat on the induced permutations.
For the
last coordinate use the single switch prescribed by the
two images.

At each level the images, inverse images, partners, cycle minima
and distances have $O(k+1)$ binary digits. In particular if
$\pi$ is the current permutation and $\iota$ interchanges
the two positions of each pair, then
\[
 \tau_0=\iota,\qquad \tau_1=\pi^{-1}\iota\pi .
\]
For a lookup, sort one value per address together with all
requests by address. Place the value first at each tie and
order requests by their original indices. Copy the most recent
value to each request by a single pass, then reverse the
comparators using their recorded decisions. Every request
therefore receives a unique answer, even at repeated addresses.
Sorting $(\pi(e),e)$ by the first component gives $\pi^{-1}$.

Sum over all possible minima and distances for all states
simultaneously. For each state, look up its successor and
the two integers assigned to it and impose the preceding
equalities and inequalities. This uses a bounded number of
sorts, independent of the cycle lengths. The orbit argument
gives exactly one nonzero summand. The two outer switches
then order the input and output pairs by color. Deleting
the color coordinate gives the two permutations for the
next level. More explicitly, for each color and each input
pair, read the image of its unique edge of that color and
delete the output pair digit. Every output pair occurs once
because its two edges have opposite colors. The recursive
lists of images are therefore determined without further
choices.

Pad the combined lists of $O(2^k)$ records to a power of two
with distinguished final entries. A bitonic merge on $2^a$
records takes $a$ comparator stages, so sorting takes
$\sum_{j=1}^a j$ stages. Each comparator on these short
records uses $O(k+1)$ binary operations. Summing over all
components at a level and then over the $k$ levels gives
\[
 O\big(k\,2^k(k+1)^3\big)=O\big(2^k(k+1)^4\big).
\]
\end{proof}
For a paired list with $\tau$-binary digit names, first sort the short
records, with active entries first.
Require the active
length to be even, consecutive pairs to have the same
name and opposite sides, and the names of successive pairs
to be strictly increasing.

Write $S$ for the sorting permutation, retaining the original
indices to break ties, and $D$ for the permutation swapping
the members of each consecutive active pair in sorted order
and fixing inactive positions.

Use Lemma~\ref{res:snetswitch} to route $S^{-1}DS$ on the original
positions.
Its list of images is computed by a lookup and
an inverse sort on the short indices.
Invariance
under this permutation tests exactly the desired entry
equality.
The controls use $O(2^k(k+\tau+1)^4)$ elementary operations.

\paragraph{Grouping stages.}
\begin{lemma}[Grouping switch stages]
Let\label{res:snetgroup} $\eta=\lceil k/2\rceil$. A pair list on $2^k$ positions
with names of length $\tau$ and entries of length $u$ reduces
to at most $3\cdot2^\eta$ pair lists of at most $2^{\eta+1}$
records with names of length $\eta$ and entries of length $u$.
The extra size is $O(2^k((\tau+k+1)^4+u))$.
\end{lemma}
\begin{proof}
A run of switches on $b$ coordinates can be checked by one
family of pair lists.
In each group of $2^b$ positions propagate
short position indices through the chosen switches.
Give the
input record its own index and the output record the arriving
index, with opposite sides.

In a group with run permutation $\pi$, the two records of
address $i$ are therefore the input at $i$ and the output
at $\pi i$. All $2^{b+1}$ records are active. Their pairing
condition is
\[
 \prod_{0\le i<2^b}\one_{a_{\rm out}(\pi i)=a_{\rm in}(i)}.
\]
Keep the validity test on the sorted names and sides, with
indicator $I$. On failure one may take the identity permutation
for the switches. On success let $\pi_1,\ldots,\pi_d$ denote
the permutations of the successive runs, with product
$\pi_d\cdots\pi_1=S^{-1}DS$. For the original array $a$, set
$a_0=a_d=a$. The full pairing indicator is
\[
 I\sum_{a_1,\ldots,a_{d-1}}
 \prod_{j=1}^d\prod_v
 \one_{a_j(\pi_j v)=a_{j-1}(v)}.
\]
The first $d-1$ runs force the intermediate arrays, even
when words repeat. The last checks invariance.
In particular with
$\eta=\lceil k/2\rceil$, pad to $2^{2\eta}$ positions and
group the switch order into three runs, first on the first
$\eta$ coordinates, then forward and back on the remaining
ones, then on the first ones again.

For $k\ge1$ each run fixes $\eta$ digits. Thus it has
$2^\eta$ groups, each using $2^{\eta+1}$ records. Propagating
the $\eta$ digits of each index through at most $4\eta-1$
stages uses $O(2^{2\eta}\eta^2)$ operations. The two intermediate
arrays have $2^{2\eta+1}u$ digits in all. Since
$2^{2\eta}\le2^{k+1}$, adding the control calculation gives
$O(2^k((\tau+k+1)^4+u))$. For $k=0$ a single position
must be inactive, which is tested directly.
\end{proof}

\subsection{Iteration and global pairing}\label{sec:globalpair}\label{part:93}
We prove \eqref{eq:pairbox} by combining the regrouping
of Section~\ref{sec:repack} with the permutation estimate
of Section~\ref{sec:permcost}. It suffices for
Section~\ref{sec:simscales} to take $t$ sufficiently large
in terms of the fixed constants. Since $2^t\ge C_2v\ge C_2$,
we may absorb this threshold into $C_2$.

\paragraph{The local iteration.}
Pad the initial lists to $2^{k_{\rm in}}$ positions, with
$k_{\rm in}\le t$ and $O_x(t)$ address digits. In both
applications take $u\ge(3t)^{C_2}$ and a volume $V$ with
\[
 2W2^{k_{\rm in}}u\le V,\qquad
 2^{\lfloor t/2\rfloor+k_{\rm in}+C'}u\le V,\qquad
 C'v_0\le V,\qquad C'V\le2^t,
\]
where $C'$ is sufficiently large in terms of $x,C_*,c_2$.
The dependence on $k_{\rm in}$ allows shorter lists in
Section~\ref{sec:consrec}. For \eqref{eq:pairbox} we have
$k_{\rm in}\le\lceil t/4\rceil+1$ and can take a fixed
multiple of $v$ by increasing $C_2$.
Put $l_t=1+\lfloor\log_2 t\rfloor$ and round the length up to $x^{l_t}w_*$, where
\[
 w_*=n_c\left\lceil\frac{u}{x^{l_t}n_c}\right\rceil,\qquad
 u\le x^{l_t}w_*<u+x^{l_t}n_c\le2u .
\]
Indeed $u\ge(3t)^{C_2}$ and $n_c\le t$, so for $C_2$
sufficiently large in terms of $x$ we also have $w_*/t^5\to\infty$.
The first inequality for $V$ already accounts for this
rounding. At each step denote the current length exponent
by $k$, initially $k_{\rm in}$.

At a step with entry $xw$, put $\eta=\lceil k/2\rceil$.
Lemma~\ref{res:snetgroup} gives at most $3W2^\eta$ lists
of at most $2^{\eta+1}$ records with $\eta$ address binary digits.
Use bounds
\[
 N=2^{\eta+1},\qquad \tau=2(\eta+1),\qquad
 W_*=\left\lceil\frac{12V}{N xw}\right\rceil.
\]
Inductively $W2^k xw\le V$, so
\[
 3W2^\eta N xw=6\cdot2^{2\eta-k}W2^k xw\le12V.
\]
Set $b_0=4+2\lceil\log_2 c_2\rceil$. The numerical recurrence
$k_{\rm next}=\lceil k/2\rceil+1+\lceil\log_2 c_2\rceil$
can be iterated before constructing any lists. It preserves
$k\le\max(k_{\rm in},b_0)$. In particular
$Nxw\le2^{k_{\rm in}+b_0+2}u$. For the fixed $j$ of
Lemma~\ref{res:netrepack} choose $C'\ge b_0+\max(C_*,j+2)+2$.
Then
\[
 \frac V{Nxw}\ge2^{\lfloor t/2\rfloor+C'-b_0-2}
 \ge2^{\lfloor t/2\rfloor+\max(C_*,j+2)},\qquad
 12V/x\le W_*Nw\le13V/x .
\]
The upper bound follows from $W_*Nxw\le12V+Nxw$.
Choose $C'\ge\max\{x,13 C_*\}$ also. Then
\[
 W_*Nw\ge12V/x\ge v_0,\qquad
 C_*W_*N\le13C_*V/(xw)\le2^t.
\]
In particular $2^{\lfloor t/2\rfloor+C_*}\le W_*\le2^t$.
At step $i=0,\ldots,l_t-1$ the shorter length is
$w=x^{l_t-i-1}w_*$. Thus $n_c\mid w$ at every step, and
$w_*/t^5\to\infty$, $n_c\le t$ and $\tau=O_x(t)$ give
\[
  Nw\ge t,\qquad w\ge\max\{48n_c,C_*(\tau+1)\}.
\]
Apply \eqref{eq:payloadrecur} and set
\[
 W_{\rm next}=\lceil cW_*/c_2\rceil,\qquad
 k_{\rm next}=\eta+1+\lceil\log_2 c_2\rceil .
\]
Since $W_*\ge c_2$ for large $t$, the new count is
at most $2cW_*/c_2$. Thus
\[
 W_{\rm next}2^{k_{\rm next}}w\le
 4cW_*Nw\le52cV/x\le V.
\]
This proves the volume bound for the next step. The estimate
$W_*Nw\le13V/x$ uses $Nxw\le V$.
On the next lists we may use the address bound $\tau+C_*$,
since
\[
 2k_{\rm next}=\tau+2\lceil\log_2 c_2\rceil\le\tau+C_* .
\]
For the next grouping we may discard any unused address
digits that are fixed to zero. In particular all address lengths
are $O_x(t)$. Writing $k_i$ for the exponent after $i$ steps gives
\[
 k_{i+1}\le k_i/2+2+\lceil\log_2 c_2\rceil,\qquad
 k_i\le 2^{-i}k_{\rm in}
       +(1-2^{-i})(4+2\lceil\log_2 c_2\rceil).
\]
This also justifies the uniform upper bound used to choose $C'$
before the iteration.

By Lemma~\ref{res:snetgroup} the grouping has size
$O_x(W2^k(t^4+xw))=O_x(V)$ per site since
$W2^kxw\le V$ and $w_*/t^5\to\infty$. The input and output
records of the grouping use $O_x(V)$ digits per site by
$W_*Nxw\le13V$ and the address bound. Sum over the connecting
arrays, imposing their construction by graph indicators.
If these arrays have $a$ columns, the coefficient has
absolute sum at most $2^{a2^t}$ for fixed external inputs,
since each graph indicator has values in $\{0,1\}$.
Thus \eqref{eq:cellcompose} adds $a=O_x(V)$ to the log norm
per site and adds no face or parameter columns.

At each step the additional face has at most
$xW_*Nw\le13V$ columns. For the remaining contributions
\eqref{eq:threecost} gives, with the constant in
\eqref{eq:cycletriple},
\[
 C_*W_*NM=C_*K_*W_*Nw[w]_2^3
 \le(13C_*/x)K_*V([u]_2+1)^3 ,
\]
since $w\le2u$. This bounds both the additional size and
the log norm per site apart from the preceding $O_x(V)$.

After $l_t$ steps, $k=O_x(1)$ and direct tests require $O_x(V)$,
even comparing every pair of positions. On a constant-height
interval an exact indicator can be used at zero bracket size.
The total is therefore $3l_t$ indices, $O_x(l_t V)$ face
columns and $O_x(K_*l_t V(1+\log_2 u)^3)$ size and log norm.
No parameters were needed.

\paragraph{From all sites to local lists.}
For this paragraph let $N'=\lfloor v/u\rfloor$, increasing
the given number of positions per site if necessary. All
added positions are inactive with prescribed zero data.
Pad further to $P=2^s$, the least power of two
at least $N'$. From the hypotheses of \eqref{eq:pairbox},
\[
 2^{\lfloor3t/4\rfloor+C_2}\le N'\le P<2N'
 \le\frac{2v}{u}\le \frac{2^{t+1}}{C_2u}.
\]
Hence $\lceil t/4\rceil\le s\le t$.
Regard the site and column
binary digits together as the position index.

Use the global permutation
of Section~\ref{sec:permcost} on these positions, with the
$2t$-binary digit names.
The ordinary control calculation has global
size $O(P2^t t^4)$, including the binary switches on short
indices.

The inputs of this calculation are the names, activities and
sides. Include its switch outputs and rejection digit as
additional inputs to its graph indicator. Together these
occupy $O(Pt)$ columns, since there are $O(t)$ stages.
Apply Lemma~\ref{res:netpermutation} with $X=\lceil C Pt^4\rceil$
for a sufficiently large absolute $C$, padding by unit factors.
The required upper bound follows from
\[
 X\le1+2Ct^4v/u\le2^t .
\]
The size per site is $O(Pt^8)$ and the number of parameter
columns is $O(Pt^6)$.
The parameter array
specifies only the fixed calculation.

The flags and names
determine the switches.
On invalid lists output a rejection digit and fixed switch
values. Impose acceptance by fixing the rejection digit to
zero in the graph indicator before summing the switch values.

Group each direction of the switch order into a bounded number
of runs on at most $b=\lceil t/4\rceil$ coordinates, breaking
at the site and column boundary.
A run on column coordinates
needs only local pair tests.

A run on $a\le b$ site coordinates
can be conjugated to such a run by exchanging the $a$ site
binary digits $g$ with $a$ column binary digits $d$ (there are enough column binary digits).
With addition in $\mathbb F_2^a$ the exchange is
\[
 (g,d)\longmapsto(g,d+g)\longmapsto(d,d+g)
 \longmapsto(d,g).
\]
In the middle map, at column $d'=d+g$, the site changes
by $d'$ on the selected coordinates and by zero elsewhere.
Thus its translation depends only on the column. The exchange
is its own inverse, so the same three maps restore the original
coordinates after the run.
The other two are permutations within a site, checked by
the pair lists with addresses given by the indicated sums.
The site binary digits themselves can be included in the parameter array.

The controls of the conjugated run are obtained by the
same reindexing of the short data in the fixed computation.
Consequently only $O(1)$ transfers of whole words per
position occur.
Sum over the intermediate arrays, identifying the final
array with the initial one. For a fixed translation $s_d$
of column $d$, impose
\[
 \prod_{g,d,j}\one_{B_{g,d,j}=A_{g+s_d,d,j}},
\]
where $j$ runs over the $u$ entry digits and $A,B$ are the
successive arrays. This uses $Pu$ factors per site. Likewise
place the calculated addresses in summed columns, imposing
their values by ordinary factors. Then each argument of the
local pair tests is read at the same site by a projection,
as required in \eqref{eq:premid}. The extra width is
$O(Pu+Pt)=O(v)$.

Each internal array is uniquely forced by its predecessor.
For a local run on $a\le b$ digits, partition the columns
into $P/2^b$ groups by fixing $s-b$ of the untouched digits.
In such a group write $h$ for the $b-a$ remaining untouched
digits and $i$ for the $a$ input digits. For the permutation
$\pi_h$ of this run give the input $(h,i)$ and output
$(h,\pi_h(i))$ opposite sides and the same address $(h,i)$.
The output address is computed by passing the short indices
through the switches. Every address occurs once on each side,
so the test is precisely equality of the transported entries.
There are at most $2\lceil t/b\rceil+2\lceil s/b\rceil$
runs before the exchanges, each requiring at most five local
runs including the two exchanges. Since $s\le t\le4b$,
there are at most $16$ runs before the exchanges. Consequently
\[
 W\le80P/2^b,\qquad k_{\rm in}=b+1,\qquad
 W2^{k_{\rm in}}u\le160Pu\le320v .
\]
Also $\lfloor t/2\rfloor+b+1\le\lfloor3t/4\rfloor+2$,
so $2^{\lfloor t/2\rfloor+k_{\rm in}+C'}u\le v$ for
$C_2\ge C'+2$.
Including the site digits, the parameter count is at most
$Xt^2+t=O(N't^6)\le N'(3t)^{11}$ for large $t$. The control
size satisfies $Pt^8\le2v t^8/u\le2v$. The $O(v)$ columns
of intermediate words and short data are summed with an
indicator coefficient. By \eqref{eq:cellcompose} they add
$O(v)$ to the size and log norm per site, with no increase
in the face. Thus the local iteration with $V=640v$ gives,
for a fixed $C''$ independent of $C_2$,
\[
 \begin{gathered}
 \text{face width}\le C''l_t v,\\
 \max\{\text{size},\text{log norm per site}\}
 \le C'' K_* l_t v[u]_2^3 .
 \end{gathered}
\]
Taking $C_2\ge\max(640C',C'')$ in addition to the earlier
lower bounds proves \eqref{eq:pairbox}.

\subsection{From pairs to consistency and back}\label{sec:consistency}\label{part:94}
To prove \eqref{eq:consbox} after the pairing estimate of
Section~\ref{sec:globalpair}, we must allow addresses as long
as the words themselves. Comparing whole records in a binary
sorting network would introduce a factor of order $k_c^2$.
A signed sum expresses pairing in terms of consistency.
Conversely, stable sorting on shorter digits reduces
consistency to pairing.

\paragraph{The signed test.}
\begin{lemma}[Pairing by signed summation]
For\label{res:snetsigned} a pair list on at most $2^p$ positions
with address and entry lengths $a,u$, the pairing indicator is
a signed sum of consistency indicators on the same positions.
Each consistency record has length $a+u+2p+3$.
\end{lemma}
\begin{proof}

Index the positions injectively by integers $0\le i<2^p$.
Write $\epsilon_i,\rho_i$ for activity and side, $A_i$ for
the address and $u_i$ for the entry.
Use the consistency record
\[
 \big((\epsilon_i,A_i),\,(v_i,j_{i,0},j_{i,1})\big),
 \qquad v_i\in\{0,1\}^u,\quad 0\le j_{i,b}<2^{p+1}.
\]
Sum over its last three fields with weight
\[
 \chi(j_{i,0})\chi(j_{i,1}),\qquad
 \chi(j)=(-1)^{\lfloor j/2^p\rfloor},
\]
subject to
\[
 v_i=\epsilon_i u_i,\qquad
 j_{i,b}=
 \begin{cases}
  0&\epsilon_i=0,\\
  i&\epsilon_i=1,\ b=\rho_i,\\
  \text{arbitrary}&\epsilon_i=1,\ b\ne\rho_i .
 \end{cases}
\]
The first constraint is digitwise. Each digit condition in
the second uses just $\epsilon_i,\rho_i$ and the digit tested,
since $i$ is fixed. A single factor on the two leading digits
gives the sign. Thus \eqref{eq:premid} uses projections only,
$u+2p+2$ summed digits and $u+2p+3$ factors per position.
The address has $a+1$ digits and the entry $u+2(p+1)$.
An inactive position contributes its unique all-zero entry
with weight one. Its address cannot equal an active address.

For each name $A$ let $I_{A,b}$ be the active positions with
address $A$ on side $b$. Consistency forces a single common
triple $(v,j_0,j_1)$ whenever $I_{A,0}\cup I_{A,1}\ne\varnothing$.
In particular
\[
 j_b=i\quad(i\in I_{A,b}),\qquad
 v=u_i\quad(i\in I_{A,0}\cup I_{A,1}).
\]
Thus $\# I_{A,b}\ge2$ for either $b$ gives zero.
For a singleton the involution $j\mapsto j+2^p\bmod 2^{p+1}$
preserves consistency and reverses sign. For an opposite pair
at $i,i'$ the free fields are forced to $i',i$. Thus the
respective contributions for a singleton and a pair are
\[
 \sum_{j<2^{p+1}}\chi(j)=0,\qquad
 \chi(i')\chi(i)\one_{u_i=u_{i'}}=\one_{u_i=u_{i'}} .
\]
In the pair case the weight is
$(\chi(i)\chi(i'))^2=1$, since both prescribed positions
are less than $2^p$. The variables of distinct names are
disjoint, so the finite sum factors as the product of these
contributions. The empty list gives the empty product $1$.
\end{proof}

\paragraph{Sorting by digits.}
\begin{lemma}[Consistency by successive digit sorts]
Let\label{res:snetdigits} $G,B,\beta'$ be positive integers.
Consider a list of at most $GB\beta'$ positions,
each with combined address and entry length at most $b'$.
Suppose $L'd\ge b'+1$.
The consistency condition reduces without multiplicity to
pairing conditions as follows.

For $n'\ge B+L'2^d$ and entry width $b\ge L'd+b'+1$,
the required lists of pairs per original list are
\begin{equation}\label{eq:digitsizes}
 \begin{array}{c|c|c|c}
 \text{number}&\text{positions}&\text{address binary digits}&
                 \text{entry binary digits}\\ \hline
 L'G&2n'\beta'&\lceil\log_2(n'\beta')\rceil& b\\
 L'&2Gn'&\lceil\log_2(Gn')\rceil& \beta'b .
 \end{array}
\end{equation}
All other operations use
$O((L'+1)Gn'\beta'(b+\log_2(Gn'\beta')+1))$ binary digits and factors.
\end{lemma}
\begin{proof}
Pad the concatenation of address and value to $L'd$ binary
digits, with a separate digit within this length distinguishing
a real record from padding. Use fixed zero digits elsewhere.
Every slot thus has a fixed encoding of length at most $b$,
since $L'd\ge b'+1$ and $b\ge L'd+b'+1$.
Order the real records with address most significant, then
value. Sort stably in $L'$ passes of $d$ binary digits each,
least significant first. The final comparison of adjacent
real records with the same address checks consistency.
Maintain $G$ consecutive
groups, each with $n'$ packets of $\beta'$ coordinates.

Initially
put consecutive blocks of $B\beta'$ input positions into
successive groups, using their first $B$ packets.
Vacant coordinates
are zero with a separate activity binary digit.
At a digit, sort the
active records within each group stably, starting each new
digit value at a packet boundary.

Fill each run tightly up
to the last packet and use its initial coordinates there.
Leave no
empty packets between runs.
This uses the first line of
\eqref{eq:digitsizes}.
A pair transmits each active record
to its assigned output, retaining the source position.

Require weakly increasing digits, strictly increasing source
positions for equal digits, and the stated filling rules.
Use zero for unused names.
These tests force the stable result.
At the start of pass $j$ each group contains at most
$B+(j-1)2^d$ occupied packets. If $h_a$ is its number
of records of digit $a$, then
\[
 \sum_{a<2^d}\left\lceil h_a/\beta'\right\rceil
 \le\frac{\sum_a h_a}{\beta'}+2^d\le B+j2^d\le n'.
\]
Thus even before redistribution the assigned packets fit
in each group.

The nonempty packets in each group form an initial segment.
Let $M_j$ be their total number after digit $j$. Each group
adds at most $2^d$ packets, so
\[
 M_j\le M_{j-1}+G2^d\le G(B+j2^d).
\]
Redistribute them in order among the $G$ groups, giving one
extra packet to each of the first $M_j\bmod G$ groups.
The largest group has $\lceil M_j/G\rceil\le B+j2^d$ packets.

The second line of \eqref{eq:digitsizes} allows us to move entire nonempty packets, ordered
by digit and then by source packet position, using that
position as name.
The new placement is unique by the
balancing rule.
For uniqueness, let $m_1,\ldots,m_G$ be the output packet
counts. Require initial segment occupancy in each group and
\[
 m_1\ge\cdots\ge m_G,\qquad m_1\le m_G+1 .
\]
The pair test gives $\sum_i m_i=M_j$. Writing $M_j=Gq+r$,
$0\le r<G$, the only possibility is
\[
 m_i=q+\one_{\{i\le r\}}\qquad(1\le i\le G).
\]
Indeed all counts are equal or take two consecutive values,
and the larger counts precede the smaller ones.
Set unused packet names and vacant data to zero. Transmit
all $\beta'$ slots of the packet, including their indicators
of occupancy, in the prescribed $\beta'b$ digits.
Compare consecutive occupied packets, including across
group boundaries, in the order of digit and source packet
position. The ordered positions of the source packets are
the lexicographically ordered pairs (group, position within
group). No packet mixes distinct digits. Within one digit
the first sort preserves order inside each source group and
the second restores the order of those groups. Hence the pass
is stable on the concatenated list. Induction on the passes
now gives order by the last $jd$ digits after pass $j$.
A running count in each group uses
$\lceil\log_2(n'+1)\rceil$ digits. Increment it by the
occupancy digit of the next packet, using one carry per
digit, and compare the final counts in adjacent groups
and in the first and last groups. Across vacant positions
propagate the last occupied key and a digit indicating
whether one has occurred. Each update and comparison uses
$O(b+\log_2(Gn'\beta')+1)$ binary operations, with all
intermediate digits uniquely determined.

The same
propagation across vacant coordinates checks the final consistency
condition.
In particular the pair conditions can be imposed
simultaneously on guessed intermediate arrays.
The first
digit has the fixed input order and at each stage all arrays
and names are forced.

Conversely the stable sort gives
such an assignment.
This proves \eqref{eq:digitsizes}
without a multiplicity factor.
\end{proof}

\subsection{The consistency recursion}\label{sec:consrec}\label{part:95}
We iterate the reductions of Section~\ref{sec:consistency}
until $k\le k_t$, when we can sort directly. We estimate
the total length $V_k$ at each stage.

All constants in $O(\ )$ below are
fixed before $t$ tends to infinity. We are free to take $x$
so large in Section~\ref{sec:repack} that $c^{2E_*}\le x$,
and $c_2$ a power of two, rounding up.

At a stage with parameter $k\le k_c$ take $W$ lists of
$2^{2k}$ positions of combined length at most $Hk$, where
$H$ is a sufficiently large fixed multiple of $C_*+1$.
Put $V_k=W2^{2k}(k+1)$. Initially take
$W=\lfloor v/(2^{2k_c}(k_c+1))\rfloor$. This suffices by
Section~\ref{sec:predinput}, and
\[
 W\ge 2^{\lfloor t/2\rfloor+k_t},\qquad v/2\le V_{k_c}\le v.
\]
Indeed $t^{C_3}\ge k_c+1$ and the quantity rounded down
is at least $2^{\lfloor t/2\rfloor+k_t}$. Pad to $W$ lists
with whole constant lists, each having consistency indicator
one. If $k\le k_t$, a bitonic sort on $2^{2k}$ positions
uses $O(2^{2k}(k+1)^2)$ comparators per list. Each uses
$O(Hk)$ binary operations with fixed choices for ties.
Thus the size is $O(V_k(k_t+1)^2)$, with no new indices
or face. The sorted records $(a_i,u_i)$ are unique, so
the resulting indicator is
\[
 \prod_i \one_{a_i\ne a_{i+1}\ \text{or}\ u_i=u_{i+1}}
\]
over consecutive pairs in each list. Its norm is at most one.
Thus $(k_t+1)^2$ enters only the size bound in \eqref{eq:consbox}.
Otherwise take a large fixed integer $r_0$, and fix
$\mu=\lfloor x^{r_0}/(10H)\rfloor\ge2$.
Put
\[
 k'=\lfloor k/\mu\rfloor,\qquad
 L'=2H\mu+1,\qquad d=k',\qquad
 w=n_c\left(\left\lfloor(5C_*+48)k'/n_c\right\rfloor+1\right).
\]
Fix $H\ge 6C_*+60$ before $r_0$. For $k>k_t$ the bound
$k'\ge k_t/\mu-1$ allows us to increase $C_3$ so that
$k'\ge n_c+r_0C_*+1$ and $k'$ exceeds any required fixed
multiple of $(1+\log_2 t)^2$.
Then $\mu k'\le k<2\mu k'$,
$Hk+1\le L'd$, and
\[
 L'd+Hk+1\le2L'k'\le x^{r_0}k'\le b=x^{r_0}w,
 \qquad w\le(5C_*+49)k'.
\]
In particular
\begin{equation}\label{eq:conswidth}
 4k'+r_0 C_*+w+4k'+3\le Hk'.
\end{equation}

Choose $\beta'$ a power of two between $t^P$ and $2t^P$,
with $P\ge C_2+1$ fixed before increasing $C_3$. Set
\[
 N=2^{2k'}/c_2^{r_0},\qquad n'=N/(2\beta'),\qquad
 B=n'/2,\qquad G=4\cdot2^{2k}/N.
\]
All are integers. Indeed $r_0\log_2 c_2+\log_2(4\beta' L')\le k'$
since $\log_2\beta'\le1+P\log_2 t$. Hence
\[
 B=\frac{2^{2k'}}{4\beta'c_2^{r_0}}\ge L'2^{k'},
 \qquad GB\beta'=2^{2k},\qquad n'=2B\ge B+L'2^{k'}.
\]
Thus both lines of \eqref{eq:digitsizes} apply.

\paragraph{Short lists.}
The first line gives $WL'G$ lists of $N$ positions and
address length at most $4k'$.
Pad their number to
$c_2^{r_0}U'$, where $U'=\lceil WL'G/c_2^{r_0}\rceil$.
Use \eqref{eq:payloadrecur} $r_0$ times, successively
multiplying the number of lists by $c/c_2$, the number of
positions by $c_2$ and dividing the entry by $x$.

At step $0\le j<r_0$ write
\[
 W_j=c^jc_2^{r_0-j}U',\qquad N_j=c_2^jN,\qquad
 w_j=x^{r_0-j-1}w .
\]
The entry length goes from $xw_j$ to $w_j$, with $n_c\mid w_j$,
$w_j\ge w$ and $c_2 W_{j+1}=cW_j$ (put $W_{r_0}=W'$).
The address bound $\tau_j=4k'+j C_*$ satisfies
\[
 2\lceil\log_2(c_2^jN)\rceil
 =4k'-2(r_0-j)\log_2 c_2\le\tau_j,\qquad
 C_*(\tau_j+1)\le5C_* k'< w
\]
by $k'\ge r_0C_*+1$. Also $n_c\mid w$ and
$w>48k'\ge48n_c$. The product of list and
position counts times $w$ is at least
\[
 WL'GNw=4WL'2^{2k}w\ge V_k\ge v/2\ge v_0 .
\]
Also $N\ge t$ and $G/c_2^{r_0}=4\cdot2^{2(k-k')}$.
In particular $U'=4WL'2^{2(k-k')}$ is already integral.
Every intermediate list count is at least $W$, as is
the next count $W'=c^{r_0}U'$. Hence all counts exceed
$2^{\lfloor t/2\rfloor+C_*}$ by the initial bound and the
choice of $C_3$. Take $C_*$ larger than $j_0+2$, where $j_0$
is the fixed parameter of Section~\ref{sec:repack}.

In fact the product of the intermediate list and position
counts is
\[
 c^j c_2^{r_0}U'N=4c^j WL'2^{2k}.
\]
Multiplying by $C_*$ gives at most $4C_*c^{r_0}L'V_k$,
which is at most $2^t$ by the volume bound below.
At the end there are $W'=c^{r_0}U'$ lists on
$2^{2k'}$ positions with entry $w$.
After $r_0$ applications the address length is at most
$4k'+r_0 C_*$. In Lemma~\ref{res:snetsigned} take $p=2k'$.
The resulting consistency records have total length at most
\[
 (4k'+r_0 C_*+1)+(w+2(2k'+1))\le Hk'
\]
by \eqref{eq:conswidth}. Append fixed zero digits to the
entry if necessary. Equality of entries is unchanged.

\paragraph{Long lists.}
The second line consists of $WL'$ lists with
$2Gn'=4\cdot2^{2k}/\beta'$ positions and entry $\beta'b$.
The entry width is between $t^P$ and $O_x(t^{P+1})$.
Indeed $1\le b=x^{r_0}w\ll_x k\le t$ and
$L'b\ll_x k$. Since $Gn'\beta'=2\cdot2^{2k}$,
\[
 WL'(2Gn')(\beta'b)=4WL'2^{2k}b\ll_x V_k,\qquad
 \log_2(2Gn')=2k+2-\log_2\beta' .
\]
The names have $O_x(t)$ digits.

To apply the local iteration in Section~\ref{sec:globalpair},
write $u=\beta'b$, $k_{\rm in}=\log_2(2Gn')\le2k+2$.
Take $V$ a sufficiently large fixed multiple of $V_k$,
so $2WL'2^{k_{\rm in}}u\le V$. Then $u\ge(3t)^{C_2}$
for large $t$, and
\[
 \frac{V}{2^{\lfloor t/2\rfloor+k_{\rm in}}u}
 \gg_x 2^{2k_c+k_t-2k}t^{C_3-P-1}\ge2^{C'}
\]
by $V_k\ge v/2$, $k\le k_c$ and $C_3>P+1$.
In fact $2^{\lfloor t/2\rfloor+2k_c+k_t}t^{C_3}\le2^t$
implies $2k+2\le t$ for large $t$. Also
$V_k\ge v/2\ge C_3v_0/2$, so taking $C_3\ge2C'$ gives
$C'v_0\le V$.
The upper bound $C'V\le2^t$ follows from the volume bound
below. Thus $3l_t$ indices suffice, with no parameters.
Apply the product-face calculation of
Section~\ref{sec:cellpass} with $S,L$ the two lines of
\eqref{eq:digitsizes}.

Use the short lists and their
recursive continuation first, then the long lists.
The intermediate digit arrays and their names are a
single tuple $v$ shared by both lines.
Let $a_v$ denote its width per site and $u_A$ the size of
the surrounding indicator. Then $a_v+u_A=O(V_k)$ since
\[
 W(L'+1)Gn'\beta'(b+\log_2(Gn'\beta')+1)
 \ll W2^{2k}(k+1).
\]
If the short and long conditions respectively have log norms
per site $m_S,m_L$ and sizes $u_S,u_L$ after reduction,
the two substitutions of Section~\ref{sec:cellpass} give
\[
 \begin{aligned}
 \text{log norm per site}&\le a_v+m_S+m_L,\\
 \text{size}&\le u_A+a_v+u_S+u_L.
 \end{aligned}
\]
The first multiplier includes the unreduced long condition,
whose norm is at most one. The second includes the reduced
short condition. The common tuple is summed only once.

For the signed test at the end of the short lists use
the one-condition version of the same calculation. With
$p=2k'$ and $u=w$ in Lemma~\ref{res:snetsigned}, the extra
fields have width at most
\[
W'2^{2k'}\big(w+2(2k'+1)\big)=O(V_{k'})
\]
by \eqref{eq:conswidth}, with the same bound for the size.
For clarity put $a_{\rm s}=W'2^{2k'}(w+4k'+2)$.
There are at most $2^{a_{\rm s}2^t}$ assignments of the
additional digits across all sites, each with coefficient
$0$ or $\pm1$. The signed identity holds before substitution,
by taking the product of the sums over lists and sites.
After substitution a bound $2^{m2^t}$ for the new condition
therefore gives $2^{(m+a_{\rm s})2^t}$ by the triangle
inequality, without requiring any further cancellation.

\paragraph{Closing the induction.}
The next volume satisfies
\[
 1\le\frac{V_{k'}}{V_k}
 =\frac{c^{r_0}U'2^{2k'}(k'+1)}{W2^{2k}(k+1)}
 \le 32(2H+1)c^{r_0}=A_* .
\]
There is no rounding loss in $U'$ since
$G=4\cdot2^{2(k-k')}c_2^{r_0}$. Thus the ratio equals
$4c^{r_0}L'(k'+1)/(k+1)$. As
$\mu k'+1\le k+1\le\mu(k'+1)$ and $k'\ge1$, we have
\[
 \frac{L'}{\mu}\le\frac{L'(k'+1)}{k+1}
 \le\frac{2L'}{\mu}\le2(2H+1).
\]
For large $r_0$, $\mu\ge x^{r_0}/(20H)$, so
\[
 \frac{A_*^{E_*}}{\mu}
 \le20H\{32(2H+1)\}^{E_*}x^{-r_0/2}\le1
\]
by $c^{2E_*}\le x$. Since every recursive step divides
$k$ by at least $\mu$, there are at most
$1+\lfloor\log_\mu k_c\rfloor$ changes of scale. Hence
every volume is at most
\[
 A_* k_c^{1/E_*}v\le A_*\sqrt z\,v .
\]
This numerical estimate uses only the prescribed counts and
therefore precedes any application of the reductions. For
the short lists,
\[
 W_jN_j xw_j=4c^jL'2^{2k}W x^{r_0-j}w
 \le4L'x^{r_0}(5C_*+49)V_k .
\]
For the long lists $V$ is a fixed multiple of $V_k$. Thus
all upper bounds of the form $C_*W_jN_j\le2^t$ or
$C'V\le2^t$ follow from
$C A_*\sqrt z\,v\le z^2\lambda v\le2^t$ for a fixed $C$,
since $C_3\le z$ can be taken sufficiently large.

Each scale uses at most $3r_0+3l_t$ bracket indices.
Its
additional face, log norm divided by $K_*$ and size divided
by $K_*$ are $O((1+\log_2 t)^4 V_k)$ by
\eqref{eq:threecost} and the local iteration, since the
lengths used here are polynomial in $t$.

There are $O(1+\log_2 t)$ scales, so the number of indices
is $O((1+\log_2 t)^2)$. The total additional face, log norm
divided by $K_*$ and size divided by $K_*$ before the final
sort are each
\[
 O\big((1+\log_2 t)^5 A_*\sqrt z\,v\big).
\]
Put $l_t=1+\lfloor\log_2 t\rfloor$. For a fixed $C$ bounding
the implied constants, choose $C_3$ so large that
\[
 C l_t^2\le\lambda,\qquad
 2C A_*l_t^5\sqrt z\le z^2\lambda ,
\]
using $\lambda\ge(l_t+1)^{C_3}$ and $z\ge C_3$.
The second inequality also leaves room for the final sort,
of size at most $C A_*\sqrt z\,v(k_t+1)^2$, since $K_*\ge1$.
It adds no face, parameters or log norm. This proves the
bounds in \eqref{eq:consbox}. Extend to exactly $\lambda$
bracket steps by unchanged brackets on the flat interval.
This completes the two
condition estimates.

\section{Simulation by a fixed function of words}\label{sec:compilation}\label{part:96}
In this section we prove Proposition~\ref{res:netsimulation}
with the parameters of Section~\ref{sec:siminput}. We first construct a single
function $E$ for a fixed family of word operations. We then
decompose the input sum into products formed from these
operations. We retain the notation of Section~\ref{sec:siminput}
and put $P=2^{AI}$, so $2^J=2P$.

\subsection{A sufficient decomposition}\label{sec:core}\label{part:97}
We reduce the representation of $V_\kappa$ in
Section~\ref{sec:siminput} to local sums over components.
The operations in these sums are independent of $f$.
Paired occurrences of internal words relate the components.

For words $u_i$ with $u_0=0$ put $(\tau_su)(v)=u(v+s)$.
An instance of a word operation $\varphi$ of arity $b$ is
\[
 \varphi(\tau_{s_1}u_{i_1},\ldots,\tau_{s_b}u_{i_b}),
 \qquad s_j\in\mathbb F_2^l .
\]
Fix at most $f_0+AI$ such operations independently of $f$,
each of arity at most $a'-1$ and represented by a sum of
global size $m_0$ over the enlarged library.

We need the following representation of the $V_\kappa$ in
\eqref{eq:prodtest}, with the same bounds on selection binary digits and
internal names as there.
If $C$ runs over the components and $v_C,f_C$ count its variable
and factor positions, respectively, the required bounds are
\[
 \#\{C\}\le An_1/2^I,\qquad \max\{v_C,f_C\}\le P .
\]

At fixed $\kappa$ a factor is $1$ or an instance of an
operation, and a variable is set equal to zero, summed freely, or
supplied by a name.
The original and paired internal names obey
the occurrence rules of Section~\ref{sec:siminput}.

Write $\mathcal F_C$ for the indexed family of factors of $C$, $Z_C$ for its
free words and $Y$ for the internal words, with unused words
set to zero. We require
\[
 V_\kappa=\sum_Y\prod_C\left(\sum_{Z_C}
                     \prod_{\varphi\in\mathcal F_C}\varphi\right).
\]

Under the local mark bound in \eqref{eq:simcheap}, require
\begin{align}
 \#\{\text{unpinned positions}\}
 +\#\{\text{nonunit factors}\}&\le AI n_1,\notag\\
 \#\{\text{positions with internal names}\}&\le An_1/2^I .
 \label{eq:compcost}
\end{align}
Here unpinned includes supplied variables. Each position's
specification must be a function of at most $AI$ binary digits computed
from $\kappa$ by an ordinary graph indicator of global size $P$.
The decoding function is arbitrary. If several instances give the
same function of the component variables, one can fix a single
representative for that function.

\subsection{Addressed products}\label{part:98}
To evaluate the products of Section~\ref{sec:core} with
one function $E$, we index each argument by its variable.
Equal indices impose equal words, and index zero specifies
the zero word.

\begin{lemma}[A fixed function for the word operations]
Under\label{res:netaddress} the parameter assumptions of Section~\ref{sec:siminput},
fix the operations of Section~\ref{sec:core}. There is a
function $E$ with the dimensions \eqref{eq:simshape},
$E(0)=1$ and $\log_2\max(1,\|E(z)\|_{D_1})\le m_E$ pointwise.
Under the additional size hypotheses of Section~\ref{sec:siminput},
$E$ is represented by a sum over the enlarged library of
global size at most $(J+1)U_0\gamma m_0(q')^{50}$.
\end{lemma}
\begin{proof}
Choose distinct nonzero $\omega$-binary digit codes for the operations.
At level $j$, $0\le j\le J$, make $2^{M-j}$ blocks.
In each use
$2^j\gamma$ instruction records and $2^j$ supplied words.
Each
record has a code, $a'$ shifts of $l$ binary digits and $a'$ tags of $J$
binary digits.

Read also one tag per supplied word.
Choose two lists of
$2^J\gamma+1$ full records per block, using the first list for
instructions and the first tag fields of the second for the supplied
words. The second list contributes only tags to the controls,
the supplied words themselves being separate arguments of $E$.
Ignoring all other fields gives \eqref{eq:simshape}, since
\[
  \sum_{j=0}^J2^{M-j}2^j=(J+1)U_0 .
\]

Sum over one argument word at each of the $a'$ places of each
instruction. Impose the conditions
\[
 t_r=t_{r'}\ \Longrightarrow\ u_r=u_{r'},\qquad
 t_r=0\ \Longrightarrow\ u_r=0
\]
on all tagged words, including supplied words.
For a recognized
code apply the indicated operation to the shifted arguments in
the first places up to its arity.
Other codes give $1$.
Use the
product of these values in the sum, and define $E$ by multiplying
the block sums.

At zero input all argument words are forced to zero, so $E(0)=1$.
An operation sums over at most $m_0$ digits and has at most
$m_0$ factors of norm at most two. The $a'$ argument words
add $a'w_0$ digits per instruction. Therefore
\[
 \log_2\max(1,\|E(z)\|_{D_1})
 \le\sum_{j=0}^J 2^{M-j}2^j\gamma(a'w_0+2m_0)=m_E .
\]

For the global size bound, in each block
sort by tag, adjoining $(0,0)$, and check adjacent words for
equality at ties.
For $r=2^j\gamma$, there are at most
$(a'+1)r+1$ records, of length $J+w_0$.
Pad to a power of two by copies of $(0,0)$. Equal tags then
form intervals, and the interval containing the adjoined record
forces every word of tag zero to vanish. Under the extra
hypotheses of Section~\ref{sec:siminput}, $J\le l$, $r\le w_0$,
so the logarithm to base two of the padded length is at most
$l+\lceil\log_2(a'+2)\rceil$. The number of comparison layers
is thus at most $(3q'+6)^2$.

For each required shift $s=(s_1,\ldots,s_l)$ put $u^{(0)}=u$.
At stage $i$ select between $u^{(i-1)}(v)$ and
$u^{(i-1)}(v+e_i)$ according to $s_i$. Induction gives
\[
 u^{(i)}(v)=u\left(v+\sum_{j=1}^{i}s_j e_j\right),
 \qquad u^{(l)}=\tau_s u .
\]
Thus $l$ stages of $w_0$ selections suffice per argument.
Identify each code by equality tests. When a sum is omitted,
fix its auxiliary binary digits at zero and replace its factors by $1$.

For ternary factors the resulting
four-binary digit function can be implemented by computing indicators of
its at most sixteen input patterns and multiplying unary factors
on these indicators, with value one at zero.
For table factors just conjoin the enables. Each intermediate
binary digit is uniquely determined by its input digits, so
these replacements preserve the sum even for signed factors.

Counting at most $10^3$ elementary operations per binary digit per comparison, per
conditional shift or per switched factor, the total per block is
bounded by
\[
 10^5\big((a'+2)r(J+w_0)(3q'+6)^2+
 r(a'lw_0+q'(\omega+m_0))\big)\le r m_0(q')^{50}.
\]
This includes the newly summed argument words.
\end{proof}

\subsection{Assignment to blocks}\label{part:99}
For a component of Section~\ref{sec:core} with $d$ supplied
words, $z$ free words and $b$ nonunit factors, we choose the
smallest block with $2^j\gamma\ge\max\{1,\gamma d,z+b\}$.
We bound the number of blocks needed at each level.

\begin{lemma}[Assigning the components to copies]
Suppose\label{res:netassignment} $V_\kappa$ has the decomposition and specification
bounds of Section~\ref{sec:core}. In either of the ranges
\eqref{eq:simcheap} and \eqref{eq:simall}, $b_E$ copies
of the function of Lemma~\ref{res:netaddress} suffice to
represent $V_\kappa$ with the name multiplicities and control
size of Section~\ref{sec:siminput}.
\end{lemma}
\begin{proof}
In a component with $d$ supplied words, $z$ free words and $b$
nonunit factors, use the least $j\ge0$ with
\[
 2^j\gamma\ge c=\max\{1,\gamma d,z+b\}.
\]
Since $d+z\le P$, $b\le P$ and $2^J=2P$,
\[
 c\le\max(\gamma P,2P)\le2^J\gamma,\qquad
 d\le2^j,\qquad z+b\le2^j\gamma.
\]
Thus $j\le J$.

Number the variables from one to $v_C$.
Their numbers fit in the $2^J-1$ nonzero tags. Use the
number of an unpinned variable at every occurrence of it
and use tag zero for pinned variables and omitted arguments.
Give each free variable one argument place of an extra instruction
with zero code.
This ensures that even a variable with no
occurrences contributes its full sum.

Put each supplied word in one of the $2^j$ places with its
variable's tag. Set all unused fields and supplied words to
zero. For each nonzero tag on an argument, either a supplied
word fixes its value or the tag belongs to a free variable.
In the latter case the extra instruction ensures that its tag
occurs. Thus each assignment to the free variables extends
uniquely to the argument words, with precisely the original
product of factors. All unused blocks have value one at zero.
For fixed $Y$, multiply the block sums and use distributivity
over the separate sets $Z_C$. Passing to blocks moves each
supplied position exactly once, preserving both multiplicities
of every internal word. Summing over $Y$ with the same zero
conditions on unused words therefore recovers $V_\kappa$.

For a fixed level with $j>0$, sum $2^j\gamma<2c$ over its
components. For $j=0$ each component contributes $\gamma$.
In the first mode let $d_C,z_C,b_C$ be the three counts above.
By the occurrence rules and \eqref{eq:compcost},
\[
 \sum_C d_C\le p2^{t'}+An_1/2^I,\qquad
 \sum_C(z_C+b_C)\le AI n_1 .
\]
Summing $c\le1+z_C+b_C+\gamma d_C$ gives
\[
 \sum c\le An_1/2^I+AI n_1+\gamma(p2^{t'}+An_1/2^I)
 \le A(I+2)n_1+\gamma p2^{t'}.
\]
Let $B_j$ count components at level $j$. In the first case,
$\gamma B_0\le An_1$ and for $j>0$,
$2^j\gamma B_j\le 2\sum c\le b_E U_0\gamma$ by \eqref{eq:simcheap}.
In the second case $2^j\le4P$ for every component, giving
\[
 2^jB_j\le4PAn_1/2^I\le16An_R\le b_EU_0
\]
by \eqref{eq:simall}. Thus $B_j\le b_E2^{M-j}$ in either case.

For clarity we bound the size of computing these controls.
In the first mode $\gamma\le2^I$ gives
\[
 \#\{C\}\le An_1/2^I\le An_1/\gamma\le b_EU_0\le N_0 .
\]
The second mode gives the same bound directly from
$\#\{C\}\le An_1/2^I\le An_R$. Also $P,\gamma,J,a',v_0\le q_*$
by the definition of $q_0$ and $2^J=2P$.
For every component position compute
its short specification and identify it by testing at most
$P$ possibilities.

The description of a factor uses one code and
at most $a'$ shifts and position numbers.
Count the three kinds
of positions and compute their ranks by initial segment addition.
For
each output record select the required description by a scan of
the positions, using the tags $1,\ldots,v_C$ above and
testing the pin status of the referenced positions.

Indeed each of the at most $2P$ specifications uses $P$
positions for its graph and at most $P$ tests on $AI$ digits
for decoding. Even with names included, each decoded record
uses at most $4q_*$ digits. For each of the two lists of
$2^J\gamma+1$ records one may scan $P$ candidate positions
and, for each of at most $a'$ arguments, scan all $P$ variables
to test the pin status. Counting $100q_*^2$ operations per
comparison and selection of a record, including the initial
segment additions, gives at most $10^5q_*^{10}$ positions
per component.
Sort by level and then by the original component index.
Propagate the starting index of each level by taking successive
maxima of the indices at level changes, using zero elsewhere.
Subtract this value from each index to obtain numbers starting
at zero. At level $j$ identify component number $n$ with
block $r$ of copy $i$, where
\[
 n=i2^{M-j}+r,\qquad 0\le r<2^{M-j},\qquad
 n<B_j\le b_E2^{M-j}\ \Longrightarrow\ i<b_E .
\]
For the merge give this block the same number $n$.
Merge by (level, number), so that a block and its component
are adjacent when the latter exists. Transfer the description
and the supplied names to the block, filling empty places with
zeros, and restore the fixed order of the blocks.
In the first
mode discard excess records on overflow to obtain a total map.
There are at most $(J+2)N_0$ entries with at most $10q_*^3$
binary digits each including the name codes.

The sorting and initial segment
operations of Section~\ref{sec:integerprogram} need at most
$10^6 N_0q_*^{12}$ positions since $\log_2(2N_0)\le\tau$.
Together these bounds are below $N_0q_*^{1020}$.
\end{proof}

\subsection{Operations supplied by the two graphs}\label{sec:twogadgets}\label{part:100}
The graph assertions of Section~\ref{sec:obstruction}
give two factorizations of opposite equality and a
decomposition of simultaneous translations on $H$,
respectively. At each fresh index $i$ use \eqref{eq:triple}
with parameters
\[
 (\lfloor Cw_0/K\rfloor,KCw_0,\lfloor C'w_0/K\rfloor,m_0).
\]
The following operations are available at every such index.
For the three polynomials before separation the bound is $2^{m_0}$.
Each individual operation after separation has norm at most
$2^{2m_0}$ and global size at most $m_0$. All use only $X_i$.

\begin{lemma}[Two factorizations of the crossing]
For\label{res:netcuts} opposite equality on four lists of four words each,
the main polynomial of the triple above splits into two
terms. Across either cut $01\mid23$ or $03\mid12$, each
of these terms and each exceptional polynomial is a sum of
products of the two side operations over common words. In the order of the two main terms, minus and
plus, the respective numbers of common words are
\[
 (3,8,8,8)\quad\text{and}\quad(8,7,8,8).
\]
\end{lemma}
\begin{proof}
Use Proposition~\ref{res:netpacked} with $X=x'=4$,
$n=n'$, $w=w_0$. Its conditions hold after taking
$K\ge \max\{48,160(1+\beta)\}$, where $\beta$ here is the
error parameter of the four-cycle. Indeed $Kn'\le w_0$ and
$C'\ge KC\ge160(C+\beta)$.

In \eqref{eq:cyclepacked} let $G_c$ denote the summand of
index $c$ after summing the common and edge variables. Put
\[
 G^{(0)}=G_4,\qquad G^{(1)}=\sum_{c=0}^3G_c .
\]
For $G^{(0)}$ the cut $01\mid23$ crosses the column edges
$03,12$, with only the last word available on each.
For $G^{(1)}$ the cut $03\mid12$ crosses the horizontal edges
$01,23$, with at most the first three words available on each.
Including $\theta$ gives $1+2=3$ and $1+6=7$ common words.

For each fixed $\theta$ and the indicated crossing words,
multiply the two vertex factors on each side and sum over its
internal edge. In the seven-word representation write the two
resulting sums as $L_c,R_c$ for $0\le c\le3$. Require the
horizontal words beyond the first $c$ to be zero even among the
three supplied on each edge. Thus each allowed assignment has
exactly one extension by zeros.

If $L_c R_{c'}\ne0$, each sum has a nonzero product of
vertex factors. Taking one such factor on each side gives two
nonzero factors with the same $\theta$. By
Proposition~\ref{res:netpacked}, $c=c'$. Hence
\[
 \left(\sum_{c=0}^3L_c\right)\left(\sum_{c'=0}^3R_{c'}\right)
 =\sum_{c=0}^3 L_cR_c .
\]
Summation over the common data now gives $G^{(1)}$ as a polynomial.

For either remaining main cut and for each exceptional term
$G$, write the two lists of eight words as $u,v$ and use
\[
 G(u,v)=\sum_{a}\one_{u=a}G(a,v).
\]
For the size and norm bounds put $s_*=K_*w_0(l+1)^3$ as in
\eqref{eq:cycletriple}. Each term involves at most four vertex
factors of norm $\le 2^{2s_*}$. Even summing over all five
choices of $c$, the common word and four edges of five words
each gives the bound
\[
 5\cdot 2^{21w_0+8s_*}.
\]
This also bounds either partial sum with fixed crossing words
and a restricted range of $c$. In the eight-word representation
the first factor is just equality and the second uses the
original sum with fixed arguments. Each operation uses a bounded
number of the sums of Proposition~\ref{res:netpacked} and
$O(w_0)$ extra digit tests. Increasing $K$ gives the required
bounds simultaneously.
\end{proof}

\paragraph{Translations.}
In the second assertion of Section~\ref{sec:obstruction} choose
$k_0\ge1$, so every vertex is incident to a spanning tree edge.
Write $H=\mathbb F_2^k$,
$h_H=|H|$, $d$ for the number of generators and $l_d$ for the
edge load multiplier. For each $q\in H$ consider
\[
 \prod_{v\in H}\prod_{r=1}^\beta
 \one_{x^+_{vr}=x^-_{v+q,r}} .
\]
\begin{lemma}[Simultaneous translations on the graph]
Under\label{res:nettranslation} the two graph assertions and the size hypotheses
of Section~\ref{sec:siminput}, the indicator above admits
a triple with the displayed parameters, uniformly in $q$.

Each of the three terms can be written as a contraction on this
graph with one operation per vertex. The edge loads in words are
$l_d+1$ for $g_0$ and $2\beta h_H$ for either exceptional term.
\end{lemma}
\begin{proof}
Repeat the multinomial expansion in the proof of
Lemma~\ref{res:nettails}, with the following new thresholds.

Put $m=w_0/n'$, $L=16\beta h_H$ and $\kappa=\lfloor m/L\rfloor$.
In \eqref{eq:dyadicgraph} take $\pi(v)=v+q$, with the positive
input at $v$ in the role of $t_v$. Apply the identity separately
to the $m$ blocks of $n'$ digits in each word. In each block
lift $2^a$ to $X_i^{-a}$. For a signed digit $\epsilon_j$
of an error integer, $0\le j\le bn'$, the two possible
contributions, for the small and large errors respectively, are
\[
 \epsilon_j X_i^{(C+b)n'-j},
 \qquad \epsilon_j X_i^{-C'n'-j}.
\]
Their exponents have absolute value at most $(C+C'+b)n'$.
The endpoint $j=bn'$ permits equality in the bound on the
error integer. Form the three multinomial sums preceding
\eqref{eq:cyclepacked}. For $K\ge4L(1+b)$ and $n_0\ge8L$,
\[
 n'\kappa\ge w_0/(2L),\qquad 2m\le Cw_0/(4L),
 \qquad (C+b)w_0\le C'w_0/(4L).
\]
For a fixed set $B$ of more than $\kappa$ small factors in
$g_-$, the complementary factors sum after evaluation to
$\prod_{j\notin B}(I_j-S_j)$. Its absolute value is at most
$2^m$ since $|S_j|\le2^{-Cn'}$. Summing over at most $2^m$
sets gives the first exponent below. In $g_+$ each large
factor contributes at least $C'n'$ to the $2$-adic valuation,
and every other factor has valuation at least $-(C+b)n'$.
Thus, as in Lemma~\ref{res:nettails}, we use
\begin{align*}
 2m-Cn'\kappa &\le -Cw_0/(4L),\\
 C'n'\kappa-(C+b)w_0&\ge C'w_0/(4L)
\end{align*}
and the denominator divides $2^{(C+b)w_0}$.
Here $b$ belongs to the second assertion.
The number of symbols per block satisfies
\[
(C+C'+b)n'+1+3(bn'+1)\le2^{n'/4}.
\]
Indeed $C+C'\le(n'/n_0)^{1/3}$, so the left side is
$O_b((n')^{4/3})$. Increase $n_0$ once, independently of
$C,C'$ and $q$. Since $n'\mid 2^l$ and $n'\ge4$, we can use
$n'/4$ digits for the code and pad to $n'/2$ by forced zeros.

In the main
term the codes and all exceptional inputs together take at most
\[
 mn'/2+2\kappa\cdot 2\beta h_H n'\le w_0 .
\]
The generators span $H$, so the underlying undirected graph
has a spanning tree. For each of its edges choose one indexed
edge $(v,i)$ with those ends. Use the extra word there for
the common data, requiring equality of all incident tree
copies and zero padding. Pin the extra word on every other
indexed edge to zero. Each vertex checks its own part of the
exceptional inputs. This prescription also distinguishes
opposite directed edges and allows repeated generators.

At ordinary blocks use the original
$l_d n'$ edge binary digits, zeroing these binary digits at exceptional blocks.
One fixed vertex supplies the weights and signed exceptional
digits. More precisely the code of an ordinary block selects
one of the $(C+C'+b)n'$ contractions at every vertex. Only
the fixed vertex multiplies by $X_i^{-h_j}$ for its index $j$.
On an exceptional block it reads all the inputs from the common
word and supplies the signed monomial for the chosen digit.
Unused codes and counts exceeding either threshold give zero.
For each permitted sequence of codes, the supplied inputs fix
the exceptional digits in the common word. Conversely the
local comparisons at the vertices and equality along the
tree force precisely this word on each tree edge. Summing the
remaining digits independently in the ordinary blocks yields
the product of their contractions, with the weight of each
block included just once.

For either exceptional term carry the $2\beta h_H$ input
words on every tree edge, comparing incident copies and the
local inputs. Set every word off the tree to zero. This
leaves one tree assignment for the given inputs. At the fixed
vertex sum over all codes for the indicated exceptional term
and impose its count restrictions. For $g_+$ introduce the
ordinary blocks' contraction variables locally at that vertex,
using $dh_Hl_dn'$ digits per such block. For each of the $h_H$
vertices query its original contraction factor with just its
incident digits, reading the same digits at the two ends of
each indexed edge. Their product, summed over the indexed edges,
is the required contraction. The chosen weight is applied once.
For $g_-$ the alternatives $S,I,-S$ require only the signed
digits and the input equality test. Pin all unused auxiliary
digits to zero. Thus neither exceptional sum acquires a
multiplicity.

Use one table for all $q$, with selectors for vertex and query,
including the code and the locally required data.
A query needs at most $2\beta h_Hn'$ input digits, $2dl_dn'$
incident digits, $n'/2$ code digits and
$O_H(1+\log_2 n')$ other digits for the vertex, translation,
query and position. Thus the arity is $O_{H,d,\beta,l_d,b}(n')$.
The exponent bound is $(C+C'+b)n'$.

The $m$ codes, all input positions and incident edge positions
number at most $(1+2\beta h_H+2dl_d)mn'$ per vertex.
To place the exceptional inputs in the common word, order the
input positions by exception status and then by their original
position. Sort back after reading the designated digits.

This is a bounded number of sorts on $O_H(w_0)$ records
of length $O_H(l+1)$, with $O_H((l+1)^2)$ layers apiece.
The exceptional counts require $O_H(m(l+1))$ further operations,
and tree equality and padding require $O_H(w_0)$.
Together with the queries this gives
$O_{H,d,\beta,l_d,b}(w_0(l+1)^3)$ positions.

The logarithms to base two of the norms of the full polynomials,
including all edge assignments, are bounded by the same order of
magnitude. Indeed there are $O(w_0(l+1)^3)$ summed binary digits
and as many factors of norm at most two, with constants depending
only on the fixed graphs and their error parameters. Choose $K$
to dominate the sum of these two constants, so that
\[
 \max_{\epsilon\in\{0,-,+\}}\log_2\max(1,\|g_\epsilon\|_{D_1})
 \le K w_0(l+1)^3=m_0 .
\]
To make the choice simultaneous, denote the cycle error
parameter by $\beta_{\rm c}$ and put $B=\max(\beta_{\rm c},b)$.
Let $K_{\rm t}n'$ bound the arity of the translation table.
In addition to the preceding lower bounds take
\[
 K\ge\max\{16+K_{\rm t},160(1+\beta_{\rm c}),4L(1+b)\}.
\]
Then $8n'+8+K_{\rm t}n'\le Kn'$ and
\[
 (C+C'+B)n'\le K(C+C')n'\le D_1,\qquad
 \max\{4(C+\beta_{\rm c}),C+b\}\le KC .
\]
Both triples therefore have the stated common parameters,
since $K\ge\max(32,4L)$ only weakens their smallness and
divisibility requirements. Choose $n_0$ to dominate the two
cubic thresholds and the fixed lower bounds on $n'$ above.
For each new index adjoin the two tables, padding them and
the old library to arity $a_0'+Kn'$ by ignoring extra inputs.
\end{proof}

To the operations of Lemmas~\ref{res:netcuts} and
\ref{res:nettranslation} adjoin, for each old factor, the word operation which
multiplies that factor over the $w_0$ binary digit locations.
There are $3^8$ ternary tables. For an old library table the
$a_0'$ inputs and the selecting digit each admit four unary
maps, giving at most $4^{a_0'+1}M_0$ further types.
The argument shifts account for the second coordinates of the
original translations.

Include word equality and pinning to zero as needed
(the corresponding binary digit conditions are among the ternary factors,
or can be added at constant size).
Since both graphs are fixed
before $I$ is chosen, all operations above use at most $f_0+AI$
types and at most $a'-1$ arguments per type on increasing $A$.

\subsection{Networks and the quadratic bound}\label{sec:networks}\label{part:101}
We construct the decomposition of Section~\ref{sec:core}
by placing equalities along directed edges. A quadratic
bound on their multiplicities controls the number of
internal words by Cauchy--Schwarz.
A network on
$X$ with $D$ permutations $\pi_i$ has local variables and factors
as in Section~\ref{sec:core}, but at first only the original
inputs are supplied.
On the directed edge $(x,\pi_i x)$ impose
$n_i(x)$ equalities between specified variables at the two ends.

The endpoints of these equalities and the loads $n_i(x)$ may
depend on the selection binary digits.
The permutations themselves are
fixed.
For a selection satisfying the local mark bound put
\[
 W=|X|,\qquad
 \Phi=WD\sum_{x,i} n_i(x)^2,\qquad
 \sum_{x,i}n_i(x)\le\sqrt\Phi .
\]
We bound $\Phi$ uniformly over such selections. For arbitrary
selections keep a separate bound on the largest single load.

To carry an equality along a path use
\[
 \one_{u_0=u_m}=\sum_{u_1,\ldots,u_{m-1}}
                  \prod_{j=1}^m\one_{u_{j-1}=u_j}.
\]
Equal endpoints admit a unique extension. Each local
equality requires one operation. Concatenate lists between
the same ends and split them as evenly as possible
over $r$ parallel edges.

For $n=ar+b$, $0\le b<r$,
\begin{equation}\label{eq:loadsplit}
 (r-b)a^2+b(a+1)^2=n^2/r+b(1-b/r)\le n^2/r+r.
\end{equation}
One can always present the new edges with fixed endpoint coordinates
numbered from one up to their maximum load. Add a copy variable
at each active endpoint, tied locally to the desired variable.
Pin all inactive coordinates to zero. This normalization requires at most
four active positions per equality.

\paragraph{Initial data.}
Let $\alpha=a_0'+3$.
Use one site per column and per argument
occurrence of a factor, repeated over $\mathbb F_2^{t'}$.
A
column is an input or an auxiliary column.
Use a dummy site for
padding if necessary.

For a column $c$ let $U_c(g)$ denote its word at $g$.
Include its source, with shift $(0,0)$, in a cycle of all
occurrences of $c$. If successive occurrences $r,r'$ have
shifts $(a_r,b_r),(a_{r'},b_{r'})$, the first permutation
acts by
\[
 (r,g)\longmapsto(r',g+a_r-a_{r'}).
\]
Thus the word forced at $(r,g)$ is $U_c(g+a_r)$.
Even a column with no uses retains its source.

Impose one equality
per link.
A second permutation cycles the argument sites of each
factor, without translation.
Maintain a copy of the whole list
of arguments there, tying the site's own argument to the
corresponding entry.

Require the copies to be identical along the cycle.
For a factor $\varphi$ with argument columns $c_r$ the
contribution at one designated site of this cycle is
\[
 \prod_{v\in\mathbb F_2^l}
 \varphi\big((U_{c_r}(g+a_r)(v+b_r))_r\big).
\]
Constant arguments are supplied locally, using a fixed
word and a constant unary map. Every factor retains its
argument sites, even if all its arguments are constant.
For fixed input and auxiliary columns all the copies are
therefore forced. Give dummy sites no free words and pad
to $D\ge4$ permutations with empty edges.
This gives
the original sum exactly and has
\[
 W\ll \alpha y2^{t'},\qquad \sqrt\Phi\ll D\alpha^2y2^{t'},
 \qquad \max n_i(x)\le\alpha.
\]
There are $O(n_1)$ active positions. The constants in what follows
may depend on the fixed graphs, but are independent of $I$ and
of all the input data.

\paragraph{Symmetry.}
Initially and after each transformation,
\[
 X=Y\times\mathbb F_2^s,\qquad
 \pi_i(y,u)=(\rho_i y,u+v_i(y)).
\]
Here $s$ is a dimension, independent of the precision parameter.
\begin{lemma}[Splitting off a binary factor]
Suppose\label{res:netsplit} the $D$ permutations have the preceding form.
If $F$ has dimension $f\le s$ and $D|Y|<2^{s-f}$,
there is a splitting $X=X'\times F$ with
\[
 \pi_i(o,a)=(\pi_i' o,a+v_i'(o)),\qquad
 \pi_i'o=o\ \Longrightarrow\ v_i'(o)=0.
\]
\end{lemma}
\begin{proof}
Choose a uniform linear map $A:F\to\mathbb F_2^{s-f}$ and
shear $(u,v)\mapsto(u+Av,v)$. For each shift with $v\ne0$,
$Av$ is uniform, so
\[
 \Pr\bigl(\exists\text{ shift }(u,v),\ v\ne0,\ u+Av=0\bigr)
 \le D|Y|2^{f-s}<1.
\]
Choose a shear avoiding these events. The new projected map
and the residual shift for the old shift $(u_i(y),v_i(y))$ are
\[
 (y,t)\longmapsto(\rho_i y,t+u_i(y)+Av_i(y)),
 \qquad v_i'(y,t)=v_i(y).
\]
A fixed point requires $u_i(y)+Av_i(y)=0$, hence $v_i(y)=0$.
\end{proof}

\subsection{A strict decrease with more permutations}\label{part:102}
The two cuts of Section~\ref{sec:twogadgets} allow two
placements of the ends of each equality. Using more permutations
improves the quadratic bound of Section~\ref{sec:networks}.
For $D'$ depending
only on $D$ and $\delta=1/40960$, we obtain
\begin{equation}\label{eq:starstep}
 W'\le W/2,\qquad
 \Phi'\le (1-\delta)\Phi+O_D(W^2+W z\sigma_1),
 \qquad D'\ll D^5.
\end{equation}
Here $z$ is an upper bound on the loads, also available for
temporary lists, to be fixed below. The step uses one fresh
index.

\paragraph{Distributing the ends.}
Choose a power of two $L$ with $4D^2\le L\le8D^2$.
Index an $L$-element binary vector space by
\[
 \mathcal L=(\{0,1\}\times[D]^2)\sqcup S,\qquad
 |S|=L-2D^2.
\]

Apply Lemma~\ref{res:netsplit} with $F=\mathcal L^{2D+1}$.
Color $X'$ properly with $2D+1$ colors for the nonloop edges
of the projected permutations, by greedy coloring.
Place
$(o,a)$ at $(o,a_{\chi(o)})$ where $\chi$ is this coloring.

For a prescribed pair $\lambda,\mu$ on a nonloop projected
edge the conditions on the original vertex are
\[
 a_{\chi(o)}=\lambda,\qquad
 a_{\chi(\pi_i'o)}=\mu-(v'_i(o))_{\chi(\pi_i'o)} .
\]
They fix two distinct coordinates, leaving $|F|/L^2$ choices.
If $o=\pi_i'o$ the edge was a loop,
so impose it locally.

For each $(o,i,\lambda,\mu)$ concatenate
the lists, giving loads $n_{i\lambda\mu}(o)$.
Cauchy--Schwarz
gives
\[
 \Psi=\sum_{o,i,\lambda,\mu} n_{i\lambda\mu}(o)^2
 \le (|F|/L^2)\sum_{x,i}n_i(x)^2,\qquad
 |X'|DL^2\Psi\le\Phi .
\]
Loops contribute only local equalities and are omitted from $\Psi$.

\paragraph{Two placements.}
Write $p_i=\pi_i'$.
An index in $S$ at $o$ stays at $o$.
An index $(b,i,k)$ there moves to $p_i o$ in placement zero,
or $p_k o$ in placement one.
Choose a single placement binary digit
per $o$.
All non-special triples $(i,\lambda,\mu)$, namely
those outside $[D]\times(\mathcal L\setminus S)\times S$,
use 640 parallel edges each.

In the fixed list of permutations
the ends are the placement-zero images of $(o,\lambda)$ and
$(p_i o,\mu)$, as functions of $o$.
These are permutations,
hence specify a permutation by composing the second with the
inverse of the first.

Write $\iota$ for the involution fixing $S$ and exchanging
the last two indices of every $(b,i,k)$. For placement digits
$\eta(o)$ the address at fixed $o,i$ changes by
\[
 (\lambda,\mu)\longmapsto
 (\iota^{\eta(o)}\lambda,\iota^{\eta(p_i o)}\mu).
\]
This bijection preserves the non-special pairs. For each
resulting address the first endpoint determines $o$ uniquely
by the placement-zero permutation. Thus distinct $o$ do
not contribute to the same directed edge of that address.
By
\eqref{eq:loadsplit} their size in the sum of squares is at
most their previous size divided by 640, plus $O_D(|X'|)$.

For $g=(i,j,k,s_0)\in[D]^3\times S$ take the two triples
\[
 (j,(0,i,k),s_0),\qquad (i,(1,j,k),s_0).
\]
Each special triple occurs once, since its first binary
digit distinguishes the two cases and the remaining indices
recover $g$. Their lists join $0$ to $2$ and $1$ to $3$
in the array
\[
 \begin{array}{c|cccc}
 &0&1&2&3\\\hline
 \text{site}&o&o&p_j o&p_i o\\
 \text{index}&(0,i,k)&(1,j,k)&s_0&s_0
 \end{array}
\]
and have lengths $4c+w,4c+s_1$, where $c$ is the integer
part of one fourth the smaller length.
Thus
$\min(w,s_1)<4$.
Apply Lemma~\ref{res:netcuts} to $c$ groups of four from
each list, retaining the tails of lengths $w,s_1$.

For each group choose digits $(b_-,b_+,b_0)$, the first two
marked by the current index with the corresponding signs.
The valid codes and the selected polynomials are
\[
 000\mapsto G^{(0)},\qquad 001\mapsto G^{(1)},\qquad
 100\mapsto g_-,\qquad 010\mapsto g_+ .
\]
Fix the codes of all groups before choosing the placements.
If $P_a$ is the polynomial selected in group $a$, let
$L_a,R_a$ be its two side factors for the chosen cut, with
common data $u_a$. For fixed original arguments,
\[
 \sum_{(u_a)_a}\prod_a L_a(u_a)R_a(u_a)
 =\prod_a\left(\sum_{u_a}L_a(u_a)R_a(u_a)\right)
 =\prod_a P_a .
\]
Indeed the common variables of distinct groups are separate,
and Lemma~\ref{res:netcuts} gives the last equality before any
evaluation of $X_i$. Thus the placements may depend on all the
codes without requiring a sum over placements.

For the moment count the exceptions as the first main alternative.
Let $J_g$ be the number of second main alternatives. The common
lengths at the two cuts are $3c+5J_g$ and $8c-J_g$.
Provide 1279 parallel edges per $g$ from $p_i o$ to $p_j o$,
usable in either direction. With placement zero use the second
cut, since $0,3$ meet and $1,2$ meet. The load is
\[
 8c-J_g+w+s_1 .
\]
With placement one, $0,1$ are both at $p_k o$. Use the first
cut, sending the $4c$ entries of $3$ to $p_j o$. The four
contributions to the network are then
\[
 \begin{array}{c|c}
 \text{length}&\text{edge address}\\\hline
 4c&(i,j,k,s_0)\\
 3c+5J_g&(k,j,i,s_0)\\
 w&(k,j,i,s_0)\\
 s_1&(i,k,j,s_0)
 \end{array}
\]
with the last edge used in reverse. Indeed the two local
operations are now at $p_k o,p_j o$, on $(0,1)$ and $(2,3)$.
For the input list $u$ of $3$ required at $p_j o$ use a new
list $u'$ there and the identity
\[
 \sum_{u'}\one_{u=u'}A(v,u',\theta)=A(v,u,\theta),
\]
where $v$ denotes the data of vertex $2$ and $\theta$ the
common words of the factorization. The tails compare $0$
with $2$ and $1$ with $3$ directly. For each address
$(a,b,d,s_0)$ the permutation is $p_b p_a^{-1}$, with
the third index distinguishing copies. Coincident endpoints
still use separate local variables and the same equality.

\begin{proposition}[Quadratic decrease from two placements]
Assume\label{res:netdecrease} the splitting and grouping above are available and
every temporary load is at most $z$. For each selection
satisfying the local mark bound, choosing the placement
separately at each $o$ gives \eqref{eq:starstep} with
$\delta=1/40960$. The permutations are independent of the
selection.
\end{proposition}
\begin{proof}
Write $T_0,T_1$ for the sum of squared aggregate loads over the
special addresses at $o$, before parallel splitting.

For a fixed special address $g=(i,j,k,s_0)$ let $g^*$
exchange $i,k$ and $g^\prime$ exchange $j,k$. Write subscripts
for the source of each length. The load in placement one is
\[
 4c_g+(3c_{g^*}+5J_{g^*})+w_{g^*}+s_{1,g^\prime}.
\]
For fixed $g$ the first endpoint $p_i o$ recovers $o$, even
if a comparison is read in reverse. Hence the contribution
to the sum of squares can be minimized separately at each $o$.
Both exchanges are involutions. Cauchy--Schwarz with
$4(1+1+1/16+1/16)=17/2$ gives
\[
 4T_1\le\frac{17}{2}\sum_g
 \big((4c)^2+(3c+5J_g)^2+16w^2+16s_1^2\big).
\]
For $0\le J_g\le c$, $w,s_1\ge0$, $\min(w,s_1)<4$, we have
\begin{align*}
 &316(8c-J_g+w+s_1)^2+
 \tfrac{17}2\big((4c)^2+(3c+5J_g)^2+16w^2+16s_1^2\big)\\
 &\hspace{24mm}\le
 \tfrac{1279}2\big((4c+w)^2+(4c+s_1)^2\big)+10240 .
\end{align*}
Indeed, with $J=J_g$, twice the difference of the right
and left sides is
\[
 \begin{aligned}
 &55c^2+8545cJ+1057J(c-J)+(120c+1264J)(w+s_1)\\
 &\qquad+20480+375(w^2+s_1^2)-1264ws_1 .
 \end{aligned}
\]
For $t=\max(w,s_1)$ the second line is bounded below by
$20480+375t^2-5056t>0$. Choose the placement with smaller
sum of squares, breaking ties in favor of zero. By
\eqref{eq:loadsplit}, the sum of squares after splitting
over the $1279$ parallel edges is at most
\[
 \frac{316T_0+4T_1}{320\cdot1279}+O_D(1)
 \le\frac1{640}\sum_g\big((4c+w)^2+(4c+s_1)^2\big)+O_D(1)
\]
at each $o$.

Keep this placement. At $o,g$ let $f_g$ count the exceptional
choices. The two cuts now require respectively
\[
 3(c_g-J_g-f_g)+8J_g+8f_g=3c_g+5J_g+5f_g,\qquad
 8(c_g-J_g)+7J_g=8c_g-J_g
\]
common words. Thus the increase $a$ at a receiving address is
zero in placement zero and $5f_{g^*}$ in placement one.
Writing $i_*$ for the fresh index, every exception contributes one
digit to exactly one of its two counts, so
\[
 \sum_o\sum_g f_g\le N_{(i_*,-)}(\kappa)+N_{(i_*,+)}(\kappa)
 \le 2\sigma_1 .
\]
The map $g\mapsto g^*$ is bijective. Summing over $o$ and all
addresses, with $n$ the previous aggregate load, gives
\[
 \sum a\le 5\cdot2\sigma_1,\qquad
 \sum\bigl((n+a)^2-n^2\bigr)
 \le2\max(n+a)\sum a=O_D(z\sigma_1),
\]
since all aggregate loads are $O_D(z)$.
There are $D^3|S|$ groups, each combining two special triples.
Thus $640$ copies for each of the $DL^2-2D^3|S|$ other triples
and $1279$ copies per group give
\begin{align*}
 D'&=640DL^2-D^3|S|\le640(1-4\delta)DL^2,\\
 \Phi'&\le |X'|D'\big(\Psi/640+O_D(|X'|+z\sigma_1)\big).
\end{align*}
Indeed $W'=|X'|=W/|F|\le W/2$, and the leading term satisfies
\[
 |X'|D'\Psi/640\le(1-4\delta)|X'|DL^2\Psi
 \le(1-4\delta)\Phi .
\]
The other terms are $O_D(W^2+Wz\sigma_1)$, proving
\eqref{eq:starstep}. The placement binary digit may depend
on the expansion because both cuts implement the very same
polynomial. The fixed permutations use only products and inverses
of the projected permutations, preserving the residual symmetry.
To check the saving in the number of permutations directly,
\[
 \frac{D^3|S|}{640DL^2}
 \ge\frac{D^2}{1280L}\ge\frac1{10240}=4\delta .
\]
\end{proof}

\subsection{Returning to a fixed number of permutations}\label{part:103}
After the increase in Section~\ref{part:102}, we return
to $D_0=3gd$ permutations by using translations on
$H=\mathbb F_2^k$. The coefficient of $\Phi$ in this step
must be independent of $k$.

Write $K_0$ for the constant $K$ of the second graph assertion
in Section~\ref{sec:obstruction}. For every graph furnished
by that assertion the inequalities $d\le\beta$, $l_dd\le K_0\beta$
give
\[
 (l_d+1)d\le C_H\beta,\qquad C_H=K_0+1.
\]
This bound is fixed before choosing $\nu,k_0$ there.
Write $h_H=2^k$ as above and $g=2\cdot4^{\lceil\sqrt k\rceil}$.
Take $k$ sufficiently large. Below the constants in $O_H$ may
depend on the chosen graph and all its parameters. We track
the coefficient of the old quadratic bound separately.

\begin{lemma}[Spreading on a binary vector space]
For\label{res:netspread} $H=\mathbb F_2^k$ with $k$ sufficiently large, take
$g=2\cdot4^{\lceil\sqrt k\rceil}$.
There are $g$ fixed translations such that for any list of objects
with initial multiplicities $a_v$ in $H$, one can move them in a
number of rounds bounded in terms of $H$ along the translations, or leave
them
in place, with total edge traversals $m_{v,i}$ and final
multiplicities $b_v$ satisfying
\begin{equation}\label{eq:spreadin}
 g\sum_{v,i}m_{v,i}^2+h_H\max_v b_v^2
 \le C_1\sum_v a_v^2+O_H(1)
\end{equation}
with $C_1=50$.
\end{lemma}
\begin{proof}
Choose the translations $v_i$ independently and uniformly.
On each nonconstant character $\chi$ the averaging operator
$P_H$ has eigenvalue $\lambda_\chi=g^{-1}\sum_i\chi(v_i)$,
an average of independent fair signs. By Hoeffding's inequality
\cite[Theorem~2, (2.6), p.~16]{hoeffding} with $t=1/4$ and
$b_i-a_i=2$,
\[
 \Pr\left(\max_{\chi\ne1}|\lambda_\chi|>1/4\right)
 \le2(h_H-1)e^{-g/32}<1
\]
for sufficiently large $k$. Orthogonality gives the required
operator norm bound $1/4$ on the mean-zero subspace.

Put $R=\|a\|_2$ and $T=\lceil 2R/\sqrt{h_H}\rceil$. At each
round retain up to $T$ objects at each vertex and send the excess
$u$ as evenly as possible on the $g$ edges. Since the support
of $u$ has size at most $h_H/2$ by the total mass bound, the
projection of $u$ onto constants has norm at most
$\|u\|_2/\sqrt2$. Thus
\[
 \|P_H u\|_2^2\le (1/2+1/16)\|u\|_2^2,\qquad
 \|u_{\rm next}\|_2\le\tfrac34\|u\|_2+g\sqrt{h_H}.
\]
Indeed for each translation and destination there is one
source. Its rounded contribution differs from $u_v/g$ at
that source $v$ by at most one. Thus the incoming vector
is $P_Hu+\epsilon$ with $\|\epsilon\|_\infty\le g$. The
retained count at each site is at most $T$, so the next
excess is bounded coordinatewise by this incoming vector.
Consequently
\[
 \|u_t\|_2\le (3/4)^t R+4g\sqrt{h_H}.
\]
Taking $m$ with $(3/4)^m\le1/\sqrt{h_H}$ gives
$\max_v b_v\le T+\|u_m\|_2\le3R/\sqrt{h_H}+O_H(1)$.
By the triangle inequality the norm of
the aggregate edge counts is at most
$\sum_{t<m}(\|u_t\|_2/\sqrt g+\sqrt{gh_H})
\le4R/\sqrt g+O_H(1)$.

By $(a+b)^2\le2a^2+2b^2$ the two terms on the left of
\eqref{eq:spreadin} are bounded by $32R^2+O_H(1)$ and
$18R^2+O_H(1)$, respectively.
Thus $C_1=50$ suffices.
\end{proof}

\paragraph{Matching pairs.}
\begin{lemma}[Equality at common meeting points]
Under\label{res:snetmeet} the hypotheses of Lemma~\ref{res:netspread}, suppose
the pairs of words to be compared have $a_v$ ends at $v\in H$.
Their equalities can be imposed exactly by paths and simultaneous
translations satisfying \eqref{eq:matchpairs}.
\end{lemma}
\begin{proof}
Given pairs of words for equality with ends distributed on $H$,
apply Lemma~\ref{res:netspread} to all ends. At their new locations
assign every pair a common meeting point in $H$. Orient each
pair in a fixed order, and write $N_{uv}$ for the number
whose two new locations are $u,v$. For each ordered pair
distribute its pairs cyclically among all $h_H$ meeting
points. The number of ends moving from $v$ to a fixed $w$
is at most
\[
 \sum_{u\in H}\left(
 \left\lceil N_{vu}/h_H\right\rceil+
 \left\lceil N_{uv}/h_H\right\rceil\right)
 \le b_v/h_H+2h_H .
\]
The term with $u=v$ counts both ends.

Thus
\[
 r=\left\lceil\frac{\max_v b_v+2h_H^2}{h_H\beta}\right\rceil
\]
batches of every translation suffice, each with $\beta$ words
per vertex. For each $(v,w)$ give its ends distinct positions
$(a,j)\in[r]\times[\beta]$ in translation $q=w-v$.
At fixed $q,a,j$, the output at $w$ has just one possible
source $w-q$. Place the word at the end of its spreading
path in the input position at $v$ and sum over the output
word at $w$. Pin both positions to zero if unused.
For each pair compare its two outputs locally at its
meeting point. The simultaneous translation indicators
force every output before the comparison. Thus the sum over
path and output variables is exactly the original product
of equalities. With $l_*=l_d+1$,
\begin{equation}\label{eq:matchpairs}
 g\sum_{v,i}m_{v,i}^2+
 h_H d^2(rh_H l_*)^2
 \le C_2\sum_v a_v^2+O_H(1),
\end{equation}
where one may take $C_2=50(1+2C_H^2)$. Indeed
\[
 h_H(d r h_H l_*)^2
 \le h_H C_H^2(\max b_v+2h_H^2+h_H\beta)^2
 \le 2 C_H^2 h_H\max b_v^2+O_H(1).
\]
Apply \eqref{eq:spreadin}.
\end{proof}

\begin{proposition}[Returning to a fixed number of permutations]
Suppose\label{res:netreset} the present number of permutations is $D_1'$,
$2D_1'\le h_H$, and the binary factor $H$ can be split off
as in Lemma~\ref{res:netsplit}. Let $z$ bound the loads, including
temporary lists. Under the local mark bound,
one fresh index suffices to return to $D_0=3gd$ permutations
with
\[
 W'=W,\qquad
 \Phi'\le(12+96C_2)\Phi+O_H(W^2+Wz\sigma_1),
\]
where $C_2$ is as in \eqref{eq:matchpairs}.
\end{proposition}
\begin{proof}
Replace each permutation by $p=\lfloor h_H/(2D_1')\rfloor$
parallels. For $D_2=pD_1'$ we have $h_H/4\le D_2\le h_H/2$ and
\[
  WD_2\sum_{x,i}(n_i^{\rm new}(x))^2
 \le WD_2\left(p^{-1}\sum_{x,i}n_i(x)^2+O_H(W)\right)
 =\Phi+O_H(W^2)
\]
by \eqref{eq:loadsplit}, with $W$ unchanged.
Write $\widetilde n_i(o,v)$ for the split loads on
$X'\times H$ and put $S_2=\sum_{i,o,v}\widetilde n_i(o,v)^2$.
Choose distinct ports $s_i,t_i\in H$ for the $D_2$ types,
all $2D_2$ ports different. Write the lifted permutation as
$(o,v)\mapsto(p_i o,v+\xi_i(o))$. Use the involution
\[
 (o,s_i)\mapsto(p_i o,t_i),\qquad
 (o,t_i)\mapsto(p_i^{-1}o,s_i)
\]
fixing the unused ports. Only its forward edges carry
words. Their loads $N_i(o)=\sum_v\widetilde n_i(o,v)$
satisfy $\sum_{i,o}N_i(o)^2\le h_H S_2$.

More precisely, for each comparison $u=u'$ from
$(o,v)$ to $(p_i o,v+\xi_i(o))$, introduce distinct words
$a,b$ at $(o,s_i)$ and $(p_i o,t_i)$, respectively. Use
\[
 \one_{u=u'}=\sum_{a,b}\one_{u=a}\one_{a=b}\one_{b=u'} .
\]
The middle comparison uses the forward edge. The first and
last are pairs within their respective fibers, including
when a genuine position is itself a port.

Let $a_{o,v}$ count the ends of these within-fiber pairs.
Put $o_i=p_i^{-1}o$. Counting both ends even when they
coincide gives
\[
 \begin{aligned}
 a_{o,v}={}&\sum_i\big(\widetilde n_i(o,v)
      +\widetilde n_i(o_i,v-\xi_i(o_i))\big)\\
 &+\sum_i\big(\one_{v=s_i}N_i(o)+\one_{v=t_i}N_i(o_i)\big).
 \end{aligned}
\]
At most one term in the second sum is present. Expanding it
gives at most $h_H$ additional summands beside the $2D_2$
in the first sum. Each split load occurs four times overall,
so Cauchy--Schwarz gives
\[
 \sum_{o,v}a_{o,v}^2
 \le 4(2D_2+h_H)S_2\le8h_H S_2 .
\]
Apply Lemma~\ref{res:snetmeet} fiber by fiber.
In each fiber use the path and output words just constructed
as summed variables. Keep their local comparisons and zero
conditions as factors. Replace all $r h_H$ simultaneous translation
indicators in each fiber at a single fresh index. A batch
with some unused positions is still one whole indicator,
with zeros prescribed at both ends of each unused position.
After replacement sum over all the output words subject to
these same local conditions. They need no longer be uniquely
determined by the inputs.
For a main choice, the $r h_H$ batches use at most $r h_H l_*$
words on each of the $d$ translation graph edges per vertex.

If $F_o$ batches in the fiber at $o$ are exceptional, write
$B_o=r_o h_H l_*$. Each indexed graph edge there has load at
most
\[
 (r_o h_H-F_o)l_*+2\beta h_H F_o
 \le B_o+2\beta h_H F_o .
\]
Use just the two signed digits at the fresh index $i_*$, with
$00$ for the main term, $10$ for minus and $01$ for plus.
Each exceptional batch is counted once, irrespective of the
number of tree edges it uses. Hence
\[
 F_o\le r_o h_H,\qquad
 \sum_o F_o\le N_{(i_*,-)}(\kappa)+N_{(i_*,+)}(\kappa)\le2\sigma_1 .
\]
In a fiber with no pairs omit
the batches. Otherwise $z\ge1$, and conservation of the
number of ends gives
\[
 r_o\le 1+\frac{\sum_v a_{o,v}+2h_H^2}{h_H\beta},
 \qquad
 \sum_v a_{o,v}\le4h_HD_2 z .
\]
Thus $r_o=O_H(z)$ and $B_o+2\beta h_H F_o=O_H(z)$.
The error in the graph contribution after parallel splitting is bounded,
apart from integer rounding, by
\[
 3h_Hd^2\sum_o\big((B_o+2\beta h_H F_o)^2-B_o^2\big)
 \ll_H z\sum_o F_o\ll_H z\sigma_1 .
\]

Make $gd$ parallels for the long edges, $d$ parallels for each
of the $g$ spreading permutations, and $g$ for each of the $d$
graph permutations. Their numbers add to $D_0=3gd$. After
multiplication by $D_0$ the respective coefficients of the
unsplit sums of squares in \eqref{eq:loadsplit} are
\[
 \frac{D_0}{gd}=3,\qquad \frac{D_0}{d}=3g,\qquad
 \frac{D_0}{g}=3d.
\]
There are $h_H d$ indexed graph edges in each fiber.
The rounding terms total $O_H(W)$, so
\begin{align*}
D_0\sum(n_i^{\rm new}(x))^2
 &\le 3 h_H S_2+
 3\sum_o\left(g\sum_{v,i}m_{o,v,i}^2+
 h_H d^2(r_o h_H l_*)^2\right)\\
 &\quad+O_H(W+z\sigma_1).
\end{align*}
Multiplying by $W$ and using $h_H\le4D_2$ proves
\begin{equation}\label{eq:reset}
 W'=W,\qquad
 \Phi'\le C_3\Phi+O_H(W^2+Wz\sigma_1),
\end{equation}
with $C_3=12+96C_2$.
Indeed the coefficient of
$W S_2$ before comparison with $\Phi$ is at most
$(3+24C_2)h_H\le(12+96C_2)D_2$.
The initial replacement
by parallels contributes only $O_H(W^2)$ after this estimate.

The $H$ coordinate now
belongs to the finite set $Y$ of the symmetry description.
All permutations commute with translations of the residual binary
coordinates.
In particular the same splitting argument
will be available in the next round.
\end{proof}

\subsection{Iteration and selection binary digits}\label{sec:networkfinish}\label{part:104}
A round consists of $b$ applications of Section~\ref{part:102}
and one of Section~\ref{part:103}. We choose $b$ so that the
coefficient of $\Phi$ is at most $1/16$, then bound the
number of binary digits required to specify the choices.

\begin{lemma}[Iteration of the two graph estimates]
Under\label{res:netrounds} the two graph hypotheses and the parameter bounds
of Section~\ref{sec:siminput}, there are fixed $e,A$ such
that $I$ rounds of $e$ indices each can be performed.
For admissible selections the resulting networks satisfy
\eqref{eq:finalnet}. For all selections, every load, including
the temporary loads, is at most $2^{cI}$ for a fixed $c$.
\end{lemma}
\begin{proof}
Use Propositions~\ref{res:netdecrease} and \ref{res:netreset}.
Choose $b\ge2$ so that $C_3(1-\delta)^b\le1/16$.
Use the second graph assertion with $\nu>2\cdot5^b$ and
$k_0$ sufficiently large.
If $D_b$ denotes the number of permutations after $b$ decreases
from $D_0=3gd$, then
\[
 \log_2 D_b\le5^b\log_2(3gd)+O_b(1)
 \le (5^b/\nu)k+O_b(\sqrt k)\le k-1
\]
for $k$ sufficiently large, since $\log_2 d\le k/\nu$.

Thus $2D_b\le h_H$. Padding the initial network to $D_0$
permutations by empty lists, we may use the same graph at each
return. Indeed the number $p=\lfloor h_H/(2D_b)\rfloor$ of
parallel lists in Proposition~\ref{res:netreset} depends only
on the graph and the fixed permutation counts. We may fix these
counts at their upper bounds by including empty lists from the
outset. In particular neither $b$ nor $C_3$ depends on this
last choice of graph.
The $b$ strict decreases and one return form one
round, consuming $e=b+1$ indices. At the $r$th intermediate
stage of round $j$ write $\Phi_{j,r}$ for the quadratic quantity
and take $\Phi_{j,0}=\Phi_j$. Since each decrease at least halves
the vertex count, iterating \eqref{eq:starstep} gives
\[
 \Phi_{j,r}\le(1-\delta)^r\Phi_j+
 O_b\left(\sum_{i=0}^{r-1}(1-\delta)^{r-1-i}
  (4^{-i}W_j^2+2^{-i}W_j z\sigma_1)\right)
 \qquad (0\le r\le b),
\]
where the constants may depend also on the fixed graphs.
Applying \eqref{eq:reset} at $r=b$ gives
\[
 W_{j+1}\le W_j/4,\qquad
 \Phi_{j+1}\le\Phi_j/16+C_4(W_j^2+W_j z\sigma_1)
\]
with a fixed $C_4$. Here the vertex counts are independent of
the choices. To take the maximum defining $\Phi_{j+1}$, first
apply the estimate separately to each admissible selection
through round $j+1$. Its restriction through round $j$ is
admissible, so the corresponding initial quadratic quantity is
at most the maximum $\Phi_j$. This gives the same recurrence
for the maxima.

For arbitrary selections let $u_j$ bound the loads entering
round $j$. Each group of four contributes at most eight common
words per cut. In the return, Lemma~\ref{res:snetmeet} gives
\[
 r\le 1+\frac{\sum_v a_v+2h_H^2}{h_H\beta}
 \ll_H 1+\sum_v a_v,
\]
since spreading preserves the total number of ends. If the
incoming load at the return is at most $u$, the within-fiber
end count is at most $4h_H D_2 u$: there are $h_H D_2$
outgoing and as many incoming lists, each contributing at
most $2u$ ends. Each of the $h_H$ translations then contributes
$O_H(1+u)$ batches. The number of traversals of any edge is
bounded by the total path length, also $O_H(1+u)$.
Composing with the fixed $b$ decreases, we obtain a constant
$C_5\ge2$ bounding every intermediate load in round $j$ and
the next initial load by $C_5(u_j+1)$. We may take
\[
 u_0=\alpha,\qquad u_{j+1}=C_5(u_j+1),\qquad
 u_j+1\le (C_5+1)^j(\alpha+1).
\]
Take $z=2^{cI}$ with $c\ge2+\log_2(C_5+1)$,
using $\alpha\le2^I$ and $I\ge1$.
Increase $A$ so
$z\sigma_1\le n_1/2^{2I}$.
The initial conditions and summation
of the geometric series give
\begin{equation}\label{eq:finalnet}
 W_I\ll n_1/4^I,\qquad
 \Phi_I\ll n_1^2/4^I,\qquad
 W_j+\sqrt{\Phi_j}\ll n_1\quad(0\le j\le I).
\end{equation}
Indeed $W_j z\sigma_1\ll n_1^2/16^j$ for $j\le I$, so
\[
 16^{j+1}\Phi_{j+1}\le16^j\Phi_j+O(n_1^2),
 \qquad \Phi_j\ll(j+1)n_1^2/16^j .
\]
The intermediate steps also have $W+\sqrt\Phi\ll n_1$.
For each application of Lemma~\ref{res:netsplit} let $s$ be the
remaining dimension and $f$ the dimension to be removed.
There are constants $R\ge2$ and $F_0$ depending only on the
fixed round such that
\[
 D|Y|\le R^I\alpha y,\qquad s-f\ge t'-F_0 I .
\]
Indeed each decrease removes $(2D+1)\log_2 L$ coordinates
and the return removes $k$, multiplying $|Y|$ by $2^k$.
All intermediate permutation counts are fixed. More explicitly,
write $\Delta$ for their maximum, including parallel lists.
Initially $|Y|\ll\alpha y$. At a step removing $f$ coordinates
we have $|Y'|=2^f(W'/W)|Y|\le2^f|Y|$. Thus, if $F_0$ is
the total dimension removed in one round, then
$D|Y|\ll\Delta 2^{F_0 I}\alpha y$, which gives the asserted
bound by enlarging $R$. Taking
$A>F_0+\log_2 R$ and $A\ge c+2$ gives
\[
 D|Y|<2^{t'-F_0I}\le2^{s-f},\qquad
 z\sigma_1\le2^{(c-A)I}n_1\le4^{-I}n_1
\]
by the two hypotheses on $t'$ and $\sigma_1$.
\end{proof}

\paragraph{Size of the local descriptions.}
\begin{lemma}[Local descriptions after the last round]
Under\label{res:snetlocal} the hypotheses of Lemma~\ref{res:netrounds} the construction
gives the components of Section~\ref{sec:core}. For admissible
selections the active size is $O(I n_1)$ and at most $O(n_1/2^I)$
positions use internal names. Each individual specification
can be determined with $2^{O(I)}$ positions.
\end{lemma}
\begin{proof}
Each step moves old local data without replicating any active
position.
The added active positions are
$O(W+\sum n_i(x))$ for admissible selections.
This counts
every path position, each equality copy and each instance of
a graph operation, including padded translation batches.

Indeed fiber sizes, arities of the added operations and path
lengths are fixed, and each group of four uses at most a fixed
number of positions.
At an intermediate step there is a constant $C_9$ depending
only on the fixed round for which the number of these positions
is bounded by
\[
 C_9\left(W+\sum_{x,i}n_i(x)\right)
 \le C_9(W+\sqrt\Phi)\ll n_1
\]
by \eqref{eq:finalnet} and the intermediate bounds in its proof.
The initial $O(n_1)$ positions and $eI$ such increments give
$O(I n_1)$ active positions.
At the end, for each directed edge of type $i$ from $x$,
reserve a word $Y_{i,x,j}$ for each $1\le j\le z$.
For $j\le n_i(x)$ replace the equality of its endpoints
$u,v$ by
\[
 \one_{u=v}=\sum_{Y_{i,x,j}}
 \one_{u=Y_{i,x,j}}\one_{v=Y_{i,x,j}} .
\]
The two names occur at $x$ and $\pi_i x$ in distinct
positions even for a loop. The second end at $x'$ recovers
the first vertex as $\pi_i^{-1}x'$. For $j>n_i(x)$ omit
both names and impose $Y_{i,x,j}=0$ in the sum.
This gives the components of Section~\ref{sec:core}.
Each used equality gives two positions, so by Cauchy--Schwarz
and \eqref{eq:finalnet} their number satisfies
\[
 2\sum_{x,i}n_i(x)\le
 2\left(W_I D_0\sum_{x,i}n_i(x)^2\right)^{1/2}
 =2\sqrt{\Phi_I}\ll n_1/2^I .
\]
An unused equality has neither end present. There is one
component per final vertex, hence at most
$W_I\ll n_1/4^I\le n_1/2^I$ components. For a fixed selection,
the sum over their paired names factors edge by edge. A used
edge has exactly one possible common word if the two endpoint
values agree and none otherwise. For an unused edge the imposed
zero gives one term. This recovers the original contraction
without a factor for any empty list.

We detail the uniformity of the controls because the original
word and site sets need not have short names.
Give every vertex
fixed separate storage for each possible incoming old vertex,
and each incident list fixed coordinates up to the bound $z$.

The possible source vertices for a new vertex number $O(1)$
per step.
At a change of placement reserve distinct positions for the
two possibilities, even when their destinations coincide.
Only the chosen copy retains the original names, variables
and factors. Pin the other variables to zero and replace the
other factors by one.

Use the normalization after
\eqref{eq:loadsplit} so that a change of the active lengths
never requires moving the description of an old factor to a
variable address.
Let $U_j^{\rm loc}$ bound the number of reserved positions at one
vertex after $j$ steps, counting inactive positions as well.
The argument just given yields, with $C_6\ge2$ fixed,
\[
 U_{j+1}^{\rm loc}\le C_6(U_j^{\rm loc}+z+1),\qquad
 U_j^{\rm loc}\le C_6^j U_0^{\rm loc}+
 C_6(z+1)\frac{C_6^j-1}{C_6-1},
\]
where $U_0^{\rm loc}$ denotes the initial bound, $O(\alpha+1)$
by the construction at the argument sites. Thus
$\max_{j\le eI} U_j^{\rm loc}=2^{O(I)}$.

At every intermediate step there are $O(n_1)$ vertices,
since a round decreases their number and the intermediate
multipliers are fixed. Each vertex has $O(z+1)$ possible
groups or batches and each uses at most three choice digits.
The selection therefore takes $O(eI(z+1)n_1)$ digits, including
those at unused positions. For the final edges the number of
paired names is at most $2D W_I z$. Both bounds are
$2^{O(I)}n_1$ without restricting the marks.

For each step choose a fixed list of possible expansions at
each vertex or fiber.
A choice has two marked binary digits for minus
and plus, and, for the two-cut construction, an unmarked binary digit
for the main alternative.

Use the all-zero code for the first
main choice.
Require the two marked binary digits not both to be set,
the main binary digit zero at exceptions, and every unused code zero.
Combine all validity tests for one group of lists by conjunction.
An invalid pattern contributes zero by one local zero factor,
and a valid pattern requires only a unit factor. This contributes
$O(W)$ nonunit factors even if many unused codes are invalid.

For an invalid code at a used position take the first main
choice when computing lengths and placements. Ignore codes
at unused positions in that computation. This convention
can only decrease the two exceptional counts. It therefore
preserves the bounds for selections satisfying the local
mark inequalities, even when the corresponding product
vanishes. In all cases the original names still occur once.

Test validity on the original digits. In the recurrence below
count the choices after replacing each invalid code at a used
position by the first main choice.

Fix a constant $b_0$ bounding the number of predecessor lists
and the number of kinds of counts at a step. Such a bound
exists since the sets of placements, vertices in a fiber,
and incident edge types are fixed. For an incident list of length
$u\le z$, form the counts for each alternative $\epsilon$ by
\[
 C_\epsilon(0)=0,\qquad
 C_\epsilon(j+1)=C_\epsilon(j)+
 \one_{j<u}\one_{\text{code at }j=\epsilon}\quad(0\le j<z).
\]
Retain also the disjunction of the invalidity tests.

This
takes $O_{b_0}(z(1+\log_2 z))$ binary operations. All
quantities determining the placement, including the sums of
squares at a vertex, are integers of size $O_{b_0}((z+1)^2)$.
For a fixed tuple of preceding lengths and final counts the
new lengths are determined, using the tie rule above.
There are at most $(z+1)^{O_{b_0}(1)}$ such tuples.
Testing equality with each tuple and selecting the
corresponding output thus takes $2^{O(I)}$ operations.

For the routing inside $H$, choose one path system
for each tuple of multiplicities in a fixed order on the
lists.
The number of such tuples is $(z+1)^{O(1)}$.
For any particular position the ordered assignment to a list
or operation can also be read from these counts, initial segment counts
and individual codes.

For example, a common word at a two-cut
group is located by the sum of the common lengths of the
preceding groups.
Finding the group from its rank can be done
by testing every initial segment.
Thus after computing the bounded
number of predecessor lengths once, there is an additional
$2^{O(I)}$ size per requested description.

The size of computing
a single length satisfies $S_{j+1}\le C_7 S_j+2^{C_8 I}$
per step, with fixed $C_7\ge2,C_8$. Indeed the possible
predecessors of a vertex form a fixed list, independent of
the selection. Compute their lengths once into auxiliary
binary digits before selecting the actual predecessors.
All initial segment tests read those same binary digits,
and the elementary operation equations force a unique value for each of them.

The fixed predecessor lists come from the possible source
vertices before applying any coordinate projections.
Thus
\[
 S_j\le C_7^j S_0+2^{C_8 I}\frac{C_7^j-1}{C_7-1}
       =2^{O(I)}\qquad (j\le eI).
\]
Since every initial length is fixed and at most $\alpha$,
we have $S_0=O(I)$. An inherited position has at most $eI$
successive placements, each from a fixed finite set. It
is active precisely when it was initially active and each
of these placements occurs.

A new factor has bounded arity, with argument indices in
a set of size $2^{O(I)}$. Its initial specification and
successive placements therefore require $O(I)$ digits.
For the original operations, even those of larger arity,
the location fixes all arguments and shifts. It also fixes
each external name and both names of each final edge position
when used. These data enter only the decoding function.

By the recurrence for $S_j$, determining all placements
separately requires at most $O(I)2^{O(I)}=2^{O(I)}$ positions
per specification. Increasing $A$ gives both control bounds.
\end{proof}

\begin{proposition}[Simultaneous simulation of a product]
Assume\label{res:netsimulation} both graph assertions of Section~\ref{sec:obstruction}.
For $f$, the library, and the bracket data of
Section~\ref{sec:siminput} satisfying \eqref{eq:simthreshold}
and the stated size bounds, there are functions $V_\kappa$ satisfying
\eqref{eq:prodtest} for every $Q'\le Q$ with error at most
$2eI\,2^{-s}$ modulo $\Z$.

Under either \eqref{eq:simcheap} or \eqref{eq:simall},
$b_E$ copies of the fixed function $E$ suffice for the
corresponding representation of $V_\kappa$.
\end{proposition}
\begin{proof}
Lemma~\ref{res:snetlocal} gives the components and controls
of Section~\ref{sec:core}. Apply Lemma~\ref{res:netassignment}
to each selection satisfying the mark bound in \eqref{eq:simcheap}, or to
every selection in \eqref{eq:simall}. It remains to bound the
error from truncating the sum over selections.

For $0\le j\le k'=eI$ let $V^{(j)}_\kappa$ be the contraction
after the first $j$ indices, with precisely their selection
digits fixed. Put
\[
 S_j=\sum_{\mathbf x}L(\mathbf x)
 \sum_{\boldsymbol\kappa}^{*}
 \prod_{v=1}^{Q'}V^{(j)}_{\kappa_v}(x_v),
\]
where the star restricts $\boldsymbol\kappa$ to the set
$\mathcal K_j$ on which each mark already introduced occurs at most
$\sigma$ times over the $Q'$ copies. We have $V^{(0)}=f$ and
$V^{(k')}_\kappa=V_\kappa$.

Fix $j<k'$ and put $i=i_0+j$. Before introducing $X_i$,
write
\[
 V^{(j)}_\kappa(x)=
 \sum_a M_{\kappa,x,a}\prod_{t\in\mathcal T} I_{\kappa,x,a,t},
 \qquad M_{\kappa,x,a}\in\mathcal A_i .
\]
Indeed, at $j=0$ the old library has indices below $i_0$.
Each previous replacement at $i_0+d$, $0\le d<j$, introduces
only $X_{i_0+d}$, even after separation across either cut.
Finite sums over words and products of factors preserve
$\mathcal A_i$. Here $a$ includes the path and output words
introduced before a translation, and $M_{\kappa,x,a}$ includes
all unchanged equalities. The positions in $\mathcal T$ are
the possible groups of four pairs or the possible translation
batches. Which positions are used depends only on $\kappa$,
since their numbers $c$ or $r$ are computed from preceding
loads. Use $I_{\kappa,x,a,t}=1$ and $(g_0,g_-,g_+)=(1,0,0)$ elsewhere.
To bound the unrestricted sizes, put $U_*=\max_{r\le eI}U_r^{\rm loc}$
as in the proof of Lemma~\ref{res:snetlocal}. For a fixed
selection, use the reserved positions even when inactive,
forcing the corresponding words to zero. There are $O(n_1)$
vertices and a bounded number of incident lists per vertex.
The total number of earlier digits, word variables, local
factors and current replacements in one copy is bounded by
\[
C_9n_1\big(eI(z+1)+U_*+z+1\big)\le 2^{AI}n_1=n_R
\]
with $C_9\ge1$ depending only on the fixed round, independently
of the two precision parameters $C,C'$. Indeed, enlarge $C_9$
so that $U_0^{\rm loc}\le C_9(\alpha+1)$. Since $\alpha\le2^I\le z$,
the recurrence with $C_6\ge2$ gives
\[
 U_*\le C_6^{eI}\big(C_9(\alpha+1)+2(z+1)\big)
      \le (2C_9+4)C_6^{eI}z .
\]
Using $I\le2^I$ and $z=2^{cI}$, it suffices to choose
\[
 2^A\ge C_9(2e+2C_9+6)\,2^{c+1}C_6^e .
\]
Here the first term $eI(z+1)$ counts the digits
of all preceding steps. Only the current network is needed
for the contraction, so its variables and factors are counted
once. The bound holds for the union of the possible positions,
independently of the digits.

For $y=(\mathbf x,\boldsymbol\kappa,\mathbf a)$ put
\[
 L_y=L(\mathbf x)\one_{\boldsymbol\kappa\in\mathcal K_j}
 \prod_{v=1}^{Q'}M_{\kappa_v,x_v,a_v}.
\]
For each fixed choice of arguments, an earlier operation
sums over at most $m_0$ binary digits and multiplies at most
$m_0$ factors of norm at most two. Indeed the norm at $D$
does not exceed that at $D_1$. Its norm is thus at most
$2^{2m_0}$, while unchanged equalities have norm at most one.
For fixed $\mathbf x$, there are at most $2^{Q'n_R}$ choices
of old digits and at most $2^{w_0 Q'n_R}$ assignments to the
word variables. Restriction to $\mathcal K_j$ only decreases
this count. Taking the sum over $\mathbf x$ last, with
$u=Qn_R$, gives
\[
 \sum_y\|L_y\|_D\le
 2^{c_0}\,2^u\,2^{uw_0}\,(2^{2m_0})^u
 =2^{c_0+u(1+w_0+2m_0)}.
\]
Apply Lemma~\ref{lem:triple} to the full sum, padding shorter
lists by trivial triples $(1,0,0)$.
Here $M=m_0$ for the full triples of Section~\ref{sec:twogadgets}.
Thus the first condition follows from
\[
 c_0+u(1+w_0+2m_0)+u(m_0+2)+s
 \le c_0+u(4m_0+3)+s\le h'
\]
by $w_0\le m_0$ and \eqref{eq:simthreshold}. For the remaining
conditions in \eqref{eq:triplecost} substitute
\[
 H=h',\qquad E=\lfloor Cw_0/K\rfloor,\qquad
 B=KCw_0,\qquad Z=\lfloor C'w_0/K\rfloor .
\]
Also $H_{i-1}\le H_i$ by the initial height bound for $j=0$
and by equality for $j>0$.

It remains to identify the truncated sum of
Lemma~\ref{lem:triple} with $S_{j+1}$. At each position
suppress the old arguments and write $b=(b_-,b_+,b_0)$ for
its new digits, omitting $b_0$ at a translation. Let $G_b$
be the selected polynomial, zero for an invalid code.
Then for $\epsilon\in\{0,-,+\}$,
\[
 g_\epsilon=\sum_{\substack{b\\
 b_-=\one_{\epsilon=-},\ b_+=\one_{\epsilon=+}}}G_b .
\]
Indeed the two valid main codes at a crossing give
$G^{(0)}+G^{(1)}$, and an exception has a unique valid
code. At an unused position only the zero code contributes,
with value one. At a crossing both cuts give the same selected polynomial
after summing their common words. Consequently the choice
of placement, even when made from all the current codes,
adds no multiplicity.

Expand this identity over the positions of every copy.
For fixed new digits the common words at different positions
are distinct summation variables. Thus one can first determine
all placements from the digits and then sum the products over
these words, recovering $\prod G_b$ for those same digits.
No assumption of independence of the placements enters this
identity. The two new counts are exactly the sums of $b_-$ and
$b_+$ over all copies, so restricting each to $\sigma$ gives
precisely $\mathcal K_{j+1}$ within $\mathcal K_j$. Summing over
$\mathbf a$ now gives $S_{j+1}$, including zero contributions
from invalid selections. Thus
\[
 \operatorname{dist}([S_j]_i-[S_{j+1}]_{i+1},\Z)
 \le 2^{1-s}.
\]
Choose an integer $m_j$ attaining each of these distances.
The same intermediate sum occurs with the same bracket at
the two consecutive steps. Hence
\[
 \left|[S_0]_{i_0}-[S_{k'}]_{i_0+k'}-\sum_{j<k'}m_j\right|
 \le k'2^{1-s}=2eI\,2^{-s}.
\]
All selection functions and their marks were fixed before
choosing $Q'$ and $L$. The integers $m_j$ may depend on
the surrounding test.

All increases of $A$ above depend
only on the fixed choices, and the size bounds in
\eqref{eq:compcost} hold with this same $A$.
This proves \eqref{eq:prodtest} and completes the proof of
the simulation used in Section~\ref{sec:simline}.
\end{proof}
\begin{proof}[Proof of Proposition~\ref{res:netgraphincompat}]
Suppose both assertions hold. Choose the simulation constants
first, then $E_*$ and the constants of Section~\ref{sec:predinput}.
For all sufficiently large $B=2^\nu$, Section~\ref{sec:simscales}
gives \eqref{eq:rankmargin} and the bounds for the two applications
of Proposition~\ref{res:netsimulation}. In particular the first
application has
\[
 p=2^l(L\pi+d)=\mathcal N(B^{10}+B^{-1})\le y,\qquad
 2^{AI}\sigma=n_1/9,\qquad k_0=466e\nu .
\]
Thus with $Q=1$ every surviving selection satisfies the individual
mark bound. No second representation of that selection is needed.

Fix the first function $E$ by Lemma~\ref{res:netaddress} before
choosing the sum to be simulated. In Section~\ref{sec:writeline}
the controls and the records of the summation rule are arguments
of the cell function $F$. Thus $F$ is fixed on its entire domain,
including inputs that do not arise from any one rule.

For the second application we already know the input sum
\[
 f((z_g)_g)=\prod_{g\in\mathbb F_2^{t_2+l_2}}E(z_g).
\]
At cell $j$ use \eqref{eq:prodtest} at $i+jk_1$, now with
$k'=ei_b\nu$ and $Q=W_0'2^t$. In a surviving tuple of selections
let $\mathcal E$ consist of the groups exceeding $\sigma_1$
in some mark. For each such group choose one offending mark.
The sum of its counts over the groups assigned to it is at
most $\sigma$, since the entire tuple survives. Summing over
the $2k'$ possible marks gives
\[
 |\mathcal E|\sigma_1\le2k'\sigma,\qquad
 \frac{2k'\sigma}{\sigma_1W_1'2^t}=\frac{2ei_b\nu}{B}<1 .
\]
Thus the $W_1'2^t$ auxiliary groups suffice. The two representations
together require at most
\[
 2^t(W_0'b_-+W_1'b_+)=2^t b_*
\]
copies of $E'$. The extra bracket of Section~\ref{sec:cellpass}
therefore gives the first change to $M_j$ with $k_1=k'+1$.

For the next change put $l_t=[t]_2$. The two entry lengths in
\eqref{eq:pairbox} are $u_1'=2^{\ell+1}$ and $u_2'=n_R+p_X$
with $n_R$ from the second simulation. Apply the two reductions
of Section~\ref{sec:globalpair} and the consistency reduction of
Section~\ref{sec:consrec} consecutively. The endpoints, relative to
$j_*+1+jk_2$, are
\[
 0,\quad 3l_t,\quad 6l_t,\quad 6l_t+\lambda=k_2 .
\]
In particular the last endpoint for $j=L-1$ is $r$ in absolute
indices. The three conditions use the same table in
Section~\ref{sec:predinput}. Their total face width and parameter
count are bounded respectively by
\[
 2C_2l_t v+z^2\lambda v,\qquad
 (3t)^{11}\sum_{b=1}^2\lfloor v/u_b'\rfloor .
\]
Only the two pairings contribute parameters. The direct sort in
the consistency recursion contributes to size but uses no face.
We check the rings in Lemma~\ref{lem:cutline} explicitly. Put
$d_j=i+jk_1$ and $e_j=j_*+1+jk_2$. The first library starts
at $1$ with no tables and ends before $i=1+k_0$. Thus
$E,F_j\in\mathcal A_i$ entrywise. At cell $j$ the second
simulation uses new indices in $[d_j,d_j+k')$, and the
coefficient expansion uses at most $d_j+k'=d_{j+1}-1$.
Consequently
\[
 M_j\in\mathcal A_{d_{j+1}}\subseteq\mathcal A_{j_*},
 \qquad B_j\in\mathcal A_{e_{j+1}}\subseteq\mathcal A_r .
\]
Take $c_1'=c$ as in Section~\ref{sec:cellpass} and
$c_2'=(L+2)(g+m_3)$. Write $m^{(b)}$ for the second tuple entry of reduction
$b$, $1\le b\le3$, so that $\sum_b m^{(b)}=m_Q$. For a test
of logarithmic norm at most $c_2'$, the test before reduction
$b$ has logarithmic norm at most
\[
 c_2'+\left(m_*+\sum_{a<b}m^{(a)}\right)2^t .
\]
The first increase is from summing the preliminary coefficient
in \eqref{eq:cellcompose}. The preceding outputs give the other
terms, while the remaining conditions and face identities have
norm at most one. Thus all three inequalities follow from
$c_2'+m_B2^t+s\le h$. On each unused face the identity multiplies
the separated length by at most the cardinality of that face,
as in Lemma~\ref{res:netsubstitution}. Padding uses no new
variables. In either pass all earlier outputs and all later
unchanged inputs thus lie in the ring at the current index.
The end factors use only $X_0$.

At $j_*$ the preliminary product lies in $\mathcal A_{j_*}$.
Use the inequality of \eqref{eq:truncjump} there, since
$H_{j_*-1}$ may exceed $H_{j_*}$. Both changes apply to
arbitrary external cell inputs with the test bounds of
Section~\ref{sec:cellpass}. In particular we may fix the
final cells for all rules simultaneously.

Lemmas~\ref{res:neteval} and~\ref{res:snetclose} now give a
single sum $U$ of size at most $y$. Apply the first simulation
to $U$ with $Q=1$, $i_0=1$ and $k'=k_0$. Let $\delta$ describe
the resulting rule, including its parameters. For each $x,y$
use the test supported on $(\delta,x,y)$ with value $X_0^h$.
Its norm is $2^{h/D}\le 2^{c_0}$ by \eqref{eq:simlinepar}.
Lemma~\ref{res:snetsplit} identifies the selected sum with
the initial product, so
\[
 \begin{aligned}
 [X_0^h U(\delta,x,y)]_1
   &=\tfrac12\one_{x=y}+[P_\delta(B)_{xy}]_r,\\
 \operatorname{dist}\big(
 [X_0^h U(\delta,x,y)]_1-[P_\delta(F)_{xy}]_i,\Z\big)
   &\le 2k_0 2^{-s}.
 \end{aligned}
\]
The same $\delta$ works for every pair of states. Thus
\eqref{eq:lineerr} holds with zero correction, giving
\eqref{eq:diaglinetest}. This contradicts
Proposition~\ref{prop:rankcontradiction}.
\end{proof}
\part{Local ranks and the global degree}\label{pt:places}
\section{Simultaneous congruences and comparison on the square}\label{sec:model}\label{part:105}
In this section we compare tensor powers subject to simultaneous
congruences. We first work on the plane and then on the square.
The resulting estimate in Section~\ref{part:110} permits a different
representative at each prime. We use this freedom in
Section~\ref{split:tensorvalues} to pass from a global tensor value
to local values.

\subsection{The simultaneous congruence estimate}\label{part:106}
For the comparison functionals of Section~\ref{sec:strip}, we
seek a lower bound for the largest value among the nonzero
representatives of a tensor power. We use the bound in
Section~\ref{sec:amplify} and then regularize it in Section~\ref{part:124}.

Take the closed family $\mathcal K$ of comparison functionals on
the plane with the Euclidean distance and
$F(T,cy)=cF(T,y)$ for $c\ge0$.
There is a pointwise minimal
$F\in\mathcal K$.
In fact every $F\in\mathcal K$
satisfies the following estimate.

Fix a finite list $\mathcal L$ of indexed tensors and
$\delta,\kappa>0$. All positions in the estimate lie in the unit
disk. There exists $C=C(F,\mathcal L,\delta,\kappa)>0$ with
the following property. Let $T\ne0$ be integral with
\[
 \operatorname{supp}T\subseteq\prod_v A_v,\qquad
 \sum_v\log|A_v|\le N,\qquad N\ge1 .
\]
Assume
\[
 G\in\mathcal K,\qquad G(l)\le F(l)+\delta\quad(l\in\mathcal L)
 \quad\Longrightarrow\quad G(T,y)\ge v_0 .
\]

Fix $s,H\in\R$ and a finite set $\mathcal P$ of primes.
Suppose that for arbitrarily large $m$ there are integers
$b_p=b_p(m)\ge0$ and integral tensors $Y_p=Y_p(m)$ with
\begin{align*}
 Y_p&\equiv T^{\otimes m}\pmod {p^{b_p}},\quad
 \|Y_p\|_\infty\le e^{Hm},\quad
 Y_p\ne0\ \Longrightarrow\ F(Y_p,y)\le s m,\\
 \|T^{\otimes m}\|_\infty e^{CNm}&\le
 \prod_{p\in\mathcal P}p^{b_p}.
\end{align*}
Then $s\ge0$ and $v_0\le s+\kappa N/2$.
Each prime may have its own representative. Let $\pi$ restrict the
indices to $\prod_v A_v$ and let $\iota$ extend by zero. Then
\[
 \iota\pi T=T,\qquad
\pi^{\otimes m}Y_p\equiv(\pi T)^{\otimes m}\pmod {p^{b_p}},\qquad
\|\pi^{\otimes m}Y_p\|_\infty\le\|Y_p\|_\infty .
\]
Here $\pi$ acts on each tensor factor. Neither map increases
the functional on nonzero images, so it suffices to work on
the support box.

\subsection{A finite comparison on the plane}\label{part:107}
We reduce the estimate of Section~\ref{part:106} to two planar
comparisons. The first extends a functional from finitely many
positions. The second bounds the value of a tensor near half an
equality tensor on four points.

\begin{lemma}[Moving vertices and adding tensors]
Let\label{res:smodmotion} $F$ be a comparison functional and put $n(T)=\sum_v\log|A_v|$
for a tensor with index sets $A_v$. For two indexings $y,y'$ and
a finite list of tensors of the same format we have, for $T\ne0$
and with zero summands omitted,
\begin{align}
 |F(T,y)-F(T,y')|
 &\le\sum_v d_F(y_v,y'_v)\log|A_v|,\label{moveF}\\
 F\left(\sum_{i=1}^h T_i,y\right)
 &\le \max_i F(T_i,y)+g_F(y)\lceil\log_2 h\rceil\log 2,\qquad
 g_F(y)=F(\Delta_2,y)/\log2.\label{addF}
\end{align}
In particular, for $T\ne0$, $0\le F(T,y)\le n(T)$ for Euclidean positions
in the unit disk.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{res:snetmetric} successively at the vertices.
Moving $v$ requires the equality tensor on $|A_v|$ symbols at
$y_v,y'_v$ and contraction at the old position. Its value is
$d_F(y_v,y'_v)\log |A_v|$. Reversing the moves proves
\eqref{moveF}. Taking $y'_v=0$ gives the upper bound in the
unit disk. Selecting a nonzero entry gives the lower bound.

For \eqref{addF} put $j=\lceil\log_2 h\rceil$ and append zero
tensors up to $2^j$ terms. At step $i$ sum consecutive pairs
from step $i-1$. The maximum value is at most
\[
 \max_{1\le a\le h}F(T_a,y)+iF(\Delta_2,y)\qquad(0\le i\le j).
\]
Use the addition axiom when both summands and the sum
are nonzero. A zero summand leaves the other unchanged and
a zero sum has value zero. Taking $i=j$ proves the assertion.
\end{proof}

The homogeneous family is nonempty by the second rescaling
in Section~\ref{sec:strip}. For any indexing put
$R=\max(\{1\}\cup\{|y_v|:v\in V\})$. Homogeneity and
Lemma~\ref{res:smodmotion} give
\[
 0\le F(T,y)=R F(T,y/R)\le R\,n(T)
\]
for nonzero tensors. The axioms, including the prescribed
values of $d_F$, are closed conditions in these coordinates.
Tychonoff's theorem \cite[Tag~08ZU]{stacks} therefore gives
compactness. For a chain the closed lower sets have the finite
intersection property, so every chain has a lower bound.
Zorn's lemma gives a minimal element. The next argument works at
any $F\in\mathcal K$.

Put $o=(0,-3)$, $a_i^\pm=o\pm8e_i$ for $i=1,2$. For indices
$x_i^\pm\in[w]$ at these four points put
\[
 D_w(x)=\prod_{i=1}^2\one_{x_i^+=x_i^-},\qquad
 \sum_{i=1}^2 |a_i^+-a_i^-|=32 .
\]
We need two comparisons.
\begin{enumerate}
\item For any $h>0$ there is $\gamma>0$ with the following property.
On any finite set of distinct positions containing the four points,
let $f$ be a comparison functional with $d_f$ bounded by Euclidean
distance on all pairs other than the two opposite pairs. If
$\sum_i d_f(a_i^+,a_i^-)\ge32-\gamma$, there is $G\in\mathcal K$
such that on tensors supported at positions in the unit disk
\[
 G(U)\le f(U)+h\,n(U).
\]
Here and below we suppress the position
map on a finite set.
\item For each fixed $K_0\in\R$ and $\epsilon>0$, for all sufficiently
large $q$, any rational tensor $B$ on the four indices satisfying
\[
 \operatorname{dist}(D_q(x)/2-B(x),\Z)\le q^{-6},\qquad
|B(x)|\le q^{K_0}\quad\text{for every }x
\]
has $F(B)\ge 8(4-\epsilon)\log q$.
It suffices to prove the bound $(4-\epsilon)\log q$
at the unit directions $\pm e_i$, uniformly over Euclidean
comparison functionals. Indeed compose the indexing with
$p\mapsto o+8p$ and divide the values by eight. This
preserves the axioms and the Euclidean distances.
\end{enumerate}

\paragraph{Stability of the plane construction.}
We prove the first input, using a limiting argument for the
choice of $\gamma$. Suppose that the diagonal sum tends to $32$
along a sequence of configurations. Write $a,b$ for the horizontal
endpoints in increasing order, $q,q'$ for the upper and lower
endpoints.

Work in the geodesic extensions just constructed.
The midpoint inequality gives the following case of Reshetnyak's
quadrilateral inequality (cf.~\cite[Proposition~2.4]{sturm}).
\[
 d(a,b)^2+d(q,q')^2\le4\cdot128=512.
\]
Indeed apply \eqref{tensorCAT} at the midpoint of $a,b$ with
test points $q,q'$ and use $(u+v)^2\le2u^2+2v^2$.
For $u=d(a,b)$ and $v=d(q,q')$ we have
\[
 (u-v)^2=2(u^2+v^2)-(u+v)^2\le1024-(u+v)^2=o(1).
\]
Thus $u,v\to16$. Each distance from the horizontal midpoint
to $q,q'$ is at most $\sqrt{128-u^2/4}\to8$. Their sum is
at least $v$, so both tend to $8$.

Parameterize the horizontal segment by signed arc length $u$ from
its midpoint, and write $f(u)$ for the distance to $q$.
By
\eqref{tensorCAT}, $\psi(u)=f(u)^2-u^2$ is convex.
Its endpoint
values are bounded above by $64+o(1)$ and $\psi(0)=64+o(1)$.

Thus $\psi=64+o(1)$ uniformly on $[-2,2]$, by interpolating
first between the endpoints and then between $u$ and the opposite
endpoint to bound $\psi(0)$.
Secant slopes to $\pm2$ bound the
derivative of $\psi$ by $o(1)$ in absolute value on $[-1,1]$
where defined.

Pick differentiability points $u\to0$.
Then
$f(u)\to8$ and $f'(u)\to0$.
In \eqref{angle} this means
$\cos\theta\to0$ after converting from arc length to the unit
interval.

The comparison triangles tend to the triangle
$\Delta$ with vertices $(-8,0),(8,0),(0,8)$. For $c=(0,3)$,
\[
 \operatorname{dist}(c,\partial\Delta)=\min(3,5/\sqrt2)>1 .
\]
Hence $c+\overline B(0,1)$ lies inside all sufficiently late
triangles.

For each index
of position $x$ in the disk take the barycentric coordinates
of $X=c+x$ in the current triangle.
Let $P_i$ be the current vertices, $P_i^0$ their limits,
$p_i$ the corresponding indices and $y$ an index of position $x$.
The three pairs $(y,p_i)$ are permitted. Thus
\[
 \begin{aligned}
 d(y,p_i)^2-|X-P_i|^2
 &\le |X-P_i^0|^2-|X-P_i|^2\\
 &\le |P_i-P_i^0|\big(2|X|+|P_i|+|P_i^0|\big).
 \end{aligned}
\]
Since $|X|\le4$, the maximum of the last bound with $|X|$
replaced by $4$ is $\epsilon^2=o(1)$, independently of the
number of indices. The same bound holds after barycentric
averaging. Proposition~\ref{res:nettangent} and
\eqref{eq:flattransport} therefore give one homogeneous
Euclidean functional with error at most $\epsilon n(U)$
simultaneously on all the tests.
A sequence violating the first input for fixed $h>0$ and
$\gamma\downarrow0$ is therefore impossible.

\paragraph{Why the coefficient is four.}
For the second input work at the four unit positions $\pm e_i$,
with cardinality $q$. In this paragraph $D_q$ denotes the two
opposite equalities at these positions. Write $Z$ for the
entrywise integer in the approximation. Put
\[
 L_0=2B,\quad L_1=D_q-2B-2Z,\quad L_2=2Z,\qquad
b=q^{\lceil\max(K_0,0)\rceil+7},\quad e=q^{-1}.
\]
Then $D_q=L_0+L_1+L_2$, $L_2$ is even integral,
$\sum|L_1|\le2q^4q^{-6}\le e$ and
$\max(\sum|L_0|,\sum|L_2|)\le b$ for $q\ge2$.
At an entry with $D_q=1$ the distance from $1/2$
to $\Z$ rules out $B=0$.
Choose $\rho=2(\lceil\max(K_0,0)\rceil+7)+1$ and $r=\rho+2$.
For $q\ge2\cdot3^r$ we have $3^r e^\rho b^2\le1/2$.

Fix $\xi>0$. For all sufficiently large $m$ there exists
$j=j(m,\xi)\in\Z_{\ge0}$, independent of $q,B$ and the functional,
such that \eqref{eq:gridfour} holds under the preceding bounds and
$\log2\le\xi\log q$. On the grid
$[-2,2]^2\cap m^{-1}\Z^2$ use the following tensors.
\begin{itemize}
\item Let $U$ be the direct sum of all translates of an integral
multiple of $L_0$ clearing its denominators, with centers in the
grid in $[-1,1)^2$. The multiple is nonzero, since the diagonal
entry condition rules out $B=0$.
\item Let $V$ be the direct sum over ordered distinct pairs $x,y$
of grid points, omitting opposite corners, of equality on that
pair with cardinality $\lceil q^{1/|x-y|}\rceil$.
\item Let $W$ be the product of equalities of size $q^r$ joining
$(-1,t)$ to $(1,t)$ and $(t,-1)$ to $(t,1)$ at the $2m$ grid
values $-1\le t<1$, and of two equalities of size $q^{rj}$ on
the diagonals of the outer square.
\end{itemize}
With independent symbols on the different factors,
\begin{equation}\label{eq:gridfour}
 W\preceq U^{\otimes(2m+1)} V^{\otimes\beta},\qquad
 \beta=\left\lceil 8m(r-1)+10\xi mr+8\sqrt2\,rj+1\right\rceil .
\end{equation}
In this application the first family of grid tests is bounded by
the value on $U$ by restricting to the corresponding summand.
For the second family, normalizing any comparison functional
by its value on $V$ divided by $\log q$ bounds its induced
distances by the grid distances on permitted pairs, since
$|x-y|\log\lceil q^{1/|x-y|}\rceil\ge\log q$.

If the normalizing value is zero, all permitted distances
vanish, hence all distances vanish by connectedness.
Section~\ref{sec:squarecompare} proves \eqref{eq:gridfour}.

To extract the lower bound, a common translation does not change
a Euclidean tensor value. In a segment extension the Euclidean
division points already present agree with the new ones up to
distance zero by Lemma~\ref{res:snetdivide}. Thus
\eqref{tensorconvex} gives convexity of $a\mapsto F(T,y+a)$
on the whole plane. By \eqref{moveF} this function is bounded
above by $\sum_v|y_v-y_{v_0}|\log|A_v|$ for any fixed vertex
$v_0$, so its restriction to every line is constant.
Thus every summand of $U$ has value $F(B)$, and those
of $V$ have value at most $\log q+4\sqrt2\log2$.

For $N$ summands on grid positions $y_v$ pad each summand
with zeros to the direct sum format. The inclusions and
coordinate projections preserve each summand's value. By
\eqref{moveF}, $g_F(y)\le\sum_v |y_v|$ on moving the binary
equality tensor to the origin. Thus \eqref{addF} increases
the maximum value by at most
\[
 (\log N+\log 2)\sum_v|y_v|=O_m(1),
\]
since both families contain boundedly many summands for fixed $m$.
Equation \eqref{eq:gridfour} gives
\[
 (8m+8\sqrt2\,j)r\log q
 \le (2m+1)(F(B)+O_m(1))+\beta(\log q+O_m(1)).
\]
Since $\beta\le8m(r-1)+10\xi mr+8\sqrt2\,rj+2$, subtraction gives
\[
 (2m+1)F(B)\ge(8m-10\xi mr-2)\log q-O_{m,\xi,r}(1).
\]
Here we fixed $m,\xi,r$ before varying $q$. Consequently
\[
 \liminf_{q\to\infty}\frac{F(B)}{\log q}
 \ge\frac{8m-10\xi mr-2}{2m+1}.
\]
The lower limit is uniform over allowed $B,F$. Send $m$ to
infinity at fixed $\xi$, then $\xi$ to zero. Scaling the
positions by eight and translating proves the second input.

\subsection{The comparison on the square}\label{sec:squarecompare}\label{part:108}
We prove the grid comparison \eqref{eq:gridfour} of
Section~\ref{part:107}. We first use only the algebraic axioms
for tensor functionals. Monotonicity for $\preceq$ is unnecessary
for the intermediate estimates.

For the metric calculations of
Sections~\ref{sec:six}--\ref{sec:catproof}, use the algebraic
extension proved in Section~\ref{sec:extension}. In that proof
the decompositions $(\iota B)U=\sum_j S_j$ are exact over $\Q$.
Grouping the terms of a power by multiplicity bounds the
normalization at $1$, and concatenating decompositions after
passing to a common multiplier proves subadditivity.
Thus \eqref{tensorCAT} and \eqref{tensorconvex} are available
for algebraic functionals without invoking \eqref{eq:extendgroup}
or any approximation estimate.

\paragraph{A square with almost maximal diagonals.}
We first control the distances to the fixed grid points.
\begin{lemma}[Stability of the square]
Normalize\label{res:modsquare} a functional $f$ on the grid by requiring that distances
on the permitted pairs be at most their Euclidean lengths. Write
$\ell$ for the sum on the two excluded pairs. Then $\ell\le8\sqrt2$
by paths through the center.

For every $m$ and $\zeta>0$ there exists $\gamma=\gamma(m,\zeta)>0$
such that, whenever $\ell\ge8\sqrt2-\gamma$, there is a map
$\Phi$ from the square into the space with segments satisfying
\begin{equation}\label{eq:squareapprox}
 d(\Phi x,\Phi y)\le |x_1-y_1|+|x_2-y_2|,\qquad
 \big|d(\Phi x,\iota p)-|x-p|\big|\le\zeta
\end{equation}
for every grid point $p$, whose index is denoted by $\iota p$.
\end{lemma}
\begin{proof}
Use horizontal interpolation on the two opposite edges followed
by vertical interpolation. Convexity of distance proves the first
bound.

It suffices to prove rigidity at $\ell=8\sqrt2$. Otherwise, for
fixed $m,\zeta$ and a fixed grid point $p$ after passage to a
subsequence, we could choose
\[
 \ell_n\to8\sqrt2,\qquad x_n\to x,\qquad
 \big|d_n(\Phi_n x_n,\iota_n p)-|x_n-p|\big|>\zeta .
\]
The first bound gives $d_n(\Phi_n x_n,\Phi_n x)\to0$.
Take sequences at bounded distance from the grid center and
identify two sequences when the limit of their distances along
a fixed free ultrafilter is zero. All grid points and all
interpolants lie at bounded distance from the center. Convexity
of distance makes coordinatewise interpolation well defined on
the quotient. Taking limits preserves \eqref{tensorCAT}, the
corner bounds and the error of at least $\zeta$ at $(x,p)$.

Rescale the square to side one and name its corners $A,B,C,D$
in cyclic order. At equality the diagonals have length $\sqrt2$,
and the four sides have length one by the quadrilateral inequality
\[
 d(A,C)^2+d(B,D)^2\le
 d(A,B)^2+d(B,C)^2+d(C,D)^2+d(D,A)^2
\]
obtained from \eqref{tensorCAT} at the midpoint $O$ of $AC$.
Indeed
\[
 \begin{aligned}
 2=d(B,D)^2&\le 2d(B,O)^2+2d(D,O)^2\\
 &\le d(A,B)^2+d(B,C)^2+d(C,D)^2+d(D,A)^2-2\le2 .
 \end{aligned}
\]
Thus $d(B,O)=d(D,O)=1/\sqrt2$ and $O$ is also the midpoint of $BD$.

Hence
$d([A,C]_t,B)^2=(1-t)^2+t^2$ since the difference from the
right side is convex, nonpositive and zero at $1/2$.
For $U=[A,B]_s$ the triangle inequality through $B$ gives
\[
 d([A,C]_t,U)\ge \sqrt{(1-t)^2+t^2}-(1-s)\ge s-t
                 \qquad(0<t<s).
\]
Applying \eqref{tensorCAT}
on $AC$ therefore gives
\[
 (s-t)^2\le (1-t)s^2+t\,d(C,U)^2-2t(1-t).
\]
Rearranging gives $d(C,U)^2\ge1+(1-s)^2-t$. Let $t\downarrow0$.
Conversely \eqref{tensorCAT} on $AB$ gives
\[
 d(C,U)^2\le2(1-s)+s-s(1-s)=1+(1-s)^2.
\]
For $s=0$ use $d(C,A)^2=2$.
By symmetry all distances from an edge to the opposite corners
are Euclidean.
For $U'=[D,C]_s$ the quadrilateral inequality
on $A,U,U',D$ gives
$2(1+s^2)\le 2s^2+d(U,U')^2+1$.

Thus $d(U,U')=1$ by convexity.
The same holds between the vertical edges.
Interpolation
on each vertical therefore has unit speed.
At any fixed
height the interpolated horizontal is $1$-Lipschitz and
its two endpoints have distance one.

Equality in the
triangle inequality then gives unit speed on that entire
horizontal as well.

Applying \eqref{tensorCAT} successively in the two coordinates
gives $d(\Phi x,\iota p)\le |x-p|$ from the four corner bounds.
In particular $\Phi p=\iota p$ up to distance zero.
The same
argument first for distances to corners and then for arbitrary
positions gives $d(\Phi x,\Phi y)\le |x-y|$.

For interior $y$ and fixed $x_1$ the function
\[
 D(t)=d(\Phi(x_1,t),\Phi y)^2-|(x_1,t)-y|^2
\]
is convex by \eqref{tensorCAT} and unit speed.
Since $D\le0$ and $D(y_2)=0$, we have $D\equiv0$.
Continuity gives \eqref{eq:squareapprox} on the boundary.
\end{proof}

\paragraph{A sum of defects.}
Use Lemma~\ref{res:modsquare} with $\zeta=m^{-2}$.
Set $g=2mh$ with an integer $h\ge1$. Subdivide $[-1,1]^2$ into
$g^2$ squares of side $2/g$ and put $t=1/g$. Write $z_s$ for
the $\Phi$-image of a center and $p_{sl}$ for the image of its
side midpoint in direction $l\in\{\pm e_1,\pm e_2\}$. The coarse
square of side $1/m$ containing this center has lower left
corner $a_s$. Put $c_{sl}=\iota(a_s+l)$.
For $m\ge 3$,
\[
 d(z_s,p_{sl})\le t,\quad |d(z_s,c_{sl})-1|\le 3/m,\qquad
 \delta_{sl}:=t-d(z_s,c_{sl})+d(p_{sl},c_{sl})\ge0 .
\]
For fixed direction, on each fine line in each coarse square
these are alternate increments of the nondecreasing function
$u+d(\Phi(x+ul),c_{sl})$ along the line.
Thus their sum there
is bounded by its increment over the full coarse interval.

The Euclidean longitudinal distance to $a_s+l$ is at least
$1-1/m$, and the transverse displacement is at most $1/m$.
Replacing Euclidean distance by the longitudinal distance requires
at most $m^{-2}$ at either end, by rationalizing the square root.
The longitudinal terms cancel the increment of $u$.
Consequently
\[
 \sum_{s,l}\delta_{sl}\le 4(2m)^2 h(2m^{-2}+2\zeta)=O(g/m).
\]
Writing $d_0=d(z_s,c_{sl})$, the triangle inequality gives
$0\le\delta_{sl}\le2t$. Thus \eqref{tensorCAT} gives
\[
 \begin{aligned}
 d([z_s,c_{sl}]_t,p_{sl})^2
 &\le(1-t)t^2+t(d_0-t+\delta_{sl})^2-t(1-t)d_0^2\\
 &=t^2(d_0-1)^2+2td_0\delta_{sl}
       +t\delta_{sl}(\delta_{sl}-2t)\\
 &\le 9t^2/m^2+4t\delta_{sl}.
 \end{aligned}
\]
By Cauchy--Schwarz the sum of the distances is $O(g/\sqrt m)$.
The $4g$ boundary indices are within $O(1/m)$ of the prescribed
coarse boundary indices by \eqref{eq:squareapprox}, grouping
$h$ lines as before.

Both bounds are uniform in $h$.
Indeed the sum of the squares in the preceding estimate is
$O(g^2t^2/m^2+t g/m)=O(1/m)$, and the number of
distances summed is $4g^2$.

\paragraph{Size for one array of counts.}
Use $K\ge1$ copies of the decomposition $D_q=L_0+L_1+L_2$
at each site $s$. For $\tau_{si}\in\Z_{\ge0}$ with
$\sum_{i=0}^2\tau_{si}=K$ the local tensor is
\[
 P_{\tau_s}=\sum_{\substack{\omega:[K]\to\{0,1,2\}\\
                   |\omega^{-1}(i)|=\tau_{si}\ (0\le i\le2)}}
                    \bigotimes_{a=1}^K L_{\omega(a)} .
\]
In $\bigotimes_s P_{\tau_s}$ identify the two $[q]^K$ symbols
on each internal side and sum over their common value.
Group the remaining symbols at the coarse boundary indices
as described below and denote the result by $R_\tau$.

Choose integers $0\le\mu_s\le\tau_{s0}$
and put $M_0=\sum_s\mu_s$.
At one site specify the set $J$ of the first $\mu_s$ positions
with symbol zero in $\omega$. For a fixed $J$, the remaining
words have multiplicities $(\tau_{s0}-\mu_s,\tau_{s1},\tau_{s2})$
and may have zeros only after $\max J$ (no restriction if
$J=\varnothing$). Conversely each such word has a unique
extension by zeros on $J$. After permuting the factors the
partial sum is therefore $L_0^{\otimes\mu_s}$ times a tensor
on the remaining coordinates, possibly zero.

At indices
$p_{sl}$ the latter requires at most $4t(K-\mu_s)\log q$ by
moving them to $z_s$.
The former require at most
\[
 \mu_s\left(t f(U)+\log q\sum_l d([z_s,c_{sl}]_t,p_{sl})\right)
\]
by simultaneous convexity, movement and restriction to the
translate with center $a_s$.
The sum over specifications adds at most
$4t\log\binom K{\mu_s}$. Indeed put $N=\binom K{\mu_s}$.
In the $b$th tensor power of this sum, the terms with any
fixed multiplicities are local permutations of a single
product. To sum them, tensor that product with $\Delta_{N^b}$.
At each of the four vertices use the common symbol to select
the same permutation of the $b$ factors, sending unused
symbols to zero, then sum out the symbol. Moving this diagonal
to $z_s$ bounds its value by $4tb\log N$.
There are at most $(b+1)^N$ multiplicity vectors, so
\eqref{addF} contributes only $O_N(t\log(b+1))$ more.
Divide by $b$ and let $b\to\infty$.

Each internal side has the same midpoint in the two adjacent
squares. We may therefore contract its two symbols by a
separate linear map at their common index. For the boundary
group the $h$ lines in each coarse interval at the endpoint
of smaller transverse coordinate. At each end of a line the
move is of length at most $1/m+\zeta$ by \eqref{eq:squareapprox}.
The total contribution of the two kinds of movement is at most
\[
 K\log q\left(\sum_{s,l}d([z_s,c_{sl}]_t,p_{sl})
                        +4g(1/m+\zeta)\right)
 \le \xi Kg\log q
\]
for $m$ sufficiently large in terms of $\xi$.
The binomial sizes are at most
$4Kg\log 2\le4\xi Kg\log q$. Hence in the case of nearly
maximal diagonals,
\[
 f(R_\tau)\le \frac{M_0}{g}f(U)
       +\left(\frac{4(Kg^2-M_0)}g+5\xi Kg\right)\log q .
\]

Choose $j=\lceil32m/\gamma\rceil$. If $\ell<8\sqrt2-\gamma$,
moving all boundary symbols to the origin gives the crude bound
$16Kg\log q\le hKj(8\sqrt2-\ell)\log q$. Thus on adjoining the
two diagonal equalities with index sets of size $q^{hKj}$ to
$R_\tau$, obtaining $R_\tau^+$, in both cases
\begin{equation}\label{eq:countcost}
 f(R_\tau^+)\le\frac{M_0}g f(U)+
 \left(\frac{4(Kg^2-M_0)}g+5\xi Kg+8\sqrt2\,hKj\right) f(V).
\end{equation}
Here we have removed the normalization. Divide $f$ first by
$f(V)/\log q$ as explained above, then multiply back. If
$f(V)=0$ all values vanish.

\paragraph{From exact images to approximation.}
For clarity, the following form of separation applies to
\eqref{eq:countcost}.
If $f(R)\le a f(U)+b f(V)$ for every
algebraic tensor functional and $a,b\ge0$, then for each
$\lambda>0$ some positive power $R^{\otimes d}$ is a sum of at
most $\exp(\lambda d)$ separate rational images of
$(U^{\otimes\lceil a\rceil}V^{\otimes\lceil b\rceil})^{\otimes d}$.

Write $T=U^{\otimes\lceil a\rceil}V^{\otimes\lceil b\rceil}$.
Here $U,V$ are nonzero. The assertion is immediate for $R=0$.
Otherwise let $\nu_B(S)$ be the least number of separate rational
images of $B\ne0$ summing exactly to $S$. If the assertion fails,
put
\[
 p_m(Z)=e^{-\lambda m}\nu_{T^{\otimes m}}(R^{\otimes m}Z).
\]
Then $p_m(1)\ge1$ and $e^\lambda p_{m+1}(TZ)\le p_m(RZ)$
by tensoring each image with $T$. As in Lemma~\ref{res:netvalue},
the functions $\sum_{m=0}^n p_m/\sum_{m=0}^n p_m(1)$ are
subadditive, monotone under separate linear maps and bounded
at each tensor by its number of entries. Write $\phi_n$ for this
normalized sum and $D_n=\sum_{m=0}^n p_m(1)\ge n+1$. Then
\[
 e^\lambda\phi_n(TZ)
 \le \phi_n(RZ)+e^\lambda p_0(TZ)/D_n .
\]
Hence every cluster point $\phi$ satisfies $\phi(1)=1$ and
$e^\lambda\phi(TZ)\le\phi(RZ)$ for every $Z$.
These conditions define a compact convex family preserved by
$\phi\mapsto\phi(A\,\cdot)/\phi(A)$ for $A\ne0$.
The selection argument of Proposition~\ref{res:netseparation},
omitting the comparison constraints, now gives an algebraic
functional $f$ with
\[
 f(R)\ge f(T)+\lambda
 =\lceil a\rceil f(U)+\lceil b\rceil f(V)+\lambda
 > a f(U)+b f(V),
\]
a contradiction.
For finitely many types $i$ with tensors $R_i$, bounds
$(a_i,b_i)$ and chosen powers $d_i$, group a word of length
$b_0$ by its multiplicities $m_i=d_i l_i+r_i$,
$0\le r_i<d_i$. Expand the remainders in coordinate
indicators, each a separate image of the corresponding
nonzero target. The resulting number of images is at most
\[
 C\prod_i e^{\lambda d_i l_i}\le C e^{\lambda b_0},
\]
where $C$ depends only on the finite list and powers.
The exponents required on $U,V$ are respectively
$\sum_i m_i\lceil a_i\rceil$ and $\sum_i m_i\lceil b_i\rceil$.
Extra target copies can
be fixed at nonzero entries.
The rational maps have denominators
and numerator sizes at most exponential in the word length
and total powers, since the finitely many fixed maps are tensored
and permuted.

More explicitly, choose a single common
denominator and a common bound for the absolute numerators
for the finite list, including all remainder maps.
A
product of $b$ maps then has the $b$th powers as denominator
and bound.

Each entry of the tensor product is a single
product, and local permutations preserve both bounds.

Fix $\eta>0$ and precision $C'\ge1$. Choose $h=\lceil2C'\rceil$,
then a sufficiently large fixed $k$, and set
\[
 K=kr,\qquad b_0=\lfloor n/(hk)\rfloor+1,\qquad M=b_0 k g^2.
\]
Use $b_0$ grids including the added diagonal factors.
With $D_q$ at each site the internal equalities propagate
every boundary symbol to the opposite end of its line, with
exactly one internal assignment for matching ends. Each coarse
pair thus carries $hK=hrk$ symbols per grid, and each outer
diagonal carries $hKj$. The product is $W^{\otimes b_0hk}$,
with independent coordinates even at a shared boundary point.
Fix the excess copies at an entry of value one to obtain $W^{\otimes n}$.
For any $\theta\in\R$ put $\theta_M=2^{-M}\lfloor 2^M\{\theta\}\rfloor$,
where $\{\theta\}$ is its fractional part. Since $W$ has entries
zero or one, the error modulo one on replacing $\theta$ by
$\theta_M$ is at most $2^{-M}$.

Sum out the terms with at least
$M$ occurrences of $L_2$ before discarding those with at least
$\rho M$ occurrences of $L_1$.
Indeed for a fixed set of $L_2$
positions the other entries sum to the integral arrays
$D_q-L_2$ site by site, giving divisibility by $2^M$ in the
first discard.

In the second discard there are $rM$ sites
counted with multiplicity and at most $(r-\rho)M=2M$
factors other than $L_1$.
The absolute value of each contracted
entry is bounded by the product of the entrywise $\ell^1$
norms before the internal summations.
The error modulo one is at most
\[
 2^{-M}+3^{rM}e^{\rho M}b^{2M}\le 2^{1-M}.
\]
Here $e=q^{-1}$, and the added equalities have entries zero
or one.

For each retained array of counts the number of $L_0$ factors
is at least $rM-(M-1)-(\rho M-1)\ge M$. In a fixed order
over all sites and grids take $\mu_s$ to be the smaller of
$\tau_{s0}$ and the number still needed to reach $M$.
This choice adds no multiplicity. At fixed $h,k$ the pairs
of site counts and chosen $\mu_s$ on one grid form a finite
list of types, independently of $n$. The two coefficients in
\eqref{eq:countcost}, summed over the grids, are then
\[
 2m h k b_0,\qquad
 (8m(r-1)+10\xi mr+8\sqrt2\,rj)h k b_0 .
\]
Let $a$ denote either $2m$ or $8m(r-1)+10\xi mr+8\sqrt2\,rj$.
Rounding the coefficient on each grid gives total exponent
at most
\[
 a h k b_0+b_0\le an+ahk+n/(hk)+1\le(a+1)n
\]
for sufficiently large $n$, since $hk\ge2$ is fixed.
Thus both powers in \eqref{eq:gridfour} suffice.

There are at most $(K+1)^{3g^2 b_0}$ count arrays.
At fixed
$h$ choose $k$ so that
$(3g^2\log(K+1)+1)/(hk)<\eta/2$.
The exact images just
constructed with $\lambda=1$ therefore number at most
$\exp(3\eta n/4)$ for large $n$.

Write $T=U^{\otimes(2m+1)}V^{\otimes\beta}$ and let $d$ be
the number of grid points. Clear a common denominator in each
local matrix, absorbing its reciprocal into the scalar. By the
exponential bounds above, every resulting matrix is a sum of
$O(n)$ sign matrices multiplied by powers of two. Indeed use
one matrix per binary place with the sign of each entry.
Distributing over the $d$ vertices gives at most
$J=\lceil C_1 n^d e^{3\eta n/4}\rceil$ terms for a fixed $C_1>0$.

Every sign image of $T^{\otimes n}$ is integral and has entries
of absolute value at most $\|T\|_1^n$, where $\|T\|_1=\sum_x|T(x)|$.
Reduce each coefficient modulo one and retain $D$ binary places,
where
\[
 D=\left\lceil\frac{C'n+\log(2J)+n\log\|T\|_1}{\log2}\right\rceil.
\]
The error is at most $J2^{-D}\|T\|_1^n\le e^{-C'n}/2$ and
$JD\le e^{\eta n}$ for large $n$, uniformly in $\theta$.
Since $M\ge4m^2hn$ and $h\ge2C'$, also $2^{1-M}\le e^{-C'n}/2$.
This proves \eqref{eq:gridfour}.

\subsection{Completion of the simultaneous congruence estimate}\label{part:109}
We use the planar estimates of Sections~\ref{part:107}
and~\ref{sec:squarecompare} to construct a tensor $b$ for which
$X^{\otimes\rho}b$ dominates the four-point tensor $D_w$.
The bounds in \eqref{eq:lioucert} are uniform in the support
size parameter $N$.

\paragraph{Auxiliary tensor.}
\begin{lemma}[Uniform auxiliary tensor]
Fix\label{res:smodaux} $F,\mathcal L,\delta$ as in Section~\ref{part:106} and $\sigma>0$.
There exist a finite set of positions $\Lambda$ containing a
$\sigma$-net of the unit disk, an integer $\rho\ge1$ and $B_0\ge1$
with the following property. Given $T,N,v_0$ satisfying the support
and test conditions there, first restrict $T$ to the support
box $\prod_v A_v$. Move each position by at most $\sigma$
to the chosen net and group the indices to form $X$.
For a suitable such choice there exist an integer $w\ge2$ and
a nonzero integral tensor $b$ on $\Lambda$ satisfying
\begin{align}
 D_w&\preceq X^{\otimes\rho}b,\qquad
 F(b)\le32\log w-\rho(v_0-\sigma N),\label{eq:lioucert}\\
 \max\{n(X^{\otimes\rho}),n(b),\log\|b\|_\infty,\log w\}
 &\le B_0 N .\nonumber
\end{align}
\end{lemma}
\begin{proof}
Remove zero tests and include a nonzero scalar test of value zero.
Take $0<h\le\sigma/4$ with $4h\,n(l)\le\delta$ for all tests.
Choose a finite $h$-net contained in the unit disk, fix a
nearest point map to it, and adjoin the four points and $o$
to obtain $\Lambda$.
Write $L_i$ for the moved and grouped tests with denominators
cleared.

Nonzero rational scaling leaves values unchanged.
For a nonzero pseudometric normalize $f$ by the maximum of
$d_f(u,v)/|u-v|$ over distinct nonopposite pairs.
This maximum
is positive by paths through $o$.
Then
$\ell_f=\sum_i d_f(a_i^+,a_i^-)\le32$ by the same paths.
The resulting alternatives are
\[
 \ell_f\le32-\gamma,\qquad
 f(L_i)\ge F(L_i)+\delta/4\text{ for some }i,\qquad
 f(X)\ge v_0-2hN .
\]
Indeed take $\gamma$ from the first planar comparison with
error $h$. If the first two alternatives fail, the extension
$G$ there satisfies, by \eqref{moveF},
\[
 \begin{aligned}
 G(l_i)&\le G(L_i)+h\,n(l_i)\le f(L_i)+2h\,n(l_i)\\
       &\le F(l_i)+\delta/4+3h\,n(l_i)\le F(l_i)+\delta .
 \end{aligned}
\]
Here the alphabets of the moved tests have unchanged product
size. The extension estimate applies to them and to $X$, since
all nonsingleton indices lie in the unit disk. Consequently
\[
 v_0\le G(T,y)\le G(X)+hN\le f(X)+2hN .
\]
Taking $G=F$ in the test hypothesis also gives
$v_0\le F(T,y)\le N$.

Put $u=\max(0,v_0-2hN)\le N$ and take
\[
 a=\lceil 4\rho N/\delta\rceil,\qquad
 \Gamma=32\log w-\rho u,\qquad
 L_i^*=\Gamma-aF(L_i).
\]

For any positive integer $\rho$ choose
\[
 A=1+\gamma^{-1}+(1+4/\delta)\max_i F(L_i),\qquad
 w=\lceil\exp(A\rho N)\rceil .
\]
Then $w\ge2$, $\gamma\log w\ge\rho N$ and $L_i^*\ge0$,
since $a\le(1+4/\delta)\rho N$ and $u\le N$.
Moreover $\log w\le A\rho N+\log2$.
For each $i$ and each distinct nonopposite pair $e$ of length
$\ell_e$ take the product of $L_i^{\otimes a}$ with equality on
the pair $e$ on $\lceil\exp(L_i^*/\ell_e)\rceil$ symbols.

Let $b$ be the direct sum of these products, with singleton
alphabets at unused positions in each product. This is a
nonzero integral tensor. Each block is recovered by projection,
and extending its entries by zero to the larger alphabets
preserves its value by the reverse projection. For the block
$b_{i,e}$ the equality tensor formula gives
\[
 F(b_{i,e})=aF(L_i)+\ell_e\log\lceil\exp(L_i^*/\ell_e)\rceil
 \le\Gamma+\ell_e\log2 .
\]
The direct sum is the ordinary sum of the extended blocks.
Thus, for $R$ blocks, \eqref{addF} gives $F(b)\le\Gamma+C_0$ with
\[
 C_0=\big(\max_e\ell_e+g_F(\Lambda)\lceil\log_2 R\rceil\big)\log2 ,
\]
independent of $\rho,N$.
To see the uniformity of the size bound, let $R$ be the fixed
number of blocks, $d_*$ the shortest permitted edge length and
$C_*=\max_i(n(L_i)+\log\|L_i\|_\infty)$. Then
\[
 \begin{aligned}
 n(X^{\otimes\rho})&\le\rho N,\qquad
 \log\|b\|_\infty\le aC_*,\\
 n(b)&\le |\Lambda|\big(\log R+a C_*+\Gamma/d_*+\log2\big).
 \end{aligned}
\]
Indeed each vertex alphabet is a disjoint union of the block
alphabets. Since $a,\log w=O(\rho N)$ and $N\ge1$, one
constant $B_0$ suffices once $\rho$ is fixed.

We can therefore fix $\rho$ before $T,N,v_0$ so that
$C_0\le\rho\sigma/2$. Since $N\ge1$ and $2h\le\sigma/2$,
\[
 F(b)\le32\log w-\rho v_0+2\rho hN+C_0
 \le32\log w-\rho(v_0-\sigma N).
\]

For any normalized $f$, use the block at an edge attaining its
maximum ratio. Restriction to this block gives
$f(b)\ge\Gamma+a(f(L_i)-F(L_i))$ for every $i$, in particular
$f(b)\ge\Gamma$ by the scalar test. In the three cases above
we have, respectively,
\begin{align*}
 \ell_f\log w&\le32\log w-\rho N\le\Gamma,\\
 f(b)&\ge\Gamma+a\delta/4\ge32\log w,\\
 \rho f(X)+f(b)&\ge \rho u+\Gamma=32\log w .
\end{align*}
By multiplicativity, $f(D_w)=\ell_f\log w$, extending by
singleton indices to $\Lambda$. Hence
\[
 f(D_w)\le \rho f(X)+f(b)=f(X^{\otimes\rho}b).
\]
Scaling back preserves the inequality. When $d_f=0$,
\eqref{moveF} gives zero on every tensor by moving all
positions to $o$. Thus the inequality holds for every comparison
functional on $\Lambda$. The contrapositive of
Proposition~\ref{res:netseparation} for the two nonzero integral
tensors gives \eqref{eq:lioucert}.
\end{proof}

\subsection{Substitution of simultaneous approximations}\label{part:110}
We combine the representatives $Y_p$ by the Chinese remainder
theorem and apply Lemma~\ref{res:smodaux} of Section~\ref{part:109}.
With $\sigma=\kappa/4$, the two approximation errors together
contribute at most $2\sigma N=\kappa N/2$.

Take $\sigma=\kappa/4$ and $C=10B_0+1$. Restrict to the support
box before applying the preceding argument. Put
$M=\prod_{p\in\mathcal P}p^{b_p}$, and for a scalar $\theta$
take $k$ the nearest integer to $M\theta$. The Chinese remainder
theorem gives
\[
 k/M\equiv\sum_p c_p/p^{b_p}\pmod1,\qquad 0\le c_p<p^{b_p}.
\]
Indeed for $b_p>0$ take $c_p$ to be the least nonnegative
residue of $k(M/p^{b_p})^{-1}$ modulo $p^{b_p}$. Then
$\sum_p c_p M/p^{b_p}\equiv k\pmod M$, omitting the terms of
modulus one. For $A_\theta=\sum_p c_pY_p/p^{b_p}$,
\[
 A_\theta-\frac{k}{M}T^{\otimes m}
 =\sum_p c_p\frac{Y_p-T^{\otimes m}}{p^{b_p}}
 +\left(\sum_p\frac{c_p}{p^{b_p}}-\frac{k}{M}\right)T^{\otimes m}
\]
is integral. Since $|M\theta-k|\le1/2$, we have
\begin{align*}
 \operatorname{dist}\big(\theta T^{\otimes m}(x)-A_\theta(x),\Z\big)
 &\le \|T^{\otimes m}\|_\infty/(2M)\le e^{-CNm},\\
 \|A_\theta\|_\infty&\le|\mathcal P|e^{Hm},\qquad
 F(A_\theta,y)\le m\max(s,0)+O(1).
\end{align*}
The hypotheses with $C>0$ preclude an empty prime set for
$m>0$. Each nonzero scalar multiple has the same value as the
original tensor by applying the scalar and its inverse at one
vertex. Thus \eqref{addF} gives the last bound with remainder
$g_F(y)\lceil\log_2|\mathcal P|\rceil\log2$, uniformly in $\theta$
and $m$. For an empty vertex set the indexing is constant and
the bound is immediate.

Move and group as before. By \eqref{moveF} the extra term is at most
$\sigma Nm$. Write $m+r=\rho l$, $0\le r<\rho$, and tensor with
the $r$ remaining integral copies of $X$. Integer errors stay
integral. Along unbounded $l$ this gives approximants to arbitrary
scalar multiples of $(X^{\otimes\rho})^{\otimes l}$ with
\[
 \text{error}\le e^{-10 B_0Nl},\qquad
 \text{size}\le e^{H'l},\qquad
 F\text{-value}\le\rho l(\max(s,0)+\sigma N)+O(1)
\]
for some fixed $H'$, uniformly in the scalar. Indeed the error
after tensoring is at most
\[
 \|X\|_\infty^{\rho-1}e^{-CNm}
 \le \|X\|_\infty^{\rho-1}e^{CN(\rho-1)}e^{-CN\rho l}
 \le e^{-10B_0Nl}
\]
for sufficiently large $l$, since $C\rho\ge10B_0+1$.
For the size bound use
\[
 |\mathcal P|e^{Hm}\|X\|_\infty^r
 \le\exp\big(\rho l\max(H,0)+\log|\mathcal P|
                  +(\rho-1)\log\|X\|_\infty\big).
\]
This fixes $H'$ before any choice of precision or number of
summands in the comparison. The extra functional value is at
most $(\rho-1)F(X)$.

Use \eqref{eq:lioucert} at power $l$, scalar $1/2$, precision
exponent $7B_0N+1$ and term count $\le e^{\eta l}$ with
$0<\eta<1/2$.
For each dyadic coefficient $2^{-h_j}$ take the preceding
approximant $U_j$ with $\theta=2^{-h_j}$ at the same $m$.
This is possible since the representatives work for every
scalar at each admissible $m$. If $A^{(j)}$ are the sign
contractions, put
\[
 B=\sum_{j=1}^J A^{(j)}(U_j\otimes b^{\otimes l}).
\]
Here products group the indices at each position. Since
$b$ and all the contraction matrices are integral, the
integer parts of the approximation errors remain integral.
Identifying words of length $l$ with $w^l$ symbols, the resulting
tensor $B$ approximates $D_{w^l}/2$ modulo one with error at most
\[
 e^{-(7B_0N+1)l}+e^{(\eta+3B_0N-10B_0N)l}\le(w^l)^{-6}
\]
for large $l$. Indeed each sign contraction has at most
$\exp(l(n(X^{\otimes\rho})+n(b)))\le e^{2B_0Nl}$
input entries, and $\|b\|_\infty^l\le e^{B_0Nl}$. Thus also
\[
 \|B\|_\infty\le e^{(H'+3B_0N+\eta)l}\le (w^l)^{K_0},\qquad
 K_0=(H'+3B_0N+1)/\log w ,
\]
independently of $l$ and $\eta$. An entry of $D_{w^l}/2$ is
$1/2$, so the error bound forces $B\ne0$. If $J$ is the number
of terms, then $1\le J\le e^{\eta l}$ and
\[
 \frac{\lceil\log_2 J\rceil\log2}{l}\le\eta+\frac{\log2}{l}.
\]
Each nonzero term has value at most the sum of the value of
the approximant and $lF(b)$ by monotonicity under contraction.
Applying the second geometric input and \eqref{addF}, then
dividing by $l$, gives
\[
 8(4-\epsilon)\log w\le
 \rho(\max(s,0)+\sigma N)+F(b)+g_F(\Lambda)\eta+o(1).
\]
Here the four positions are recovered by removing unused coordinates
of the grouped tensor.

Let $l\to\infty$, then $\epsilon,\eta\to0$.
By \eqref{eq:lioucert}, $v_0\le\max(s,0)+2\sigma N$.
If every $Y_p$ vanished for some $m>0$, then
\[
 M\mid (T^{\otimes m})_x\quad\text{for all }x,\qquad
 0<\|T^{\otimes m}\|_\infty\le M e^{-CNm}<M ,
\]
a contradiction. Thus $0\le F(Y_p,y)\le sm$ for some $p$,
and $v_0\le s+\kappa N/2$.

\section{Partition paths and Gaussian filtrations}\label{split:paths}
We pass from the congruences of Section~\ref{sec:model} to matrices whose columns are partition paths. The aim is to recover the Gaussian filtration of each column from the ranks of the resulting word tensors in \eqref{tensorlink}.

\subsection{A matrix of partition paths}\label{part:111}
Each column of a matrix $A$ carries a partition path from
Section~\ref{sec:geometry} and a real shift. We integrate the rank
of the resulting sum of images. For two columns this integral
reduces to the expectation of a maximum.

First take binary coordinates and paths with equality at every $t\le0$.
Let $s=(A,(E_i),\beta)$, where $A$ is an integral $d_0$ by $k$
matrix containing all standard columns, the $E_i$ use the same
finite set of coordinates $I$, and $\beta\in\R^k$. In the rank model put
\begin{equation}\label{matrixJ}
 J(s)=\int_\R\left[
 r\left(\sum_i A_{\cdot i}\Phi(E_i)_{t-\beta_i}\right)
 -d_0\one_{t<0}\right]\dd t .
\end{equation}
Choose $i(a)$ with $A_{\cdot i(a)}=\mathbf e_a$ and let $R(t)$
denote the rank in \eqref{matrixJ}. Then
\[
 \begin{aligned}
 0\le d_0-R(t)&\le
 \sum_{a=1}^{d_0}\bigl(1-r(\Phi(E_{i(a)})_{t-\beta_{i(a)}})\bigr)
 &&(t<0),\\
 0\le R(t)&\le\sum_i r(\Phi(E_i)_{t-\beta_i})
 &&(t\ge0).
 \end{aligned}
\]
The marginal tails are integrable. Centering and translation give
\[
 J(I_{d_0},E,\beta)=\sum_i\beta_i,\qquad
 J(A,E,\beta+c\mathbf1)=J(s)+d_0c .
\]

For $A=(1\ \ 1)$ and $\beta=(0,\vartheta)$ modularity and the
joint law from Section~\ref{sec:geometry} give
\[
 J(s)=\mathbb E\max(U,U'+\vartheta).
\]
If the two paths form a chain together, putting
$d_E^2=\int(q_E-q_{E'})^2\dd u$ yields
\begin{equation}\label{pairJ}
 J(s)=\vartheta+\mathbb E(d_E Z-\vartheta)_+,
 \qquad Z\sim N(0,1).
\end{equation}
Indeed $U-U'$ has variance $d_E^2$ and mean zero, including the
degenerate case.

\subsection{Balanced words}\label{part:112}
We represent the integral \eqref{matrixJ} of Section~\ref{part:111}
by a limit of tensor values. At each length we use only words in
which every letter occurs equally often.
Use $\mathcal A=\{0,1\}^I$, $n=2^j$ with $j\ge |I|$ and
\[
 W_j=\{\omega\in\mathcal A^n:
      |\{l:\omega_l=a\}|=n/|\mathcal A|\text{ for all }a\}.
\]
For a partition $E$ of $\mathcal A$ write
$[\omega]_E=([\omega_l]_E)_l$ and
$H_j(E)=\log|\{[\omega]_E:\omega\in W_j\}|$. If the class
probabilities are $p_B=|B|/|\mathcal A|$, then
\[
 H_j(E)=\log\frac{n!}{\prod_B(np_B)!}
       =n H(E)+O_I(\log(n+1)).
\]
Every prescribed class word admits
$\prod_B(np_B)!/\prod_{a\in\mathcal A}(n/|\mathcal A|)!$
balanced fillings, by assigning the letters within each class.
The last equality follows from Stirling's estimate \cite[(5.11.1)]{askeyroy}.
Put
\[
 \xi_j=\sqrt{2/n},\qquad
 b_{i,j}=\frac{\xi_j}{2}\int_0^\infty H_j(E_i(t))\dd t .
\]

For fixed paths,
\[
 b_{i,j}=\sqrt{n/2}\int_0^\infty H(E_i(t))\dd t
 +O_{I,E_i}\bigl(\log(n+1)/\sqrt n\bigr).
\]

Let $D\subset(0,\infty)$ be finite and contain all positive jump
times of the paths. The vertices $-,+$ and
$e\in D$ have positions $0,(0,L),(\xi_j e,0)$ respectively. Write
$\mathbf e_z$ for a coordinate vector and form
\begin{equation}\label{balT}
 T_j=\sum_{a,i}\sum_{\omega\in W_j}
 A_{ai}\,\mathbf e_{(i,\omega)}\otimes\mathbf e_{(a,\omega)}
 \otimes\bigotimes_{e\in D}\mathbf e_{(i,[\omega]_{E_i(e)})},
\end{equation}
where $a,i$ index the covectors and columns. Set
$w_-(i,\omega)=\beta_i-b_{i,j}$ and $w_v=0$ for $v\ne-$.

For weights $w$ and positions $y$ define
\[
 F_w(T,y)=
 \sup_{\substack{m\ge1,\ \tau\\T^{\otimes m}|_\tau\ne0}}
 \frac{F(T^{\otimes m}|_\tau,y)+\sum_{v,z}w_v(z)\tau_v(z)}m .
\]
The restriction keeps precisely the words with letter multiplicities
$\tau_v(z)$ at each vertex. In particular a change of all $\beta_i$
by $c$ changes the quotient by $c$. Our aim is to construct
a rank model satisfying
\begin{equation}\label{tensorlink}
 J(s)=\lim_{L\to\infty}\lim_{j\to\mathcal U}
 d_0\left(F_w(T_j,y)-L(\log d_0+\log |W_j|)\right)
\end{equation}
for $d_0>0$. The limit in $j$ is along a fixed free ultrafilter
$\mathcal U$. More precisely, for every $\epsilon>0$ and every
sufficiently large integer $L$,
\[
 \big\{j:\big|d_0(F_w(T_j,y)-L\log(d_0|W_j|))-J(s)\big|
             <\epsilon\big\}\in\mathcal U .
\]

\subsection{Recovering the Gaussian filtrations from matrix ranks}\label{part:113}
For the tensors of Section~\ref{part:112}, the first limit in
\eqref{tensorlink} gives a function $\mathcal N$ of matrices.
We describe its rank representation and the intersections
that recover the steps of Section~\ref{part:56}.
For a binary path $E$ write $aE$ for
$t\mapsto E(t/a)$ when $a>0$, and $0E=O$ for the path with a
single jump from equality to the trivial partition at zero.

For $M=(m_{ji})$ we use the columns $Me_i$ and the covectors
$e_j^*M=\sum_i m_{ji}e_i^*$, each indexed with multiplicity.
Attach to each of these a pair
$(E,h)$ of path and real shift.
Use $\mathcal N(B,A;M)$ for
the value of $M$ with covector list $B$ and column list $A$.

Sections~\ref{sec:wordcalc} and \ref{sec:wordlimit} will
construct $\mathcal N$ with the following identity at fixed $L>0$,
\begin{equation}\label{eq:matlim}
 \lim_{j\to\mathcal U}\{F_w(T_j,y)-L\log |W_j|\}
 =L\log N_s(1/L),\qquad
 N_s(a)=\mathcal N\big((O,0)_{\rm covectors},
              (aE_i,a\beta_i)_i;A\big).
\end{equation}
The column notation $(aE_i,a\beta_i)$ denotes one pair for each
$i$.
For fixed lists, suppress the indices in $\mathcal N$. The
block rules are
\[
 \mathcal N(0)=0,\qquad
 \mathcal N\begin{pmatrix}M&P\\0&M'\end{pmatrix}
 \ge\mathcal N(M\oplus M')=\mathcal N(M)+\mathcal N(M').
\]

For lists $A_i=(E_i,h_i)$ and $A'_j=(E'_j,h'_j)$ the column rule is
\[
 \big(\forall i,j,\ T_{ij}\ne0\Rightarrow E_i=E'_j,\ h_i\ge h'_j\big)
 \quad\Longrightarrow\quad
 \mathcal N(B,A';MT)\le\mathcal N(B,A;M).
\]
For covectors the shift inequality reverses.
Write $A+c,B+c$ for translation of every shift in a list. Then
\[
 \mathcal N(B,A+c;M)=e^c\mathcal N(B,A;M),\qquad
 \mathcal N(B+c,A;M)=e^{-c}\mathcal N(B,A;M).
\]

Section~\ref{sec:matrep} constructs two families $U(E,h)$ and
$K(E,h)$ in a lattice with relative rank. They increase with $h$.
For any factorization $M=pq$ they satisfy
\[
 \mathcal N(B,A;pq)=r\left(q\bigoplus_i U(A_i),
                     p^{-1}\bigoplus_j K(B_j)\right).
\]

In particular one may take $p=1$.
In the interval above $K_0=K(O,0)$ and below $U(O,0)+K_0$
the prescribed submodules are
\begin{equation}\label{eq:infstep}
 \Phi(E)_b=\bigcap_{a\ge0}\{U(aE,-ab)+K_0\}\pmod {K_0}.
\end{equation}
The condition at $a=0$ gives the upper endpoint. Relative ranks
in the interval give ranks in the quotient.

\subsection{Calculus for the word tensors}\label{sec:wordcalc}\label{part:114}
We prove the matrix inequalities of Section~\ref{part:113} by
restricting powers of word tensors to prescribed multiplicities.
These inequalities will give the rank representation in
Section~\ref{sec:matrep}.

Denote the weighted logarithmic
value $F_w$ by $\mathcal F$, including any specified additive
constant, and put $\mathcal F(0)=-\infty$. We use
\eqref{eq:perim} below, whose proof uses only the
unweighted axioms and the Euclidean distance.

\begin{enumerate}
\item At power $m$, let $U$ be a nonzero restriction by local
symbol sets such that each surviving entry has total weight
at least $h$. In $U^{\otimes r}$ every entry has weight
at least $rh$. Put $n=mr$ and decompose by the types $\nu$
at power $n$. There are at most $(n+1)^{\sum_v |I_v|}$
types, where $I_v$ is the alphabet at $v$. Each part is a
local restriction of $T^{\otimes n}|_\nu$. In the maxima below
retain only types with nonzero restriction and satisfying the
indicated weight bound. This is possible since $U^{\otimes r}$
is nonzero. By \eqref{addF}, with the positions fixed, the
loss for a sum of polynomially many parts is $O(\log(n+1))$.
Thus
\[
 r F(U,y)\le
 \max_{\nu:\,w\cdot\nu\ge rh} F(T^{\otimes n}|_\nu,y)
 +O(\log(n+1))\le n F_w(T,y)-rh+O(\log(n+1)).
\]
Divide by $r$ and let $r\to\infty$ with $m$ fixed.
Thus $F(U,y)+h\le mF_w(T,y)$. One may equivalently prescribe
just the total weight at each vertex. Such a class gives a
local restriction with constant total weight, and every type
is obtained from its weight class by local projections.
Taking zero weights and $U=T$ at $m=1$ gives $F_0(T,y)=F(T,y)$,
since the opposite bound follows by projecting each power.
A constant added to $F_w$ is counted once per copy, or
equivalently added to each weight at a fixed vertex.

Suppose now that the local maps $A_v(z)$ have rational
Laurent polynomial entries and
\[
 \left(\bigotimes_v A_v(z)\right)T=z^e S+\text{higher powers},
 \qquad S\ne0 .
\]
A sufficient hypothesis for $F_{w'}(S,y)\le F_w(T,y)$ is
\begin{equation}\label{eq:weightedinitial}
 T(a)\prod_v A_v(z)_{b_v a_v}\ne0
 \quad\Longrightarrow\quad
 \sum_v w'_v(b_v)\le\sum_v w_v(a_v).
\end{equation}
This tests the product as a Laurent polynomial, before
cancellation between input entries. It includes ordinary
linear maps with $e=0$.

Indeed fix a nonzero output type $\tau$ at power $m$.
Write $P_\tau$ for its local projection. Repeat this
restriction $r$ times and put $n=mr$. Then
\[
 \big(S^{\otimes m}|_\tau\big)^{\otimes r}
 =[z^{ne}]\,P_\tau^{\otimes r}
 \left(\bigotimes_v A_v(z)^{\otimes n}\right)T^{\otimes n}.
\]
Indeed the complete one-copy image has no terms below $e$.
This coefficient identity is taken before separating input
types, since the vanishing of lower terms can involve cancellation.

On dividing the input into types $\nu$ at power $n$,
only those with $w\cdot\nu\ge r w'\cdot\tau$ can contribute,
by summing \eqref{eq:weightedinitial} over letters.
Choose $D$ bounding the sum over vertices of the largest
absolute Laurent exponents at each vertex. At power $n$,
multiplication by $z^{nD}$ gives degree at most $2nD$.
Interpolation at $2nD+1$ distinct nonzero rational points
recovers the coefficient of $z^{n(D+e)}$ in this polynomial.
Each evaluation followed by the output projection is a local
image of $T^{\otimes n}|_\nu$. For each input type the
interpolation coefficients are rational scalars, absorbable
at one vertex. Hence we add at most
$(2nD+1)(n+1)^{\sum_v|I_v|}$ terms. Thus
\[
 r F(S^{\otimes m}|_\tau,y)
 \le \max_\nu F(T^{\otimes n}|_\nu,y)+O(\log(n+1))
 \le n F_w(T,y)-r w'\cdot\tau+O(\log(n+1)).
\]
The maximum omits zero inputs. The index sets and maps are
fixed while $r\to\infty$. Divide by $n$, pass to the limit
and then take the supremum over $m,\tau$.
\item For independent products the values add. With separate
vertices use restrictions at a common power, obtained by
repeating the two given restrictions.
For grouped vertices,
fixing the two marginal types leaves only polynomially many
joint types.
Conversely a joint type fixes both marginal
types and can be selected from their product by local
projections.

Indeed, for two prescribed restrictions at powers $m_1,m_2$,
repeat them at $n$ divisible by both. If $U$ is the resulting
product, all its joint types have the same total weight $h$.
Decomposition and local projection give
\[
 F(U)+h\le\max_\nu\{F(U|_\nu)+h\}+O(\log(n+1))
 \le n\mathcal F(T_1\otimes T_2)+O(\log(n+1)).
\]
Divide by $n$ and let it tend to infinity through these
multiples before taking the two suprema. Conversely, for each
joint type the product of the marginal restrictions bounds
its value, giving the reverse inequality.
For grouping coincident vertices of a single tensor, a joint
type fixes the old marginal types. Conversely an old type
restriction decomposes into polynomially many joint types,
each with the same total weight. Apply this argument to $r$ copies of the
old restriction before letting $r\to\infty$, so the loss
per copy tends to zero. This proves invariance under grouping.
The value is convex in the positions and weights together
by \eqref{tensorconvex} on each type.

The copying inequality of Lemma~\ref{res:modcopy} therefore
holds for $\mathcal F$ with zero weight on the appended digit.
Indeed, for an output type $\beta$ of the $n$th power let
$\alpha$ be its marginal on the old symbols. Copy the word
of $n$ digits on the restriction of input type $\alpha$, then
project locally to $\beta$. The total weight is unchanged and
the increase in $F$ is at most
\[
 n\bigl(g_{S\cup\{q\}}-g_S\bigr)\log M .
\]
Divide by $n$ and take the supremum over types. Summing out
the digit recovers the input. Thus copying to a point of a
segment with both endpoints in $S$ preserves $\mathcal F$.
\end{enumerate}

\begin{lemma}[Exponential bound for a sum]
Let\label{res:smodsum} the tensors $T_i$ have common weights and positions of half perimeter
at most $G>0$. For nonzero summands and nonzero sum we have
\begin{equation}\label{eq:exsum}
 e^{\mathcal F(\sum_i T_i)/G}\le\sum_i e^{\mathcal F(T_i)/G}
\end{equation}
\end{lemma}
\begin{proof}
Fix a nonzero type restriction $U$ at power $n$ of $\sum_i T_i$,
of weight $h$. Repeat the restriction $r$ times, put $m=nr$
and group the resulting products by their multiplicities $m_i$.
For a fixed list of multiplicities the sum of all its ordered
products is obtained from $\bigotimes_i T_i^{\otimes m_i}$ and
an unweighted equality of size $\binom m{(m_i)}$ on all vertices.
Each vertex uses the common index to apply the same permutation
and sums over that index. This preserves total weights.
Project onto the repeated restriction. Every surviving entry
has weight $rh$, so by the preceding rules and \eqref{eq:perim}
the unweighted value of this part is at most
\[
 \sum_i m_i\mathcal F(T_i)+G\log\binom m{(m_i)}-rh .
\]
For $a_i=\exp(\mathcal F(T_i)/G)$ the bound before subtracting
$rh$ is
\[
 G\log\left(\binom m{(m_i)}\prod_i a_i^{m_i}\right)
 \le mG\log\left(\sum_i a_i\right).
\]
Omit zero parts. There are polynomially many lists, whence
\[
 r(F(U)+h)\le mG\log\sum_i\exp(\mathcal F(T_i)/G)
                    +O(\log(m+1))
\]
by binary addition and the multinomial theorem. Divide by $m$,
let $r\to\infty$ and take the supremum over $n,U$.
\end{proof}

\paragraph{A symmetric copy.}
We will need a reverse estimate for a digit with symmetry.
\begin{lemma}[Copying a digit with a transitive group action]
Let\label{res:modsym} $T\ne0$ and let $S$ be its set of positions. Suppose a digit $c$ at
$u\in S$ takes values in a finite abelian group $A$ of order $M$.
Assume every translation $c\mapsto c+z$, $z\in A$, is induced
by simultaneous local permutations preserving $T$ and all weights.
If $T_b$ appends a copy of $c$ at $b$, then
\[
 \mathcal F(T_b)-\mathcal F(T)
 \ge \big(g(S\cup\{b\})-g(S)\big)\log M ,
\]
where $g$ denotes half perimeter.
\end{lemma}
\begin{proof}

Write $f(p)$ for the value with the copy at $p$ and $h(p)$
for $g(S\cup\{p\})\log M$.
Take $u,a,p,b$ in this order on
a segment with $p=(a+b)/2$.
Adjoin an independent common
$z\in A$ at all old positions, a copy of $c$ at $p$ and
a copy of $c+z$ at a variable point $q$.

Call the new value
$J(q)$.
At $q=p$ one recovers $z$ there, so
$J(p)=f(p)+h(p)$.
At $q=a$ one may start with the copy at $p$,
copy to $a$ for free and use an independent equality on
$S\cup\{a\}$ to add $z$ there.

Thus $J(a)\le f(p)+h(a)$.
At $q=b$ start with the copy at $b$, copy it to $p$ and use
equality on $S\cup\{p\}$ to translate the old tensor and the
copy at $p$ by $-z$.
The digit at $b$ is now the new digit
plus $z$, so $J(b)\le f(b)+h(p)$.
By convexity,
\[
 2(f(p)+h(p))=2J(p)\le J(a)+J(b)
 \le f(p)+h(a)+f(b)+h(p).
\]
On the uniform mesh $u=p_0,\ldots,p_n=b$ sum the resulting
inequalities over the triples $(p_{i-1},p_i,p_{i+1})$. Thus
\[
 h(p_{n-1})-h(u)\le f(b)-f(p_1).
\]
By \eqref{moveF} applied to each type of the $m$th power,
moving the copied digit from $p$ to $q$ changes the value
divided by $m$ by at most $|p-q|\log M$. The same bound
holds after taking the supremum. Thus $f$ is continuous,
as is $h$ by \eqref{eq:perim}. Let $n\to\infty$ and use
$f(u)=\mathcal F(T)$, since at $u$ the copy can be appended
or removed by a local map. The action extends to the copied
positions by translating the new digits by the same element.
\end{proof}

\paragraph{The matrix tensor.}
For a common index set $A$ of size $M$ a column consists of a
tensor $P_i(\omega)$ indexed by $\omega\in A$ with
its tensor factors at positions in a disk of radius $R$ about
zero. Similarly use $Q_k(\omega)$ for covectors about $(0,1)$.
Keep selectors $i,k$ at the respective centers and use the tensor
\begin{equation}\label{eq:matrixword}
 \sum_{i,k,\omega} m_{ki}\mathbf e_i\otimes\mathbf e_k
      \otimes P_i(\omega)\otimes Q_k(\omega)
\end{equation}
with a separate blank symbol for each unused index set.
Local weights are zero on blanks and selector weights include
the constant of the chosen tensor and the column shift or the
negative covector shift.

Subtract $\log M$ from the logarithmic value.
Call the exponential of this normalized value $N_j(m)$ when
the data vary with $j$.
The sum in \eqref{eq:matrixword}
contracts the word index.
Any local copy of the word inside
$P_i$ or $Q_k$ remains a tensor factor.

\begin{lemma}[Matrix inequalities in the limit]
At\label{res:modmatrix} each $j$ use a common word set $A$.
On each side let the unshifted tensor, including positions,
local weights and constant, depend only on the path index,
also for repeated occurrences and across different lists.
A shift $h$ adds $h$ to the column selector weight or
$-h$ to the covector selector weight.
Suppose $R=o(1)$ for every fixed finite list and each one-entry
normalized exponential is bounded.
Every fixed matrix has bounded normalized exponential,
and the ultralimits satisfy the block, order and shift rules
of Section~\ref{part:113}.
\end{lemma}
\begin{proof}
All positions lie in the $R$-neighborhood of the unit segment.
Write $N_j(m)=\exp(\mathcal F(T_j(m)))/M$ and $G=1+\pi R$.
For $m^{ki}$ supported at a single entry the other selectors
and blank symbols are fixed. Lemma~\ref{res:smodsum} gives
\[
 N_j(m)^{1/G}\le\sum_{k,i} N_j(m^{ki})^{1/G}.
\]
Indeed the common factor $M^{-1/G}$ cancels before taking limits,
even when $M$ grows with $j$. This proves boundedness for fixed
matrix size. Since $(x,G)\mapsto x^{1/G}$ is continuous also at
$(0,1)$ for $x\ge0$, the same estimate for a sum of two matrices
gives subadditivity in the limit.
\begin{itemize}
\item For an admissible column operation let $\mathcal P$
be the set of pairs of old and new column indices occurring
with nonzero coefficient in $T$. If $\mathcal P$ is empty the
new matrix is zero. Otherwise adjoin an equality tensor on
$\mathcal P$ at the center and all positions in the column disk,
increasing the logarithmic value by at most $\pi R\log|\mathcal P|$.
At the center use the map
\[
 \mathbf e_l\otimes\mathbf e_{(i,i')}
 \longmapsto \one_{l=i} T_{ii'}\mathbf e_{i'} .
\]
At each other position use the same pair to move the symbols
of column $i$ to column $i'$, filling the unused factors with
blanks. Perform this operation also on any factors at the center.
The paths agree and $h'_{i'}\le h_i$, so each surviving term
satisfies \eqref{eq:weightedinitial}. Summation over $i$
gives precisely the tensor of $mT$. The bound tends to zero
for the fixed substitution. For covectors the selector weight
contains $-h$, so the order reverses.
\item Subadditivity follows from \eqref{eq:exsum} since $G\to1$.
For the reverse bound on block diagonals, restrict both selector
lists in a power to a prescribed count of each block.
In each
position on the column side all symbols of the inactive block
are blank.
To distribute the block pattern, adjoin one unweighted
equality tensor on each side, on all positions of that side,
with alphabet $\{0,1\}^m$. At each center require that the
common pattern agree with its selector word. There is exactly
one such pattern on each side. Since the half perimeter in
each disk is at most $\pi R$ by \eqref{eq:perim}, the total
increase is at most $2\pi Rm\log2$.

Now permute the factors into
block order at each vertex, retaining the pattern at the centers.
The patterns agree on both sides because every nonzero entry
lies in a diagonal block. Conversely, given one pattern and
two ordered lists of entries of the respective blocks, interleaving
in that pattern recovers a unique list of the original entries.
Thus the tensor obtained is the product of the two powers and
an independent equality tensor of size $\binom m k$ on
the unit segment. The permutations preserve the total weights.
At the other vertices sum out the pattern after permuting.
No multiplicity results because each pattern is retained
at the centers. For count $k$ the unweighted equality contributes
$\log\binom m k$. The two powers together require the same
normalization $k\log M+(m-k)\log M=m\log M$ as the input.

Writing $N_1,N_2$ for the two normalized exponentials and
$N$ for that of their block diagonal, we obtain
\[
 e^{2\pi Rm\log 2} N^m\ge
 \binom m{k}N_1^k N_2^{m-k}\qquad(0\le k\le m).
\]
Summing and taking $m$th roots gives
\[
 N_1+N_2\le (m+1)^{1/m}e^{2\pi R\log 2}N
 \xrightarrow[m\to\infty]{}e^{2\pi R\log 2}N .
\]
\item The block diagonal is an initial coefficient of the upper
triangular matrix by multiplying the first block of covectors by $z$
and the first block of columns by $z^{-1}$. The shift rules
are immediate from the selectors.
\end{itemize}
The auxiliary alphabets within the factors may vary with $j$.
The powers above are taken at fixed $j$ first. The matrix
dimensions, hence the bound on $|\mathcal P|$, remain fixed
when $j$ varies.
\end{proof}

\subsection{Balanced index sets and Euclidean coordinates}\label{sec:wordlimit}\label{part:115}
We factor the balanced words of Section~\ref{part:112} into
successive choices along a chain of partitions. This gives
Euclidean coordinates on each chain and orthogonal coordinates
for paths on disjoint sets.

Use $A=W_j$ and for path $E$ put the full word at its center,
a copy of $[\omega]_{E(e)}$ at horizontal offset $\xi_j e$
for each positive jump $e$, and constant $-b_{E,j}$. Use this
convention on both sides, so the covector shift has a minus sign
but its centering constant is still negative. The zero path
requires just the full word.

\paragraph{One chain.}
Order a common chain of partitions from the trivial one to
equality.
Between successive partitions each class word of the
coarser partition has the same number $m_r$ of finer words
above it.
Indeed let $\mathcal P_{r-1},\mathcal P_r$ denote the
coarser and finer partitions. In each class $B$ of
$\mathcal P_{r-1}$ the finer class $C\subseteq B$ must occupy
exactly $np_C$ of the $np_B$ places. Thus
\[
 m_r=
 \frac{\prod_{B\in\mathcal P_{r-1}}(np_B)!}
      {\prod_{C\in\mathcal P_r}(np_C)!},
 \qquad \log m_r=H_j(\mathcal P_r)-H_j(\mathcal P_{r-1}).
\]

Choosing numberings of these fibers identifies $W_j$ with
$\prod_r[m_r]$, the class words being initial segments.
If $h_r$ is
the entropy increase at refinement $r$, then
\[
 \log m_r=nh_r+O_I(\log(n+1)),\qquad
 b_{E,j}=\frac{\xi_j}2\sum_r x_r\log m_r ,
\]
where $x_r$ is the last time that digit $r$ is retained.
Discard repeated partitions so $h_r>0$. At time $t$ the logarithm
of the number of class words is $\sum_{x_r\ge t}\log m_r$ away
from jump times, giving the exact formula for $b_{E,j}$.
For two paths on this chain, $q_E=x_r$ and $q_{E'}=x'_r$ on the
same interval of length $h_r$ up to endpoints. Hence
$C_I(E,E')=\sum_r h_r x_r x'_r$.

Equivalently the tensor places digit $r$ at horizontal offset
$\xi_j x_r$ as well as at the center.
One direction reads
that digit at its last occurrence.
For the other direction
copy it from both ends of this segment to the intervening jump
points without additional error, using the copying bound.

A digit with
$x_r=0$ needs only its central occurrence.
This reasoning works
within each selector, treating an inactive digit as a blank
at both ends.
If needed, send the finite selector throughout
its disk, with error $O(R)$ for fixed lists.
Thus this replacement
does not change the limiting matrix function.

For unrelated paths insert a plain copy of $W_j$ at height
$1/2$ on each half and contract the middle factors by
$\mathbf e_\omega\otimes\mathbf e_{\omega'}\mapsto
\one_{\omega=\omega'}$. This uses a local map at one position.
The two fiber numberings need not agree, since each can be
undone there. Subtract $\tfrac12\log|W_j|$ on each half.
In the digit presentation the three side lengths for digit $r$
are $1/2$, $\xi_j x_r$ and $\sqrt{1/4+\xi_j^2x_r^2}$.
The middle length cancels against the corresponding part of
$b_{E,j}$ in the half perimeter. Thus by \eqref{eq:perim}
the contribution after normalization is at most
\[
 \tfrac12\big(\sqrt{1/4+\xi_j^2x_r^2}-1/2\big)\log m_r
 \le \tfrac12\xi_j^2x_r^2\log m_r
\le x_r^2\log|\mathcal A|.
\]
Indeed $\sqrt{1/4+u^2}-1/2=u^2/(\sqrt{1/4+u^2}+1/2)\le u^2$
and $\log m_r\le\log|W_j|\le n\log|\mathcal A|$.
The two halves thus give a uniform bound for the one-entry
normalized exponential, since the shifts and numbers of digits
are fixed. All horizontal offsets are $O(\xi_j)$, so
Lemma~\ref{res:modmatrix} applies.

\paragraph{Disjoint coordinates.}
\begin{lemma}[Balanced words on disjoint coordinates]
For\label{res:smoddisjoint} fixed finite lists of pairs of paths on disjoint sets
$I,I'$, use the combined paths on the union in the matrix
construction. Let $P_j$ be the normalized exponential
of the tensor in \eqref{eq:matrixword} and $Q_j$ its analogue using the product
of the two balanced index sets and both path tensors.
For any $\eta>1$, eventually
\[
 P_j\le\eta Q_j,\qquad Q_j\le\eta P_j .
\]
In particular their limits agree whenever either limit exists.
\end{lemma}
\begin{proof}
For $t>0$ the combined path records the two class words.

Write $B$ for the jointly balanced pairs and $A$ for all
pairs of balanced words. With $a,a'$ the sizes of the two
alphabets and $N_d=n!/((n/d)!)^d$,
\[
 \lambda=\frac{|B|}{|A|}=\frac{N_{aa'}}{N_a N_{a'}},
 \qquad 0\le-\log\lambda=O_{a,a'}(\log(n+1)).
\]
Indeed the main terms cancel by $\log(aa')=\log a+\log a'$.
The same calculation for the class probabilities at each
positive time uses $H(E(t)\times E'(t))=H(E(t))+H(E'(t))$.
Integrate up to the last jump to obtain a centering error
$O(\xi_j\log(n+1))$.

There are $m\le(n+1)^{O(1)}$ independent-position permutations
$g_i$ of the two words (one permutation on each word) such
that the multiplicity of each element of $A$ in $(g_i B)_i$
lies between
\[
 l=\lfloor(1-1/n)m\lambda\rfloor,\qquad
 h=\lceil(1+1/n)m\lambda\rceil,\qquad l/h\to1 .
\]
Choose the $g_i$ independently and uniformly. Transitivity gives
$N_a:=\sum_i\one_{g_iB}(a)\sim\operatorname{Bin}(m,\lambda)$
for each $a\in A$. The multiplicative Chernoff bound
\cite[Corollary~4.6]{mu} with $\mu=m\lambda$, $\delta=1/n$,
and a union bound give
\[
 \Pr(\exists a\in A:N_a\notin[l,h])
 \le 2|A|e^{-m\lambda/(3n^2)}<1
\]
for large $n$, since $\log|A|=O(n)$ and we may take
$m=\lceil n^4/\lambda\rceil$. Matching occurrences gives injections
\[
 B\times[m]\hookrightarrow A\times[h],\qquad
 A\times[l]\hookrightarrow B\times[m].
\]
For each $a\in A$, order the occurrences
$\{(b,i):b\in B,\ g_i b=a\}$ by $i$. There is at most one
$b$ for each $i$. Send $(b,i)$ to $a$ with its ordinal in
this list, and send $(a,j)$ with $j\le l$ to the $j$th occurrence.
The same lists work for every nonzero entry of the matrix, since
they depend only on the two alphabets.

For either injection the tensor on the smaller set is obtained
from the other by restriction and local maps.
Indeed both centers
know the entire word and the auxiliary index.
They can restrict
to the image and invert the injection.

In the forward conversion each center recovers $i$ from the
occurrence. For the inverse conversion the occurrence already
contains $i$. Copy $i$ from each center to the positions in
its disk. If $\pi$ is a class map applied letter by letter,
then $\pi(gw)=g\pi(w)$ for every position permutation $g$.
Thus the two components of each class word are converted
locally, using the appropriate component of $g_i$ or its inverse.
The copying error is $O(R\log m)=o(1)$ for the fixed lists of paths.

Use common jump lists by copying intermediate class words along
segments and grouping at identical positions.
A plain auxiliary
index of size $d$ at the two centers contributes $\log d$ and
cancels the corresponding normalization.

For a nonzero matrix the two comparisons before normalization give
\[
 \begin{aligned}
 \log P_j+\log|B|+\log m
 &\le\log Q_j+\log|A|+\log h+o(1),\\
 \log Q_j+\log|A|+\log l
 &\le\log P_j+\log|B|+\log m+o(1).
 \end{aligned}
\]
Since $l\le m\lambda\le h$ and $l/h\to1$, both losses
after normalization tend to zero. Explicitly,
\[
 \log P_j-\log Q_j\le\log\frac{h}{m\lambda}+o(1),\qquad
 \log Q_j-\log P_j\le\log\frac{m\lambda}{l}+o(1).
\]
Here the same injections work for all entries, and
$R=O(n^{-1/2})$ for fixed paths. For the zero matrix both
exponentials vanish.
\end{proof}

Taking the second path in Lemma~\ref{res:smoddisjoint} to be $O$
gives consistency on enlarging the coordinate set, since a plain
independent word cancels. Fix one ultrafilter on $j$ for all
finite matrices and lists. To compare two choices of coordinates,
pass to their union and apply this identity twice.
For a permutation $\pi$ of the patterns on a finite set, enlarge
the common support to include it. Applying $\pi$ letter by letter
permutes the balanced words and transports all class words
simultaneously. The centering constants are unchanged, whence
\[
 \mathcal N(\pi B,\pi A;M)=\mathcal N(B,A;M)
\]
with all shifts fixed. This is an identity of matrix values
before choosing a rank representation.

\paragraph{Extension to negative coordinates.}
\begin{lemma}[Euclidean extension of the matrix function]
For\label{res:smodeuclidean} a fixed chain with increments $h_r>0$ the limiting matrix
function extends from the nonnegative path coordinates to all
$x\in\R^q$. It is log-convex in each index and shift and satisfies
\eqref{eq:wordquadratic} for a single entry with zero shifts.
For paths on disjoint sets the combined path corresponds to the
orthogonal sum after rescaling by $\sqrt{h_r}$.
\end{lemma}
\begin{proof}
For the product digits above allow any vector $x\in\R^q$.
Locate the full word at horizontal
offset $-\delta_j$, where $\delta_j=\sqrt{\xi_j}$, and the
digits at $\xi_j x_r$. Replace the centering term by
\[
 \tfrac12\sum_r(\delta_j+\xi_j x_r)\log m_r .
\]
In the one-entry tensor the four positions of each digit have
left endpoints at $-\delta_j$ and right endpoints at
$\xi_j x_r,\xi_j z_r$ for all sufficiently large $j$.

The half perimeter, less the two centerings per unit logarithm
and the unit distance, gives the normalized logarithm
\begin{equation}\label{eq:wordquadratic}
 \sum_r \frac{\sqrt{1+\xi_j^2(x_r-z_r)^2}-1}{2}\log m_r
 \longrightarrow \frac12\sum_r h_r(x_r-z_r)^2 .
\end{equation}
Indeed, rationalizing each summand gives
\[
 \frac{(x_r-z_r)^2(\log m_r)/n}
      {1+\sqrt{1+\xi_j^2(x_r-z_r)^2}},
 \qquad n\xi_j^2=2.
\]
For fixed data the one-entry values are bounded and all offsets
are $O(\delta_j)$, so Lemma~\ref{res:modmatrix} gives the extension
along the same ultrafilter. The finite coefficient arrays are fixed
and the positions and weights are affine in the coordinates.
The log-convexity inequality passes to the limit in multiplicative
form, and the coordinates $(\sqrt{h_r}x_r)_r$ give \eqref{eq:pairval}.

To check agreement for nonnegative coordinates, first keep the
old tensor and append copies of the entire word at the two new
left endpoints.
The increase is exactly $\delta_j\log|A|$,
where here $A=\prod_r[m_r]$.

For the upper bound copy the word from the two centers to
the two left endpoints. The half perimeter of this rectangle
is $1+\delta_j$. For the reverse inequality identify
$A$ with $\prod_r\Z/m_r\Z$. Simultaneous translation of each
digit in both words and in every active occurrence preserves
the entries and weights, fixing all blanks and selectors.
The symmetry persists after the first copy. Apply
Lemma~\ref{res:modsym} successively at the two new positions.
The perimeter increments telescope. The two old centers span
the left vertical side of the original convex hull, and all
other points are to its right between heights zero and one.
Appending the two endpoints therefore increases half perimeter
by $\delta_j$, also when the old hull is just the vertical segment.

This increase cancels the two extra centerings.
To pass to the
shifted tensor, send the selectors to the left endpoints with
error $O(\delta_j)$ and erase the former central words.
Conversely retain a digit at its right endpoint also when the
offset is zero. In the old tensor this is a redundant local
copy.

Each digit is now known at both ends of a segment
containing its center, so copying it there leaves the value
unchanged. The central selector identifies the active digits.
Thus the old and new matrices have the
same limiting value on nonnegative coordinates.
For disjoint paths concatenate the two digit lists.
The vectors
of the separate paths have disjoint supports and the combined
vector is their sum.

This realizes the orthogonal sum
and the common chain in the same coordinate convention.
\end{proof}

\paragraph{The tensor with common jump positions.}
\begin{lemma}[A common list of jump positions]
Let\label{res:smodjump} $s=(A,(E_i),\beta)$ be a test of Section~\ref{part:111}
with $d_0>0$ and $T_j$ its balanced tensor \eqref{balT}.
At every fixed height $L>0$ the limit \eqref{eq:matlim} holds.
\end{lemma}
\begin{proof}
For \eqref{eq:matlim} use the matrix construction with covector
paths $O$, column paths $E_i/L$ and shifts $\beta_i/L$.
Dilate all positions and weights by $L$.
The logarithmic value
scales by $L$ and the subtraction becomes $L\log |W_j|$.

Send the selectors to the required jump positions with error
$O(\xi_j)$ for fixed data.
Replacing individual lists by the
common jump list contributes nothing further.
At an intermediate
jump the class word is readable at both the center and the
next retained endpoint, or is constant.

Copy along the segment.
Deleting the extra copies gives the reverse comparison.
Grouping
coincident indices now gives \eqref{balT}.
The standard columns
give positive lower bounds by restriction to a single entry
and \eqref{eq:wordquadratic}, so that taking logarithms in the
limit is legitimate.
This proves \eqref{eq:matlim}.
\end{proof}

\subsection{Representation of the matrix function}\label{sec:matrep}\label{part:116}
In this subsection we realize the matrix function of
Section~\ref{part:113} as a relative rank. A difference of
two matrix values measures the rank of an image subject to
linear equations.

Relative ranks may be infinite. On each interval of finite
length we use the identities of Section~\ref{sec:geometry}.

\begin{lemma}[Monotonicity of conditional rank]
For\label{lem:condrank} matrices with the same column indices put
\[
 [P\mid K]=\mathcal N\binom KP-\mathcal N(K).
\]
Retain all first indices. For admissible operations on the column
and covector lists,
\[
 LT=SK,\quad QT=P+RK\quad\Longrightarrow\quad [P\mid K]\le[Q\mid L].
\]
\end{lemma}
\begin{proof}
The following shears and their inverses are admissible.
\[
 \begin{pmatrix}1&0&0\\ R&1&0\\ S&0&1\end{pmatrix}
 \begin{pmatrix}K&0\\ P&Q\\0&L\end{pmatrix}
 \begin{pmatrix}1&0\\-T&1\end{pmatrix}
 =\begin{pmatrix}K&0\\0&Q\\0&L\end{pmatrix}.
\]
Group the first two sets of covectors together. The resulting
block matrix on the left has lower left block zero, hence
the triangular inequality for blocks and additivity give
\[
 \mathcal N\binom KP+\mathcal N(L)
 \le\mathcal N\begin{pmatrix}K&0\\ P&Q\\0&L\end{pmatrix}
 =\mathcal N(K)+\mathcal N\binom LQ .
\]
Subtract $\mathcal N(K)+\mathcal N(L)$.
\end{proof}

\paragraph{One ordered set of inputs.}
We realize the difference in Lemma~\ref{lem:condrank} as the rank of an image subject to equations.
\begin{lemma}[Representation with ordered inputs]
Suppose\label{res:modinputs} a nonnegative matrix function $N_a(T)$ depends
only on ordered input indices $a_i$ with a largest available
index. Assume the zero and block rules above, unrestricted covector
operations and the same column inequality. Then there are increasing
subspaces $U_a$ with a modular rank, possibly non-strict, for which
$N_a(T)=r(T\bigoplus_i U_{a_i})$. Over a commutative ring the same
conclusion holds for submodules, with the matrix rules imposed over that
ring.
\end{lemma}
\begin{proof}

In a rational vector space with any increasing family of subspaces,
the top index giving the whole space, consider expressions
\[
 S(P,K,a)=\{Px:Kx=0,\ x_i\in U_{a_i}\},\qquad
 d(S)=[P\mid K].
\]

To prove monotonicity, assume $S(P,K,a)\subseteq S(Q,L,b)$
in every such space. Test the inclusion on
\[
 W=\Q^n/\operatorname{im}(K^{\mathsf t}),\qquad
 U_t=\operatorname{span}\{\bar e_i:a_i\le t\},
\]
where $n$ is the number of columns of $K$.
For $\bar e=(\bar e_i)_i$ we have $K\bar e=0$. Hence there is
a matrix $T$ with
\[
 T_{ji}=0\ \text{if }a_i\not\le b_j,\qquad
 LT\bar e=0,\qquad QT\bar e=P\bar e .
\]
For any covector $u$,
\[
 u\bar e=0\iff u^{\mathsf t}\in\operatorname{im}(K^{\mathsf t})
 \iff u=wK\quad\text{for some }w .
\]
Applied to each covector of $LT$ and $QT-P$, this gives
$LT=S_0K$ and $QT=P+RK$. The support condition makes $T$
admissible, and covector operations are unrestricted.
Lemma~\ref{lem:condrank} gives $[P\mid K]\le[Q\mid L]$.
For equal expressions the reverse inclusion gives equality,
so $d$ is well defined.

For $S=S(P,K,a)$, $S'=S(Q,L,b)$ and $c=(a,b)$ we have
\[
 \begin{aligned}
 S+S'&=S\left((P\ Q),\begin{pmatrix}K&0\\0&L\end{pmatrix},c\right),\\
 S\cap S'&=S\left((P\ 0),\begin{pmatrix}K&0\\0&L\\P&-Q\end{pmatrix},c\right).
 \end{aligned}
\]
The image under $f$ replaces $P$ by $fP$. For the inverse
image introduce variables $y$ at the top index, impose
$Kx=0$, $Px=fy$, and take $y$ as output.
Direct sums have additive dimension by the block rule. For a linear
map $g$ the stack of $K,P$ has unchanged value on adjoining
$gP$. Hence
\[
 d(S)=[P\mid K]=[gP\mid K]+
 \left[P\,\middle|\,\binom K{gP}\right]
 =d(gS)+d(S\cap\ker g).
\]
The kernel of addition on $S\oplus T$ is the image of
$S\cap T$ by $x\mapsto(x,-x)$. Its dimension is $d(S\cap T)$
by the same formula, giving modularity. Apply the formula to
$g$ on $S$ and on $S\cap g^{-1}T$. The kernels agree and
$g(S\cap g^{-1}T)=gS\cap T$, whence
\[
 d(gS)-d(gS\cap T)=d(S)-d(S\cap g^{-1}T).
\]
By modularity this is $r(gS,T)=r(S,g^{-1}T)$ for
$r(S,T)=d(S+T)-d(T)$. In particular $K=0$ in the presentation
gives $d(T\bigoplus_i U_{a_i})=N_a(T)$.

Take the product of the spaces $W$ above, one for each
presentation, with the coordinatewise subspaces $U_t$.
A tuple in any one factor extends by zero to the product.
Consequently inclusion in the product implies inclusion in
the factor attached to the left side, which suffices for the
argument with $\bar e$. Conversely universal inclusions hold
in the product. Over a commutative ring use the free module
modulo the submodule generated by the covectors of $K$.
The relations on $\bar e$ are precisely that submodule, so
the factorizations through $K$ require no division.
\end{proof}

\paragraph{Completion and strict inclusion.}
We record the details for a lattice of actual submodules with
a possibly non-strict relative rank as above. They apply also
to products with relative rank taken by an ultralimit in
$[0,\infty]$. Identify points at distance zero and complete for
\[
 d_*(S,T)=r(S,T)+r(T,S)
\]
separately on each component of finite distance.
Sum, intersection,
image and inverse image are nonexpanding in each variable.
For example
$r(S+Z,T+Z)\le r(S,T)$ by the relative rank formula, and
$r(S\cap Z,T\cap Z)\le r(S,T)$ by restriction.

For a matrix $g$ the map formula gives
\[
 r(gS,gT)=r(S,g^{-1}gT)\le r(S,T),\qquad
 r(g^{-1}S,g^{-1}T)=r(gg^{-1}S,T)\le r(S,T).
\]
For arbitrary pairs,
\[
 r(S,T)\le d_*(S,S')+r(S',T')+d_*(T',T).
\]
Thus on each pair of finite-distance components the relative
rank is either everywhere infinite or finite and Lipschitz.
This defines its extension without subtracting infinite ranks.
Lattice
identities, the map formula and inclusion identities pass to the
completion.
In particular
\[
 g(S\cap g^{-1}T)=gS\cap T,\qquad
 S\subseteq T\ \Longleftrightarrow\ r(S,T)=0 .
\]

For the latter use $d_*(S,S\cap T)=r(S,T)$.
Increasing or decreasing sequences with bounded total rank
change are Cauchy, so have the required limits.

Here is an explicit way to retain a realization by submodules
after this identification.
For a finite tuple of formal generators
prescribe an element $A$ of the completed lattice of that arity
as its type.
A tuple of linear forms $g$ in the generators has
type $gA$.

Declare it in $B$ precisely if $gA\subseteq B$.
Allow extensions by new generators with joint type projecting
to the old type.
Whenever $gA\subseteq pB$, adjoin a solution
$y$ of type contained in $B$ for $gy_{\rm old}=py$, using
the joint type
\[
 (A\times B)\cap\ker(g,-p).
\]
Its projection is exactly $A$.
These identities hold first for
submodules, and persist by continuity.
For an infinite set of
generators keep compatible types on finite subsets.
In the
extension just described take the same formula on every finite
superset of the support of $g$ and project for smaller sets.

Indeed for a projection $\pi$ onto a smaller set still
containing the support of $g$, write $g=g_0\pi$. Then
\[
 (\pi\times1)\big((A\times B)\cap\ker(g,-p)\big)
 =(\pi A\times B)\cap\ker(g_0,-p)
\]
by the image and inverse image identity. Two arbitrary
finite choices may first be enlarged to their union with
the support. At a limit take the union of the compatible
prescriptions.

Start with a tuple of each possible type, using products on
disjoint tuples.
Well order all outstanding extension problems,
fulfil them successively, and repeat countably many times.
Every request uses only finitely many generators and hence is
eventually fulfilled.

Quotient the free module on the generators
by forms of type zero.
The declarations descend to this quotient,
since addition of a zero tuple does not change a type.
More
explicitly a joint type with second projection zero is the image
of its first projection under $x\mapsto(x,0)$, by the kernel
identity.

Write $\widetilde B$ for the tuples declared in $B$.
For $x,x'\in\widetilde B$ their joint type lies in $B\times B$,
so every linear combination belongs to $\widetilde B$.
The definition by types gives
\[
 \widetilde{A\cap B}=\widetilde A\cap\widetilde B,\qquad
 \widetilde{g^{-1}B}=g^{-1}\widetilde B,\qquad
 g\widetilde A\subseteq\widetilde{gA}.
\]
For $x\in\widetilde{gA}$ its type is contained in $gA$,
so the construction with $p=g$ supplies $y\in\widetilde A$
with $gy=x$. Thus images are preserved, and applying addition
to the product gives the assertion for sums.
An initial tuple of type $A$ distinguishes $A$ from $B$ whenever
$A\not\subseteq B$.

The realization also preserves every existing infimum. Indeed
a tuple of type $A$ belongs to all the submodules $B_i$ precisely
when $A\subseteq B_i$ for each $i$, equivalently when
$A\subseteq\bigwedge_i B_i$. This identifies the intersections
in \eqref{eq:infstep} once the infimum is constructed. Increasing
rank limits need not be set-theoretic unions.

\paragraph{Two ordered sets.}
\begin{proposition}[Representation with two ordered index sets]
Let\label{res:smodboth} $\mathcal N\ge0$ on rational matrices with ordered column and
covector indices satisfy the zero, block and admissible operation
rules of Section~\ref{part:113}. There are increasing families
$U_a,K_b$ in a completed rank lattice satisfying
\eqref{eq:repmatrix} and the factorization rule of that section.
\end{proposition}
\begin{proof}
For finite column and first index sets $C,R$, introduce indices
$\tau=(v,P)$ with $v\in\Q^{1\times C}$ and
$P\in\Q^{R\times C}$. Put $\tau\le\tau'$ when there are
admissible matrices $T,S$ with $v'T=v$, $P'T=SP$.
The top is $(\one^{\rm t},0)$, where $\one$ is the all-ones
column, by taking $T=\operatorname{diag}(v)$ and $S=0$.
Identify equivalent indices in this preorder. For a list $(v_i,P_i)$ set
\[
 K=\bigoplus_i P_i,\qquad
 B(t)_{(j,r),(i,c)}=t_{ji}v_{i,c},\qquad
 N_\tau(t)=[B(t)\mid K].
\]
The input indices on each block are all $C$, and the output indices
on each block all $R$.
Projection to the constraint covectors gives
$\mathcal N(K)\le\mathcal N\binom K{B(t)}$, so $N_\tau(t)\ge0$.
For $t=0$ the two values agree by adjoining zero covectors.
For a permitted
substitution $t\mapsto tq$, denote the old and new constraint
matrices by $K$ and $K'$. For $q_{ij}\ne0$ choose
$T_{ij},S_{ij}$ with $v_iT_{ij}=v'_j$ and
$P_iT_{ij}=S_{ij}P'_j$. The block matrices
$\widehat T=(q_{ij}T_{ij})$, $\widehat S=(q_{ij}S_{ij})$,
with zero blocks elsewhere, satisfy
\[
 K\widehat T=\widehat S K',\qquad
 B(t)\widehat T=B'(tq).
\]
Thus Lemma~\ref{lem:condrank} gives
$[B'(tq)\mid K']\le[B(t)\mid K]$.
For equivalent lists of indices the identity substitution works
in both directions. An output operation $h$ acts on $B(t)$
by $h\otimes 1_R$, preserving each first index.
For a block triangular matrix group the constraints with the
outputs of the corresponding diagonal blocks. The full stack
is then block triangular, while the constraint matrix is block
diagonal. Subtracting its additive value gives
\[
 N_{(\tau_1,\tau_2)}
 \left(\begin{pmatrix}t_1&u\\0&t_2\end{pmatrix}\right)
 \ge N_{\tau_1}(t_1)+N_{\tau_2}(t_2),
\]
with equality for $u=0$.

Apply Lemma~\ref{res:modinputs} to $N_\tau$.
Let $U_a,K_b$ be the subspaces of this one-sided representation
at the indices
\[
 (e_a^{\rm t},0),\qquad
 (\one^{\rm t},e_b\one^{\rm t})
\]
respectively. For $a\le a'$ use $T=e_{a'}e_a^{\rm t}$ and $S=0$.
For $b\le b'$ use $T=1$ and $S=e_{b'}e_b^{\rm t}$.
Thus both families are increasing. We claim
\begin{equation}\label{eq:repmatrix}
 r\left(t\bigoplus_i U_{a_i},\bigoplus_j K_{b_j}\right)
 =\mathcal N(b,a;t).
\end{equation}
Write $A=\bigoplus_i U_{a_i}$ and $B=\bigoplus_j K_{b_j}$.
In the one-sided representation,
\[
 r(tA,B)=r(tA+B)-r(B)
 =N_{(U,K)}(t\ \ 1)-N_K(1),
\]
where the subscripts denote the two lists of indices just
constructed. Both stacks have the same nonzero constraints,
since the first list has constraint matrix zero. Thus the
two subtracted constraint values cancel.
In the full stack the outputs are
$Y_j+\sum_i t_{ji}x_{i,a_i}$ at every first index, with
$Y_j=\sum_c y_{j,c}$, and the constraints are $Y_j$ at $b_j$.

Subtract the output at $b_j$ from that constraint, exposing
$-t$ on the selected inputs.
Now substitute
\[
 y_{j,c}\longmapsto y_{j,c}-\sum_{i:a_i=c}t_{ji}x_{i,a_i}.
\]
The substitution and its inverse mix only inputs of the same
index $c$. They preserve the exposed constraints and leave
$Y_j$ in every output position of block $j$.
Let $J$ send $y$ to $(Y_j)_{j,r}$, repeating $Y_j$ at every
$r\in R$. Discarding zero covectors and unused inputs, the
first stack has value $\mathcal N(b,a;-t)+\mathcal N(J)$ by
the direct sum rule. In the second stack subtract the output
at $b_j$ from the constraint there, leaving just $J$ after
deleting zeros. Its value cancels, and the admissible change
of sign replaces $-t$ by $t$.
This proves \eqref{eq:repmatrix}.

For arbitrary index sets take the product over triples
$(C_0,R_0,n)$ of finite subsets and $n\in\N$, ordered by
inclusion and the usual order. Choose an ultrafilter containing
every final segment. Use the finite model on $(C_0,R_0)$,
putting $U_a=0$ and $K_b$ equal to the whole space for missing
indices. A finite list, with repetitions allowed, lies in
the finite sets on a final segment. In particular for rational
matrices $p,q$ of the appropriate sizes, on this same segment
\[
 r\left(q\bigoplus_i U_{a_i},p^{-1}\bigoplus_j K_{b_j}\right)
 =r\left(pq\bigoplus_i U_{a_i},\bigoplus_j K_{b_j}\right)
 =\mathcal N(b,a;pq).
\]
The first equality uses the map formula, the second
\eqref{eq:repmatrix} for the finite model. Thus the relative
rank is constant there. Each required inclusion likewise gives
relative rank zero on a final segment. Taking the ultralimit,
then the completion and strict realization above, preserves
these equalities and gives the asserted factorization rule.
\end{proof}

\paragraph{The Euclidean calculation.}
Apply Proposition~\ref{res:smodboth} to the limiting matrix
function. For two paths forming a chain, Lemma~\ref{res:smodeuclidean}
identifies their rays with $a\xi,a\zeta$ in a Euclidean space with Gram matrix
$(C_I(E_i,E_j))_{i,j}$.
For disjoint paths and their combined
path it gives the three vectors $\xi,\zeta,\xi+\zeta$ with
$\xi\perp\zeta$.

More precisely this is the restriction of
the matrix function to all nonnegative multiples of the listed
directions, with arbitrary shifts, by Section~\ref{sec:wordlimit}.
The Euclidean matrix function is
log-convex in each individual covector or column parameter and shift.
Its one-entry value, at column $(x,c)$ and covector $(z,d)$, is
\[
 \mathcal N((z,d),(x,c);[1])=\exp(c-d+|x-z|^2/2)
\]
by \eqref{eq:wordquadratic}.

For intersections modulo $K_0$, put
$V_i=(U_i+K_0)/K_0$ and take
$D(v_1,\dots,v_m)=(v_2-v_1,\ldots,v_m-v_1)$. Then
\[
 r\left(\bigcap_i V_i\right)
 =\sum_i r(V_i)-
 r\left(D\bigoplus_i U_i,\ K_0^{m-1}\right).
\]
Indeed the kernel on $\bigoplus_i V_i$ is the diagonal
copy of the intersection.
More generally, consider the image modulo $K_0^d$
\[
 S=\{Lx\bmod K_0^d:x\in\bigoplus_i U(A_i),\
                 Cx\in\bigoplus_j K(B_j)\},
\]
where $C,L$ are rational matrices. Write $B_0$ for $d$ copies
of $(O,0)$. Projection onto the first group of coordinates in the
image of the stacked matrix has kernel $S$. Consequently
\[
 r(S)=\mathcal N\left((B,B_0),A;\begin{pmatrix}C\\L\end{pmatrix}\right)
          -\mathcal N(B,A;C).
\]
Two such images have a sum of the same form by taking independent
variables and adding the outputs. For their intersection impose
the additional condition $Lx-L'x'\in K_0^d$ and retain the first
output. In particular the formula applies to the image of
$U(A_i)\cap K(B_j)$, with the constraint imposed before taking
the quotient. All these ranks are finite by the matrix bounds.

For any family containing a fixed finite-rank member let
$\rho$ be the infimum of the ranks of its finite intersections.
Choose such intersections $D_n$ of rank $<\rho+2^{-n}$ and
intersect the first $n$ of them with the fixed member to get $C_n$.
For $m\ge n$ and any member $A$,
\[
 d_*(C_n,C_m)=r(C_n)-r(C_m)\le2^{-n},\qquad
 r(C_n,A)=r(C_n)-r(C_n\cap A)\le2^{-n}.
\]
The limit is therefore contained in every $A$ and contains
every common lower bound. The same finite choices work in
any realization with the same matrix values. Since sums and
intersections contract rank distance in each argument, replacing
each of finitely many such limits by $C_n$ changes the final
rank by at most $2^{-n}$ times the number of occurrences.
This transfers the ranks of finite expressions in
\eqref{eq:infstep}. Thus we can compute
with a different Euclidean extension for each chain, while
retaining a single representation of the original paths.
In particular simultaneous permutation preserves these ranks.

Work in this Euclidean realization modulo the fixed $K(0,0)$.
Write $V(x,c)$ for the image of $U(x,c)$, so
$r(V(x,c))=\exp(c+|x|^2/2)$. Set
\[
 H_\xi(b;x,c)=\bigcap_{t\ge0}V(x+t\xi,c-tb),\qquad
 P_\xi(b)=H_\xi(b;0,0).
\]
The next subsection proves the following three comparisons.
\begin{align*}
 H_\xi(b;x,c)\cap V(x',c')&\subset H_\xi(b;x',c'),\\
 r(H_\xi(b;0,c))&=e^c r(P_\xi(b)),\\
 V(\xi,0)&=\bigvee_{b\in\R}H_\xi(b;0,b).
\end{align*}
The last equality means that finite sums approximate the left
side in rank. Each summand lies in it by $t=1$.
We will see that the $P_\xi$ are filtrations of total
rank one. Write $X_\xi$ for a variable with the resulting
weight law.

\subsection{Interpolation in the rank lattice}\label{sec:euclidsort}\label{part:117}
We prove the three comparisons at the end of Section~\ref{sec:matrep}
and deduce the Gaussian law on each Euclidean subspace.
We first express ranks of finite intersections and sums in terms
of the matrix function.
Fix a finite
sum $S$ of spaces $U_i$ and a finite intersection $B$ of spaces
$K_j$.
Work in $(S+B)/B$.

The dimension of every expression
obtained from the images of $U_i$ and $(K_j\cap S+B)/B$ by
linear algebra in finite powers is determined by $\mathcal N$.
Here and below $K_j\cap S+B$ means $(K_j\cap S)+B$.

Indeed introduce variables in the $U_i$ to represent elements
of $S$, impose membership in $K_j$ by a covector with that index,
and impose equality modulo $B$ by repeating a covector for every
index in $B$.

Sums, images and intersections amount to
introducing variables and equations of these kinds.
The rank
of the resulting output is the value of the full stack of
constraints and outputs modulo $B$, less the value of the
constraints.
This follows by projecting the image onto its
constraint coordinates.

For the opposite lattice use algebraic annihilators in the dual
of the ambient rational vector space, with rank on a reversed
interval defined by $r^\vee(B^\perp,A^\perp)=r(A,B)$.
Finite intersections and sums interchange. For a rational
linear map $g$ we have
\[
 (gA)^\perp=(g^{\rm t})^{-1}A^\perp,\qquad
 (g^{-1}B)^\perp=g^{\rm t}(B^\perp).
\]

For the second identity a form vanishing on $g^{-1}B$
induces a form on $(\operatorname{im}g+B)/B$, which extends
linearly to the whole quotient.
The same extension argument
gives $(A\cap B)^\perp=A^\perp+B^\perp$ by extending the
form on the diagonal image modulo $A$ and $B$.

Consequently the dual map rule is just
$r(gA,B)=r(A,g^{-1}B)$ read in reverse.
This argument uses
only finite operations.
In particular it requires no
commutation of annihilators with rank limits.
In the finite expressions above, translating all column
shifts by $c$ and all covector shifts by $d$ multiplies both
the full and the constraint values by $e^{c-d}$. The same
factor therefore multiplies their difference.

Use $U(x,c),K(y,d)$ for the Euclidean realization, and write
$u=(x,c)$, $k=(y,d)$, $u[a]=(x,c+a)$ and similarly for $k$.
Its basic rules are
\begin{align}
 r(U(u),K(k))&=\exp(c-d+|x-y|^2/2),\label{eq:pairval}\\
 U(su_0+tu_1)&\subset U(u_0)+U(u_1)+B,\notag\\
 K(sk_0+tk_1)&\supset K(k_0)\cap K(k_1)\cap S,\notag
 \qquad s,t\ge0,\quad s+t=1 .
\end{align}

For the second rule set $A=U(u_0)+U(u_1)$ and
$f(u)=r(A+U(u),B)$. The all-ones matrix and logarithmic convexity
in the third column give
\[
 r(A,B)\le f(su_0+tu_1)
 \le \max\{f(u_0),f(u_1)\}=r(A,B).
\]
Strictness proves the inclusion modulo $B$. For covectors
put $K_*=K(k_0)\cap K(k_1)$ and
$f^*(k)=r(S,K_*\cap K(k))$. The all-ones matrix now has
the extra covector $k$. Logarithmic convexity gives
\[
 r(S,K_*)\le f^*(sk_0+tk_1)
 \le\max_i f^*(k_i)=r(S,K_*).
\]
The difference $f^*(sk_0+tk_1)-r(S,K_*)$ is
$r(S\cap K_*,K(sk_0+tk_1))=0$, proving the third rule.
All rules persist in the opposite lattice with shifts negated.
We will also use
\begin{equation}\label{eq:deepzero}
 r(S\cap K(0,-R),B)\longrightarrow0\qquad(R\to\infty).
\end{equation}

For each $K(y,d)$ in $B$, intersecting further with
$K(2y,2d+R)$ suffices by the midpoint rule. This contributes at most
$r(S,K(2y,2d+R))=O(e^{-R})$.

\paragraph{An intersection estimate.}
For a prescribed intermediate index, we refine the common quotient at the two endpoints.
\begin{lemma}[Approximation of an intersection]
Let\label{res:modinter} $B$ be a finite intersection of covector spaces
and $u=su_0+tu_1$, where $s,t>0$ and $s+t=1$. For every
$\epsilon>0$ there is a finite intersection $B'\subseteq B$
of covector spaces such that
\begin{equation}\label{eq:intercol}
 r((U(u_0)+B')\cap(U(u_1)+B'),U(u)+B)<\epsilon .
\end{equation}
\end{lemma}
\begin{proof}
First take $B=K(k[1])$ and set
\[
 k_i=k+u_i-u,\quad
 P_i(a)=U(u_i[a]),\quad Q_i(a)=K(k_i[a]),\quad
 P(a)=U(u[a]),\quad Q(a)=K(k[a]).
\]
Then $sk_0+tk_1=k$ and
\[
 r(P_i(a),Q_i(b))=r(P(a),Q(b))=v e^{a-b}
\]
for one $v>0$. The cross values are at most $C e^{a-b}$.
Put $B_*=Q_0(0)\cap Q_1(0)\cap Q(0)$.

Order pairs of subspaces componentwise. Their term
$F(A,B)=r(A,B)$ satisfies
\[
 F(x\wedge y)+F(x\vee y)\le F(x)+F(y).
\]
Indeed the intersections $A_i\cap B_i$ sum into
$(A_1+A_2)\cap(B_1+B_2)$, and one applies modularity, here
inside a common finite interval. Two increasing lists
$x_0,\ldots,x_{p-1}$ and $y_0,\ldots,y_{q-1}$ can thus be
merged without increasing total term. The term $z_m$ at index
$m$ is
\begin{equation}\label{eq:mergedrank}
 \bigvee_{i+j=m}(x_i\wedge y_j)
 =\bigwedge_{i+j=m-1}(x_i\vee y_j),
\end{equation}
using the bottom at index $-1$ and the top at $p,q$,
respectively.
To verify the sorting rule, two chains in a modular
lattice generate a distributive sublattice.
In this setting this
follows directly from \eqref{eq:lowerset}, adjoining the endpoints
of the common finite interval.

In that sublattice ordinary
comparison sorting uses meet and join and gives
\eqref{eq:mergedrank}, as is seen by thresholding in the lattice
of lower sets.
Equivalently the first expression collects every
choice of $p+q-m$ entries by taking their meet.
This
proves the merging inequality.

Choose $0<\eta<1$, integers $k_*,N\ge1$, and set
\[
 y=k_*\eta,\quad n=N+2k_*+1,\quad p=\lceil sn\rceil,\quad
 q=\lceil tn\rceil,\quad a_i=i\eta/s,\quad b_j=j\eta/t .
\]
Use a common upper space $T=P_0(\Lambda)+P_1(\Lambda)+B_*$
with $\Lambda$ above all $a_i,b_j$. Use the first list
\[
 x_i=\left(P_0(a_i)+P_1(a_i-y)+B_*,
          Q_0(a_i)\cap Q_1(a_i+y)\cap T\right),
\]
and the second with $0,1$ interchanged and $a_i$ replaced by
$b_j$. All entries lie in $[B_*,T]^2$. Since $B_*$
lies in both covector spaces and the first component lies
in $T$, subadditivity in the two variables gives
\[
 F(x_i)\le v+Ce^{-y}+Ce^{-y}+ve^{-2y}
 \le v+(v+2C)e^{-y}.
\]
The second list satisfies the same bound.

For $k_*\le m\le n-k_*$ put $a=(m-1)\eta$ and
$M_a=(P_0(a)+B_*)\cap(P_1(a)+B_*)$. We claim
\[
 (z_m)_1\supset P(a)+M_a,\qquad (z_m)_2\subset Q(a+\eta).
\]

For the first use the meet of joins. If $i+j=m-1$ then
$sa_i+tb_j=a$ and at least one of $a_i,b_j$ is at least $a$.
Thus the join contains $M_a$, and the column rule at
$s u_0[a_i]+t u_1[b_j]=u[a]$ puts $P(a)$ there as well.
When the boundary term is $x_m$ alone, its first component
contains $M_a$ since $a_m\ge a$. For $P(a)$ use
\[
 s a_m+t(a_m-y)-a
   =\eta\big(1+t(m/s-k_*)\big)\ge0 .
\]

For the second inclusion use the join of meets. When
$i+j=m$ with both indices internal, apply the covector rule at
$s k_0[a_i]+t k_1[b_j]=k[m\eta]$ on
$P_0(\Lambda)+P_1(\Lambda)$. This suffices on $T$ since
$B_*$ is contained in both covector spaces and in $Q(m\eta)$.
At $i+q=m$ the second component of $x_i$ uses the shifts
$a_i,a_i+y$. Here
\[
 m\eta-s a_i-t(a_i+y)
 =\frac{\eta}{s}(q-tm-stk_*)\ge0
\]
by $q\ge tn$ and $m+k_*\le n$. The other boundary terms
follow by interchanging the lists.

Consequently for some such $a$,
\[
 r(M_a,P(a)+Q(a+\eta))+v e^{-\eta}
 \le\frac{N+2k_*+3}{N}\big(v+(v+2C)e^{-k_*\eta}\big).
\]
Indeed, abbreviating $Q(a+\eta)$ by $Q'$, we have
\[
 F(z_m)\ge r(P(a)+M_a,Q')
 =r(P(a),Q')+r(M_a,P(a)+Q').
\]
There are at least $N$ such indices, whereas the merged
list has length $p+q\le N+2k_*+3$. First choose $\eta$ with
$v(1-e^{-\eta})<\epsilon/3$, then $k_*$ with
$(v+2C)e^{-k_*\eta}<\epsilon/3$, and finally $N$ with
\[
 \frac{2k_*+3}{N}\big(v+(v+2C)e^{-k_*\eta}\big)<\epsilon/3 .
\]
Translating all shifts by $-a$ leaves the relative rank
unchanged. This replaces $B_*$ by
$B'=Q_0(-a)\cap Q_1(-a)\cap Q(-a)\subseteq Q(1)$ since
$a\ge0$. Enlarging the denominator from $P(0)+Q(\eta)$
to $P(0)+Q(1)$ can only decrease the rank.

For general $B$ put $S=U(u_0)+U(u_1)+U(u)$ and $K_R=K(0,-R)$.
Choose $R$ with $r(S\cap K_R,B)<\epsilon/2$ by \eqref{eq:deepzero}.
Apply the single-covector case to $K_R$ with error $\epsilon/2$
and intersect the resulting bottom with $B$ and $K_R$ to obtain
$B'$. For $M=(U(u_0)+B')\cap(U(u_1)+B')$ we have
\[
 M=(M\cap S)+B',\qquad S\cap(U(u)+K_R)=U(u)+(S\cap K_R).
\]
Thus $r(M,U(u)+B)\le r(M,U(u)+K_R)+r(S\cap K_R,B)<\epsilon$,
as required in \eqref{eq:intercol}.
\end{proof}

\paragraph{Splitting at the middle.}
The refinement in Lemma~\ref{res:modinter} gives an exact sum in the original quotient.
\begin{lemma}[Splitting at the midpoint]
For\label{res:modmid} any increment $v$ of an index and any finite intersection $B$
of covector spaces,
\begin{equation}\label{eq:middle}
 U(u)+B=\sum_{\pm}\big((U(u)+B)\cap(U(u\pm v)+B)\big).
\end{equation}
\end{lemma}
\begin{proof}
Write $v=(e,-\beta)$ and $u=(x,c)$. Fix $\eta>0$ and take
$b_i=\beta+(m-i)\eta$, $0\le i\le 2m+1$. Put
\[
 A_i=U(x+e,c-b_i)+B',\quad
 D_i=U(x-e,c+b_i)+B'.
\]

Write $J$ for the right side of \eqref{eq:middle} and
$W=U(u)+B$. Fix $\delta>0$. Intersect the finitely many
refinements of Lemma~\ref{res:modinter} to obtain $B'\subseteq B$
such that $r(A_i\cap D_i,W)<\delta$ for $1\le i\le2m$.
For $i\le m$ we have $A_i\subseteq U(u+v)+B$ and for
$i\ge m$ we have $D_i\subseteq U(u-v)+B$. Thus
\[
 (A_i\cap D_i)\cap W\subseteq J\subseteq W,\qquad
 r(A_i\cap D_i,J)=r(A_i\cap D_i,W)<\delta.
\]
The midpoint of the indices of $A_i,D_{i+1}$ is
$(x,c-\eta/2)$. By nesting and the column rule,
\[
 U(x,c-\eta)\subseteq A_i+D_{i+1}\quad(0\le i\le2m).
\]
For $z\in\bigcap_{i=0}^{2m}(A_i+D_{i+1})$ write
$z=a_i+d_{i+1}$ with $a_i\in A_i$ and $d_{i+1}\in D_{i+1}$.
By nesting, $a_i-a_{i-1}=d_i-d_{i+1}\in A_i\cap D_i$, so
\[
 z=a_0+\sum_{i=1}^{2m}(a_i-a_{i-1})+d_{2m+1}
 \in A_0+\sum_{i=1}^{2m}(A_i\cap D_i)+D_{2m+1}.
\]
Since $B'\subseteq B\subseteq J$, the two end terms
contribute at most $C e^{-m\eta}$ by \eqref{eq:pairval}
summed over the covectors defining $B$. Hence
\[
 r(W,J)\le (1-e^{-\eta})r(U(u),B)+Ce^{-m\eta}+2m\delta .
\]
Here the first term is the rank difference on lowering
$c$ by $\eta$, by simultaneous translation of the column
shifts. Let $\delta\downarrow0$ at fixed $m$, then
$m\to\infty$ and finally $\eta\downarrow0$. Strictness
gives \eqref{eq:middle}.
\end{proof}

By the opposite lattice argument the dual statement holds as
well. In particular, modulo $K_0=K(0,0)$,
\begin{equation}\label{eq:opposite}
 \big((S\cap K(v))+K_0\big)\cap
 \big((S\cap K(-v))+K_0\big)=K_0 .
\end{equation}
Indeed, in the original space the dual middle identity says
\[
 \bigcap_{\pm}\big((S\cap K_0)+(S\cap K(\pm v))\big)
       =S\cap K_0.
\]
Adjoining $K_0$ preserves this intersection because all terms
lie between $S\cap K_0$ and $S$, an interval isomorphic by
modularity to $[K_0,S+K_0]$. In the dual calculation the
indices are $K(y,-d)^\perp$ for columns and $U(x,-c)^\perp$
for covectors. This preserves the exponential formula
\eqref{eq:pairval} and the simultaneous shift invariance.

\paragraph{Infinite rays.}
We now pass from the two endpoints to the two half-lines.
\begin{lemma}[Decomposition along a line]
Work\label{res:modray} in the quotient by $K_0$. For $u=(x,c)$ abbreviate
$H_\xi(b;x,c)$ by $H^+_b(u)$ and $H_{-\xi}(-b;x,c)$ by
$H^-_b(u)$. Then
\begin{equation}\label{eq:raydecomp}
 V(u)=H^+_b(u)+H^-_b(u).
\end{equation}
\end{lemma}
\begin{proof}

To see this, take finitely many times on each ray including
zero and choose $T$ beyond them all.
For each intermediate
time apply \eqref{eq:intercol} to the segment from $u$ to
$u\pm T(\xi,-b)$ with bottom $K_0$.

Choose one common refinement
$B'$ for the finitely many estimates.
Apply Lemma~\ref{res:modmid}
at this finer bottom and project to the quotient by $K_0$.
Let $Z_\pm$ be the two images and $W_\pm$ the respective
finite intersections, so $Z_++Z_-=V(u)$. Choose the errors
in \eqref{eq:intercol} with total less than $\epsilon$. Then
\[
 r(V(u),W_++W_-)\le r(Z_+,W_+)+r(Z_-,W_-)<\epsilon ,
\]
since relative rank over an intersection is bounded by
the sum of the individual relative ranks. The spaces
$W_\pm$ are independent of $\epsilon$.

This proves the finite claim. For either ray let $W_n$ be
decreasing finite intersections in $V(u)$ with ranks tending to
the infimum $\rho$ of the finite ranks. For each required space $W$,
\[
 r(W_n,W)=r(W_n)-r(W_n\cap W)\le r(W_n)-\rho\to0 .
\]
Completeness and strictness identify the limit with the whole
intersection. Passing to both limits proves \eqref{eq:raydecomp}.
\end{proof}

\begin{lemma}[Separation of opposite rays]
For\label{res:modsep} $b>b'$ and any two finite families of base indices,
\begin{equation}\label{eq:sepH}
 \left(\sum_i H^+_b(u_i)\right)\cap
 \left(\sum_j H^-_{b'}(u'_j)\right)=0 .
\end{equation}
\end{lemma}
\begin{proof}

Choose $b'<m<b$ and use $v=T(\xi,-m)$ in
\eqref{eq:opposite}, taking $S$ to be the sum of the column
spaces at time $T$ on all the rays. Put $H=\sum_i H^+_b(u_i)$,
$H'=\sum_j H^-_{b'}(u'_j)$, with $u_i=(x_i,c_i)$ and
$u'_j=(x'_j,c'_j)$. For $U\subseteq S$ we have
$r(U,S\cap K(\pm v))=r(U,K(\pm v))$.
Write $D_\pm$ for the images of $S\cap K(\pm v)$ modulo
$K_0$. By \eqref{eq:opposite}, $D_+\cap D_-=0$.
Subadditivity over an intersection gives
\[
 \begin{aligned}
 r(H\cap H')&\le r(H,D_+)+r(H',D_-)\\
 &\le \sum_i r(U(u_i+T(\xi,-b)),K(v))\\
 &\quad+\sum_j r(U(u'_j-T(\xi,-b')),K(-v)).
 \end{aligned}
\]
The second inequality uses the time-$T$ inclusions and
contraction under projection. In \eqref{eq:pairval} the
spatial translations cancel, giving
\[
 r(H\cap H')\le
 \sum_i e^{c_i+|x_i|^2/2-T(b-m)}
 +\sum_j e^{c'_j+|x'_j|^2/2-T(m-b')}
 \xrightarrow[T\to\infty]{}0 .
\]
Strictness gives \eqref{eq:sepH}.
\end{proof}

Fix $b_0<b$ and choose $b_0<u_1<u_2<b$ with
$r(H^+_{u_1}(a'),H^+_{u_2}(a'))$ arbitrarily small, by
subdividing the interval.
Put $Z=H^+_b(a)\cap V(a')$.
By Lemma~\ref{res:modsep},
$Z+H^+_{u_2}(a')$ meets $H^-_{u_1}(a')$ trivially.

The decomposition at $u_1$ in Lemma~\ref{res:modray} gives
\[
 \begin{aligned}
 r(Z,H^+_{b_0}(a'))&\le r(Z+H^+_{u_2}(a'))-r(H^+_{u_2}(a'))\\
 &\le r(V(a'))-r(H^-_{u_1}(a'))-r(H^+_{u_2}(a'))\\
 &\le r(H^+_{u_1}(a'))-r(H^+_{u_2}(a')) .
 \end{aligned}
\]
Let the last difference tend to zero. Thus $Z\subseteq
H^+_{b_0}(a')$ for every $b_0<b$. For $a'=(x',c')$ and
each fixed $t\ge0$, the spaces $V(x'+t\xi,c'-tb_0)$
decrease to $V(x'+t\xi,c'-tb)$ by nesting and
\eqref{eq:pairval}. Intersecting these inclusions over $t$
gives $Z\subseteq H^+_b(a')$.

This proves the
first comparison.
The shift formula for $H$ follows by the
finite rank observation and approximation by finite intersections.

Finally fix $\eta>0$, $a=(\xi,c-\eta)$. Modularity and
\eqref{eq:raydecomp} give
\[
 H^+_b(a)\subseteq H^+_{b+\eta}(a)+H^+_b(0,c+b).
\]
Indeed $H^+_{b+\eta}(a)\subseteq H^+_b(a)$, so modularity gives
\[
 H^+_b(a)=H^+_{b+\eta}(a)
       +\big(H^+_b(a)\cap H^-_{b+\eta}(a)\big).
\]
At time one the negative ray lies in
$V(0,c-\eta+b+\eta)=V(0,c+b)$. The first comparison therefore
puts the intersection in $H^+_b(0,c+b)$.

Put $J=\bigvee_b H^+_b(0,c+b)\subseteq V(\xi,c)$,
using time one for the inclusion. Iterate from $-n\eta$
to $n\eta$ in increments of $\eta$. The two end terms give
\begin{align*}
 r(V(a),J)&\le r(H^-_{-n\eta}(a))+r(H^+_{n\eta}(a))\\
 &\le e^{c-\eta-n\eta}(1+e^{2|\xi|^2}),
\end{align*}
by evaluating at time one. Let $n\to\infty$ and then
$\eta\downarrow0$. Since $r(V(a))=e^{-\eta}r(V(\xi,c))$,
we obtain
\begin{equation}\label{eq:decomposeV}
 V(\xi,c)=\bigvee_b H_\xi(b;0,c+b).
\end{equation}
This proves the third comparison. At the origin the time-one
bounds and \eqref{eq:raydecomp} give, for $b>0$,
\[
 r(P_\xi(b)),\quad 1-r(P_\xi(-b))
 \ \le\ \exp(|\xi|^2/2-b).
\]
Thus both extreme limits hold and the second moment is finite.
For $b_j\uparrow b$, each $V(t\xi,-tb_j)$ decreases to
$V(t\xi,-tb)$ by its rank formula. Intersecting over $t\ge0$
proves left continuity. The transfer argument of
Section~\ref{sec:matrep} applies to every finite sum on the
right of \eqref{eq:decomposeV} and to its rank supremum.
Only the Euclidean calculation uses the auxiliary negative rays.

\begin{lemma}[Gaussian laws in Euclidean coordinates]
The\label{res:smodgauss} weight law of $P_\xi$ is $N(0,|\xi|^2)$. The joint rank law
of $P_\xi,P_\zeta$ is centered Gaussian with covariance matrix
\[
 \begin{pmatrix}|\xi|^2&\langle\xi,\zeta\rangle\\
 \langle\xi,\zeta\rangle&|\zeta|^2\end{pmatrix},
 \qquad P_\xi\boxplus P_\zeta=P_{\xi+\zeta}.
\]
\end{lemma}
\begin{proof}
For $b_1<\cdots<b_m$ put $H_i=H_\xi(b_i;0,b_i)$. Then
\[
 H_i\cap\sum_{j<i}H_j=H_\xi(b_i;0,b_{i-1})\qquad(i>1).
\]
Indeed the earlier sum lies in $V(0,b_{i-1})$, so the first
comparison gives one inclusion. The right side lies in both
$H_i$ and $H_{i-1}$ by monotonicity. By modularity,
\[
 r\left(\sum H_i\right)
 =e^{b_1}\Pr(X_\xi\ge b_1)
   +\sum_{i=2}^m(e^{b_i}-e^{b_{i-1}})\Pr(X_\xi\ge b_i).
\]
The right side is $\mathbb E M_B(X_\xi)$, where
$B=\{b_1,\ldots,b_m\}$ and
$M_B(x)=\max(\{0\}\cup\{e^b:b\in B,\ b\le x\})$.
Every such maximum is at most $e^x$, and for
$B_n=2^{-n}\Z\cap[-n,n]$ we have $M_{B_n}(x)\uparrow e^x$.
Thus \eqref{eq:decomposeV} and monotone convergence give
\[
 r(V(\xi,0))=\sup_B\mathbb E M_B(X_\xi)
 =\mathbb E e^{X_\xi}=e^{|\xi|^2/2}.
\]
For $t>0$ the definition gives $P_{t\xi}(b)=P_\xi(b/t)$.
Thus $\mathbb E e^{tX_\xi}=e^{t^2|\xi|^2/2}$ for all $t>0$.
Equality of finite moment generating functions on any nonempty
open interval determines the law \cite[Theorem~6]{wichura}.
Hence $X_\xi\sim N(0,|\xi|^2)$.

For the joint law, if $W=P_\xi(a)\cap P_\zeta(b)$, then for
$t\ge0$ the first comparison gives
\[
 W\subset H_\zeta(b;t\xi,-ta)\subset V(t(\xi+\zeta),-t(a+b)).
\]
Hence $P_\xi\boxplus P_\zeta\le P_{\xi+\zeta}$ stepwise by
\eqref{eq:rankadd} and left continuity. Write $R_1,R_2$
for their respective rank functions. By the joint weight law,
\[
 \int_\R(R_2(c)-R_1(c))\,\dd c
 =\mathbb E X_{\xi+\zeta}-\mathbb E X_\xi-\mathbb E X_\zeta=0.
\]
The integrand is nonnegative and left continuous, hence
zero everywhere. Nested steps of the same rank coincide.
Applying the equality to positive multiples gives
\[
 \mathbb E e^{sX_\xi+tX_\zeta}
   =\exp(|s\xi+t\zeta|^2/2)\qquad(s,t>0)
\]
in the joint rank law. For all real $s,t$,
\[
 \mathbb E e^{sX_\xi+tX_\zeta}
 \le(\mathbb E e^{2sX_\xi}\,\mathbb E e^{2tX_\zeta})^{1/2}
 =e^{s^2|\xi|^2+t^2|\zeta|^2}.
\]
On $|s|,|t|\le R$ the complex exponential is dominated by
$e^{R(|X_\xi|+|X_\zeta|)}$, integrable by the preceding bound
summed over the four choices of signs. Expand the exponent on the right as
$s^2|\xi|^2/2+st\langle\xi,\zeta\rangle+t^2|\zeta|^2/2$. Both sides are
entire in each variable. Apply the identity theorem first in
$s$ for each $t>0$, then in $t$ for each complex $s$.
At $s=iu,t=iv$ this gives the characteristic function
$\exp(-|u\xi+v\zeta|^2/2)$ for all real $u,v$, including
the case of singular covariance.
\end{proof}
For disjoint paths the same conclusion about the sum follows
already from the three pairings.

The norms squared of the two
summands are $u,v$, their pairing is zero, and their pairings
with the combined path are $u,v$ respectively.
Its norm squared
is $u+v$, so \eqref{eq:superpair} forces distance zero from the
cone sum.

\subsection{Adjoining an identity block}\label{sec:pure}\label{part:118}
We compute the change in rank on adjoining an identity block to
a shifted matrix. The resulting formula \eqref{eq:cutrule}
will determine intersections of sums in Section~\ref{sec:cutcolumns}.

First allow a height $s>0$ in
\eqref{eq:matrixword}. Multiply shifts by $s$, subtract
$s\log M$, and exponentiate after division by $s$. Auxiliary
positions are measured relative to the two centers. A plain word
is just the tensor with the word at the center. At height zero
use the logarithmic value without division.

\paragraph{Substitution.}
The error in attaching a tensor depends on the increase in half perimeter.
\begin{lemma}[Substitution of weighted tensors]
Let\label{res:modbranch} $T\ne0$ have a selector $i\in[m_*]$ readable at every
position in a nonempty set $S$.
On branch $i$ append a nonzero
weighted tensor $Y_i$.
Use separate factors for the attachments,
even at coincident positions, and a new blank of weight zero
in every inactive factor.

Write $U$ for the resulting tensor,
$D$ for the set of attached positions, and $T'$ for $T$ with
$\mathcal F(Y_i)$ added to the selector weight at one position
in $S$.
Then
\begin{equation}\label{eq:branchcost}
 0\le\mathcal F(U)-\mathcal F(T')
 \le (g(S\cup D)-g(S))\log m_* .
\end{equation}
\end{lemma}
\begin{proof}
Indeed fix the selector counts $\nu_i$ in a power $n$,
and denote the corresponding local restrictions by subscripts
$\nu$. Put
\[
 L_\nu=\mathcal F((T^{\otimes n})_\nu)
                  +\sum_i\nu_i\mathcal F(Y_i)
       =\mathcal F(((T')^{\otimes n})_\nu).
\]
In each attached factor the nonblank positions determine its
active coordinates. Collect them in increasing order and omit
the blanks. This defines a local map onto
\[
 (T^{\otimes n})_\nu\otimes
                  \bigotimes_i Y_i^{\otimes\nu_i}.
\]
Indeed the old selector word is retained. For a given word
the positions occupied by each $Y_i$ are prescribed, so each
tuple in the gathered product comes from a unique tuple before
gathering. The coefficient is unchanged, and deleting blanks of
weight zero preserves the weight. In particular the restrictions
of $U^{\otimes n}$ and $(T')^{\otimes n}$ are nonzero for
exactly the same count lists. On these lists,
\[
 L_\nu\le\mathcal F((U^{\otimes n})_\nu)
\]
by \eqref{eq:weightedinitial} and additivity. In reverse, copy
the selector word from $S$ to $D$ in this product and use
it to reinsert the blanks. The copying inequality gives
\[
 \mathcal F((U^{\otimes n})_\nu)\le
 L_\nu+n(g(S\cup D)-g(S))\log m_* .
\]
For $W\in\{U,T'\}$ let $M_n(W)=\max_\nu\mathcal F((W^{\otimes n})_\nu)$
over nonzero restrictions. Projection and binary addition over
at most $(n+1)^{m_*}$ count lists give
\[
 M_n(W)\le n\mathcal F(W)\le M_n(W)+O(\log(n+1)).
\]
Divide by $n$ and let $n\to\infty$ to obtain \eqref{eq:branchcost}.
\end{proof}

For a column tensor $P(\omega)$ call the value with its
distinguished word paired to a plain word at the same center
its term at zero.
Suppose this term is nonpositive and a disk of radius $R$
contains both the center and all support positions.
Replacing a plain column by $P$ then increases the
logarithmic value by at most $\pi R\log 2$.

At the center the column index determines the indicator of
the chosen column. Use this indicator in Lemma~\ref{res:modbranch}
with $S$ the singleton consisting of the center. Attach the
tensor defining the term at zero on the chosen branch and
the scalar one elsewhere. The corresponding change of
weight is everywhere nonpositive. The attached positions $D$
and the center lie in the same disk, so
\[
 (g_{S\cup D}-g_S)\log 2\le \pi R\log 2
\]
by Proposition~\ref{res:smodperim}. Contract the new plain
index with the old word at the center. This local contraction
preserves weights on the terms it retains. With only one
branch the selector has one value and $\log 1=0$.
The argument for covectors is identical.
In particular
these indices satisfy the first assertion of
Section~\ref{sec:cutcolumns} as $R\to0$.

\paragraph{Dilation.}
Use a family of column tensors of bounded radii, with term at
zero equal to zero and with plain covectors.
For each fixed scale first take an ultralimit
in the underlying family, then shrink all column offsets and
intrinsic weights by a factor $\eta\downarrow0$, keeping the
external shifts fixed.

The resulting matrix function is
independent of $s$.
Indeed at height one each single-entry value
before external shifts is at most one by the preceding contraction
with a single branch.
All fixed matrices are uniformly bounded
by \eqref{eq:exsum}, taking a fixed upper bound for the half
perimeters.

For a fixed matrix write $F_s(\eta)$ for its inner limiting
normalized exponential at height $s$. The normalizing factor
$M^{-1}$ at each finite stage is independent of $\eta$.
Joint convexity in positions and weights, followed by convexity
and monotonicity of the exponential, gives
\[
 F_1((1-t)\eta+t\eta')\le(1-t)F_1(\eta)+tF_1(\eta')
 \qquad(0\le t\le1).
\]
The bound above and nonnegativity give a finite right limit
at zero. Dividing positions and weights by $s$ takes the
external weights $sc_i$ to $c_i$ and the intrinsic scale to
$\eta/s$. Hence by homogeneity
\[
 F_s(\eta)=F_1(\eta/s),\qquad
 \lim_{\eta\downarrow0}F_s(\eta)=F_1(0+)\quad(s>0).
\]
Independent products have the same properties, since their
terms at zero add and a fixed finite union of bounded disks
about the same center is bounded.

For Kronecker products of matrices
the limiting values multiply when shifts are added on pairs.
Indeed the product selectors may be combined or separated by
sending both finite indices throughout the shrinking disks at
vanishing term.
This proves the product assertion also with any
fixed number of plain columns.

\paragraph{Comparison at two heights.}
Let $P$ denote the tensor for a matrix $A$ of $d_0>0$ covectors,
with plain covector words, and $Y$ that for $(A\ \ 1)$, adjoining
plain identity columns of shift zero.
Write $D$ for the latter
identity tensor alone.

Before normalizing, the upper position
holds $k\in[K]$, $K=d_0M$.
Choose $0<h<1$, and keep the
actual column weights $h c_i$ at both heights $h,1$.
Write
$B,B_h$ for the limiting matrix values for $A$ at shifts
$c_i,hc_i$ respectively, and $B^+$ for $(A\ \ 1)$ at the
first shifts extended by zero.
\begin{lemma}[Comparison at two heights]
For\label{res:modheight} the dilated column families above, with $0<h<1$,
\begin{equation}\label{eq:heightcross}
 d_0\le B_h+d_0^{1-h}(B^+-B)^h .
\end{equation}
\end{lemma}
\begin{proof}

Use three positions at heights $0,h,1$ and additional indices
in the disk about zero.
Denote by $\boxdot$ the sum with
separate summand indices at $0,h$ only, keeping the indices at
height one and in the disk common.

Thus $m$ identical summands
add $h\log m$ to the logarithmic value.
Write $P_s$ for the
unnormalized tensor at height $s$.
Write $\widehat P$ for $P_h$
times an independent equality of size $K$ from $h$ to $1$,
and similarly for $Y$.

Pad all additional indices with blanks on common index sets.
Even after adjoining the same further summands to both sides,
we have the comparison
\begin{equation}\label{eq:shearcompare}
 Y_1\boxdot\widehat P\ \text{is an initial coefficient of
 a local image of }\ \widehat Y\boxdot P_1 .
\end{equation}
To verify it, view the two branch coordinates at $0,h$ as
matrix indices, retaining the disk variables and the final $k$
as parameters.

There is a fixed restriction $J$ at zero with
$JY_1=P_1$, $J\widehat Y=\widehat P$, and a contraction $L$
at $h$ with $\widehat Y L=Y_1$ (test equality of the two
indices at $h$). Compute
\[
 \begin{pmatrix}1&0\\ J&-1\end{pmatrix}
 \begin{pmatrix}\widehat Y&0\\0&P_1\end{pmatrix}
 \begin{pmatrix}L&1\\1&0\end{pmatrix}
 =\begin{pmatrix}Y_1&\widehat Y\\0&\widehat P\end{pmatrix}.
\]
Here $J\widehat Y L-P_1=0$ for every fixed choice of the
parameters. Multiply the first block at zero by $z$ and the
first block at $h$ by $z^{-1}$. The two diagonal blocks
are unchanged, and the only other nonzero block is now
$z\widehat Y$. Extend the maps by the identity on any further
summands. The restriction $J$ retains the original column
weights, and $L$ tests equality on indices of weight zero.
Thus every nonzero term before cancellation satisfies the condition
in \eqref{eq:weightedinitial}, proving \eqref{eq:shearcompare}.

Fix $B^+-B<p'<p$ and put $x=\exp(\mathcal F(P_h)/h)/M$.
By the definitions of the limits, eventually
\[
 \exp(\mathcal F(Y_h)/h)/M\le x+p'.
\]
Let $E$ be a scalar on blank positions with logarithmic weight
$h\log(Mp)$ and a fixed upper index. In the $n$th power of
$P_h\boxdot E$ keep exactly $l$ occurrences of $P_h$.
Both ends of the segment $[0,h]$ read the pattern.
Copy it to the disk at a logarithmic increase at most
$n\pi R\log 2$. Sort the tensor factors at each position
by the same pattern and retain the pattern at both ends.
The result is the product of the two powers and an equality
of size $\binom nl$ on $[0,h]$. Thus
\begin{align*}
 n\mathcal F(P_h\boxdot E)+n\pi R\log2
 &\ge h\log\binom nl+l\mathcal F(P_h)+(n-l)h\log(Mp).
\end{align*}
After exponentiating at scale $h$, the largest term on
the right is at least $(Mx+Mp)^n/(n+1)$. Taking $n$th
roots and passing to the limit gives
\[
 \frac{\exp(\mathcal F(P_h\boxdot E)/h)}{M}
 \ge 2^{-\pi R/h}(x+p).
\]
Since $x\to B$ and $R\to0$ at fixed $h$, eventually
$2^{-\pi R/h}(x+p)>x+p'$. Thus
$\mathcal F(Y_h)\le\mathcal F(P_h\boxdot E)$.

Here is the comparison in the presence of an arbitrary further
summand $Z$.
For an attached tensor $A$ at heights $0,h$ and
in the disk, put $T(A)=\widehat A\boxdot Z$.
In $T^\sharp(A)$
use separate disk coordinates for $A$ and $Z$, with blanks
in the unused coordinates.

Write $C_Z(a)$ for the logarithmic value of the sum in which
the first summand retains only the equality of size $K$ from
$h$ to $1$ and its index of weight $a$ at zero.
Set $\lambda=\pi R\log 2$.
Then
\begin{align*}
 \mathcal F(T(A))&\le\mathcal F(T^\sharp(A))
                 \le\mathcal F(T(A))+\lambda,\\
 C_Z(\mathcal F(A))&\le\mathcal F(T^\sharp(A))
                 \le C_Z(\mathcal F(A))+\lambda .
\end{align*}

For the first line, forgetting the separate padding gives the
left inequality.
For the right one, copy the branch binary digit from
$0,h$ to the disk.
Each position can then put its symbol in
the appropriate coordinate and insert the other blank.

For the second line apply \eqref{eq:branchcost} to the base
with attachments $A$ and the scalar one.
In both lines the
increase in half perimeter from the segment $[0,h]$ is at
most $\pi R$.
Since $C_Z$ is increasing, taking $A=Y_h$ and
$A'=P_h\boxdot E$ gives
\[
 \mathcal F(T(A))\le C_Z(\mathcal F(A))+\lambda
 \le C_Z(\mathcal F(A'))+\lambda
 \le\mathcal F(T(A'))+2\lambda .
\]
Here $\widehat{A'}=\widehat P\boxdot\widehat E$ after
permuting the summand indices. The bound is independent of $Z$.

Write $T^{[m]}$ here for $m$ copies of $T$ in the sum $\boxdot$.
Adjoin two copies of $\widehat P$ to $D_1^{[m]}$, an enlargement
by restriction in the reverse direction. Enlarge one $D_1$
to $Y_1$ and use \eqref{eq:shearcompare}. The resulting
$\widehat Y$ can be replaced by $\widehat P\boxdot\widehat E$
at loss $2\lambda$ in logarithmic value. Thus for any
remaining summands $Z$,
\[
 \mathcal F(D_1\boxdot\widehat P\boxdot Z)
 \le \mathcal F((P_1\boxdot\widehat E)\boxdot\widehat P
                   \boxdot Z)+2\lambda .
\]
The second copy can stay in $Z$ throughout.

After $m$ steps
the result is $(P_1\boxdot\widehat E)^{[m]}\boxdot
\widehat P^{[2]}$. With $G=1+\pi R$, \eqref{eq:exsum} gives
\begin{align*}
 m^{h/G} K^{1/G}
 &\le e^{2m\pi R\log(2)/G}
 \left[m^{h/G}\left(e^{\mathcal F(P_1)/G}
       +(Mp)^{h/G}K^{(1-h)/G}\right)\right.\\
 &\hspace{46mm}\left.{}+2e^{\mathcal F(P_h)/G}K^{(1-h)/G}\right].
\end{align*}
A zero matrix is immediate separately. Divide by
$m^{h/G}M^{1/G}$ before taking limits. Since $K=d_0 M$,
the three terms inside the resulting bracket are
\[
 \left(\frac{e^{\mathcal F(P_1)}}{M}\right)^{1/G},
 \quad (p^h d_0^{1-h})^{1/G},\quad
 \frac{2d_0^{(1-h)/G}}{m^{h/G}}
      \left(\frac{e^{\mathcal F(P_h)/h}}{M}\right)^{h/G}.
\]
No power of $M$ remains outside the normalized values.
With $m$ fixed these values tend to $B_h,B$ respectively,
and $G\to1$ in the outer limit. Hence
\[
 d_0\le B_h+p^h d_0^{1-h}+2m^{-h}d_0^{1-h}B^h .
\]

Let $m\to\infty$ at fixed $h>0$, then $p\downarrow B^+-B$,
to get \eqref{eq:heightcross}.
\end{proof}

\paragraph{Eliminating the factor $h$.}
\begin{lemma}[Intersection with the identity block]
For\label{res:smodidentity} the dilated column families of the preceding comparison, let
$B_0$ be the value for $A$ with all external shifts zero.
For a common shift $c_i=c\ge0$ one has $B+d_0-B^+=B_0$.
\end{lemma}
\begin{proof}
The quantity $J=B+d_0-B^+$ is an intersection rank.
By Lemma~\ref{res:modheight} and weighted arithmetic and
geometric means,
\[
 d_0\le B_h+d_0^{1-h}(B^+-B)^h
 \le B_h+(1-h)d_0+h(B^+-B),\qquad hJ\le B_h .
\]
For two systems this intersection rank is supermultiplicative.
Indeed denote the product images of the
original and identity blocks by $X_{ij}$, $i,j\in\{0,1\}$,
where zero denotes the original block. By modularity,
\begin{align*}
 r(X_{00}\cap X_{11})
 &\ge r(X_{00}\cap X_{10})+r(X_{01}\cap X_{11})\\
 &\quad-r((X_{00}+X_{01})\cap(X_{10}+X_{11})) .
\end{align*}
Indeed $X_{00}\cap X_{10}$ and $X_{01}\cap X_{11}$ both
lie in the intersection subtracted on the right, and their
mutual intersection lies in $X_{00}\cap X_{11}$.
Set $Y_j=X_{0j}+X_{1j}$. Grouping the first factor as
the augmented matrix and keeping the second factor fixed gives
\[
 r(Y_0)=B^+B',\qquad r(Y_1)=B^+d_0' .
\]
Subtract these ranks from the sums of the individual ranks
to obtain
\[
 r(X_{00}\cap X_{10})=(B+d_0-B^+)B'=JB',
 \qquad r(X_{01}\cap X_{11})=Jd_0'.
\]
For the subtracted intersection the two spaces have ranks
$B(B')^+$ and $d_0(B')^+$ and their sum $Y_0+Y_1$ has
rank $B^+(B')^+$. Thus the subtracted rank is $J(B')^+$.
Writing $J'=B'+d'_0-(B')^+$ gives
\[
 r(X_{00}\cap X_{11})\ge J\{B'+d'_0-(B')^+\}=JJ'.
\]
Let $J_m$ be the intersection rank for the $m$th tensor
power, with the identity block adjoined after taking powers.
Here $X_{11}$ is precisely the product identity block.
Apply the preceding inequality to the first $m-1$ factors
and the last one, so $J_m\ge J_{m-1}J\ge J^m$. The original
columns have shift $mc$ and the identity columns shift zero.
The product rule for the original matrix at shift $hc$ and
Lemma~\ref{res:modheight} applied to the power give
\[
 hJ^m\le hJ_m\le (B_h)^m=(e^{hc}B_0)^m .
\]
Taking roots for $c\ge0$ gives
\[
 h^{1/m}J\le B_h=e^{hc}B_0 .
\]
Let $m\to\infty$ first and then $h\downarrow0$ to obtain $J\le B_0$.

Conversely write $X_c$ for the original image at shift $c$
and $I_0$ for the identity image at zero. By nesting
$X_0\subseteq X_c$. In the augmented matrix at zero replace
each original column index by the plain index. By domination
and the plain matrix rule,
\[
 d_0=r(I_0)\le r(X_0+I_0)\le
 \operatorname{rank}_{\Q}(A\ \ 1)=d_0 .
\]
Strictness gives $X_0\subseteq I_0$, whence
$B_0=r(X_0)\le r(X_c\cap I_0)=J$. This proves the identity.
\end{proof}

\subsection{Constructing a column for a Gaussian tail}\label{sec:newlabels}\label{part:119}
We construct the column $D(E,b)$ used in Section~\ref{sec:cutcolumns}.
Its value against the plain covector is at least the Gaussian
tail probability $\Pr(\sigma_E Z\ge b)$. Pairing it against the ray
$yE$ gives the complementary upper bound $e^{-yb}$ for $y\ge0$.
Reflect all positions in the
horizontal axis in the definition of the functional.
In this
reflected calculation we construct a covector.

Reflecting back and
transposing interchanges covectors and columns and negates their shifts.
All one-ray computations above apply to the reflected functional
as well.
Write $[P,Q]_s$ for the logarithmic value of a covector $P$
at height $s$ paired with a column $Q$ at zero on their common
word, less $s\log M$, $M=|W_j|$.
Write $tP$ for dilation of all
offsets and intrinsic weights by $t\ge0$.

Fix $E$ with standard deviation $\sigma>0$, $X=\sigma Z$ with
$Z$ standard normal, and $b_0\in\R$. We seek a normalized covector
with one-entry value at least $\Pr(X<b_0)$ on $O$ and at most
$e^{yb_0}$ on $yE$ for every $y\ge0$.

\paragraph{Two columns on a ray.}
We begin with the two-column matrix that compares $E$ to the origin.
\begin{lemma}[Two columns on a Gaussian ray]
With\label{res:modtwo} plain covector, matrix $(1\ \ 1)$ and columns $(aE,\beta)$,
$(O,0)$, $a>0$, the limiting value at height one is
\[
 \mathbb E\max\{e^{aX+\beta},1\}.
\]
\end{lemma}
\begin{proof}
In the representation of Proposition~\ref{res:smodboth} the
single covector gives the rank of $V(0,0)+V(aE,\beta)$.
By \eqref{eq:decomposeV}, the latter summand is generated by
\[
 B_t=H_E((t-\beta)/a;0,t),\qquad t\in\R ,
\]
by changing the ray parameter by the factor $a$. For $t\le0$
we have $B_t\subset V(0,0)$. On a finite mesh starting at zero,
let $s<t$ be consecutive and let $U_s$ be the sum through $s$,
including $V(0,0)$. Since $U_s\subset V(0,s)$, the first
comparison of Section~\ref{sec:matrep} gives
\[
 B_t\cap U_s=H_E((t-\beta)/a;0,s).
\]
Indeed the right side lies in $B_s$ for $s>0$ and in $V(0,0)$
for $s=0$. Thus the rank increment is
$(e^t-e^s)\Pr(aX+\beta\ge t)$. As in Lemma~\ref{res:smodgauss},
the finite sums are expectations of maxima bounded by
$\max(1,e^{aX+\beta})$, increasing to this variable on nested
dyadic meshes exhausting the positive ray. Tonelli's theorem gives
\[
 1+\int_0^\infty e^t\Pr(aX+\beta\ge t)\dd t
 =1+\mathbb E(e^{aX+\beta}-1)_+
 =\mathbb E\max\{e^{aX+\beta},1\}.
\]
\end{proof}

\paragraph{A sum with one distinguished place.}
For $\epsilon>0$ and an integer $\Xi>0$ put
\[
 H=1+\epsilon,\quad C=H\Xi E,\quad Q=\Xi^2\sigma^2/2,\quad
 P=e^Q,\quad u=e^{-\Xi b_0},\quad
 m=1+\lfloor uP/\Xi\rfloor .
\]
Thus $C$ denotes the entire centered word tensor.
Set
$A=[O,C]_H$.
By \eqref{eq:wordquadratic}, $A\to HQ$ and
$[O,0C]_H=0$ since the redundant indices at the center can be
inserted or forgotten there.
At height $H$ use a plain covector on
$W_j^m$ and $m$ columns, with all coefficients one.

Column $i$
uses $O$ at place $i$ and $C$ everywhere else.
Let $W$ be the
logarithmic value less $Hm\log M$ and $N=\lim_{j\to\mathcal U}
\exp(W/H)$.
Then
\begin{equation}\label{eq:oneplace}
 T^m\le u^{m-1}N+(uP+1)^m-m(uP)^{m-1},\qquad
 T=\mathbb E\max\{e^{\Xi(X-b_0)},1\}.
\end{equation}
Take the $m$th power of the test in Lemma~\ref{res:modtwo} with $C$
of weight $H\log u$ and $O$ of weight zero. Its normalized
exponential tends to $T^m$ by homogeneity. A pattern with $r$
occurrences of $O$ has limiting value $(uP)^{m-r}$.
Keep the $m$ patterns with $r=1$ together. In the limit their
sum has value $u^{m-1}N$, since the common weight is
$(m-1)H\log u$ and for fixed $m$ the selector can be copied
throughout the shrinking column disk with error $o_j(1)$.
The remaining terms in \eqref{eq:exsum} contribute at most
\[
 \sum_{r\ne1}\binom mr (uP)^{m-r}
 =(1+uP)^m-m(uP)^{m-1}.
\]

By the normal exponential moment $\mathbb E e^{\Xi(X-b_0)}=uP$,
\[
 T-uP=\mathbb E(1-e^{\Xi(X-b_0)})_+\longrightarrow\Pr(X<b_0)
\]
by dominated convergence. Put $v=uP$. Since $\sigma>0$,
$\log v=\Xi^2\sigma^2/2-\Xi b_0\to\infty$ and
$m/v\le1/\Xi+1/v\to0$. Thus
\[
 0\le (v+1)^m-v^m-mv^{m-1}
 \le v^m(e^{m/v}-1-m/v)=o(mv^{m-1}).
\]
As $T\ge v$, the binomial lower bound in \eqref{eq:oneplace}
gives
\[
 \frac{N}{mP^{m-1}}\ge T-v-
 \frac{(1+v)^m-v^m-mv^{m-1}}{mv^{m-1}} .
\]
Consequently for every fixed $0<\theta<\Pr(X<b_0)$ and
all sufficiently large $\Xi$,
\begin{equation}\label{eq:Wmass}
 N\ge mP^{m-1}\theta,\qquad
 \lim_{j\to\mathcal U}W\ge H(\log m+(m-1)Q+\log\theta).
\end{equation}

\paragraph{Three comparisons.}
Define a covector tensor $D(\omega)$ with selector $i\in[m]$ at its
center, a tuple $z\in W_j^m$ at relative height $\epsilon$ and
$m-1$ copies of $C$ at relative height $-1$. Its coefficient is
\[
 \one_{z_i=\omega}\prod_{k=1}^{m-1} C(z_{\iota_i(k)}),
 \qquad \iota_i:[m-1]\longrightarrow[m]\setminus\{i\}
 \quad\text{increasing}.
\]
Here the other indices of each copy are suppressed, and their
weights and centering constants are added.
Put $L=[D,O]_0$, $B=A+H\log M$. We claim
\begin{align}
 L&\le\epsilon\log m+\epsilon\log M+(m-1)B,\label{eq:auxone}\\
 W+Hm\log M&\le [D,O]_1+\log M+\log m+o_j(1),\label{eq:auxtwo}\\
 [D,(\epsilon/H)C]_1+\log M
 &\le \frac{\epsilon}H mB+
 \frac1H((m-1)B+H\log M)+o_j(1).\label{eq:auxthree}
\end{align}
For \eqref{eq:auxone}, start with $m-1$ ordinary links of value
$B$ and a plain link of length $\epsilon$.
At the tuple position order the $m$ words first as
$(\omega,w_1,\ldots,w_{m-1})$. Tensor with an equality of
size $m$ between zero and $\epsilon$, of value $\epsilon\log m$.
Its upper index $i$ permits the local permutation
\[
 z_i=\omega,\qquad z_{\iota_i(k)}=w_k\quad(1\le k<m).
\]
Forget the upper index and retain the lower one. The resulting
coefficient is precisely that of $D$ paired with $O$ at zero.
The initial value is $(m-1)B+\epsilon\log M+\epsilon\log m$.

For \eqref{eq:auxtwo}, put the selector at height one.
Write $R_j=o_j(1)$ for a radius containing all positions of
$C$ about the lower center, with $\Xi,\epsilon$ fixed.
Copy $i$ to that center and to all these positions. The
convex hull is contained in the sum of the unit segment
and the disk of radius $R_j$, so the increase in value is
at most $(1+\pi R_j)\log m$.
At each lower position send copy $k$ to place $\iota_i(k)$
and insert the plain word at $i$, with blanks at the unused
positions. Keep $i$ at the lower center alone. The result
has value $W+Hm\log M$, whereas the original value before
copying was $[D,O]_1+\log M$.

For \eqref{eq:auxthree}, hold the tuple at height $H$ and the
$m-1$ copies at zero.
Take $0\le t\le1$, put the selector at height $tH$, and
multiply all offsets and intrinsic weights of the distinguished
copy of $C$ at zero by $1-t$. The coefficient array is fixed
throughout, with the redundant indices retained at $t=1$.
At $t=0$ start with $m$ identical links of value $B$ each.
Introduce a free selector at zero by the local map
$1\mapsto\sum_{i=1}^m e_i$. Copy it through the lower disk
at an increase of at most $\pi R_j\log m$. At each position
move factor $i$ to the distinguished place and keep the others
in increasing order. Forget the extra selector indices.
This gives an upper bound $mB+\pi R_j\log m$.

At $t=1$ the distinguished copy is $0C$. Its redundant
indices can be inserted at its center, so its link has value
$H\log M$. The selector and tuple coincide, and the tuple
permutation is local there. The upper bound is now
$(m-1)B+H\log M$. At $t=1/H$ the selector is at height one
and $1-t=\epsilon/H$. Convexity with coefficients
$\epsilon/H,1/H$ gives \eqref{eq:auxthree}.

\paragraph{Normalization and limits.}
Subtract $L$ from the weight of $D$, writing $D^*$ for the result.
A plain link of length $s$ contracted at the center gives
$[D,O]_s\le L$. Thus \eqref{eq:auxtwo} and \eqref{eq:auxone}
bound the same quantity on the two sides,
\[
 W-\log m+o_j(1)
 \le [D,O]_1-(Hm-1)\log M
 \le L-(Hm-1)\log M
 \le \epsilon\log m+(m-1)A .
\]
Here $\epsilon+(m-1)H=Hm-1$. Subtracting the upper
bound for $L$ in \eqref{eq:auxtwo} and its lower bound
in \eqref{eq:auxthree} gives
\begin{align*}
 [D^*,O]_1&\ge W-(m-1)A-H\log m+o_j(1),\\
 [D^*,\epsilon\Xi E]_1
 &\le (m-1+\epsilon/H)A-W+\log m+o_j(1).
\end{align*}
Indeed the right side of \eqref{eq:auxthree} is
\[
 (m-1+\epsilon/H)A+Hm\log M .
\]
The bound $L\ge W-\log m+(Hm-1)\log M+o_j(1)$ therefore
cancels the entire term in $\log M$ after normalization.
In the $j$-limit the first bound is at least $H\log\theta$ by
\eqref{eq:Wmass}, and the second is at most
\[
 \epsilon(Q-\log m)-H\log\theta
 \le\epsilon(\Xi b_0+\log\Xi)-H\log\theta
.\]

For $0<\delta<1$ put $D_\delta=\delta D^*$. Its term at zero
is zero. By convexity in height and homogeneity,
\[
 [D^*,O]_1\le(1-\delta)[D^*,O]_0+\delta[D^*,O]_{1/\delta}
 =[D_\delta,O]_1 .
\]
For $0\le y\le\delta\epsilon\Xi$ put $t=y/(\delta\epsilon\Xi)$.
Since $[D^*,O]_1\le [D^*,O]_0=0$, homogeneity and convexity give
\[
 \begin{aligned}
 [D_\delta,yE]_\delta
 &=\delta[D^*,t\epsilon\Xi E]_1\\
 &\le\delta(1-t)[D^*,O]_1+\delta t[D^*,\epsilon\Xi E]_1\\
 &\le\frac y{\epsilon\Xi}[D^*,\epsilon\Xi E]_1 .
 \end{aligned}
\]
For $S>1$ contraction at the upper center bounds
$[D_\delta,yE]_S$ by $[O,yE]_S$, tending to $y^2\sigma^2/(2S)$.
Interpolate at height one between $\delta$ and $S$. Taking
first the $j$-limit and then $\Xi\to\infty$ bounds the upper
limit by
\[
 \frac{S-1}{S-\delta}yb_0+
 \frac{1-\delta}{S-\delta}\frac{y^2\sigma^2}{2S}.
\]

Let $S\to\infty$, then $\epsilon\downarrow0$ and
$\delta\downarrow0$. The lower bound on the plain test becomes
$\log\theta$, and $\theta$ may increase to $\Pr(X<b_0)$.

Use the same iterated ultralimits for every finite matrix.
The external word $\omega$ of each auxiliary tensor still
ranges over $W_j$. The varying $m$ affects only its internal
indices. For fixed $\epsilon,\Xi$ and finitely many paths,
all the auxiliary radii are at most $\delta(2+\epsilon)$
eventually in $j$. Single entries are bounded by contraction
and the ordinary one-entry calculation.

Hence the matrix rules of Section~\ref{sec:wordcalc} apply.
For the auxiliary columns and plain indices alone, take
the inner limits in $j$, then $\Xi$, then $\epsilon\downarrow0$
with $\delta$ fixed. The undilated radii are eventually
bounded by $3$ for each finite list, and the term at zero
of each normalized tensor is exactly zero before taking limits.
Thus Section~\ref{sec:pure} applies with $\eta=\delta$.
In particular the comparison at any fixed height $s>0$
uses the same inner family, with outer scale $\delta/s$.
Reflect back and put
$b_0=-b$.

Symmetry and continuity give
$\Pr(X<b_0)=\Pr(X\ge b)$.
For domination, replace a plain column by the reflected
$D_\delta$ in any fixed matrix with arbitrary shifts. Its
term at zero vanishes, and reflection preserves the radius.
By the substitution inequality the logarithmic increase after taking the
$j$-limit is at most $\pi\delta(2+\epsilon)\log 2$.
This bound is independent of $\Xi$ and tends to zero as
$\epsilon,\delta\downarrow0$ in the indicated order. It
therefore gives domination for $D(E,b)$, also after passing
to the limit in $\theta$. For finitely many substitutions
sum the bounds before taking limits.

\subsection{Summing columns from unrelated paths}\label{sec:cutcolumns}\label{part:120}
Intersection with a fixed subspace need not distribute over sums.
For the columns of Section~\ref{sec:newlabels}, adjoining the
identity block as in Section~\ref{sec:pure} gives the required
intersection formula even when the paths belong to different chains.
For each fixed finite
coordinate set there is an extension of the matrix function, still with
the shift rules.

Write $V_0(c)$ for the image of $U(O,c)$
modulo $K_0$.
For $E$ of positive standard deviation $\sigma_E$
and $b\in\R$ there is a column index $D(E,b)$ such that
\begin{enumerate}
\item replacing this index by $O$ with the same shift can only
increase every matrix value,
\item for $y\ge0$ its one-entry value at covector $yE$, with both
shifts zero, is at most $e^{-yb}$, and at $O$ it is at least
$\Pr(\sigma_E Z\ge b)$,
\item for any list $D_i$ of these indices or $O$ and rational
$d_0$-covector matrix $A$, denote by $R_c$ the image of the indicated
columns with common shift $c$, modulo $K_0$ in every covector. Then
\begin{equation}\label{eq:cutrule}
 r(R_c+V_0(0)^{d_0})=d_0+(e^c-1)r(R_0)\qquad(c\ge0).
\end{equation}
\end{enumerate}
The third assertion follows from Lemma~\ref{res:smodidentity}
since $r(R_c)=e^c r(R_0)$ and $r(V_0(0)^{d_0})=d_0$.
Only the first two assertions are needed to identify the index.

\begin{lemma}[Identification of the auxiliary column]
Under\label{res:modstep} the domination and one-entry bounds above, the column with shift $c$ is exactly $H_E(b;0,c)$
modulo $K_0$, where $H_E$ uses the ray $tE$ as in
\eqref{eq:infstep}.
\end{lemma}
\begin{proof}
Fix $b_0<m<b$ and $y>0$. Write $D_c$ for the column space and
put $U_c=U(O,c)$, $K=K(yE,-ym)$. Apply the first assertion to
the two-by-two all-ones matrix with columns $D_c,U_c$ and
covectors $K_0,K$.
The diagonal output and the map rule give
\[
 r(D_c+U_c,K_0\cap K)\le r(U_c,K_0\cap K).
\]
Thus $D_c\subseteq U_c+(K_0\cap K)$ by strictness. Using also
the second assertion gives
\[
 D_c\cap K\subseteq (U_c\cap K)+(K_0\cap K),\qquad
 r(D_c,D_c\cap K)\le e^{c-y(b-m)} .
\]
Writing $\overline D_c$ for the image modulo $K_0$, we obtain
\[
 r(\overline D_c,Z_y)\le r(D_c,D_c\cap K)\le e^{c-y(b-m)},
 \qquad Z_y=((U_c\cap K)+K_0)/K_0 .
\]
We show that $r(Z_y,H_E(b_0;0,c))\to0$
as $y\to\infty$.
For each fixed $y$, the constrained image formula of
Section~\ref{sec:matrep} applies with $C=L=1$ and
constraint $K(yE,-ym)$. It transfers both $r(Z_y)$ and
$r(Z_y\cap H_E(b_0;0,c))$ to the Euclidean ray, by taking
the limit over finite intersections in the second rank.

Choose $b_0<u_1<u_2<m$ as in the proof of \eqref{eq:sepH}
with arbitrarily small rank decrease between them.
Use
\eqref{eq:opposite} with $v=y(\xi,-m')$, $u_1<m'<u_2$.
Take $S$ to be the sum of $U_c$ and the two endpoint column
spaces at time $y$ for $H^+_{u_2}(0,c)$ and $H^-_{u_1}(0,c)$.
Since $m'<m$, we have $K(yE,-ym)\subseteq K(yE,-ym')$.
Thus $Z_y$ lies in the image of $S\cap K(v)$.

More explicitly, write $H^\pm_u=H^\pm_u(0,c)$. The estimate
in \eqref{eq:sepH} at time $y$ gives
\[
 r\big((Z_y+H^+_{u_2})\cap H^-_{u_1}\big)
 \le e^{c-y(u_2-m')}+e^{c-y(m'-u_1)} .
\]
Put $A_y=Z_y+H^+_{u_2}\subseteq V_0(c)$. Modularity and
\eqref{eq:raydecomp} give
\[
 \begin{aligned}
 r(Z_y,H^+_{b_0})&\le r(A_y)-r(H^+_{u_2})\\
 &\le r(V_0(c))-r(H^-_{u_1})-r(H^+_{u_2})
        +r(A_y\cap H^-_{u_1})\\
 &\le r(H^+_{u_1})-r(H^+_{u_2})+r(A_y\cap H^-_{u_1}).
 \end{aligned}
\]
Add $r(\overline D_c,Z_y)$ and let $y\to\infty$ at fixed
$u_1,u_2,m'$. The two exponential errors and the error from
$\overline D_c$ vanish. Let the rank difference tend to zero
to obtain $\overline D_c\subseteq H^+_{b_0}$ for every $b_0<b$.
At each fixed ray time the defining spaces decrease to those
at $b$ by \eqref{eq:pairval}, so $\overline D_c\subseteq H_E(b;0,c)$.
Equality follows from
\[
 r(D_c,K_0)=e^c r(D_0,K_0)
 \ge e^c\Pr(\sigma_E Z\ge b)=r(H_E(b;0,c)).
\]
\end{proof}

If $\sigma_E=0$ the step is either
$V_0(c)$ or zero by its rank, so use $O$ or a zero coefficient.

Set
\[
 R_c(t)=\sum_i A_{\cdot i}H_{E_i}(t-\beta_i;0,c),\qquad
 f(t)=r(R_0(t)).
\]
\begin{lemma}[Intersections of shifted sums]
For\label{res:smodlayers} $c'\le c$ and $t\in\R$ the following identities hold.
\begin{align*}
 r(R_c(t))&=e^c f(t),\\
 r(R_c(t)+V_0(c')^{d_0})&=(e^c-e^{c'})f(t)+d_0e^{c'},\\
 R_c(t)\cap V_0(c')^{d_0}&=R_{c'}(t).
\end{align*}
\end{lemma}
\begin{proof}
For $c'\le c$ use the columns of Lemma~\ref{res:modstep}
with plain covectors $(O,0)$. Shifting all columns by $-c$
gives the first equality. For $(A\ \ 1)$ subtract $c'$
from the shifts $(c,c')$ and apply \eqref{eq:cutrule} at $c-c'$.
For the intersection, nesting gives
$R_{c'}(t)\subseteq R_c(t)\cap V_0(c')^{d_0}$. By modularity
the rank of the latter is
\[
 e^cf(t)+d_0e^{c'}-\big((e^c-e^{c'})f(t)+d_0e^{c'}\big)
 =e^{c'}f(t)=r(R_{c'}(t)).
\]
Strictness gives equality.
\end{proof}

For $a>0$ the space defining $N_s(a)$ is
$\bigvee_t R_{at}(t)$ by \eqref{eq:decomposeV} on each separate
ray, changing the parameter from $aE_i$ to $E_i$. For
$t_1<\cdots<t_m$ with $m\ge2$, put $S=\sum_{j<m}R_{at_j}(t_j)$.
By nesting in $t$ and Lemma~\ref{res:smodlayers},
\[
 \begin{aligned}
 R_{at_{m-1}}(t_m)&\subseteq S\cap R_{at_m}(t_m)\\
 &\subseteq V_0(at_{m-1})^{d_0}\cap R_{at_m}(t_m)
 =R_{at_{m-1}}(t_m).
 \end{aligned}
\]
The first inclusion uses only the last summand of $S$.
Induction and modularity give
\[
 r\left(\sum_{j=1}^m R_{at_j}(t_j)\right)
 =e^{at_1}f(t_1)+\sum_{j=2}^m(e^{at_j}-e^{at_{j-1}})f(t_j).
\]
These are lower sums for the decreasing function $f$ with
measure $ae^{at}\dd t$, taking zero beyond $t_m$. Their supremum
is the integral by exhaustion of bounded intervals and mesh
refinement. This proves the following identity without an
assumption of simultaneous Euclidean coordinates.

\paragraph{The logarithmic derivative at zero.}
Let $f(t)$ be the rank in \eqref{matrixJ} before subtraction.
The preceding sum calculation gives
\[
 N_s(a)=\int_\R ae^{at}f(t)\dd t\qquad(a>0).
\]

In particular the integral is finite. Subtracting the contribution
of $d_0\one_{t<0}$ gives
\[
 \frac{N_s(a)-d_0}a
 =\int_\R e^{at}(f(t)-d_0\one_{t<0})\dd t
 \longrightarrow J(s)\qquad(a\downarrow0).
\]
Indeed for $0<a\le1$ the absolute integrand is bounded by
\[
 \one_{t<0}(d_0-f(t))+\one_{t\ge0}e^t f(t).
\]
The first term is integrable by the standard columns in
\eqref{matrixJ} and the second has integral at most $N_s(1)$.
Since $N_s(a)=d_0+aJ(s)+o(a)$ and $d_0>0$,
\[
 d_0L\log(N_s(1/L)/d_0)\longrightarrow J(s).
\]
Combined with Lemma~\ref{res:smodjump}, equation~\eqref{eq:matlim},
this proves \eqref{tensorlink}.
This calculation takes the word limit at fixed $L$ first.

\section{Equality tensors and local tensor values}\label{split:tensorvalues}
We compute the perimeter term needed in Section~\ref{split:paths}. We then amplify the congruences of Section~\ref{sec:model} to compare the tensor value over $\Q$ with the values at finite primes in \eqref{eq:localtensor}.

\subsection{The value of an equality tensor}\label{sec:perimeter}\label{part:121}
We prove the perimeter formula used in Section~\ref{sec:wordcalc}.
The upper bound follows by triangulation. For the lower bound we
pass from the convex hull $K$ to the symmetric polygon $(K-K)/2$.

For any Euclidean comparison functional and nonempty finite
set $S$ of positions we prove
\begin{equation}\label{eq:perim}
 g_F(S)=\frac12\int_0^{2\pi}\max_{p\in S}
           p\cdot(\cos t,\sin t)\dd t .
\end{equation}
The right side is half the perimeter of the convex hull, counting
a segment twice. We include the algebraic argument for the two
inequalities needed to identify this value.

\paragraph{Taking an initial coefficient.}
We use interpolation to pass from local polynomial maps to a coefficient of lowest degree.
\begin{lemma}[Initial coefficient inequality]
Let\label{res:modinitial} $L_v(z)$ be local matrices over $\Q[z,z^{-1}]$. Then
\[
 \left(\bigotimes_v L_v(z)\right)A=z^e B+O(z^{e+1}),\quad
 B\ne0\quad\Longrightarrow\quad F(B)\le F(A).
\]
\end{lemma}
\begin{proof}
Write $C(z)=(\bigotimes_v L_v(z))A$ and
$d=\deg C-e$. The polynomial $z^{-ne}C(z)^{\otimes n}$
has degree at most $nd$ and constant term $B^{\otimes n}$.
Interpolate at $nd+1$ distinct nonzero rational points $z_j$,
absorbing $z_j^{-ne}$ into the coefficients at zero, to get
\[
 B^{\otimes n}=[z^{ne}]C(z)^{\otimes n}
 =\sum_j\lambda_j C(z_j)^{\otimes n}.
\]
Omit zero terms. A nonzero rational multiplier can be
absorbed into the map at one vertex. Hence by \eqref{addF},
\[
 nF(B)\le nF(A)+g_F(y)\lceil\log_2(nd+1)\rceil\log2 ,
\]
where $y$ is the given indexing. For an empty vertex set both
values vanish. Divide by $n$ and let $n\to\infty$.
\end{proof}

\paragraph{Copying a common symbol.}
Write $g_S=g_F(S)$. Grouping repeated positions gives the
same value, since at each such position the diagonal tuple
can be inserted or removed by a local map. Summing out the
extra symbols gives $g_S\le g_{S'}$ for $\varnothing\ne S\subseteq S'$.
For $m>1$ put $b=\lceil n\log_2 m\rceil$. Restricting all
vertices to the same subalphabet, as in Lemma~\ref{res:snetmetric},
gives
\[
 (b-1)g_S\log2\le nF(\Delta_m,S)\le b g_S\log2 .
\]
Thus $F(\Delta_m,S)=g_S\log m$ for any number of vertices,
also for $m=1$ by suppression of singleton indices.
\begin{lemma}[Copying a common symbol]
Suppose\label{res:modcopy} the symbols at all vertices of a nonempty set $S$ determine
the same digit $c\in\{0,\ldots,M-1\}$ on the support of $T$,
each by its own local rule.

For $q\notin S$ let $T'$ append a
copy of $c$ at $q$. We claim
\[
 F(T')+g_S\log M\le F(T)+g_{S\cup\{q\}}\log M.
\]
\end{lemma}
\begin{proof}
If $T=0$, then $T'=0$ and the claim follows from $g_S\le g_{S\cup\{q\}}$.
Assume $T\ne0$.
Here one may also index $S$ by vertices and use their associated
positions. Fix $s_0\in S$, $D=(|S|-1)M$ and rational interpolation
nodes $\lambda_0,\ldots,\lambda_{M-1}$, all distinct. For new
output digits $i_s$ put
\[
 P_{s_0}(X)=\sum_{k=0}^D\lambda_{i_{s_0}}^k X^{D-k},
 \qquad P_s(X)=\ell_{i_s}(X)\quad(s\ne s_0),
\]
where $\ell_i(\lambda_j)=\one_{i=j}$, $\deg\ell_i<M$.
Put $Q=\prod_{s\ne s_0}P_s$ and $P=P_{s_0}Q$.
Since $\deg Q\le (|S|-1)(M-1)\le D$,
\[
 [X^D]P=\sum_{k=0}^D\lambda_{i_{s_0}}^k[X^k]Q
 =Q(\lambda_{i_{s_0}})
 =\prod_{s\ne s_0}\one_{i_s=i_{s_0}} .
\]
For $S=\{s_0\}$ the empty product is $1$.

Let $j$ be the new digit at $q$. Use the multiplier
\[
 \begin{aligned}
 z^{j^2-c^2+2cD}[X^{D+j}]\big\{X^c P(z^{-2c}X)\big\}
 &=z^{j^2-c^2+2cD-2c(D+j-c)}[X^{D+j-c}]P\\
 &=z^{(j-c)^2}[X^{D+j-c}]P .
 \end{aligned}
\]
A coefficient outside the degree range is zero. Thus all
surviving powers are nonnegative, and $z^0$ requires
$j=c$, leaving precisely $[X^D]P$.
Here is a realization by polynomial matrices. Set
$e=M^2+2MD$, $N=2|S|M+1$. The same multiplier times
$z^e$ is
\begin{equation}\label{eq:copydigit}
 z^{(M-j)^2+c(2M+2D-c)}
 [X^{D+j}]\{X^cP(z^{2(M-c)}X)\}.
\end{equation}
Indeed the exponent on the coefficient of $X^{D+j-c}$
in $P$ is
\[
 (M-j)^2+c(2M+2D-c)+2(M-c)(D+j-c)=e+(j-c)^2 .
\]
Use an equality tensor of size $N$ on $S\cup\{q\}$.
For its common index $\rho$ take distinct rational nodes
$x_\rho$ and their Lagrange polynomials $L_\rho$. The local
multipliers, retaining the original symbols, are
\[
 \begin{array}{c|l}
 q & z^{(M-j)^2}[X^{D+j}]L_\rho(X)\\
 s_0 & x_\rho^c z^{c(2M+2D-c)}
               P_{s_0}(z^{2(M-c)}x_\rho)\\
 s\in S\setminus\{s_0\}& P_s(z^{2(M-c)}x_\rho).
 \end{array}
\]
Each occurrence of $c$ is known locally. Since
$c+\deg P\le M-1+2D<N$, summation over $\rho$ recovers
\eqref{eq:copydigit} by interpolation. No degree below $e$
occurs. At an old support point $a$ the coefficient at $e$ is
\[
 T(a)\,\one_{j=c(a)}\prod_{s\in S\setminus\{s_0\}}
                       \one_{i_s=i_{s_0}} .
\]
Thus the equality tensor on $S$ is independent of the copied
digit. For $T^{\otimes n}$ encode the words of length $n$ by
the same bijection with $\{0,\ldots,M^n-1\}$ at each vertex.
Apply the construction once to this alphabet, with
\[
 D_n=(|S|-1)M^n,\qquad N_n=2|S|M^n+1,\qquad
 e_n=M^{2n}+2M^nD_n .
\]
Equality of encoded digits is coordinatewise equality of words.
The coefficient at $e_n$ is therefore $(T')^{\otimes n}$
times equality of size $M^n$ on $S$, and is nonzero since
the old symbols are retained. Lemma~\ref{res:modinitial}
and additivity, after division by $n$, give
\[
 F(T')+g_S\log M\le F(T)+
 g_{S\cup\{q\}}\frac{\log(2|S|M^n+1)}{n}.
\]
Let $n\to\infty$.
\end{proof}

\begin{lemma}[Submodularity of the equality value]
For\label{res:smodsubmod} nonempty finite sets $A,B$ of positions with nonempty
intersection one has
\begin{equation}\label{eq:submodg}
 g_{A\cup B}+g_{A\cap B}\le g_A+g_B
 \qquad(A\cap B\ne\varnothing).
\end{equation}
\end{lemma}
\begin{proof}
Apply Lemma~\ref{res:modcopy} to the binary equality tensor on $A$.
For $\varnothing\ne S\subseteq A$ and $q\notin A$, each
vertex in $S$ reads the common digit. Copying it to $q$
gives binary equality on $A\cup\{q\}$. Dividing by $\log2$ gives
\[
 g_{A\cup\{q\}}-g_A\le g_{S\cup\{q\}}-g_S .
\]
Starting with $S=A\cap B$, adjoin the points of $B\setminus A$
to both sets in the same order and sum the inequalities.
\end{proof}

\paragraph{Triangles and polygons.}
\begin{proposition}[The perimeter formula]
For\label{res:smodperim} every Euclidean comparison functional $F$ and nonempty finite
set $S$ of positions, $g_F(S)$ equals half the perimeter of
$\operatorname{conv}S$, with the convention of \eqref{eq:perim}.
\end{proposition}
\begin{proof}
Take independent edge equalities of size $2k+1$ on a triangle
with edge indices $i,j,l\in\{0,\ldots,2k\}$. At the vertices
seeing $(i,j),(i,l),(j,l)$ respectively use diagonal Laurent
monomials with exponents
\[
 (i+j)^2,\qquad l^2-2il,\qquad -2jl .
\]
Their sum is $(i+j-l)^2$. In the constant coefficient restrict
$i,j$ to $\{0,\ldots,k\}$ at the first vertex. Then $l=i+j$
is always allowed. Each remaining local pair determines
$(i,j)$ uniquely, so permuting the surviving symbols gives
equality of size $(k+1)^2$. By Lemma~\ref{res:modinitial},
\[
 2g_{\{a,b,c\}}\log(k+1)
 \le(|a-b|+|b-c|+|c-a|)\log(2k+1).
\]
Dividing by $\log(k+1)$ and letting $k$ grow bounds the
term per unit logarithm by half the length of the three sides.

The value depends only on the convex hull. Let $V$ be the
vertices of $K=\operatorname{conv}S$. For each $p\in S\setminus V$
choose a random $X_p$ in $V$ with mean $p$, and set $X_p=p$
on $V$. The Euclidean segments agree up to distance zero with
those of Proposition~\ref{res:snetsegments} by uniqueness of
division points. Thus by finite convexity \eqref{tensorconvex},
\[
 g_V\le g_S\le\mathbb E\,g_{\{X_p:p\in S\}}=g_V .
\]
For a point or segment the formula follows directly from
Lemma~\ref{res:snetmetric} and the width calculation below.

Triangulate a convex polygon from one vertex and use
Lemma~\ref{res:smodsubmod} successively.
The intersection of the next triangle's vertex set with the preceding
union of vertex sets consists of the two ends of the common
diagonal. Its full length cancels the two half lengths
from the triangle bounds. For $u_t=(\cos t,\sin t)$ write
$h_K(u)=\max_{p\in K}p\cdot u$. Projection of the two boundary
arcs between extremal points gives
\[
 h_K(u_t)+h_K(-u_t)=\tfrac12\sum_{e}|e\cdot u_t|,
 \qquad \int_0^\pi|e\cdot u_t|\,\dd t=2|e|,
\]
where $e$ runs over the oriented edge vectors, with both
directions counted for a segment. Hence
$\int_0^{2\pi}h_K(u_t)\dd t=\sum_e|e|$.

For the reverse bound write $g_F(K)$ for the value on the
vertices of a polygon $K$. For every vector $v$ the function
$t\mapsto g_F(K+tv)$ is convex on $\mathbb R$ and bounded
above by half the perimeter of $K$, hence constant. This
also holds for points and segments by the distance formula.
We claim that $a_j=g_F(K+[0,jv])$ is concave for integral
$j\ge0$.
Apply \eqref{eq:submodg} to the vertex sets of the translates
indexed by $0,\ldots,j$ and $1,\ldots,j+1$, respectively,
taking the union within each list. Their intersection contains
the list indexed by $1,\ldots,j$, even if distinct translates
have common vertices. Hence
$2a_j\ge a_{j+1}+a_{j-1}$ for $j\ge1$.
The translated copies of any one vertex at $0$ and $jv$
give $a_j\ge j|v|$. Summing the decreasing differences gives
\[
 a_1-a_0\ge (a_j-a_0)/j\quad\Longrightarrow\quad a_1-a_0\ge|v|.
\]
Thus on any sum of segments $g_F$ is at least the sum of the
lengths, which equals half the perimeter by additivity of the
support function.
The centrally symmetric polygon $(K-K)/2$
is a translate of a sum of segments \cite[\S2, (1)]{swanepoel}.

Indeed take one edge vector $e_i$ from each opposite pair.
For a generic unit normal $u$, the maximizing point of
$\sum_i[0,e_i]$ is $\sum_{u\cdot e_i>0}e_i$. As the normal
rotates, the successive changes are the $e_i$ and $-e_i$
in circular order. Thus the two polygons agree up to
translation. Since
\[
 h_{(K-K)/2}(u)=\tfrac12\big(h_K(u)+h_K(-u)\big),
\]
the common half perimeter equals that of $K$.
Now index two lists by $(p,q)\in V\times V$ with positions
$p$ and $-q$, respectively. The midpoints have convex hull
$(K-K)/2$. Convexity \eqref{tensorconvex} gives
\[
 g_F((K-K)/2)\le \tfrac12\{g_F(K)+g_F(-K)\}.
\]
Both terms already satisfy the upper bound by the same half
perimeter, so equality holds for both. This proves
\eqref{eq:perim}.
\end{proof}

\subsection{Valuations of tensors}\label{part:122}
To obtain a local form of \eqref{tensorlink}, we subtract the
$p$-adic valuation of each summand in a tensor decomposition.
Section~\ref{part:124} will bound the resulting difference
$F(T)-F_p(T)$ after summing over primes.

Fix a pointwise minimal $F\in\mathcal K$ as in
Section~\ref{part:106}.
For a finite nonempty list $y$ of plane positions set
\[
 g=g(y)=\half\int_0^{2\pi}\max_v y_v\cdot(\cos t,\sin t)\dd t .
\]

For the positions of \eqref{balT} with $L>0$ we have $g\ge L$.
By Proposition~\ref{res:smodperim}, $g_F(y)=g(y)$ for every
Euclidean comparison functional.
Write $v_p(U)$ for the minimum valuation of its entries,
with $v_p(p)=1$. Suppressing $y$, for $g>0$ and $T\ne0$ put
\begin{align*}
 C_p(T)&=\inf_{T=\sum U_i}g\log\sum_i
        \exp((F(U_i)-v_p(U_i))/g),\\
 C_p^\infty(T)&=\inf_{n\ge1}n^{-1}C_p(T^{\otimes n}),\\
 F_p(T)&=\inf_Z\{C_p^\infty(TZ)-F(Z)\}.
\end{align*}
In the first infimum the $U_i$ are nonzero rational tensors and
the sum is finite. In the last, $Z$ ranges over finite products
of equality tensors on nonempty subsets of vertices, with singleton
factors elsewhere. We include the empty product $1$.

The normalization $v_p(p)=1$ gives
\[
 C_p(pT)=C_p(T)-1,\qquad F_p(pT)=F_p(T)-1.
\]
The first equality follows by scaling every summand in both
directions, the second by passing through the powers. Integral
$T$ gives $F_p(T)\le F(T)$ by a single summand.

For a nonempty finite set $A$, copy the indices of $T$ to
$V\times A$ by setting
\[
 T^{[A]}((x_{v,a})_{v,a})=
 \begin{cases}
 T(x)&x_{v,a}=x_v\ \text{for all }v,a,\\
 0&\text{otherwise}.
 \end{cases}
\]

For a Euclidean
functional $G$, say that $T$ satisfies the inequality at $c$ if
for every nonempty finite $A$ and positions $k_a$,
\begin{equation}\label{eq:copyineq}
 G(T^{[A]},(y_v+k_a)_{v,a})\ge G(T,y)+c\,g(k).
\end{equation}
For an integral nonzero $T$ fix a vertex $+$, let $m_+$ be the
number of its symbols on the support, and suppose
\[
 \max_z\sum_{x:x_+=z}|T(x)|\le e^h .
\]
If \eqref{eq:copyineq} holds at $\log m_+-j_0$, $j_0\ge0$,
for every Euclidean $G$ with $G(T,y)\ge F(T,y)-1$, then
\begin{equation}\label{eq:localtensor}
 \sum_{p\in\mathcal P}\log p\,(F(T)-F_p(T))\le h+j_0 .
\end{equation}
Here $\mathcal P$ is any finite set of primes. We give the
passage from congruences to the infima.

\paragraph{The congruence input.}
Separate the symbol at each vertex as $(x_v,z_v)$, with $z_v$
in an index set of size $m_v$. Suppose that for some ordering
of the vertices the absolute entry is bounded by
\[
 e^h\prod_v P_v(x_v\mid (x_u,z_u)_{u<v}),\qquad
 P_v\ge0,\quad\sum_{x_v}P_v\le1 .
\]

Suppose also that \eqref{eq:copyineq} at $c$ holds whenever
$G(T)\ge F(T)-\epsilon_0$, $\epsilon_0>0$.
The amplification argument below, using the
simultaneous estimate, gives for integral $U_p$ with
$U_p\equiv T\bmod p^{b_p}$, $b_p\ge0$, and
$U_p=0$ or $F(U_p)\le F(T)-\eta$,
\begin{equation}\label{eq:ampcong}
 (1-\alpha)\sum_{p\in\mathcal P}b_p\log p\le h+\log R
\end{equation}
provided $0<\alpha<1$, $\alpha\eta>g\log4$,
$R\in\Z_{\ge1}$ and $\sum_v\log m_v\le c+\log R$.
For \eqref{eq:localtensor} take $z_+$ first, with $x_+$ a
singleton, and use $x_v$ alone at the remaining vertices.
For fixed $z_+$ let $m_j$ be the marginal of $e^{-h}|T|$ on
the first $j$ remaining symbols, with $m_0\le1$ its total mass.
Use $P_+=1$, then $m_1$ and the successive ratios $m_j/m_{j-1}$,
setting a ratio to zero when its denominator vanishes.
The product telescopes on the support. If there are no
remaining vertices, $m_0\le1$ itself gives the bound.

\subsection{Amplifying the congruences}\label{sec:amplify}\label{part:123}
We prove \eqref{eq:ampcong} by applying the simultaneous estimate
of Section~\ref{part:106} to a box of copies of $T$. We contract
the interior indices at their original positions. The number
of remaining indices grows like the boundary of the box, while
the logarithm of the modulus grows like its volume.

\paragraph{The contraction theorem.}
We first establish a contraction principle. A nonzero
tensor $B$ has exterior indices at prescribed positions and
additional indices $(a_b,w_b)\in A\times W$ at nodes $b$ of
a finite set. For each node make a nonempty finite list of
positions $P_b$, copying the whole pair identically onto the list.
Denote the resulting tensor by $\widetilde B$.

If for all lists
\[
 G(\widetilde B)\ge s+\log|W|\sum_b g(P_b),
\]
then for every $\xi>0$ there is $\nu\ge1$ and a nonzero
contraction of $B^{\otimes\nu}$ of value at least $\nu(s-\xi)$.
At node $b$ the contraction chooses a function $u_b:A^\nu\to W^\nu$
and a subset $D_b\subseteq A^\nu$. In formulas the exterior tensor is
\[
 \sum_{a\in\prod_b D_b}
 B^{\otimes\nu}\big((a_b,u_b(a_b))_b,\,\cdot\,\big).
\]
This statement is used for each functional separately. The choices
may depend on the functional.

\subsubsection*{Contraction values and auxiliary symbols}
We express the contraction bound of Section~\ref{sec:amplify}
as a supremum over powers. Write $T$ for $B$, $\mathcal B$ for
the set of nodes and $F$ for $G$.
If the exterior vertex set is empty, adjoin a vertex with
one symbol at an arbitrary position.

This preserves the
hypothesis and conclusion.
Write $R$ for the convex hull
of the exterior positions $y_v$,
$g$ for the half perimeter in \eqref{eq:perim} and $G_0=g(R)$.
If $G_0=0$ put every list at the common point.

Then $s\le0$,
and one nonzero entry gives the required choice with $\nu=1$.
Suppose $G_0>0$.

Allow rational weights $\theta_b(a)$ in place of $\one_{D_b}(a)$,
and call the resulting contraction $T[u,\theta]$. Define
\[
 H_*=\sup_{n\ge1,u,\theta}\frac1n
        F\big(T^{\otimes n}[u,\theta]\big)
\]
over nonzero results. The supremum is finite since the number
of exterior entries at length $n$ is at most $D^n$, where
$D$ is the product of the exterior alphabet sizes. Expanding
in coordinate tensors and using \eqref{addF} gives an upper
bound $G_0(n\log D+\log2)$ before division by $n$.
Write $H_{01}$ for the same supremum with weights in $\{0,1\}$.
Selecting a nonzero slice gives $0\le H_{01}\le H_*$.
Indeed take the $d$th power
of any fixed contraction and partition the words at each node
by the counts of the letters of $A^n$.
On each such class the
product weight is constant.

The resulting sum has at most
$(d+1)^{|\mathcal B||A|^n}$ terms, each a scalar times a
zero-one contraction at length $nd$.
For $Z=T^{\otimes n}[u,\theta]\ne0$ the resulting functions on
$A^{nd}$ apply $u_b$ to each successive word of length $n$.
The subsets are the prescribed classes of counts. Thus
\[
 dF(Z)\le ndH_{01}
 +G_0\big(|\mathcal B||A|^n\log(d+1)+\log2\big).
\]
Let $d\to\infty$ with $n$ fixed. This proves $H_*=H_{01}$,
so it suffices to show $s\le H_*$.

We need functionals $\psi$ on tensors having the same node set
and arbitrary finite index sets there. Exterior indices range in
$R$, sometimes with additional formal indices. Besides exterior
local maps and grouping, allow at each node a map of the form
\begin{equation}\label{eq:nodemap}
 S(a',w')=\sum_{a:f(a)=a'} c(a,w')\,T(a,\kappa(a,w')) .
\end{equation}
The remaining arguments have been suppressed.
For a second map $(f',c',\kappa')$ the composite has first
coordinate $f'\circ f$ and uses, at $(a,w'')$,
\[
 w'=\kappa'(f(a),w''),\qquad
 w=\kappa(a,w'),\qquad c(a,w')c'(f(a),w'')
\]
as intermediate digit, input digit and coefficient. Products
use the paired maps and the product of the coefficients.
Taking both output alphabets to be singletons gives precisely
the weighted contractions.

Require $\psi$ to be nonnegative, additive on
products of nonzero tensors, invariant under grouping, monotone
for these maps, and equal to $F$ on ordinary tensors on $R$.
Require also that $\exp(\psi/G_0)$, assigned zero at the zero tensor,
be subadditive.

On ordinary tensors the last property follows from the sharper
addition estimate
\[
 \exp(F(U+V)/G_0)\le\exp(F(U)/G_0)+\exp(F(V)/G_0)
\]
for nonzero operands and sum.
In the binomial expansion of
$(U+V)^{\otimes d}$ group terms by count $i$.
Their sum at that count contributes at most
$iF(U)+(d-i)F(V)+G_0\log\binom di$ by diagonal selection,
using $g(\text{indices})\le G_0$.

For each count, tensor a fixed ordered product with equality
on the $\binom di$ orderings and permute the factors locally
according to the common index before summing it out. Thus
\[
 \exp\big(dF(U+V)/G_0\big)
 \le 2(d+1)\max_{0\le i\le d}
 \binom di \exp\big((iF(U)+(d-i)F(V))/G_0\big)
\]
by \eqref{addF} on the $d+1$ sums. Bound the maximum by the
binomial sum, take $d$th roots and let $d\to\infty$.
Conversely on any enlarged index set,
the restriction of $\psi$ to ordinary tensors is an algebraic
tensor functional.
The same grouping now bounds the value of
each count using its actual diagonal value and adds at most
$G_0\log(d+1)$ to the maximum.

This gives the original addition
axiom on division by $d$, so \eqref{tensorCAT} is available
also for the extra indices.

\begin{lemma}[Selection with prescribed values]
Fix\label{lem:nodebudget} nonzero tensors $U_i$ and $c_i\ge0$. For every finite product
$P=\prod_i U_i^{m_i}$ suppose
\[
 F(C(P))\le c(P):=\sum_i m_i c_i
 \qquad(C(P)\ne0),
\]
where $C$ ranges over weighted contractions at the nodes followed
by arbitrary linear forms at the extra indices, one per grouped
index, yielding ordinary tensors on $R$. Then there exists a
functional $\psi$ as above with $\psi(U_i)\le c_i$ for every $i$.
\end{lemma}
\begin{proof}
Set $p(0)=0$ and, for $X\ne0$,
\[
 p(X)=\sup_{\substack{P,C\\C(XP)\ne0}}
 \exp\left(\frac{F(C(XP))-c(P)}{G_0}\right),
\]
including the empty product $P=1$. The hypothesis gives $p(1)\le1$.
Selecting a nonzero slice gives $p(X)\ge1$, hence $p(1)=1$.

For fixed $P,C$ use
$C((X+X')P)=C(XP)+C(X'P)$ and the exponential inequality,
with a zero contribution for a vanishing term. Dividing by
$\exp(c(P)/G_0)$ and taking the supremum gives subadditivity.
Composing maps after tensoring them with the identity on $P$
gives monotonicity. An extra index is contracted only after
grouping, so a local map there is absorbed in its linear form.
For an ordinary tensor $Y\ne0$ on $R$,
$C(XYP)=C(XP)Y$ up to grouping, and the left side is nonzero
precisely when $C(XP)\ne0$. Absorbing $U_i$ into $P$ for the
first relation and using multiplicativity of $F$ for the
second gives
\[
 p(XU_i)\le e^{c_i/G_0}p(X),\qquad
 p(XY)=e^{F(Y)/G_0}p(X).
\]

A coordinate indicator is obtained from the unit by local maps
and \eqref{eq:nodemap}. Hence $p(X)\le|\operatorname{supp}X|$
by subadditivity and invariance under nonzero rational scalars.

Consider all functions satisfying these bounds, $p(0)=0$, $p(1)=1$,
the stated invariances, monotonicity, subadditivity and the two
product relations above. They form a nonempty compact convex set
in the topology of pointwise convergence, since all constraints
are closed and affine equalities or inequalities in a product of
compact intervals.

For $A,X\ne0$, select a nonzero entry of $X$ in $AX$ and rescale.
Conversely, expand $X$ in coordinate indicators. These operations give
\[
 p(A)\le p(AX)\le |\operatorname{supp}X|\,p(A).
\]
Thus $p_A(X)=p(AX)/p(A)$ satisfies the same bounds. All other
conditions persist since each allowed map tensors with the identity
on $A$. The translations commute, with $(p_A)_B=p_{AB}$.
For one $A$ apply the fixed point argument of
Section~\ref{sec:tensor} to the continuous map $p\mapsto p_A$.
Fix the resulting eigenvalue $c_A=p(A)$ by retaining the
closed convex subset defined by $p(AX)=c_Ap(X)$ for every $X$.
Each translation $p\mapsto p_B$ preserves this subset since
$p(ABX)=c_Ap(BX)$. Induction gives a common fixed point
for every finite family. Compactness applied to the closed
equations $p(AX)=p(A)p(X)$ gives simultaneous multiplicativity.
Take $\psi=G_0\log p$ on nonzero tensors.
\end{proof}

For a finite nonempty list $P$ let $I_b(P)\log m$ be the
$\psi$-value of a free first index of size $m$ at $b$ copied to
all positions of $P$, all other indices trivial. This is well
defined by comparison of powers with powers of two. The value
depends only on the set of positions.
\begin{align}
 I_b(P)&\ge g(P),&
 0\le I_b(P\cup\{z\})-I_b(P)&\le g(P\cup\{z\})-g(P),\label{eq:Iinc}\\
 |I_b((p_i))-I_b((p_i'))|&\le\sum_i d(p_i,p_i').\notag
\end{align}
For the first inequality sum over the node index.
For monotonicity
sum out the extra copy.
For the upper increment let $z\notin P$. Apply the proof of
Lemma~\ref{res:modcopy} with the binary digit at the node
copied to $P$, leaving the node untouched. All local polynomial
maps in \eqref{eq:copydigit} use only exterior digits.
For each fixed alphabet the initial coefficient argument
of Lemma~\ref{res:modinitial} applies to $\psi$, since
interpolation on $d$ powers costs at most $G_0\log(1+Cd)$
for a fixed degree difference $C$. First let $d\to\infty$.
Using the alphabet of $2^n$ words in the copying calculation gives
\[
 n\log2\big(I_b(P\cup\{z\})+g(P)\big)
 \le n\log2\,I_b(P)+g(P\cup\{z\})\log(2|P|2^n+1).
\]
Divide by $n\log2$ and let $n\to\infty$.

The last bound is the movement estimate with
ordinary equality tensors.
In particular if $P\subset K$ and
$\operatorname{conv} P=K$, $I_b(P)=g(P)$ implies
$I_b(P')\le g(K)$ for every finite list in $K$.

For nonempty compact convex $K_b\subset R$ define
\begin{equation}\label{eq:nodeinf}
 H(K)=\min_\psi\psi(T),\qquad
 I_b(P)\le g(K_b)\quad(P\subset K_b,\ b\in\mathcal B),
\end{equation}
where only the old indices in $R$ occur and lists are finite and
nonempty.
Choose $p_b\in K_b$. In Lemma~\ref{lem:nodebudget} assign
value zero to each binary index at $b$ copied to $p_b$.
For $T$ take the value of the ordinary tensor obtained by
placing the full pairs $(a_b,w_b)$ at $p_b$.
In any product, the first indices of the auxiliary factors
are already known at $p_b$. A local linear map there can
therefore select the prescribed second index of each copy of
$T$, multiply by the joint weight and sum over the first
indices of those copies, retaining the auxiliary digits.
This realizes every weighted contraction and verifies the
hypothesis of the lemma. Thus $I_b(\{p_b\})=0$ and
\eqref{eq:Iinc} gives $I_b(P)\le g(P\cup\{p_b\})\le g(K_b)$
for $P\subset K_b$.
Compactness follows
from the entry bound in the proof of that lemma, valid for every
$\psi$, and closedness of the axioms.
This proves attainment.
We use three properties of this minimum.
\begin{enumerate}
\item $H((R)_b)=H_*$. The lower bound follows by contraction.
For the upper bound prescribe $\psi(T)\le H_*$ and allow
$G_0\log 2$ for each binary index copied to the list of all
$y_v$ at its node. In a product with $k$ such indices fix
their $2^k$ possible values in turn. Each term is an ordinary
contraction with additional indicators. Summation increases
the maximum value by at most $G_0\log(2^k)=kG_0\log 2$.
Apply Lemma~\ref{lem:nodebudget} and \eqref{eq:Iinc}.
\item $H$ decreases under inclusion of the $K_b$. Indeed for
a finite list $P$ in the larger body, adjoin to it an arbitrarily
fine finite net $P_0$ of the smaller one. Then
$I_b(P)\le g(P\cup P_0)+I_b(P_0)-g(P_0)$ by \eqref{eq:Iinc}.
The last two terms have difference tending to zero for a
functional admissible on the smaller body, since support
functions converge uniformly.
\item In the Hausdorff topology $H$ is lower semicontinuous.
Pass to a cluster point $\psi$ of minimizers along a subnet
realizing the lower limit. For $P=(p_1,\dots,p_j)$ in $K_b$
and approximating bodies $K'_b$, choose nearest points
$p'_i\in K'_b$. The corresponding minimizer $\psi'$ satisfies
\[
 I_b^{\psi'}(P)\le g(K'_b)+j\,d_{\rm H}(K'_b,K_b)
\]
by \eqref{eq:Iinc}, where $d_{\rm H}$ is Hausdorff distance.
The limit is admissible and has value the lower limit. Since
$H\ge H_*$, the set $H=H_*$ is closed and contains $(R)_b$.
Hence choose $K$ minimizing $\sum_b g(K_b)$ on this set.
The space of nonempty compact convex subsets of $R$ is compact,
as follows by uniform subsequence selection on their distance
functions. For every $\delta>0$ there is $\theta>0$ such that
\begin{equation}\label{eq:minper}
 K'_b\subset K_b,\quad \sum_b(g(K_b)-g(K'_b))\ge\delta
 \quad\Longrightarrow\quad H(K')\ge H_*+\theta .
\end{equation}
This follows by minimizing over the indicated closed set.
\end{enumerate}

\subsubsection*{Finite polygons and small caps}
We approximate the minimizing bodies in \eqref{eq:nodeinf} from
within. Since the required bound is an upper bound, lower
semicontinuity alone does not suffice. For every $\alpha>0$
there exist finite nonempty $P_b\subset K_b$
such that
\begin{equation}\label{eq:finitepoly}
 H((\operatorname{conv}P_b)_b)\le H_*+\alpha .
\end{equation}
Pick relative interior points $c_b$.
Write $C$ for the value of
$T$ with the whole node pairs placed at these points as exterior
indices.
For $0<\tau<1$ put $K_b^\tau=(1-\tau)K_b+\tau c_b$.
Take finite sets $S_b$ approximating $K_b$ from inside.

For each $b$ take one auxiliary tensor copying a binary first
index at $b$ to the whole list $S_b^\tau$. All its exterior
positions are in $R$. Prescribe the respective upper bounds
\[
 c_T=(1-\tau)H_*+\tau C,\qquad
 c'_b=(1-\tau)g(K_b)\log2 .
\]
In the test of Lemma~\ref{lem:nodebudget} use $n$ copies of
$T$ and $m_b$ copies of the auxiliary tensor at $b$. Fix the
weighted node contractions and keep one exterior slot for each
incidence. The resulting nonzero tensor $U$ has the same entries
whether these slots are placed on $S_b$, at $c_b$, or on
$S_b^\tau$. Denote the first two indexings by $y^0,y^1$.
Then
\[
 F(U,y^0)\le nH_*+\sum_b m_b g(K_b)\log2,\qquad
 F(U,y^1)\le nC .
\]
The first bound uses the minimizing functional for $K$.
For the second, each contraction together with all its binary
copies is a local linear map on the node pairs at $c_b$.
By \eqref{tensorconvex},
\[
 F(U,(1-\tau)y^0+\tau y^1)\le n c_T+\sum_b m_b c'_b .
\]
Grouping coincident positions afterwards preserves this bound.
Thus Lemma~\ref{lem:nodebudget} gives a single $\psi$ with
$\psi(T)\le c_T$ and $I_b(S_b^\tau)\le(1-\tau)g(K_b)$.

For any finite nonempty list $Q$ in $K_b^\tau$,
\eqref{eq:Iinc} and scaling of half perimeter give
\[
 \begin{aligned}
 I_b(Q)&\le I_b(Q\cup S_b^\tau)\\
 &\le I_b(S_b^\tau)+g(K_b^\tau)-g(S_b^\tau)\\
 &\le g(K_b^\tau)+(1-\tau)(g(K_b)-g(S_b)).
 \end{aligned}
\]
The last error tends to zero uniformly in $Q$ as the meshes
tend to zero. A cluster point satisfies all the constraints
of \eqref{eq:nodeinf} for $K^\tau$ and retains the bound on
$\psi(T)$. Hence
\[
 H(K^\tau)\le (1-\tau)H_*+\tau C .
\]
Choose $0<\tau<1$ with $\tau C\le\alpha$. If $K_b$ is not
a singleton, let it contain a relative ball about $c_b$ of
radius $r_b>0$. For each unit vector $u$ parallel to its
affine hull, the support function $h$ satisfies
\[
 h_{K_b^\tau}(u)
 = h_{K_b}(u)-\tau\big(h_{K_b}(u)-c_b\cdot u\big)
 \le h_{K_b}(u)-\tau r_b\le h_{P_b}(u)
\]
for any finite $\tau r_b$-net $P_b\subset K_b$. Separation
within the affine hull gives $K_b^\tau\subseteq\operatorname{conv}P_b$.
For a singleton take $P_b=K_b$. By monotonicity,
$H((\operatorname{conv}P_b)_b)\le H(K^\tau)\le H_*+\alpha$,
which proves
\eqref{eq:finitepoly}.

Fix $\varepsilon>0$.
For every nonsingleton $K_b$ choose a finite
set of exposed points whose convex hull has half perimeter at
least $g(K_b)-\varepsilon$.
By Straszewicz's theorem \cite{straszewicz} and the extreme point
representation \cite[Corollary~18.5.1 and Theorem~18.6]{rockafellar},
$K_b$ is the closed convex hull of its exposed points. Approximate a
finite net in $K_b$ by convex combinations of finitely many such points.
The resulting support functions approximate that of $K_b$ uniformly
on the unit circle.
Choose disjoint open balls about the chosen points
within each body, so small that the sum of their half perimeters
over all nodes is at most $\varepsilon$, leaving at least one
point of each body outside each ball.

For an exposing direction $u_i$ at $x_i$ and its chosen ball
$B_i$, compactness and uniqueness of the maximizer give
\[
 h_{K_b\setminus B_i}(u_i)<x_i\cdot u_i=h_{K_b}(u_i).
\]
The strict inequality persists on an open arc by continuity.
Thus $\Delta_i=g(K_b)-g(K_b\setminus B_i)>0$, taking the
half perimeter of the convex hull for a nonconvex set.
Fix $\gamma_0>0$ below half the least $\Delta_i$ (arbitrary
if there are no balls).

Enlarge the sets $P_b$ of \eqref{eq:finitepoly} by these points,
a point outside each ball at the corresponding node, and enough
points to ensure $g(P_b)\ge g(K_b)-\gamma_0$. The upper bound
\eqref{eq:finitepoly} persists. Call the points in each ball a
cap $C_i$ at node $b(i)$. Write $P_b^*$ for the union of the
caps at $b$, taking the singleton itself if $K_b$ is a singleton.
Since $P_b\setminus C_i\subset K_b\setminus B_i$ we have
$g(P_b)-g(P_b\setminus C_i)\ge\Delta_i-\gamma_0\ge\gamma_0$.
The sets $P_b^*$
contain all the chosen exposed points. Thus
\[
 \sum_i g(C_i)\le\varepsilon,\quad
 g(P_b)-g(P_b^*)\le\varepsilon,\quad
 \Gamma_i:=g(P_{b(i)})-g(P_{b(i)}\setminus C_i)\ge\gamma_0 .
\]

The order of choice is important. First fix the exposed
points, balls and $\gamma_0$. After $\alpha$ has been chosen
apply \eqref{eq:finitepoly} and enlarge the resulting polygons
as above. At any node with all its points marked, the segment
lists below still contain every marked point as an initial
endpoint, since each individual ball omits a point of the list.

At node $b=b(i)$ take all directed segments
$(x_j,y_j)\in C_i\times(P_b\setminus C_i)$ of length $d_j$.
Write $u(t)=(\cos t,\sin t)$ and let $\Omega_j$ be the directions
$t\in[0,2\pi)$ in which $x_j,y_j$ maximize the projection onto
$u(t)$ on $P_b,P_b\setminus C_i$, respectively. Ties have measure
zero. Thus
\[
\gamma_j=\tfrac12\int_{\Omega_j}(x_j-y_j)\cdot u(t)\dd t\ge0,
 \qquad\sum_{j\in i}\gamma_j=\Gamma_i .
\]
Replace the cap points
by the list of $x_j(t_j)=(1-t_j)x_j+t_jy_j$ at their node,
retaining all unmarked points, and call the resulting lists
$P_b(t)$.
For $0\le t_j\le1$,
\begin{equation}\label{eq:caploss}
 0\le L(t):=\sum_b(g(P_b)-g(P_b(t)))\le\sum_j t_j\gamma_j .
\end{equation}
Indeed the new hull is contained in the old one. Outside
the finitely many tie directions, an unmarked maximizer is
retained. Otherwise the unique old maximizer is in a unique
cap, and the maximizing point outside this cap determines $j$.
In this direction
\[
 h_{P_b}(u)-h_{P_b(t)}(u)\le t_j(x_j-y_j)\cdot u .
\]
Only the position $x_j(t_j)$ is used, even if $y_j$
also belongs to a cap. Integration gives \eqref{eq:caploss}.

\subsubsection*{An auxiliary contraction}
We use the polygonal approximations of Section~\ref{sec:amplify}
to construct a contraction with auxiliary factors on directed
segments. The bound \eqref{eq:Ycost} separates their contribution
from that of $T^{\otimes N}$.

Assume, for constants $\kappa\ge0$ and $E$, that
\begin{equation}\label{eq:capprice}
 H((\operatorname{conv}P_b(t))_b)\ge E+\kappa L(t)
 \qquad(0\le t_j\le1).
\end{equation}
For every $\eta>0$ and positive integer $q$ we construct
$N\in q\Z_{>0}$ and a nonzero tensor $Y$. At node $b$ an index
$l_b\in[L]$ specifies a weighted contraction of $T^{\otimes N}$.
Copy $l_b$ to the unmarked points of $P_b$.

For each directed segment at that node include a factor
$\eta_j(l_b,c_j,m_j)$ with external indices $c_j\in[D_j]$ at
$x_j$ and $m_j\in[M]$ at $y_j$.
Sum over all $(l_b)_b$.
Writing
\[
 B_P=\sum_b g(P_b),\qquad
 C_Y=B_P\log L+\sum_j d_j\log M ,
\]
we claim that the choices can be made so that
\begin{align}
 F(Y)&\ge C_Y+N(E-\eta),\label{eq:Ycost}\\
 \Gamma_i\log L+\sum_{j\in i}d_j\log(M/D_j)
    &\ge N\kappa\Gamma_i\qquad\text{for every cap }i .
 \label{eq:Ygain}
\end{align}

First, uniformly over $\psi$ agreeing with $F$ on $R$ and all $t$,
for sufficiently large $\lambda\ge\kappa$ one has
\begin{equation}\label{eq:penalty}
 \psi(T)+\lambda\sum_b\{I_b(P_b(t))-g(P_b(t))\}
       \ge E+\kappa L(t)-\eta/3 .
\end{equation}
Otherwise take violating pairs $(\psi_\lambda,t_\lambda)$
along $\lambda\to\infty$ and pass to a convergent subnet by
compactness on the old positions and compactness of the parameter
cube. Since $\psi_\lambda(T)\ge0$ and $L$ is bounded, the sum
of the nonnegative excesses is $O(1/\lambda)$. For fixed lists
$I_b$ is continuous in $\psi$ by evaluation at the binary copy.
The movement bound in \eqref{eq:Iinc} gives continuity also
when the lists vary with $t$. Hence at the limit $(\psi,t)$,
\[
 I_b(P_b(t))=g(P_b(t))\quad\text{for every }b,\qquad
 \psi(T)\le E+\kappa L(t)-\eta/3 .
\]
Adjoining the positions of any finite list in the corresponding
hull leaves $g$ unchanged, so \eqref{eq:Iinc} gives admissibility
in \eqref{eq:nodeinf}. This contradicts \eqref{eq:capprice}.

Choose $\lambda=\log L_0$ with $L_0$ integral. For a large
integer $M_0$ put
\[
 D_{j0}=\left\lfloor M_0
     \exp((\lambda-\kappa)\gamma_j/d_j)\right\rfloor .
\]
Adjoin one new index $z_j$ per segment. Form a product $U$ of
$T$, node indices of size $L_0$ copied at the unmarked points and
the corresponding $z_j$, and ordinary equalities of sizes
$D_{j0}$ from $x_j$ to $z_j$ and $M_0$ from $z_j$ to $y_j$.
Use independent indices for all these factors. Write $Q_b$
for the list of unmarked positions and the $z_j$ at $b$. Since
$\psi$ agrees with $F$ on $R$, the distance between the old
positions is Euclidean. For any extension $\psi$, put
\[
 a_j=d(x_j,z_j),\qquad b_j=d(z_j,y_j),\qquad
 t_j=\frac{a_j}{a_j+b_j}.
\]
Here $a_j+b_j\ge d_j>0$ since the initial and final points
lie in disjoint sets. The segment in $R$ remains a segment
in the extended metric. Hence
\[
 d(z_j,x_j(t_j))^2\le
 t_j(1-t_j)((a_j+b_j)^2-d_j^2)
\]
by \eqref{tensorCAT}. Consequently, uniformly in these indices,
\begin{align*}
 a_j\log D_{j0}+b_j\log M_0
 &\ge d_j\log M_0+(\lambda-\kappa)t_j\gamma_j\\
 &\quad+\lambda d(z_j,x_j(t_j))-o(1)
 \qquad(M_0\to\infty).
\end{align*}
Indeed put $v=a_j+b_j-d_j\ge0$ and
$A=\log M_0-\lambda/2-2/M_0>0$ for large $M_0$.
The distance is at most $v/2+\sqrt{d_jv/2}$.
Since $a_j=t_j(d_j+v)$ and $\gamma_j\ge0$, we have
\[
 \begin{aligned}
 \log(D_{j0}/M_0)&\ge(\lambda-\kappa)\gamma_j/d_j-2/M_0,\\
 a_j\log(D_{j0}/M_0)&\ge
 (\lambda-\kappa)t_j\gamma_j-2(d_j+v)/M_0 .
 \end{aligned}
\]
The first bound uses $\log(1-1/M_0)\ge-2/M_0$.
Completing the square gives
$\lambda\sqrt{d_jv/2}-Av\le\lambda^2d_j/(8A)$.
Thus the loss is at most $2d_j/M_0+\lambda^2d_j/(8A)$,
independently of the extension.
By additivity on products and the movement bound,
\[
 \begin{aligned}
 \psi(U)&=\psi(T)+\lambda\sum_b I_b(Q_b)
              +\sum_j(a_j\log D_{j0}+b_j\log M_0),\\
 \sum_b I_b(Q_b)&\ge\sum_b I_b(P_b(t))-
                         \sum_jd(z_j,x_j(t_j)).
 \end{aligned}
\]
The distance terms cancel. Apply \eqref{eq:penalty} to the
restriction of $\psi$ to the old positions and use
$\sum_b g(P_b(t))=B_P-L(t)$ to obtain
\[
 \begin{aligned}
 \psi(U)-B_P\lambda-\sum_jd_j\log M_0
 &\ge E-\eta/3+(\lambda-\kappa)
       \left(\sum_jt_j\gamma_j-L(t)\right)-o(1)\\
 &\ge E-2\eta/3
 \end{aligned}
\]
by \eqref{eq:caploss} and $\lambda\ge\kappa$, for sufficiently
large $M_0$.
Put $b_*=B_P\lambda+\sum_j d_j\log M_0+E-\eta$.
If $b_*<0$, a nonzero coordinate slice at $N=q$ suffices
by nonnegativity. Otherwise suppose every nonzero contraction
of $U^{\otimes qk}$ has value below $qkb_*$ for every $k\ge1$,
allowing weighted node contractions and arbitrary linear forms
at the grouped extra indices. The empty product has value zero.
Lemma~\ref{lem:nodebudget} applied to $U^{\otimes q}$ with
bound $qb_*$ then gives an extension satisfying
\[
 q(b_*+\eta/3)\le q\psi(U)=\psi(U^{\otimes q})\le qb_*,
\]
a contradiction. Thus some $N\in q\Z_{>0}$ admits a nonzero
contraction of value at least $Nb_*$.
At $b$ the grouped first index is $(a_b,l_b)$, where
$a_b$ belongs to $T^{\otimes N}$ and $l_b\in[L_0]^N$.
Fixing $l_b$ in the node map therefore specifies a weighted
contraction of $T^{\otimes N}$ at $b$. The grouped index at
$z_j$ consists exactly of $(l_b,c_j,m_j)$, so its linear form
gives the coefficients $\eta_j(l_b,c_j,m_j)$. With
$L=L_0^N$, $M=M_0^N$, $D_j=D_{j0}^N$, we have
$Nb_*=C_Y+N(E-\eta)$, proving \eqref{eq:Ycost}. Also
\[
 \sum_{j\in i}d_j\log(D_j/M)
 \le N(\lambda-\kappa)\sum_{j\in i}\gamma_j
 =N(\lambda-\kappa)\Gamma_i .
\]
Since $\log L=N\lambda$, this is \eqref{eq:Ygain}.

\subsubsection*{Recovering the copied tensor}
We combine the contraction in \eqref{eq:Ycost} with a further
power of $T$. The unused covectors give identical factors of
value $C_Y$, which cancel in \eqref{eq:copycancel}.

If there are no nodes, then $T$ is unchanged by copying and
$s\le F(T)$ gives the assertion with $\nu=1$. Otherwise
$A,W$ are nonempty since $T\ne0$. Take
$N=qn$ and $T_0=T^{\otimes n}$. Its node index sets are
$A_0=A^n$, $W_0=W^n$. Put $a=|A_0|$. Suppose
\begin{equation}\label{eq:capthreshold}
 N\kappa\Gamma_i\ge G_0\log a\qquad\text{for every }i.
\end{equation}
Write $P$ in $H(P)$ for the tuple of hulls of $P_b$. We claim
\begin{align}
 F(\widetilde T_0)+F(Y)
 &\le (N+n)H(P)+ C_Y+B_P\log|W_0| \notag\\
 &\quad +(1+|\mathcal B|)\varepsilon\log a+
       \#\{\text{caps}\}\,G_0\log 2 .\label{eq:copycancel}
\end{align}
The tilde copies the pairs of $T_0$ at the lists $P_b$.

For each covector $r\in A_0$ use an independent set of ordinary
equality tensors, one with symbol $l_{br}\in[L]$ on $P_b$
for every $b$, and one with symbol $m_{jr}\in[M]$ between
$x_j$ and $y_j$ for every $j$. Each covector has value $C_Y$.
The following construction uses the covectors as exterior indices.
All sums over internal indices are ordinary tensor contractions.

Let $S_b\subset A_0$. Sum over $a_b\in S_b$, $w_b\in W_0$,
with the corresponding slice of $T_0$. Copy $w_b$ to $P_b$.
Use $l_{b,a_b}$ to select the weighted contraction of
$T^{\otimes N}$ at $b$ as in $Y$. Retain all the copies of
$l_{br}$ and $m_{jr}$, and record $a_b$ only at singleton
bodies. The first index of $T^{\otimes N}$ is summed out at
every node. The resulting tensor $Z_\varnothing(S)$ satisfies
\begin{equation}\label{eq:rowinitial}
 F(Z_\varnothing(S))\le (N+n)H(P)+B_P\log|W_0|+aC_Y .
\end{equation}
Indeed in the minimizing $\psi$ for $P$ take the product of
$T^{\otimes N}T_0$ with node indices
$(w_b,(l_{br})_r)$ copied to $P_b$. At each singleton body
adjoin also a first index $a'_b\in A_0$ copied to its unique
point. This factor has value zero by \eqref{eq:nodeinf}.
In \eqref{eq:nodemap}
the first input consists of the two first indices and these
indices.

Write $u$ for the first index of $T^{\otimes N}$ at this node
and $(f_l,\theta_l)$ for the corresponding weighted contractions.
In \eqref{eq:nodemap} the second index selected in the product
and the coefficient are respectively
\[
 \big(f_{l_{b,a_b}}(u),w_b\big),\qquad
\theta_{l_{b,a_b}}(u)\one_{a_b\in S_b}\chi_b,
 \qquad
 \chi_b=
 \begin{cases}
 \one_{a'_b=a_b}&\text{at a singleton body},\\
 1&\text{otherwise}.
 \end{cases}
\]
The node map has singleton output alphabets. The exterior
copies survive the sums over $u,a_b$ and the auxiliary
indices. This uses $a$ auxiliary indices
of size $L$ and one of size $|W_0|$ at each body. Tensoring
the ordinary $m$ equalities adds $a\sum_j d_j\log M$, giving
\eqref{eq:rowinitial}.

Activate a set $H$ of caps by the following rule, defining
$Z_H(S)$.
At a cap $C_i$ of node $b$ record $a_b$ at all its
points.
Omit the $l$ index for covector $a_b$. At $x_j$, $j\in i$,
replace $m_{j,a_b}$ by $c_j$ and multiply the coefficient by
$\eta_j(l_{b,a_b},c_j,m_{j,a_b})$. Retain $m_{j,a_b}$ at $y_j$.
All other covectors and unmarked data remain unchanged.
At
coincident positions group the indices, keeping the separate
roles of the incidences.
An omitted coordinate can always be padded
with a fixed symbol.

We prove by induction on $H$ that the upper bound
\eqref{eq:rowinitial} increases by at most
\[
 \sum_{i\in H}(g(C_i)\log a+G_0\log2)
\]
uniformly in $S$.
Suppose $i\notin H$ and write $b=b(i)$.
For a provisional activation use a free common covector $r$ on $C_i$
in place of $a_b$ at this cap only.
At each point of $C_i$ use the supplied $r$ to omit $l_{br}$.
At an initial endpoint $x_j$ use its value before omission to
apply $\eta_j(l_{br},c_j,m_{jr})$. All three input symbols
are available there, and the terminal symbol at $y_j$ is
unchanged. Summing over $r$ therefore takes a single local
image of $Z_H(S)$ times an equality of size $a$ on $C_i$.

It contributes at most the old bound plus $g(C_i)\log a$.
Write $Z^{(r)}(S)$ for the provisional term with $r$ fixed,
including the constant output $r$ at the marked points.
For $S^{(r)}$ obtained by deleting $r$ from $S_b$ we have
\[
 Z_{H\cup\{i\}}(S)=
 \sum_r Z^{(r)}(S)-\sum_r Z^{(r)}(S^{(r)}).
\]
Indeed the difference of the two indicators in the sum over
$a_b$ is $\one_{a_b\in S_b}\one_{a_b=r}$.
The first sum is the single local image just constructed.
Only the second sum requires an estimate for $a$ summands.

In $Z_H(S^{(r)})$ the $b$-data of covector $r$ split off
as the equality on $P_b$ and the segment equalities at this
node. Indeed $a_b\ne r$, including at every previously
activated cap of this node. At other nodes selections may
still equal $r$, but the equality indices for those nodes
are independent. After provisional activation the value
of the separated factor drops by at least
\[
 \Gamma_i\log L+\sum_{j\in i}d_j\log(M/D_j).
\]
In fact the remaining $l$ copies are needed on
$P_b\setminus C_i$ and at the $y_j$ for $j\in i$, already
in that set.
The tensor $\eta_j$ can now be applied at $y_j$
using the local $l$ and $m$ indices and sending $c_j$ to
$x_j$ by an equality of size $D_j$.

All other covectors are unchanged. Let $U_H$ denote the
inductive upper bound and put
$\Delta_i=\Gamma_i\log L+\sum_{j\in i}d_j\log(M/D_j)$.
For each nonzero excluded term, additivity on the separated
product before activation and monotonicity afterwards give
\[
 F(Z^{(r)}(S^{(r)}))\le U_H-\Delta_i,\qquad
 \Delta_i\ge N\kappa\Gamma_i\ge G_0\log a
\]
by \eqref{eq:Ygain} and \eqref{eq:capthreshold}. Write
$\Phi(Z)=\exp(F(Z)/G_0)$ for $Z\ne0$, $\Phi(0)=0$. Then
\[
 \Phi\left(\sum_r Z^{(r)}(S^{(r)})\right)
 \le a\exp((U_H-\Delta_i)/G_0)\le e^{U_H/G_0}.
\]
The first sum has $\Phi$ at most
$\exp((U_H+g(C_i)\log a)/G_0)$. Since negation preserves
$\Phi$, subtraction gives the bound
$U_H+g(C_i)\log a+G_0\log2$ for the nonzero result.

With every cap active and $S_b=A_0$, the first index $a_b$ is
visible on $P_b^*$.
Copy it to all of $P_b$ by the digit
inequality of Section~\ref{sec:perimeter} with an increase of at most
$\sum_b(g(P_b)-g(P_b^*))\log a$.

The same inequality allows
copying to any additional incidence inside the hull at zero
value.
Now permute the covectors locally at each node so that $a_b$
is always the first covector, doing the same at both ends of each
segment of that node.

The tensor factors exactly as
$\widetilde T_0$, $Y$ and $a-1$ independent covectors of value
$C_Y$ each.
To see this, for fixed $(a_b,w_b)_b$ the first
covector alone enters the weighted contraction and the $\eta_j$,
and the remaining sums along the first index are unrestricted equalities.

The product is nonzero, so the tensor before copying was
nonzero as well. Subtract $(a-1)C_Y$ and use
\[
 \left(\sum_i g(C_i)+\sum_b\big(g(P_b)-g(P_b^*)\big)\right)
 \log a\le(1+|\mathcal B|)\varepsilon\log a .
\]
This proves \eqref{eq:copycancel}.

\subsubsection*{Order of the parameters}
We choose the integer $q$ before the polygonal approximation
so that the perimeter estimate \eqref{eq:minper} and the bounds
for the contractions hold simultaneously.

For fixed $\varepsilon$ and caps chosen as above set
$c=G_0(1+\log|A|)/\gamma_0$. Apply \eqref{eq:minper} with
$\delta=\varepsilon/c$, obtaining $\theta$. Take $q$ so large
that $c\sum_b g(K_b)/q\le\theta$ and put
\[
 \kappa=c/q,\quad \alpha=\eta=\varepsilon/(2q+1),
 \qquad E=H_*-\kappa\delta .
\]

Choose the finite polygons at this $\alpha$, retaining the
previously chosen balls.
Then \eqref{eq:capprice} follows from the two bounds
\[
 \begin{aligned}
 L(t)\le\delta&\ \Longrightarrow\ E+\kappa L(t)\le H_*,\\
 L(t)>\delta&\ \Longrightarrow\
 \sum_b\big(g(K_b)-g(P_b(t))\big)\ge L(t)>\delta,\\
 &\hspace{29mm}
 E+\kappa L(t)\le H_*+\theta .
 \end{aligned}
\]
Indeed $P_b(t)\subset K_b$ by convexity, and
$\kappa L(t)\le(c/q)\sum_b g(K_b)\le\theta$. Apply
\eqref{eq:minper} in the second case.

Condition \eqref{eq:capthreshold} follows from
$q\kappa\Gamma_i\ge G_0\log|A|$.
For every $h\ge1$ replace $(N,n,Y)$ by $(hN,hn,Y^{\otimes h})$
and $(L,M,D_j)$ by $(L^h,M^h,D_j^h)$. Grouping the indices
preserves the contraction form. Both sides of \eqref{eq:Ycost},
\eqref{eq:Ygain} and \eqref{eq:capthreshold} scale by $h$.
The number of caps stays fixed, so their term in
\eqref{eq:copycancel} divided by $hn$ tends to zero.

By hypothesis on the copies,
$F(\widetilde T_0)\ge ns+B_P\log|W_0|$.
Insert this, \eqref{eq:Ycost} and \eqref{eq:finitepoly} into
\eqref{eq:copycancel}, divide by $n$ and let $n$ tend to infinity.
The result is
\begin{align*}
 s&\le(q+1)(H_*+\alpha)-q(E-\eta)
                 +(1+|\mathcal B|)\varepsilon\log|A|\\
  &=H_*+\varepsilon\big(2+(1+|\mathcal B|)\log|A|\big).
\end{align*}

Let $\varepsilon\downarrow0$. This finishes the contraction
proof.

\subsubsection*{Application of the contraction theorem}
We now apply the contraction theorem of Section~\ref{sec:amplify}
to a box of copies of $T$. The contraction reduces the support
while preserving the congruences needed in Section~\ref{part:106}.

\paragraph{The box.}
Write $d=|V|$, $X_v,Z_v$ for the two index sets,
$|Z_v|=m_v$. Put $M=m+1$, $B_0=M^d$ and place copies of $T$
at sites $t\in\{0,\dots,m\}^V$, translating each indexing by
$Y_t=\sum_v t_v y_v$. For each $b\in\{0,\dots,m-1\}^V$ group
the $d$ indices
\[
 (t,v)=(b+\mathbf 1-e_v,v)
 \qquad\text{at their common position}\qquad P_b^0=Y_{b+\mathbf 1}.
\]
Use these as internal nodes. At each
take $A=(\prod_v X_v)\times[R]$, $W=\prod_v Z_v$, ignoring the
extra symbol of $[R]$ in the product defining $B$. There are
\[
 \phi=d(M^d-m^d)\le d^2 B_0/M
\]
exterior indices at positions $Y_t+y_v$. Write $Y$ for this
exterior indexing. Notice that the tensor before contraction
is nonzero since its individual site indices are independent.

For a functional satisfying \eqref{eq:copyineq}, the contraction
theorem applies with $s=B_0 G(T,y)$.
Indeed after copying at
the internal nodes, take as a common copy index $a$ a choice
of one point $p_{b,a_b}$ in each list $P_b$.

At each site
repeat each exterior index on all these choices at its old
position, and each internal index at the selected position in
its own list.
Grouped by position, these extra repetitions do
not affect the value.

At each internal occurrence the extra $[R]$ symbol is
independent of the entry of $T$. Regrouping the copies thus
gives the product of the copied site tensors and one equality
of size $R$ at each list, of total extra value
$(\log R)\sum_b g(P_b)$.
After subtracting $Y_t$ at each site, the mean position over
sites for the pair $(v,a)$ is
\[
 y_v+k_a,\qquad k_a=B_0^{-1}\sum_b(p_{b,a_b}-P_b^0).
\]
A common translation of all indices leaves the value unchanged,
since the value is convex in the translation by \eqref{tensorconvex}
and bounded by moving all indices to one of them.
For every unit vector $u$, the independent choices in $a$ give
\[
 B_0\max_a k_a\cdot u
 =\sum_b\big(\max_{p\in P_b}p\cdot u-P_b^0\cdot u\big).
\]
Integrate over the circle with factor $1/2$. The linear
terms disappear, so $B_0g(k)=\sum_b g(P_b)$.
Convexity and \eqref{eq:copyineq} give
\[
 G(\widetilde B)\ge B_0G(T,y)+(c+\log R)\sum_b g(P_b)
 \ge B_0G(T,y)+\log|W|\sum_b g(P_b).
\]
This proves the claimed application.

Every allowed contraction $A_\nu$ is integral and satisfies
\begin{equation}\label{eq:boxsize}
 \|A_\nu\|_\infty\le \exp\{\nu B_0(h+\log R)\}.
\end{equation}
Indeed order $V$ by the conditional factors in the hypothesis,
numbering them by $j(v)$.
Order the nodes by increasing
$\sum_v j(v)b_v$.
At the site $b+\mathbf 1-e_v$ a predecessor
$u$ uses either an exterior index or node $b+e_u-e_v$, strictly
earlier.

Fix the exterior data. At node $b$ write $x_{v,i}$ for the
$i$th symbol at vertex $v$ and $q_b$ for the word in $[R]^\nu$.
For fixed earlier choices the conditioning data $H_{v,i}$
at the indicated sites are fixed. The assigned $Z_v$ words at
$b$ enter only later conditional factors. Thus
\[
 \sum_{((x_{v,i}),q_b)\in D_b}
 \prod_{v,i}P_v(x_{v,i}\mid H_{v,i})
 \le R^\nu\prod_{v,i}\sum_{x\in X_v}P_v(x\mid H_{v,i})
 \le R^\nu .
\]
Discard the exterior factors, which are at most one. Summing
the internal nodes in reverse order bounds each absolute entry by
$e^{\nu B_0h}R^{\nu m^d}$, proving \eqref{eq:boxsize}.

\paragraph{The new representatives.}
Put $f=F(T,y)$, $\sigma=\sum_p b_p\log p$ over the given primes.
If all $U_p=0$, a nonzero entry of $T$ is divisible by the product
of these prime powers, so $\sigma\le h$.
Otherwise $f\ge\eta$.
For one prime put $U=U_p$ and $E=T-U$.

In a contraction of power
$l$ expand $T=U+E$ at each of the $lB_0$ occurrences.
Keep just
terms with at least $\alpha lB_0$ choices of $U$.
In a discarded term the number of $E$ factors is strictly
greater than $(1-\alpha)lB_0$. All contraction coefficients
are integral. Hence the discarded sum is divisible entrywise
by $p^{b_p\lfloor(1-\alpha)lB_0\rfloor}$, also when $U=0$.

Let $H_p=\max(1,\|U\|_\infty,\|E\|_\infty)$ and let
$A_{\rm int}=(\prod_v X_v)\times[R]$. The absolute value of
a retained entry is at most
\[
 2^{lB_0}|A_{\rm int}|^{lm^d}H_p^{lB_0}.
\]
Indeed each internal choice determines the corresponding
$W$ word. The bound is uniform in the contraction, and the
maximum over the fixed set of primes is still exponential in $l$.

We bound its value when nonzero. At a site group choices by the
number $j$ of $U$ factors. Before contracting, each group is a
linear image of the product of $U^{\otimes j}E^{\otimes(l-j)}$
and the equality tensor on $\binom lj$ symbols, by permuting
the factors according to the common symbol. Its value is at most
\[
 j(f-\eta)+(l-j)(f+g\log2)+g\log\binom lj ,
\]
since $F(E)\le f+g\log2$ when $E\ne0$. Omit zero contributions.
Contraction is a local linear map because all indices of each
node have the same position. There are at most $(l+1)^{B_0}$
count vectors. Their sum therefore has value at most
\begin{equation}\label{eq:boxvalue}
 lB_0(f+g\log4-\alpha\eta)+g(Y)B_0\log(l+1).
\end{equation}

For clarity, if $S_1,\ldots,S_J$ have the same exterior
indexing, apply \eqref{addF} to the $J^k$ ordered products
in $(\sum_i S_i)^{\otimes k}$. For a nonzero sum this gives
\[
 F\left(\sum_i S_i\right)
 \le \max_i F(S_i)+g(Y)\frac{\lceil k\log_2 J\rceil\log 2}{k}.
\]
Let $k\to\infty$ and use $J\le(l+1)^{B_0}$. This also covers
$g(Y)=0$.

\paragraph{Uniformity and choice of scales.}
Suppose $(1-\alpha)\sigma>h+\log R$. Choose
$0<\epsilon<\epsilon_0$ with $8\epsilon<\alpha\eta-g\log4$.
By minimality and compactness there are finitely many upper
tests $G(l)\le F(l)+\delta$ defining a compact neighborhood
$\mathcal K_0$ in $\mathcal K$ on which $G(T,y)>f-\epsilon$.
Indeed, in the closed set $G(T,y)\le f-\epsilon$ the
conditions $G(l)\le F(l)$ for all $l$ have empty intersection
by minimality. Scale each test into the unit disk by homogeneity.
The closed conditions $G(l)\le F(l)+1/j$ for all such $l$ and
$j\ge1$ still have empty intersection there. Compactness gives a
finite subfamily. Take $\delta$ equal to the least of its
tolerances, or $1$ if none are needed. Set
\[
 \rho=1+\sum_v|y_v|,\quad a_0=1+\sum_v\log|X_v\times Z_v|,
 \qquad \kappa=\epsilon/(d^2\rho a_0).
\]

Take $C$ in the simultaneous estimate for these tests and $\kappa$,
then choose $M$ so large that
\[
 M\{(1-\alpha)\sigma-h-\log R\}>|C|d^2a_0+\sigma .
\]
The distinction between these two choices is essential.

For each $G\in\mathcal K_0$ apply the contraction theorem with
$\xi=\epsilon B_0$. The copy hypothesis holds since
$\epsilon<\epsilon_0$. We obtain a nonzero contraction $A_G$
of power $\nu_G$ satisfying
\[
 \nu_G^{-1}G(A_G,Y)\ge B_0(G(T,y)-\epsilon)
 >B_0(f-2\epsilon).
\]
The strict inequality on the normalized contraction value persists
on an open neighborhood. From a finite subcover choose contractions
$A_1,\ldots,A_r$ of powers $\nu_1,\ldots,\nu_r$. For any common
multiple $\nu$ replace $A_i$ by $A_i^{\otimes(\nu/\nu_i)}$.
Additivity on tensor products preserves the normalized values throughout
the corresponding neighborhoods.

Products of contractions are allowed by concatenating their
words, subsets and functions.
Let $A$ be the direct sum of the
$r$ resulting tensors, with a common block index at every exterior
index.
Write $I_i(A)$ for its exterior index sets. For $t_0=1/(M\rho)$
and $\nu\ge r$ we have
\[
 |Y_t+y_v|\le M\sum_u |y_u|<t_0^{-1},\qquad
 \sum_i\log|I_i(A)|
 \le\phi\{\log r+\nu(a_0-1)\}\le\phi\nu a_0=:N .
\]
Restriction to a block gives
\[
 G(A,t_0Y)\ge t_0\nu B_0(f-2\epsilon)
 \qquad(G\in\mathcal K_0).
\]

In $A^{\otimes n}$ the blocks correspond to $r^n$ words, each
a contraction with $l=n\nu$. Use the new representatives on
each block, extended by zero. The same modulus works on every
block. Distinct block words have disjoint support, so the
maximum entry bound is unchanged by summation. In particular
one may take the exponent $H$ of Section~\ref{part:106} to be
\[
 \nu\left(B_0\log(2\max_p H_p)+m^d\log|A_{\rm int}|\right)
\]
independently of $n$. The sum estimate following
\eqref{eq:boxvalue} contributes at most $g(Y)n\log r$ in the
unscaled value.
Take $\nu$ so large that $g(Y)\log(l+1)\le\epsilon l$ for
$l\ge\nu$. Since $r\le\nu$, taking $l=\nu$ in this choice
also gives $g(Y)n\log r\le\epsilon n\nu$. Hence
\[
 g(Y)\{B_0\log(l+1)+n\log r\}\le 2\epsilon lB_0
 \qquad(l=n\nu).
\]
By \eqref{eq:boxvalue} the value at $t_0Y$ is at most
\[
 n t_0\nu B_0(f+g\log4-\alpha\eta+2\epsilon)
\]
for every nonzero representative. The direct sum has maximum
entry equal to the largest block maximum. Moreover
\[
 |C|nN\le n\nu B_0 |C|d^2a_0/M,\qquad
 \sigma\le n\nu B_0\sigma/M
\]
since $d\ge1$. Adding these bounds and using \eqref{eq:boxsize}
and the choice of $M$ gives
\[
 \log\|A^{\otimes n}\|_\infty+CnN
 \le (1-\alpha)n\nu B_0\sigma-\sigma
 \le \lfloor(1-\alpha)n\nu B_0\rfloor\sigma .
\]
Use the simultaneous estimate with exponents
$b_p\lfloor(1-\alpha)n\nu B_0\rfloor$, lower bound
$v_0=t_0\nu B_0(f-2\epsilon)$ and
$s=t_0\nu B_0(f+g\log4-\alpha\eta+2\epsilon)$.
All data except the exponents and representatives are now fixed
as $n$ varies. Since
\[
 \kappa N=\frac{\epsilon\phi\nu}{d^2\rho}
 \le\epsilon t_0\nu B_0,
\]
division by $t_0\nu B_0$ gives
\[
 f-3\epsilon\le\max(0,f+g\log4-\alpha\eta+2\epsilon),
\]
contradicting $f\ge\eta$ and the choice of $\epsilon$.
This proves \eqref{eq:ampcong}.

\subsection{From one congruence to the regularized value}\label{part:124}
We use \eqref{eq:ampcong} from Section~\ref{sec:amplify} to prove
\eqref{eq:localtensor}. We first pass from $C_p(T)$ to
$C_p^\infty(T)$ by taking powers, then remove the auxiliary
equality tensors in the definition of $F_p(T)$.

\begin{lemma}[Regularization of the congruence bound]
Let\label{res:smodvaluation} $F$ be pointwise minimal in $\mathcal K$ and $T\ne0$ integral
with $g>0$. Suppose the conditional bounds of Section~\ref{part:122}
hold with $h,m_v$, and that every Euclidean $G$ with
$G(T)\ge F(T)-1$ satisfies \eqref{eq:copyineq}
at $c=\sum_v\log m_v-j_0$, $j_0\ge0$. For every finite prime set
$\mathcal P$,
\[
 \sum_{p\in\mathcal P}(\log p)\big(F(T)-C_p^\infty(T)\big)
 \le h+j_0 .
\]
\end{lemma}
\begin{proof}
For integral $T\ne0$ put $a_n=C_p(T^{\otimes n})$. Products
of decompositions give $a_{m+n}\le a_m+a_n$, since valuations
and $F$ add on tensor products. In any decomposition of
$T^{\otimes n}$ some summand has valuation at most $nv_p(T)$.
Hence $-nv_p(T)\le a_n\le nF(T)$, so $C_p^\infty(T)$ is finite.
Given $\epsilon>0$, choose
$k$ with $a_k/k<C_p^\infty(T)+\epsilon$. Writing $n=lk+r$,
$0\le r<k$, and taking $a_0=0$, we have
\[
 a_n\le l a_k+a_r<n(C_p^\infty(T)+\epsilon)
\]
for all sufficiently large $n$. Choose a decomposition with
value below the last bound.
Put
\[
 b=\max\{0,\lceil n(F(T)-C_p^\infty(T)-\epsilon)-\eta\rceil\}.
\]
If $b=0$ take the zero representative.

Otherwise put $U=\sum_{v_p(U_i)<b}U_i$. Entrywise,
\[
 T^{\otimes n}-U\in p^b\Z_{(p)},\qquad U\in\Z_{(p)},
\]
even if some retained summands have negative valuation.
For any nonzero sum,
\[
 F\left(\sum U_i\right)\le g\log\sum_i e^{F(U_i)/g}.
\]
Indeed group the $\ell$th power by multiplicities
$\nu=(\nu_i)$, using an equality tensor on the permutations
in each group. Binary addition over polynomially many groups gives
\[
 \begin{aligned}
 \ell F\left(\sum_i U_i\right)
 &\le\max_{\sum_i\nu_i=\ell}
 \left(\sum_i\nu_iF(U_i)+g\log\binom{\ell}{(\nu_i)}\right)
 +O(\log\ell)\\
 &\le\ell g\log\sum_i e^{F(U_i)/g}+O(\log\ell)
 \end{aligned}
\]
by the multinomial theorem. Divide by $\ell$ and pass to the limit.
If $U\ne0$, then $v_p(U_i)\le b-1$ on the retained set, so
\[
 \begin{aligned}
 F(U)&\le b-1+g\log\sum_i e^{(F(U_i)-v_p(U_i))/g}\\
 &< b-1+n(C_p^\infty(T)+\epsilon)\le nF(T)-\eta .
 \end{aligned}
\]
Choose an integer $d>0$ prime to $p$ with $dU$ integral,
and $d'>0$ with $dd'\equiv1\bmod p^b$. Then
\[
 dd'U-T^{\otimes n}
 =(dd'-1)U+(U-T^{\otimes n})
 \in p^b\Z_{(p)}\cap\Z=p^b\Z
\]
entrywise. Applying a scalar and its inverse at one vertex gives
$F(dd'U)=F(U)$ for $U\ne0$. When $U=0$ the congruence itself
suffices.

For $T^{\otimes n}$ multiply the conditional factors in each
coordinate to obtain $nh$ and sizes $m_v^n$. We have
\[
 \begin{aligned}
 G(T^{\otimes n})\ge F(T^{\otimes n})-n
 &\iff G(T)\ge F(T)-1,\\
 (T^{\otimes n})^{[A]}&=(T^{[A]})^{\otimes n}.
 \end{aligned}
\]
Thus \eqref{eq:copyineq} holds at $c=n(\sum_v\log m_v-j_0)$,
and $R=\lceil e^{nj_0}\rceil$ gives
$\sum_v\log m_v^n\le c+\log R$ in \eqref{eq:ampcong}.
Take $\eta$ fixed with $\alpha\eta>g\log4$, and $n$ large
simultaneously for the finitely many primes. We get
\[
 (1-\alpha)\sum_p\log p\left(F(T)-C_p^\infty(T)-
 \epsilon-\eta/n\right)\le h+j_0+n^{-1}\log 2
\]
where $p\in\mathcal P$. Send $n$ to infinity, then $\epsilon$
and $\alpha$ to zero.
\end{proof}

\paragraph{Removing the auxiliary equality tensors.}
For an equality tensor on a nonempty subset of vertices assign
its free symbol of size $m$ to the earliest vertex in that subset.
All later occurrences are determined, so the value $h$ is zero.
It contributes $\log m$ to $c$, by the equality tensor formula
for Euclidean functionals.

Indeed the convex hull of the copied
positions is the Minkowski sum of the two convex hulls, and the
integral of the support function is additive.
Unused symbols outside each equality subset are rank-one factors and may be restricted to one symbol.

A factor on the empty
subset carries no constraint and is rank one.
Products are handled
in the same ordering.
In particular $G(Z)=F(Z)$ for every
Euclidean $G$. Thus Lemma~\ref{res:smodvaluation} applies to
$TZ$ with the same $h,j_0$.

Taking $T$ trivial and $\mathcal P=\{p\}$ gives
$F(Z)\le C_p^\infty(Z)$. The reverse inequality follows
from integrality by the single summand decomposition.
For arbitrary $Z_p$ at the finitely many primes put $Z=\prod_p Z_p$.
Tensor a decomposition of $(TZ_p)^{\otimes n}$ with the
$n$th power of the product of the remaining factors.
Each factor is integral, so no minimum valuation decreases.
Taking infima and dividing by $n$ gives in the limit
\[
 C_p^\infty(TZ)-F(Z)\le C_p^\infty(TZ_p)-F(Z_p).
\]
Consequently
\[
 \sum_{p\in\mathcal P}(\log p)
 \big(F(T)+F(Z_p)-C_p^\infty(TZ_p)\big)\le h+j_0 .
\]
For a single prime this bounds the supremum over $Z_p$,
so $F_p(T)>-\infty$. For a finite set take the suprema
independently to obtain \eqref{eq:localtensor}.

\paragraph{Rules for the local value.}
First $C_p(T)\ge-v_p(T)$, since some summand has valuation
at most $v_p(T)$ and $F$ is nonnegative.
Thus the subadditive
limit defining $C_p^\infty$ is finite.
In \eqref{eq:copyineq}
one can always take $c=0$ by retaining one copy at every
vertex with the same $a$ and summing out all other copies.

Translation of all positions preserves the value.
Hence
\eqref{eq:localtensor} with $j_0=\log m_+$ and a single prime
gives finiteness of $F_p$ on integral tensors.
Clearing
denominators extends this to rational tensors, since multiplication
by a nonzero scalar $r$ subtracts $v_p(r)$ from all three values.

Write $C=C_p^\infty$.
Taking products of decompositions
and then passing to powers gives $C(ST)\le C(S)+C(T)$,
and passage to the subsequence of multiples of $m$ gives
$C(T^{\otimes m})=m C(T)$.
Also $C(Z)=F(Z)$ for the auxiliary
products.

The same product inequality holds for $F_p$ by
multiplying the auxiliaries.
In computing the infimum for $F_p(T)$
we may require a prescribed auxiliary factor, since adjoining
it cannot increase the difference.
Consequently
\[
 F_p(TZ)=F_p(T)+F(Z),\qquad
 F_p(T^{\otimes m})=mF_p(T).
\]

For the second identity require auxiliary products of the
form $Z^{\otimes m}$, cofinal by divisibility. Integral local
linear maps cannot increase any value on nonzero outputs.
Indeed they cannot decrease the minimum valuation of a summand,
and they commute with powers and with adjoining auxiliaries.

We claim for $V=C,F_p$ and nonzero sums, omitting zero terms,
\begin{equation}\label{eq:psumcost}
 \exp(V(\textstyle\sum_i S_i)/g)\le\sum_i\exp(V(S_i)/g).
\end{equation}
For $C_p$ concatenate the lists of summands.

To pass to $C$, expand the $m$th power and group by multiplicities
$m_i$. Each group is an integral local image of the product
of the powers and an equality tensor of size $\binom m{(m_i)}$
on all vertices. Its common index specifies a permutation of the factors.
Its $C_p$ value is therefore at most
\[
 \sum_{i:m_i>0} C_p(S_i^{\otimes m_i})+g\log\binom m{(m_i)}
 \le \sum_i m_i C(S_i)+o(m)+g\log\binom m{(m_i)}.
\]
Indeed for every $\delta>0$ there is a constant $B_\delta$,
common to the finite list, with
\[
 0\le C_p(S_i^{\otimes k})-kC(S_i)
 \le B_\delta+\delta k\qquad(k\ge1).
\]
Use convergence for large $k$, then take the maximum over
the remaining pairs $(i,k)$. The total remainder for $h$
summands is at most $hB_\delta+\delta m$. Thus
\[
 \exp\left(\frac{C_p((\sum_i S_i)^{\otimes m})}g\right)
 \le e^{(hB_\delta+\delta m)/g}
 \left(\sum_i e^{C(S_i)/g}\right)^m
\]
by the multinomial theorem. Take $m$th roots and let
$m\to\infty$, then $\delta\downarrow0$.

For each $i$ choose $Z_i$ within $\delta$ of the infimum
for $F_p(S_i)$. With $Z=\prod_i Z_i$ one has
$C(S_i Z)-F(Z)\le F_p(S_i)+\delta$ by subadditivity.
Apply the result for $C$ to $\sum_i S_i Z$, divide by
$\exp(F(Z)/g)$ and let $\delta\downarrow0$ to obtain
\eqref{eq:psumcost}.

An initial nonzero Laurent coefficient of an integral local
family of maps also cannot increase $F_p$.
If the initial
degree is $e$, its $m$th power is the coefficient of degree
$me$ in the powered output.
At each vertex first collect the
matrix coefficients of the powered local map by total degree.

There are $O(m+1)$ choices per vertex, and every coefficient
matrix is integral.
Apply \eqref{eq:psumcost} to the resulting
polynomial number of local images and divide by $m$.
This argument avoids division by interpolation denominators.

Use the same weighted supremum as for $F$ and denote it by
$\mathcal F_p$.
It is finite by the power identity and projection
onto types.
The rules for powers, products with an upper
inequality, and \eqref{eq:psumcost} persist.

In detail, a joint type selects a local restriction of the
product of its marginal types, and the two weights add. This
gives the upper product inequality. To prove the power identity,
fix $q\ge1$ and a nonzero type restriction $U=T^{\otimes m}|_\tau$
of weight $h$. Repeat it $r$ times with $q\mid r$, and group
the $mr$ letters into $n=mr/q$ words of length $q$.
The restriction to each resulting word type is a local
restriction of that type in $(T^{\otimes q})^{\otimes n}$,
of weight $rh$. There are at most $(n+1)^{\sum_v |I_v|^q}$
types for alphabets $I_v$. By \eqref{eq:psumcost},
\[
 r(F_p(U)+h)\le n\mathcal F_p(T^{\otimes q})
       +g\Big(\sum_v |I_v|^q\Big)\log(n+1).
\]
Divide by $mr$, let $r\to\infty$ through multiples of $q$
and take the supremum over $m,\tau$. This gives the reverse
inequality $\mathcal F_p(T^{\otimes q})\ge q\mathcal F_p(T)$.
For a sum with common weights fix a nonzero type restriction
$U$ of $(\sum_i S_i)^{\otimes n}$ of total weight $h$ and
repeat it $r$ times. For each ordered pattern
$(i_1,\ldots,i_{nr})$ the projected product, if nonzero, has
$F_p$ value at most $\sum_j\mathcal F_p(S_{i_j})-rh$.
Indeed write $W=\bigotimes_{j=1}^{nr} S_{i_j}$ and let $P$
be the projected product. Every surviving entry has weight
$rh$. At power $k$ split $P^{\otimes k}$ by the types of
$W^{\otimes k}$. Each nonzero piece is a local restriction
of weight $krh$. Since $W$ is fixed as $k\to\infty$,
\eqref{eq:psumcost} gives
\[
 k F_p(P)\le k\mathcal F_p(W)-krh+O_W(\log(k+1)).
\]
Divide by $k$ and pass to the limit before applying the
weighted product inequality. No uniformity in the ordered
pattern is required in this limit.
Summing over all patterns by \eqref{eq:psumcost} gives
\[
 \exp\big(r(F_p(U)+h)/g\big)
 \le\left(\sum_i\exp(\mathcal F_p(S_i)/g)\right)^{nr}.
\]
Taking the $nr$-th root and the supremum proves the claim.

For a zero-weight equality tensor $Z$ and a nonzero restriction $U=T^{\otimes m}|_\tau$ of
weight $h$ at power $m$, the identity for auxiliary products
gives
\[
 F_p(U^{\otimes r}Z^{\otimes mr})=rF_p(U)+mrF(Z).
\]
Refining to joint types at power $mr$ as above gives
\[
 r(F_p(U)+h)+mrF(Z)
 \le mr\mathcal F_p(TZ)+O_{T,Z}(\log(mr+1)).
\]
Let $r\to\infty$ after division by $mr$ and take the supremum
to get $\mathcal F_p(TZ)\ge\mathcal F_p(T)+F(Z)$.
The upper bound follows from the product inequality since
the zero-weight value of $Z$ is $F_p(Z)=F(Z)$ by projection
to types and \eqref{eq:psumcost}.
For integral local Laurent matrices $A_v(z)$ with initial
output coefficient $S\ne0$ of degree $e$, assume
\eqref{eq:weightedinitial} for every nonzero product of
entries before cancellation, in all degrees. Then
$\mathcal F_{p,w'}(S)\le\mathcal F_{p,w}(T)$.

Indeed, fix a nonzero output restriction $S^{\otimes m}|_\tau$
and repeat it $r$ times. Put $n=mr$. In extracting degree $ne$
from the powered maps, individual copies may contribute degrees
other than $e$. Nevertheless \eqref{eq:weightedinitial} summed
over the $n$ copies gives $w\cdot\nu\ge r w'\cdot\tau$ for
every contributing input type $\nu$. Splitting by these types
and the total degrees at the vertices gives only polynomially
many integral local images. By \eqref{eq:psumcost},
\[
 \begin{aligned}
 r\big(F_p(S^{\otimes m}|_\tau)+w'\cdot\tau\big)
 &\le\max_\nu\big(F_p(T^{\otimes n}|_\nu)+w\cdot\nu\big)
       +O(\log(n+1))\\
 &\le n\mathcal F_{p,w}(T)+O(\log(n+1)).
 \end{aligned}
\]
Divide by $n$, let $r\to\infty$, and take the supremum over
$m,\tau$. Constant matrices give the ordinary local map inequality.

If an entire input type instead
carries a common multiplier $p^r$, its value changes by $-r$,
which cancels a weight increase of $r$.

\section{Local matrix functions and changes of variables}\label{split:matrix}
We apply \eqref{eq:localtensor} to linear conditions on a common probability space. The independence formula \eqref{eq:indprod} and the change of variables in Section~\ref{sec:changelimits} allow us to compare different realizations of the same matrix.

\subsection{The local functions}\label{part:125}
We apply the local tensor values of Section~\ref{part:124} to
the balanced words of Section~\ref{part:112}. The resulting
functions $\Delta_p$ are additive on block sums, take the value
$\sum_i\beta_i$ on the identity matrix and satisfy
\[
 \Delta_p(s)\le J(s),\qquad
 \Delta_p(\ldots,p A_{\cdot i},E_i,\beta_i+1,\ldots)=\Delta_p(s)
\]
when the changed matrix still contains the standard columns.
For every finite $\mathcal P$ and $\epsilon>0$ there are $w_{ai}\ge0$
supported on $A_{ai}\ne0$ with $\sum_iw_{ai}=1$ such that
\begin{align}
 J(A,E,\beta')&\ge J(s)+
 \sum_i\left(\sum_a w_{ai}\right)(\beta'_i-\beta_i)
 \qquad(\beta'\in\R^k),\label{subg}\\
 \sum_{p\in\mathcal P}\log p\,(J(s)-\Delta_p(s))
 &\le \sum_{a,i:w_{ai}>0} w_{ai}\log\frac{|A_{ai}|}{w_{ai}}
       +\epsilon .\label{matrixentropy}
\end{align}

\paragraph{The finite comparison.}
Fix a finite set of binary coordinates $I$, a finite set $D\subset(0,\infty)$
and a finite nonempty set of primes $\mathcal P$. Use all tests
on $I$ with equality at nonpositive times, all positive jump times
in $D$, arbitrary shifts and integral
matrices containing the standard columns. Choose the same minimal
$F\in\mathcal K$ for \eqref{tensorlink} and for all $F_p$.
Replace $F$ by $F_p$
in the weighted supremum and in the expression before the limits
in \eqref{tensorlink}.
Denote the two expressions (with $F,F_p$)
by $J_{j,L},q_{p,j,L}$.

Take simultaneous limits along an
ultrafilter refining the iterated filter.
The bounds below
will show that the local expressions are bounded on a member
of this filter.
Write $q_p$ for their limits.
We first prove
\eqref{subg}--\eqref{matrixentropy} with $q_p$ in place of
$\Delta_p$.

For $d_0>0$ restrict $T_j^{\otimes n}$ to a type $\tau$ which
specifies just the counts of the first or second indices at each
vertex. Denote this integral tensor by $U$, the proportions of
the covectors at $+$ by $r_a$ and those of columns at $-$ by $c_i$.
Take $U\ne0$ with
\begin{equation}\label{eq:neartype}
 0\le J_{j,L}/d_0-
 \left(\frac{F(U)}n+\sum_i c_i(\beta_i-b_{i,j})-
 L\log(d_0|W_j|)\right)\le L^{-1}.
\end{equation}
Here $n$ can be arbitrarily large for fixed $j,L$.

Indeed a fine type is a restriction of its coarse type.
Conversely put $w_\tau=n\sum_i c_i(\beta_i-b_{i,j})$.
For $V\in\{F,F_p\}$ let $\mathcal V$ be its weighted supremum.
Split $U^{\otimes r}$ by the fine types $\nu$ of length $nr$.
Each part is a local projection of $T_j^{\otimes nr}|_\nu$,
and every contributing $\nu$ has total weight $r w_\tau$.
At fixed $j,L,n$ there are polynomially many such types, so
\eqref{addF} and \eqref{eq:psumcost} give, respectively,
\[
 \begin{aligned}
 r(V(U)+w_\tau)
 &\le\max_\nu\{V(T_j^{\otimes nr}|_\nu)+r w_\tau\}
                +O(\log(r+1))\\
 &\le nr\mathcal V(T_j)+O(\log(r+1)).
 \end{aligned}
\]
Divide by $nr$ and let $r\to\infty$. Thus the lower estimate
in \eqref{eq:neartype} holds also for the local expression
with the same $U$.
In the opposite direction choose a fine type of length $n_0$
within $L^{-1}$ of the global supremum. For every $h\ge1$
its $h$th power is a local projection of the coarse restriction
of length $n=hn_0$ with the multiplied counts. Both the weight
and the value of the power are multiplied by $h$. Monotonicity
therefore gives \eqref{eq:neartype} at all these lengths.

We claim two estimates uniform in $j\ge |I|$, $L\ge2$
and the type,
\begin{align}
 F(U)&\le nL(\log|W_j|+H(r))+n\sum_i c_i b_{i,j}+O(n),
 \label{eq:globaltype}\\
 F(U)&\ge nL\log(d_0|W_j|)+n\sum_i c_i b_{i,j}-D_0
 \ \Longrightarrow\
 j_0\le K(D_0+n)/L.\label{eq:copytype}
\end{align}
Here $H(r)=-\sum r_a\log r_a$, $D_0\ge0$, and the second conclusion
means that \eqref{eq:copyineq} for $U$ holds at $\log m_+-j_0$
under the hypotheses of \eqref{eq:localtensor}, for such a $j_0$.
The constants are independent of the word length.

\paragraph{Copying a digit with a transitive action.}
Here and below all counts of symbols refer to the support.
\begin{lemma}[Copying under a transitive action]
Let\label{res:smodtransitive} $G$ be a Euclidean comparison functional.
Suppose the tensor is nonzero and invariant under a finite group of local
permutations and a digit read at $u$ transforms equivariantly
in a transitive set of size $M$. Write $S$ for all old positions.
Copying the digit to new positions $B$ increases the value by
at least
\[
 \big(g(S\cup B)-g(S)\big)\log M.
\]
\end{lemma}
\begin{proof}
It suffices to add one point $b$ at a time, since the action
extends. We give the argument for a general transitive action,
where a digit need not determine a translating group element.

On the $m$th power put $N=M^m$. For $N$ independent uniform
elements $\gamma_z$ of the product group, set
$N_{ij}=\#\{z:\gamma_z i=j\}$ for digit strings $i,j$.
By transitivity and the union bound,
\[
 \Pr\big(\max_{i,j}N_{ij}\ge r\big)
 \le N^2\binom Nr N^{-r}\le\frac{N^2}{r!}.
\]
Take $r=2+\lceil 2m\log_2 M\rceil$. Since
$r!\ge 2^{r-1}>N^2$, we can fix a choice with $N_{ij}<r$
for every $i,j$.

Write $f(x)$ for the value with one digit copy at $x$ on the
original tensor, and $h(x)=g(S\cup\{x\})\log M$.
Let $u,a,x,b$ occur in that order on a line, $2x=a+b$.
On the power put a common independent $z$ at all old positions,
the digit string $i$ at $x$, and $\gamma_z i$ at a variable
position $q$. Write $J(q)$ for the resulting value. Then
\begin{align*}
 J(a)&\le m(f(x)+h(a)),&
 J(b)&\le m(f(b)+h(x)),\\
 J(x)&\ge m(f(x)+h(x))-O(\log r).
\end{align*}

For the first bound copy $i$ freely from the segment $[u,x]$
to $a$ and use the common $z$ there.
For the second start with $i$ at $b$ and an independent
equality $z$ on $S\cup\{x\}$. Copy $i$ to $x$ from $[u,b]$,
then apply $\gamma_z^{-1}$ at the old positions and to the
copy at $x$, leaving $b$ unchanged. For each $z$ the old
coefficients are invariant. Relabeling $i'=\gamma_z^{-1}i$
gives $i'$ at $x$ and $\gamma_z i'$ at $b$, as required.

For the third, order the choices $z$ and partition at $u$
according to
\[
 k=\#\{z'\le z:\gamma_{z'}i=\gamma_z i\}<r.
\]
On each part the strings $(i,j)$ at $x$ determine $z$ as the
$k$th member of $\{z':\gamma_{z'}i=j\}$. Replace $(i,j)$
locally by $(i,z)$ and sum over $k$, omitting empty parts.
The result is the power with a digit copy at $x$ times an
independent equality on $S\cup\{x\}$. Binary addition
by \eqref{addF} contributes $O(\log r)$.
Convexity $2J(x)\le J(a)+J(b)$ and $m\to\infty$ give
$h(x)-h(a)\le f(b)-f(x)$.
Put $x_i=u+i(b-u)/n$ and sum the inequalities for
$(a,x,b)=(x_{i-1},x_i,x_{i+1})$, $1\le i<n$. This gives
\[
 h(x_{n-1})-h(u)\le f(b)-f(x_1).
\]
Let $n\to\infty$. The copy at $u$ is local, so $f(u)$ is
the original value, and $h(u)=g(S)\log M$.
\end{proof}

\paragraph{The chain of symbols on the horizontal axis.}
\begin{lemma}[Bounds along a horizontal chain]
Take\label{res:smodhorizontal} a nonzero tensor $U$ with upper position
$+=(0,L)$, lower position $-=(0,0)$ and further positions
$(x_i,0)$ for $1\le i\le l$, where $0=x_0<x_1<\cdots<x_l\le Y$.
Suppose the symbol at $(x_i,0)$ determines the symbol at
$(x_j,0)$ whenever $0\le i<j\le l$, and that a group of
local permutations preserving the entries acts transitively
on each of the two distinguished index sets.

Write $a,b$ for the logarithms of the cardinalities at $+, -$
respectively, $b_i$ for the corresponding horizontal logarithms
($b_0=b$), and put
\[
 B=\tfrac12\sum_{i=1}^l(x_i-x_{i-1})b_i,\qquad
 P(L)=G(U,y(L)).
\]
For any Euclidean functional $G$ one has
\begin{align}
 P(L)&\le Lb+B+bY^2/(4L) &&(L>0),\label{eq:chainheight}\\
 P(L)&\le (L-1)a+b+B+bY^2/4 &&(L\ge1).\label{eq:chainmove}
\end{align}
\end{lemma}
\begin{proof}
Indeed at the upper vertex first record a separate letter for
every support entry with its coefficient. This has value zero.
Copy the symbol at $-$ to the origin with an increase of at most $Lb$.

The next horizontal symbol is known at the top, the origin and
the preceding point. By Section~\ref{sec:perimeter} its value is
at most
\[
 \tfrac12 b_i\left(x_i-x_{i-1}
   +\sqrt{L^2+x_i^2}-\sqrt{L^2+x_{i-1}^2}\right).
\]
After summation the excess over $Lb+B$ is at most
\[
 \tfrac b2\left(\sqrt{L^2+x_l^2}-L\right)
 =\frac{b x_l^2}{2(\sqrt{L^2+x_l^2}+L)}
 \le\frac{bY^2}{4L},
\]
since $b_i\le b$. Project the top letter onto the actual upper
symbol. This proves \eqref{eq:chainheight}.
Moving the top from height one contributes at most $(L-1)a$,
which gives \eqref{eq:chainmove}.
\end{proof}

\paragraph{The lower bound for simultaneous copies.}
\begin{lemma}[Copying a horizontal chain]
Retain\label{res:smodrate} the hypotheses and notation of Lemma~\ref{res:smodhorizontal}.
Suppose $L\ge2$, $b\le a+\delta$, $\max(a,b)Y^2\le Q$ and
$P(L)\ge La+B-D_1$, with $\delta,Q,D_1\ge0$.
Then \eqref{eq:copyineq} holds for $G,U$ at
\begin{equation}\label{eq:chainrate}
 c=a-4(D_1+\delta+Q)/L .
\end{equation}
\end{lemma}
\begin{proof}
Comparing the assumed lower bound with \eqref{eq:chainheight}
gives $L(a-b)\le D_1+bY^2/(4L)$. At height $L/2\ge1$,
\eqref{eq:chainmove} gives
\[
 P(L/2)\le La/2+B+\delta+Q/4 .
\]
By convexity, $P(L+t)-P(L)\ge(2t/L)(P(L)-P(L/2))$ for $t\ge0$.
Consequently
\[
 b\ge a-(D_1+Q/8)/L,\qquad
 P(L+t)\ge P(L)+t\big(a-2(D_1+\delta+Q/4)/L\big).
\]

Translate the copy positions $K=\{k_\alpha\}$ so that the
rightmost abscissa and the lowest ordinate are both zero.
This translates every tensor position by the same vector,
leaving its value unchanged.
Write $-w$ for the leftmost abscissa and choose $(0,t)\in K$.
Let $d=g(K)$, and split $d=d_++d_-$ by integrating the support
function, with factor $1/2$, over the upper and lower semicircles.

For the upper semicircle compare with the point $(0,t)$,
and for the lower with a point $(s,0)$ of $K$.
The two half integrals of these linear functions are $t$
and zero, respectively. Thus $0\le t\le d_+\le d$.
Also $w\le d$ by the diameter bound.
Set
$\widehat K=K\cup\{(-w,0),0\}$.
Its upper support function is
unchanged and its lower one is that of the added segment, so
\[
 g(\widehat K)-g(K)=w/2-d_- .
\]

Let $P_K$ be the left side of \eqref{eq:copyineq}. Extend
the copies of all horizontal symbols from translates by $K$
to translates by $\widehat K$, keeping the top copies fixed.
The increased value $\widehat P$ satisfies
\[
 \widehat P\le P_K+(w/2-d_-)b .
\]

Split each horizontal symbol into the next symbol and a
fiber index, ending with a constant symbol after the last.
On the support each map is surjective and equivariant.
The action at the origin induces a transitive action at
every subsequent position. An element carrying one output
symbol to another gives a bijection of their fibers.

Write $b_{l+1}=0$. The fiber index at step $i$ has
logarithmic size $b_i-b_{i+1}$ and is determined at every
position of $S_i+K$, where $S_i=\{(x_j,0):0\le j\le i\}$.
Copy it to $S_i+\widehat K$. The value increases by at most
\[
 (b_i-b_{i+1})\big(g(S_i+\widehat K)-g(S_i+K)\big)
 =(b_i-b_{i+1})\big(g(\widehat K)-g(K)\big)
\]
by additivity of support functions. At the new positions
for symbol $i$ the indices for all steps $j\ge i$ are now
available, since $S_i\subseteq S_j$. Reconstruct the symbols
locally and sum over $i=0,\ldots,l$.

For the reverse bound retain the original horizontal positions,
the extra point $(-w,0)$ with the origin symbol, and the whole
top list. Start at height $H=L+t$, with just one upper symbol.
The copy to $(-w,0)$ increases the half perimeter by
$(w+\sqrt{H^2+w^2}-H)/2\ge w/2$. The subsequent top copies
increase it by at least
\[
 d_+-t-d(Y/L)^2-dw/L .
\]
Indeed their displacements $K'=K-(0,t)$ contain zero, have
nonpositive abscissas and have norms at most $d$.

For upper normals $(\cos\theta,\sin\theta)$ satisfying
\[
 \arctan(Y/H)\le\theta\le\pi-\arctan(w/H)
\]
the old top realizes the support, so the increase is the support
function of $K'$. Elsewhere the increase is nonnegative.
The discarded right arc has length at most $Y/H$ and support
of $K'$ at most $d\sin\theta\le dY/H$. On the left arc use
length $w/H$ and bound $d$. The upper integral for $K'$ with
factor $1/2$ equals $d_+-t$. This proves the estimate.
Apply Lemma~\ref{res:smodtransitive} twice to obtain
\begin{align*}
 P_K&\ge P(L+t)+b d_-+
       a\big(d_+-t-d(Y/L)^2-dw/L\big)\\
    &\ge P(L)+c d-a d^2/L .
\end{align*}
Indeed the loss relative to $P(L)+ad$, apart from $ad^2/L$,
is at most
\[
 \frac{2t(D_1+\delta+Q/4)+d_-(D_1+Q/8)}{L}
 +\frac{dQ}{L^2}
 \le \frac{4d(D_1+\delta+Q)}{L},
\]
since $t+d_-\le d$, $w\le d$ and $L\ge2$.
Apply the preceding lower bound to $\lambda K$, $0<\lambda<1$.
Since coincident copies can be inserted or removed locally,
$P_{0K}=P(L)$. Convexity in the positions and
$g(\lambda K)=\lambda d$ give
\[
 P(L)+\lambda cd-\frac{a\lambda^2d^2}{L}
 \le P_{\lambda K}\le (1-\lambda)P(L)+\lambda P_K .
\]
Subtract $P(L)$, divide by $\lambda$ and let $\lambda\downarrow0$.
\end{proof}

\paragraph{Application to the balanced types.}
For $U$ in \eqref{eq:neartype} the horizontal symbols form
such a chain by monotonicity of the partitions.
Permutations
of the $n$ factors and independent permutations of the $2^j$
places within each word preserve the type and the coefficients.

They act transitively on the occurring $+$ symbols, and also
on the occurring $-$ symbols.
Indeed match the covector or column
sequences by their counts and then match each pair of balanced
words.
Consequently
\begin{align*}
 n\log|W_j|\le a
 &=n\log|W_j|+\log\frac{n!}{\prod_a(nr_a)!}
 \le n(\log|W_j|+H(r)),\\
 b&\le n(\log|W_j|+\log k).
\end{align*}
Here the letter $a$ inside the product indexes covectors.
Put $D_*=\max(D\cup\{0\})$ and $Y=\xi_jD_*$.
Since $\xi_j^2=2/2^j$ and $\log|W_j|\le 2^j\log|\mathcal A|$,
we may take
\[
 \delta=n\log k,\qquad
 Q=2nD_*^2\big(\log|\mathcal A|+\log\max(d_0,k)\big).
\]
Write $b(e)$ for the logarithm of the number of symbols at
$x=\xi_j e$. Choosing the column sequence first gives, for $0<s\le e$,
\[
 b(e)\le n\log k+n\sum_i c_i H_j(E_i(e))
 \le n\log k+n\sum_i c_i H_j(E_i(s)).
\]
Integrating over successive intervals gives
\[
 B\le \tfrac12 Yn\log k+n\sum_i c_i b_{i,j}.
\]

Lemma~\ref{res:smodhorizontal}, equation~\eqref{eq:chainmove},
now gives \eqref{eq:globaltype}.
Under the hypothesis of \eqref{eq:copytype}, every $G$ with
$G(U)\ge F(U)-1$ satisfies
\[
 P(L)\ge La+B-D_1,\qquad D_1=D_0+1+Yn\log k/2,
\]
since $a\le n\log(d_0|W_j|)$. By Lemma~\ref{res:smodrate}
we may take $j_0=4(D_1+\delta+Q)/L$ in \eqref{eq:copytype}.
As $n\ge1$, $Y=O(1)$ and $Q=O(n)$, this choice is
$O((D_0+n)/L)$ uniformly, including the empty chain.

\paragraph{The entropy defect.}
On a member of the filter $J_{j,L}$ is bounded, since
it tends to $J$. In \eqref{eq:neartype} one can therefore take
\[
 D_0=n\big(\max_i|\beta_i|+|J_{j,L}|/d_0+1\big)
\]
in the hypothesis of \eqref{eq:copytype}. Comparing this
lower bound with \eqref{eq:globaltype} cancels the entire
centering term and gives
\[
 L(\log d_0-H(r))=O(1),\qquad j_0=O(n/L).
\]

For fixed symbols at $+$ both the covector sequence and the balanced
words are fixed.
The remaining choices are the column sequence.
For each table of proportions $\pi_{ai}$ of covector-column pairs,
the number of such sequences is at most
$\prod_a (nr_a)!/\prod_{a,i}(n\pi_{ai})!$.

Each contributes absolute weight
$\prod_{a,i:A_{ai}\ne0}|A_{ai}|^{n\pi_{ai}}$.
For each fixed covector sequence the multinomial bound is
\[
 \frac{\prod_a(nr_a)!}{\prod_{a,i}(n\pi_{ai})!}
 \prod_{\pi_{ai}>0}|A_{ai}|^{n\pi_{ai}}
 \le\prod_{\pi_{ai}>0}
 \left(\frac{r_a|A_{ai}|}{\pi_{ai}}\right)^{n\pi_{ai}} .
\]
Indeed apply the multinomial theorem with probabilities
$\pi_{ai}/r_a$ separately for each $r_a>0$. Maximize the right
side over feasible tables, allowing all $+$ symbols.
Then
$\sum_i\pi_{ai}=r_a$, $\sum_a\pi_{ai}=c_i$, with zero entries
where $A_{ai}=0$.
The multinomial bound gives the hypothesis of
\eqref{eq:localtensor} with
\[
 h=n\{\mathcal H_A(\pi)-H(r)\}+d_0 k\log(n+1),\qquad
 \mathcal H_A(\pi)=\sum_{\pi_{ai}>0}\pi_{ai}
                   \log\frac{|A_{ai}|}{\pi_{ai}} .
\]
Indeed there are at most $(n+1)^{d_0 k}$ tables. Using the same
type as a competitor in all local suprema now gives
\begin{align*}
 \sum_{p\in\mathcal P}\log p\,(J_{j,L}-q_{p,j,L})
 &\le\frac{d_0}n(h+j_0)+\frac{d_0}L\sum_{p\in\mathcal P}\log p,\\
 J_{j,L}(\beta')&\ge J_{j,L}(\beta)
          +d_0\sum_i c_i(\beta'_i-\beta_i)-d_0/L .
\end{align*}

Choose $\log(n+1)/n\le L^{-1}$. Since
$\log d_0-H(r)\to0$, compactness of the simplex and uniqueness
of the maximizer give $r_a\to1/d_0$. Along the same ultrafilter
let $w_{ai}=\lim d_0\pi_{ai}$. Then
\[
 \sum_i w_{ai}=1,\qquad \sum_a w_{ai}=\lim d_0 c_i,\qquad
 w_{ai}=0\quad(A_{ai}=0).
\]
By continuity on the permitted support, with $0\log0=0$,
\[
 d_0(\mathcal H_A(\pi)-H(r))\longrightarrow\mathcal H_A(w)
\]
since $\mathcal H_A(d_0\pi)=d_0\mathcal H_A(\pi)-d_0\log d_0$.
Each local difference is nonnegative by integrality, so
the first bound also gives the promised boundedness for
each fixed prime. The two inequalities give \eqref{subg}
and \eqref{matrixentropy} with $q_p$ and $\epsilon=0$.
For $d_0=0$ both expressions vanish.

\paragraph{Comparisons in the presence of other blocks.}
Let $s,u$ have covector counts $d,e>0$. Temporarily write $v(s)$
for the weighted local tensor value before the subtraction
in \eqref{tensorlink}. Thus
\[
 v(s)=L\log|W_j|+L\log d+q_{p,j,L}(s)/d .
\]
The tensor for $s+u$ is the sum of the two tensors with
disjoint index sets at every vertex. Since $L\le g\le L+Y$
with $Y=O(\xi_j)$, \eqref{eq:psumcost} gives
\[
 v(s+u)\le g\log\big(e^{v(s)/g}+e^{v(u)/g}\big).
\]
Subtract $L\log|W_j|$ inside and outside before expanding.

Writing $z_s=q_{p,j,L}(s)$ and $z_u=q_{p,j,L}(u)$, the right
side after subtraction is
\[
 L\log(d+e)+(z_s+z_u)/(d+e)+O(Y+1/L)
\]
on the set where both $z$'s are bounded. Indeed, putting $b=g-L$,
\[
 d^{L/g}\exp(z_s/(dg))
 =d+\frac{z_s-bd\log d}{g}+O(g^{-2})
\]
and similarly for $u$. Adding the two expansions and taking
$g$ times the logarithm gives the claimed error since $0\le b\le Y$.
For two identical blocks the extra binary equality on all vertices
has value $g\log2$. Thus, with $q=q_{p,j,L}$,
\[
 q(2s)-2q(s)=2d(g-L)\log 2 .
\]
Let $j$ tend to infinity first, then $L$, to obtain
\begin{equation}\label{eq:blocksub}
 q_p(s+u)\le q_p(s)+q_p(u),\qquad q_p(2s)=2q_p(s).
\end{equation}
Empty blocks give the same identities by convention.

Here are further comparisons, each valid with an arbitrary
unchanged block adjoined. We consider only tests satisfying
the standard column condition before and after the comparison.
\begin{enumerate}
\item Replacing $A$ by $PAQ$ with $P$ integral unimodular
and $Q$ integral cannot increase $q_p$ if
\[
 Q_{ii'}\ne0\ \Longrightarrow\
 E_i=E'_{i'},\qquad\beta'_{i'}\le\beta_i
 \quad\text{on these pairs}.
\]
At $+$ apply $P$ to the first index. For $Q$ with $k'$ columns
adjoin an equality tensor of size $k'$ on $-$ and all horizontal
points. At $-$ use its index $i'$ with coefficient $Q_{ii'}$.
At each horizontal point apply
\[
 (i,[\omega]_{E_i(e)})\longmapsto
 (i',[\omega]_{E'_{i'}(e)})
 \qquad(Q_{ii'}\ne0).
\]

Retain the output $i'$ and forget $i$ at the horizontal
positions. For fixed $i'$ the class words coincide on all
contributing terms, and summing the coefficients gives precisely
$PAQ$. The centering constants agree on these terms. The
equality costs at most $Y\log k'$ since its positions lie on a
segment of length $Y$. For an unchanged block extend $P,Q$
by identity matrices, using the enlarged column count in this
bound.
Applying the comparison in both directions gives invariance
under permutations of the covectors or of the columns.
\item The value on a block upper triangular matrix is at least
that on the block diagonal. Multiply the symbols of the second
column block by $z$ at $-$ and of the second covector block by
$z^{-1}$ at $+$. The lower left block is zero, so the
only nonconstant terms have degree one, from the upper right
block. The diagonal is the initial coefficient and the
weights agree term by term. Give the unchanged block exponent
zero at both positions.
Multiplying column $i$ by $p$ and adding one to $\beta_i$
preserves the value, since the multiplier on each type is
$p$ raised to the exact count of $i$.
\item An arbitrary permutation $\gamma$ of the binary patterns
may be applied on just one block. Indeed
\[
 \omega\longmapsto\gamma\omega,\qquad
 [\omega]_{E_i(e)}\longmapsto
 [\gamma\omega]_{\gamma E_i(e)}
\]
are bijections of the balanced words and their class words.
The counts are permuted, the centering is unchanged, and both
these maps and their inverses are integral permutation matrices.
The block is readable from the first or second index at every
vertex, so use the identity elsewhere.

This includes any
renaming of coordinates within the common finite support.
Translating all shifts of that block by $h$ adds $dh$ to
$q_p$.
To see this, put $D_0'=d+e$ and let $s_h$ be the shifted
block. For a coarse type within $1/L$ of the local supremum
for $s+u$, the global bound \eqref{eq:globaltype} and
$F_p(U)\le F(U)$ imply
\[
 L(\log D_0'-H(r))
 \le O(1)+\max_i|\beta_i|-q_{p,j,L}(s+u)/D_0'+1/L .
\]
Here the shifts are those of the full list. The right side
is bounded, so $r$ tends to the uniform distribution. The
proportion $\alpha$ of first-block columns equals the proportion
of first-block covectors on every nonzero type. Thus
$\alpha\to d/D_0'$. Take $\alpha'$ from a near maximizer for
$s_h+u$ in the same way. Writing $q=q_{p,j,L}$, we obtain
\[
 D_0'(\alpha h-1/L)\le q(s_h+u)-q(s+u)
 \le D_0'(\alpha' h+1/L).
\]
Both bounds tend to $dh$, for either sign of $h$.
\end{enumerate}

\paragraph{Adding a common independent path.}
We prove that adding the same path $X$ to every path of $s$
leaves $q_p(s+u)$ unchanged if $X$ uses coordinates disjoint from
those of $s$.
There is no restriction on the coordinates of $u$.
We first record a useful exact rule.

In a tensor with the
block index readable at every vertex, attaching an independent
equality of size $m$ on a nonempty vertex set $S$ on just
one block is equivalent to adding $g(S)\log m$ to the weight
of that block at $-$.

Indeed in a power with precisely $r$
occurrences of the block, each vertex can gather and restore
the active coordinates in order from the block pattern.
This separates an equality of size $m^r$ on $S$.
For an old type $\tau$ of length $n$ with $r$ such occurrences,
write $U_\tau$ for its tensor and $V_\tau$ for the enlarged
tensor restricted only by that old type. Gathering and restoring
are integral local maps, so the auxiliary product rule gives
\[
 F_p(V_\tau)=F_p(U_\tau)+r g(S)\log m .
\]
Every refined type is a projection of $V_\tau$ and has the
same old weight. Conversely split $V_\tau^{\otimes k}$ by the
refined types at length $kn$. Each piece is a local restriction
of the corresponding refined type of the full power. There
are polynomially many pieces for fixed $n$ and alphabets, so
\eqref{eq:psumcost} loses only $O(\log(k+1))$ on the logarithmic
scale. Divide by $kn$, let $k\to\infty$ and take the supremum
over $n,\tau$. This proves the rule. A change of $\epsilon$ in
the block weight changes each normalized type weight by at most
$|\epsilon|$, hence changes $v$ by at most $|\epsilon|$.

Split the coordinates into those supporting $X$ and their complement.
In the first block only, replace the jointly balanced pairs of words
$B$ by all pairs $A$ of separately balanced words. For $D=B,A$
let $v_D$ be the value with $-L\log|D|$ added to the weight
of this block at $-$, keeping the other weights fixed.
We claim that $v_B-v_A=o_j(1)$ for fixed $L$.
Use the two matchings of Section~\ref{sec:wordlimit}
\[
 B\times[m]\hookrightarrow A\times[h],\qquad
 A\times[l]\hookrightarrow B\times[m].
\]
The auxiliaries at the two distinguished positions contribute
$L\log m,L\log h,L\log l$ as block weights by the exact rule.
To obtain each smaller tensor from the larger one, the two
distinguished positions invert the matching on its image.

Send the permutation index from $-$ to the horizontal points
by an additional equality of value $Y\log m$ at most, selecting
the correct index at $-$.
This permits the two class words
to be permuted separately at every horizontal point.

All
maps are integral.
In the first injection the index is the
$[m]$ coordinate of the inverse image, and in the second it
is the $[m]$ coordinate before inversion.
In either direction
one equality suffices for all horizontal points.
Put $n=2^j$ and $R=m|B|/|A|$. To compare the values, add
$-L\log(m|B|)$ to the active block on both sides of each
matching. On the $B$ side this leaves precisely the weight
in $v_B$. On the $A$ side the extra weight relative to $v_A$
is $L\log(h/R)$ or $L\log(l/R)$, respectively. Thus
\[
 v_B-v_A\le L\log(h/R)+Y\log m,\qquad
 v_A-v_B\le L\log(R/l)+Y\log m .
\]
Since $l\le R\le h$ and $R\ge n^4$,
\[
 |v_B-v_A|\le L\log(h/l)+Y\log m
 \ll L/n+2^{-j/2}(j+1).
\]
The right side tends to zero at fixed $L$, before sending
$L$ to infinity. The same argument applies to the trivial
path in place of $X$. Replacing the centering on the pair
by the sum of the centerings changes the weights by
$O(\xi_j(j+1))$ by the factorial estimate for class words.

For separately balanced words, the extra word belonging to
$X$ is common to all columns in the block. Its nested class
partitions have constant fiber sizes by permutation of the
word places. Split the word into successive independent digits
as in the horizontal chain, including a possible digit read
only at the distinguished positions. A digit of size $m_r$
read up to abscissa $x_r$ contributes exactly
\[
 \tfrac12(L+x_r+\sqrt{L^2+x_r^2})\log m_r
\]
by the block equality rule.

The centering subtracts $\tfrac12x_r\log m_r$. The trivial
path contributes $L\log m_r$, so the residual increment is
\[
 \frac{x_r^2\log m_r}{2(\sqrt{L^2+x_r^2}+L)}
 \le\frac{Y^2\log m_r}{4L}.
\]
This includes $x_r=0$. Since the logarithm of the size of the
balanced word set is
$\sum_r\log m_r\le n\log|\mathcal A|$ and $nY^2=O(1)$, the
total is $O(1/L)$. First remove the matching errors at fixed
$L$, then let $L\to\infty$. The other block was unchanged
throughout.

\paragraph{Obtaining additivity.}
Fix $p$ and use block addition on tests up to renaming
covectors and columns.
We have \eqref{eq:blocksub} and $q_p\le J$.
The comparisons above all hold after adding any common block.
Write $d$ for a test on the identity matrix and $r_d$ for the sum
of its shifts.

Every $a$ has such a subtest $d$, so
$q_p(d+u)\le q_p(a+u)$ for all $u$.
In particular, this reduction
is valid even if the chosen standard columns in different covectors
come with different paths.

Set $\lambda_p=\log p$, $W=\sum_{p\in\mathcal P}\lambda_p$ and
\[
 B(a)=WJ(a)-\max_w\mathcal H_A(w),
\]
where the maximum is over the covector simplices with the support and
subgradient constraints.
This is a nonempty compact set by the
preceding argument.
For a block sum the support condition forces the off-diagonal
entries of $w$ to vanish. Varying the two shift lists separately
in \eqref{subg} gives the two individual subgradient inequalities.
Conversely these inequalities add, since $J$ is additive.
Thus the admissible set is the product of the two sets and
$\mathcal H$ adds on it. Consequently $B$ is additive, and
\eqref{matrixentropy} at zero error gives
$B(a)\le\sum_p\lambda_p q_p(a)$. On an identity test the only
array is the identity, of entropy zero. Hence
\[
 0\le\sum_p\lambda_p(r_d-q_p(d))\le Wr_d-B(d)=0 .
\]
As $\lambda_p>0$ and each deficit is nonnegative, $q_p(d)=r_d$
for every prime in the finite set.
For this argument suppose $\mathcal P$ is nonempty.

Define $Q_p(a)=\inf_d(q_p(a+d)-r_d)$ over identity tests including
the empty one.
For an identity subtest $d_0'$ of $a$,
\[
 q_p(a+d)-r_d\ge q_p(d_0'+d)-r_d=r_{d_0'} .
\]
Taking the sum of two auxiliary identity tests and using
subadditivity of $q_p$ proves subadditivity of $Q_p$.
For fixed $d$, the infimum defining $Q_p(a+d)-r_d$ is
restricted to auxiliary tests of the form $d+d'$ and is
therefore at least $Q_p(a)$. The reverse inequality follows
from $Q_p(d)\le q_p(d)=r_d$ and subadditivity.

Subadditivity gives $Q_p(2a)\le2Q_p(a)$. Conversely
\[
 q_p(2a+d)+r_d\ge q_p(2a+2d)=2q_p(a+d).
\]
Subtract $2r_d$ and take the infimum to get equality.
For any choices $d_p$ put $d=\sum_p d_p$. Then
\[
 B(a)=B(a+d)-Wr_d
 \le\sum_p\lambda_p(q_p(a+d)-r_d)
 \le\sum_p\lambda_p(q_p(a+d_p)-r_{d_p}),
\]
by subadditivity on the remaining identity blocks.
Taking the independent infima proves the weighted bound.
Moreover, $Q_p(a+u)-Q_p(u)$ lies between $r_{d_0'}$
and $Q_p(a)$.

On the group completion define
\[
 P_p([a]-[b])=\inf_v\sup_u
       \{Q_p(a+v+u)-Q_p(b+v+u)\}.
\]
For $D_v(a,b)$ denoting the displayed supremum,
$D_{v+w}(a,b)\le D_v(a,b)$, since the new translates
form a subset of the old ones. Hence
$\inf_vD_{v+w}=\inf_vD_v$, proving invariance under adding a
common test. If $[a]-[b]=[c]-[d]$, then $a+d+w=c+b+w$
for some $w$. Adding $d+w$ to $(a,b)$ and $b+w$ to $(c,d)$
gives the same pair. This proves well-definedness without
assuming cancellation.
The preceding bounds give
\[
 r_{d_a}-Q_p(b)\le D_v(a,b)\le Q_p(a)-r_{d_b},
\]
where $d_a,d_b$ are identity subtests. In the difference
for $(a+c,b+d)$ insert $Q_p(b+c+v+u)$ to obtain
\[
 D_v(a+c,b+d)\le D_v(a,b)+D_v(c,d).
\]
A common $v$ may be taken as the sum of two near minimizing
translates, proving subadditivity.
We have $P_p([a])=Q_p(a)$.

The upper bound follows by subadditivity. Conversely, for fixed
$v$ and an identity subtest $d_v$ of $v$, telescoping gives
\[
 \begin{aligned}
 \sup_u\{Q_p(a+v+u)-Q_p(v+u)\}
 &\ge 2^{-m}\big(Q_p(v+2^ma)-Q_p(v)\big)\\
 &\ge Q_p(a)+2^{-m}\big(r_{d_v}-Q_p(v)\big).
 \end{aligned}
\]
Let $m\to\infty$ before taking the infimum over $v$.

On the finite product of these groups put
$P(\xi)=\sum_p\lambda_p P_p(\xi_p)$ and write $\iota a$ for
the diagonal image. The function
\[
 P_*(\xi)=\inf_a\{P(\xi+\iota a)-B(a)\}
\]
is subadditive by adding two choices of $a$ and using additivity
of $B$. The choice $a=0$ gives the upper bound $P(\xi)$, and
\[
 P(\xi+\iota a)+P(-\xi)\ge P(\iota a)
 =\sum_p\lambda_p Q_p(a)\ge B(a)
\]
gives the lower bound $-P(-\xi)$. In particular $P_*(0)=0$.

\begin{lemma}[Additive minorant on an abelian group]
If\label{res:smodadditive} $P_*$ is a real-valued subadditive function on an abelian
group with $P_*(0)=0$, there is an additive $f\le P_*$.
\end{lemma}
\begin{proof}
Starting with
zero on the trivial subgroup, extend from a subgroup $H$ across
$x$ by choosing its value in the interval
\[
 \sup_{u\in H,n\ge1}\frac{f(u)-P_*(u-nx)}n
 \ \le f(x)\le\
 \inf_{v\in H,m\ge1}\frac{P_*(v+mx)-f(v)}m .
\]
Indeed $mf(u)+nf(v)=f(mu+nv)$ is at most
$mP_*(u-nx)+nP_*(v+mx)$ by subadditivity. Thus the endpoints
are ordered. If $nx\in H$ for $n>0$, taking $u=nx$, $v=-nx$
and $m=n$ forces $nf(x)=f(nx)$. Hence $f(h+kx)=f(h)+kf(x)$
is well defined and the two bounds give domination for either
sign of $k$. Zorn's lemma completes the extension.
\end{proof}

Apply Lemma~\ref{res:smodadditive} to the function $P_*$ above
and set $\Delta_p(a)=f(\mathbf e_p[a])/\lambda_p$.
Taking $a$ itself in the infimum for $P_*(-\iota a)$ gives
\[
 -\sum_p\lambda_p\Delta_p(a)=f(-\iota a)\le-B(a).
\]
Since $f\le P_*\le P$, each coordinate satisfies
$\Delta_p(a)\le P_p([a])=Q_p(a)\le q_p(a)$.
If $q_p(a+u)\le q_p(b+u)+c$ for every $u$, replace $u$
by $u+d$, subtract $r_d$ and take infima over $d$. Thus
$Q_p(a+u)-Q_p(b+u)\le c$ for all $u$, whence
\[
 \Delta_p(a)-\Delta_p(b)\le P_p([a]-[b])\le c .
\]

This preserves the column rule
and all the other comparisons above.
Identity tests again
force equality prime by prime.
Choosing a maximizing $w$ in
the definition of $B$ proves \eqref{matrixentropy} for the
finite set of primes.

\paragraph{Passage to all finite data.}
We explain why this finite version suffices. For a covector put
$R_a=\sum_i|A_{ai}|\ge1$. Concavity of the logarithm gives
\[
 \sum_{i:w_{ai}>0}w_{ai}\log\frac{|A_{ai}|}{w_{ai}}
 \le\log R_a .
\]
Consequently every finite solution, on the tests for which it is
defined, satisfies
\[
 J(s)-\frac{\sum_a\log R_a}{\log p}\le\Delta_p(s)\le J(s)
 \qquad(p\in\mathcal P).
\]

Take an ultrafilter on triples of finite sets containing every
upper tail under inclusion.
For each fixed prime and test take the
limit in this compact interval, assigning arbitrary values in the
interval before the test is included.

Each fixed comparison involves finitely many coordinates, jump
times and primes, so it holds on a tail and passes to the limit.
For \eqref{subg}--\eqref{matrixentropy} fix $s$ and a finite
$\mathcal P$. On the tail where these are included, choose the
maximizer defining $B$ for the full finite prime set. Its bound
also holds for $\mathcal P$ since each omitted deficit is
nonnegative. Take the limit of the maximizers in the compact
product of the covector simplices. The support condition is closed
and $t\log t\to0$ as $t\downarrow0$. At each stage the same
array works for every $\beta'$, so passing to the limit for
each fixed $\beta'$ gives \eqref{subg} simultaneously with
\eqref{matrixentropy}, even with zero error.
In particular
\[
 \sum_p(\log p)(J(s)-\Delta_p(s))\le\sum_a\log R_a.
\]
The same upper bound holds if the sum is restricted to any set of
primes. The nonnegativity of every summand is essential here.

\subsection{Independence for linear conditions on disjoint coordinates}
\label{sec:prodwords}\label{part:126}
We prove that ranks multiply for systems of linear conditions
on disjoint coordinates. We use the columns of Section~\ref{sec:newlabels}
and their dual covectors to treat images and kernels separately.

For $S\subset V^d$, $T\subset V^e$ write $S*T$ for the subspace
of $d$ by $e$ arrays whose columns belong to $S$ and whose covectors
belong to $T$. We prove for words on disjoint binary coordinate sets
that
\begin{equation}\label{eq:indprod}
 r(S*T)=r(S)r(T).
\end{equation}
We need this for linear conditions, even when the generating
steps in one set of coordinates come from unrelated paths.

\paragraph{Covectors and columns for the same step.}
We first express a single step by linear equations on the ambient quotient.
\begin{lemma}[Two presentations of a Gaussian step]
For\label{res:modkernel} $\sigma_E>0$ and $b\in\R$, the step $\Phi(E)_b$ has both a column presentation and a
covector kernel presentation in $U(O,0)$ modulo $K_0$.
\end{lemma}
\begin{proof}
The column is given by Lemma~\ref{res:modstep}. For the covector
use the construction of Section~\ref{sec:newlabels} without
reflection, with $b_0=b$.

Write $K_D$ for the ambient kernel
of this covector and put
\[
 U_0=U(O,0),\quad V=(U_0+K_0)/K_0,\qquad
 L_D=((U_0\cap K_D)+K_0)/K_0.
\]
For any finite sum $H$ of column spaces containing $U_0$,
\[
 r(H,K_0)\le r(H,K_0\cap K_D)\le r(H,K_0).
\]
Indeed the middle quantity is the value of two identical
all-ones covectors with indices $O,D$. By domination it is at most
the value for indices $O,O$. Thus $H\cap K_0\subseteq K_D$
by strictness. For $x\in H$ with $x+K_0\in V$, write
$x=u+z$ with $u\in U_0$ and $z\in H\cap K_0$. Then
\begin{equation}\label{eq:rowlift}
 x+K_0\in L_D\quad\Longleftrightarrow\quad
 u\in K_D\quad\Longleftrightarrow\quad x\in K_D .
\end{equation}

The plain column test gives
$r(V)-r(L_D)=r(U_0,K_D)\ge\Pr(X<b)$.
For $b'>b$, $y>0$, the step $\Phi(E)_{b'}$ lies in the
image of $U_y=U(yE,-yb')$ modulo $K_0$. Taking
$H=U_0+U_y$ in \eqref{eq:rowlift} gives
\[
 r(\Phi(E)_{b'},L_D)\le r(U_y,K_D)\le e^{-y(b'-b)} .
\]

First let $y\to\infty$ at fixed $b'>b$. Strictness gives
$\Phi(E)_{b'}\subseteq L_D$. Since $\sigma_E>0$,
\[
 r(\Phi(E)_b,L_D)
 \le r(\Phi(E)_b)-r(\Phi(E)_{b'})
 =\Pr(b\le X<b')\longrightarrow0\qquad(b'\downarrow b).
\]
Thus $\Phi(E)_b\subseteq L_D$ and
\[
 r(\Phi(E)_b)=\Pr(X\ge b)\le r(L_D)\le 1-\Pr(X<b).
\]
Strictness yields equality of the two spaces.
Full and zero subspaces can also be
handled by omitting conditions or using plain indices.
\end{proof}

\paragraph{Simultaneous matrix values.}
On two disjoint sets take the product index set of their balanced
words. Use the same parameters in the iterated limits of
Section~\ref{sec:newlabels} for both factors, for covectors and
columns, and for their products. In particular an ordinary
path on each factor gives their combined path on the union by
Section~\ref{sec:wordlimit}, with either path allowed to be $O$.

Here is the product calculation before passing to the limit.
For matrices $A,B$ let $i,i'$ denote their column selectors
and $k,k'$ their covector selectors.
Write $m_c,m_r$ for the
numbers of pairs of column and covector selectors, respectively,
assuming all four lists nonempty.

Put $N_1,N_2$ for the two
normalized exponentials in \eqref{eq:matrixword}, and $N_{12}$
for that of $A\otimes B$ using paired indices and adding
the shifts.
With all radii at most $R$,
\[
 N_1N_2\le N_{12}\le
 N_1N_2\exp\{\pi R(\log m_c+\log m_r)\}.
\]
Indeed, write $M_1,M_2$ for the two word counts. The
contraction over $(\omega,\omega')$ factors on independent
positions, since its coefficients are $A_{ki}B_{k'i'}$.
The shifts add and
$\log(M_1M_2)=\log M_1+\log M_2$. In particular the internal
tuple sizes of the auxiliary tensors do not enter this normalization.
From a tensor whose positions are indexed by selector pairs,
group positions with the same first index and the same offset
for the first tensor, and likewise for the second.

At most one copy in each group is active. Omitting the blanks
gives the independent product with unchanged weight. Conversely,
copy $(i,i')$ throughout the lower disk and $(k,k')$ throughout
the upper disk. At each position insert the active copy in the
factor indexed by that pair and blanks in all other factors.
The two copying estimates give the upper bound.

The product identity is immediate for a zero tensor or an empty list.

For a single entry $m_c=m_r=1$. At either center the selector
is constant, so replacing a plain index by an auxiliary one
requires no copying. Its weight at height zero is zero by
normalization. Contracting first at one center and then at
the other bounds the entry by its ordinary counterpart with
the same shifts. Thus \eqref{eq:exsum} bounds every fixed
matrix by a finite sum of bounded entries.

For fixed $\delta,\epsilon,\Xi$ and fixed lists, all ordinary
radii tend to zero in $j$, and the auxiliary radii are eventually
at most $\delta(2+\epsilon)$, also after reflection.
Consequently the multiplicative error above after the $j$-limit
is at most
\[
 \exp\{\pi\delta(2+\epsilon)(\log m_c+\log m_r)\}.
\]
The counts here are those of the fixed matrix, independently
of $\Xi$. Letting $\Xi$ tend to infinity and then $\epsilon$
and $\delta$ to zero gives, also when one limit vanishes,
\[
 \mathcal N_{12}(A\otimes B)=
              \mathcal N_1(A)\mathcal N_2(B).
\]
For a single paired index, replacing an auxiliary factor by
a plain one weakly increases the limiting matrix value even
with arbitrary other indices. Indeed apply \eqref{eq:branchcost}
to the binary digit selecting that covector or column, attaching the
zero-value tensor to just the indicated factor. Contract the
plain index of that factor at its center, leaving the second
index untouched. The logarithmic increase is at most $\pi R\log2$,
which tends to zero in the same order of limits.

These one-entry bounds and radii allow us to apply
Lemma~\ref{res:modmatrix} and Proposition~\ref{res:smodboth}
to the paired indices, with the plain and auxiliary indices
present simultaneously. For lists of ordinary pairs,
Lemma~\ref{res:smoddisjoint} gives equality of the matrix
values with those for the combined paths, for every rational
matrix and all shifts. This last comparison need not be made
for the auxiliary indices.

To verify preservation of old ranks, approximate the
intersections in \eqref{eq:infstep} by finite intersections.
Write all variables as images of column inputs modulo $K_0$.
For an intersection introduce separate inputs for its
members and equate their images.

For a sum introduce the
two summands, and for an inverse image impose the defining
equation.
Thus with column list $a$, equations $K$ and
output $P$, the required rank is
\[
 \mathcal N\left(0,a;\binom KP\right)-\mathcal N(0,a;K),
\]
where $0$ denotes the list of plain covectors at shift zero.
Indeed projection onto the first block sends the joint image
onto the image of $K$. Its kernel is the image under $P$ of
the inputs satisfying $Kx=0$ in the quotient. Rank additivity
gives the difference above, whose two terms agree separately
on the two ordinary presentations.
For example, for images $P_i x_i$ with constraints
$K_i x_i=0$ modulo $K_0$ $(i=1,2)$, the intersection uses
\[
 K=\begin{pmatrix}K_1&0\\0&K_2\\P_1&-P_2\end{pmatrix},
 \qquad P=\begin{pmatrix}P_1&0\end{pmatrix}.
\]
For the sum omit the last block of equations and use
$P=(P_1\ P_2)$. The variables in these formulas are the
original column inputs, so no lifting of an intersection
from the quotient is required. For each step take successive
finite intersections $J_n$ containing the condition at $a=0$,
nested with ranks approaching the infimum over all such finite
intersections. The same choices work in both presentations.
Indeed for $m\ge n$,
\[
 d_*(J_n,J_m)=r(J_n)-r(J_m),
 \qquad r(J_n)-r(J_n\cap J)\longrightarrow0
\]
for every further defining space $J$. Indeed the rank of
$J_n\cap J$ is between the infimum and
$r(J_n)$. The first identity gives a Cauchy sequence, and
the second puts its limit in every defining space. Conversely
every common lower bound lies in all $J_n$, hence in the
limit. Since the ranks of the same finite expressions agree,
this procedure gives the intersection in both presentations.
Continuity in rank of the finite operations now transfers the
ranks of all limiting words.

In particular an auxiliary column
paired with the plain index in the other factor represents
the corresponding original step.
The kernel description of Lemma~\ref{res:modkernel}
also holds, by the same one-entry and domination tests.

\paragraph{Two images.}
Let $S=A\bigoplus_i U_i$, $T=B\bigoplus_j U'_j$ with generating
steps or full spaces as inputs. Put $a=r(S)$ and $b=r(T)$.
Use the auxiliary product columns with common shift $c$, taking
plain indices for identities. Modulo the plain covector kernels,
denote the images of $A\otimes1_e$, $1_d\otimes B$, $A\otimes B$
by $X_c,Y_c,Z_c$, respectively. For $\lambda=e^c$, $c\ge0$,
and $u=r(X_0+Y_0)$, we have
\[
 r(X_c)=\lambda ae,\quad r(Y_c)=\lambda db,\quad
 r(Z_c)=\lambda ab,\quad r(X_c+Y_c)=\lambda u .
\]
Here the common shift multiplies a matrix value by $e^c$,
also for the concatenated matrix defining $X_c+Y_c$. At
shift zero the first three values follow by multiplication
with the identity of rank $e$, the identity of rank $d$, and
the matrix of value $b$, respectively.

We have $Z_c\subset X_c\cap Y_c$. To see this, adjoin $Z_c$
to $X_c$ and enlarge the second indices of $Z_c$ to plain ones.
The enlarged added block factors as
\[
 A\otimes B=(A\otimes 1_e)(1\otimes B).
\]
The right factor only combines columns with the same first
index and the same shift. Hence
$r(X_c+Z_c)\le r(X_c)$, giving inclusion by strictness.
The factorization through $1_d\otimes B$ gives the other
inclusion. At $c=0$ modularity gives $u\le ae+db-ab$.

Enlarge $A$ and $B$ by their respective identities, retaining
shift $c$ on the old columns and using shift zero on the new
ones. The product matrix has four images $Z_{2c},X_c,Y_c$
and the plain full block at zero. Monotonicity in the shift
gives $Z_c\subset Z_{2c}\cap(X_c+Y_c)$. In particular
\[
 \begin{aligned}
 r(Z_{2c}+X_c+Y_c)
 &=r(Z_{2c})+r(X_c+Y_c)-r\bigl(Z_{2c}\cap(X_c+Y_c)\bigr)\\
 &\le \lambda^2 ab+\lambda u-\lambda ab .
 \end{aligned}
\]
The plain block adds at most $de$. On the first side the
enlarged matrix has value $d+(\lambda-1)a$ by \eqref{eq:cutrule}
and on the second it has value $e+(\lambda-1)b$. The product
identity applies before any shift is removed, so
\[
 (d+(\lambda-1)a)(e+(\lambda-1)b)
 \le \lambda^2 ab+\lambda u-\lambda ab+de.
\]
Equivalently,
\[
 \lambda(ae+db-ab-u)\le ae+db-ab .
\]
Letting $\lambda\to\infty$ gives $u\ge ae+db-ab$.
Together with the reverse inequality this yields
\[
 r(X_0\cap Y_0)=ae+db-u=ab=r(Z_0).
\]
By inclusion and strictness $S*T=X_0\cap Y_0=Z_0$,
proving \eqref{eq:indprod}.

\paragraph{Kernels.}
A second allowed form is $T=\{x:Bx\in\bigoplus_j U'_j\}$.
This includes intersections of a direct sum with an ordinary
matrix kernel, by stacking the identity and the equations.
For a list $C$ of auxiliary or plain columns write $\bar U_i$
for their images in $V$. For a list $D$ of auxiliary or plain
covectors use $L_j$ as in \eqref{eq:rowlift}.

With shifts zero,
\[
 r\left(Q\bigoplus_i\bar U_i\ \cap\
               P^{-1}\bigoplus_j L_j\right)
  =\mathcal N(0,C;Q)-\mathcal N(D,C;PQ).
\]
Indeed take $H$ to be the sum of $U_0$ and all the ambient
column spaces on the list. Every coordinate of $PQx$ for a
lifted input $x$ belongs to $H$ and maps into $V$ by column
domination. Thus \eqref{eq:rowlift} tests the required condition
on $Qx$ by testing $PQx$ in the ambient covector kernels.
Write $U_i$ for the ambient columns in $C$ and put
$\mathcal U=\bigoplus_i U_i$ in the ambient
space. Write $K_D^{\rm tot}$ for the direct sum of the
listed covector kernels. The map
\[
 Qx\bmod K_0\longmapsto PQx\bmod K_D^{\rm tot},
 \qquad x\in\mathcal U ,
\]
is well defined since $Qx\equiv0\bmod K_0$ implies
$PQx\in K_D^{\rm tot}$ by \eqref{eq:rowlift}, coordinatewise.
Its kernel is exactly the indicated intersection, again by
\eqref{eq:rowlift}. Its image has rank $\mathcal N(D,C;PQ)$.
Subtract this from the domain rank $\mathcal N(0,C;Q)$.

In the mixed case take $Q=A\otimes 1_e$, $P=1_d\otimes B$,
with the second factor of the columns and the first factor
of the covectors plain. The first image is the space of
arrays with columns in $S$, and the inverse image imposes
the conditions of $T$ on each covector. Since $PQ=A\otimes B$,
the rank subtracted is the product of the image rank of $A$
and the codimension of $T$. Hence
\[
 r(S*T)=ae-a(e-r(T))=a r(T).
\]
Transposing the array exchanges the two coordinate sets and
gives the other mixed case.

For two kernels let $A,B$ denote the systems of tests
with the indicated first indices. At plain input their matrix
values are the codimensions $\alpha,\beta$. The codimension
of the simultaneous kernel is
\[
 \mathcal N_{12}\left(\begin{pmatrix}
       A\otimes 1_e\\ 1_d\otimes B
 \end{pmatrix}\right)
 =\mathcal N_{12}^{\rm op}
 \left(\begin{array}{cc} A^{\rm t}\otimes 1_e&
                        1_d\otimes B^{\rm t}\end{array}\right).
\]
Here the opposite matrix function transposes the matrix,
exchanges covector and column indices and negates shifts. It has
the product and domination properties just proved, and
\eqref{eq:cutrule} by reflection, with original covector shifts
$-c$ for new column shifts $c$. The two-image calculation
for this function gives $\alpha e+d\beta-\alpha\beta$.
Subtracting from $de$ gives $(d-\alpha)(e-\beta)$.

\paragraph{Elimination.}
It remains to allow projections of solution spaces.
\begin{lemma}[Elimination of linear conditions]
Fix\label{res:modelim} a word $T$ and suppose \eqref{eq:indprod} holds for all images of
$N=\bigoplus U_i$ and all $N\cap\ker k$, with the $U_i$
generating steps or full spaces on coordinates disjoint from
those of $T$. Then \eqref{eq:indprod} holds for every word
$S$ on these coordinates.
\end{lemma}
\begin{proof}
Every word has a presentation $S=p(N\cap\ker k)$.
Use a separate variable for every input and intermediate
output, restricting the inputs to their specified spaces
and allowing full spaces for the other variables. For a sum
impose $z=x+y$, for an intersection $z=x=y$, for an image
$z=Ax$ and for an inverse image $Az=x$. Stack the equations
as $k$ and project onto the last output by $p$. Induction
on the expression shows that the permitted outputs are
precisely $S$, without requiring unique intermediate values.

Write $B=N\cap\ker k$ and $B'=B\cap\ker p$.
Applying $p$ to each column sends $B*T$ into $S*T$,
since every new covector is a linear combination of old
covectors in $T$. The kernel is $B'*T$, where $B'$ uses
the single stacked constraint $\binom{k}{p}$. Hence
\[
 r(S*T)\ge r(B*T)-r(B'*T)=(r(B)-r(B'))r(T)=r(S)r(T).
\]
Conversely put $C=\binom{k}{p}N$. The first projection on
$C*T$ has image in $(kN)*T$ containing $k(N*T)$, and
\[
 r(k(N*T))=r(N*T)-r(B*T)=r(kN)r(T)=r((kN)*T).
\]
Thus strictness gives surjectivity. The kernel is $0\oplus(S*T)$.
Indeed $(0,v)\in C$ precisely when $v\in p(N\cap\ker k)$,
and the further conditions on the covectors in the zero
block hold automatically. The same projection $C\to kN$
has kernel $0\oplus S$. Subtracting the two image ranks from
their respective domain ranks gives
\[
 r(S*T)=r(C*T)-r((kN)*T)=(r(C)-r(kN))r(T)=r(S)r(T).
\]
\end{proof}
Apply Lemma~\ref{res:modelim} first with $T$ of either basic
form and then with the roles reversed. For the extension to
rank limits, write $S*T$ as the intersection of $e$ copies
of $S$ with $d$ copies of $T$ after permuting coordinates.
The rank distance $d_*$ satisfies
\[
 d_*(S*T,\widetilde S*\widetilde T)
 \le e\,d_*(S,\widetilde S)+d\,d_*(T,\widetilde T).
\]
Thus \eqref{eq:indprod} holds also in the two completed lattices.

\paragraph{Convolution of pair laws.}
\begin{lemma}[Convolution on disjoint coordinates]
Suppose\label{res:smodconvolution} the rank product formula \eqref{eq:indprod} holds for
words on two disjoint sets of coordinates. Let $(P,Q)$ and
$(P',Q')$ be pairs of filtrations in the respective generated
lattices. The joint law of $P\boxplus P',Q\boxplus Q'$ is the
convolution of the joint laws of $(P,Q)$ and $(P',Q')$.
\end{lemma}
\begin{proof}
We first treat finite flags with word steps.
For two flags on each set of coordinates, let $U_{ij}$ and $V_{kl}$
be their pairwise intersections as in \eqref{eq:lowerset}.
For any lower set of quadruples the sum of
$U_{ij}\cap V_{kl}$ has rank the sum of $w_{ij}w'_{kl}$.
Indeed in a linear extension write $U^-$ for the sum of the
two immediate predecessors of $U_{ij}$ and similarly $V^-$,
using zero at a missing boundary. The earlier sum contains
\[
 (U^-\cap V_{kl})+(U_{ij}\cap V^-).
\]
Indeed, for the two predecessors $U_1,U_2$ and $V=V_{kl}$,
modularity and \eqref{eq:indprod} give
\[
 r((U_1\cap V)+(U_2\cap V))
 =\big(r(U_1)+r(U_2)-r(U_1\cap U_2)\big)r(V)
 =r(U^-\cap V).
\]
The inclusion is therefore equality. Interchanging the two
sets of coordinates gives the other summand.
Put $U=U_{ij}$, $V=V_{kl}$ and denote the earlier sum by $H$.
The two summands above meet in $U^-\cap V^-$. Hence
\[
 \begin{aligned}
 r(H+(U\cap V))-r(H)
 &\le r(U)r(V)-r(U^-)r(V)-r(U)r(V^-)+r(U^-)r(V^-)\\
 &=w_{ij}w'_{kl}
 \end{aligned}
\]
by modularity and \eqref{eq:indprod}. Both sides sum to one
over the entire order, so each inequality is an equality.
Every lower set is an initial segment of some linear extension.
The sum for a union is the sum of the two corresponding spaces,
so modularity and strictness give the intersection assertion
as in \eqref{eq:lowerset}.

Write $x_i,y_j$ and $x'_k,y'_l$ for the respective weights
in decreasing order. The step at $s$ for the first sum
corresponds to $x_i+x'_k\ge s$, since the two other indices
may take their maximal values. The second step similarly
corresponds to $y_j+y'_l\ge t$. Their intersection has rank
\[
 \sum_{i,j,k,l}w_{ij}w'_{kl}
 \one_{x_i+x'_k\ge s}\one_{y_j+y'_l\ge t}.
\]
All finite identities persist for steps in the completed
lattices by continuity in rank. For general flags clip
and round the weights. The sums converge in filtration
distance by nonexpansion. To see convergence of the pair
laws, suppose $d(F_n,F)\to0$ and let $(X_n,X)$ have their
joint law. For every $\epsilon>0$,
\[
 \begin{aligned}
 d_*((F_n)_s,F_s)
 &=\Pr(\one_{X_n\ge s}\ne\one_{X\ge s})\\
 &\le\Pr(|X-s|\le\epsilon)+\epsilon^{-2}d(F_n,F)^2 .
 \end{aligned}
\]
At a continuity point of the marginal the right side tends
to zero on taking $n\to\infty$ and then $\epsilon\downarrow0$.
Intersecting two such steps thus gives convergence of the
joint tails at all pairs of marginal continuity points.
This proves weak convergence. Taking the product of independent
laws and then applying addition preserves weak convergence,
so the convolution identity passes to the limit.
In particular
adding a common independent centered summand preserves distance.
\end{proof}

\subsection{Changing the probability space}\label{sec:changelimits}\label{part:127}
We extend the construction from binary coordinates to finite
uniform spaces, allow jumps at negative times and obtain a
Gaussian joint law for each pair of paths. At each step we
preserve the product formula \eqref{eq:indprod} of
Section~\ref{sec:prodwords}.

\paragraph{Changing indices.}
Let $f=J$ or $\Delta_p$.
We use block additivity, the lower bound
by the diagonal on triangular matrices, unimodular covector operations
and integral column combinations respecting path and shift.
For $J$ these follow directly at each level.

For the triangular
bound project the image onto the lower covectors and use the
upper diagonal image inside the kernel.
Integrate after
subtracting the respective reference steps.
For $\Delta_p$
we proved these rules before the separation argument.
\begin{lemma}[Continuity under a change of paths]
Let\label{res:modpath} $A$ be integral and contain the standard columns.

For either $f=J$ or $f=\Delta_p$ and fixed shifts $\beta$,
\begin{equation}\label{eq:labelcost}
 |f(A,E,\beta)-f(A,E',\beta)|
 \le\sum_i J(E_i,E'_i;0)
 \le\sum_i \operatorname{dist}(\Phi(E_i),\Phi(E'_i)).
\end{equation}
\end{lemma}
\begin{proof}
Here the middle term uses the two-column tests. Start with
\[
 \begin{pmatrix}A&0&0\\0&1&1\end{pmatrix}
 \longrightarrow
 \begin{pmatrix}A&A&A\\0&1&1\end{pmatrix}
 \longrightarrow
 \begin{pmatrix}A&0&A\\0&1&1\end{pmatrix},
\]
with lists $E',E',E$ and shifts $\beta$ on each.
First add $A$ times the lower covectors to the upper covectors,
then subtract the first column block from the second.
Apply
the comparison to the composite $A_0\mapsto P A_0 Q$ and its
inverse.

Only the end matrices need contain the standard columns.
In the last matrix put the lower covectors first and the
second column block first. The diagonal blocks are $1$ and
$(A\ A)$. Denote by $s_i$ the test with columns $(1,1)$,
paths $(E'_i,E_i)$ and shifts $(0,0)$. Block additivity on
the left and the triangular bound on the right give
\[
 f(A,E',\beta)+\sum_i(\beta_i+f(s_i))
 \ge \sum_i\beta_i+f((A\ A),(E',E),(\beta,\beta)).
\]
Retain just the columns indexed by $E$ in the last term.
Since $f\le J$,
\[
 f(A,E,\beta)-f(A,E',\beta)
 \le\sum_i J(E_i,E'_i;0).
\]
For the centered pair law $(X_i,X'_i)$,
\[
 J(E_i,E'_i;0)=\mathbb E(X_i-X'_i)_+
 =\tfrac12\mathbb E|X_i-X'_i|\le\|X_i-X'_i\|_2 .
\]
Interchange $E,E'$ to get \eqref{eq:labelcost}.
\end{proof}

\paragraph{Reading the ranks from the integrals.}
\begin{lemma}[Recovering word ranks from shifted integrals]
Let\label{res:smodrecover} the family of paths contain the origin $O$,
realized by the filtration of weight zero. The values of $J$ on
integral tests from this family containing the standard columns,
with arbitrary real shifts, determine the ranks of all words in
the steps and hence the completed generated rank lattice up to
isometry. If these integrals converge to those of another such
model, the word ranks converge as well, provided the origin is
realized exactly throughout and the other limiting marginals are
atomless.
\end{lemma}
\begin{proof}
For a rational matrix $A$ and thresholds $b_i$, clear denominators
by a common nonzero multiple, which preserves the image at each
level. Use shifts $-b_i$ and adjoin $I_{d_0}$ with every new path
equal to $O$ and every new shift equal to $u$. These columns span
the full space for $t\le u$ and vanish for $t>u$. Write
\[
 R(t)=r\left(\sum_i A_{\cdot i}\Phi(E_i)_{t+b_i}\right),
 \qquad J_u=d_0u+\int_u^\infty R(t)\dd t .
\]
In particular, for every $u$ the image rank is given by
\[
 d_0-\frac{J_u-J_{u-h}}h
 =\frac1h\int_{u-h}^u R(t)\dd t
 \longrightarrow R(u)\qquad(h\downarrow0).
\]
Indeed for $t<u$ the nested input steps give
\[
 0\le R(t)-R(u)
 \le\sum_i\big(r(\Phi(E_i)_{t+b_i})-r(\Phi(E_i)_{u+b_i})\big)
 \longrightarrow0.
\]
Thus the recovery at $u=0$ also holds at jumps, with the
left-continuous convention for steps.

The reference path matters. For example, if all inputs are a
single centered path $E$, order the columns by decreasing shift
and retain each column which increases their span. Each omitted
column is a linear combination of earlier columns whose steps
contain its step at every level. The retained columns form a basis, so $J$ is the sum of
their shifts, independently of $E$. Yet at zero the step has
rank $1/2$ for a nondegenerate centered Gaussian and rank one for
$O$.

For convergence use, in every model,
\[
 \int_a^b R(t)\dd t=J_a-J_b+d_0(b-a).
\]
The right side converges for every fixed $a<b$. For $h>0$,
\[
 \frac1h\int_0^h R(t)\dd t\le R(0)
 \le \frac1h\int_{-h}^0 R(t)\dd t .
\]
The two averages determine the limiting rank at zero when
the limiting marginals are continuous at the thresholds. Indeed
\[
 |r(\textstyle\sum A_{\cdot i}U_i)-r(\sum A_{\cdot i}V_i)|
 \le\sum_i(r(U_i,V_i)+r(V_i,U_i))
\]
by bounding both relative ranks. For $O$ a nonpositive
threshold gives the full space, so one may replace it by $-1$
when computing $R(0)$. A positive threshold gives zero and
the column may be deleted. These reductions work identically
in every model. Thus the two averages converge for each $h$
and their limits tend to the same rank as $h\downarrow0$.

The assertion extends to every word by
\[
 r(p(N\cap\ker k))=r\left(\binom{k}{p}N\right)-r(kN)
 \qquad(N=\textstyle\bigoplus_i U_i).
\]
Here the kernel of projection from the joint image to $kN$
is $0\oplus p(N\cap\ker k)$. To see explicitly that this
includes every word, take two presentations $(N_i,k_i,p_i)$.
On $N_1\oplus N_2$ impose $k_1x_1=k_2x_2=0$.
For a sum use output $p_1x_1+p_2x_2$. For an intersection
impose also $p_1x_1-p_2x_2=0$ and retain $p_1x_1$.
A matrix image replaces $p$ by $Ap$, and an inverse image
adjoins a free variable $z$ with $Az=px$ and output $z$.
The free coordinates are full steps of $O$. This gives the
presentations of Lemma~\ref{res:modinputs} by induction, with
separate variables even for repeated steps. The map sending a
word to the same word in the new steps preserves rank, as
does its application to any sum of words. Hence it respects
zero distance, extends to the completions and is onto by density.
In particular any permutation fixing $O$ and preserving the
integrals acts by an isometry, since
\[
 d_*(S,T)=2r(S+T)-r(S)-r(T).
\]
\end{proof}

\paragraph{Binary approximation.}
Retain equality at nonpositive times.
On disjoint infinite
binary strings approximate a uniform $m$-letter coordinate by
$\lfloor m a_k/2^k\rfloor$, $a_k$ its first $k$ binary digits read as
an integer.
The preimage count of a letter $j$ is
\[
 \left\lceil (j+1)2^k/m\right\rceil-
 \left\lceil j2^k/m\right\rceil,\qquad 0\le j<m .
\]
Thus each probability differs from $1/m$ by at most $2^{-k}$.
Outside the finitely many partition endpoints the limiting
binary fraction is in the interior of one interval, so all
sufficiently long prefixes give the same letter.
For any fixed observation
$X$, let $X_k$ be the corresponding pullback.
The joint entropy
of $(X_k,X_l)$ and each marginal entropy tend to $H(X)$ by
continuity on a fixed simplex.
By \eqref{observation},
\[
 d(\mathcal F(X_k),\mathcal F(X_l))
 \le\sqrt{H(X_k,X_l)-H(X_k)}
   +\sqrt{H(X_k,X_l)-H(X_l)}\longrightarrow0.
\]
Suppose the successive observations $X_r$ on the positive
time axis have finite interval lengths $a_r$, omitting the
final trivial observation. Let $P_m$ be the path filtration
through interval $m$, taking the trivial observation thereafter,
and $D_m=a_m\mathcal F(X_m)$. With $P_0=0$ the inverse entropy
functions of $P_m,P_{m-1},D_m$ are $u+v,u,v$, where
\[
 u=\sum_{r<m}a_r\one_{(0,H(X_r)]},\qquad
 v=a_m\one_{(0,H(X_m)]}.
\]
All observations belong to one chain. Thus
\[
 \begin{aligned}
 \|P_{m-1}\boxplus D_m\|^2&=\int(u+v)^2=\|P_m\|^2,\\
 [P_m,P_{m-1}\boxplus D_m]
 &\ge [P_m,P_{m-1}]+[P_m,D_m]=\int(u+v)^2
 \end{aligned}
\]
by the pair law and \eqref{eq:superpair}. Hence
$P_m=P_{m-1}\boxplus D_m$. Applying this recursion with
the same intervals to both pullbacks bounds their distance by
\[
 \sum_r a_r d(\mathcal F((X_r)_k),\mathcal F((X_r)_l))\longrightarrow0
\]
by nonexpansion.

Take filtration limits. By Lemma~\ref{res:modpath} the
matrix functions, including every local function, are Cauchy
at fixed shifts. For $J$, the integrated relative rank bound
in the proof of Lemma~\ref{res:modcommon} below gives
\[
 |J_A(P^{(k)})-J_A(P)|\le\sum_i d(P_i^{(k)},P_i)\to0
\]
for the pullbacks $P^{(k)}$ and their limits $P$. This estimate
uses only the pair laws and subadditivity of relative rank.
For two paths on a chain, the covariances of the approximating
Gaussian pairs are finite sums of terms
$a_r a'_s\min\{H((X_r)_k),H((X'_s)_k)\}$.
The same formula applies to both variances. Thus their
covariance matrices converge, and the Gaussian laws converge
weakly, also in the singular case. To identify the limiting
law with the pair law of the limiting flags, it suffices to
check joint tails at marginal continuity points.

For $P_k\to P$ in filtration distance let $(X_k,X)$ have
their joint rank law. For $\epsilon>0$,
\[
 \begin{aligned}
 r((P_k)_b,P_b)+r(P_b,(P_k)_b)
 &\le\Pr(|X-b|\le\epsilon)+\Pr(|X_k-X|>\epsilon)\\
 &\le\Pr(|X-b|\le\epsilon)+\epsilon^{-2}d(P_k,P)^2 .
 \end{aligned}
\]
Thus the steps converge in rank at continuity points, and
the same is true of intersections of two such steps. Each
limiting marginal is Gaussian by convergence in second
moment distance. In the zero variance
case all strict drops of entropy occur at zero, and the
pullbacks already give the origin. Hence by continuity of
the finite lattice operations and matrix images,
\eqref{eq:indprod} passes to words on disjoint coordinates.
For a finite permutation of patterns, the two pullbacks
before and after permutation can be matched by a binary permutation
except on a set of mass tending to zero.

For a finite set of patterns $\Omega$, write $n_k(x)$ for
the number of binary strings of the chosen length giving
$x$, and $N_k=\sum_x n_k(x)$. For a permutation $\pi$,
match $\min(n_k(x),n_k(\pi x))$ strings for each $x$ and
complete the bijection arbitrarily. The unmatched proportion is
\[
 \frac{1}{2N_k}\sum_{x\in\Omega}|n_k(x)-n_k(\pi x)|
 \longrightarrow0
\]
by uniformity of the limiting distribution. Use this one
bijection for all observations in the finite list. For each
observation the disagreement probability is bounded by the
unmatched proportion, so the joint law tends to the diagonal
coupling. The entropy estimate and the chain decomposition
therefore give a distance tending to zero for each pair of
matched paths. By \eqref{eq:labelcost} their matrix values
differ by $o(1)$. The binary permutation preserves the
original matrix values exactly. Both limiting functions are
thus invariant, and Lemma~\ref{res:smodrecover} gives the
action on the completed lattice.
We also
retain invariance of both matrix functions under adjoining
a common path on disjoint coordinates.

For $J$ the binary assertion
follows from the same block equality and matching argument
as for $q_p$, using $F$ in place of $F_p$ with
\eqref{tensorlink}.
In passing to the limit use disjoint
binary strings for the two sets of coordinates.

\paragraph{Common translation.}
On a finite support $I$ write $E^\rho(t)=E(t-\rho)$,
extending to unused coordinates by the convention in
Section~\ref{sec:geometry}. Write $Z_I$ for the filtration of
the complete observation on $I$. For sufficiently large $\rho$
all paths in a given finite list are in the preceding model.
For $h\ge0$ the chain calculation gives
\[
 \Phi(E^{\rho+h})=\Phi(E^\rho)\boxplus hZ_I.
\]
\begin{lemma}[Addition of a common filtration]
Suppose\label{res:modcommon} $A$ contains the standard columns.

For arbitrary flags $P_i$ let $J_A(P)$ denote \eqref{matrixJ}
with fixed shifts. If $Y$ is another flag, then
\begin{equation}\label{eq:commonflag}
 J_A((P_i\boxplus Y)_i)\le J_A(P)+d_0m(Y).
\end{equation}
\end{lemma}
\begin{proof}
Let $Q$ be the filtration obtained from $P$ by applying $A$
with the given shifts. For every $a,b$,
\[
 A_{\cdot i}\big((P_i)_{a-\beta_i}\cap Y_b\big)
 \subseteq Q_a\cap (Y_b)^{\oplus d_0}.
\]
For finite flags, sum these inclusions over the columns and
over the pairs of steps with $a+b\ge t$. By \eqref{eq:rankadd},
the new output at $t$ is contained in
$(Q\boxplus Y^{\oplus d_0})_t$. Integrate ranks after subtracting
$d_0\one_{t<0}$ on both sides. The right hand side has integral
$J_A(P)+d_0m(Y)$ by additivity of the mean.
To extend this to arbitrary flags we use continuity in each input.

Indeed let $Q,Q'$ be the two output flags. The images of
$(P_i)_{t-\beta_i}\cap(P'_i)_{t-\beta_i}$ belong to both
output steps. Subadditivity of relative rank gives
\[
 r(Q_t,Q'_t)\le
 \sum_i r\big((P_i)_{t-\beta_i},(P'_i)_{t-\beta_i}\big).
\]
Indeed, modulo $Q'_t$ each column map factors through the
quotient of $(P_i)_{t-\beta_i}$ by its intersection with
$(P'_i)_{t-\beta_i}$. In the pair law $(X_i,X'_i)$ the
integral of its relative rank is
\[
 \int_\R\Pr\{X'_i<t-\beta_i\le X_i\}\dd t
 =\mathbb E(X_i-X'_i)_+ .
\]
Interchanging the flags therefore gives
\[
 |J_A(P)-J_A(P')|\le\sum_i\mathbb E|X_i-X'_i|
 \le\sum_i d(P_i,P'_i).
\]
Consequently the error made on the left of \eqref{eq:commonflag}
by finite approximations $P'_i,Y'$ is bounded by
$\sum_i(d(P_i,P'_i)+d(Y,Y'))$ by contraction of addition.
The mean on the right is continuous by Cauchy--Schwarz.
\end{proof}

Thus the translated $J$ decreases and is bounded below by the
sum of the shifts of any chosen standard columns.
Write $J_\rho(A,E,\beta)$ and $\Delta_{p,\rho}(A,E,\beta)$
for the old functions at $(A,E^\rho,\beta)$. For any fixed
admissible $\rho_0$ and $\rho\ge\rho_0$,
\[
 \sum_{a=1}^{d_0}\beta_{i(a)}
 \le\Delta_{p,\rho}\le J_\rho\le J_{\rho_0},
 \qquad A_{\cdot i(a)}=\mathbf e_a .
\]
The first inequality follows by retaining just the indicated
columns. Thus $J_\rho$ has an ordinary limit $J_{\rm lim}$.
Take all local limits $\Delta_{p,{\rm lim}}$ along one
ultrafilter tending to $+\infty$, using the displayed bounds
for each fixed test. Enlarging $I$ to $I\sqcup D$ introduces
the translated origin on $D$, a common independent path with
filtration $\rho Z_D$ for $\rho\ge0$. Its removal at each
such $\rho$ proves independence of the support used in the
limit.

For the global integral, a fixed additional time translation
$h$ and a dilation $a>0$ act by
\[
 J_\rho(A,E^h,\beta)=J_{\rho+h}(A,E,\beta),\qquad
 J_\rho(A,aE,a\beta)=aJ_{\rho/a}(A,E,\beta)
\]
for all sufficiently large $\rho$, since $(aE)^\rho=a(E^{\rho/a})$.
Thus $J_{\rm lim}$ is invariant under the first operation and
homogeneous under the second. For the local functions the
shift used below is a shift of column weights. At the
\emph{same} $\rho$ we have
\[
 \Delta_{p,\rho}(A,E,\beta+c\mathbf1)
     =\Delta_{p,\rho}(A,E,\beta)+d_0 c .
\]
This passes to the ultralimit without any reindexing.

For addition of a common independent path translate both
lists on the union of the supports. The two lists have the
same first component and differ on the extra coordinates by
the choice of common independent path. Remove this component
from each list before taking limits.

For fixed $s$, finite $\mathcal P$ and $\epsilon>0$ choose
weights $w^{(\rho)}$ for \eqref{subg}--\eqref{matrixentropy}
on the translated data. Their ultralimit in the product of
the finitely many closed simplices has the same support
restrictions. For every fixed $\beta'$ pass to the limit in
\eqref{subg} with these same weights. In \eqref{matrixentropy}
use continuity of $w\log(|A_{ai}|/w)$ at $w=0$ with value zero
on the allowed entries. This proves both bounds simultaneously.

\paragraph{Realizing the translated limit.}
Here we detail why the large common flag can be removed.
For a finite increasing chain $0=C_0\subset\cdots\subset C_m=V$
replace a subspace $S$ in each power by the list
\[
 \operatorname{gr}_j S=((S\cap C_j^d)+C_{j-1}^d)/C_{j-1}^d.
\]
Use the sum of the quotient ranks.

This preserves rank by
telescoping and thus preserves marginal laws of flags.
\begin{lemma}[Limit along a finite filtration]
For\label{res:modgraded} $A$ containing the standard columns and a finite centered flag $Y$ on this chain, with strictly decreasing
weights $y_j$ on the successive quotients,
\begin{equation}\label{eq:grlimit}
 J_A(\operatorname{gr}P)=\lim_{h\to\infty}
 J_A((P_i\boxplus hY)_i).
\end{equation}
\end{lemma}
\begin{proof}
For finite inputs choose $M$ bounding the absolute shifted
weights. Take $h$ so large that $h(y_j-y_{j+1})>2M$ for all $j<m$.
For $|t-hy_j|\le M$, the contributions of layers before
$j$ fill $C_{j-1}$ in each input, and later layers contribute
zero. By \eqref{eq:rankadd} the $i$th shifted input step is
\[
 C_{j-1}+\big(C_j\cap(P_i)_{t-hy_j-\beta_i}\big).
\]
The standard columns carry the first summands onto
$C_{j-1}^{d_0}$. Write $Q^{(h)}$ for the translated output and
$Q_j$ for the output computed on the $j$th quotient. Then
\[
 r(Q^{(h)}_{hy_j+s})=d_0 r(C_{j-1})+r((Q_j)_s)
 \qquad(-M\le s\le M).
\]
Indeed the image modulo $C_{j-1}^{d_0}$ is the sum of
the column images on the quotient. No commutation of grading
with sums of arbitrary subspaces is needed. Between the
intervals the output is constant. Hence the jumps from
$Q_j$ retain their ranks, of total $d_0(r(C_j)-r(C_{j-1}))$,
and their weights increase by $hy_j$. The change from the
graded integral to the translated integral is therefore
\[
 hd_0\sum_j y_j\big(r(C_j)-r(C_{j-1})\big)=hd_0m(Y)=0 .
\]
For arbitrary inputs let $P_i^{(n)}$ be finite approximations
and put $\eta_n=\sum_i d(P_i,P_i^{(n)})\to0$.
By nonexpansion and the estimate in Lemma~\ref{res:modcommon},
\[
 \sup_{h\ge0}
 \left|J_A((P_i\boxplus hY)_i)-
        J_A((P_i^{(n)}\boxplus hY)_i)\right|\le\eta_n.
\]
By the contraction under grading proved below, the graded
integrals differ by at most $\eta_n$ as well. For fixed $n$
the finite calculation is exact once $h$ is sufficiently
large, with a threshold allowed to depend on $n$. Consequently
\[
 \limsup_{h\to\infty}
 \left|J_A((P_i\boxplus hY)_i)-J_A(\operatorname{gr}P)\right|
 \le2\eta_n .
\]
Let $n\to\infty$.

Indeed grading preserves the marginal ranks and
$\operatorname{gr}(P_a\cap Q_b)\subseteq
(\operatorname{gr}P)_a\cap(\operatorname{gr}Q)_b$.
For weights in $[-R,R]$ the pair laws give
\[
 \begin{aligned}
 &d(P,Q)^2-d(\operatorname{gr}P,\operatorname{gr}Q)^2\\
 &\quad=2\int_{[-R,R]^2}
 \big(r((\operatorname{gr}P)_a\cap(\operatorname{gr}Q)_b)
       -r(P_a\cap Q_b)\big)\dd a\,\dd b\ge0 .
 \end{aligned}
\]
This follows by integrating the joint upper tails to compute
the product of the weights shifted by $R$. Clipping and passage
to the limit give the contraction for arbitrary flags.
\end{proof}

Suppose $Y$ is a centered finite increasing function of $Z_I$,
meaning that its weights are a nondecreasing step function of
the weight of $Z_I$. Put $P_i=\Phi(E_i^\rho)$. Then
\[
 J_{\rm lim}(A,E,\beta)\le J_A(\operatorname{gr}P)\le J_A(P).
\]

For the lower bound approximate $hY$ for fixed $h$ in second
moment by centered nondecreasing Lipschitz functions $g(Z_I)$.
Indeed $Z_I$ has a continuous normal law if $|\Omega_I|>1$.
Replace each jump by a linear segment on a shrinking interval
and subtract the mean. Bounded convergence gives the assertion.
For a singleton pattern space $Y=0$. For $s$ at least the
Lipschitz constant, $sZ_I-g(Z_I)$ in weight coordinates is
another increasing centered flag on the same chain.

For $0<h<\infty$ keep this approximating function fixed.
On the common lower sets of \eqref{eq:lowerset} the functions
$g(v)$ and $sv-g(v)$ are nondecreasing in $v$. Hence for
finite flags the weight of the iterated sum is
$u+g(v)+(sv-g(v))=u+sv$, where $u,v$ are the weights of
$P_i,Z_I$. Clipping and rounding $P_i,Z_I$ and using the
Lipschitz bounds of the two functions give
\[
 (P_i\boxplus g(Z_I))\boxplus(sZ_I-g(Z_I))
 =P_i\boxplus sZ_I
\]
also in the completion. The subtraction inside parentheses
is in weight coordinates.
In particular, for $s$ sufficiently large,
\[
 J_{\rm lim}\le J_{\rho+s}
 =J_A\big((P_i\boxplus sZ_I)_i\big)
 \le J_A\big((P_i\boxplus g(Z_I))_i\big)
\]
by Lemma~\ref{res:modcommon}. Passing to the approximation
limit at fixed $h$ and using \eqref{eq:commonflag} gives
\[
 J_{\rm lim}\le J_A\big((P_i\boxplus hY)_i\big)\le J_A(P).
\]
Now let $h\to\infty$ in Lemma~\ref{res:modgraded}.

For $\rho\ge1$ choose the chain by truncating $\rho Z_I$
and subdividing the remaining interval. On each layer of
positive rank take $l_j$ to be the conditional mean of the
weight $\rho Z_I$ there. Discard zero ranks and combine equal
adjacent means. The resulting step function satisfies
\[
 \sum_j l_j r(C_j,C_{j-1})=0,\qquad
 \|\rho Z_I-l(Z_I)\|_2\le \rho^{-1},
\]
since conditional expectation minimizes the squared error
and the truncation and mesh may depend on $I,\rho$.
Subtract $l_j$ from all weights on layer $j$.

The output integrals
are unchanged since $\sum_j l_j r(C_j,C_{j-1})=0$.
Indeed, the standard columns make the output on layer $j$
have total rank $d_0r(C_j,C_{j-1})$, and its weights decrease
by $l_j$. The origin before subtraction is $\rho Z_I$,
so replacing the resulting flag by zero changes each test by
at most $\rho^{-1}$ per occurrence by Lemma~\ref{res:modcommon}.
For any $E$ the resulting marginal is the law
of $U_\rho-l(Z_I)$ in the joint law of $P=\Phi(E^\rho)$
and $Z_I$.

This follows from the definition of the graded ranks
by successive differences.
The chain formula gives
\[
 U_\rho-\rho Z_I\ \sim\
 N\left(0,\int q_E^2\right)
\]
in weight coordinates. Thus the marginals converge in second
moment, including at zero variance.

Take a rank ultralimit of these models, directing the finite
supports by inclusion and $\rho$ to infinity.
Concretely take
limits of all ranks of finite expressions at the specified
thresholds, quotient by zero rank distance and complete as in
Section~\ref{sec:matrep}.

Equivalently the finite matrix image
ranks give the presentation there, with ordinary full inputs
and ordinary equations.
At continuous thresholds left
continuity follows from the limiting marginal, and for the
origin use the single jump.

For zero variance, $\int q_E^2=0$ forces every strict
drop of entropy to occur at time zero.
Indeed a drop of size
$h>0$ at $b$ contributes $hb^2$ to this integral.
A strict
coarsening on the finite uniform space strictly decreases
entropy.

Thus the path is the origin, including when the
pattern space is a singleton.
For a fixed matrix and fixed shifts let $R(t)$ denote any of
the resulting output ranks in \eqref{matrixJ}. On $[-B,B]$,
$R$ decreases from at most $d_0$ to at least zero. On a partition
of mesh $\delta$ containing zero, its upper and lower sums differ
by at most $d_0\delta$. The finite sums pass to the ultralimit.
For a shifted input weight $X$ the two tails satisfy
\[
 \int_B^\infty\Pr(X\ge t)\dd t+
 \int_{-\infty}^{-B}\Pr(X<t)\dd t
 =\mathbb E(|X|-B)_+\le B^{-1}\mathbb E X^2 .
\]
The standard-column bounds after \eqref{matrixJ} thus give
a uniform $O(B^{-1})$ tail for the centered integrand.
Let $\delta\downarrow0$ and then $B\to\infty$. The bounds
$J_{\rm lim}\le J_A(\operatorname{gr}P)\le J_\rho$ and the
vanishing correction at the origin identify the integral
with $J_{\rm lim}$.
Keep only the completed lattice generated by the steps.
For a finite permutation $\pi$ of patterns, enlarge the support
to contain its coordinates. Then $(\pi E)^\rho=\pi(E^\rho)$,
so the two limiting matrix functions are invariant by the
binary approximation above. By Lemma~\ref{res:smodrecover},
substitution $\Phi(E)_b\mapsto\Phi(\pi E)_b$ in every word
preserves $d_*$ and hence respects equality. Its inverse is
substitution by $\pi^{-1}$. The substitutions commute with
the lattice operations and matrix maps and satisfy the group
law on words, hence also on the completion by continuity.

\paragraph{Independence after translation.}
For two disjoint supports $I,I'$ it suffices by rank recovery
to realize the integrals on lists each of whose entries uses
one of these supports. Use two successive gradings by finite
chains of $Z_I,Z_{I'}$, subtracting the layer constants of
each. We verify the rank calculation for this procedure.

Grading by a chain on $I$ carries the words on $I'$ to a
lattice with the same operations and ranks.
On a layer
$C_j/C_{j-1}$ a word $T$ on $I'$ has rank
$r(C_j,C_{j-1})r(T)$ by \eqref{eq:indprod}.
The natural
inclusions for sums, intersections and matrix images are
equalities by these ranks, using modularity and kernels.

Indeed let $A$ have $e$ inputs and $e'$ outputs. Then
\begin{align*}
 r\big(A(T\cap C_j^e)\big)
 &=r(T\cap C_j^e)-r((T\cap\ker A)\cap C_j^e)\\
 &=r(C_j)\big(r(T)-r(T\cap\ker A)\big)
 =r((AT)\cap C_j^{e'}).
\end{align*}
The inclusion is therefore equality. Taking the addition map
on $T\oplus T'$ gives preservation of sums. Passing to the
layer quotient preserves images and sums. The inclusion for
intersections is then equality by modularity and the rank
factor $r(C_j,C_{j-1})$. For inverse images under $A$ use
\[
 r(A^{-1}T')=r(\ker A)+r(T'\cap\operatorname{im} A).
\]
The kernel and image of a scalar matrix are coordinate
subspaces after changes of basis. Their layer ranks scale by
the same factor, so the inclusion for inverse images is also
equality.

For a subspace on the
first side in a layer, represented by
$C_{j-1}^d\subset S\subset C_j^d$, its array intersection with
the graded $T$ has rank
\[
 r(S*T)-r(C_{j-1}^d*T)=r(S,C_{j-1}^d)r(T).
\]
Indeed reduce $S*T$ modulo $C_{j-1}$ in every entry.
Each covector in the graded $T$ lifts independently to
$T\cap C_j^e$. The column conditions hold for these lifts
because $C_{j-1}^d\subseteq S$. Thus reduction is surjective
onto the indicated array intersection, with kernel
$C_{j-1}^d*T$. The displayed difference follows by
\eqref{eq:indprod}. Here the inverse images of first-side words
in the quotient are again first-side words. For example a matrix
$B$ with $f$ outputs sends the image of $S$ to the image of
$BS+C_{j-1}^f$, and a preimage is computed by taking the
ordinary preimage of the lifted word and intersecting with
the upper layer in the domain. The same reasoning permits
the second grading with the roles exchanged.

Here are the details of the two successive passages to
quotients. Enlarge each empty support by a different unused
coordinate, so both complete observations have positive entropy.
Write $Z=Z_I$, $Z'=Z_{I'}$. At a fixed common translation
$\rho$ the columns have flags $P_i\boxplus Q_i$ from the two
sides. For an original column on $I$ one has $Q_i=\rho Z'$,
and for one on $I'$ one has $P_i=\rho Z$.

Let $C$ be a finite chain of steps of $Z$. Write $G_C$ for
grading along $C$ and $G_C^l$ for grading followed by subtraction
of a constant $l_j$ on layer $j$. For $P,Q$ on the two sides,
respectively, we have
\[
 G_C^l(P\boxplus Q)=G_C^l(P)\boxplus G_C(Q).
\]
Indeed, first take finite flags and $l=0$. On layer $j$,
$G_{C,j}(P_a\cap Q_b)$ lies in
$G_{C,j}(P_a)\cap G_{C,j}(Q_b)$. Their ranks are both
\[
 \big(r(P_a\cap C_j)-r(P_a\cap C_{j-1})\big)r(Q_b)
\]
by the two array identities above.
Summing at $a+b\ge t$
gives inclusion of the step of the right side in the graded
step on the left.
For arbitrary thresholds the displayed rank product summed
over $j$ gives the product of the two original marginal tails.
Thus the weights of $G_C(P),G_C(Q)$ have the product law,
just as for $P,Q$. The weights of the two sums therefore
have the same convolution law, and grading the sum does not
change its marginal. The inclusions on all layers have equal
total rank, so equality holds on each layer.
Subtracting $l_j$ just translates the level there.
Rounding and clipping give the general case.
Also $G_C$
commutes with sums of two flags both on the second side,
by preservation of its lattice operations.

Put
\[
 F(u,v)=J_A\big(((P_i\boxplus uZ)\boxplus
                          (Q_i\boxplus vZ'))_i\big),\qquad u,v\ge0.
\]
One may regroup two flags on one side and one on the other.
For finite flags the two orders both sum the triple
intersections above the prescribed total weight, by the
lower-set computation for convolution. Approximation gives
the assertion for general flags. Thus \eqref{eq:commonflag}
makes $F$ decreasing in each argument. Since the complete
observation on the union gives $Z\boxplus Z'$, we have
\[
 \inf_{u,v} F(u,v)=\lim_{u\to\infty} F(u,u)=J_{\rm lim}(A,E,\beta).
\]

Choose $l$ centered and approximating $\rho Z$ as above. For
each fixed $v$, the one-chain bounds for $C$ give
\[
 J_{\rm lim}(A,E,\beta)
 \le J_A\big((G_C^l(P_i)\boxplus
                    (G_C(Q_i)\boxplus vG_C(Z')))_i\big)
 \le F(0,v).
\]
Indeed the lower bound uses $\inf_u F(u,v)$, and subtracting
the centered layer constants leaves the integral unchanged.
Now choose the second chain $D$ from $G_C(Z')$, with centered
constants $l'$ approximating $\rho G_C(Z')$.

To apply the second grading put
$R_i=G_C^l(P_i)\boxplus G_C(Q_i)$. Since $G_C(Z')$ and
$G_C(Q_i)$ belong to the second side, the preceding regrouping
identity gives
\[
 R_i\boxplus vG_C(Z')
 =G_C^l(P_i)\boxplus(G_C(Q_i)\boxplus vG_C(Z')).
\]
Thus the lower bound holds for every common addition
$vG_C(Z')$ to $R$, whereas $J_A(R)\le F(0,0)$.
Applying the one-chain bounds to $D$ and subtracting its
centered constants on the second side gives
\[
 J_{\rm lim}(A,E,\beta)\le
 J_A\big((G_DG_C^l(P_i)\boxplus G_D^{l'}G_C(Q_i))_i\big)
 \le F(0,0).
\]
For independence after the second grading, the first-side
steps on the $C$ layers may now differ from layer to layer.
Their product ranks with a second-side word $T$ add to
\[
 \sum_j r(S_j,C_{j-1}^d)r(T)
 =\left(\sum_j r(S_j,C_{j-1}^d)\right)r(T),
\]
where $S_j$ is the lift on the $j$th layer. Thus the first
side, including its shifted steps, is independent of the
image of the second. The same layer argument now applies
with the two roles exchanged along $D$.
In a column from $I$ the second term has norm
$o(1)$ by the choice of $l'$.
In a column from $I'$ the first
term has norm $o(1)$ by the choice of $l$ and preservation of
the marginal law by $G_D$.

Remove the term on the unused support in each column and use
the zero filtration for $O$. Each removed term has norm at
most $\rho^{-1}$, and for $O$ both terms have this bound.
By Lemma~\ref{res:modcommon} a test with $n$ columns therefore
changes by at most $2n/\rho$, independently of its shifts.
This applies also after adjoining the identity columns with
path $O$. Since $F(0,0)\to J_{\rm lim}(A,E,\beta)$, these
integrals converge to those of the translated model.
Every path other than $O$
has a Gaussian marginal of positive variance. Lemma~\ref{res:smodrecover}
therefore gives convergence of the ranks of $S,T$ and $S*T$
for any two words on the respective supports. Passing to the
limit in their product formula proves \eqref{eq:indprod}.

\paragraph{Distances and addition.}
For joint weights $U_\rho,U'_\rho$ put
\[
 H_\rho(t)=\mathbb E(U_\rho-U'_\rho-t)_+
 =J_\rho((1\ \ 1),(E,E'),(0,t))-t ,
 \qquad t\ge0 ,
\]
using centering. Define $H'_\rho$ by reversing the two paths.
Both decrease with $\rho$ and
\[
 2\int_0^\infty(H_\rho+H'_\rho)(t)\dd t
 =\mathbb E(U_\rho-U'_\rho)^2
\]
by integrating the two positive parts separately. The first
admissible pair gives an integrable majorant. The same identity
in the limiting realization and dominated convergence give
\[
 d(\Phi(E),\Phi(E'))^2=
 \lim_{\rho\to\infty}d(\Phi_{\rm old}(E^\rho),
                       \Phi_{\rm old}((E')^\rho))^2.
\]
Here and below $\Phi$ denotes the new realization.
Further
common translation is isometric.
On a chain the right side is
$\int(q_E-q_{E'})^2$, since the two inverses increase by the
same constant.
For disjoint pairs the squared distances add,
by convolution before taking limits.

Write $P,Q$ for the two components and $R$ for the combined
path. Independence gives $[P,Q]=0$ and the distance identities give
\[
 \|R\|^2=\|P\|^2+\|Q\|^2,\qquad
 [R,P]=\|P\|^2,\quad [R,Q]=\|Q\|^2 .
\]
Thus \eqref{eq:superpair} gives
$[R,P\boxplus Q]\ge\|R\|^2=\|P\boxplus Q\|^2$.
Expanding the squared distance yields $R=P\boxplus Q$.

Similarly let $P=\Phi(E)$, $Q=h\Phi(E_{\rm full})$ and
$R=\Phi(E^h)$, with $E_{\rm full}$ the unit observation on
$I$. Their inverse entropy functions on the common chain are
$u,v,u+v$, respectively, for $h\ge0$. Hence
\[
 [R,P\boxplus Q]\ge [R,P]+[R,Q]
 =\int (u+v)^2=\|R\|^2=\|P\boxplus Q\|^2 .
\]
This proves $\Phi(E^h)=\Phi(E)\boxplus h\Phi(E_{\rm full})$.

\paragraph{Many independent copies.}
For $n\ge2$ let $\mathcal D_n$ be the divisors of $(n!)^n$,
$D_n=|\mathcal D_n|$. Use $d$ disjoint copies for each
$d\in\mathcal D_n$, each with coefficient
\[
 c_{d,k}=(dD_n)^{-1/2},\qquad 1\le k\le d.
\]
For each letter size split the countably many coordinates into
disjoint infinite subsets indexed by $(d,k)$ and identify each
subset with the original coordinates of that size. Use these
same embeddings for every input and form the product $W_n(E)$
of the dilated paths. Adjoining an unused coordinate before
this operation just adjoins unused coordinates afterwards,
since positive dilation preserves the sign of time. In particular
$W_n(O)=O$. The coefficients satisfy
\[
 \sum_{d,k}c_{d,k}^2=1,\qquad
 \max_{d,k}c_{d,k}=D_n^{-1/2}\to0 .
\]
Already in the translated model, $E$ and $cE$ for $c>0$
lie on one chain with $q_{cE}=c q_E$. Hence for their joint
weights $(U,V)$ the chain distance and norm formulas give
$\mathbb E(V-cU)^2=0$. Thus $\Phi(cE)=c\Phi(E)$.
If $(U,U')$ has the original joint rank law, repeated use of
Lemma~\ref{res:smodconvolution} gives the new law as that of
$\sum_{d,k}c_{d,k}(U_{d,k},U'_{d,k})$ with independent copies.

Let $\varphi$ be the characteristic function of $(U,U')$.
For fixed $\xi\in\R^2$ put $v_\xi=\mathbb E(\xi_1 U+\xi_2 U')^2$.
Centering and the second moment bound give the first formula
below. For the second, the total remainder is bounded by
$\sup_{0<c\le D_n^{-1/2}}|o(c^2)|/c^2$ since
$\sum_{d,k}c_{d,k}^2=1$. Taking the logarithm near $1$ adds
$O_\xi(\sum_{d,k}c_{d,k}^4)=O_\xi(D_n^{-1})$. Thus
\[
 \varphi(c\xi)=1-\tfrac12c^2 v_\xi+o(c^2),
 \qquad
 \prod_{d,k}\varphi(c_{d,k}\xi)\longrightarrow e^{-v_\xi/2}.
\]
L\'evy's continuity theorem \cite[Theorem~3.5.9 and Proposition~3.5.14]{dembo}
gives weak convergence to the centered Gaussian law with the original
covariance, including the singular case.

Write $Z_n$ for the pair of weights and $Z$ for the Gaussian
limit. For $R\ge1$,
\[
 \mathbb E\|Z_n\|_2^2=\mathbb E\|Z\|_2^2
 =\mathbb E(U^2+{U'}^2),\qquad
 \mathbb E[(1+\|Z_n\|_2)\one_{\{\|Z_n\|_2>R\}}]
 \le\frac{2}{R}\mathbb E\|Z\|_2^2 .
\]
Thus continuous functions of at most linear growth also have
convergent integrals, by first multiplying by a continuous
cutoff on the ball of radius $2R$ equal to one up to $R$.

Take the limits of all matrix integrals and local functions
along one free ultrafilter on $n$. The marginal bounds and
the standard columns give boundedness for every fixed test.
Use the limiting ranks of finite words and complete as before.
A permutation of the patterns on any finite support acts by
the same permutation in each copy. Hence all the matrix
values are invariant under simultaneous transport. By
Lemma~\ref{res:smodrecover} this action preserves rank distance
on words. It extends uniquely by continuity to the completion,
and the group law holds there by density.

Every marginal of positive variance is the same atomless
Gaussian for all $n$. A path of zero variance has centered
weight zero, hence is represented by the origin, including
its step at zero. Thus the joint upper tails converge even
when one threshold is an atom, by deleting the constant
constraint if it holds and taking the empty event otherwise.

For words $S,T$ on disjoint coordinates let $S_n,T_n$ be
their evaluations on the copied paths. These still have
disjoint supports. The column and covector conditions defining
$S*T$ are a finite intersection of inverse images, so this
word evaluates to $S_n*T_n$. Lemma~\ref{res:smodrecover} gives
\[
 r(S*T)=\lim_{\mathcal U}r(S_n*T_n)
 =\lim_{\mathcal U}r(S_n)r(T_n)=r(S)r(T),
\]
where $\mathcal U$ denotes the chosen ultrafilter.
Thus \eqref{eq:indprod} persists. Since the limiting covariance
is unchanged, the same squared distance calculations give
addition on disjoint supports and common translation.

This proves the pair assertion for
arbitrary paths.
The value of the covariance has only been
computed by inverse entropies on chains.

For clarity, \eqref{subg} and \eqref{matrixentropy} hold together
in this last model for every finite list of paths, including
paths with negative jumps.
At each passage (binary approximation,
common translation, then $W_n$), fix the primes, $A,E,\beta$
and the tolerance.

The replacement list of paths is independent
of the offsets.
Take the limit of the corresponding arrays in the
compact product of the covector simplices on the support of $A$,
using the same ultrafilter as for the matrix functions.

For
each $\beta'$ both integrals in \eqref{subg} converge along
this filter, so the one limiting array works for every $\beta'$.
The right side of \eqref{matrixentropy} is continuous on this
product.
No uniformity in the offsets is required.

In particular, positive dilation of all jump times is allowed.
On a fixed support $E$ and $\xi E$ use the same chain, with
$q_{\xi E}=\xi q_E$. The joint weight law is therefore supported
on $(u,\xi u)$, so
\[
 \Phi(\xi E)_{\xi b}=\Phi(E)_b\quad(\xi>0,\ b\in\R).
\]
Indeed the intersection has the full rank of each of the two
steps, even at an atom. Changing variables in \eqref{matrixJ}
now gives $J(A,\xi E,\xi\beta)=\xi J(A,E,\beta)$. In the
local inequalities we use the functions at the dilated inputs
themselves, without presupposing homogeneity of $\Delta_p$.

There is a further consequence important for the local tests.
Partition a common support into disjoint groups $I_j$ and
suppose each input is a product of paths on the groups. For
each $j$ replace that part of every input by $q_j$ copies on
fresh disjoint groups, each dilated by $q_j^{-1/2}$, $q_j$
a positive integer.

Both limiting $J$ and each limiting
$\Delta_p$ are unchanged. In fact for fixed $q\ge1$,
\[
 \frac{\#\{d\in\mathcal D_n:qd\notin\mathcal D_n\}}{D_n}
 \le \sum_{\ell\mid q,\ \ell\ {\rm prime}}
       \frac{\ord_\ell q}{1+n\ord_\ell(n!)}
 \longrightarrow0.
\]
Indeed for $n\ge q$ each exponent $\ord_\ell d$ is uniform
on $\{0,\ldots,n\ord_\ell(n!)\}$ for a uniform divisor $d$.
Only the last $\ord_\ell q$ exponents can cause failure at
$\ell$, giving the bound by summation. For every remaining
divisor the $qd$ copies in the replicated list for this group
and the copies at divisor $qd$ in the original list have
the same coefficient
\[
 q^{-1/2}c_{d,k}=(qdD_n)^{-1/2}.
\]
Choose one matching for the entire group, common to all
columns. Since the matched coordinates have equal letter
sizes and the groups are disjoint, their union extends to
a finite permutation of coordinates.

Unmatched coefficients on either side have total squared weight
$o(1)$, since a divisor contributes exactly $1/D_n$.
Removing
these copies changes each filtration by $o(1)$ in distance,
by independence and centering.

Apply \eqref{eq:labelcost}
before taking limits.
This proves invariance under replication.

For a quantitative version let $E_{ij}$ be the part of
input $i$ on $I_j$, let $E_i^\#$ denote the copied input
and put
\[
 \delta_{j,n}=\frac{\#\{d\in\mathcal D_n:
                                  q_jd\notin\mathcal D_n\}}{D_n}.
\]
The two lists have exactly the same weight of unmatched
copies in each group, since $d\mapsto q_jd$ is injective.
The variance of the omitted part of input $i$, on either
side, is
\[
            V_{i,n}=\sum_j\delta_{j,n}\|\Phi(E_{ij})\|^2 .
\]
Each retained part is orthogonal to its omitted part.

After matching the retained parts the distance for input
$i$ is thus at most $2\sqrt{V_{i,n}}$. The error in either
matrix function is $\le 2\sum_i\sqrt{V_{i,n}}$, uniformly
in the shifts and the matrix with this column set.
This proof also works with repeated columns, individual
fixed positive dilations and any number of plain columns.

In particular for a rational matrix $A$ and arbitrary
thresholds $b_i$ we have
\begin{equation}\label{eq:copyrank}
 r\left(A\bigoplus_i\Phi(E_i^\#)_{b_i}\right)
   =r\left(A\bigoplus_i\Phi(E_i)_{b_i}\right).
\end{equation}
Indeed, as in Lemma~\ref{res:smodrecover}, clear denominators
and add the identity at shift $u$. The two resulting functions of $u$
are identical, so their left derivatives at zero agree.
The constant input is fixed exactly, including its step
at zero. Each system of equations on a direct sum of
steps can be tested by the two stacked matrices in the
rank difference formula above, so the equality holds
also for words and for sums of words.

\section{Relative lengths and the lattice at a prime}\label{split:ranks}
Starting with the matrix function of Section~\ref{split:matrix},
we construct the local lattice and identify the ranks of its
steps. For generating steps, \eqref{joinexact} gives the sum
formula used in Section~\ref{part:142}.

\subsection{From the local matrix function to relative lengths}
\label{sec:locreal}\label{part:128}
For a fixed prime $p$ we realize the matrix function $f=\Delta_p$
of Section~\ref{part:125} by relative lengths. At each depth
the generating images have finite length. Compatible images
at all depths retain subspaces of smaller rational rank.

\paragraph{Finite depth.}
Index a column by $a=(E,\beta)$, ordered by increasing $\beta$
for fixed $E$. Write $a-t=(E,\beta-t)$. For any integral matrix
$A$ with $d$ covectors, even without standard columns, put
\begin{equation}\label{eq:finitelev}
 n_\phi(A,a)=
 f\big((A\ \ 1_d),\, (a,(O,-\phi)^d)\big)+d\phi
 \qquad(\phi\in\R).
\end{equation}
The last list specifies paths and offsets together.
\begin{lemma}[Realization at finite depth]
For\label{res:modfinite} $f=\Delta_p$ and each real $\phi$, there are increasing
subgroups $U_\phi(a)$ in a lattice complete for the rank distance such that
\[
 r_\phi\left(A\bigoplus_i U_\phi(a_i)\right)=n_\phi(A,a)
\]
for every integral $A$.

The ranks satisfy the depth and shift
identities \eqref{eq:levelcomp} and \eqref{eq:levelshift}.
\end{lemma}
\begin{proof}
Put $o_\phi=(O,-\phi)$. The diagonal rule gives
$f(1_d,o_\phi^d)=-d\phi$, so the empty input has value zero.
Adjoining columns cannot decrease $n_\phi$. An admissible
column matrix $Q$ extends to $Q\oplus 1_d$, and in a block
matrix the added identity columns can be grouped with the
corresponding blocks. Since the corrections $d\phi$ add,
the column, block and triangular rules pass to $n_\phi$.

For an integral $d'\times d$ covector map $P$, give every identity
column the index $(O,-\phi)$. Apply the comparison and its inverse to
\[
 \begin{pmatrix}1_d&0\\P&1_{d'}\end{pmatrix}
 \begin{pmatrix}A&1_d&0\\0&0&1_{d'}\end{pmatrix}
 \begin{pmatrix}1&0&0\\0&1_d&0\\0&-P&1_{d'}\end{pmatrix}
 =\begin{pmatrix}A&1_d&0\\PA&0&1_{d'}\end{pmatrix}.
\]
Both end matrices contain the standard columns, and the column
operations mix only identity columns of equal shift.
The middle matrix has value $n_\phi(A,a)-(d+d')\phi$ by
block additivity. In the rightmost matrix move the $1_d$
columns first. The triangular lower bound now gives
\[
 n_\phi(A,a)-(d+d')\phi
 \ge -d\phi+ n_\phi(PA,a)-d'\phi .
\]
This proves the unrestricted covector inequality without
requiring standard columns in $PA$.
The two remaining identities, for $\psi\ge\phi$ in the first,
are
\begin{align}
 n_\psi((A\ \ 1_d),(a,(O,-\phi)^d))
    &=n_\phi(A,a)+d(\psi-\phi),\label{eq:levelcomp}\\
 n_{\phi+t}(A,a-t)&=n_\phi(A,a).\label{eq:levelshift}
\end{align}
The extra deeper identity is redundant in the first, and the
second is the common shift rule.

Use the proof of Lemma~\ref{res:modinputs} over $\Z$ with
a specified bound on every variable. In particular, if
$\mathcal U_a=\bigoplus_i U_\phi(a_i)$, give the presentation
$P(\mathcal U_a\cap\ker K)$ the rank
\[
 n_\phi\left(\binom KP,a\right)-n_\phi(K,a).
\]
For the comparison of two presentations take the universal
tuple $\bar e$ in $\Z^n/\operatorname{im}K^{\mathsf t}$ and
let the subgroup of index $b$ be generated by the $\bar e_i$
with $a_i\le b$. An inclusion in $Q(\mathcal U_b\cap\ker L)$
valid for all such families gives an integral matrix $T$ with
\[
 T_{ji}=0\quad(a_i\not\le b_j),\qquad
 LT\bar e=0,\qquad QT\bar e=P\bar e .
\]
An integral covector $u$ satisfies $u\bar e=0$ exactly when
$u^{\mathsf t}\in\operatorname{im} K^{\mathsf t}$. Applying
this to $LT$ and $QT-P$ gives $LT=SK$ and $QT=P+RK$ over
$\Z$, even when the quotient has torsion. The support of $T$
permits both signs of the input shear, and the covector maps
are unrestricted. Lemma~\ref{lem:condrank} therefore proves
monotonicity of the displayed rank. Inclusions in both directions
give equality, so this rank is independent of the presentation.

No largest input is needed. For instance, if
$S=P(\mathcal U_a\cap\ker K)$ and
$T'=Q(\mathcal U_b\cap\ker L)$, then $S\cap g^{-1}T'$
is the image under $(P\ \ 0)$ of the inputs
$\mathcal U_a\oplus\mathcal U_b$ subject to
\[
 Kx=0,\qquad Ly=0,\qquad gPx-Qy=0 .
\]
Use one factor of the product of universal examples for each
presentation. A tuple in one factor extends by zero in the
others, so an inclusion in the product holds in particular in
the universal example for its left side.
The kernel calculation in Lemma~\ref{res:modinputs} gives
modularity and the image formula, since all variables there
can be bounded by their prescribed inputs. In particular
\[
 r_\phi(S,S\cap g^{-1}T')=r_\phi(gS,T').
\]
With no equations the rank is $n_\phi(P,a)$.
Identify expressions at distance zero and complete for the sum
of the two relative ranks. The bounded inverse image extends
to this completion, since for $C=S\cap g^{-1}T'$ and
$C'=S'\cap g^{-1}T''$,
\[
 r_\phi(C,C')\le r_\phi(C,S')+r_\phi(gC,T'')
 \le r_\phi(S,S')+r_\phi(T',T'').
\]
For a family below a fixed member, take decreasing finite meets
$W_n$ with $r_\phi(W_n)\downarrow\rho$, the infimum of the finite
meet ranks. For every member $W$,
\[
 r_\phi(W_n,W)=r_\phi(W_n)-r_\phi(W_n\cap W)
 \le r_\phi(W_n)-\rho\to0 .
\]
For $m\ge n$, $d_*(W_n,W_m)=r_\phi(W_n)-r_\phi(W_m)$,
so the limit exists. The preceding bound makes it a lower
bound, and every other lower bound lies below it by closedness
of inclusion. For a realization by subgroups after completion
use the type construction in Section~\ref{sec:matrep}. Its
extension step with $gA\subseteq pB$ uses the type
\[
 (A\times B)\cap\ker(g,-p),
\]
whose first projection is $A$. Thus this step too uses only
bounded inverse images.
\end{proof}

\paragraph{Changing depth.}
Write $D_\psi(\phi)=U_\psi(O,-\phi)$ for $\phi\le\psi$.
Its length is $\psi-\phi$.
For $d$ coordinates identify the quotient subspaces with
their full preimages $S\supseteq D_\psi(\phi)^d$. Then
\[
 r_{\rm quot}(S)=r_\psi(S)-d(\psi-\phi),\qquad
 r_{\rm quot}(S,T)=r_\psi(S,T).
\]
Indeed the same kernel length cancels in the ranks of $S+T$
and $T$. By \eqref{eq:levelcomp}, the projected generators
have the image ranks of the model at $\phi$. We shall show
that they give an isometric embedding of that generated model
into the quotient.
For clarity, to pass a presentation to the quotient remember
also the images of the deeper equation errors.

The following
argument gives the required compatibility without assuming
that projections commute with intersections.

For $m\ge\psi$ first work at depth $m$ and form all its
quotients at $\phi\le m$ by $D_m(\phi)$.
In these quotients use
the entire intervals above the kernels, retaining all projected
subspaces.
Between fixed levels the quotient maps compose since
the $D_m(\phi)$ are nested.

Take an ultrafilter on the positive integers $m$ containing
all tails. At fixed depth $\phi$ represent a subspace in $d$
coordinates by a family $S_m\supseteq D_m(\phi)^d$ for
$m\ge\phi$ with
\[
 \sup_m\big(r_m(S_m)-d(m-\phi)\big)<\infty .
\]
Use the ultralimit of $r_m(S_m,T_m)$ as relative rank,
identify families at distance zero and complete. The rank of
the generator with index $a$ is $n_\phi(1,a)$ by
\eqref{eq:levelcomp}. For $\psi\ge\phi$ the two maps on full
preimages at $m\ge\psi$ are
\[
 \pi_{\psi\phi}(S_m)=S_m+D_m(\phi)^d,\qquad
 \pi_{\psi\phi}^{-1}(T_m)=T_m .
\]
For the first map use
$r_m(S_m+D,T_m+D)\le r_m(S_m,T_m)$ with $D=D_m(\phi)^d$.
For the second the same representative has quotient rank
\[
 r_m(T_m)-d(m-\psi)
 =r_m(T_m)-d(m-\phi)+d(\psi-\phi).
\]
Its relative ranks are unchanged. Thus both maps preserve the
boundedness condition and pass to the completion. Their composites
are the identity at $\phi$ and addition of the kernel at $\psi$.
The images
of the original generators in the diagrams are exactly the
prescribed ones by \eqref{eq:levelcomp}.
The construction
allows extra subspaces in a quotient.
Only the sublattice
generated by the data and the operations below will be needed.

\paragraph{Intrinsic translations.}
We describe how to keep the real translations on the same
diagram.
At every level retain, for every $t\in\R$, the
translated presentation data obtained by changing depth $\phi$
to $\phi+t$ and each index $a$ to $a-t$.

For any finite
expression formed at finitely many levels by lattice operations,
matrix maps, bounded inverse images, projections to lower
levels and full preimages, all relative lengths are unchanged
by this simultaneous translation.

Lift the expression to the largest depth $\psi$ involved.
At any lower depth $\phi$ put $D=D_\psi(\phi)$ and represent
every space by its full preimage. Sums and intersections
are then ordinary sums and intersections of the preimages.
For $g$ with $d'$ outputs the two further rules are
\[
 \bar g\bar S\ \longleftrightarrow\ gS+D^{d'},\qquad
 \bar S\cap\bar g^{-1}\bar T\
 \longleftrightarrow\ S\cap g^{-1}T ,
\]
since $g$ takes the source kernel into the target kernel.
A projection adds the lower kernel and a full preimage keeps
the representative. These rules reduce the expression to
a bounded presentation at $\psi$.

The ranks of the resulting presentations agree by
\eqref{eq:levelshift}.
In using this argument one must check
that a computation made at a fixed largest level is unchanged
by lifting still higher.
For a lift of a generator use its
sum with the kernel, and for a system of equations impose
vanishing modulo that kernel.

Indeed let $m\ge\psi$, $D=D_m(\psi)$,
$\mathcal U=\bigoplus_i U_m(a_i)$ and use bars for reduction
modulo $D$. For $g$ with $d$ outputs, \eqref{eq:levelcomp} gives
\[
 r_{\rm quot}(\bar g\bar{\mathcal U})
 =r_m(g\mathcal U+D^d)-d(m-\psi)=n_\psi(g,a).
\]
For $K$ with $k$ outputs and $P$ with $d$ outputs the full
preimage of the constrained image is
\[
 \{Px:x\in\mathcal U,\ Kx\in D^k\}+D^d.
\]
Indeed changing a representative of $x$ by a kernel vector
changes $Kx$ and $Px$ only by kernel vectors. Project the
joint image of $(\bar K,\bar P)$ onto the first factor.
Its kernel is precisely the constrained image in the second
factor. Subtracting the ranks gives
\[
 r_{\rm quot}\big(\bar P(\bar{\mathcal U}\cap\ker\bar K)\big)
 =n_\psi\left(\binom KP,a\right)-n_\psi(K,a)
\]
for every system with equations $K$ and output $P$,
independently of $m$.
For two such images $S,T$ use separate variables and
add their outputs to present $S+T$. Since
\[
 r_{\rm quot}(S,T)=r_{\rm quot}(S+T)-r_{\rm quot}(T),
\]
all relative ranks, including the two vanishing conditions
for equality of presentations, are preserved by
\eqref{eq:levelshift}. Thus translation is well defined on
the generated diagrams and extends isometrically to limits.

On the resulting diagrams $[t]$ takes $U_\phi(a)$ to
$U_{\phi+t}(a-t)$ and $D_\psi(\phi)$ to
$D_{\psi+t}(\phi+t)$. Thus
\[
 [s][t]=[s+t],\qquad
 \pi_{\psi+t,\phi+t}[t]=[t]\pi_{\psi\phi},
\]
first on finite expressions and then on their closures.
In particular $[-t]$ is the inverse. For $t\ge0$ comparison
at depth $\phi+t$ gives
$U_{\phi+t}(a-t)\subseteq U_{\phi+t}(a)$.

We record also the action of a finite pattern permutation
$\gamma$.
At every depth the rule
$U_\phi(E,\beta)\mapsto U_\phi(\gamma E,\beta)$ preserves all
matrix image ranks by \eqref{eq:finitelev}, since $O$ is fixed
and the local matrix function is invariant.

At integer depth $m$ the difference formula for presentations
gives an isometry on the generated words, with inverse induced
by $\gamma^{-1}$. It extends by density to the rank completion
at $m$. Since $D_m(\phi)=U_m(O,-\phi)$ is fixed,
\[
 \gamma(S_m+D_m(\phi)^d)=\gamma S_m+D_m(\phi)^d .
\]
Thus $(S_m)_m\mapsto(\gamma S_m)_m$ preserves the bound on
the quotient ranks and respects the equivalence at distance
zero. It commutes with projection and full inverse image,
hence acts on compatible families. On a presentation,
transport changes $E$ to $\gamma E$ and translation changes
$\beta$ to $\beta-t$. The two operations commute, including
on the equation errors in the quotient. Composition holds
at each $m$, hence also after taking limits and completing.

\paragraph{Closed submodules.}
Use compatible families $S_\phi$ of finite-length subspaces,
with exact projection from deeper levels. Integer depths
cofinal at $+\infty$ suffice. Define
\[
 \ell(S,T)=\sup_n r_n(S_n,T_n).
\]
The terms increase because quotienting contracts relative
length.
Sums and images are taken by levels.
To impose finitely
many linear conditions, impose them first at level $m$, project
the solutions to level $n\le m$, and there take the decreasing
limit as $m\to\infty$.

Write $J_m$ for these solutions and $\pi_{mn}$ for projection
from $m$ to $n$. Then $\pi_{mn}J_m\subseteq J_n$ and
$C_n=\bigwedge_{m\ge n}\pi_{mn}J_m$ satisfies
\[
 \pi_{ni}C_n=\lim_{m\to\infty}\pi_{ni}\pi_{mn}J_m=C_i
 \qquad(i\le n).
\]
Here decreasing convergence is in finite length at the fixed
depth $n$, where projection is contractive. If $B$ is another
compatible solution, $B_n=\pi_{mn}B_m\subseteq\pi_{mn}J_m$
for every $m\ge n$. Hence $B_n\subseteq C_n$. This constructs
intersections and inverse images with a specified bound
on the variables.

For an arbitrary family below a common bound, let $C_F$ be
the meet of a finite subfamily $F$ in the closed systems.
At fixed depth $n$, write $\rho_n$ for length from zero.
For $F\subseteq G$,
\[
 d_n((C_F)_n,(C_G)_n)
 =\rho_n((C_F)_n)-\rho_n((C_G)_n),
\]
where $d_n$ is the sum of the two relative lengths. Choosing $F$
with $\rho_n((C_F)_n)$ arbitrarily close to its infimum shows
that the net is Cauchy, by comparison through $G\cup G'$ for
$G,G'\supseteq F$. Its limit projects exactly by continuity
and is the greatest lower bound by closedness of inclusion.
For increasing joins use the supremum of the lengths instead,
finite at each depth by the common bound.

Write $\pi_{mn}$ for projection from $m$ to $n\le m$.
For decreasing families $A^j,B^j$ of closed systems indexed
by positive integers let $A=\bigwedge_j A^j$ and
$B=\bigwedge_j B^j$. The order of the limits is
\begin{equation}\label{eq:depthlimits}
 \ell(A,B)=\sup_{n\ge1}\inf_{j\ge n}
               r_n(A_n^j,B_n^n).
\end{equation}
Indeed $A_n=\lim_j A_n^j$ since these limits project
exactly, and similarly for $B$. Thus the right side is
$\sup_n r_n(A_n,B_n^n)\le\ell(A,B)$. For fixed $i\le n$
the term at $n$ is at least $r_i(A_i,B_i^n)$ by projection.
Let $n\to\infty$ first and take the supremum over $i$.
This proves \eqref{eq:depthlimits} even for infinite length.

In particular, when imposing an equation one must project
its entire solution space. For example the lines generated
by $(1,0),(1,p)$ over $\Z/p^2\Z$ have identical reductions
modulo $p$, while their intersection reduces to zero.
For a matrix $g$ the correct formulas are
\[
 \begin{aligned}
 (S\cap g^{-1}T)_n
    &=\lim_{m\to\infty}\pi_{mn}(S_m\cap g^{-1}T_m),\\
 \big(g(S\cap g^{-1}T)\big)_n
    &=\lim_{m\to\infty}\pi_{mn}(gS_m\cap T_m)
      =(gS\cap T)_n .
 \end{aligned}
\]
The second line uses the ordinary image identity at $m$
and continuity of the matrix image at $n$. Likewise, for
$A\subset C$, project
$A_m+(B_m\cap C_m)=(A_m+B_m)\cap C_m$ and pass to the limit,
using $\pi_{mn}A_m=A_n$. This gives modularity without
subtracting two possibly infinite lengths.

A constraint $gS\subseteq T$ holds exactly when $gS_n\subseteq T_n$
for every $n$. For $C=S\cap g^{-1}T$ and $m\ge n$,
\[
 r_n\big(S_n,\pi_{mn}(S_m\cap g^{-1}T_m)\big)
 \le r_m(S_m,S_m\cap g^{-1}T_m)=r_m(gS_m,T_m).
\]
Let $m\to\infty$ and take the supremum over $n$. Since
$gC\subseteq T$, we obtain
\[
 \ell(S,C)\le\ell(gS,T)\le\ell(gS,gC)\le\ell(S,C).
\]
For $B\subseteq A$ put $K=A\cap\ker g$ and
$C=A\cap g^{-1}(gB)$. Projecting
\[
 A_m\cap g^{-1}(gB_m)=B_m+(A_m\cap\ker g)
\]
to fixed depth $n$ and passing to the limit gives $C=B+K$.
Thus $\ell(C,B)=\ell(K,B)=\ell(K,K\cap B)$, using the
preceding equality for the identity map in the last step.
Additivity on nested intervals passes to monotone limits, giving
\[
 \ell(A,B)=\ell(A,C)+\ell(C,B)
 =\ell(gA,gB)+\ell(A\cap\ker g,B\cap\ker g).
\]

For the extension construction of Section~\ref{sec:matrep},
suppose $gA\subseteq hB$.
At every depth $m$ the type
\[
 J_m=(A_m\times B_m)\cap\ker(g,-h)
\]
projects onto $A_m$. By continuity of the first projection,
\[
 \operatorname{pr}_1\left(\lim_{m\to\infty}\pi_{mn}J_m\right)
 =\lim_{m\to\infty}\pi_{mn}A_m=A_n .
\]
If $A=P A'$ for a compatible system $A'$, impose $gP x=h y$
on $A'_m\times B_m$. Its image under $P\oplus1$ is exactly $J_m$
by the finite image identity. Apply the same projection and
limit to this presentation. Thus adjoining variables before
projection gives the same closed solution. Here the input is
$A'_m$ itself, not a solution of truncated defining equations
that might fail to lift.

Write $o$ for the family with index $(O,0)$, and $U(E)$ for
that with index $(E,0)$.
Then $[\phi]o$ is the kernel for
reduction to depth $\phi$ on the closed systems, in the sense
that its image at $\psi\ge\phi$ is $D_\psi(\phi)$.

For $S$ on $d$ coordinates its image after adding $[\phi]o^d$
is the full preimage of $S_\phi$ at every deeper level.
Translations preserve the operations and $\ell$ by the diagram
construction.
They satisfy $[t]S\subset S$ for $t\ge0$ on the
generated closed systems.

This holds on generators by the
column order, and passes through the lattice operations, images,
bounded inverse images and limits by monotonicity.
In forming
closed systems it suffices here and below to close the generators
under these operations and metric completion, retaining zero.

\paragraph{Scalar multiplication.}
For $a=(E,\beta)$ compare the images $pU_\phi(a)$ and
$U_\phi(a-1)$ at each depth. The extra identity in
\eqref{eq:finitelev} remains fixed during the prime operation.
Consequently
\[
 n_\phi((p\ \ 1),(a,a-1))
 =n_\phi((1\ \ 1),(a-1,a-1))
 =n_\phi(1,a-1)=n_\phi(p,a).
\]
The middle equality removes a repeated column. The two images
and their sum therefore have equal rank, proving $pU=[1]U$
for every shifted generator $U$.
Multiplication by $p$ on $o$ has zero kernel as a map of
closed systems. Indeed for $m>1$ the image has length $m-1$,
so the finite kernel has length $m-(m-1)=1$. It contains
$D_m(m-1)$ since $p[m-1]o=[m]o$, and hence equals this
subspace by equality of lengths. For $n\ge1$ and $m\ge n+1$
its projection to $n$ vanishes. Taking the decreasing limit
at $n$ therefore gives the zero kernel.

The same applies on $[-t]o$.
Every generator is exhausted in each finite quotient by its
intersections with $[-t]o$ as $t\to\infty$.
Indeed write $f(E,O;t)$ for the value on $(1\ \ 1)$ with
indices $(E,0),(O,t)$. For $t\ge0$ and depth $m>0$, the
additional column $(O,-m)$ is redundant in both terms of
the relative rank. Thus
\[
 \begin{aligned}
 r_m(U_m(E,0),U_m(O,t))
 &=(f(E,O;t)+m)-(t+m)\\
 &=f(E,O;t)-t\le J(E,O;t)-t
 =\mathbb E(\sigma_E Z-t)_+ .
 \end{aligned}
\]
Taking the supremum over $m$ and then letting $t\to\infty$
proves the assertion. Translation gives it for every shift. This exhaustion
property persists under sums and passage to subspaces by
the relative length inequalities. To be precise, restrict
throughout to systems satisfying
\[
 \lim_{t\to\infty}\ell(S,[-t]o^d)=0.
\]
This condition is preserved by translation, sums, passage to
subspaces, integral images, and limits in length distance by
the triangle inequality.
It is hereditary, so it applies to
all joins with a specified upper bound.

It also holds whenever
$\ell(S,o^d)<\infty$ and $S$ is exhausted at each fixed depth
by the projected bounds $[-t]o^d$.
Indeed $o^d\subseteq[-t]o^d$ for $t\ge0$. At every depth $m>0$
the kernel of projection to depth zero is therefore already in
the second argument, whence
\[
 \ell(S,[-t]o^d)=r_0(S_0,([-t]o^d)_0).
\]
Here $S_0$ has finite length. In particular, for a join of
translates of subspaces of $o^d$ with finite upper excess,
approximate $S_0$ by a finite subsum at depth zero. That
subsum lies in $([-t]o^d)_0$ for all sufficiently large $t$.

For $K\subseteq S$ killed by $p$ we have $K\cap[-t]o^d=0$.
The relative length identity for the identity matrix gives
\[
 \ell(K,0)=\ell(K,[-t]o^d)\le\ell(S,[-t]o^d)\longrightarrow0 .
\]
Thus $K=0$ at every depth. For an integral matrix $g$ we claim
\[
 p(S\cap g^{-1}T)=pS\cap g^{-1}(pT).
\]
Indeed set $C=pS\cap g^{-1}(pT)$ and $R=S\cap p^{-1}C$.
Then $pR=C$ by the image identity for bounded inverse images.
Moreover $p(gR)\subseteq pT$ and $gR\subseteq gS+T$. Apply
the image and kernel formula to $T\subseteq gR+T$ and the
matrix $p$. Its kernel on $gR+T$ vanishes, so
\[
 \ell(gR+T,T)=\ell(p(gR+T),pT)=0.
\]
Consequently $gR\subseteq T$, giving the reverse inclusion.
The forward inclusion follows from $gp=pg$. Hence $pS=[1]S$
passes to finite expressions by direct sums, matrix images
and bounded inverse images. The cancellation takes place
on closed systems, before projection to any fixed quotient.

Here is the limit argument.
Write
$S^{(\phi)}=S+[\phi]o^d$. We show that $S^{(\phi)}$ is a
length limit of finite expressions in the closed generators.
For a finite expression in the diagram, let $m\ge\phi$ be
the largest depth involved. Lift the expression to $m$ as in
the proof of translation invariance. Each generator at depth
$m$ is the image of a closed generator.

For a presentation
at $m$ with inputs $U_i$, equations $Kx=0$ and output $Px$,
its full preimage is
\[
 L=P\left(\left(\bigoplus_i (U_i+[m]o)\right)
             \cap K^{-1}([m]o^k)\right)+[m]o^d ,
\]
where $k$ is the number of equations. Indeed at every deeper
level the input bounds and equations are full preimages of
the conditions at $m$, so their solutions project exactly.
Adding $[m]o^d$ gives the full preimage of the output.

The full preimage of its projection to $\phi$ is therefore
$L+[\phi]o^d$. This allows the approximating depths $m$ to
vary. In particular no commutation of projection with
intersection is needed. At fixed $\phi$, finite diagram
expressions approximate the projected closed systems by
construction, since imposing conditions at increasing depths
gives a decreasing limit there. Full preimage preserves the
relative length between two such expressions, proving the claim.
Indeed, if $L_i$ are the resulting full preimages approximating
$S^{(\phi)}$ and $d_\ell$ denotes the sum of the two relative
lengths, then
\[
 \begin{aligned}
 d_\ell(pS^{(\phi)},[1]S^{(\phi)})
 &\le d_\ell(pS^{(\phi)},pL_i)+d_\ell([1]L_i,[1]S^{(\phi)})\\
 &\le 2d_\ell(S^{(\phi)},L_i)\longrightarrow0 .
 \end{aligned}
\]
For the return to the closed system, $p[\psi-1]o^d=[\psi]o^d$
gives
\[
 (pS)^{(\psi)}
 =pS^{(\psi-1)}=[1]S^{(\psi-1)}
 =([1]S)^{(\psi)}
\]
at every $\psi$. This proves the assertion on all the
generated systems.

For an integer $u$ prime to $p$, B\'ezout gives
$S=uS+p^kS$ for every positive integer $k$. Therefore
\[
 \ell(S,(uS)^{(\phi)})
 \le\ell([k]S,[\phi]o^d)
 =\ell(S,[\phi-k]o^d)\longrightarrow0.
\]
Thus $S_\phi\subseteq(uS)_\phi$ at every depth $\phi$.
The reverse inclusion follows from integrality of $u$, so
$uS=S$. Writing $a=p^j u\in\Z\setminus\{0\}$ with $p\nmid u$
and iterating the formula for $p$ gives $aS=[j]S$.

For members at finite length distance from $o^d$ the difference
of lengths against $o^d$ is the limit of
$r_\phi(S_\phi)-d\phi$ as $\phi\to\infty$.
Each generator
has this property.
Indeed for $t\ge0$ one also has
\[
 \ell(o,[-t]U(E))\le f(O,E;t)-t
 \le J(O,E;t)-t=\mathbb E(-\sigma_E Z-t)_+ .
\]
For the first inequality use \eqref{eq:finitelev} at depth
$m>0$. The column $(O,-m)$ is redundant in the sum with $o$,
and adjoining it to the second input alone gives rank at
least $t+m$. At $t=0$ these bounds give both finite excesses.

For a matrix containing standard
columns, the sum of the indicated images has finite upper
excess by subadditivity, and finite lower excess by these
columns.
To see directly that the deep identity is negligible,
write $C$ for the original matrix and $a_j=(E_j,\beta_j)$
for the index of a chosen standard column $e_j$ in $C$.
Put $b=(O,-\phi)$.
The same simultaneous operations as in
\eqref{eq:labelcost} give
\[
 \begin{pmatrix}C&0&0\\0&1&1\end{pmatrix}
 \longmapsto
 \begin{pmatrix}C&0&1\\0&1&1\end{pmatrix}.
\]
Here the last two blocks have indices $(a_j)_j$ and $(b)_j$.

Add the lower linear forms to the upper linear forms and subtract the chosen
columns of $C$ from the middle block. Extract that block as
one diagonal block with value $\sum_j\beta_j$. The other is
$(C\ \ 1)$, so the increase on appending the deep identity
is between zero and
\[
 \sum_j\big(f((1\ \ 1), (a_j,b))-\beta_j\big)
 \le\sum_j\mathbb E(-\phi-\beta_j-\sigma_{E_j}Z)_+
 \longrightarrow 0.
\]
This proves that \eqref{eq:finitelev} recovers $f$ on every
original test.

\subsection{The metric from finite intervals of depths}\label{sec:localcat}\label{part:129}
We apply the filtration metric of Section~\ref{sec:filadd} on
$[-R]o/[R]o$ and let $R\to\infty$. This gives the triangle and
midpoint inequalities for the local metric used in
Section~\ref{sec:rays}.

Use one coordinate with
$\ell(o,[t]o)=t$ for $t\ge0$. On the component of $o$ in
finite length distance, set
\begin{equation}\label{eq:metricdepth}
 D(A,B)^2=2\int_0^\infty
 \{\ell(A,[-s]B)+\ell(B,[-s]A)\}\dd s .
\end{equation}
Retain elements at finite $D$ from $o$.
We prove the triangle
and squared midpoint inequalities by using Section~\ref{sec:filadd}
on a large finite interval.
Translation is isometric for length,
and $\ell(A,[s]A)=s$ for $s\ge0$.

Indeed the signed difference
$m(A)-m([s]A)$ equals $m(o)-m([s]o)$ by invariance and
telescoping, and $[s]A\subset A$.
In particular, for $u\le v$,
\[
 0\le\ell(A,[v]B)-\ell(A,[u]B)
 \le\ell([u]B,[v]B)=v-u .
\]
The first inequality uses $[v]B\subseteq[u]B$, the second
the triangle inequality for relative length.

\paragraph{Bounded lattices.}
We compare translates of bounded lattices on a common finite interval of depths.
\begin{lemma}[Midpoints of bounded lattices]
On\label{res:modbounded} the interval $[L]o\subseteq A\subseteq[-L]o$, $L>0$,
the distance \eqref{eq:metricdepth} satisfies the triangle inequality.
The midpoint of $A,B$ is $\bigvee_u([u]A\cap[-u]B)$ and
satisfies \eqref{cat} at $s=1/2$.
\end{lemma}
\begin{proof}
For $R>4L$ work on $[-R]o/[R]o$.
The proofs of Lemmas~\ref{res:netlaw}, \ref{res:netlower},
\ref{res:netlimits} and Proposition~\ref{res:netmetric}
use only a strictly increasing modular rank of total mass one
with continuity on monotone families. Thus they apply also to
this interval of submodules. Indeed, writing $S$ for a full
preimage, we have
\[
 r(S/[R]o)=\frac{\ell(S,[R]o)}{2R}=\frac{r_R(S_R,0)}{2R}.
\]
At every depth $\psi\ge R$ all the preimages contain the
projection kernel $D_\psi(R)$, so the common kernel cancels
in relative lengths. Hence the required rank properties follow
at depth $R$, where the top has length $2R$ and monotone
limits are limits in rank distance.

Give $A$
the flag
\[
 P^A_t=\big(([t]A\cap[-R]o)+[R]o\big)/[R]o.
\]
It is continuous in rank, full for $t\le-R-L$ and zero for
$t\ge R+L$. For $s\ge0$ one has
\[
 r(P^A_t,P^B_{t-s})\le (2R)^{-1}\ell(A,[-s]B)
\]
by contraction of intersection and sum. This vanishes for
$s\ge 2L$. For $-R+3L<t<R-3L$ and $0\le s\le2L$ it is
equality, since both lattices already lie in the interval.
For the joint weights $X,Y$ of $P^A,P^B$ we have
\[
 \int_{\R} r(P^A_t,P^B_{t-s})\,\dd t=\mathbb E(X-Y-s)_+,
 \qquad
 2\int_0^\infty\mathbb E(X-Y-s)_+\,\dd s
 =\mathbb E(X-Y)_+^2 .
\]
Indeed the first integral counts the length of $(Y+s,X]$.
The integrand in $t$ vanishes outside $[-R-L,R+L]$.
Use equality on the interval of length $2R-6L$ and the upper
bound on the whole interval of length $2R+2L$. Integrating
in $s$ and adding the reversed estimate gives
\[
 \left(1-\frac{3L}{R}\right)D(A,B)^2
 \le d(P^A,P^B)^2\le
 \left(1+\frac{L}{R}\right)D(A,B)^2 .
\]
In particular
\[
 \lim_{R\to\infty}d(P^A,P^B)^2=D(A,B)^2.
\]
Apply this limit to all three pairs in a fixed triple to
obtain the triangle inequality.

Put
\[
 M=\bigvee_{u\in\R}([u]A\cap[-u]B).
\]
The term at zero contains $[L]o$ and dominates every term with
$|u|\ge2L$.
Each intersection lies in $[-L]o$.
For
$|t|<R-4L$ the midpoint of the two flags has step $P^M_t$.
Indeed by \eqref{eq:rankadd} and its limit formula the contributing
intersections at level $t$ are $P^A_{t+u}\cap P^B_{t-u}$.

For $u\ge2L$ we have
\[
 [t+u]A\subseteq[t+u-L]o\subseteq[t+L]o
 \subseteq[t]A\cap[t]B .
\]
The same computation with $B$ applies for $u\le-2L$.
Clipping preserves each inclusion. For $|u|<2L$ both
translates already lie in the interval since $|t|+|u|+L<R$.
Thus taking the join gives the image of $[t]M$.
Passing from
levels strictly below $t$ to $t$ gives the same answer by
continuity of translations.

Write $Q$ for the midpoint flag. Both $Q$ and $P^M$ lie between
$P^o$ shifted by $-L$ and $L$, by monotonicity. In either order
$(U,V)=(Q,P^M),(P^M,Q)$ we have
\[
 r(U_t,V_{t-s})\le\frac{L}{R}
 \one_{0\le s\le2L}\one_{R-4L\le |t|\le R+L}
 \qquad(s\ge0).
\]
Indeed the rank difference between the two bounds at each
level is at most $2L/(2R)$, and shifting the lower one by
$2L$ dominates the upper one. The two boundary intervals have
total length $10L$. Integrating as above gives
\[
 d(Q,P^M)^2\le 2\cdot2\cdot2L\cdot10L\cdot L/R
 =80L^3/R.
\]
Thus for every lattice $C$ in the interval bounded by
$[\pm L]o$ we have $d(Q,P^C)\to D(M,C)$. Taking $C=A,B$
gives the two half distances, and taking arbitrary $C$
in the squared midpoint inequality proves \eqref{cat}
at $s=1/2$ on bounded lattices.
\end{proof}

\paragraph{Completion.}
For arbitrary $A$ put $A_L=(A\cap[-L]o)+[L]o$.
The two tails of $A$ give convergence in length distance.
One can also see this from \eqref{eq:metricdepth} since
\[
 \ell(A,A_L)\le\ell(A,[-L]o),\qquad
 \ell(A_L,A)\le\ell(o,[-L]A).
\]
Write $C_L$ for this clipping operation. For $s\ge0$,
$C_L([-s]B)\subseteq[-s]C_L(B)$ since both bounding lattices
increase under $[-s]$. Hence
\[
 \ell(A_L,[-s]B_L)
 \le\ell(C_L(A),C_L([-s]B))\le\ell(A,[-s]B)
\]
by contraction under a common intersection and sum. This
also applies with $A,B$ reversed.

For the pair $A,A_L$,
\[
 \ell(A,[-s]A_L)\le\ell(A,[-s]o),\qquad
 \ell(A_L,[-s]A)\le\ell(o,[-s]A).
\]
Indeed $A\cap[-s]o\subseteq[-s](A\cap[-L]o)$ and
$A_L\subseteq A+o$, while $A\subseteq[-s]A$. Dominated
convergence gives $D(A,A_L)\to0$. For arbitrary $A,B$
at finite distance from $o$, first apply Fatou's lemma to obtain
\[
 D(A,B)\le\liminf_{L\to\infty}D(A_L,B_L)
 \le D(A,o)+D(o,B).
\]
The first inequality uses length convergence for each fixed
$s$, and the second uses the bounded triangle inequality and
$C_L(o)=o$. The contraction estimate for simultaneous clips
now gives $D(A_L,B_L)\to D(A,B)$. In particular the triangle
inequality holds for every such triple.

For example $\ell(A,[-s]B)\ge(\ell(A,B)-s)_+$ by
the unit Lipschitz bound. Integrating this estimate and
its reverse gives
$D(A,B)^2\ge\ell(A,B)^2+\ell(B,A)^2$.
A Cauchy sequence therefore
converges in length distance in the completed component.
Equivalently
take the limits at each depth, where projection is continuous,
and use the uniform Cauchy bound before taking the supremum over
depths.

For the length limit $A$ of a $D$-Cauchy sequence $(A_n)$,
Fatou's lemma gives
\[
 D(A,o)\le\liminf_m D(A_m,o)<\infty,\qquad
 D(A_n,A)\le\liminf_m D(A_n,A_m)\longrightarrow0 .
\]
For the bounded midpoints $\mu$ the squared midpoint
inequality applied twice gives
\[
 \begin{aligned}
 D(\mu(A,B),\mu(A,C))^2
 &\le \tfrac12 D(A,\mu(A,C))^2
 +\tfrac12 D(B,\mu(A,C))^2\\
 &\qquad-\tfrac14D(A,B)^2
 \le\tfrac14D(B,C)^2 .
 \end{aligned}
\]
Thus midpoints of bounded approximants converge independently
of the choice of approximants. Both half distances and the
squared midpoint bound pass to the limit. Dyadic subdivision
and continuity give \eqref{cat} for all parameters.

\subsection{The lattice at a prime and the two-column identity}\label{part:130}
For two paths $E,E'$ the local lengths of Section~\ref{sec:locreal}
determine the distance between their lattices. A comparison on
the cube gives $\Delta_p(E,E';t)=J(E,E';t)$ for every real $t$,
whether or not the two paths lie on a common chain.

Fix a prime $p$.
In the notation of
Section~\ref{sec:locreal} write $[t]$ for translation by depth $t$,
$o$ for the full integral lattice in one coordinate and $\ell$
for local relative length.

Thus $[t]o\subset o$ for $t\ge0$,
$[1]$ acts as multiplication by $p$ on the lattices in question
and $\ell(o,[t]o)=t$ for $t\ge0$.
In $d_0$ coordinates write
$o_d=o^{d_0}$ and
\[
 m(B)=\ell(B,o_d)-\ell(o_d,B).
\]
The realization assigns a lattice $U(E)$ to each path, with
$U(O)=o$, such that
\begin{equation}\label{eq:realdelta}
 \Delta_p(s)=m\left(\sum_i A_{\cdot i}[-\beta_i]U(E_i)\right).
\end{equation}
The column rule for $p$ agrees with $[1][-\beta_i-1]=[-\beta_i]$.
All infinite meets and joins of local submodules here are taken
in the closed lattice of the model.

For $D=J$ or $\Delta_p$ write $D(E,E';t)$ for the test
$(1\ \ 1)$ with shifts $(0,t)$, and put
\[
 B_D(t)=D(E,E';t)+D(E',E;t)-2t,\qquad t\ge0 .
\]
These functions depend also on the pair, suppressed for now.
\begin{lemma}[The local distance and the two-column test]
For\label{res:smodtwo} any paths $E,E'$ and any prime $p$,
\[
 d_p(U(E),U(E'))=\operatorname{dist}(\Phi(E),\Phi(E')) .
\]
The two-column identity \eqref{eq:twocol} holds at every real shift.
\end{lemma}
\begin{proof}
Put $d=\operatorname{dist}(\Phi(E),\Phi(E'))$ and write
$(X,Y)$ for their joint weights. Section~\ref{sec:changelimits}
gives a centered Gaussian pair, so $X-Y$ and $Y-X$ each have
law $dZ$ since $\mathbb E(X-Y)^2=d^2$. Modularity gives
$J(E,E';t)-t=\mathbb E(X-Y-t)_+$. Thus
\[
 B_J(t)=2\mathbb E(dZ-t)_+,\qquad
 2\int_0^\infty B_J(t)\dd t=2\mathbb E(dZ)_+^2=d^2.
\]
Locally $m(U(E))=m(U(E'))=0$ by the identity test. Modularity
and \eqref{eq:metricdepth} yield
\[
 \begin{aligned}
 B_{\Delta_p}(t)
 &=\ell(U(E),[-t]U(E'))+\ell(U(E'),[-t]U(E)),\\
 d_p(U(E),U(E'))^2&=2\int_0^\infty B_{\Delta_p}(t)\dd t .
 \end{aligned}
\]
Thus $B_{\Delta_p}$ is nonnegative and nonincreasing.
For either ordering use \eqref{matrixentropy} at the single
prime $p$. The two weights in its only covector sum to one,
so, letting the tolerance tend to zero,
\[
 0\le J(E,E';t)-\Delta_p(E,E';t)
 \le\frac{\max_{0\le u\le1}\{-u\log u-(1-u)\log(1-u)\}}{\log p}
 =\frac{\log2}{\log p}.
\]
Summing gives
\[
 0\le B_J(t)-B_{\Delta_p}(t)\le2\log2/\log p\le2 .
\]

In particular $U(E)$ belongs to the finite metric component
by comparison with $E'=O$ and $U(O)=o$.
Take $n^2$ disjoint copies of the common support. For
$x\in\{0,1\}^{n^2}$ use $E$ on copy $i$ if $x_i=0$ and $E'$
otherwise, obtaining $E_x$. In an antipodal pair the difference
of the weights is a sum of independent centered differences
by Lemma~\ref{res:smodconvolution}. On an edge all coordinates
other than $i$ supply one common independent path. Removing it
preserves both ordered $\Delta_p$ tests at each shift by
Sections~\ref{split:matrix} and~\ref{sec:changelimits}.
Integrating the sum of these two tests after subtracting $2t$
therefore gives
\[
 \begin{aligned}
 \operatorname{dist}(\Phi(E_x),\Phi(E_{\bar x}))^2&=n^2d^2,\\
 d_p(U(E_x),U(E_{x\oplus e_i}))^2&=d_p(U(E),U(E'))^2 .
 \end{aligned}
\]
For the pair $E_x,E_{\bar x}$ the Gaussian difference has
standard deviation $nd$. Its function $B_J$ at $nt$ is
therefore $n B_J(t)$ in the notation for $E,E'$. Integrating
the deficit at most $2$ on $[0,nR]$ gives
\[
 d_p(U(E_x),U(E_{\bar x}))^2
 \ge 2n^2\int_0^R B_J(t)\dd t-4nR .
\]
The CAT(0) inequality \eqref{cat} implies for points $z_x$ on a cube
of dimension $k$
\[
 \sum_x d_p(z_x,z_{\bar x})^2
 \le\sum_x\sum_{i=1}^k d_p(z_x,z_{x\oplus e_i})^2.
\]
In fact the sum of squared diagonals of a quadrilateral is at
most the sum of squared sides, by using the midpoint of one
diagonal in \eqref{cat} for the other two vertices and applying
the triangle inequality.

For $u\in\{0,1\}^{k-1}$ take the quadrilateral indexed in
order by $(u,0),(\bar u,0),(\bar u,1),(u,1)$.
Let $D_k$ denote the sum on the left, and $D_{k-1}^b$
the corresponding sum in the face with last digit $b$.
Summing over $u$ gives
\[
 D_k\le D_{k-1}^0+D_{k-1}^1+
 2\sum_u d_p(z_{(u,0)},z_{(u,1)})^2 .
\]
The last term counts the two orientations of the last
coordinate edges. Induction from $k=1$ proves the inequality.

Take $k=n^2$ and divide by $2^k n^2$. We obtain
\[
 2\int_0^R B_J(t)\dd t-\frac{4R}{n}
 \le d_p(U(E),U(E'))^2\le d^2 .
\]
Letting $n\to\infty$ and then $R\to\infty$ gives equality of
the integrals.
Continuity of $B_J$ and monotonicity of
$B_{\Delta_p}\le B_J$ exclude a strict deficit at any $t\ge0$,
since it would persist on a right interval.

Both ordered deficits are nonnegative and therefore zero.
For $t<0$, column exchange and the common shift give
$D(E,E';t)=t+D(E',E;-t)$ for both functions $D$.
We conclude that
\begin{equation}\label{eq:twocol}
 \Delta_p(E,E';t)=J(E,E';t)\qquad(t\in\R).
\end{equation}
No common chain hypothesis is
required for this equality.
\end{proof}

\subsection{Recovering the steps and their ranks}\label{part:131}
We recover the lattice of a step by intersecting the dilates of
a path lattice. The formula of Section~\ref{part:130} determines
its rank. We then pass to sums, kernels and images.

For $b,t\in\R$ define
\[
 L_t(E,b)=o\cap[e^t b]U(e^t E),\qquad
 L(E,b)=\bigcap_{t\in\R}L_t(E,b).
\]
We will prove the one-path identities
\[
 L_t(E,b)\downarrow L(E,b)\ (t\to\infty),\qquad
 U(E)=\bigvee_b[-b]L(E,b),\qquad
 L(E,b)\cap[c]o=[c]L(E,b)\quad(c\ge0).
\]
The last property is called purity. For $W\subset o_d$ put
\[
 W^{\rm sat}=\bigvee_{c\ge0}(o_d\cap[-c]W),\quad
 R_\phi(W)=\ell(W,[\phi]o_d)/\phi,\quad
 R_\infty(W)=R_1(W^{\rm sat}).
\]
The local length approximation gives $R_n(W)\uparrow R_\infty(W)$
along positive integers. For a matrix test define
\[
 W_s(t)=\sum_i A_{\cdot i}L(E_i,t-\beta_i),\qquad
 I_\phi(s)=\int_\R\left(R_\phi(W_s(t))-d_0\one_{t<0}\right)\dd t
\]
also for $\phi=\infty$. For $\xi>0$ denote simultaneous dilation
of the paths and shifts by $\xi s$. We will also prove
integrability and the comparison
\[
 \xi I_\phi(s)-d_0\phi\le\Delta_p(\xi s)\le\xi I_\infty(s).
\]

\paragraph{One ray.}
Write $X=\sigma_E Z$ and $B_y=[yb]U(yE)$ for $y>0$, $B_0=o$.
For $0\le x\le y$, Lemma~\ref{res:smodtwo} and the chain law give
\[
 \ell(B_x,B_y)=(y-x)\mathbb E(b-X)_+,\qquad
 \ell(B_y,B_x)=(y-x)\mathbb E(X-b)_+.
\]

In particular $\ell(o,B_y)=\ell(o,B_x)+\ell(B_x,B_y)$.
In the triangle inequality the second term can be reduced
to $\ell(o\cap B_x,B_x\cap B_y)$ and the first to
$\ell(o,B_x)$ by using the intermediate intersection.
Equality forces $o\cap B_y\subset B_x$. More explicitly,
\[
 \ell(o,B_y)\le\ell(o,o\cap B_x\cap B_y)
 =\ell(o,B_x)+\ell(o\cap B_x,B_y)
 \le\ell(o,B_x)+\ell(B_x,B_y).
\]
This proves the required monotonicity. At each depth $\phi>0$
the decreasing meet is obtained by the fixed-depth limit of
Section~\ref{sec:locreal}. By modularity,
\begin{align*}
 \ell(o\cap B_y,[\phi]o)
 &=\ell(B_y,[\phi]o)-\ell(B_y,o)\\
 &=\mathbb E\big((y(X-b)+\phi)_+-(y(X-b))_+\big)
 \longrightarrow \phi\Pr(X\ge b).
\end{align*}
The difference is bounded by $\phi$ and includes equality at
the threshold. Consequently $R_\phi(L(E,b))=\Pr(X\ge b)$
for every $\phi>0$. The same argument, or a change $y\mapsto
y\xi$, gives $L(\xi E,\xi b)=L(E,b)$ for $\xi>0$.

\paragraph{Saturation.}
\begin{lemma}[Depth increments and saturation]
For\label{res:smodsat} $W\subset o_d$ put $W_c=o_d\cap[-c]W$ and
$h_W(u)=\ell(W,[u]o_d)$ for $c,u\ge0$. Then
\begin{equation}\label{eq:incrementdepth}
 h_W(c+u)-h_W(c)=h_{W_c}(u).
\end{equation}
Moreover $W^{\rm sat}$ is pure, $R_n(W)\uparrow R_\infty(W)$, and
$W$ is pure if and only if $h_W(u)=u R_1(W)$ for all $u\ge0$.
\end{lemma}
\begin{proof}
At depth $c+u$ project the image of $W$ to depth $c$.
The kernel is the image of $W\cap[c]o_d$ modulo $[c+u]o_d$,
since the imposed condition contains the deeper kernel.
Translation by $-c$ identifies its length with $h_{W_c}(u)$.
This proves \eqref{eq:incrementdepth}.
Since $W_c$ increases and $(W_c)_s=W_{c+s}$, we have
\[
 R_n(W)=\frac1n\sum_{j=0}^{n-1}R_1(W_j),\qquad
 R_1(W_j)\uparrow R_1(W^{\rm sat}).
\]
Indeed the integer depths are cofinal and the projection
to depth one preserves increasing joins. In particular
\[
 R_{n+1}(W)-R_n(W)
 =\frac{R_1(W_n)-R_n(W)}{n+1}\ge0 .
\]
The averages tend to $R_\infty(W)$ by Ces\`aro convergence.

Moreover $W^{\rm sat}$ is pure.
To check this, intersect the
increasing join with $[s]o_d$ and translate back.
Indeed at
each depth $m>s$ intersection with $[s]o_d$ is intersection
with the kernel of projection to depth $s$.

This operation commutes with increasing limits in finite
length. The intersections project exactly to each other for
$m>s$ since the kernels of these projections lie in the
imposed bound. Hence
\[
 [-s]\bigl(W^{\rm sat}\cap[s]o_d\bigr)
 =\bigvee_{c\ge0}[-s](W_c\cap[s]o_d)
 =\bigvee_{c\ge0} W_{c+s}=W^{\rm sat},
\]
where the last equality follows by cofinality.

Conversely, if $h_W(u)=ur$ for all $u>0$, then
\eqref{eq:incrementdepth} gives $h_{W_c}(u)=h_W(u)$.
Since $W_c\supseteq W$, the length of the quotient of their
images at depth $u$ is $h_{W_c}(u)-h_W(u)=0$. Strictness at
each finite depth and compatibility give $W_c=W$, or
$W\cap[c]o_d=[c]W$. For a pure $W$,
\eqref{eq:incrementdepth} makes $h_W$ additive on $\R_{\ge0}$.
It is increasing, hence linear.
\end{proof}
Since $R_\phi(L(E,b))=\Pr(X\ge b)$ for all $\phi>0$,
Lemma~\ref{res:smodsat} gives purity of $L(E,b)$.

\paragraph{Length of a decreasing family.}
Finite sums of translates give lower sums for the integral of the ranks.
\begin{lemma}[Integral bounds for a decreasing family]
Fix\label{res:moddecrease} $\phi>0$ and write $d=d_0$. Let $W(t)\subseteq o_d$ decrease
and put $A=\bigvee_t[-t]W(t)$. Assume absolute convergence of
\[
 \mathcal I_\nu=\int_\R
 \big(R_\nu(W(t))-d\one_{t<0}\big)\dd t
 \qquad(\nu=\phi,\infty).
\]
Then
\begin{equation}\label{eq:localintegral}
 \mathcal I_\phi-d\phi\le m(A)\le\mathcal I_\infty .
\end{equation}
For pure $W(t)$ one has $m(A)=\mathcal I_\infty$.
\end{lemma}
\begin{proof}

For $t_0<\cdots<t_k$ put $A_0=[-t_0]o_d$ and
$A_i=A_{i-1}+[-t_i]W(t_i)$. The inclusions
\[
 [-t_{i-1}]W(t_i)\subseteq A_{i-1}\subseteq[-t_{i-1}]o_d
\]
give, with $\Delta_i=t_i-t_{i-1}$,
\[
 \begin{aligned}
 m(A_i)-m(A_{i-1})
 &=\ell([-t_i]W(t_i),A_{i-1})\\
 &\ge\ell([-t_i]W(t_i),[-t_{i-1}]o_d)
 =h_{W(t_i)}(\Delta_i).
 \end{aligned}
\]
For pure $W(t_i)$ the intersection of $[-t_i]W(t_i)$ with
$[-t_{i-1}]o_d$ equals $[-t_{i-1}]W(t_i)$, already contained
in $A_{i-1}$. Hence equality holds. For pure spaces the mean is
\[
 dt_0+\sum_{i=1}^k(t_i-t_{i-1})R_1(W(t_i)).
\]
For fixed $t_0<0<t_k$ take the supremum over partitions of
$[t_0,t_k]$. Refinement enlarges the sum of subspaces, and
the right endpoint sums converge by monotonicity. Thus in
the pure case
\[
 m\left([-t_0]o_d+\bigvee_{t_0<t\le t_k}[-t]W(t)\right)
 =\int_{t_0}^{t_k}\big(R_1(W(t))-d\one_{t<0}\big)\dd t .
\]
All subspaces in this calculation lie between $[-t_0]o_d$
and $[-t_k]o_d$ after the initial lattice is added.

For precision about the ends, at fixed lower cutoff $t_0<0$
the increasing sums have bounded upper excess over $o_d$,
by the pure calculation on the saturated family restricted
to $t>0$.
Terms with $t\le0$ lie in $o_d$.

Thus these joins
exist by finite length completion.
Without the starting
lattice the resulting join still has finite lower deficit.
Indeed for $t_i=i\phi$, $-k\le i\le0$, the same increment
lower bounds with no initial lattice apply to $i>-k$ modulo
$[k\phi]o_d$, giving
\[
 \ell(o_d,A+[k\phi]o_d)
 \le \phi\sum_{i=-k+1}^0(d-R_\phi(W(i\phi))).
\]
For $q(t)=d-R_\phi(W(t))$, monotonicity gives
\[
 \phi\sum_{i=-k+1}^0q(i\phi)
 \le \int_{(-k+1)\phi}^0 q(t)\dd t+\phi q(0)
 \le \int_{-\infty}^0 q(t)\dd t+d\phi .
\]
The join without a starting lattice is understood at each fixed
depth, where sufficiently negative terms vanish.
These fixed
depth joins are compatible and the preceding bounds give
finite distance from $o_d$.

Since $[k\phi]o_d\subset o_d$, modularity gives
\[
 m(A+[k\phi]o_d)-m(A)
 =\ell(o_d,A)-\ell(o_d,A+[k\phi]o_d)\longrightarrow0
\]
by convergence of the depth deficits. Thus the pure calculation
passes to the limit, first at the upper end and then at the lower.
For general $W$ use its saturation for the upper bound and
the mesh of spacing $\phi$ for the lower.

Indeed write $r(t)=R_\phi(W(t))$. On each interval
$((i-1)\phi,i\phi]$ the integral of $r(t)-r(i\phi)$ is between
zero and $\phi(r((i-1)\phi)-r(i\phi))$. These errors sum
to at most $d\phi$. The integral of the reference step on the
same interval is $\phi\one_{i\le0}$ before multiplication by $d$.
This proves
\eqref{eq:localintegral} and equality with the integral for
pure families.
\end{proof}

Apply the pure case of Lemma~\ref{res:moddecrease} to $L(E,b)$. Its translated join lies in
$U(E)$ by the defining intersection at $y=1$. The mean is
$\mathbb E X=0=m(U(E))$, hence inclusion is equality by strict
length. This finishes the one-ray assertions.

For $W=W_s$ let $j(a)$ index a chosen standard column
in direction $a$ and put $q_i(t)=\Pr(X_i\ge t-\beta_i)$,
where $X_i$ has law $\Phi(E_i)$. For $\nu=\phi,\infty$,
\[
 \sum_{a=1}^{d_0}q_{j(a)}(t)\le R_\nu(W_s(t))
 \le\sum_i q_i(t).
\]
Indeed the standard columns give a direct sum and each
integral column contracts length modulo every depth.
Pass to the limit along integer depths for $\nu=\infty$.
The right side is integrable on $t>0$ and the deficit of
the left side from $d_0$ is integrable on $t<0$ by the
finite first moments.

For $W_s(t/\xi)$, put $b=t-\xi\beta_i$ in column $i$.
Since $L(E_i,b/\xi)=L(\xi E_i,b)$, we obtain
\[
 \begin{aligned}
 \bigvee_t[-t]W_s(t/\xi)
 &=\sum_i A_{\cdot i}[-\xi\beta_i]
       \left(\bigvee_b[-b]L(\xi E_i,b)\right)\\
 &=\sum_i A_{\cdot i}[-\xi\beta_i]U(\xi E_i).
 \end{aligned}
\]
Indeed any finite choices of levels in the columns are
contained in their common finite union of levels. Images
respect these finite sums, and the increasing joins pass
through the images by continuity at fixed depth.
By \eqref{eq:realdelta} the mean is $\Delta_p(\xi s)$.
The change of variable $t=\xi u$ multiplies both integrals
in \eqref{eq:localintegral} by $\xi$, leaving the error
$d_0\phi$ unchanged.

\paragraph{Removing the depth error.}
Since $J(\xi s)=\xi J(s)$, the entropy bound gives
\[
 0\le\xi J(s)-\Delta_p(\xi s)
 \le\frac{1}{\log p}\sum_a\log\sum_i |A_{ai}|.
\]

Combining the two estimates and dividing by $\xi$ gives
\[
 I_\phi(s)-d_0\phi/\xi\le \Delta_p(\xi s)/\xi
 \le I_\infty(s),\qquad \Delta_p(\xi s)/\xi\longrightarrow J(s).
\]
Thus $I_n(s)\le J(s)\le I_\infty(s)$ for each fixed integer $n\ge1$.
The differences $R_n(W_s(t))-R_1(W_s(t))$ increase to
$R_\infty(W_s(t))-R_1(W_s(t))$ by Lemma~\ref{res:smodsat}.
Monotone convergence gives $I_n(s)\uparrow I_\infty(s)=J(s)$.

To read this integral identity at a single step, start with an
arbitrary integral matrix $A$, dropping the requirement on
standard columns, and add the identity matrix with zero paths
and shifts $\delta$.
Write the original ranks as
\[
 r_1(t)=R_\infty(W_s(t)),\qquad
 r_2(t)=r\left(\sum_i A_{\cdot i}\Phi(E_i)_{t-\beta_i}\right).
\]
By the defining meet, $L(O,u)=o$ for $u\le0$ and
$L(O,u)=0$ for $u>0$.
After adjoining the identity both equal $d_0$ for $t\le\delta$
and both are unchanged for $t>\delta$. Thus for $a<b$,
subtracting the regularized integrals at $\delta=a$ from
those at $\delta=b$ gives
\[
 \int_a^b(d_0-r_1(t))\,\dd t
 =\int_a^b(d_0-r_2(t))\,\dd t.
\]
Only the augmented tests need to be integrable on the whole line.
We now compare $r_1$ and $r_2$ pointwise.
Both are left continuous.
For example the increase on moving from $t$ to $t-\epsilon$ is
bounded by the sum of the marginal rank increases
\[
 \sum_i\Pr(t-\epsilon-\beta_i\le X_i<t-\beta_i),
\]
where $X_i$ has law $\Phi(E_i)$.

Indeed with $a=t-\epsilon$ the relative image inequality at
depth $n$ gives
\[
 \begin{aligned}
 0&\le R_n(W_s(a))-R_n(W_s(t))\\
 &\le\sum_i\big(R_n(L(E_i,a-\beta_i))-R_n(L(E_i,t-\beta_i))\big)
 =\sum_i(q_i(a)-q_i(t)).
 \end{aligned}
\]
The last equality is purity. Let $n\to\infty$ with $a,t$ fixed.
For $r_2$ use contraction of relative rank under $A$ on the
direct sums of the nested rational steps. The half-open intervals
in the probability bound decrease to the empty set, even at an
atom. Thus
\[
 r_i(0)=\lim_{\epsilon\downarrow0}
 \frac1\epsilon\int_{-\epsilon}^0 r_i(t)\dd t\qquad(i=1,2).
\]
The averages coincide. Taking $\beta_i=-b_i$ proves
\begin{equation}\label{eq:localcompat}
 R_\infty\left(\sum_i A_{\cdot i}L(E_i,b_i)\right)
 = r\left(\sum_i A_{\cdot i}\Phi(E_i)_{b_i}\right).
\end{equation}

\paragraph{Extending from steps to words.}

Pure subspaces have ordinary intersection and join given by
saturation of the sum. For pure $S\subset T$, equality of
$R_1$ forces $S=T$ by linearity of all their depth lengths.
\begin{lemma}[Rank of an integral image]
If\label{res:modpure} $g$ is integral and $S$ pure, then $K=S\cap\ker g$ is pure
and the rank of the saturated image is
given by
\begin{equation}\label{eq:purekernel}
 R_\infty(gS)=R_1(S)-R_1(K).
\end{equation}
\end{lemma}
\begin{proof}
In fact for pure $S,T$ and integral $g$,
\[
 \begin{aligned}
 [c](S\cap g^{-1}T)
 &= [c]S\cap g^{-1}([c]T)\\
 &= (S\cap[c]o_d)\cap g^{-1}(T\cap[c]o_{d'})\\
 &= (S\cap g^{-1}T)\cap[c]o_d\qquad(c\ge0),
 \end{aligned}
\]
since $g([c]o_d)\subseteq[c]o_{d'}$. Take $T=0$.

Put $K_n=S\cap g^{-1}[n]o_{d'}$, where $d'$ is the output size.
For $0\le j<n$ integral we have
\[
 K_n\cap[j]o_d=[j]S\cap g^{-1}[n]o_{d'}
               =[j]K_{n-j}.
\]
Indeed $S$ is pure and $g$ commutes with translation.
Hence $(K_n)_j=K_{n-j}$ in the notation of
Lemma~\ref{res:smodsat}, and \eqref{eq:incrementdepth} gives
\[
 h_{K_n}(j+1)-h_{K_n}(j)=h_{K_{n-j}}(1).
\]
Since $K_n\downarrow K$, the decreasing meet rule yields
$h_{K_n}(1)\to R_1(K)$. At depth $n$, the kernel on the
projection of $S$ is exactly the projection of $K_n$.
Indeed at every depth $m\ge n$ the condition on $g$ is
the full preimage of zero at $n$, so intersecting with
$S_m$ and projecting gives $S_n\cap\ker g$. Hence the
image length is $h_S(n)-h_{K_n}(n)$. Averaging gives
\[
 R_n(gS)=R_1(S)-\frac{h_{K_n}(n)}n
 =R_1(S)-\frac1n\sum_{k=1}^n h_{K_k}(1)
 \longrightarrow R_1(S)-R_1(K),
\]
which proves \eqref{eq:purekernel}.
\end{proof}

Represent a rational word as $p_0(N\cap\ker k)$ with $N$
a direct sum of steps. To see this inductively, concatenate
the variables and equations of two presentations. For a sum
add the outputs. For an intersection impose their equality
and keep the first. For the inverse image under $g$ introduce
a free vector $u$ in full steps, impose $gu=p_0z$ on the old
variable $z$ and take output $u$. Images just compose with
the output map. Clear the denominators of the equations
separately, and those of the output by a single common scalar,
which leaves the rational image unchanged.
Replace $N$ by the corresponding direct sum $N_p$ of pure
lattices and take
\[
 \big(p_0(N_p\cap\ker k)\big)^{\rm sat}.
\]
Applying Lemma~\ref{res:modpure} to $p_0$ on $N_p\cap\ker k$ gives rank
$R_1(N_p\cap\ker k)-R_1(N_p\cap\ker k\cap\ker p_0)$. Applying it to $k$
and $\binom{k}{p_0}$ on $N_p$ rewrites this as
\[
 R_\infty\left(\binom{k}{p_0}N_p\right)-R_\infty(kN_p),
\]
which by \eqref{eq:localcompat} equals
\[
 r\left(\binom{k}{p_0}N\right)-r(kN)
 =r\big(p_0(N\cap\ker k)\big).
\]
Indeed the kernel of the projection of the stacked image
onto $kN$ is $0\oplus p_0(N\cap\ker k)$. For two local
outputs $U,V$ before saturation we have
\[
 (U+V)^{\rm sat}=(U^{\rm sat}+V^{\rm sat})^{\rm sat}.
\]

Indeed, a pure upper bound contains the saturation of each
input. Thus for any two presentations of $S,T$, with
respective saturated local outputs $A,B$,
\[
 S\subseteq T
 \iff r(S+T)=r(T)
 \iff R_1((A+B)^{\rm sat})=R_1(B)
 \iff A\subseteq B.
\]
For the last equivalence, if $B\subseteq C$ are pure and
$R_1(B)=R_1(C)$, their images at every depth $\phi>0$ have
equal lengths $\phi R_1(B)$ by Lemma~\ref{res:smodsat}.
The inclusion at that depth is therefore equality. Taking
$C=(A+B)^{\rm sat}$ gives the assertion. Applying the order
criterion in both directions gives independence of the presentation.

For $W\subseteq o_d$ and integral $g$, the preimage of a pure
condition inside $o_d$ is pure by the proof of
Lemma~\ref{res:modpure}. In particular
\[
 W\subseteq o_d\cap g^{-1}((gW)^{\rm sat})
 \ \Longrightarrow\
 W^{\rm sat}\subseteq o_d\cap g^{-1}((gW)^{\rm sat}).
\]
Thus $(gW^{\rm sat})^{\rm sat}=(gW)^{\rm sat}$, as required
for composition with the output map. Direct sums are preserved
since the same depth can be used in both factors by increasing
the smaller depth to the larger.

For pure $A,B$, apply \eqref{eq:purekernel} to addition on
$A\oplus B$. The kernel is the signed diagonal copy of
$A\cap B$, with the same length at each depth by first
projection. Hence
\[
 R_1(A\cap B)=R_1(A)+R_1(B)-R_1((A+B)^{\rm sat}).
\]
For $A=S_p$, $B=T_p$, the right side equals
$r(S)+r(T)-r(S+T)=r(S\cap T)$. By order preservation,
$(S\cap T)_p\subseteq A\cap B$, so strictness on nested pure
spaces gives equality.

For an integral matrix $g$ the graph map $j=(1,g)^{\rm t}$
has integral left inverse $\pi$ given by first projection.
Its image of a pure $S_p$ is already pure.
In fact $j^{-1}([c]o_{d+d'})=[c]o_d$ for $c\ge0$, where
$d,d'$ are the input and output dimensions. The closed image
identity and purity give
\[
 jS_p\cap[c]o_{d+d'}=j(S_p\cap[c]o_d)= [c]jS_p .
\]

Intersect the graph with
$o_d\oplus T_p$, where $d$ is the input size.
This is a pure
subspace of the graph, and its first projection is pure by
the same depth test, since $j$ takes depth $c$ to depth $c$.
Consequently
\[
 (S\cap g^{-1}T)_p=S_p\cap g^{-1}T_p .
\]
The pure lattice is complete in
rank distance.
Indeed at depth $\phi$ the directional loss
between the two images is at most
$\phi(R_1(S)-R_1(S\cap T))$.
A Cauchy sequence therefore has
compatible limits at every depth and the length of each is
$\phi$ times the limiting rank.

The resulting system is pure.
To verify convergence in rank distance, take a subsequence
with summable consecutive distances.
Denote the subsequence by $S_j$. For $B_{j,n}=\bigcap_{i=j}^n S_i$ and $n\ge j$,
modularity and $B_{j,n}\subseteq S_n$ give
\[
 \begin{aligned}
 R_1(B_{j,n})-R_1(B_{j,n+1})
 &=R_1((B_{j,n}+S_{n+1})^{\rm sat})-R_1(S_{n+1})\\
 &\le R_1(S_n)-R_1(S_n\cap S_{n+1}).
 \end{aligned}
\]
Summing and using continuity of decreasing meets at depth one
bounds the loss from $S_j$ to the tail intersection by the
remaining sum of distances.

Write $S$ for the limit by depths and
$B_j=\bigcap_{i\ge j}S_i$. At each fixed depth $\phi>0$ the
decreasing meet rule gives
\[
 h_{B_j}(\phi)=\lim_{n\to\infty}h_{B_{j,n}}(\phi)
 =\phi\lim_{n\to\infty}R_1(B_{j,n})=\phi R_1(B_j).
\]
Thus $B_j$ is pure by Lemma~\ref{res:smodsat}.
For every $i\ge j$ its image at depth $\phi$ is contained in
that of $S_i$. Passing to the limit in this inclusion gives
$B_j\subseteq S$ by closedness of order at each depth. Consequently
\[
 R_1(S_j)+R_1(S)-2R_1(S_j\cap S)
 \le R_1(S_j)+R_1(S)-2R_1(B_j)\longrightarrow0 .
\]
This proves convergence in rank distance of the original
Cauchy sequence.

To pass the operations to the limit put
$\rho(S,T)=R_1(S)-R_1(S\cap T)$ for pure $S,T$.
For an integral $g$ write $g_*S=(gS)^{\rm sat}$. Since
$g_*(S\cap T)\subseteq g_*S\cap g_*T$, \eqref{eq:purekernel}
gives
\[
 \rho(g_*S,g_*T)\le R_1(g_*S)-R_1(g_*(S\cap T))
 \le\rho(S,T).
\]
For pure $B$ let $C=B\cap g^{-1}S$, $C'=B\cap g^{-1}T$.
Apply \eqref{eq:purekernel} to $(g\ \ {-1})$ on $C\oplus T$.
Its kernel is the graph on $C\cap C'$, whose rank equals
$R_1(C\cap C')$ by the integral first projection. Hence
\[
 \rho(C,C')=R_1((gC+T)^{\rm sat})-R_1(T)
 \le R_1((S+T)^{\rm sat})-R_1(T)=\rho(S,T).
\]
Intersection and saturated join are nonexpanding in each
variable by modularity. These bounds give the extension
to the entire completed generated lattice.

In particular for a finite pattern permutation $\gamma$,
\[
 \gamma L(E,b)=L(\gamma E,b),\qquad
 (\gamma S)_p=\gamma(S_p).
\]
The first identity follows by applying the action on the depth
diagrams to the defining meet. This action fixes the origin
and commutes with translations, hence with saturation. The
presentation formula gives the second identity on words,
and the rank isometries give it on limits.

\paragraph{When saturation is unnecessary.}
For a filtration $P$ let
$\Lambda(P)=\bigvee_a[-a](P_a)_p$.
By the pure case of
\eqref{eq:localintegral} this order-preserving map preserves
means.
It carries the origin to $o$ and commutes with shifts.
It preserves joining with the origin, since nonpositive
levels contribute inside $o$ and positive levels are unchanged.

It therefore preserves meeting with the origin by modularity
of the mean and inclusion.
More generally, for two flags $P,Q$
we have
\[
 \Lambda(P)+\Lambda(Q)\subset\Lambda(P\vee Q),\qquad
 \Lambda(P\wedge Q)\subset\Lambda(P)\cap\Lambda(Q).
\]
The excess in the first inclusion equals that in the second, since
both means are modular. More precisely,
\[
 \begin{aligned}
 &m(\Lambda(P\vee Q))-m(\Lambda(P)+\Lambda(Q))\\
 &\qquad=m(\Lambda(P)\cap\Lambda(Q))-m(\Lambda(P\wedge Q)).
 \end{aligned}
\]
If the first difference vanishes then both inclusions are
equalities by strictness. In that case
\[
 (\Lambda(P)\cap o)+(\Lambda(Q)\cap o)
     =\Lambda(P\vee Q)\cap o.
\]
Indeed the left side is contained in the right and has mean
\[
 m(P\wedge0)+m(Q\wedge0)-m((P\wedge Q)\wedge0)
 =m((P\vee Q)\wedge0).
\]
Here meeting the origin leaves the steps at nonpositive levels
unchanged and sets the others to zero.
Thus it commutes with
the indicated join.
The lattice of the level-zero step of
$P\vee Q$ lies in this common subspace.

Now take
$P=e^t(\Phi(E)-b)$ and $Q=e^t(\Phi(E')-b')$, with subtraction
denoting translation of weights.
By one-ray reconstruction
$\Lambda(P)=[e^tb]U(e^t E)$, and similarly for $Q$.
Equations \eqref{eq:realdelta} and \eqref{eq:twocol}
give equality of the means in the first inclusion, hence
\[
 \big(\Phi(E)_b+\Phi(E')_{b'}\big)_p
 \subset L_t(E,b)+L_t(E',b')
\]
by the level-zero inclusion. Put $S=\Phi(E)_b+\Phi(E')_{b'}$
and $L=L(E,b)+L(E',b')$. For every $\phi>0$,
\[
 \begin{aligned}
 \ell(S_p,L+[\phi]o)
 &\le\ell(L_t(E,b),L(E,b)+[\phi]o)\\
 &\quad+\ell(L_t(E',b'),L(E',b')+[\phi]o)
 \xrightarrow[t\to\infty]{}0 .
 \end{aligned}
\]
Thus the image of $S_p$ is contained in the image of $L$
at every fixed depth $\phi$. Compatibility gives $S_p\subseteq L$,
and the reverse inclusion follows from order preservation.

\paragraph{Reduction and extension of the residue field.}
At depth one the integer action on $o/[1]o=o/po$ factors
through $\mathbb F_p$. Thus any integral lift of a matrix over
$\mathbb F_p$ induces the same map on the quotient. Use quotient
length as rank and put $\bar S_p=(S_p+po^d)/po^d$ for any
rational subspace $S$ in the rank completion. Purity gives
$r(\bar S_p)=R_1(S_p)=r(S)$. Order preservation then gives
\[
 r(\bar S_p,\bar T_p)\le
 r(\bar S_p)-r(\overline{S\cap T}_p)=r(S,T),
\]
so this agrees with extension of reduction from words by continuity.

For every integral matrix $t$ with $d'$ linear forms, purity gives
\begin{align}
 r(\bar S_p)&=r(S),&
 r(\bar t\bar S_p)&=\ell(tS_p,po^{d'}),\label{eq:firstlayer}\\
 r(\overline{tS}_p,\bar t\bar S_p)
 &\le\ell((tS)_p,tS_p).\nonumber
\end{align}
Indeed the second image is the projection of $tS_p$ and
projection contracts relative length. For a generating pair
the preceding equality of sums gives the stronger compatibility
\begin{equation}\label{joinexact}
 (U+U')_p=U_p+U'_p
 \qquad\text{for generating steps }U,U'.
\end{equation}
This is an identity of rational lattices at every $p$.
For the realization at an unramified $p$, including a completely
split prime, first take $d$ copies. Modulo depth $n$ the
idempotent $[e_n]$ of Section~\ref{part:142} satisfies
\[
 [e_n](U_p^d+(U'_p)^d)=[e_n]U_p^d+[e_n](U'_p)^d .
\]
Thus the identity holds in each projected lattice at every
depth, and hence also after reduction at a residue embedding
as in Section~\ref{part:143}.

More generally, for two rational subspaces $S,T$ in the same
number of coordinates, put $\bar S=\bar S_p$ and similarly
for the other reductions. The inclusions and their losses are
\begin{align}
 \overline{S\cap T}&\subseteq\bar S\cap\bar T,\qquad
 \bar S+\bar T\subseteq\overline{S+T},\notag\\
 0\le r(\bar S\cap\bar T)-r(S\cap T)
 &=r(S+T)-r(\bar S+\bar T)\notag\\
 &\le\ell((S+T)_p,S_p+T_p).\label{eq:pairreduction}
\end{align}
Indeed the inclusions follow from order preservation, and
modularity gives
\[
 r(\bar S\cap\bar T)+r(\bar S+\bar T)
 =r(S)+r(T)=r(S\cap T)+r(S+T).
\]
For the final inequality take $t=(1\ \ 1)$ on $S\oplus T$
in \eqref{eq:firstlayer}. Its integral image is $S_p+T_p$
and its saturated image is $(S+T)_p$. Hence the difference
$r(S+T)-r(\bar S+\bar T)$ is the loss after projection to
depth one, bounded by the original relative length.
The upper bound can be attained with positive loss.

For the images of the full coordinate under $(1,0)^{\rm t}$
and $(1,p)^{\rm t}$ the rational intersection is zero, the
reduced images coincide, and the integral sum is $o\oplus po$
inside $o^2$, of colength one.

For $S=\Phi(E)_a$ and $T=\Phi(E')_b$ the last length vanishes
by \eqref{joinexact}.
Thus reduction preserves the entire
joint law of two generating flags, including atoms.
It also
takes their cone sum to the cone sum of their reductions.

Indeed at level $a+b$ the reduced sum step contains
$\bar S\cap\bar T$.
Taking the join and then left limits
gives the inclusion of the sum of the reductions in the
reduction of the sum.
Indeed for any increasing family of steps with join $U$,
the join of their reductions lies in $\bar U$ and has rank
equal to the supremum of their ranks, namely $r(U)$.
The decreasing case follows by taking infima.
Here the join defining the sum can first be taken over finite
subfamilies, using only inclusion for each finite sum.

By additivity the two means agree. Thus the nonnegative
difference of step ranks has integral zero. Left continuity
gives equality of ranks at every level and inclusion gives
equality of steps.
This applies in particular
to the product on disjoint supports and to addition of a
positive multiple of the full partition on a common support.

Here is the scalar extension used for residue matrices.
For
$k=\mathbb F_{p^h}$ choose a basis over $\mathbb F_p$, replace
each original subspace $T$ by $T^{\oplus h}$ and each entry
$x\in k$ by the matrix of multiplication by $x$.

Use the rank
of the resulting space divided by $h$.
Sums, intersections,
images and inverse images preserve stability under multiplication
by $k$ since all the matrices are $k$-linear.
A basis change
acts by an invertible matrix and hence preserves rank.

For
$k\subset k'$ choose a product basis.
Every expression
already defined over $k$ becomes $[k':k]$ copies, so the
normalized ranks agree, also for sums of any two expressions.
In particular any finite list of expressions and coefficients
can be compared over one finite field. If $r(X,Y)$ denotes
the rank of $X$ relative to $Y$, then
\[
 \begin{aligned}
 r(tX,tY)&\le r(X,Y),&
 r(t^{-1}X,t^{-1}Y)&\le r(X,Y).
 \end{aligned}
\]
For the inverse image use the map induced by $t$ from
$t^{-1}X/t^{-1}(X\cap Y)$ into $X/(X\cap Y)$, which is
injective. These bounds and the contractions for sums and
intersections are independent of the field. Thus the operations
extend uniquely to the rank completion of the union over finite
fields modulo distance zero. The same holds for Frobenius,
an isometry compatible with the field inclusions.

The extension construction in
Section~\ref{sec:matrep} realizes its finite operations on
subspaces if desired.
The $\mathbb F_p$-linear map $x\mapsto x^p$
on $k$ preserves each original extended subspace and conjugates
multiplication by $x$ to multiplication by $x^p$.
Applied in
each coordinate, it proves
\begin{equation}\label{frobexact}
 r(t^{(p)}\bar S_p)=r(t\bar S_p)
 \qquad(t\text{ over }\overline{\mathbb F}_p),
\end{equation}
where $t^{(p)}$ raises the entries to the $p$th power.
\section{Construction of the degree}\label{sec:degree}\label{part:132}
In this section we construct an additive degree whose variation
under integral maps accounts for the local defects of
Section~\ref{split:ranks}. We first separate a finite family of
inequalities over $\Q$, then normalize the degree over $M$ by
restriction of scalars in Section~\ref{part:137}.

\subsection{Local defects and elimination}\label{part:133}
For a rational submodule $S$ and an integral map $g$, we compare
$gS_p$ with $(gS)_p$ in the local model of Section~\ref{part:131}.
The defect of a composite contains a correction from the kernel
of the second map.

In the model of Section~\ref{split:ranks} write $S_p$ for the
integral lattice attached to a rational submodule $S$ at $p$ and
$r_p$ for the local relative length in the model. For an integral
matrix $g$ set
\begin{align*}
 D(g,S)&=\sum_p(\log p)\,r_p((gS)_p,gS_p),\\
 L(g)&=\sum_i\log(1+\#\{j:g_{ij}\ne0\}),\qquad
 R(g)=\max(\{1\}\cup\{|g_{ij}|\}).
\end{align*}
The inclusion $gS_p\subseteq(gS)_p$ gives $D(g,S)\ge0$.
This defect is additive on block sums and vanishes for coordinate
permutations. Section~\ref{sec:capacity} proves finiteness on
words.

\begin{lemma}[Defect under scalar multiplication]
For\label{res:smodscalar} an integral matrix $g$ and a rational word $S$ we have
\[
 D(mg,S)=D(g,S)+r(gS)\log m\qquad(m\in\Z_{>0}).
\]
\end{lemma}
\begin{proof}
Indeed, for $a=\ord_p m$, purity gives
\[
 m(gS)_p=[a](gS)_p,\qquad
 r_p((gS)_p,m(gS)_p)=a\,r(gS).
\]
Since $(mg)S=gS$ over $\Q$, the nested lattices give
\[
 \begin{aligned}
 r_p(((mg)S)_p,mgS_p)
 &=r_p((gS)_p,m(gS)_p)+r_p(m(gS)_p,mgS_p)\\
 &=a\,r(gS)+r_p((gS)_p,gS_p).
 \end{aligned}
\]
The last term is unchanged by translation and multiplication
by a unit. Sum with weights $\log p$ and use
$\sum_p(\ord_p m)\log p=\log m$. Only nonnegative quantities
are added, so the calculation includes infinite defects.
\end{proof}
Write $e(u)=-u\log u-(1-u)\log(1-u)$, with $0\log0=0$.

To $S$ assign a weight $a_i$ and an initial
counter $c_i=0$ on each coordinate. Delete $i$ by applying
\[
 g_i(z)_j=z_j-v_jz_i\quad(j\ne i),\qquad
 v_j\in\Z,\qquad v_j\ne0\Longrightarrow \log|v_j|\le a_i-a_j.
\]
Replace $S$ by $g_i S$, add $\one_{v_j\ne0}$ to each remaining
counter, keep the remaining weights and record the quantity
\[
 D(g_i,S)+a_i\{r(S)-r(g_i S)\}-\log(1+c_i).
\]
Add the quantities until no coordinates remain. Write
$\mathcal E(S,\alpha;s)$ if one can obtain at least $s$ starting from
$S$ of constant weight $\alpha$, with permission to append a direct sum
of generating steps $U_j$ of arbitrary weights $b_j$ with error
$\sum_j\{b_j r(U_j)+e(r(U_j))\}$, subtracted from the total.

We will prove that for every word $S$ there is a finite $B_S$ such that
\begin{equation}\label{capacity}
 \mathcal E(S^{\oplus n},0;s)\quad\Longrightarrow\quad s\le n B_S
 \qquad(n\ge1).
\end{equation}
The quantifier over arbitrary auxiliary steps and weights in this
theorem is important. A bound for a fixed elimination order would
not suffice.

Here are the rules used with \eqref{capacity}. The assertion
$\mathcal E$ is additive under direct sums at the same weight,
is invariant under coordinate permutations, and holds with
$s=\alpha r(S)$ by deleting with all $v_j=0$.
Denote first projection by $\pi$ and put
$K(X)=\{z:(0,z)\in X\}$. We will need two more rules,
\begin{align}
 \mathcal E(\pi X,\alpha;s),\quad\mathcal E(K(X),\alpha;s')
 &\Longrightarrow\mathcal E(X,\alpha;s+s'+D(\pi,X)),\label{cutcert}\\
 \mathcal E(gS,\alpha-\log R;s)
 &\Longrightarrow\mathcal E(S,\alpha;s+D(g,S)-L(g))\label{injcert}
\end{align}
for $g$ injective and $R\ge R(g)$.

\paragraph{Composition and the vertical kernel.}
The correction to additivity comes from the kernel of the second map.
\begin{lemma}[Defect of a composite]
Write\label{res:modcompose} $d_p(g,S)=r_p((gS)_p,gS_p)$. For a rational word $S$ and composable integral matrices $s,t$ we have
\begin{equation}\label{eq:defcomp}
 d_p(s,tS)+d_p(t,S)=d_p(st,S)+
 r_p\big((tS\cap\ker s)_p,t(S\cap\ker(st))_p\big).
\end{equation}
Here $t(S\cap\ker(st))_p$ in the second argument means the
image under $t$ of the integral lattice of $S\cap\ker(st)$.
\end{lemma}
\begin{proof}
Apply the relative image formula to $s$ on $tS_p\subseteq(tS)_p$.
Integral lattices commute with kernels by \eqref{eq:purekernel}
and its extension to words. Thus
\[
 \begin{aligned}
 d_p(t,S)
 &=r_p(s(tS)_p,stS_p)+
 r_p\big((tS)_p\cap\ker s,t(S_p\cap\ker(st))\big)\\
 &=r_p(s(tS)_p,stS_p)+
 r_p\big((tS\cap\ker s)_p,t(S\cap\ker(st))_p\big).
 \end{aligned}
\]
Add $d_p(s,tS)=r_p((stS)_p,s(tS)_p)$ and telescope to obtain
\eqref{eq:defcomp}.
\end{proof}
In particular composition is subadditive for $D$ and gives
equality when $s$ is injective on $tS$.

\begin{lemma}[Projection and injection in elimination]
Let\label{res:smoddelete} $X,S$ be rational words and $\pi$ the projection onto the
first block of coordinates of $X$. Then \eqref{cutcert} holds,
and \eqref{injcert} holds for every injective integral matrix
$g$ on the ambient space of $S$ and every $R\ge R(g)$.
\end{lemma}
\begin{proof}
For \eqref{cutcert} apply a vertical deletion $q$ on $K(X)$
by acting on $X$ with $t=1\oplus q$. Then
$\pi tX=\pi X$, $K(tX)=qK(X)$. In Lemma~\ref{res:modcompose} take
$s$ to be the projection after deletion. We obtain
\begin{align*}
 D(t,X)+D(\pi,tX)&=D(\pi,X)+D(q,K(X)),\\
 r(X)-r(tX)&=r(K(X))-r(qK(X)).
\end{align*}
Indeed embedding a vertical space by $z\mapsto(0,z)$ commutes
with integral lattices by its integral left inverse.
These identities use only nonnegative
lengths, even before proving finiteness.
For a deletion write $(F,y)$ for the sum of its defects and
the sum of its remaining terms, respectively. Allow arbitrary
weights on both blocks and denote the two pairs for $\pi X$
and $K(X)$ by $(F_h,y_h)$ and $(F_v,y_v)$. Perform the vertical
deletions first, with zero coefficients on the horizontal block.
The resulting pair satisfies
\[
 F=D(\pi,X)+F_v+F_h,\qquad y=y_v+y_h .
\]
Indeed, after the first deletion the remaining defect sum is
$D(\pi,tX)+F_v^{\rm rem}+F_h$ by induction. Adding $D(t,X)$
and applying the first identity proves the formula without
subtracting a possibly infinite defect. The base case has
$\pi=1$. The second identity applies at the actual weight of
each deleted coordinate, and all horizontal counters stay
unchanged. For the two lists of auxiliary steps write $U_h,U_v$
for their direct sums. On $X\oplus U_h\oplus U_v$ use
$\pi\oplus1\oplus0$. The image and vertical kernel are
$\pi X\oplus U_h$ and $K(X)\oplus U_v$, and the defect is
$D(\pi,X)$ since the identity and zero maps have zero defect.
Subtracting the two prescribed auxiliary contributions proves
\eqref{cutcert}.

For \eqref{injcert} append as many zero coordinates as there are
linear forms of $g$, each of weight $\alpha-\log R$.
Delete the input
coordinates successively with $v_j=-g_{ji}$ on the new coordinates
and zero elsewhere.

After deleting the first $k$ inputs the remaining coordinates,
apart from external summands, are
\[
 \left((z_i)_{i>k},\ \left(\sum_{i\le k}g_{ji}z_i\right)_j\right).
\]
Each transfer is permitted since
$\log|g_{ji}|\le\log R$ for $g_{ji}\ne0$. The whole transfer
restricts to $g$ on $S$. By injectivity, every partial image
has rank $r(S)$ and every remaining transfer is injective on
that image. Thus \eqref{eq:defcomp} has zero kernel correction
at each step. The initial inclusion $z\mapsto(z,0)$ has zero
defect by its integral left inverse, so the defects sum to
$D(g,S)$.

The deleted input counters are zero.
Each output counter has
increased by the number of nonzero entries in its linear form.
The total deduction in subsequent deletions increases by
at most $L(g)$ since $1+c+d\le(1+c)(1+d)$.
More precisely, let $W$ be any external summand with arbitrary
weights. Given a deletion of $gS\oplus W$ with pair $(F,y)$,
the resulting deletion of $S\oplus0\oplus W$ has
\[
 F'=F+D(g,S),\qquad y'\ge y-L(g).
\]
Here the zero block has one coordinate for each output of $g$.
The transfer leaves $W$ unchanged. The zero steps, obtained
above the constant path, have rank zero and contribute nothing
at any weight. This proves \eqref{injcert}.
\end{proof}
\subsection{Uniformity in the auxiliary coordinates}\label{sec:capacity}\label{part:134}
We prove \eqref{capacity} from Section~\ref{part:133} with a bound
independent of the number and weights of the auxiliary steps.
The proof starts with direct sums of steps and proceeds by elimination.

Until the bound is obtained allow the
nonnegative sum defining $D$ to be infinite. Write $X$ for the sum
of the defects in a deletion and $y$ for the remaining real terms.
Put
\[
 C(U,a)=\sum_j\{a_j r(U_j)+e(r(U_j))\}.
\]

\paragraph{Direct sums of steps.}
Suppose first that $S=\bigoplus_j U_j$ with generating steps $U_j$.
Number the coordinates in deletion order. Make a matrix $V$ whose
$i$th column has $1$ at the deleted coordinate, the coefficients
$v_j$ below it and zeros above. Write $\lambda_i=a_i$ in this order,
$m_j=\#\{i:V_{ji}\ne0\}\ge1$, and
\[
 T_0=S,\qquad T_i=T_{i-1}+V_{\cdot i}\mathcal V,\qquad
 h_i=r(T_i)-r(T_{i-1}),
\]
where $\mathcal V$ denotes the full space in one coordinate.
\begin{lemma}[Defects of successive eliminations]
For\label{res:moddelete} the direct sum of steps $S$ and unit triangular matrix $V$
above, $T_{\rm last}$ is full. With all initial counters zero,
the successive deletions give
\begin{align}
 X&=\sum_p\log p\sum_i
 r_p\big((T_i)_p,(T_{i-1})_p+V_{\cdot i}\mathcal V_p\big),
 \label{unfoldX}\\
 y&=\sum_j a_j-\sum_i\lambda_i h_i-\sum_j\log m_j .\label{unfoldy}
\end{align}
\end{lemma}
\begin{proof}
The first deletion $g$ has an integral section inserting a zero.
Since $\ker g=V_{\cdot1}\mathcal V$,
\[
 T_1=g^{-1}(gS),\qquad h_1=1+r(gS)-r(S).
\]
Write $j$ for the integral section. The exact decompositions
\[
 (T_1)_p=j(gS)_p+V_{\cdot1}\mathcal V_p,\qquad
 S_p+V_{\cdot1}\mathcal V_p=j(gS_p)+V_{\cdot1}\mathcal V_p
\]
follow from preservation of inverse images and
$z-jgz=V_{\cdot1}z_1$. Both sums are direct. Thus
\[
 r_p((T_1)_p,S_p+V_{\cdot1}\mathcal V_p)
 =r_p((gS)_p,gS_p).
\]

Let $n$ be the number of deletions. For $i>1$ write $V_{\cdot i}=jV'_{\cdot,i-1}$ and set
$T'_0=gS$, $T'_k=T'_{k-1}+V'_{\cdot k}\mathcal V$.
Then for $1\le i\le n$,
\[
 T_i=jT'_{i-1}\oplus V_{\cdot1}\mathcal V,\qquad
 (T_i)_p=j(T'_{i-1})_p\oplus V_{\cdot1}\mathcal V_p.
\]
The integral formula follows from $T_i=g^{-1}T'_{i-1}$.
Thus the two lattices compared at step $i>1$ have the same
second summand, and their first summands give the comparison
at step $i-1$ for $V'$. The same decomposition gives
$h_i=r(T'_{i-1})-r(T'_{i-2})$ for $i>1$.
The decompositions hold for every starting word, including
$gS$, which need not be a direct sum of steps. Induct on the
number of columns with this generality to obtain the first
formula and the rank part of the second.

The columns span the full space since $V$ is unit triangular.
The $i$th rank loss is $1-h_i$, and the counter at coordinate
$j$ has increased once for each nonzero $V_{ji}$ with $i<j$.
As $V_{jj}=1$, this gives
\[
 y=\sum_i\lambda_i(1-h_i)-\sum_j\log(1+m_j-1),
\]
which is \eqref{unfoldy}.
\end{proof}

We claim that the matrix $[I\mid V]$
gives a nonnegative array supported on this matrix with linear form sums
one, column sums $(u_j)_j,(h_i)_i$, where $u_j=r(U_j)$, and
\[
 X\le\sum_j\left\{-u_j\log u_j+
    \sum_{i:w_{ji}>0}w_{ji}\log\frac{|V_{ji}|}{w_{ji}}\right\}.
\]
Here $w$ denotes the part on $V$. The identity block forces mass
$u_j$ on its $j$th diagonal entry. For $u_j<1$ put
$q_i=w_{ji}/(1-u_j)$. Since $\sum_i q_i=1$, concavity gives
\[
 \sum_{i:q_i>0}q_i\log(1/q_i)
 \le\log\left(\sum_{i:q_i>0}q_i/q_i\right)\le\log m_j .
\]
Hence
\[
 -u_j\log u_j-\sum_i w_{ji}\log w_{ji}
 \le e(u_j)+(1-u_j)\log m_j\le e(u_j)+\log m_j.
\]
This also holds at $u_j=1$. Furthermore
$\log|V_{ji}|\le\lambda_i-a_j$ on the support. Multiplication
by $w_{ji}$ and summation give
\[
 X\le\sum_i\lambda_i h_i-\sum_j a_j(1-u_j)
         +\sum_j(e(u_j)+\log m_j).
\]
Thus $X<\infty$ and $X+y\le C(U,a)$.

\paragraph{Why the column sums are the rank increments.}
We derive the local matrix estimate just used from
\eqref{subg}--\eqref{matrixentropy}. Write $U_j=(P_j)_{b_j}$
with $P_j=\Phi(E_j)$.
For fixed $\theta>0$ use the matrix $[I\mid V]$ with filtrations
and offsets
\[
  (\xi P_j,-\xi b_j) \quad\text{and}\quad
  (0,-i\theta)\quad(1\le i\le n),\qquad \xi=e^t .
\]
Here $n$ is the number of deleted coordinates. At level $z$ the
first columns supply the spaces $(P_j)_{b_j+z/\xi}$, and the
$i$th added column supplies its entire image if $z\le-i\theta$.
Thus for $z\le-i\theta$ the total contains $T_i$.

Write $d_0=n$ for the number of linear forms and $s_k$ for
the $k$th column sum in \eqref{subg}. Increasing offset $k$
by $h>0$ increases $J$ by at least $hs_k$.
For $k=d_0+i$ use $h=\theta$.
On the only interval of change, $-i\theta<z\le-(i-1)\theta$,
the old space $W_z$ contains $T_{i-1}$. Write
$C_i=V_{\cdot i}\mathcal V$. Modularity gives
\[
 \begin{aligned}
 r(W_z+C_i)-r(W_z)&=r(C_i)-r(C_i\cap W_z)\\
 &\le r(C_i)-r(C_i\cap T_{i-1})=h_i.
 \end{aligned}
\]
Integrating over this interval yields
$\theta s_{d_0+i}\le\theta h_i$.
For a first column $j$ use $h=1$.
Below $-n\theta$ the old image is full.
Above that level the increase
is bounded by the difference of the new and old marginal ranks.
Integration telescopes and gives
\[
 s_j\le \int_{-n\theta-1}^{-n\theta}
 r((P_j)_{b_j+z/\xi})\dd z
 \le r((P_j)_{b_j-(n\theta+1)/\xi})\longrightarrow u_j
 \quad(t\to\infty).
\]
The last step uses left continuity.

Let $X_{p,\theta}$ be the inner sum in \eqref{unfoldX} of Lemma~\ref{res:moddelete}
with the smaller lattice in each pair enlarged by the depth-$\theta$
part $[\theta]o_d$ of the full integral lattice. We will show
\[
 X_{p,\theta}\le J(s)-\Delta_p(s)+o_{p,\theta}(1)
      \quad(t\to\infty),\qquad
 X_{p,\theta}\longrightarrow X_{p,\infty}\quad(\theta\to\infty),
\]
where $s$ denotes this test and $X_{p,\infty}$ is the untruncated
inner sum.
Fix a finite set $F$ of primes and $\theta>0$. For
$t=k$, $\epsilon=1/k$ choose $w^{(k)}$ as in
\eqref{subg}--\eqref{matrixentropy}. Write
$H(w)=\sum_{a,i:w_{ai}>0}w_{ai}\log(|A_{ai}|/w_{ai})$.
The preceding local bound gives
\[
 \sum_{p\in F}(\log p)X_{p,\theta}
 \le H(w^{(k)})+1/k+\sum_{p\in F}(\log p)o_{p,\theta}(1).
\]
The arrays belong to a fixed product of closed simplices.
Along a convergent subsequence the limiting column sums are
bounded above by $(u,h)$. There is equality in every column,
since the total mass is $d_0$ and
\[
 \sum_j u_j+\sum_i h_i=r(T_0)+r(T_n)-r(T_0)=d_0 .
\]
The displayed bound passes to the limit by
$x\log x\to0$ as $x\downarrow0$. Thus the compact set of
arrays supported on $A$, with these column sums and with
$\sum_i w_{ai}=1$, is nonempty. Maximize $H$ on this set.

Denote this maximum by $H_*$. The arrays obtained by passage to
a subsequence may depend on the finite prime set $F$ and on
$\theta$, but their constraints and $H_*$ do not. Hence
\[
 X=\sup_{F\ {\rm finite}}\lim_{\theta\to\infty}
       \sum_{p\in F}(\log p)X_{p,\theta}\le H_* .
\]
Here we first let $t\to\infty$ for fixed $F,\theta$.
No uniform bound on the errors $o_{p,\theta}(1)$ is needed.

\paragraph{The truncated length bound.}

Suppress $p$ in the depth translations and use the notation of
\eqref{eq:realdelta}. For a matrix test $s$ with $d_0$ linear forms put
\[
 A_s=\sum_i A_{\cdot i}[-\beta_i]U(E_i),\quad
 B_s=\bigvee_z[-z]\left(\sum_i A_{\cdot i}
                   \Phi(E_i)_{z-\beta_i}\right)_p.
\]
\begin{lemma}[Local difference of the matrix values]
For\label{res:modgap} a test $s$ containing the standard columns, $A_s\subseteq B_s$
and $\ell(B_s,A_s)=J(s)-\Delta_p(s)$.
\end{lemma}
\begin{proof}
The reconstruction $U(E)=\bigvee_b[-b]L(E,b)$ gives
$A_s\subseteq B_s$ column by column. By \eqref{eq:realdelta}
and the pure case of \eqref{eq:localintegral},
\[
 m(A_s)=\Delta_p(s),\qquad m(B_s)=J(s),
\]
since the integral lattices preserve the ranks in \eqref{matrixJ}.
Consequently
\begin{equation}\label{eq:matrixB}
 \ell(B_s,A_s)=J(s)-\Delta_p(s).
\end{equation}
\end{proof}

Apply this to the test above. Write $P_i^*=(T_i)_p$,
$V_i^*=V_{\cdot i}o$, $\phi=(n+1)\theta$. At $z=-i\theta$ the
global sum contains $T_i$ for $0\le i\le n$, whence
$[i\theta]P_i^*\subset B_s\cap o_d$. Put
\[
 D_0=P_0^*+\sum_{i=1}^n[i\theta]V_i^*+[\phi]o_d,\qquad
 D_i=D_{i-1}+[i\theta]P_i^* .
\]
All earlier summands of $D_{i-1}$ lie in $P_{i-1}^*$ and all
terms from later columns lie in $[(i+1)\theta]o_d$. Thus
\[
 D_{i-1}\subset P_{i-1}^*+[i\theta]V_i^*+[(i+1)\theta]o_d .
\]
To compute the intersection with $[i\theta]o_d$ put
$B=[i\theta]V_i^*+[(i+1)\theta]o_d$. Since $B\subseteq[i\theta]o_d$,
modularity and purity give
\[
 (P_{i-1}^*+B)\cap[i\theta]o_d
 =(P_{i-1}^*\cap[i\theta]o_d)+B=[i\theta]P_{i-1}^*+B.
\]
Now $\ell(D_i,D_{i-1})=\ell([i\theta]P_i^*,D_{i-1})$.
Enlarging the second argument as above and translating by
$-i\theta$ gives
\[
 \ell(D_i,D_{i-1})\ge
 \ell(P_i^*,P_{i-1}^*+V_i^*+[\theta]o_d).
\]
Indeed $D_0\subseteq D_n\subseteq D_0+(B_s\cap o_d)$, so
\[
 \sum_{i=1}^n\ell(D_i,D_{i-1})
 =\ell(D_n,D_0)\le\ell(B_s\cap o_d,D_0).
\]
Insert $A_s\cap o_d$ as an intermediate lattice to obtain
\[
 \begin{aligned}
 X_{p,\theta}&\le\ell(B_s\cap o_d,D_0)\\
 &\le J(s)-\Delta_p(s)+\ell(A_s\cap o_d,D_0),
 \end{aligned}
\]
by Lemma~\ref{res:modgap} and contraction under intersection.

For the last term use
\[
 A_s\cap o_d=\bigoplus_j L_t(E_j,b_j)+\sum_i[i\theta]V_i^*
\]
by modularity. The excess over $D_0$ is at most
\[
 \sum_j\ell(L_t(E_j,b_j),L(E_j,b_j)+[\phi]o)
 \longrightarrow0\qquad(t\to\infty)
\]
by the fixed-depth convergence above. More explicitly, the
$j$th term is bounded by
\[
 \mathbb E\!\left[\min\{\phi,(\phi+\xi(X_j-b_j))_+\}
                  -\phi\one_{X_j\ge b_j}\right],
 \qquad X_j\sim P_j ,
\]
by the one-ray length calculation and $L\subset L_t$.
This is at most $\phi\Pr(b_j-\phi/\xi<X_j<b_j)$, which tends
to zero with $\phi=(n+1)\theta$ fixed. Finally put
$P=P_i^*$ and $Q=P_{i-1}^*+V_i^*$. At every fixed quotient
integer depth $b>0$ the images of $Q+[\theta]o_d$ and $Q$ coincide
for $\theta\ge b$. Hence
\[
 r_b(P_b,Q_b)
 \le \ell(P,Q+[\theta]o_d)\le\ell(P,Q)
 \qquad(\theta\ge b).
\]
The supremum of the left side over $b$ is $\ell(P,Q)$ by
definition. Summing over the finitely many $i$ proves the
claimed convergence even for infinite full length.

\paragraph{Substitution of steps for a word.}
Say $S$ admits bound $B$ if a fixed list $(U,a)$ of generating
steps can replace $S$ of weight zero in every direct sum
$S\oplus S'$ with arbitrary weights on $S'$, in the following sense.
For each deletion of this sum there is one of
$(\bigoplus U_j)\oplus S'$ with
\[
 X'\ge X,\qquad y'\ge y+C(U,a)-B .
\]
A single step admits bound $e(r(U))$
by taking itself. The empty space admits zero. For two words
$S_1,S_2$ apply the first substitution with external summand
$S_2\oplus S'$, then the second with the first replacement list
and $S'$ as external summand. Its weights include the prescribed
weights of the first list. Thus
\[
 X''\ge X'\ge X,\qquad
 y''\ge y+\sum_{i=1}^2\big(C(U_i,a_i)-B_i\big).
\]
This proves additivity of the bounds under direct sum. Permuting
coordinates preserves them.

\begin{proposition}[Uniform bound for elimination]
Every\label{res:smoduniform} rational word $S$ admits a finite bound $B_S$ in the
substitution above. In particular \eqref{capacity} holds for
all $n\ge1$, and $D(g,S)<\infty$ for every integral matrix $g$.
\end{proposition}
\begin{proof}
If $S$ admits $B$, then both $\pi S$ and $K(S)$ admit $B$.
Indeed combine a deletion of one part and the external summand
with a zero-weight deletion of the missing part.
The cut rule
underlying \eqref{cutcert} lifts this to $S$ with no decrease of
$X$ or $y$.

In fact, writing $W$ for the external summand, the two
projections on $S\oplus W$ have image and kernel
\[
 \begin{array}{c|cc}
   &\text{image}&\text{kernel}\\ \hline
 \pi\oplus 0&\pi S&K(S)\oplus W\\
 \pi\oplus 1&\pi S\oplus W&K(S).
 \end{array}
\]
In the first case use the prescribed deletion on the kernel,
in the second on the image. Deleting the other block with
zero coefficients at weight zero contributes $y=0$ and a
nonnegative defect. Thus every coefficient and weight involving
$W$ is retained. Now substitute for $S$.

For an integral injection $g$ take $c=\log R(g)$.
Starting with
a deletion of $gS$ of weight zero in any sum, the column transfer
of \eqref{injcert} gives one on $S$ of weight $c$ with extra zero
coordinates of weight zero.

Write $W$ for the external summand and $r_U=\sum_jr(U_j)$.
Subtract $c$ from every weight, substitute for $S$, and add
$c$ back. The substitution allows arbitrary shifted weights
on the zero block and $W$. A common shift preserves all
coefficient restrictions, and the rank differences telescope.
Thus
\[
 \begin{aligned}
 X'&\ge X+D(g,S),\\
 y'&\ge y-L(g)-c\{r(S)+r(W)\}+C(U,a)-B+c\{r_U+r(W)\}\\
    &=y+C(U,a+c)-B-L(g)-c\,r(S).
 \end{aligned}
\]
The image therefore admits bound
\[
 B'=B+L(g)+c\,r(S)
\]
with replacement list $(U,a+c)$ and the extra zero steps.

For an arbitrary integral $g$ use the injection
$Gz=(gz,z)$. Then $\pi(GS)=gS$ and $K(GS)=S\cap\ker g$.
In particular, in the presentation $S=p_0(N\cap\ker k)$ of
Section~\ref{split:ranks}, first apply the kernel construction
to $k$ on the direct sum $N$ of generating steps, then the
image construction to $p_0$ on that kernel. Clearing denominators
does not change either rational space. Thus every word admits
a bound $B_S$, and $S^{\oplus n}$ admits $nB_S$.
Write $(U,a)$ for the fixed replacement list for $S$ and
$(U^{(n)},a^{(n)})$ for its $n$ disjoint copies. The list
does not depend on the external summand, its weights or
the deletion. Given any auxiliary steps $(V,b)$, the direct
sum calculation applied to the substituted deletion gives
\[
X+y+nC(U,a)-nB_S\le X'+y'\le nC(U,a)+C(V,b)
\]
since $C(U^{(n)},a^{(n)})=nC(U,a)$. The right side is finite,
so $X<\infty$. Subtracting the two finite contributions gives
$X+y-C(V,b)\le nB_S$ for every choice of $(V,b)$, proving
\eqref{capacity}.

Now let $g$ be any integral matrix, $Gz=(gz,z)$ and $X=GS$.
The depth test for the graph in Section~\ref{split:ranks} gives
$X_p=G S_p$. Thus
\[
 \pi X_p=gS_p,\qquad (\pi X)_p=(gS)_p,\qquad D(\pi,X)=D(g,S).
\]
On $\pi X$ and $K(X)$ delete with all weights and coefficients
zero. By \eqref{cutcert} the resulting deletion on $X$ gives
$\mathcal E(X,0;s)$ for every real $s\le D(\pi,X)$, even if
the latter were infinite. Applying \eqref{capacity} with $n=1$
gives $D(g,S)\le B_X<\infty$.
\end{proof}

\subsection{A finite consistency inequality}\label{part:135}
We combine the inequalities for injections and projections from
Section~\ref{part:133} into one operation on word classes.
The uniform bound of Section~\ref{sec:capacity} then rules out
a strict violation of the degree inequalities under repeated addition.

Work in the commutative monoid of words up to coordinate permutation,
with addition induced by direct sum. Consider the operation
\[
 S\longmapsto \pi X\oplus K(X),\qquad X=gS,
 \qquad v=D(g,S)+D(\pi,X)-r(S)\log R-L(g),
\]
where $g$ is injective and $R\ge R(g)$ is an integer.
Denote the input and output classes by $a,b$. To add two operations
use $g=R_2g_1\oplus R_1g_2$ and $R=R_1R_2$. Then
\[
 R(g)\le R,\qquad L(g)=L(g_1)+L(g_2),\qquad
 g(S_1\oplus S_2)=g_1S_1\oplus g_2S_2 .
\]
The last equality is over $\Q$, so the projection after
permuting the two retained blocks together has defect
$D(\pi_1,g_1S_1)+D(\pi_2,g_2S_2)$. Since $r(g_iS_i)=r(S_i)$,
Lemma~\ref{res:smodscalar} gives, for $\{i,j\}=\{1,2\}$,
\[
 D(R_jg_i,S_i)-r(S_i)\log R
 =D(g_i,S_i)-r(S_i)\log R_i .
\]
Thus the resulting value is $v_1+v_2$.

\begin{lemma}[Consistency of the finite degree inequalities]
For\label{finiteconsistency} a sum of generating steps put $u=\sum_j[U_j]$ and
$h_u=\sum_j e(r(U_j))$. For every word class $t$,
\[
 b+u=a+t\quad\Longrightarrow\quad v\le h_u.
\]
\end{lemma}
\begin{proof}
Put $r=r(S)=r(X)$, $\beta=\alpha-\log R$ and
\[
 X_n=X^{\oplus n},\qquad P_n=(\pi X)^{\oplus n},\qquad
 K_n=K(X)^{\oplus n}.
\]
Let $T$ represent $t$. To a deletion for
$\mathcal E(S^{\oplus n},\beta;s)$ append the trivial deletion
of $T^{\oplus n}$ at weight $\beta$, keeping the original
auxiliary steps and their weights. This adds $n\beta r(t)$.
The identity $a+t=b+u$ permutes the main coordinates, all of
weight $\beta$, onto $K_n\oplus P_n$ and $n$ copies of the
list $(U_j)_j$. Regard only this last list of copies as new
auxiliary steps. The additional deduction is
\[
 n\sum_j\{\beta r(U_j)+e(r(U_j))\}=n\beta r(t)+nh_u,
\]
because $r(b)=r(\pi X)+r(K(X))=r(S)=r(a)$.
Consequently
\[
 \mathcal E(S^{\oplus n},\beta;s)
 \quad\Longrightarrow\quad
 \mathcal E(K_n\oplus P_n,\beta;s-nh_u).
\]
We claim for every $q\ge0$ that
\[
 \mathcal E\big(P_n\oplus X_n^{\oplus q},\beta;\
 \beta r(P_n)+q\{s-nh_u+nD(\pi,X)\}\big).
\]
At $q=0$ use the trivial value.

In the induction step apply
Lemma~\ref{res:smoddelete}, equation~\eqref{cutcert}, with projection
\[
 (p,x_1,\ldots,x_q)\longmapsto
          (\pi^{\oplus n}x_1,x_2,\ldots,x_q).
\]
Its kernel is $P_n\oplus K_n$, its image is the preceding
induction case, and its defect is $nD(\pi,X)$ since the
discarded and unchanged blocks have zero defect.
The induction step therefore adds
\[
 (s-nh_u)+nD(\pi,X)
\]
to the value for $q-1$. This uses a single deletion on the
whole kernel, with no separate lower bound for either summand.

Finally, for $L\ge1$ project the first
group in $X_n^{\oplus L}$ and retain the remaining groups.
Use the trivial kernel value $\beta r(K_n)$ and the claim
at $q=L-1$.
Since $r(P_n)+r(K_n)=nr$, we obtain the value
\[
 \beta nr+(L-1)(s-nh_u)+nL D(\pi,X).
\]
Apply \eqref{injcert} to $nL$ copies of $g$. If $s=\beta nr+z$,
the resulting value for $S^{\oplus nL}$ at weight $\alpha$ is
\[
 \alpha nLr+(L-1)z+nL(v-h_u)+nh_u .
\]

Let $z_i$ be the guaranteed excess over the trivial value
for $L^i$ copies at weight $(i-k)\log R$. Starting with
$z_0=0$, we may take
\[
 z_{i+1}=(L-1)z_i+L^{i+1}(v-h_u),\qquad
 \frac{z_{i+1}}{L^{i+1}}
 =\left(1-\frac1L\right)\frac{z_i}{L^i}+v-h_u,
\]
since the omitted term $L^ih_u$ is nonnegative. Iteration gives
\[
 \mathcal E\left(S^{\oplus L^k},0;\
       (v-h_u)\sum_{j=0}^{k-1}(L-1)^j L^{k-j}\right).
\]

Take $L=2k$. By Proposition~\ref{res:smoduniform}, if $v>h_u$ then
\[
 B_S\ge(v-h_u)\sum_{j=0}^{k-1}(1-1/L)^j
 \ge(v-h_u)\sum_{j=0}^{k-1}(1-j/L)
 \ge\tfrac{k}{2}(v-h_u),
\]
contradicting the independence of $B_S$ from $k$.
\end{proof}

\subsection{Passage to a degree}\label{part:136}
We apply the finite consistency inequality of Section~\ref{part:135}
to obtain an additive degree. Averaging over finite permutation
groups makes the degree invariant under changes of the underlying
patterns.

\begin{proposition}[Existence of an invariant degree]
There\label{degword} exists a function $\deg$ on word classes satisfying
\[
\deg(X\oplus Y)=\deg X+\deg Y,\quad \deg X\le0,\quad
 \deg(\sigma X)=\deg X
\]
for coordinate permutations and finite pattern permutations $\sigma$.
It satisfies
\begin{align*}
 -e(r(U))&\le\deg U &&\text{for generating steps},\\
 \deg(gS)&\ge\deg S+D(g,S)-r(S)\log R(g)-L(g)
       &&\text{for injections},\\
 \deg(\pi X)+\deg K(X)&\ge\deg X+D(\pi,X)-m\log 2
       &&\text{for $m$ coordinates of $X$}.
\end{align*}
\end{proposition}
\begin{proof}
In the group completion the equality $b+u=a+t$ means that
$b+u+c=a+t+c$ in the monoid for some $c$. Indeed pairs $(x,y)$
representing differences are identified by
\[
 (x,y)\sim(x',y')\quad\Longleftrightarrow\quad
 x+y'+c=x'+y+c\quad\text{for some }c .
\]
Repeated substitution gives
\[
 b+u+c=a+t+c\quad\Longrightarrow\quad
 nb+nu+c=na+nt+c\qquad(n\ge1).
\]
Indeed, replace $b+u+c$ by $a+t+c$ and iterate with the same
$c$. Adjoin the identity on $c$ to $n$ copies of the operation,
placing all its output coordinates in the first block. If $c$
has $m_c$ coordinates, its value at $R=1$ is $v_c=-m_c\log 2$,
independent of $n$. Lemma~\ref{finiteconsistency} gives
\[
 nv+v_c\le nh_u,\qquad v\le h_u-v_c/n\longrightarrow h_u .
\]
Thus $v\le h_u$ in the group completion.

First omit pattern invariance.
For a finite collection
of the remaining inequalities, including additivity in both
directions, write the system as $A z\ge b_0$.
By Farkas' lemma \cite{farkas}, applied to $-Az\le-b_0$
as in \cite[Theorem~2]{williamson}, infeasibility gives
$y\ge0$, $y^t A=0$, $y^t b_0>0$.

For $I=\operatorname{supp}y$, the space
$\ker A^{\mathsf t}\cap\R^I$ has a rational basis since $A$ is
integral. Approximate within this space, preserving positivity
on $I$ and $y^tb_0>0$, and clear denominators. We may thus take
$y$ integral. For a word class $a$ let $\epsilon_a$ be its
coordinate vector. Send $\epsilon_a$ to $a$ in the group
completion. The inequality coefficients and constants have images
\[
 \begin{array}{c|cc}
 &\text{class}&\text{constant}\\ \hline
 \text{operation}& b-a & v\\
 \text{generating step}&[U]&-e(r(U))\\
 \text{nonpositivity}&-t&0\\
 \text{additivity in either direction}&0&0 .
 \end{array}
\]

The additivity relations vanish in the group completion.
An injection is an operation with empty second block and
$R=R(g)$. A projection corresponds to $g=1$, $R=1$,
with $L(1)=m\log 2$. Combine these operations with the
multiplicities given by $y$ using the scaled direct sum
above, taking the empty operation if neither occurs.
The step inequalities contribute $(u,-h_u)$ to the class
and constant, and nonpositivity contributes $(-t,0)$.
Thus
\[
 b-a+u-t=0,\qquad v-h_u=y^tb_0>0 .
\]
This contradicts the preceding paragraph.

For compactness we need a fixed lower bound for each word.
These
bounds follow already from finite subsystems.
Start with the step
bounds and degree zero for the empty sum.
For an integral $n\times m$ matrix $g$, put $Gz=(gz,z)$.
If $\deg S\ge-C_S$, the injection and cut inequalities give
\[
 \deg(gS)+\deg(S\cap\ker g)
 \ge -C_S-r(S)\log R(G)-L(G)-(m+n)\log 2 ,
\]
since $K(GS)=S\cap\ker g$ and both defects are nonnegative.
Each summand is nonpositive, hence satisfies the same lower bound.
Clear denominators for rational matrices. For the other operations,
write $\pi_1$ for first projection, $V$ for the domain of $g$
and $d_\pm(z,z')=z\pm z'$. Then
\[
 \begin{aligned}
 S+T&=d_+(S\oplus T),\\
 S\cap T&=\pi_1((S\oplus T)\cap\ker d_-),\\
 g^{-1}S&=\pi_1((V\oplus S)\cap\ker(g,-1)).
 \end{aligned}
\]

Full coordinates are available from
the extreme constant path.
For each word $S$ fix one finite derivation of a bound
$-C_S\le\deg S$. In the product $\prod_S[-C_S,0]$ each
inequality defines a closed subset. For any finite selection
of inequalities, adjoin the finite derivations for every word
occurring in that selection. A solution of this enlarged finite
system has the required components in the prescribed intervals.
Assign zero to every coordinate outside the original selection.
Thus the closed subsets have the finite intersection property,
and compactness gives a solution.

Finitely many pattern permutations act on a common finite
product of alphabets, obtained by taking the union of their
supports. They fix the remaining coordinates, so the group $H$
they generate embeds in the symmetric group of that product.
Each $\gamma\in H$ acts
simultaneously in all coordinates, preserves ranks and generating
steps, and commutes with rational matrices, sums and intersections.
By the equivariance $(\gamma S)_p=\gamma(S_p)$ proved in
Section~\ref{split:ranks}, and invariance of relative length,
\[
 r_p((g\gamma S)_p,g(\gamma S)_p)
 =r_p((gS)_p,gS_p),\qquad D(g,\gamma S)=D(g,S).
\]
Thus $S\mapsto |H|^{-1}\sum_{\gamma\in H}\deg(\gamma S)$
satisfies the original linear inequalities and consequently the
same derived intervals.

Within the product of the derived intervals each condition
$\deg(\gamma S)=\deg S$ is closed. Any finite collection
holds for the average over the group generated by its
permutations. Compactness therefore imposes them all.
In particular the degrees of zero and
a full coordinate vanish by the step bound at ranks zero and one.
\end{proof}

\subsection{Extension of scalars}\label{part:137}
Restriction of scalars lets us apply the rational degree of
Section~\ref{part:136} to $M$-submodules. Applying the injection
and projection inequalities to the graph of a map bounds the
degrees of its image and kernel together.

Fix an integral basis of $\OO_M$ \cite[Proposition~2.29]{milneant} and write $e_J S$ for the restriction
of scalars of a submodule in $J$ coordinates.
More explicitly
take the rational model in $d|J|$ coordinates and retain
submodules stable under all multiplication matrices of $M$.

This is a closed condition in rank distance.
We define the
degree only when $e_J S$ is a word.
The rank is defined
throughout the completion.
Each matrix
over $M$ acts by its block matrix of
multiplication in this basis.

Images and inverse images commute with
$e_J$.
Extension of a rational submodule followed by $e_J$ gives $d$
copies of it.
The normalizations are
\[
 r_\Q(e_J S)=d\,r_M(S),\qquad
\deg_M S=d^{-1}\deg_\Q(e_J S).
\]
At every rational prime $p$, including ramified primes, we
multiply the full rational length by $(\log p)/d$.
As proved in \eqref{scalarlength} below, the $p$-part
of the relative length for multiplication
by $0\ne a\in\OO_M$ on $e_J S$ is
$\ord_p(N_{M/\Q}a)r_M(S)$.
This gives
$d^{-1}\log|N_{M/\Q}a|\,r_M(S)$ after summing with normalized
weights.

Only at unramified $p$ do we use the individual weights
$\omega_v=(\log p)/d$ for $v=(p,\iota)$. With $g$ primes above $p$
and common residue degree $f$, there are $gf=d$ residue embeddings
$\iota:\OO_M\to\overline{\mathbb F}_p$ by \cite[Theorem~3.34]{milneant}.
The action $\iota\mapsto\iota\circ\tau^{-1}$ conjugates Frobenius
by $\tau$ \cite[8.14]{milneant}. Thus each $\sigma$ in the Frobenius
class $C_p$ has total weight $(\log p)/|C_p|$.
This is the source of the conjugacy
average in the prime sums.

For an integral matrix $g$ over $\OO_M$ with $m$ columns
and $n$ linear forms, put $Gz=(gz,z)$ and write $[G],[g]$ for the
rational matrices in the chosen basis. Define
\[
 C_M(g,S)=r_M(S)\log R([G])+d^{-1}L([G])+(m+n)\log2 .
\]
\begin{lemma}[Degree and defect of a graph]
Let\label{res:modgraph} $S$ be an $M$-submodule in $m$ coordinates for which
$e_J S$ is a word.

For the integral map $g$ above,
the image and kernel satisfy
\begin{equation}\label{eq:graphcost}
 \frac{D([g],e_J S)}{d}-\deg_M(gS)-\deg_M(S\cap\ker g)
 \le -\deg_M S+C_M(g,S).
\end{equation}
\end{lemma}
\begin{proof}
Put $W=e_J S$ and $X=[G]W$. The last projection $\pi_2$
is an integral left inverse to $[G]$. By \eqref{eq:defcomp}
and nonnegativity,
\[
 0=D(\pi_2[G],W)=D(\pi_2,X)+D([G],W).
\]
Each summand of $D([G],W)$ is nonnegative with positive
weight $\log p$. Thus $r_p(X_p,[G]W_p)=0$ for every $p$.
Since $[G]W_p\subseteq X_p$, strictness gives $X_p=[G]W_p$.
For the first projection $\pi$ this proves
\[
 \pi X_p=[g]W_p,\quad (\pi X)_p=([g]W)_p,\quad
 K(X)=W\cap\ker[g].
\]
In particular $D(\pi,X)=D([g],W)$, without any assumption
that $[g]W_p$ is saturated. The injection and projection
inequalities give
\[
 \begin{aligned}
 \deg_\Q X&\ge \deg_\Q W-r_\Q(W)\log R([G])-L([G]),\\
 d\big(\deg_M(gS)+\deg_M(S\cap\ker g)\big)
 &\ge\deg_\Q X+D([g],W)-d(m+n)\log2 .
 \end{aligned}
\]
Add and divide by $d$ to obtain \eqref{eq:graphcost}.
Each term on its left is nonnegative.
\end{proof}

\subsection{Height and the loss under reduction}\label{sec:degreeheight}\label{part:138}
We use the degree inequalities of Proposition~\ref{degword} in Section~\ref{part:136} to bound
the height of a rounded Gaussian filtration and of a sum on a
common grid. For the sum we retain the local defects arising
from the difference between $(S+T)_p$ and $S_p+T_p$.

\paragraph{A single path.}
For a single path the entropy of its Gaussian tails bounds the height uniformly in the clipping radius.
\begin{lemma}[Height of a rounded Gaussian filtration]
Let\label{res:modround} $P=\Phi(E)$ have variance $\sigma^2$. For $\delta>0$,
$\theta\in\R$, $A\ge0$ put
\[
 Q_b=
 \begin{cases}
 \mathcal V&b\le-A,\\
 P_{\theta+\delta\lceil(b-\theta)/\delta\rceil}&-A<b\le A,\\
 0&b>A .
 \end{cases}
\]
Its steps are words and the list is finite. One has
\begin{equation}\label{eq:gaussianround}
 \operatorname{ht}(Q)\le (3+4\sqrt3)\pi(\sigma+\delta).
\end{equation}
Centering preserves this bound.

In the common rank law the
rounded weight differs from $X=\sigma Z$ by at most
$\delta+\|(|X|-A)_+\|_2$ in $L^2$, also after centering.
\end{lemma}
\begin{proof}
On the common chain the weight of $Q$ is
\[
 Y=\max\{-A,\min\{A,\theta+\delta
             \lfloor(X-\theta)/\delta\rfloor\}\},
 \qquad X=\sigma Z,\quad Z\ \text{standard normal}.
\]
For $-A<b\le A$ put $u=\theta+\delta\lceil(b-\theta)/\delta\rceil$.
Then $b\le u<b+\delta$ and $-\deg Q_b\le e(\Pr(X\ge u))$.
Put $a=\sigma+\delta$. For $|b|\le2a$ use $e\le\log2$.
For $|b|>2a$, the smaller tail is at most
$\Pr(|X|\ge |b|-\delta)\le3\sigma^4/(|b|-\delta)^4$.
Writing $t=|b|/a>2$ gives
\[
 \frac{\sigma}{|b|-\delta}\le\frac1t,\qquad
 e(v)\le v(1-\log v)\le 2\sqrt v\quad(0\le v\le1).
\]
By $e(v)=e(1-v)$ and vanishing of the extreme degrees,
\[
 -\deg Q_b\le
 \begin{cases}
 \log2 & t\le2,\\
 2\sqrt3/t^2 & t>2
 \end{cases}
 \ \le\frac{3+4\sqrt3}{1+t^2},\qquad t=|b|/a .
\]
Integration in $b$ gives \eqref{eq:gaussianround}.

Centering preserves height. The rounded weight $Y$ on the same
chain satisfies $|Y-X|\le\delta+(|X|-A)_+$, whence
\[
 \|Y-\mathbb E Y-X\|_2\le\|Y-X\|_2
 \le\delta+\|(|X|-A)_+\|_2 .
\]
\end{proof}

\paragraph{A grid sum.}
We retain the discrepancy between the sum of the integral lattices and the integral lattice of the sum.
\begingroup
\edef\insertnumber{\thetheorem a}
\renewcommand{\thetheorem}{\insertnumber}
\renewcommand{\theHtheorem}{jmodchains}
\begin{lemma}[Two decreasing chains in a modular lattice]
Let\label{res:jmodchains} $U_i,V_j$ be finite decreasing chains
with common top in a bounded modular lattice. For an upward closed set $I$ in the product
of their index sets put $W_I=\bigvee_{(i,j)\in I}(U_i\wedge V_j)$.
Then
\[
 W_{I\cup J}=W_I\vee W_J,\qquad W_{I\cap J}=W_I\wedge W_J .
\]
\end{lemma}
\addtocounter{theorem}{-1}
\endgroup
\begin{proof}
Append bottom steps and put $W_{ij}=U_i\wedge V_j$.
If $(i,j)\notin I$, then each $(a,b)\in I$ has
$a\ge i+1$ or $b\ge j+1$, hence $W_I\le U_{i+1}\vee V_{j+1}$.
When all strict successors of $(i,j)$ belong to $I$, two
applications of modularity, first with $U_{i+1}\le U_i$ and
then with $V_{j+1}\wedge U_i\le V_j$, give
\[
 W_I\wedge W_{ij}
 \le (U_{i+1}\vee V_{j+1})\wedge U_i\wedge V_j
 =W_{i+1,j}\vee W_{i,j+1}\le W_I\wedge W_{ij}.
\]
If $I\not\subseteq J$, remove a minimal pair $(i,j)$ of $I\setminus J$.
Since $J$ is upward closed this pair is minimal in $I$, so
$I'=I\setminus\{(i,j)\}$ is upward closed. By the preceding identity
$W_{ij}\wedge W_{I'\cup J}\le W_{I'}$, whence
\[
 W_I\wedge W_{I'\cup J}
 =(W_{I'}\vee W_{ij})\wedge W_{I'\cup J}=W_{I'} .
\]
Intersect with $W_J$ and induct on $|I\setminus J|$.
The union identity follows from the definition.
\end{proof}

\begin{lemma}[Height of a sum on a common grid]
Suppose\label{res:modgrid} $P,Q$ are filtrations of one copy of
$\mathcal V$ over $\Q$ with word steps, weights in $\delta\Z$ and
radius at most $R$, where $R\ge\delta>0$. Their means need not
vanish. Put $C=P\boxplus Q$. Define
\[
 E_p=\int_\R r_p\left((C_c)_p,\
     \sum_a(P_a\cap Q_{c-a})_p\right)\dd c .
\]
Only finitely many distinct summands occur. In particular the
enlargement to the integral lattice of the sum is measured before
reducing modulo $p$. We claim
\begin{equation}\label{eq:arithbox}
 \operatorname{ht}(C)+\sum_p E_p\log p
 \le\operatorname{ht}(P)+\operatorname{ht}(Q)
        +96R\log(2R/\delta).
\end{equation}
\end{lemma}
\begin{proof}

Set $m=\lfloor R/\delta\rfloor$ and let $N=2^q$ be the least
power of two with $N\ge 2m$. Put
\[
 S_i=P_{(i-m)\delta},\qquad T_i=Q_{(i-m)\delta}
 \qquad(0\le i\le2m).
\]
In particular $S_0=T_0=\mathcal V$. Apply the same sequence of
at most $N(q+1)$ comparisons of Lemma~\ref{res:smmerge} to the
lists with $1\le i\le2m$ and to their integral lattices at each $p$, padding both lists by zeros.
The proof of that lemma uses only Lemma~\ref{res:jmodchains}
and the merge of two binary strings.
For $1\le j\le4m$ and $c_j=(j-2m)\delta$ the two outputs are
\[
 C_{c_j}=\sum_{a+b=j} (S_a\cap T_b),\qquad
 L_{j,p}=\sum_{a+b=j} (S_a\cap T_b)_p ,
\]
where $0\le a,b\le2m$. Indeed the two initial chains in either
lattice correspond to the conditions $a\ge i$ and $b\ge i$,
so the $j$th output corresponds to $a+b\ge j$.
Use \eqref{eq:rankadd} for the rational sum and preservation of
intersections for the integral lattices.

For each rational submodule $S$ and its current lattice
$L\subseteq S_p$ put $\eta_p(S,L)=r_p(S_p,L)$. Modularity
applied to $S_p,T_p$ and to $L,L'$ gives
\[
 \begin{aligned}
 &\eta_p(S+T,L+L')+\eta_p(S\cap T,L\cap L')\\
 &\qquad=\eta_p(S,L)+\eta_p(T,L')+r_p((S+T)_p,S_p+T_p).
 \end{aligned}
\]
Here $(S\cap T)_p=S_p\cap T_p$. Indeed at finite depth the
difference of the two modular rank identities gives the formula
with $S_p+T_p$ in place of $(S+T)_p$ and without the final term,
using the intersections of the projected lattices. With the
intersections taken before projection, the same calculation
follows from the relative image formula for addition on
$L\oplus L'\subseteq S_p\oplus T_p$. Its two kernels are the
signed diagonals of $L\cap L'$ and $S_p\cap T_p$.
Enlarging $S_p+T_p$ to $(S+T)_p$ contributes the final term.
For a single comparison put $H(x,y)=(x+y,y)$, $X=H(S\oplus T)$
and $\pi(x,y)=x$. Then
\[
 \pi X=S+T,\qquad K(X)=S\cap T,\qquad
 D(\pi,X)=\sum_p(\log p)\,r_p((S+T)_p,S_p+T_p).
\]
Indeed $H$ and its inverse are integral, so $X_p=H(S_p\oplus T_p)$.
Since $R(H)=1$ and $L(H)=\log 6$, the two inequalities of
Proposition~\ref{degword} give
\[
 \deg S+\deg T+D(\pi,X)
 \le\deg(S+T)+\deg(S\cap T)+\log24.
\]
Put $J(S,L)=-\deg S+\sum_p(\log p)\eta_p(S,L_p)$
for a family $L=(L_p)_p$. The local identity gives
\[
 \begin{aligned}
 &J(S+T,L+L')+J(S\cap T,L\cap L')-J(S,L)-J(T,L')\\
 &\qquad=\deg S+\deg T-\deg(S+T)-\deg(S\cap T)+D(\pi,X)
 \le\log24<4 .
 \end{aligned}
\]
Indeed the two input discrepancies vanish initially. At each
comparison the new discrepancies are nonnegative and their
weighted sum is finite by the previous step and finiteness of
$D(\pi,X)$ from Proposition~\ref{res:smoduniform}.
For $c_{j-1}<c\le c_j$ the condition on grid indices is
$(a+b-2m)\delta\ge c$, equivalently $a+b\ge j$. Each such
pair dominates a pair of sum $j$, and all the latter occur
by choosing the first threshold $(a-m)\delta$. Thus both
lattices are constant on this interval and
$E_p=\delta\sum_{j=1}^{4m}\eta_p(C_{c_j},L_{j,p})$.
Multiplying by $\delta$ and summing gives
\[
 \operatorname{ht}(C)+\sum_p E_p\log p
 \le\operatorname{ht}(P)+\operatorname{ht}(Q)+4\delta N(q+1).
\]
Set $u=2R/\delta\ge2$. Then $N<2u$ and
$q+1\le\log_2 u+2\le3\log_2 u$. Thus
\[
 4\delta N(q+1)\le \frac{48}{\log2}R\log u
 \le96R\log u,
\]
proving \eqref{eq:arithbox}.
\end{proof}

On $k$ copies of $\mathcal V$ the same argument gives
\eqref{eq:arithbox} with $96k$ in place of $96$, since the shear
and projection contribute $k\log 6+2k\log 2$ per comparison.

Returning to one copy for the rational comparison in Section~\ref{sec:scalarchange},
put $A=\bar C_p$ and $B=\bar P_p\boxplus\bar Q_p$. We have
\[
 d(A,B)^2\le 8R E_p,\qquad
 0\le d(P,Q)^2-d(\bar P_p,\bar Q_p)^2\le 8R E_p .
\]
Indeed the image of $L_{j,p}$ modulo $p$ lies in $A_{c_j}\cap B_{c_j}$
by \eqref{eq:pairreduction} and \eqref{eq:rankadd}. Projection
contracts relative length. For the weights $(X,Y)$ in the joint
rank law of $A,B$ this gives
\[
 \mathbb E(X-Y)_+=\int_\R r(A_c,B_c)\dd c\le E_p,\qquad
 \mathbb E|X-Y|\le2E_p ,
\]
since $\mathbb E X=\mathbb E Y=m(P)+m(Q)$. As $|X\pm Y|\le4R$,
\[
 \begin{aligned}
 d(A,B)^2&=\mathbb E(X-Y)^2\le4R\,\mathbb E|X-Y|,\\
 \big|\|B\|^2-\|A\|^2\big|&\le\mathbb E|Y^2-X^2|
 \le4R\,\mathbb E|X-Y| .
 \end{aligned}
\]
Expanding the squared distances and using preservation of the
two individual norms gives
\[
 d(P,Q)^2-d(\bar P_p,\bar Q_p)^2
 =2\big([\bar P_p,\bar Q_p]-[P,Q]\big)=\|B\|^2-\|A\|^2 .
\]
The left side is nonnegative by contraction under reduction.

\part{The field model and changes of modulus}\label{pt:field}
\section{Restriction of scalars and local defects}\label{sec:base}\label{part:139}
We first compute the local defect of scalar multiplication and
justify the normalization of the degree in Section~\ref{sec:degree}.
At an unramified prime, the decomposition of
$\OO_M/p\OO_M$ separates the contributions of the residue embeddings.

The second question is how the resulting filtrations behave under
translation of a finite set of indices. We use orthogonality on
independent factors to compare translations at different moduli.
The prime-power estimate of Section~\ref{sec:highproof} and the
Taylor expansions of Section~\ref{sec:taylorlarge} give the two
comparisons required in Section~\ref{sec:initial}.

\subsection{The lattice under restriction of scalars}\label{part:140}
We realize the $M$-submodules of Section~\ref{part:137} as
rational submodules stable under the regular representation of $M$.
This description lets us approximate them in rank by words over $M$.

Choose an integral basis $\omega_1,\ldots,\omega_d$ of $\OO_M$.
The rational matrix $[t]$ of an $M$-linear map $t$ is determined by
\[
 t_{ij}\omega_s=\sum_{r=1}^d[t]_{(i,r),(j,s)}\omega_r .
\]
In the rational model on $d|J|$ coordinates,
\[
 \operatorname{im}e_J
 =\{U:[aI]U\subseteq U\ \text{for all }a\in M\}.
\]
Indeed a stable rational submodule carries the $M$-action
$a\cdot z=[aI]z$, since these matrices preserve addition,
multiplication and the identity. Restricting this action
recovers the given submodule. For $t:M^J\to M^{J'}$ we have
\[
 [t][aI_J]=[aI_{J'}][t].
\]
Thus images and inverse images are stable. Stability is also
closed in rank distance, since $r_\Q([aI]U,U)=0$ is a closed
condition for each $a$.
\begin{lemma}[Extension and restriction of scalars]
Let\label{res:fldensity} $E$ denote extension from $\Q$ to $M$. Both $E$ and $e_J$
preserve words, and field words are dense in the stable sublattice.
For rational submodules $U,U'$ and field submodules $S,S'$, put
$\Delta(A,B)=r(A,B)+r(B,A)$. Then
\[
 r_\Q(e_JS,e_JS')=d\,r_M(S,S'),\qquad
 \Delta(EU,EU')=\Delta(U,U').
\]
Moreover,
\[
 e_J(EU)=\bigoplus_{s=1}^d U,\qquad
 S=\pi E(e_JS),\qquad
 \pi(z)_j=\sum_s\omega_s z_{js}.
\]
\end{lemma}
\begin{proof}
By definition $r_M(S)=d^{-1}r_\Q(e_JS)$. Since restriction
preserves intersections, subtracting the rank of $S\cap S'$
gives the relative rank identity. The chosen basis gives
$e_J(EU)=U^{\oplus d}$. In rational coordinates the image
of $E(e_JS)$ under $\pi$ is
\[
 e_J\pi E(e_JS)=\sum_{r=1}^d[\omega_r I]e_JS=e_JS.
\]
Indeed each $\omega_r$ and its inverse preserve the stable
submodule. This proves the identity even for completed steps.

Each $[aI]$ acts on the $d$ copies. The defining rational
equations of an observation hold on each copy, so its steps
over $M$ are $EU$. Restriction replaces a matrix $t$ by $[t]$,
and extension replaces a rational matrix by $d$ copies.
Both operations therefore preserve words, including inverse images.

In particular
\[
 r_M(EU,EU')=d^{-1}r_\Q(U^{\oplus d},(U')^{\oplus d})=r_\Q(U,U').
\]
For a linear map $g$ and two submodules $X,Y$ one has
\[
 \begin{aligned}
 r(gX,gY)&\le r(gX,g(X\cap Y))\\
 &=r(X,Y)-r(X\cap\ker g,X\cap Y\cap\ker g)
 \le r(X,Y).
 \end{aligned}
\]
Thus images contract $\Delta$. For a rational word $U$ with
$\Delta(U,e_JS)<\epsilon$ we obtain
\[
 \Delta(S,\pi EU)\le\Delta(E(e_JS),EU)=\Delta(e_JS,U)<\epsilon .
\]
Thus field words are dense in the stable sublattice.
\end{proof}

For later use, \eqref{eq:copyrank} passes to matrices $A$
over $M$. Indeed for $U_i=\Phi(E_i)_{b_i}$,
\[
 r_M\left(A\bigoplus_i EU_i\right)
   =\frac1d r_\Q\left([A]\bigoplus_i U_i^{\oplus d}\right).
\]
In \eqref{eq:copyrank} repeat index $i$ once for each
basis element, using the same replicated path in all $d$
coordinates. Apply the identity to the rational matrix
$[A]$ and divide both sides by $d$.

Direct sums of copies commute with intersections and sums of
steps. Division by $d$ thus preserves the joint rank law, both
for addition on disjoint supports and for translation by a full
partition.

\subsection{Determination of scalar lengths}\label{part:141}
The degree inequality of Section~\ref{sec:degree} bounds the
length of multiplication by $a$ on the restricted module.
Applying it to small elements of powers of an ideal above $p$
isolates the $p$-part of the norm of $a$.

For $0\ne a\in\OO_M$ let $l_p(a,S)$ be the rational $p$-length
of the defect on $e_JS$ of $[aI]$, before multiplying by $\log p$.
\begin{lemma}[Length of scalar multiplication]
For\label{res:flscalar} every rational prime $p$, every $0\ne a\in\OO_M$ and every
$M$-submodule $S$ in the rank completion, one has
\begin{equation}\label{scalarlength}
 l_p(a,S)=r_M(S)\ord_p(N_{M/\Q}a).
\end{equation}
\end{lemma}
\begin{proof}
First let $S$ be a word, $u=d r_M(S)$,
$\chi(a)=(\log p)l_p(a,S)$. For $0\ne b\in\OO_M$ the
rational image $[bI]e_JS$ equals $e_JS$. Both $[aI]$ and
$[abI]$ are injective over $\Q$, so the kernel term in
Lemma~\ref{res:modcompose} vanishes. Hence
\[
 d_p([abI],e_JS)=d_p([aI],e_JS)+d_p([bI],e_JS).
\]
For a nonzero integer $n$, multiplication by its prime-to-$p$
part preserves the integral lattice, and purity gives length
$u\ord_p(n)$ for the remaining factor. Thus
\[
 \chi(ab)=\chi(a)+\chi(b),\quad
 \chi(a)\ge0,\quad \chi(n)=u\,\ord_p(n)\log p
 \quad(0\ne n\in\Z).
\]
For the basis $\omega_1,\ldots,\omega_d$ write
$C_\omega=(\tau(\omega_j))_{\tau,j}$ and $H(a)=\max_\tau|\tau(a)|$.
By separability $C_\omega$ is invertible and
\[
 [a]=C_\omega^{-1}\operatorname{diag}(\tau(a))C_\omega,\qquad
 R([aI])\ll_M H(a),\qquad L([aI])\le d|J|\log(1+d).
\]
Here $H(a)\ge1$ since $\prod_\tau|\tau(a)|$ is a positive
integer. Each output involves at most $d$ inputs in its block.
Apply Proposition~\ref{degword} to the rational word $e_JS$
and the integral injection $[aI]$. Its image is the same word
class, so the two rational degrees cancel. Since $u\le d|J|$,
the fixed basis contributes only a bounded term. Nonnegativity
of every local defect gives
\[
 \chi(a)\le D([aI],e_JS)\le u\log H(a)+O_{J,M}(1).
\]

Set
\[
 \mathfrak b=\prod_{\PP\mid p}\PP^{\ord_\PP(a)},\qquad
 N\mathfrak b=p^{\ord_p(N_{M/\Q}a)},\qquad
 L_n=\lfloor(N\mathfrak b)^{n/d}\rfloor .
\]
Indeed $N\PP=p^{f_\PP}$, where $f_\PP$ is the residue degree,
so ideal norm multiplicativity gives
\[
 \ord_p(N_{M/\Q}a)=\sum_{\PP\mid p} f_\PP\ord_\PP(a).
\]
This includes ramification, since $\ord_\PP(p)$ is already
the ramification index.
For $n\ge1$ we have $(L_n+1)^d>|\OO_M/\mathfrak b^n|$.
Two distinct elements of $\sum_r\{0,\ldots,L_n\}\omega_r$
therefore have the same residue modulo $\mathfrak b^n$.
Their difference satisfies
\[
 0\ne x_n\in\mathfrak b^n,\qquad
 H(x_n)\ll_M (N\mathfrak b)^{n/d}.
\]

Write $(a)=\mathfrak b\mathfrak c$ and take
$k_n=(N\mathfrak c)^n$. The additive group of
$\OO_M/\mathfrak c$ is killed by its order, so
$k_n\in\mathfrak c^n$ and $p\nmid k_n$. Write
$k_nx_n=a^ny_n$ with $0\ne y_n\in\OO_M$, since
$k_nx_n\in\mathfrak b^n\mathfrak c^n=(a)^n$.
Using $\chi(k_n)=0$ and $\chi(y_n)\ge0$ gives
\[
 n\chi(a)\le\chi(k_nx_n)=\chi(x_n)
 \le (nu/d)\log N\mathfrak b+O_{J,M}(1).
\]
Dividing by $n$ and passing to the limit gives
$\chi(a)\le (u/d)\log N\mathfrak b$ for every nonzero integral
$a$. Put $N_a=N_{M/\Q}a$ and $a^\#=N_a/a\in\OO_M$, integral by
the characteristic polynomial of multiplication by $a$.
Since $N_{M/\Q}(a^\#)=N_a^{d-1}$, the same bound gives
\[
 u\log N\mathfrak b=\chi(N_a)=\chi(a)+\chi(a^\#)
 \le \frac{u}{d}\log N\mathfrak b+
      \frac{u(d-1)}{d}\log N\mathfrak b .
\]
Thus both bounds are equalities. Dividing the first by $\log p$
proves \eqref{scalarlength} for words.

For $S'\subset S$ put
\[
 N=N_{M/\Q}a,\qquad b=\ord_p N,\qquad T=[aI],\qquad
 A'=(e_JS')_p\subset A=(e_JS)_p .
\]
For any $c\in\OO_M$ the image of $A$ under $[cI]$ is
contained in its saturation $([cI]e_JS)_p\subseteq A$, and
likewise for $A'$. Taking $c=a,a^\#$ gives
\[
 [b]A=NA=T[a^\# I]A\subseteq TA\subseteq A.
\]
In particular the defect is finite before any use of density.
Set $C=A\cap T^{-1}A'$. Since $TC\subseteq A'$ and
$[a^\# I]T=NI$, purity gives
\[
 A'\subseteq C,\qquad NC\subseteq A'\cap[b]A=[b]A'=NA'.
\]
Writing $N=p^b u$ with $p\nmid u$, we see that $u$ acts
invertibly at each finite depth, by inversion modulo $p^n$
at depth $n$. Multiplication by $p^b$ is injective on closed
systems by Section~\ref{split:ranks}. Hence $NC=NA'$ implies
$C=A'$, and $TA\cap A'=TC=TA'$. In particular
\[
 \ell(A',TA')=\ell(A',A'\cap TA)=\ell(A'+TA,TA).
\]
Since $TA\supseteq[b]A$, all lengths
in the following calculation are finite. By modularity,
\[
 \begin{aligned}
 l_p(a,S)-l_p(a,S')
 &=\ell(A,TA)-\ell(A'+TA,TA)\\
 &=\ell(A,A'+TA)\le\ell(A,A'+[b]A)\\
 &=\ell(A,[b]A)-\ell(A',[b]A')\\
 &=bd\big(r_M(S)-r_M(S')\big).
 \end{aligned}
\]
Here modularity identifies $\ell(A'+[b]A,[b]A)$ with
$\ell(A',A'\cap[b]A)=\ell(A',[b]A')$, and purity gives
$\ell(A,[b]A)=bd\,r_M(S)$. The difference of the two
defects is nonnegative since it equals $\ell(A,A'+TA)$.
For arbitrary $S,S'$ apply the nested comparison with
$S\cap S'$ in each and use
$r_M(S)+r_M(S')-2r_M(S\cap S')=\Delta(S,S')$. Thus
\[
 |l_p(a,S)-l_p(a,S')|\le bd\,\Delta(S,S').
\]
Choose field words $S_j$ with $\Delta(S_j,S)\to0$ by
Lemma~\ref{res:fldensity}. The word case gives
\[
 \big|l_p(a,S)-b\,r_M(S)\big|
 \le bd\,\Delta(S,S_j)+b\,|r_M(S_j)-r_M(S)|
 \le b(d+1)\Delta(S,S_j)\longrightarrow0 .
\]
This proves \eqref{scalarlength}, including $b=0$.
\end{proof}

\subsection{Projection onto one prime ideal}\label{part:142}
For unramified $p$, the Chinese remainder theorem splits the
restricted lattice into summands indexed by $\PP\mid p$.
We compute the rank on each summand using Lemma~\ref{res:flscalar} of Section~\ref{part:141}.

Fix an unramified $p$ and $\PP\mid p$ of residue degree $f$.
For $n\ge1$, choose by the Chinese remainder theorem
\[
 e_n\equiv1\pmod{\PP^n},\qquad
 e_n\equiv0\pmod{\mathfrak q^n}\quad(\mathfrak q\mid p,\ \mathfrak q\ne\PP).
\]
Write $e_{\PP,n}=e_n$ for this choice. Modulo $p^n\OO_M$,
\[
 e_{\PP,n+1}\equiv e_{\PP,n},\qquad
 e_{\PP,n}e_{\mathfrak q,n}\equiv
 \delta_{\PP,\mathfrak q}e_{\PP,n},\qquad
 \sum_{\PP\mid p}e_{\PP,n}\equiv1.
\]
Thus $[e_n]$ acts on $o^d/[n]o^d$ by compatible complementary
projections. These commute with $[a]$ for $a\in\OO_M$.
On several coordinates the identity
$[t][e_nI]=[e_nI][t]$ gives the same compatibility for every
integral matrix $t$.

Taking their compatible images defines $U_\PP\subset o^d$.
The complements are given by $1-e_n$.
For $s\in\mathbb R$, $h>0$, choose an integer $n\ge h$.
Every integral matrix preserves both bounds of the interval
$[s]o^d/[s+h]o^d$. If two representatives differ by $p^n B$
with $B$ integral, their difference has image in
\[
 [s+n]o^d\subseteq[s+h]o^d
\]
on the upper bound, since multiplication by $p$ induces unit
translation in depth. Thus the action depends only on the
matrix modulo $p^n$. Compatibility of the $e_n$ gives
independence of $n$, and translation identifies these actions
with those on $o^d/[h]o^d$.

In $|J|$ coordinates take the $\OO_M$-stable lattices on the
$\PP$ component, with origin $U_\PP^J$.
On a bounded interval
these are the subspaces stable under the integral scalar
matrices in the corresponding projected quotient.

Stability
is closed under sums, meets and rank limits.
For the metric
component complete the bounded intervals as in
Section~\ref{sec:localcat}.
Write $J_\PP$ for inclusion
in the rational coordinates and set
\begin{align*}
 J_\PP L_\PP(S)&=(e_JS)_p\cap U_\PP^J,\\
 J_\PP(tA)&=[t]J_\PP A,\qquad
 r_\PP(A,B)=f^{-1}r_p(J_\PP A,J_\PP B).
\end{align*}
Here $t$ has entries in $\OO_M$. For $A=(e_JS)_p$ we have
\[
 [aI]A\subseteq(e_J(aS))_p\subseteq A\quad(a\in\OO_M),\qquad
 A_n=\bigoplus_{\PP\mid p}[e_{\PP,n}I]A_n,\quad
 A_n=\frac{A+[n]o^{d|J|}}{[n]o^{d|J|}} .
\]
More generally, for any stable $A\subseteq o^{d|J|}$ put
$A_{\PP,n}=[e_{\PP,n}I]A_n$. For $m\ge n$,
\[
 \pi_{mn}A_{\PP,m}=[e_{\PP,n}I]\pi_{mn}A_m=A_{\PP,n}.
\]
These compatible families give the intersections
$A_\PP=A\cap U_\PP^J$. Indeed they lie in both factors, and
at every level the idempotent fixes the image of any common
subsystem. Thus $A=\bigoplus_{\PP\mid p}A_\PP$ as closed systems.
Inclusion is equivalent to inclusion in each summand, and every
tuple of stable summands occurs by direct sum. Consequently
meets and bounded joins of stable systems are computed separately
in each summand, as are images and bounded inverse images under
integral $M$-matrices. This proves \eqref{joinexact} for generating
steps of $L_\PP$. For pure $A$, projecting
$A\cap[s]o^{d|J|}=[s]A$ gives
$A_\PP\cap[s]U_\PP^J=[s]A_\PP$ for every $s\ge0$.

The same decomposition applies after translating a common
upper bound $[-R]o^{d|J|}$ to the origin. Relative lengths
add at finite depth and therefore in the limit, since there
are finitely many summands and the lengths increase with depth.
In particular for bounded stable lattices in one $M$-coordinate,
\eqref{eq:metricdepth} gives
\[
 D(A,B)^2=\sum_{\PP\mid p} f_\PP
           D_\PP(A_\PP,B_\PP)^2,\qquad
 f_\PP=[\OO_M/\PP:\mathbb F_p],
\]
where the left side uses the rational length on $d$ coordinates
and $D_\PP$ uses $r_\PP$. Indeed for each fixed $s$ one can
enlarge the interval to include both translates before decomposing
the two integrands. This identity extends the decomposition to
the metric completions. To embed one metric factor in the product
one keeps the other factors at their origins.

To see the rank normalization, choose $a\equiv p\bmod\PP^2$ and
$a\equiv1\bmod\mathfrak q^2$ at the other primes above $p$.
Put $A_\mathfrak q=(e_JS)_p\cap U_\mathfrak q^J$ for
$\mathfrak q\mid p$.
On the $\PP$ summand one has
$[a]A_\PP=[1]A_\PP$, where the right hand side denotes
translation by one in depth.

Indeed $a/p\in\OO_{M,\PP}^{\times}$. Lift $a/p$ and
$p/a$ modulo $\PP^n$ to $u_n,v_n\in\OO_M$. Then
\[
 (a-pu_n)e_n,\quad (u_nv_n-1)e_n\in p^n\OO_M .
\]
Both products vanish modulo $\PP^n$ by the choice of lifts
and modulo every other $\mathfrak q^n$ by the choice of $e_n$.
Thus on the projected quotient $[u_n]$ and $[v_n]$ are
mutually inverse and preserve the image of $A_\PP$.
Changing either lift has no effect there. Consequently
$[a]$ and multiplication by $p$ give the same image of
$A_\PP$ at every depth. For $\mathfrak q\ne\PP$ above $p$,
lift $a^{-1}$ modulo $\mathfrak q^n$ instead. This gives
$[a]A_\mathfrak q=A_\mathfrak q$.
Since $p$ is unramified, $p\in\PP\setminus\PP^2$.
Thus $\ord_\PP(a)=1$, and $\ord_\mathfrak q(a)=0$ for
every other $\mathfrak q$ above $p$. The ideal norm formula
gives $\ord_p(N_{M/\Q}a)=f$. By purity and
Lemma~\ref{res:flscalar},
\[
 \ell(A_\PP,[1]A_\PP)=
 \ell\big((e_JS)_p,[aI](e_JS)_p\big)
 =l_p(a,S)=f r_M(S).
\]
More generally put $h(s)=\ell(A_\PP,[s]A_\PP)$ for $s\ge0$.
The translates are nested by purity, and translation preserves
relative lengths. Thus for $s,t\ge0$,
\[
 h(s+t)-h(s)=\ell([s]A_\PP,[s+t]A_\PP)=h(t)\ge0 .
\]
First for rational $s$, then by monotonicity for all real $s$,
$f^{-1}h(s)=s\,r_M(S)$. Taking $S$ full in one coordinate
gives the asserted normalization of the origin.

\subsection{Residue matrices and Frobenius}\label{part:143}
The summand of Section~\ref{part:142} indexed by $\PP$ splits
further over $\overline{\mathbb F}_p$. Frobenius permutes its
$f$ residue embeddings transitively. This accounts for the
factor $f$ in the comparison of local lengths.

Let $p$ be unramified and $v=(p,\iota)$ with
$\iota:\OO_M\to\overline{\mathbb F}_p$ of
kernel $\PP$. Define
\[
 E_\iota(z)_j=\sum_s\iota(\omega_s)z_{js},\qquad
 \overline S_v=E_\iota\big(\overline{e_JS}_p\big).
\]

\begin{lemma}[Rank under residue reduction]
Let\label{res:sflred} $S$ be an $M$-submodule on $J$ and $t$ a matrix from $J$
to $J'$ with entries in $\OO_M$. At every unramified $v=(p,\iota)$
as above,
\[
 r(\overline S_v)=r_M(S),\qquad
 \iota(t)\overline S_v\subseteq\overline{tS}_v,\qquad
 r(\overline{tS}_v,\iota(t)\overline S_v)\le D_v(t,S),
\]
where $D_v(t,S)=r_\PP(L_\PP(tS),tL_\PP(S))$.
\end{lemma}
\begin{proof}
The inclusion $[t](e_JS)_p\subseteq(e_{J'}(tS))_p$ passes to
the first layer. Since $E_\iota[t]=\iota(t)E_\iota$ after reduction,
\[
 \iota(t)\overline S_v\subseteq\overline{tS}_v.
\]
Apply $[e_1 t]$ to the rational reduction, where $e_1$ is
the idempotent at depth one for $\PP$. Work over a finite
extension containing all the residue images. The Gram matrix
of the trace form in the integral basis reduces to $B^{\mathsf t}B$,
where $B=(\iota'(\omega_s))_{\iota',s}$, since multiplication
by an element of the residue algebra has its embeddings as
eigenvalues with multiplicities. Thus $(\det B)^2\equiv\pm D_M\not\equiv0\pmod p$.
The stacked evaluation map is invertible and
\[
 (\OO_M/p\OO_M)\otimes_{\mathbb F_p}\overline{\mathbb F}_p
 \simeq\prod_{\iota'}\overline{\mathbb F}_p,\qquad
 e_1\longmapsto(\one_{\ker\iota'=\PP})_{\iota'} .
\]
Let $X$ denote the scalar extension of $\overline{e_JS}_p$.
Stability under the residue algebra gives stability under
its scalar extension, hence under each coordinate idempotent.
Writing $B_J$ for $B$ on each of the $J$ coordinates, we have
\[
 B_J X=\bigoplus_{\iota'} E_{\iota'}X,\qquad
 B_{J'}[e_1t]B_J^{-1}
 =\bigoplus_{\iota'}\one_{\ker\iota'=\PP}\,\iota'(t).
\]
For Frobenius $F$ we have $FX=X$, as $X$ is defined over
$\mathbb F_p$. Hence
\[
 F\big(\iota'(t)E_{\iota'}X\big)
 =(F\circ\iota')(t)E_{F\circ\iota'}X .
\]
The $f$ embeddings of $\OO_M/\PP$ form one Frobenius orbit.
By \eqref{frobexact} the corresponding image ranks coincide.
Consequently
\[
 f\,r(\iota(t)\overline S_v)
 =r\big(\overline{[e_1t]}\,\overline{e_JS}_p\big).
\]

Put $o'=U_\PP^{J'}$, $A=L_\PP(tS)$ and $B=tL_\PP(S)$.
Write $C_1=[1]o^{d|J'|}$. Since the idempotent projects
onto the $\PP$ summand modulo $C_1$,
\[
 [e_1t](e_JS)_p+C_1=J_\PP B+C_1,\qquad
 C_1\cap U_\PP^{J'}=[1]o'.
\]
Thus by \eqref{eq:firstlayer} the right side of the preceding
rank identity is
\[
 r_p(J_\PP B,C_1)=f\,r_\PP(B,[1]o').
\]
Taking $t=I$ gives $r(\overline S_v)=r_M(S)$ by purity
and the depth-one normalization.
Applying this also to $tS$ gives
\[
 \begin{aligned}
 r(\overline{tS}_v,\iota(t)\overline S_v)
 &=r_\PP(A,[1]o')-r_\PP(B,[1]o')\\
 &=r_\PP(A+[1]o',B+[1]o')\le r_\PP(A,B).
 \end{aligned}
\]
Indeed, for $C=[1]o'$ and $B\subseteq A$, modularity gives
\[
 r_\PP(A+C,B+C)=r_\PP(A,A\cap(B+C))\le r_\PP(A,B).
\]
This comparison uses only the relative length of the images
in the first layer, even when the last bound is infinite.
\end{proof}

For the intersection formula we apply the decomposition in the
proof of Lemma~\ref{res:sflred} to $S$ and $T$ simultaneously.
Put $C=[1]o_v$, $o_v=U_\PP^J$, and let
$X_S=(L_\PP(S)+C)/C$, $X_T=(L_\PP(T)+C)/C$ in the rational
first layer of the projected summand. Over a splitting field
$k=\mathbb F_{p^h}$ for $\OO_M/p\OO_M$, extension is given
by $h$ copies with rank divided by $h$. In particular
\[
 (X_S\cap X_T)^{\oplus h}=X_S^{\oplus h}\cap X_T^{\oplus h}.
\]
After extension
both images split under the same coordinate idempotents,
so their intersection is the direct sum of the intersections.
Again Frobenius permutes the $f$ components transitively and
preserves their ranks.
Thus the rational rank of $X_S\cap X_T$ is
$f\,r(\bar S_v\cap\bar T_v)$. Dividing by $f$ gives
\[
 r(\bar S_v\cap\bar T_v)=
 r_\PP\big((L_\PP(S)+[1]o_v)\cap(L_\PP(T)+[1]o_v),[1]o_v\big).
\]

Finally, for any subset $\mathcal U$ of the embeddings above $p$,
\begin{equation}\label{placebound}
 \sum_{v\in\mathcal U}D_v(t,S)
 \le r_p\big((e_{J'}(tS))_p,[t](e_JS)_p\big).
\end{equation}
Group $\mathcal U$ by kernel. Put $A=(e_{J'}(tS))_p$
and $B=[t](e_JS)_p$. On the $\PP$ summand the two images
are $A_\PP$ and $B_\PP$, since $[t]$ commutes with the
idempotents. For
$m_\PP=\#\{\iota\in\mathcal U:\ker\iota=\PP\}$ we have
\[
 \sum_{v\in\mathcal U}D_v(t,S)
 =\sum_{\PP:\,m_\PP>0}\frac{m_\PP}{f_\PP}
          r_p(A_\PP,B_\PP)
 \le\sum_{\PP\mid p}r_p(A_\PP,B_\PP)=r_p(A,B).
\]
Here $m_\PP\le f_\PP$ and the last equality follows by
addition at finite depth and passage to the increasing limit.

For any finite set $\mathcal P$ of unramified primes and
selections $\mathcal U_p$ we obtain
\[
 \sum_{p\in\mathcal P}\sum_{v\in\mathcal U_p}\omega_v D_v(t,S)
 \le d^{-1}D([t],e_JS),
\]
since all omitted rational defects are nonnegative. Taking the
supremum over finite $\mathcal P$ gives the same inequality for
arbitrary selections of unramified places, even for infinite
right side.

For $t=(I\ I)$, modularity and Lemma~\ref{res:sflred} yield
\[
 \begin{aligned}
  0&\le r(\bar S_v\cap\bar T_v)-r_M(S\cap T)\\
   &=r_M(S+T)-r(\bar S_v+\bar T_v)
    \le D_v(t,S\oplus T).
 \end{aligned}
\]
Thus reduction need not be assumed to preserve arbitrary binary
intersections. It does preserve nested limits in rank distance.
Indeed $\overline{S\cap T}_v\subseteq\bar S_v\cap\bar T_v$ and
rank preservation imply contraction in the sum of relative ranks.
For a monotone family its limit is the corresponding meet or
join, by convergence of the ranks.

\paragraph{Equivariance at a fixed residue embedding.}
Let $\gamma$ permute finitely many patterns. For each fixed
$v=(p,\iota)$ we have
\begin{equation}\label{eq:actionplace}
 \gamma L_\PP(S)=L_\PP(\gamma S),\qquad
 \gamma\overline S_v=\overline{\gamma S}_v .
\end{equation}
Indeed on the rational depth diagrams $\gamma$ commutes
with integral matrices, fixes $o$ and satisfies
$\gamma(S_p)=(\gamma S)_p$.
Apply it simultaneously on the
$d$ copies for restriction of scalars.
At depth $n$ this
action commutes with $[e_n]$ and $[t]$, so it acts on the
$\PP$ summand, preserving its normalized relative lengths.

Passing to compatible families proves the first identity.
On the first layer the action commutes with every
$\mathbb F_p$-matrix by integral lifting.
In the construction
over $\mathbb F_{p^h}$ apply it on each of the $h$ copies.

It then commutes with every multiplication matrix and with
changes of basis.
The actions agree under further extension
by the product basis construction.
Thus in the completed
residue lattice
\[
 \gamma E_\iota(\overline{e_JS}_p)
 =E_\iota(\gamma\overline{e_JS}_p)
 =E_\iota(\overline{e_J(\gamma S)}_p).
\]
Here $E_\iota$ is a matrix over a finite extension of
$\mathbb F_p$. This proves the second identity with the
same $\iota$. Composition holds on each finite diagram and
therefore on the completions. In particular the action
preserves the local origin and commutes with depth translations.

\subsection{Invariant directions and disjoint supports}\label{sec:orthogonal}\label{part:144}
We use the product formula for ranks in Section~\ref{part:126}
to compute the Galois trace of a pairing. After removing the
invariant directions, flags on disjoint sets of coordinates are
orthogonal and their squared distances add.

The fixed points of all finite pattern permutations form a closed
convex cone $\mathcal C$.
Since $0\in\mathcal C$ and $\mathcal C$ is complete,
the nearest point projection $\Pi$ exists, is unique and is
$1$-Lipschitz \cite[II.2, Proposition~2.4(1),(4), pp.~176--177]{bh}.
Write $\mathcal C^\perp$ for the filtrations pairing to zero
with all of $\mathcal C$.

Here support in a finite set $I$ means invariance under all pattern
permutations on finite sets of coordinates outside $I$.
There are
infinitely many coordinates of each size.

\paragraph{The trace over conjugates.}
Use the rational rank model of Section~\ref{part:126}
throughout. For $\sigma\in G$ let $B_\sigma$ be its rational
matrix on the integral basis. Since
\[
 B_\sigma[a]B_\sigma^{-1}=[\sigma(a)]\qquad(a\in M),
\]
$B_\sigma$ preserves the stable sublattice of
Lemma~\ref{res:fldensity}. Its action $S\mapsto\sigma S$
preserves rational ranks and intersections, hence the
normalized ranks over $M$. Applying it to each step gives
an isometry preserving means. It commutes with the pattern
permutations, which act simultaneously on all $d$ coordinates
and commute with rational matrices.
\begin{lemma}[Trace of the pairing]
Let\label{res:fltrace} $U,V$ be flags over $M$. If their supports are disjoint, or if
$V$ is invariant under all finite pattern permutations, then
\begin{equation}\label{eq:invtrace}
 \sum_{\sigma\in G}[U,\sigma V]=d\,m(U)m(V).
\end{equation}

\end{lemma}
\begin{proof}
First take word submodules $S,T$ on disjoint sets of coordinates.
Write $e$ for restriction of scalars on one coordinate.
In a $d\times d$ array $(x_{ij})$ of rational coordinates impose
\[
 (x_{ij})_{i=1}^d\in eS\quad\text{for each }j,\qquad
 (x_{ij})_{j=1}^d\in eT\quad\text{for each }i.
\]
By Lemma~\ref{res:fldensity} restriction replaces the generating
steps by $d$ copies and the scalar maps by rational matrices.
It introduces no new pattern coordinates. Thus $eS,eT$ are
words in the same rational model on the original disjoint
supports. By \eqref{eq:indprod} the rank of the array is
$r_\Q(eS)r_\Q(eT)$.

The change of coordinates
\[
 M\otimes_\Q M\longrightarrow\bigoplus_{\sigma\in G}M,
 \qquad a\otimes b\longmapsto(a\sigma(b))_\sigma
\]
is invertible by separability. The $\sigma$ component is
\[
 \sum_j\sigma(\omega_j)\Big(\sum_i\omega_i x_{ij}\Big)
 =\sum_i\omega_i\sigma\Big(\sum_j\omega_j x_{ij}\Big).
\]
Hence the images of the two conditions lie in
$\bigoplus_\sigma eS$ and $\bigoplus_\sigma e(\sigma T)$,
respectively. Their rational ranks are $d\,r_\Q(eS)$ and
$d\,r_\Q(eT)$, also the ranks of the indicated sums, since
each conjugation is invertible over $\Q$. Strictness of rank
gives equality in both inclusions. Taking the intersection
after this single invertible change of coordinates gives
\[
 d^2 r_M(S)r_M(T)=d\sum_\sigma r_M(S\cap\sigma T).
\]
For the two flags, this identity on the upper rectangles
of the weight plane identifies the average joint law with
the product of the marginal laws. Equivalently one can
difference in each threshold to get the mass of every pair
of weight intervals. Taking the mixed moment gives
\eqref{eq:invtrace}.

For density first clip and round the weights into $[-R,R]$.
Approximate the finitely many steps by field words using
Lemma~\ref{res:fldensity}, keeping the full step exact.
Taking successive sums from the highest threshold down restores
nesting. Since sums contract rank distance in each argument,
every step error is at most the sum $\epsilon$ of the original
rank distances. For the bounded flag $P$ and the resulting
word flag $P'$ the joint law gives
\[
 d(P,P')^2\le 2R\int_{-R}^R
 \big(r(P_a,P'_a)+r(P'_a,P_a)\big)\dd a\le 4R^2\epsilon .
\]
Let $\epsilon$ tend to zero first and then remove rounding
and clipping in $L^2$.
Given disjoint supports $I,J$,
move the extra coordinates of an approximant to $U$ away from $J$
by a permutation off $I$.

Move the extra coordinates of an approximant
to $V$ away from the first approximant by a permutation off $J$.
Neither error changes.
This proves \eqref{eq:invtrace} by continuity.
For invariant $V$ move only its approximating coordinates, after approximating
$U$ arbitrarily.
\end{proof}

\paragraph{Opposite directions.}
\begin{lemma}[Opposites of invariant flags]
Every\label{res:sflopp} $P\in\mathcal C$ has an opposite $P^-\in\mathcal C$ with
\begin{equation}\label{eq:opp}
 P\boxplus P^-=0,\qquad [U,P^-]=-[U,P]\quad\text{for all }U.
\end{equation}
\end{lemma}
\begin{proof}
For $m(P)=0$ put $P^-=\boxplus_{\sigma\ne1}\sigma P$
with any bracketing and $Q=P\boxplus P^-$. Both are invariant
and centered. By \eqref{eq:superpair} and Lemma~\ref{res:fltrace},
\[
 [U,Q]\ge[U,P]+[U,P^-]\ge\sum_{\sigma\in G}[U,\sigma P]=0.
\]
Here the empty sum is zero if $d=1$. Taking $U=\sigma^{-1}Q$
in $[U,Q]\ge0$ gives $[Q,\sigma Q]\ge0$ for every $\sigma$.
Keeping the identity term and using the trace again gives
\[
 0\le\|Q\|^2\le\sum_{\sigma\in G}[Q,\sigma Q]=d\,m(Q)^2=0.
\]
Thus $Q=0$ and both pairing inequalities are equalities.
For arbitrary $P$ take $P^-=(P-m(P))^- -m(P)$.
A shift by $c$ adds $c\,m(U)$ to the pairing with $U$ and shifts
a sum by $c$.
\end{proof}

\begin{proposition}[Orthogonal decomposition along the invariant cone]
Let\label{res:sflsplit} $U,V$ be flags over $M$ and $t\ge0$. Then
\[
 \Pi(U\boxplus V)=\Pi U\boxplus\Pi V,\qquad
 \Pi(tU)=t\Pi U,\qquad \ker\Pi=\mathcal C^\perp .
\]
For $U^\circ=U\boxplus(\Pi U)^-$ the maps
$U\mapsto U^\circ$ and $U\mapsto\Pi U$ preserve support and satisfy
\begin{equation}\label{eq:perpsplit}
 \begin{split}
 U&=U^\circ\boxplus\Pi U,\qquad \Pi U^\circ=0,\\
 \operatorname{dist}(U,V)^2
 &=\operatorname{dist}(U^\circ,V^\circ)^2+
   \operatorname{dist}(\Pi U,\Pi V)^2 .
 \end{split}
\end{equation}
\end{proposition}
\begin{proof}
For $P\in\mathcal C$ take $P^-$ as in Lemma~\ref{res:sflopp}.
Apply \eqref{eq:superpair} with $P$ and $P^-$ as first argument.
The two inequalities give
\[
 [P,U\boxplus V]=[P,U]+[P,V].
\]

In particular $\mathcal C^\perp$ is a closed convex cone.
For $A=\Pi U$, compare the distance to $U$ at $A$ and at
$A\boxplus tP$ for $t>0$. By superadditivity,
\[
 0\le\operatorname{dist}(U,A\boxplus tP)^2-
     \operatorname{dist}(U,A)^2
 \le 2t([A,P]-[U,P])+t^2\|P\|^2.
\]

Divide by $t$ and let $t\downarrow0$. Using $P^-$ as well gives
$[U,P]=[A,P]$. Consequently for every $P\in\mathcal C$,
\[
 \begin{aligned}
 [\Pi(U\boxplus V),P]&=[U,P]+[V,P]=[\Pi U\boxplus\Pi V,P],\\
 [\Pi(tU),P]&=[t\Pi U,P].
 \end{aligned}
\]
Pairings against $\mathcal C$ separate points of $\mathcal C$
by the squared distance formula. This proves both identities,
and $U\in\mathcal C^\perp$ is equivalent to $\Pi U=0$ by
testing against $\Pi U$.
Also the condition $[U,P]\le0$ for all invariant $P$ implies
$U\in\mathcal C^\perp$ by \eqref{eq:opp}.

For any invariant $P$, the element $W=(U\boxplus P)\boxplus P^-$
has squared norm $\|U\|^2$ by the norm identity and additivity
of pairing against $P^-$. Here $\|P^-\|=\|P\|$ by
\eqref{eq:opp}. Also $[W,U]\ge\|U\|^2$, hence $W=U$.
Applying superadditivity twice gives
\[
 [V,U]=[V,W]\ge[V,U\boxplus P]+[V,P^-]
 \ge[V,U]+[V,P]+[V,P^-]=[V,U].
\]
Thus $[V,U\boxplus P]=[V,U]+[V,P]$. Taking $P=(\Pi U)^-$
and using $(\Pi U)^-$ and $\Pi U$ as mutual opposites gives
$U=U^\circ\boxplus\Pi U$ and $\Pi U^\circ=0$.
Expand the pairings in the two decompositions to obtain
\eqref{eq:perpsplit}. Both maps are nonexpanding.
Every permutation fixing $U$ fixes $U^\circ$, since the correction
is invariant, so both maps preserve support.
\end{proof}

\begin{lemma}[Orthogonality and addition on disjoint supports]
For\label{lem:orth} disjoint finite $I,J$ let
\[
 \mathcal A=\{X\in\mathcal C^\perp:X\text{ is supported in }I\},\qquad
 \mathcal B=\{Y\in\mathcal C^\perp:Y\text{ is supported in }J\}.
\]
For $X,X'\in\mathcal A$ and $Y,Y'\in\mathcal B$,
\begin{align}
 [X,Y]&=0,\label{eq:disjointzero}\\
 \operatorname{dist}(X\boxplus Y,X'\boxplus Y')^2
 &=\operatorname{dist}(X,X')^2+\operatorname{dist}(Y,Y')^2,\label{eq:disjointmetric}\\
 (X\boxplus Y)\boxplus(X'\boxplus Y')
 &=(X\boxplus X')\boxplus(Y\boxplus Y').\label{eq:disjointassoc}
\end{align}
\end{lemma}
\begin{proof}
Let $G_I$ be the group of permutations outside $I$ and set
\[
 K=\overline{\operatorname{conv}}(G_IY)\subseteq\mathcal C^\perp,
 \qquad r=\inf_{W\in K}\|W\|.
\]
The midpoint inequality gives, for $W,W'\in K$,
\[
 \tfrac14\operatorname{dist}(W,W')^2
 \le\tfrac12(\|W\|^2+\|W'\|^2)-r^2.
\]
Thus every minimizing sequence is Cauchy, with the same limit
$Z\in K$. Uniqueness gives $gZ=Z$ for all $g\in G_I$.
Approximate $Z$ by finite convex combinations along geodesics of
orbit points, supported on finite sets outside $I$.
For a permutation $h$ on a finite set $D$ and such an approximant
$Z_j$, choose $g_j\in G_I$ moving its support off $D$. Then
\[
 d(hZ,Z)\le 2d(Z,g_j Z_j)=2d(Z,Z_j)\longrightarrow0
\]
since $h g_j Z_j=g_j Z_j$ and $g_j Z=Z$. Thus
$Z\in\mathcal C\cap\mathcal C^\perp=\{0\}$. For $g\in G_I$,
$[X,gY]=[g^{-1}X,Y]=[X,Y]$. By \eqref{eq:superpair} the
closed set $\{W:[X,W]\ge[X,Y]\}$ is geodesically convex.
It contains $K$, so $[X,Y]\le[X,0]=0$. The same argument
applies to $\sigma Y$, since conjugation commutes with pattern
permutations and
$[\sigma Y,P]=[Y,\sigma^{-1}P]=0$ for $P\in\mathcal C$.

Pairing with a constant flag gives $m(X)=m(Y)=0$. Hence
\eqref{eq:invtrace} yields
\[
 0=\sum_{\sigma\in G}[X,\sigma Y]\le[X,Y]\le0,
\]
proving \eqref{eq:disjointzero}.

For the remaining identities write $D$ for
distance, $m_{ab}$ for the midpoint, and $a_t$ for the point
at fraction $t$ from $a$ to $b$ in the following calculation.
If $[c,a\boxplus b]=[c,a]+[c,b]$, equality holds at $t=1/2$ in
\[
 D(c,a_t)^2\le(1-t)D(c,a)^2+tD(c,b)^2-t(1-t)D(a,b)^2 .
\]
It then holds for all $t$, since the right side minus the left
side is nonnegative and concave by the same inequality on subsegments.
The equality also holds after cyclic permutation of the vertices.
For any $z$, the midpoint inequality and
$2s^2+t^2\ge 2(s+t)^2/3$ give
\begin{align*}
 D(z,a)^2+D(z,b)^2+D(z,c)^2
 &\ge\tfrac12D(a,b)^2+\tfrac23 D(c,m_{ab})^2\\
 &=\tfrac13\big(D(a,b)^2+D(a,c)^2+D(b,c)^2\big).
\end{align*}
For the reverse bound take $z$ one third of the way from
$m_{bc}$ to $a$. Convexity applied to the terms with $b,c$
bounds the sum above by
\[
 \tfrac13D(b,c)^2+\tfrac13(D(a,b)^2+D(a,c)^2)
 +\left(\tfrac49-\tfrac49\right)D(a,m_{bc})^2 .
\]

Thus equality holds throughout, and $D(c,z)=2D(c,m_{ab})/3$
by the equality condition in the lower bound. Substituting in
the equality for the term with $c$ gives
\[
 \tfrac49D(c,m_{ab})^2
 =\tfrac16D(b,c)^2+\tfrac13D(a,c)^2-\tfrac29D(a,m_{bc})^2 .
\]
Solving yields $D(a,m_{bc})^2=(D(a,b)^2+D(a,c)^2)/2-D(b,c)^2/4$,
as claimed. The argument also covers a degenerate triangle.

The distances from $b$ to the whole side $[c,a]$ now satisfy
equality. Restrict to $[c,m_{ca}]$ and cycle in the smaller
triangle. This gives
$D(m_{ca},m_{cb})=D(a,b)/2$, or
\[
 D(a\boxplus c,b\boxplus c)=D(a,b).
\]

Apply this with $a,b$ in one cone and $c$ in the other. The
hypothesis holds by \eqref{eq:disjointzero} and closure of each
cone under $\boxplus$. Thus addition on either side preserves
distances and therefore midpoints. Set
\[
 A=X\boxplus Y,\quad B=X'\boxplus Y,\quad
 C=X'\boxplus Y',\quad D'=X\boxplus Y',\qquad
 s=D(X,X'),\quad t=D(Y,Y').
\]
Preservation of midpoints gives
\[
 D(A,B)=D(C,D')=s,\qquad
 D(A,D')=D(B,C)=D(m_{AB},m_{D'C})=t .
\]
By contraction from a common endpoint, the midpoints of $A,C$
and $B,D'$ are both within $t/2$ of $m_{AB}$ and $m_{D'C}$.
Uniqueness of the midpoint gives
\[
 O=m_{AC}=m_{BD'}=m_{XX'}\boxplus m_{YY'} .
\]
Dilating by two proves \eqref{eq:disjointassoc}. Moreover
\[
 \tfrac14t^2=D(O,m_{AB})^2
 \le \tfrac18(D(A,C)^2+D(B,D')^2)-\tfrac14s^2.
\]
On the other hand \eqref{eq:superpair} and
\eqref{eq:disjointzero} give
\[
 [A,C]\ge [X,X']+[Y,Y'],\qquad
 [B,D']\ge [X,X']+[Y,Y'] .
\]
Expanding the norms therefore gives $D(A,C)^2,D(B,D')^2
\le s^2+t^2$. The preceding midpoint estimate gives
$D(A,C)^2+D(B,D')^2\ge2(s^2+t^2)$, proving
\eqref{eq:disjointmetric}.
\end{proof}

For a list of pairwise disjoint supports, sums of flags in
$\mathcal C^\perp$ remain in $\mathcal C^\perp$ and are supported
on the union. In \eqref{eq:disjointassoc} take $X'=0$,
putting $Y,Y'$ on the union of their supports, disjoint from
that of $X$. This gives
\[
 (X\boxplus Y)\boxplus Y'=X\boxplus(Y\boxplus Y').
\]
Applying this identity to three disjoint sublists permits
any bracketing and, by commutativity, any order. For two
lists $X_i,X_i'$ in $\mathcal C^\perp$ with the $i$th pair
supported on $I_i$ and the $I_i$ pairwise disjoint, induction
using \eqref{eq:disjointmetric} gives
\[
 d\left(\mathop{\boxplus}_i X_i,\mathop{\boxplus}_i X_i'\right)^2
 =\sum_i d(X_i,X_i')^2 .
\]

For arbitrary $U,V$ on disjoint supports, the map
$U\mapsto(U^\circ,\Pi U)$ is an isometry onto
$\mathcal C^\perp\times\mathcal C$ by \eqref{eq:perpsplit}.
Indeed $X\boxplus P$ has components $(X,P)$ for
$X\in\mathcal C^\perp$, $P\in\mathcal C$, by cancellation.
The map preserves midpoints and nonnegative dilations, hence
also $\boxplus$. On $\mathcal C$ addition is associative since
its pairing against every invariant flag is additive and these
pairings separate points. Thus \eqref{eq:disjointassoc} holds
also for arbitrary flags on the two indicated supports. For
$U,U'$ supported on $I$ and $V,V'$ supported on $J$, polarization
on the two factors gives
\[
 \begin{aligned}
 [U,V]&=[\Pi U,\Pi V],\\
 [U\boxplus V,U'\boxplus V']&=[U,U']+[V,V']\\
 &\quad+[\Pi U,\Pi V']+[\Pi U',\Pi V].
 \end{aligned}
\]
In particular $[U,gU]=\|\Pi U\|^2$ when $g$ moves the support to
disjoint coordinates. In the squared distance the additional term
is
\[
 2\big([\Pi U,\Pi V]+[\Pi U',\Pi V']
       -[\Pi U,\Pi V']-[\Pi U',\Pi V]\big).
\]
Thus \eqref{eq:disjointmetric} still holds when $\Pi U=\Pi U'$
or $\Pi V=\Pi V'$.
\paragraph{The full line on a finite block.}
Let $I$ be a finite set of coordinates.
Write $H=U(I)$ for the
observation of the full pattern, and $H^-=U_I^-$ for the path
with its single jump from equality to the trivial partition at
$-1$ on these coordinates.

The two paths are extended to other coordinates
by the convention of Section~\ref{sec:geometry}.
Their inverse
entropies on $I$ are $1,-1$, so $H\boxplus H^-=0$.
\begin{lemma}[Parallelism to the full partition]
In\label{res:flline} the rational and field models every flag $z$ supported on $I$ satisfies
\begin{equation}\label{eq:fullparallel}
                  [z,H]+[z,H^-]=0 .
\end{equation}
\end{lemma}
\begin{proof}
The proof must account for the possible failure of sums of
subspaces to commute with passage to a graded space.

First consider a finite word filtration built entirely on $I$.
For every input $P_i=\Phi(E_i)$ on $I$ the common chain with
$H,H^-$ gives $[P_i,H]+[P_i,H^-]=0$. Thus
$(P_i\boxplus sH)\boxplus sH^-=P_i$ for $s\ge0$. Indeed
put $A=P_i\boxplus sH$. Superadditivity gives
\[
 [A,H^-]\le-[A,H]\le-[P_i,H]-s\|H\|^2,
 \qquad [A\boxplus sH^-,P_i]\ge\|P_i\|^2 .
\]
The first inequality uses $H\boxplus H^-=0$. Expanding the
squared norm gives $\|A\boxplus sH^-\|^2\le\|P_i\|^2$,
which together with the second bound proves cancellation.

Include the origin $O$, the two full paths and all paths
occurring in the chosen word among the permitted inputs.
For any finite list $P$ of these inputs, repetitions allowed,
write $P(s)=(P_i\boxplus sH)_i$. For every matrix containing
the standard columns and every choice of offsets,
\[
 J_A(P)=J_A\big((P_i(s)\boxplus sH^-)_i\big)
 \le J_A(P(s))\le J_A(P)
\]
by Lemma~\ref{res:modcommon}, since both added flags are centered.

Let $Y$ be a centered nondecreasing finite step function of
the weight of $H$. Grade by its successive layers. Then
\[
                  J_A(\operatorname{gr}P)=J_A(P).
\]
In fact for fixed $h\ge0$ approximate $hY$ by centered
nondecreasing Lipschitz functions $g(H)$. For $s$ at least the
Lipschitz constant we have
\[
 P_i\boxplus sH=(P_i\boxplus g(H))\boxplus(sH-g(H))
\]
by \eqref{eq:rankadd} on the lower sets of $P_i,H$, as in
Section~\ref{sec:changelimits}. Indeed in weight coordinates
both $g(v)$ and $sv-g(v)$ are nondecreasing, so the successive
sums on the joint array have weights $u+g(v)$ and $u+sv$.
Clipping and rounding the two inputs gives the same identity
in the completion by contraction and the Lipschitz bounds.
Thus
\[
 J_A(P)=J_A(P(s))\le J_A\big((P_i\boxplus g(H))_i\big)\le J_A(P).
\]
First pass to $hY$ in $L^2$ at fixed $h$, using continuity of
$J_A$. Then let $h\to\infty$ in Lemma~\ref{res:modgraded}.

Write $U^\natural$ for the word $U$ evaluated on the graded
inputs. We compare its rank with $r(U)$ without assuming
that grading distributes over sums. Since $\operatorname{gr}O$
is the origin, Lemma~\ref{res:smodrecover} applies with the
same origin columns on both sides. For $N$ a direct sum of
input steps and $k,p_0$ scalar matrices it gives
\[
 \begin{aligned}
 r\big(p_0(N^\natural\cap\ker k)\big)
 &=r\big((p_0,k)N^\natural\big)-r(kN^\natural)\\
 &=r\big((p_0,k)N\big)-r(kN)
 =r\big(p_0(N\cap\ker k)\big).
 \end{aligned}
\]
Here $N^\natural$ uses the same thresholds as $N$.
Over $M$ first replace each scalar matrix by its rational
block matrix and each generating step by $d$ copies.
The filtration of the full partition also consists of $d$
copies under restriction. Hence intersection with each layer
and passage to the quotient commute with this replacement.
The rational rank identities above, divided by $[M:\Q]$,
give precisely the field ranks by Lemma~\ref{res:fldensity}.

Apply this identity to the steps of $z$ and to their pairwise
intersections. If $U\subseteq V$ are two such steps, then
\[
 r(U^\natural\cap V^\natural)=r(U\cap V)=r(U)=r(U^\natural),
\]
so $U^\natural\subseteq V^\natural$ in the rank lattice.
Thus these words with the original weights define a filtration
$z'$ in the product of the layers. Applying the same identity
to $U\cap H_t$ and $U\cap(H^-)_t$ gives equality of the
respective joint upper tails for every threshold $t$. Hence
\[
 [z',\operatorname{gr}H]=[z,H],\qquad
 [z',\operatorname{gr}H^-]=[z,H^-],\qquad \|z'\|=\|z\|.
\]
Write $Y'$ for the scalar weight of $Y$ on each layer.
Its negative is the opposite scalar there. In the graded space
\[
 d(\operatorname{gr}H,Y')=d(H,Y),\qquad
 d(\operatorname{gr}H^-,-Y')=d(H,Y).
\]
Indeed the laws on each layer are the restrictions of the pair
laws to the corresponding weight interval of $H$, by subtraction
of the two endpoint ranks.
In the pair law of $H,H^-$ the
weights are negatives of each other almost surely.

Pairings with $Y'$ and $-Y'$ cancel layer by layer.
Thus the
absolute value of the left side of \eqref{eq:fullparallel} is at
most $2\|z\|d(H,Y)$.
Truncating and rounding $H$ proves the claim
for finite words.

For general $z$ supported on $I$, take finite word approximants
$w$ on $I\sqcup D$ with $D$ allowed to vary. Write
\[
 F=U(D),\qquad L=H\boxplus F,\qquad L^-=H^-\boxplus U_D^- .
\]

The four individual directions $H,H^-,F,U_D^-$ are centered
and fixed by $G$. For each such direction $X$ and $P\in\mathcal C$,
\[
 d[X,P]=\sum_{\sigma\in G}[\sigma^{-1}X,P]
 =\sum_{\sigma\in G}[X,\sigma P]=d\,m(X)m(P)=0
\]
by \eqref{eq:invtrace}. Thus all four lie in $\mathcal C^\perp$.
By \eqref{eq:disjointassoc} we have
$H^-=F\boxplus L^-$ and $F=H^-\boxplus L$. Superadditivity
in these two identities and the finite word case on $I\sqcup D$
give
\[
 [w,H^-]=[w,F]-[w,L].
\]
Since $z^\circ$ is supported on $I$ and $H,F$ have zero
projection, the product formula on $I,D$ gives
\[
 [z,L]-[z,F]=[z^\circ,H\boxplus F]-[z^\circ,F]
 =[z^\circ,H]=[z,H].
\]
We recall the argument of Lemma~\ref{res:netquad} to make
the uniformity in $D$ explicit.

Subdivide the geodesics from $w$ to $z$ and from $F$ to $L$
into $m$ and $n$ equal parts, respectively. For successive
endpoints $a,b$ and $u,v$ we have
\[
 2\big|[a,u]-[a,v]-[b,u]+[b,v]\big|
 \le d(a,b)^2+d(u,v)^2 .
\]
Indeed, applying the global midpoint inequality to $b,v$ at
the midpoint of $a,u$ and using the triangle inequality bounds
the sum of squared diagonals of $a,b,u,v$ by the sum of squared
sides. Interchange $u,v$ for the other sign and polarize.
Sum over the pairs of parts. The mixed differences telescope.
Since
\[
 \inf_{m,n\ge1}
 \left(\frac nm d(w,z)^2+\frac mn d(F,L)^2\right)
 =2d(w,z)d(F,L)
\]
by density of the positive rational numbers, we obtain
\[
 \left|([w,F]-[w,L])-([z,F]-[z,L])\right|
 \le d(w,z)d(F,L)=d(w,z)\|H\|.
\]
The bound is independent of the size of $D$. Letting $w\to z$
proves \eqref{eq:fullparallel}.
\end{proof}

In particular for a uniform observation $E$, index the finite
pattern set on which it is defined as $E$ times a complementary
uniform index set by enumeration of the fibers.
A flag fixed by
all permutations preserving $E$ is supported on the first block
in these coordinates.

Apply Lemma~\ref{res:flline} there,
using fresh coordinates and a permutation if necessary.
This holds
for each such indexing, with the opposite path taken in the
same coordinates.
On the set satisfying \eqref{eq:fullparallel}
addition of either direction is isometric with inverse addition
of the other, by the norm argument above and contraction.

Pairing against another member of this set is additive under
these translations by superadditivity in both directions.

\subsection{Projection and subtraction on rational inputs}\label{sec:ratcut}\label{part:145}
We use the full partition line of Section~\ref{sec:orthogonal}
to define subtraction by a constant weight. Projection onto
the flags fixed by a given observation will let us compare the
same translation on boxes of different sizes.

We work over $\Q$ and take all flags centered unless stated otherwise.
By \eqref{eq:invtrace} with $d=1$
the invariant cone consists of constants, so Lemma~\ref{lem:orth}
applies to all centered flags on disjoint blocks.

Write
$\Pi_E$ for projection over a finite random variable $E$, that
is, onto the flags fixed under all permutations preserving
$E$.
For $p=\Pi_E x$ all scalar translates of $p$ are fixed.
Since
\[
 d(x,p+t\mathbf1)^2=d(x,p)^2+2t(m(p)-m(x))+t^2
\]
has a minimum at $t=0$, $m(p)=m(x)$.

We explain how to use disjoint supports for independent finite
observations $E_i$ on finite sets of coordinates. On fresh
pairwise disjoint blocks take copies $E_i'$ of the separate
observations. On the union $D$ of the old and new coordinates
each tuple $(e_i)_i$ has the same number of preimages under
both maps, namely
\[
 |\Omega_D|\prod_i\Pr(E_i=e_i).
\]
Matching these fibers gives one pattern permutation carrying
all $E_i$ to $E_i'$. A flag fixed over $E_i$ then becomes a
flag fixed over $E_i'$, hence supported on its block. Its image
is independent of the matching since two choices differ on the
source by a permutation preserving $E_i$. This also transports
projections by uniqueness. For several flags over one observation
we use the same matching for all of them.
\begin{lemma}[Projection on independent blocks]
Let\label{res:fljoint} $E,F$ be finite observations on disjoint finite blocks.
Let $x,y$ be centered flags supported on the respective blocks.
Then
\begin{equation}\label{eq:jointfix}
 \Pi_{E,F}(x\boxplus y)=\Pi_E x\boxplus\Pi_F y
\end{equation}
\end{lemma}
\begin{proof}
Exhaust the finite pattern permutations preserving $E$ and avoiding
the second block by increasing finite groups $G_j$. By uniqueness \cite[Proposition~4.3]{sturm}
the orbit mean is fixed by $G_j$. All orbit distances agree on the
fixed cone, so
\[
 x_j=\operatorname*{arg\,min}_z\sum_{g\in G_j}d(z,gx)^2
     =\Pi_{\operatorname{Fix}(G_j)}x.
\]
For $i\le j$ the projection inequality
\cite[Proposition~2.6(ii)]{sturm} gives
\[
 d(x_i,x_j)^2\le d(x,x_j)^2-d(x,x_i)^2,\qquad
 d(x,x_j)^2\le\|x\|^2.
\]
Thus $(x_j)$ is Cauchy and converges to the projection onto the
intersection.

Write $p=\lim_j x_j$. Each $x_j$ is supported on the union
of the first block and the coordinates used by $G_j$, since
permutations outside that union fix every orbit point and
hence its unique mean. Let $g$ preserve $E$. Swap the second
block with a fresh block avoiding the supports of $g,x_j,E$,
using a permutation $s_j$. Then $s_jx_j=x_j$ and
$s_jgs_j^{-1}$ preserves $E$ and avoids the second block,
so it fixes $p$. Consequently
\[
 d(gp,p)\le 2d(p,x_j)+d(s_jgs_j^{-1}x_j,x_j)
 \le4d(p,x_j)\longrightarrow0 .
\]
Thus $p$ lies in the smaller fixed cone over $E$ and minimizes
the distance to $x$ there, proving $p=\Pi_E x$.

Addition of $y$ transports each finite mean to the corresponding
mean of sums. In fact, if $u,u'$ are supported on the finite
union of the first supports, \eqref{eq:perpsplit} and
\eqref{eq:disjointmetric} give
\begin{align*}
 d(u\boxplus y,u'\boxplus y)^2
 &=d(u^\circ,(u')^\circ)^2+
 d(\Pi u\boxplus\Pi y,\Pi u'\boxplus\Pi y)^2\\
 &=d(u,u')^2.
\end{align*}
The invariant translation cancels by Lemma~\ref{res:sflopp}
and the proof of Proposition~\ref{res:sflsplit}. Thus the map
is an isometric embedding of this closed convex cone.

Its image is convex by uniqueness
of geodesics, so projecting a competitor onto the image can
only improve the objective.
For any $z$ fixed over $(E,F)$ all the orbit points $w$
of $x\boxplus y$ have the same distance to $z$. Their mean $b$
is fixed by $G_j$. Thus minimization on the ray of $b$ gives
$[w,b]=\|b\|^2$ for each $w$, also when $b=0$.
The variance inequality \cite[Proposition~4.4, (4.2)]{sturm}
therefore gives
\[
 \|z\|^2+\|w\|^2-2[z,w]
 \ge d(z,b)^2+\|w\|^2-\|b\|^2,
 \qquad [z,w]\le[z,b].
\]
Pass to the limit $b=x_j\boxplus y\to\Pi_E x\boxplus y$.
Since $\Pi_E x$ is supported on the first block, performing
the same operation in the other variable gives
\[
 [z,x\boxplus y]\le[z,\Pi_E x\boxplus y]
             \le[z,\Pi_E x\boxplus\Pi_F y].
\]
Put $z_0=\Pi_E x\boxplus\Pi_F y$, fixed over $(E,F)$.
The full invariant component of $\Pi_E x$ equals $\Pi x$:
the projection onto the fixed cone leaves the invariant
factor unchanged in \eqref{eq:perpsplit}. The same holds
for $y$. Minimizing along each projected ray gives
$[x,\Pi_E x]=\|\Pi_E x\|^2$ and $[y,\Pi_F y]=\|\Pi_F y\|^2$.
Since each individual projection is supported on its retained
block, the disjoint metric on the perpendicular factors gives
\[
 [x\boxplus y,z_0]
 =\|(\Pi_E x)^\circ\|^2+\|(\Pi_F y)^\circ\|^2+
   \|\Pi x\boxplus\Pi y\|^2=\|z_0\|^2 .
\]
Consequently $d(x\boxplus y,z)^2\ge d(x\boxplus y,z_0)^2+
d(z_0,z)^2$ for every $z$ fixed over $(E,F)$, proving
\eqref{eq:jointfix}.
\end{proof}

For $u$ fixed over a uniform block $E$ write
\[
             [u-c]=\Pi_E(u\boxplus cU_E^-),\qquad c\ge0 .
\]
\begin{lemma}[Subtraction on a uniform block]
For\label{res:sflcut} $c\ge0$ subtraction is equivariant, nonexpanding and unchanged
by uniform refinement. For $u,v$ fixed over independent uniform blocks
$E,F$, respectively, one has
\begin{equation}\label{eq:cutsplit}
 [(u\boxplus v)-c]=[u-c]\boxplus[v-c],\qquad
 [(u\boxplus cU(E))-c]=u .
\end{equation}
Moreover $[tu-tc]=t[u-c]$ for $t\ge0$.
\end{lemma}
\begin{proof}
Use an indexing in which $E$ is a full coordinate block.
The opposite need not be fixed over $E$. Nevertheless, for
$z$ fixed over $E$, \eqref{eq:fullparallel} and cancellation
in the parallel set give
\[
 [u\boxplus cU_E^-,z]=[u,z]-c[U(E),z].
\]
Minimizing the squared distance amounts to minimizing
$\|z\|^2-2[u,z]+2c[U(E),z]$ on this fixed cone. Thus the
projection is independent of the indexing used for the opposite.
We next enlarge $E$ by a fresh independent block $F$.

Indeed the full negative
splits, and the extra negative projects to zero by
$[U_F^-,z]=-[U(F),z]\le0$ for $z$ fixed over $F$.
For this sign, index the uniform index set by a cyclic group
and take a fresh copy $D$.

The change of indices $(F,D)\mapsto(F+D,D)$ is bijective.
By \eqref{eq:disjointmetric} and \eqref{eq:superpair},
\[
 \begin{aligned}
 [z,U(F)]&=[z,U(F)\boxplus U(D)]\\
 &=[z,U(F+D)\boxplus U(D)]\\
 &\ge [z,U(F+D)]+[z,U(D)]=0.
 \end{aligned}
\]
Indeed $D$ and $F+D$ are each independent of $F$.
In particular for $H(F)>0$ the opposite $U_F^-$ itself
cannot be fixed over $F$, since $[U(F),U_F^-]=-H(F)<0$.

For $w$ fixed over $F$ we now have $[cU_F^-,w]\le0$, hence
$\Pi_F(cU_F^-)=0$ by comparison of squared distances with zero.
In the product indexing, independent addition and
\eqref{eq:jointfix} give
\[
 \begin{aligned}
 \Pi_{E,F}(u\boxplus cU_{E,F}^-)
 &=\Pi_{E,F}\big((u\boxplus cU_E^-)\boxplus cU_F^-\big)\\
 &=\Pi_E(u\boxplus cU_E^-)\boxplus\Pi_F(cU_F^-)
 =[u-c].
 \end{aligned}
\]
Any larger uniform observation determining $E$ admits such
an indexing by enumerating its equal fibers. Two refinements
have a common uniform refinement, namely the full pattern on
the union of their coordinate sets.
Equivariance follows from the definition, and common translation
followed by projection is nonexpanding. The identity
\eqref{eq:jointfix} extends to flags of arbitrary mean by
translation by constants, since the fixed cones are stable
under all such translations. Applying it on the two blocks
gives the first identity of \eqref{eq:cutsplit}.
The second follows by cancellation along the full line of $E$.
Projection onto a cone commutes with nonnegative dilations.
\end{proof}

\begin{lemma}[Addition and subtraction in translation estimates]
Let\label{res:sflrules} $c,\alpha,\beta\ge0$. Let $u,v$ be fixed over one uniform block
and $y,z$ over a second independent uniform block. Use the same change
of variables in both comparisons. In \eqref{scalartranslate} allow any bijection
of the first index set depending on the second. Then
\[
 u\preceq_\alpha y,\quad v\preceq_\beta z
 \ \Longrightarrow\
 u\boxplus v\preceq_{\alpha+\beta} y\boxplus z,\qquad
 [u-c]\preceq_\alpha[y-c].
\]
\end{lemma}
\begin{proof}
Write $S$ for the permutation acting on the first variable
by the prescribed bijection at each value of the second.
It fixes $y,z$ and preserves the uniform product law. Set
$P=u\boxplus y$ and $Q=v\boxplus z$. By \eqref{eq:disjointassoc},
\[
 \begin{aligned}
 P\boxplus Q&=(u\boxplus v)\boxplus(y\boxplus z),\\
 d(P\boxplus Q,S(P\boxplus Q))
 &\le d(P,SP)+d(Q,SQ)\le\alpha+\beta .
 \end{aligned}
\]
On the full product block Lemma~\ref{res:sflcut} gives
$[P-c]=[u-c]\boxplus[y-c]$ and
\[
 d([P-c],S[P-c])=d([P-c],[SP-c])\le d(P,SP)\le\alpha .
\]
A displacement of at most $h$ in either flag contributes at
most $2h$ in the comparison by the triangle inequality.
\end{proof}

\begin{lemma}[Comparison of two auxiliary boxes]
Let\label{res:flbox} $B,Z,D$ be independent, with $B$ uniform, $Z$ a finite observation
and $D$ uniform on a finite abelian group. For any function $\iota$ into
this group put
\[
 C=D+\iota(B),\qquad F=U(B),\quad G=U(D),\quad G'=U(C).
\]
Let $a,b$ be fixed over $(B,Z),(C,Z)$, respectively.
Suppose $h,o\ge0$ and
\begin{equation}\label{eq:boxerrors}
 d(a\boxplus G,b\boxplus G)\le h,\qquad [a,F]\le o.
\end{equation}
Put $v=\Pi_Z(a\boxplus F)$, $v'=\Pi_Z(b\boxplus G')$ and
$e_0=h+\sqrt{2o+2h\sqrt{H(B)}}$. Then
\begin{align}
 d(a\boxplus F,v'\boxplus F)&\le e_0,&
 d(v,v')&\le e_0,\label{eq:boxchange}\\
 d(a\boxplus F,v\boxplus F)&\le2e_0.\label{eq:boxrecovery}
\end{align}
\end{lemma}
\begin{proof}
Put
\[
 L=F\boxplus G=F\boxplus G',\qquad
 P=(b\boxplus G)\boxplus F,\qquad Q=b\boxplus L .
\]
Superadditivity gives
\begin{align*}
 [P,Q]&\ge[b,Q]+[G,Q]+[F,Q]\\
 &\ge\|b\|^2+[b,L]+[G,b]+[F,b]+\|L\|^2 .
\end{align*}
Here $[G,L]+[F,L]=\|L\|^2$ by independence. Since
$[F,G]=[F,b]=0$, the norm identities are
\[
 \begin{aligned}
 \|P\|^2&=\|b\|^2+\|L\|^2+2[b,G]+2[F,b\boxplus G],\\
 \|Q\|^2&=\|b\|^2+\|L\|^2+2[b,L].
 \end{aligned}
\]
Using $[F,a\boxplus G]=[F,a]$ and Lemma~\ref{res:netquad}
therefore gives
\[
 d(P,Q)^2\le 2[F,b\boxplus G]
 \le 2[F,a\boxplus G]+2h\|F\|\le2o+2h\sqrt{H(B)} .
\]
The two product decompositions give
\[
 \begin{aligned}
 (a\boxplus F)\boxplus G&=(a\boxplus G)\boxplus F,\\
 Q=b\boxplus(F\boxplus G')&=(b\boxplus G')\boxplus F.
 \end{aligned}
\]
The first expression is within $h$ of $P$, hence
\[
 d\big((a\boxplus F)\boxplus G,(b\boxplus G')\boxplus F\big)
 \le e_0,
\]
by \eqref{eq:boxerrors} and reassociation on independent
factors, using $D$ independent of $(B,Z)$ and $B$ independent
of $(C,Z)$.
Write $\Pi_{\varnothing}$ for projection onto the centered
invariants, which are zero. By Lemma~\ref{res:fljoint},
\begin{align*}
 \Pi_{B,Z}((a\boxplus F)\boxplus G)
   &=(a\boxplus F)\boxplus\Pi_{\varnothing}G=a\boxplus F,\\
 \Pi_{B,Z}((b\boxplus G')\boxplus F)
   &=\Pi_Z(b\boxplus G')\boxplus F=v'\boxplus F .
\end{align*}
Here the independent blocks are $(B,Z),D$ in the first line
and $(C,Z),B$ in the second. Contraction gives the first
bound in \eqref{eq:boxchange}. Apply $\Pi_Z$ and use
$\Pi_Z(v'\boxplus F)=v'$ for the second. The triangle
inequality and contraction under addition give \eqref{eq:boxrecovery}.
\end{proof}
In particular if two choices of $B$ admit the same larger
index set with the same rule $b=b(C,Z)$, their $v$'s differ
by at most the sum of the two bounds.

The projection $v'$
depends only on the rule and on $Z$, since the two copies of
$C$ can be matched by a permutation preserving $Z$.

\begin{lemma}[Transfer of a pairing]
Let\label{res:fltransfer} $B$ be uniform on a finite box and let $Z$ be an independent
uniform index. Let $\xi,J$ be centered flags fixed over $B$ and
$u,v$ centered flags fixed over $Z$. For an integer vector $k(Z)$
put $F=U(B)$ and $a=J(B+k(Z))$, with addition modulo
the sides of $B$. Assume $d(a\boxplus F,v\boxplus F)\le h_0$.
If $\xi\preceq_\delta u$ for translation by $k(Z)$, then
\begin{equation}\label{eq:pairtransport}
 [u,v]\ge[\xi,J]-\delta\|J\|-h_0(\|\xi\|+\|u\|).
\end{equation}
\end{lemma}
\begin{proof}
Put $B'=B+k(Z)$ modulo the sides. For each $z$ of positive
probability, translation is bijective, so
$\Pr(B'=b\mid Z=z)=\Pr(B=b)$. In particular $B'$ and $Z$
are independent. Write
\[
 Y=\xi(B)\boxplus u,\qquad Y'=\xi(B')\boxplus u,\qquad d(Y,Y')\le\delta
\]
by the translation hypothesis. Apply \eqref{eq:disjointmetric}
and the norm identity on $(B,Z)$ and then on $(B',Z)$.
With $a=J(B')$ this gives
\[
 [Y,v\boxplus F]=[\xi,F]+[u,v],\qquad
 [Y,F]=[\xi,F],\qquad [Y',a]=[\xi,J].
\]
The last equality transports the pair $(\xi,J)$ together.
No independence of $B$ and $B'$ is needed. By
Lemma~\ref{res:netquad} and \eqref{eq:superpair},
\begin{align*}
 [u,v]&=[Y,v\boxplus F]-[Y,F]\\
 &\ge[Y,a\boxplus F]-[Y,F]-h_0\|Y\|\\
 &\ge[Y',a]-\delta\|a\|-h_0\|Y\|\\
 &=[\xi,J]-\delta\|J\|-h_0\|Y\|.
\end{align*}
Use $\|Y\|\le\|\xi\|+\|u\|$.
\end{proof}
A further change of $v$ by
distance $h_1$ contributes at most $h_1\|u\|$.

\subsection{Transport of rational observations}\label{sec:scalarchange}\label{part:146}
We prove the two bounds in \eqref{eq:boxerrors} of
Section~\ref{sec:ratcut} for rational observations. Reduction at
one auxiliary prime controls translation. The second bound uses
the pairing with the partition given by the high digits.
Use a probability measure $\omega$ on primes $7\le P\le Y$,
$\omega_P\le(\log P)/\Lambda$.

Let
\[
 T\ge100,\quad n\log Y\le T,\quad G\ge100T,\quad
 0<e\le T^{-1},\quad 0<\tau\le(e/T)^4,\quad
 \Lambda\ge(G/e)^{20}.
\]
Write $A$ for a decreasing array of $n$ layers between zero and
one, supported inside $(1,\min P)$, and require
$10Y^n\le\tau q$, $\log q\le T$.
A realization $J$ assigns to a uniform $X\bmod q$ an equivariant
centered observation fixed over $X$ with zero invariant projection.
It admits a centered rational approximation of radius and height
$\le G$ within $e$. The local condition is
\begin{equation}\label{eq:scalarname}
 d(\overline{J(X)}_P,Z_P(A,E))\le e
 \quad\text{whenever}\quad
 E\text{ is uniform modulo }P^n,\quad
 \Pr(E\ne\widetilde X\bmod P^n)\le\tau .
\end{equation}

For each $X$ this holds off one exceptional set of weight $\le e$,
independently of $E$. The construction in Section~\ref{sec:layers}
uses the identity embedding for this case. Full periods of $P^n$
in the $q$ representatives and a fresh uniform variable on the
remainder give at least one such $E$. As reduction preserves
norms, \eqref{eq:digitpair} gives $\|J(X)\|\le\sqrt T+e$.

\paragraph{Comparison at one prime.}
\begin{lemma}[Comparison after adjoining a full partition]
Under\label{res:sfltwice} the parameter bounds above put $H=G/e$. Let $x,x'$ be centered
flags admitting centered rational approximations within $e$ of radius
and height at most $G$. Let $c$ be a uniform index with entropy
$H(c)\le T$. Put $z=x\boxplus U(c)$ and $z'=x'\boxplus U(c)$.
Outside a set of primes of total weight at most $3e$,
\begin{equation}\label{eq:twicereduce}
 d(z,z')\le
 d(\bar x_P\boxplus U_P(c),\bar x'_P\boxplus U_P(c))+14e.
\end{equation}
Here $U_P$ denotes the corresponding full residue observation.
\end{lemma}
\begin{proof}
For $U(c)$ the variance is $H(c)\le T$. Apply
Lemma~\ref{res:modround} with spacing $e/2$ and clipping at
$H/4$. For the Gaussian weight $X$ we have
\[
 \|(|X|-H/4)_+\|_2\le\frac4H(\mathbb E X^4)^{1/2}
 \le4\sqrt3\,T/H\le e/2.
\]
After centering, the approximation has error at most $e$,
radius at most $H/2$ and, by \eqref{eq:gaussianround}, height
at most $(3+4\sqrt3)\pi(\sqrt T+e/2)\le H$.
Reduction carries the full partition to $U_P(c)$ by the
construction on steps and contraction. No independence
of $c$ from $x,x'$ is required.

For two centered rational approximants of radii and heights
$\le K$, with $K=H$ or $H^2$, set $\delta=e/40$ and
$R=K+2\delta$. Use \eqref{rounding} separately on each input.
Indeed replacing a weight $a$ by
$\delta\lfloor(a-u)/\delta\rfloor$ for $0\le u<\delta$
changes it by at most $2\delta$. The mean height over $u$
is the original height by integration over the grid intervals.
Choose a translate for each flag giving no greater height.
Both resulting flags have weights in $\delta\Z$ and radius
at most $R$. Keep these weights until after addition, so that
Lemma~\ref{res:modgrid} applies and gives
\[
 \operatorname{ht}(C)+\sum_P E_P\log P
 \le 2K+96R\log(80R/e)\le K^2 ,
\]
where $C$ is their sum. Indeed $H\ge10^6$, $e^{-1}\le K$
and $\log(80R/e)\le3\log K$. Hence
\[
 \omega\{P:8R E_P>e^2/4\}
 \le \frac{32R K^2}{e^2\Lambda}\le e
\]
since $\Lambda\ge K^{10}$, $R\le2K$ and
$32RK^2/(e^3\Lambda)\le64/K^4\le1$. Thus outside this
set the two estimates following \eqref{eq:arithbox} bound
the distance between the reduction of the sum and the sum
of the reductions by $e/2$, and the loss of squared distance
between the inputs by $e^2/4$.

For $K=H$ use the approximants to $x,U(c)$ and then to
$x',U(c)$. Each rounded sum has mean of absolute value
at most $4\delta$ by additivity. Centering preserves height
and leaves radius $\le2R+4\delta\le H^2$. Denote the
centered sums by $w,w'$. By contraction,
\[
 d(w,z),\ d(w',z')\le 2e+4\delta+4\delta\le3e.
\]
After reduction, contraction controls the same changes of
inputs and the centering. The additional error $e/2$ still
gives $2e+8\delta+e/2\le3e$. Thus off two exceptional sets
of weight $\le e$ apiece,
\[
 d(\bar w_P,\bar x_P\boxplus U_P(c))\le3e
\]
and likewise for $w'$, by contraction and the reduction error
$\le e/2$ for the rounded sum. For $K=H^2$ round $w,w'$.
The loss of squared distance between the rounded flags is
$\le e^2/4$ outside a third set of weight $\le e$.

Since $\sqrt{a+b}\le\sqrt a+\sqrt b$ and each rounding
contributes $\le e/20$ both globally and locally, we obtain
\[
 d(w,w')\le d(\bar w_P,\bar w'_P)+4(e/20)+e/2
 \le d(\bar w_P,\bar w'_P)+e .
\]
Together with the two global and two local errors this gives
$4(3e)+e=13e\le14e$ in \eqref{eq:twicereduce}.
The same proof with
$c$ constant compares two observations alone.
\end{proof}

\begin{lemma}[Affine changes of a uniform index]
Let\label{res:fltransport} $c$ be uniform with $H(c)\le T$. For realizations $J,J'$
of the same array satisfying \eqref{eq:scalarname} with the same
parameters, possibly on different sides, suppose $X,X'$
are uniform on their respective sides, $X'$ independent
of $c$, and
\[
 \Pr(\widetilde X\ne k(c)+m\widetilde X')\le\tau/4,
 \qquad k(c)\in\Z,\quad (m,P)=1\quad(P\in\operatorname{supp}\omega).
\]
Then
\begin{equation}\label{eq:modtransport}
 d(J(X)\boxplus U(c),J'(X')\boxplus U(c))\le16e .
\end{equation}

\end{lemma}
\begin{proof}
Exclude the two exceptional sets of \eqref{eq:scalarname}
for $X,X'$ and the set of Lemma~\ref{res:sfltwice} for
$x=J(X),x'=J'(X')$. Their union has weight $\le5e<1$.
At a remaining prime, couple $E'$ to $X'$ on full periods
using fresh randomness on the remainder. Then $(X',E')$ is
independent of $c$, and the remainder has probability at most
$P^n/q'\le\tau/10$, where $q'$ is the side of $X'$.
Since $(m,P)=1$, $E=mE'+k(c)$ is uniform conditionally on $c$ and
\[
 \Pr(E\ne\widetilde X\bmod P^n)\le\tau/10+\tau/4<\tau .
\]
We have
\[
 Z_P(A,E)\boxplus U_P(c)=Z_P(A,E')\boxplus U_P(c).
\]
Indeed multiplication by $m$ preserves every term of
\eqref{eq:resflag}.
For the shift introduce a fresh uniform $D$
modulo $P^n$ and add $U_P(D)$ to both sides.
Apply Lemma~\ref{res:intshear} with shift exponent zero
and second array identically one, using $A_i\le1$.
Thus we may add $D$ to $mE'$ while retaining $U_P(D,c)$.

For the other shear use
\[
 E+(D-k(c))=mE'+D,\qquad U_P(D-k(c),c)=U_P(D,c).
\]
Conditionally on $c$, both $(E,D-k(c))$ and $(mE',D)$ have the
uniform product law, independent of $c$. In each case the
two residue variables form one block independent of $c$.
Within this block apply the shear, and then add $U_P(c)$ by
the product formula. This gives the same sum on both sides.
As $D$ is independent of $(E,E',c)$, the product metric
cancels $U_P(D)$. By \eqref{eq:scalarname} and contraction the
two reduced sums are thus at distance at most $2e$. With
\eqref{eq:twicereduce} this gives $2e+14e=16e$, independently
of the joint law of $X,X'$.
\end{proof}

\begin{lemma}[Affine changes with an exceptional set]
Keep\label{res:sflwrap} the hypotheses of Lemma~\ref{res:fltransport} except for the
bound on the disagreement probability. If
\[
 \Pr(\widetilde X\ne k(c)+m\widetilde X')\le r,\qquad
 r+2\tau\le1/2 ,
\]
then
\begin{equation}\label{eq:wraptransport}
 d(J(X)\boxplus U(c),J'(X')\boxplus U(c))
 \le16e+4\Delta(r+2\tau,n\log Y).
\end{equation}
Here $\Delta(t,S)=\sqrt{3t^{3/4}+tS}$.
\end{lemma}
\begin{proof}
At a prime chosen as in Lemma~\ref{res:fltransport}, couple
$E'$ to $X'$ independently of $c$ as there. Take a separate
full periods coupling $E_0$ for $X$. Then
$\Pr(E_0\ne mE'+k(c))\le r+\tau/5$.
Put $E=mE'+k(c)$ and $t=r+2\tau\le1/2$. Lemma~\ref{res:intcontinuity}
and the exact residue identity in Lemma~\ref{res:fltransport} give
\[
 \begin{aligned}
 &d(Z_P(A,E_0)\boxplus U_P(c), Z_P(A,E')\boxplus U_P(c))\\
 &\qquad\le d(Z_P(A,E_0),Z_P(A,E))\le4\Delta(t,n\log Y).
 \end{aligned}
\]
Use \eqref{eq:scalarname} only at $E_0,E'$. The two errors
$e$ and the comparison loss $14e$ give \eqref{eq:wraptransport}.
\end{proof}

\paragraph{Application to the first bound in \eqref{eq:boxerrors}.}
\begin{lemma}[Transfer between two lists of sides]
For\label{res:sflboxes} a finite set $I$, let $B$ have independent uniform coordinates of sides $Q_i$ for $i\in I$,
$D$ independent uniform of common side $Q_*$, and $Z$ independent
of both, with integral entries bounded in absolute value by $M$.
Let $C=D+\widetilde B$ modulo $Q_*$. The arrays may depend on
the index $i$.

Use two lists of realizations $J_i,J_i^*$ on
the indicated sides and put
\[
 V=B+Z,\quad L=D+\widetilde V,\quad
 a=\mathop{\boxplus}_i J_i(V_i),\quad
 b=\mathop{\boxplus}_i J_i^*(C_i+Z_i).
\]
The latter two additions of inputs use the appropriate moduli.
If $4M\le\tau Q_i$ and $4Q_i\le\tau Q_*$ for each $i$, then
\begin{equation}\label{eq:htransport}
 d(a\boxplus U(D),b\boxplus U(D))\le32e|I|.
\end{equation}
\end{lemma}
\begin{proof}
Since $V$ is uniform independently of $(Z,D)$, the pairs
$(D_i,V_i)$ are independent. Apply Lemma~\ref{res:fltransport}
to each pair with shift $\widetilde D_i$ and $m=1$. By
\eqref{eq:disjointassoc} and the product metric,
\begin{align*}
 \Pr(\widetilde L_i\ne\widetilde D_i+\widetilde V_i)
 &\le Q_i/Q_*\le\tau/4,\\
 d\left(a\boxplus U(D),
   \left(\mathop{\boxplus}_i J_i^*(L_i)\right)\boxplus U(D)\right)
 &\le16e\sqrt{|I|}.
\end{align*}

Next,
\[
 \Pr(L_i\ne C_i+Z_i)\le
 \Pr(\widetilde V_i\ne\widetilde B_i+Z_i)\le M/Q_i
\]
by conditioning on $Z$. Both $L$ and $C+Z$ have the uniform
product law, since conditionally on $(B,Z)$ they are translates
of $D$. Apply \eqref{eq:modtransport} at a constant index to
each coordinate. Use identical parentheses in the two sums.
At each addition, contraction in both arguments bounds the
distance by the sum of the two distances. Adding $U(D)$ last
therefore gives a second error $\le16e|I|$ without independence
of the pairs $(L_i,C_i+Z_i)$. If these pairs are independent,
the product metric improves this to $16e\sqrt{|I|}$.
For general $Z$, writing $h=d(a\boxplus U(D),b\boxplus U(D))$, we obtain
\begin{equation}\label{eq:hdependent}
 h\le16e(\sqrt{|I|}+|I|).
\end{equation}
Each individual list has independent coordinates, so we can
take the same parentheses on both sides for this last comparison.
\end{proof}

For specificity take $T=\mathcal T$, $e=T^{-b}$,
$\tau=T^{-4b-4}$ with $b\ge20$ as large as needed. Write
$\beta$ for the first grid endpoint and $Y_0$ for the lower
endpoint of the prime interval. If the grid has at most $T$
cells, $e^{K\eta}\le T$, $e^\eta<1.09$, choose successively
\[
 T^{C_1}\le\beta,\qquad G=(\beta T)^{C_2},\qquad
 (\beta T)^{C_3}\le\min(Y_0,\Lambda),\qquad
 Y_0<P\le Y\le Y_0(1+T^{-C_3}).
\]
Here $C_1,C_2,C_3$ can be enlarged in that order.
For
$\log q\le T$, $q\ge (2Y_0)^n(\beta T)^{C_3}$ the construction
of \eqref{rectsum} applies with $N=n$, $H=\beta$, $c=b$,
increasing $C_3$ to cover its modulus and mass requirements.

Indeed the rectangle scale is $T^{b+3}$, all left endpoints
are in $[\beta,\beta T]$, and the output radius and height
are bounded by $\beta$ times a fixed power of $T$.
This supplies
the realizations above and $\Lambda\ge(G/e)^{20}$.

For the choice of sides assume $|I|\le T$. If $n=0$, use the
zero realizations on both lists, so $h=0$ on any admissible sides.
For $n\ge1$ suppose
$n\log(2Y_0)+\log(M+2)+n^2=o(T^{1/2000})$, as one can arrange
when these quantities are bounded by fixed powers of $\Theta$
and $\log T$. For any fixed $A>0$ choose dyadic $Q_n$ by rounding
$\exp(T^{1/2000})$ upwards to a power of two. For $i=n-1,\ldots,0$
round $2(n+1)6^n(\beta T)^A Q_{i+1}$ upwards in the same way.
Then
\[
 (\beta T)^A\sum_{j>i}\binom ji3^{j-i}Q_j\le Q_i,\qquad
 T^{1/2000}\le\log Q_i\le T^{1/1000}/2
\]
for large $T$. Indeed $Q_j\le Q_{i+1}$ for $j>i$ and
$\binom ji3^{j-i}\le6^n$. Rounding at each stage costs at
most $\log2$ in the logarithm. The total increase is
$O_A(n^2+n\log(\beta T))=o(T^{1/2000})$ by the lower bound
on $Y_0$ and $T^{C_1}\le\beta$. In particular
$4M\le\tau Q_i$ and $Q_i\ge(2Y_0)^n(\beta T)^{C_3}$ eventually.
Repeat these sides in each linear form.
The common side $Q_*=\lceil\exp(3T^{1/1000}/4)\rceil$
works for any such list. Since $|I|\le T$, Lemma~\ref{res:sflboxes}
gives $h\le T^{-10}$ by \eqref{eq:hdependent}.

\paragraph{Monotonicity against a full partition.}
\begin{lemma}[Monotonicity of the full partition pairing]
Let\label{res:sflmono} $A\le A'$ have realizations $J,J'$ on a common side.
Let $X$ be uniform on that side,
and let $V$ be a uniform index of entropy $\le T$. Then
\begin{equation}\label{eq:monofull}
 [J(X),U(V)]\le[J'(X),U(V)]+50e\sqrt T .
\end{equation}
\end{lemma}
\begin{proof}

First work locally, writing $a(E)=Z_P(A,E)$, $b(E)=Z_P(A',E)$,
and suppress the residue subscript on $U$. For $D$ fresh uniform
independent of $(E,V)$ put $F=E-D$. Each of $(D,F)$ and
$(D,E)$ has the uniform product law. Apply Lemma~\ref{res:intshear}
with shift exponent zero, first using $A\le A'$ and then
$A'\le1$. We obtain
\[
 a(E)\boxplus b(F)=a(D)\boxplus b(F),\qquad
 b(F)\boxplus U(D)=b(E)\boxplus U(D).
\]
Both $F$ and $D$ are independent of $V$, so superadditivity gives
\begin{align*}
 [a(E),U(V)]&\le[(a(D)\boxplus b(F))\boxplus U(D),U(V)]\\
 &=[b(E)\boxplus(a(D)\boxplus U(D)),U(V)]
 =[b(E),U(V)] .
\end{align*}
Indeed, keeping $a(D),U(D)$ on the common block $D$, we have
\[
 \begin{aligned}
 (a(D)\boxplus b(F))\boxplus U(D)
 &=a(D)\boxplus(b(F)\boxplus U(D))\\
 &=a(D)\boxplus(b(E)\boxplus U(D))\\
 &=b(E)\boxplus(a(D)\boxplus U(D)).
 \end{aligned}
\]
The first and last equalities use the product identities
following \eqref{eq:resind} for $(D,F)$ and $(D,E)$, respectively.
The rays of $b(F)$ and $b(E)$ have zero invariant projection
by Proposition~\ref{res:sabsMetric}. The middle equality
is the second shear above.
For the last equality let $\mathbf 1$ be the full array on
the $n$ digits. Although $a(D)$ and $U(D)$ use the same
residue, \eqref{eq:digitpair} gives
\[
 w=a(D)\boxplus U(D)=Z_P(A+\mathbf 1,D),\qquad \Pi w=0,
\]
since the enlarged array is still bounded and decreasing.
Thus the ray of $w$ has zero projection and is independent
of the entire block $(E,V)$. The product metric gives
$[b(E)\boxplus w,U(V)]=[b(E),U(V)]$.
This argument also shows why no order assumption on the
differences of successive linear forms of $A'-A$ is needed.

Choose a prime good for both realizations, and for the comparison
of $J'(X)$ with $U(V)$.
For the latter use the rounded full flag and the distance
comparison in the proof of \eqref{eq:twicereduce} with
$K=G/e$ on the two approximants.

Outside weight $e$ the reduction decreases
the distance by at most $5e$, including the two approximation
errors on each side. Writing $d_1,d_2$ for the distances before
and after reduction, respectively, we have
$d_2\le d_1\le2\sqrt T+e$. Thus
\[
 [\overline{J'(X)}_P,U_P(V)]-[J'(X),U(V)]
 =\tfrac12(d_1-d_2)(d_1+d_2)\le15e\sqrt T
\]
by preservation of both norms.

Choose the same full-period coupling $E$ for the two arrays.
Writing $U_0=U_P(V)$ in the local terms, we obtain
\begin{align*}
 [J(X),U(V)]&\le[\overline{J(X)}_P,U_0]\\
 &\le[a(E),U_0]+e\sqrt T\le[b(E),U_0]+e\sqrt T\\
 &\le[\overline{J'(X)}_P,U_0]+2e\sqrt T\\
 &\le[J'(X),U(V)]+17e\sqrt T .
\end{align*}
The first inequality uses contraction and preservation of
norms, and the two approximation errors use \eqref{eq:scalarname}.
This proves \eqref{eq:monofull}.
\end{proof}

\begin{lemma}[Suppressing the low digits]\label{res:fldigits}
Let
$p$ be a prime, $R=p^m$, $S=p^k$, $k\ge m$, and suppose
$A$ lies under the rectangle $A'$ of depth $m$ on a consecutive
set of mesh cells. Suppose on side $S$ we have realizations
$J_S,J'_S$ of $A,A'$ with
\begin{equation}\label{eq:highonly}
 [J'_S(L),U(\lfloor\widetilde L/R\rfloor)]\le\delta
 \qquad(L\text{ uniform modulo }S).
\end{equation}

Let $J$ realize $A$ on side $Q$ and $B,X$ be independent uniforms
of sides $Q,N$. Assume
\[
 4R\le\tau\min(Q,N),\qquad 4Q\le\tau S,\qquad \log N\le T.
\]
Then
\begin{equation}\label{eq:hidebottom}
 [J(B+\widetilde X),U(B)]
 \le\lambda(\delta+4\sqrt{T\,e_{\rm bin}(R/Q)}+150e\sqrt T)+T/\lambda
\end{equation}
for any $\lambda\ge1$, where $e_{\rm bin}$ denotes binary entropy. All realizations
in this assertion use the common precision parameters of
\eqref{eq:scalarname}.

\end{lemma}
\begin{proof}
First let $M$ be uniform modulo $S$, and $X_0$ independent
uniform modulo $R$. Put
\[
 M=r+RV,\quad 0\le r<R,\qquad L_0=X_0+RV,\qquad
 L=M+X_0\bmod S .
\]
Here and below the small digits in sums are their least lifts.
Since $L_0$ is uniform independently of $r$, \eqref{eq:modtransport}
compares $J_S(L)$ with $J_S(L_0)$ after adding $U(r)$ with error $\le16e$, the wrap having probability at most $R/S$.
Consequently
\begin{align*}
 [J_S(L),U(M)]+H(r)
 &\le[J_S(L)\boxplus U(r),U(M)]\\
 &\le[J_S(L_0),U(V)]+H(r)+16e\sqrt T\\
 &\le\delta+H(r)+66e\sqrt T .
\end{align*}
The second line uses the independent factor $r$, the third
Lemma~\ref{res:sflmono} and \eqref{eq:highonly}. Replacing the low
digit before translating avoids any assumption that the high
digit is unaffected by a carry.

Put $N_1=\lfloor N/R\rfloor$. Keep $\widetilde X$ if it is
less than $RN_1$, and otherwise replace it by a fresh uniform
integer in $[0,RN_1)$. For each integer in this interval
the resulting probability is
\[
 \frac1N+\frac{N-RN_1}{N}\frac1{RN_1}=\frac1{RN_1}.
\]
Hence the result has the form $X_0+RX_1$ with independent
uniform digits of sides $R,N_1$, jointly independent of $B$.
The redraw probability is
\[
 1-R\lfloor N/R\rfloor/N\le R/N\le\tau/4.
\]
By \eqref{eq:modtransport} with constant index the pairing error
is at most $16e\sqrt T$.

Put
$W=B+X_0+RX_1\bmod Q$.
It is independent of $(X_0,X_1)$.
Introduce an independent uniform $D$ modulo $S$ and put
$L=D+\widetilde W\bmod S$, $M=L-X_0\bmod S$.
Now $L$ and also $M$ are independent of $(B,X_0,X_1)$.
For $F_0=U(B,X_1)$, $G_1=U(D)$, $F=F_0\boxplus G_1$,
$x=J(W)$ and $z=J_S(L)$, we have
\[
 [J(W),U(B)]\le[x,F_0],\quad
 d(x\boxplus G_1,z\boxplus G_1)\le16e,\quad [z,F_0]=0.
\]
Indeed $W$ is independent of $X_1$, the wrap has probability
$\le Q/S$ in \eqref{eq:modtransport}, and $L$ is independent
of $(B,X_1)$.

Write $B'=(B+RX_1)\bmod Q$. The observation
$(B,X_1,D)$ determines $(B,X_1,M)$ and conversely if we also
know the binary digit $b=\one_{\widetilde B'+X_0\ge Q}$, since
$M=D+\widetilde B'-bQ\bmod S$. Since $B'$ is uniform
independently of $X_0$, we have $\Pr(b=1)=\mathbb E X_0/Q
\le R/Q$. Both conditional entropies of one triple given
the other are bounded by $H(b)\le e_{\rm bin}(R/Q)$.
Lemma~\ref{res:snetobs} therefore gives
\[
 d(F,U(B,X_1,M))\le2\sqrt{e_{\rm bin}(R/Q)}.
\]

The pair $(L,M)$ is independent of $(B,X_1)$ as $(L,X_0)$
is. Hence
\[
 [z,F]\le[z,U(M)]+4\sqrt{T\,e_{\rm bin}(R/Q)}
 \le\delta+66e\sqrt T+4\sqrt{T\,e_{\rm bin}(R/Q)}=:D_0 .
\]
For $\lambda\ge1$ put $P=F_0\boxplus\lambda G_1$.
Then $P\boxplus(\lambda-1)F_0=\lambda F$, so
$[z,P]\le\lambda D_0$ by superadditivity and $[z,F_0]=0$.
Since $D$ is independent of $(W,B,X_1)$, we obtain
\begin{align*}
 [x,F_0]+\lambda H(D)&=[x\boxplus G_1,P]\\
 &\le[z\boxplus G_1,P]+16e\|P\|\\
 &\le\lambda D_0+(\sqrt{H(D)}+16e)\|P\|,\\
 \sqrt{H(D)}\|P\|&\le\lambda H(D)+\|F_0\|^2/(2\lambda).
\end{align*}
The last inequality follows by squaring, since
\[
 \|P\|^2=\|F_0\|^2+\lambda^2 H(D)\le(2+\lambda^2)T .
\]
Cancel $\lambda H(D)$ and include the error of redrawing $X$.
Then
\[
 [J(B+\widetilde X),U(B)]
 \le \lambda D_0+\frac{\|F_0\|^2}{2\lambda}
      +16e\sqrt T(1+\sqrt3\lambda).
\]
Now $\lambda\ge1$ and $66+16(1+\sqrt3)<150$ give
\eqref{eq:hidebottom}.
\end{proof}

\paragraph{Removing the common offset.}
For the original vector $Z=NE+\widetilde X$, put $B'=B+NE$
in its box. Conditionally on $(E,X)$ this is a translate of
the uniform $B$. Since $E,X$ are independent, $B',E,X$
are mutually independent. Also $U(B,E)=U(B',E)$ by the
invertible change of variables, and
$a=\boxplus_i J_i(B'_i+\widetilde X_i)$. The pairs $(B'_i,X_i)$
are independent over $i$. Hence
\[
 [a,U(B)]\le[a,U(B,E)]=[a,U(B')]
 =\sum_i[J_i(B'_i+\widetilde X_i),U(B'_i)] .
\]
Here $[a,U(E)]=0$ accounts for the inequality. Thus we need
\eqref{eq:highonly} only for a single rectangle at a time.

In applying this to $R_n$, take $4/\epsilon\le p\le10/\epsilon$
by Bertrand's postulate \cite[p.~194]{erdos32}, $m=n$.
The ratio of extreme endpoints
in the support is $\le2e^{2\eta}/\epsilon<p(1-1/T)$ for large
$T=\mathcal T$.
We may take the precision parameter in the
preceding proof to be $T'=T^{40}$, using $e=(T')^{-b}$,
$\tau=(T')^{-4b-4}$ throughout both box estimates.

Increase the grid exponents accordingly and take $S=p^k$ with
$3T/2\le\log S\le2T$. Then
\[
 Y^n(\beta T')^{C(n+1)}\le S,\qquad
 4Q_i\le\tau S,\qquad 4p^n\le\tau Q_i
\]
for every fixed exponent $C$ required in advance, by the
logarithmic separation above. Require $N\ge4p^n/\tau$ as in
Section~\ref{sec:initial}. Given \eqref{eq:highonly} with
$\delta\le1/T'$, take $\lambda=T^{15}$. In applying
Lemma~\ref{res:fldigits} at precision $T'$ retain the term
$\|F_0\|^2/(2\lambda)$ from its proof. For the $i$th side,
\[
 \|F_0\|^2=\log Q_i+\log\lfloor N/R\rfloor\le2T,
 \qquad R=p^n,
\]
since $\log Q_i\le T^{1/1000}$ and $\log N=o(T)$.
The much larger index set of $D$ does not occur in $F_0$.
Thus the pairing for this coordinate is bounded by
\[
 T^{15}\big(T^{-40}
   +4T^{20}\sqrt{e_{\rm bin}(R/Q_i)}
   +150 e T^{20}\big)+T^{-14}\le T^{-12}.
\]

Indeed $e\le T^{-100}$, $e_{\rm bin}(v)\le2\sqrt v$ for
$v\le1/2$, and $R/Q_i$ is smaller than every fixed inverse
power of $T$. The sum is at most $T^{-10}$ for $|I|\le T$.
The same bound per coordinate holds with $N$ replaced by
$\lfloor N/T^{10}\rfloor$ if $N\ge 8T^{10}p^n/\tau$,
which we impose in the choice of $c$ in Section~\ref{sec:capbox}.

\section{Rectangular tests and coincident reductions}\label{split:primepower}
We study the high digits of the observations in Section~\ref{sec:base}.
The rectangular comparison \eqref{eq:rectcong} controls the two
triangular changes of variables even when several interpolation
points coincide after reduction.

\subsection{A rectangular test at a prime power}\label{sec:highproof}\label{part:147}
To bound the pairing with the high digits in \eqref{eq:highonly},
we reduce the rectangular case to the congruence estimate
\eqref{eq:rectcong} proved in Section~\ref{sec:resorder}.
We distinguish the prime $p$ in the modulus from the auxiliary
primes $P$ used to identify the rational observation. Put
\[
 \mathcal L(x)=\iota_p(\beta x),\qquad
 d_*(x,y)=\beta^{-1}d(\mathcal L(x),\mathcal L(y)).
\]
The local map and its pairing are defined in Section~\ref{sec:rays}.
The proof below uses the congruence estimate only for the
rectangles $A_j(i,y)=\one_{i<j}\one_{y\in I_0}$,
$0\le j\le m$, with $I_0$ an interval of consecutive cells
in $[\beta,\beta t]$ and $\sup I_0/\inf I_0\le p(1-1/t)$.

\paragraph{The local estimate required.}\label{par:rectcong}
Use precision $t$ and write $e_*=t^{-c}$,
$\tau_*=t^{-4c-4}$, with $c\ge400$ fixed.
Assume the grid and prime size conditions of
Section~\ref{sec:scalarchange} with sufficiently large exponents,
and $m\le n$, $p\le t$. For the two triangular changes retain
the following size hypotheses from Section~\ref{sec:scalarchange}
as $T=\mathcal T\to\infty$,
\[
 T'=T^{40},\qquad t=(T')^6,\qquad S=p^k,\qquad
 3T/2\le\log S\le2T,
\]
\[
 n\log t+n\log Y+\log(\beta t)=o(T).
\]

For a list of at most $t$ integer indices
$V_i$ with assigned rectangles $A_{j_i}$ consider centered flags
$x$ admitting a rational approximation of radius and height
at most $G_*$ within $e_*$.
Require also, off weight $1/10$,
\begin{equation}\label{eq:listname}
 d\left(\bar x_P,\mathop{\boxplus}_i Z_P(A_{j_i},E_i)\right)
 \le e_*
\end{equation}
for every jointly uniform tuple of residues satisfying
$\Pr(E_i\ne V_i\bmod P^n)\le\tau_*$ for each $i$.
All sums involving dependent variables have a fixed order
and parentheses.

The distinguished index is $\widetilde X+u\widetilde U$
with rectangle $A_j$, $j\ge1$, and another index
$\widetilde U$ has rectangle $A_{j-1}$.
The other indices,
including $\widetilde U$, come in two blocks of uniform
variables, all of sides $\ge Y^n(\beta t)^c$ with logarithms
$\le t$.

Each block is a function of a uniform random variable of entropy
$\le t$.
The two inputs and $X$ are independent.
Suppose the
other indices admit jointly uniform residue approximations to
accuracy $\tau_*/4$ at every sampled prime.

Let $X$ be uniform
of side $q\ge t^c\,|\operatorname{range} U|$, $\log q\le t$.
We allow failure probability $\tau_*/4$ in the formula for the
distinguished index.
We use the estimate only for the two
triangular changes below.

We impose the stronger side ratio
$t^{10c}$, the coupling condition \eqref{eq:coupleblocks}
also for $X$ by full periods, and availability of the individual
realizations on each side at the precision specified below.
Under these hypotheses the estimate needed is
\begin{equation}\label{eq:rectcong}
 u\equiv0\bmod p,\quad \log(1+|u|)\le t
 \quad\Longrightarrow\quad d_*(x_u,x_0)\le1/t ,
\end{equation}
for flags with the two indicated lists. This is the step
that needs arithmetic at $p$. Merely reducing at the sampled
primes would allow a carry in a different characteristic.

\paragraph{Precision and compatible lists.}
In Section~\ref{sec:scalarchange} take
\[
 t=(T')^6,\qquad \beta\ge t^{1000},\qquad \min P>4t^{300},
 \qquad e=t^{-c-6},\quad \tau=(e/T')^4 .
\]
Thus $b=6c+36$. Choose the individual radius and height bound $G$
as there, then set $G_*=(Gt/e)^4$ and require
\[
 \Lambda\ge\max\{(G_*/e_*)^{20},(\beta G_*)^{40}\}.
\]
The second bound is used below for \eqref{eq:ordopp} and
\eqref{eq:ordreturn}. Both are fixed powers covered by
Section~\ref{sec:primes}.
Consider a sum of at most $t$ realizations with common parameters
$T',G,e,\tau$, evaluated on uniform variables with the prescribed
sides. These variables may be dependent. We verify \eqref{eq:listname}
with $V_i$ their least nonnegative representatives.

Round the individual rational approximations to spacing $e$
as in \eqref{rounding}. At every vertex of the sum the
unrounded and rounded expressions differ by at most $3te$
by contraction. The rounded radius is at most $2tG$ and the
height at most
\[
 tG+192t^2G\log(4tG/e)\le G_*,
\]
by Lemma~\ref{res:modgrid}, equation~\eqref{eq:arithbox}.
Center at the end if necessary, which
at most doubles the radius and contributes at most $3te$ to
the error.
At each addition of rounded flags use \eqref{eq:retainres}
over $\Q$ with $r_*=2tG$ and the centered sum of the reductions
divided by $4r_*$ as test. If $a_P$ is the distance between the
reduction of this addition and the sum of the reductions, the
two-flag calculation following \eqref{eq:retainres} gives
\[
 \sum_P a_P^2\log P\le8r_*G_* .
\]
Indeed the two means agree, and the sum of the two input heights
plus $96r_*\log(2r_*/e)$ is bounded by the same estimate for
the entire expression. Since $\omega_P\le(\log P)/\Lambda$,
the total weight excluded by any addition or any individual
exception in \eqref{eq:scalarname} is at most
\[
 te+\frac{16t^2G G_*}{e^2\Lambda}\le 1/10.
\]
For each term
take one compatible residue by the full periods construction
at tolerance $\tau$.
A tuple as in \eqref{eq:listname} differs
from these choices in each coordinate with probability at most
$\tau+\tau_*$.
Contraction under reduction contributes at most $3te$ at the
root. Comparing rounded additions with sums of reductions
contributes at most $te$. At the leaves, undoing the approximation
and using \eqref{eq:scalarname} contributes at most $4te$.
Thus, even allowing $3te$ for centering, the continuity estimate
of Section~\ref{sec:layers} with $n\log P\le t$ gives total error
\[
 12te+4t\Delta(2\tau_*,t)\le e_*,
 \qquad
 \Delta(2\tau_*,t)^2\ll t^{-3c-3}+t^{-4c-3}.
\]
This also applies to the zero rectangle with realization zero.
For the test on side $S$ use exactly the realization that
occurs in \eqref{eq:highonly}.

\paragraph{Two triangular changes.}
For $m=0$ take the zero realization in \eqref{eq:highonly}.
Even for another realization of the zero array,
\eqref{eq:scalarname} and preservation of norms give
$\|J_{S,0}\|\le e$, so the pairing is at most
$e\sqrt{\log S}\le 1/T'$. Now assume $m>0$ and write $S=p^k$.
Fix $C_{\rm side}\ge10c+100$
large enough that $Y^n(\beta t)^{C_{\rm side}}$ dominates every
lower bound on the individual sides in the preceding construction.
It may also dominate any fixed exponent required in the ratio
of adjacent sides.

This exponent is chosen after the precision
and height exponents and before the side lengths.
Choose $h$
minimally so that $u_0=p^h\ge t^{C_{\rm side}}$.
Put
\[
 s=u_0^2,\qquad B_0=S/s^m,\qquad
 M_i=s^{m-i}B_0,\qquad N_i=M_i/u_0\quad(i<m).
\]

Take $D_0$ to be the least power of $p$ at least
$s^mY^n(\beta t)^{C_{\rm side}}$. Then
\[
 B_0\ge s^{2m+3}p^m Y^n(\beta t)^{C_{\rm side}},
 \qquad s^m\mid D_0,\qquad p^mD_0\le B_0/s .
\]
Indeed $\log s\le2(C_{\rm side}+1)\log t$ since $p\le t$. Thus
\begin{align*}
 &(3m+3)\log s+m\log p+n\log Y+C_{\rm side}\log(\beta t)\\
 &\qquad\le (6C_{\rm side}+7)(n+1)\log t+n\log Y
             +C_{\rm side}\log(\beta t)=o(T),
\end{align*}
whereas $\log S\ge3T/2$.
The last inequality uses $D_0<p s^mY^n(\beta t)^{C_{\rm side}}$.
In particular $B_0$ is an integer power of $p$ divisible by $s$,
$s\mid N_i$ for all $i<m$, and all the sides, including the
one for the zero function, admit the required full periods.

Take independent uniform $X_i$ of sides $N_i$, $Z$ of side
$B_0$, and $D$ of side $D_0$. Define
\[
 W_m=Z,\qquad W_i=\widetilde X_i+s\widetilde W_{i+1}
 \pmod {M_i}\quad(i=m-1,\ldots,0).
\]
Since $s\mid N_i$, the residue $X_i\bmod s$ is uniform.
Inductively, $s\widetilde W_{i+1}$ is independent of $X_i$
and uniform on the multiples of $s$ modulo $M_i$. Thus
\[
 \Pr(W_i=a\mid X_0,\ldots,X_{i-1})=\frac{1}{M_i}
 \qquad(a\bmod M_i).
\]
Put
\[
 \Phi=\mathop{\boxplus}_{i<m}J_{N_i,m-i}(X_i),\qquad
 \Psi=\mathop{\boxplus}_{i<m}J_{M_i,m-i}(W_i)
\]
with $J_{q,j}$ the chosen realization of $A_j$ at side $q$.
We show
\begin{equation}\label{eq:largechange}
 d_*(\Phi,\Psi)\le m/t .
\end{equation}

Change the entries in descending order of $i$, keeping the
parentheses fixed and appending $Z$ with function zero.
At step $i$ use the two blocks
\[
 (X_l)_{l<i},\qquad (W_l)_{i<l\le m},
 \qquad X=X_i,\quad U=W_{i+1},\quad j=m-i.
\]
The rectangles at $X$ and $U$ are $A_j$ and $A_{j-1}$
respectively.
Their
underlying independent variables have entropy at most
$(m+1)\log S\le t$.

Couple the independent inputs to uniform residues on full periods.
On the tail, triangular addition with multiplier $s$ is a bijection
over $\Z/P^n\Z$, so the residues remain jointly uniform.
For $X_l=x$ the wrap condition on $w=\widetilde W_{l+1}$ is
$s(M_{l+1}-w)\le\widetilde x$. Hence
\[
 \Pr(\text{wrap in }W_l\mid X_l=x)
 =\frac{\lfloor\widetilde x/s\rfloor}{M_{l+1}}
 \le\frac{N_l}{M_l}=\frac1{u_0}.
\]
Thus the probability of any mismatch is at most
\[
 (m+1)Y^n/B_0+2m/u_0\le\tau_*/4.
\]
The new distinguished lift agrees with
$\widetilde X_i+s\widetilde W_{i+1}$ to the same accuracy.
Since $N_i=u_0 M_{i+1}$, \eqref{eq:rectcong} applies with
multiplier $s$, proving \eqref{eq:largechange}.

For the second change put $L_m(a)=a\widetilde D$,
$a=0,1$, and
\[
 L_i(a)=\widetilde X_i+p\widetilde L_{i+1}(a)\pmod {N_i}.
\]
Each list up to $m-1$ is jointly uniform independently of $D$
by triangularity.
For $a=1$ append $D$ with function zero.
For $a=0$ leave the last nonzero term unchanged and omit the
zero entry.
Again change entries in descending order.

The remaining blocks are independent, with
\[
 N_i/N_{i+1}=s\quad(i<m-1),\qquad N_{m-1}/D_0\ge s .
\]
Conditionally on $L_{i+1}(a)$, the probability of a wrap
at $i$ is $p\widetilde L_{i+1}(a)/N_i\le p/s$.
The later entries of the list are jointly uniform and
independent of the preceding $X$'s. Redrawing on the incomplete
periods therefore gives jointly uniform residues, with
probability of any redraw at most
$(m+1)Y^n/\min(D_0,N_{m-1})\le\tau_*/4$.
Here $X=X_i$, $U=L_{i+1}(a)$ and $j=m-i$, with $U=D$ at
$i=m-1$ for $a=1$. The side ratio is at least $s\ge t^{10c}$
and $p/s\le\tau_*/4$. The couplings with the remaining quotient
variables in both changes are given in \eqref{eq:coupleblocks}.
Applying \eqref{eq:rectcong} with multiplier $p$ to the successive
changes gives $d_*(\Phi_a,\Phi)\le m/t$ for each resulting sum $\Phi_a$.

Let $\sigma$ be the permutation replacing $X_i$ by $L_i(0)$
and fixing $D,Z$.
For any permutation $\pi$ with
$\pi X_i=X_i+p^{m-i}\widetilde D\bmod N_i$,
the inputs of $\sigma\pi\Phi$ and $\Phi_1$ agree except
with probability at most $2mp/s$.

Indeed outside the wraps in both recursions,
\[
 \widetilde L_i(1)-\widetilde L_i(0)
 =p\big(\widetilde L_{i+1}(1)-\widetilde L_{i+1}(0)\big)
 =p^{m-i}\widetilde D .
\]
The union of the wrap events has probability $\le2mp/s\le\tau/4$.
Apply \eqref{eq:modtransport} with constant index, translation
zero and multiplier one to each pair
$\sigma\pi X_i,L_i(1)$. Contraction for the fixed sum and
Lemma~\ref{res:srayimage} give
\[
 d_*(\sigma\pi\Phi,\Phi_1)
 \le d(\sigma\pi\Phi,\Phi_1)\le16me .
\]
Since $\sigma\Phi=\Phi_0$
and local distance is equivariant, we have proved
\begin{equation}\label{eq:smallchange}
 d_*(\pi\Phi,\Phi)\le2m/t+16me .
\end{equation}

\begin{lemma}[Independent observations at one prime]
Fix\label{res:flaverage} a prime $p$, an integer $N\ge1$ and let
$V_1,\ldots,V_N$ be independent uniform indices of entropy at most $T'$ each.
For a centered local lattice $n_*$ write $|n_*|=d(n_*,o)$.
If $0<\delta\le1$, put
$R=\delta\lceil10(T'+1)/\delta^2\rceil$. Then
\begin{equation}\label{eq:highaverage}
 \begin{aligned}
 \sum_{\nu=1}^N b_p(U(V_\nu),n_*)
 &\le(\sqrt{NT'}+4N\delta)|n_*|\\
 &\quad+\frac{32N(\sqrt{T'}+1)+96N^2R\log(2NR/\delta)}{\log p}.
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Round $U(V_\nu)$ to $\delta\Z$ and clip at $R$ without recentering.
By \eqref{eq:gaussianround} the resulting flag $P_\nu$ has height
at most $32(\sqrt{T'}+1)$ and
\[
 d(P_\nu,U(V_\nu))\le\delta+\sqrt3\,T'/R\le2\delta.
\]
Here the clipping bound follows from
$\mathbf E|X|^4=3H(V_\nu)^2$ for the normal weight $X$ of
$U(V_\nu)$, since $(|X|-R)_+^2\le |X|^4/R^2$.
By independence the original sum is the full partition of the tuple.
For the sum $P$ of the rounded flags in the same order,
\[
 \|P\|\le\|U(V_1,\ldots,V_N)\|+2N\delta
 \le\sqrt{NT'}+2N\delta.
\]

Apply Proposition~\ref{res:smoriginalgrid} over $\Q$
with the single test $n_*$ to
\[
 H(Q)=\operatorname{ht}(Q)-(\log p)b_p(Q,n_*).
\]
Here $b_p(Q,n_*)=b_p(Q^\circ,n_*)$ for the centered translate
$Q^\circ$ by \eqref{intpair}, since both extreme steps contribute
zero. We retain the original weights on $\delta\Z$ for all $N-1$
additions. Each input radius is at most $NR$.
Thus
\[
 H(P)\le\sum_\nu H(P_\nu)+96N^2R\log(2NR/\delta).
\]
By $\operatorname{ht}(P)\ge0$ and $b_p(P,n_*)\le\|P\||n_*|$,
\[
 \sum_\nu b_p(P_\nu,n_*)\le
 (\sqrt{NT'}+2N\delta)|n_*|
 +\frac{\sum_\nu\operatorname{ht}(P_\nu)+96N^2R\log(2NR/\delta)}{\log p}.
\]
Replacing $P_\nu$ by $U(V_\nu)$ on the left adds at most
$2N\delta|n_*|$ by the Lipschitz bound following \eqref{rayineq}.
This gives \eqref{eq:highaverage}.
\end{proof}

\paragraph{Testing with the high digits.}
Take $N=\lceil(T')^8\rceil$ independent fresh pairs
$(D_\nu,Z'_\nu)$ with the laws of $(D,Z)$. Use
\eqref{eq:smallchange} separately with $D_\nu$ in place of
$D$ and a permutation $\pi_\nu$ also exchanging $Z,Z'_\nu$.
This is a permutation since for fixed $D_\nu$ the changes in
the $X_i$ are translations. Put
\[
 \begin{aligned}
 V&=\lfloor\widetilde W_0/p^m\rfloor,\qquad
 V_\nu=\lfloor\widetilde W^*_\nu/p^m\rfloor,\\
 W^*_\nu&=\sum_{i<m}s^i\widetilde X_i+
 p^m\left(\sum_{i<m}(s/p)^i\right)\widetilde D_\nu+
 s^m\widetilde Z'_\nu\pmod S .
 \end{aligned}
\]
Put $C=\sum_{i<m}(s/p)^i$ and $A=\sum_{i<m}s^i\widetilde X_i$.
Since $C\equiv1\bmod p$ and $s^m\mid D_0$, conditionally on
the $X_i$ we have
\[
 \frac{\widetilde W_\nu^*-(A\bmod p^m)}{p^m}
 \equiv \lfloor A/p^m\rfloor+C\widetilde D_\nu+
       (s^m/p^m)\widetilde Z'_\nu\pmod{S/p^m}.
\]
The left side equals $V_\nu$. The term $C\widetilde D_\nu$ is
uniform modulo $s^m/p^m$, and the independent $Z'_\nu$ of side
$B_0=S/s^m$ fills each such class uniformly. Thus the conditional
law of the $V_\nu$ is the product uniform law on sides $S/p^m$.

In particular the same law holds unconditionally.
Also $\pi_\nu V=V_\nu$ unless one of the translations in
$X_i$ wraps, since $s^i M_i=S$.
Thus
\[
 \Pr(\pi_\nu V\ne V_\nu)\le mp^m D_0/N_{m-1}=:\rho,\qquad
 d(U(\pi_\nu V),U(V_\nu))\le2\sqrt{e_{\rm bin}(\rho)+\rho\log S}.
\]
Indeed, given $D_\nu$, a wrap at $i$ has probability
$p^{m-i}\widetilde D_\nu/N_i$. Since $\rho\le m/u_0\le1/2$,
recording the disagreement indicator and the missing value
bounds each conditional entropy by $e_{\rm bin}(\rho)+\rho\log S$
\cite[\S6, properties~2, 5 and~6]{shannon}. Apply \eqref{eq:obsdist}.

For every summand $y$ of $\Psi$,
$[y,U(V)]\ge-50e\sqrt{T'}$ by \eqref{eq:monofull} with
lower array zero. Thus, using \eqref{rayineq} and equivariance,
\begin{align*}
 [J_{S,m}(W_0),U(V)]
 &\le [\Psi,U(V)]+50me\sqrt{T'}\\
 &\le \beta^{-1} b_p(U(\pi_\nu V),\mathcal L(\pi_\nu\Psi))
           +50me\sqrt{T'} .
\end{align*}

By equivariance, \eqref{eq:largechange} and \eqref{eq:smallchange},
\[
 d_*(\pi_\nu\Psi,\Phi)
 \le d_*(\Psi,\Phi)+d_*(\pi_\nu\Phi,\Phi)
 \le 3m/t+16me .
\]
Replace $\pi_\nu\Psi$ by $\Phi$ first, then $\pi_\nu V$ by
$V_\nu$. As $\|U(\pi_\nu V)\|\le\sqrt{T'}$, the two estimates
of Lemma~\ref{res:raylip} bound the resulting error by
\[
 \sqrt{T'}(3m/t+16me)
 +2\|\Phi\|\sqrt{e_{\rm bin}(\rho)+\rho\log S}.
\]
Average these inequalities over $\nu$. The same test
$n_*=\mathcal L(\Phi)$ occurs in every term, with
$|n_*|\le\beta\|\Phi\|$. Take $\delta=(T')^{-3}$ in
Lemma~\ref{res:flaverage}. Since $R=O((T')^4)$, we obtain
\begin{align*}
 [J_{S,m}(W_0),U(V)]
 &\le \sqrt{T'}(66me+3m/t)
      +4m\sqrt{T'}\sqrt{2\sqrt\rho+\rho T'}\\
 &\quad+2m\sqrt{T'}\left(\sqrt{T'/N}+4\delta\right)
       +O\left(\frac{(T')^{12}\log T'}{\beta}\right)\\
 &\le 1/T'
\end{align*}
for large $T'$.
Indeed $\|\Phi\|\le2m\sqrt{T'}$,
$\rho\le m/u_0$ since $N_{m-1}=u_0 B_0$ and
$p^m D_0\le B_0$.
Use $m\le T'$, $t=(T')^6$,
$u_0\ge t^{10c+100}$, $\beta\ge t^{1000}$ and $\log S\le T'$.
The wrap error enters through its average, so no simultaneous
absence of wraps for the $N$ permutations is required.

Equivariance carries the bound to any uniform random variable on side $S$.
This proves the implication from \eqref{eq:rectcong} to
\eqref{eq:highonly}.

\subsection{Loss of jets at coincident reductions}\label{sec:resorder}\label{part:148}
We prove \eqref{eq:rectcong} for the two triangular changes of
Section~\ref{sec:highproof}. When interpolation points coincide
modulo $p$, we bound the resulting loss of Taylor coefficients
by the change in degree under saturation.

Use the polynomial spaces and the pairing of
\eqref{eq:jetdeficit} over $\Q$.
For a saturated step $\mathfrak b$ of finite deficit $D_b$ write
$B_e$ for the reduction of its degree $e-1$ sections at $p$.
Take the full integral lattice in $b_e$ before reducing.
It is pure, so the reduction preserves rank. Multiplication
by an integral form carries this lattice into the corresponding
lattice in the higher degree. Reducing and extending scalars gives
\[
 r(B_e)=r(b_e),\qquad hB_e\subseteq B_{e+\deg h}
\]
for homogeneous forms $h$ over the residue field.
The graded system need not be saturated.
In the residue model put
\[
 C_e=\bigvee_{h\ne0}\{f:\deg_{\rm hom}f=e-1,\ hf\in B_{e+\deg h}\}
\]
with $h$ homogeneous over the algebraic closure of the residue
field. Write $A_e(h)$ for the term with denominator $h$.
Then $A_e(h_i)\subseteq A_e(h_1h_2)$ for $i=1,2$.
For a nonzero linear form $L$,
\[
 f\in A_e(h)\ \Longrightarrow\ h(Lf)=L(hf)\in B_{e+1+\deg h}
 \ \Longrightarrow\ Lf\in A_{e+1}(h).
\]
Conversely,
\[
 Lf\in\{g:hg\in B_{e+1+\deg h}\}
 \ \Longrightarrow\ (hL)f\in B_{e+\deg(hL)} .
\]
For nested spaces $U\subseteq V$ the map $f\mapsto Lf$ gives
\[
 r(L^{-1}V)-r(L^{-1}U)
 =r(V\cap\operatorname{im}L)-r(U\cap\operatorname{im}L)
 \le r(V)-r(U).
\]
Approximating the directed join in rank by a single term thus
commutes with taking inverse images. Hence $L^{-1}C_{e+1}=C_e$,
so $\mathfrak c$ is saturated.

Here $r_c=r_b$.
Indeed $B_e\subset C_e$ gives one inequality.
For the other, approximate any $C_e$ in rank by one member
$A$ of the join.
If its denominator has degree $l$, the
multiples of $A$ by forms of degree $j$ have rank at least
$(1+j/e)r(A)$ for $e>0$.

To see this, filter $A$ by order of
vanishing at zero and write $a_i$ for the rank of the possible
leading coefficient at position $i$.
At position $i+d$ one
can attain this space for every $0\le d\le j$ by a monomial
multiple.

Choose $i_*$ maximizing $a_i$.
Use the original
positions below $i_*$, shift all positions above it by $j$,
and take all $j+1$ copies at $i_*$.
This gives rank at least
$r(A)+j\max a_i$.
Multiplication by $h$ embeds these multiples in $B_{e+l+j}$.
Consequently
\[
 \frac{r(A)}{e}\le\frac{r(B_{e+l+j})}{e+j}
 \longrightarrow r_b .
\]
Pass first to the join in $A$, then let $e$ tend to infinity.
By the rank increments in the proof of Lemma~\ref{res:sitloss},
\[
 r_b\le r_c=\lim_{e\to\infty}\frac{r(C_e)}e\le r_b,\qquad
 0\le er_c-r(C_e)\le er_b-r(b_e)\le D_b .
\]
In particular $D_c\le D_b$, and
$r(C_e)-r(B_e)\to D_b-D_c$.

Let $B(v,q)$ be the limiting image of the $B_e$ on the first
$q$ Taylor coefficients at $v$, in a fixed local trivialization.
Use the affine coordinate at finite points and its reciprocal
at infinity. Multiplication by the linear form defining the
trivialization preserves the coefficient vector as $e$ increases.
The limiting image is stable under multiplication by every
truncated series in the local parameter, since a polynomial
representative can be homogenized and the degree increased.
Thus a change of trivialization by a unit preserves this image,
and a change of parameter transports it by an invertible
triangular map. Define
\[
 O_v(q,\mathfrak b)=q r_b-r(B(v,q)).
\]
These losses are nonnegative and nondecreasing in $q$.
Indeed, truncation from $q+1$ to $q$ is onto on both limiting
images, since it is onto at each degree and commutes with the
increasing joins. The inclusion $B_e\subseteq C_e$ embeds its
kernel on $B(v,q+1)$ into the corresponding kernel on
$J_v^{q+1}\mathfrak c$. The latter has rank
$(q+1)r_c-qr_c=r_b$ by Lemma~\ref{res:sitloss}. Thus
\[
 O_v(q+1,\mathfrak b)-O_v(q,\mathfrak b)
 =r_b-r\big(\ker(B(v,q+1)\to B(v,q))\big)\ge0,
 \qquad O_v(0,\mathfrak b)=0 .
\]

\begin{lemma}[Total loss of Taylor coefficients]
Let\label{res:fljets} $\mathfrak b$ be a saturated step and $\mathfrak c$ the
saturation of its reduction at $p$. For finitely many distinct
residue points $v$ and integers $q_v\ge0$, one has
\begin{equation}\label{eq:allorders}
 D_c+\sum_v O_v(q_v,\mathfrak b)\le D_b .
\end{equation}

\end{lemma}
\begin{proof}
Put $Q=\sum_v q_v$. In degree $e-1$ write $j_e$ for the
joint Taylor map in the local coordinates chosen above.
At each $v$ multiplication by the local homogenizing variable
preserves the coefficients at $v$, so the individual images
increase with $e$. For $e>Q$ the joint kernel on $C_e$ is
\[
 \ker(j_e|_{C_e})=\left(\prod_v L_v^{q_v}\right)C_{e-Q},
\]
where $L_v$ vanishes at $v$. Indeed the vanishing conditions
give divisibility by each of the relatively prime powers,
and division by their product is allowed by saturation.
This works also for the entire projective line over the
finite residue field. Thus
\begin{align*}
 r(j_e C_e)&=r(C_e)-r(C_{e-Q})\longrightarrow Qr_b,\\
 r(j_e C_e)-r(j_e B_e)&\le r(C_e)-r(B_e)\longrightarrow D_b-D_c,\\
 r(j_e B_e)&\le\sum_v r(B(v,q_v)).
\end{align*}

Indeed, with $K_e=\ker j_e$ the difference of image ranks equals
\[
 r(C_e)-r(B_e)
 -\big(r(C_e\cap K_e)-r(B_e\cap K_e)\big)
 \le r(C_e)-r(B_e).
\]
The joint image on $B_e$ is contained in
$\bigoplus_v B(v,q_v)$. Taking the limit in the lower bound
for its rank yields
\[
 \sum_v O_v(q_v,\mathfrak b)=Qr_b-\sum_v r(B(v,q_v))\le D_b-D_c
\]
without any product assumption on the joint image of $B_e$.
\end{proof}

\paragraph{Three comparisons.}
Let $W$ interpolate integral data $z_i$ at distinct rational
points. Perform this saturation of the reductions step by step
to obtain $C$, and write $H_v=C(v)$,
$O_v(q)=\int O_v(q,W_a)\dd a$. These are finite sums, and
$\|H_v\|=\|W\|$ because every step has the same rank.
\begin{lemma}[Comparison of local Taylor conditions]
Let\label{res:sfljet} $W,C,H_v,O_v$ be as above. For an integral datum $z$ of radius $R$ and rational point
$u$ reducing to $v$, use a change of homogeneous coordinates
in $\mathrm{GL}_2(\Z_{(p)})$ taking $u$ to zero. Then
\begin{equation}\label{eq:ordlocal}
 \ell_u(z,W)\le \ell_v(\bar z,C)+O_v(2R)
             \le[H_v,\bar z]+O_v(2R).
\end{equation}
\end{lemma}
\begin{proof}

Scale a representative of $u$ to a primitive pair over
$\Z_{(p)}$. One coordinate is a unit, so the pair extends
to a basis. In the resulting chart all Taylor coefficient
maps are integral at $p$ and reduce to the coefficient maps
at $v$. A change of local parameter or trivialization acts
on the coefficients by a triangular matrix whose diagonal
entries are units. It preserves the conditions since
$z_{R-i}\subseteq z_{R-i-1}$.

Put $q=2R$, $J=J_v^q\mathfrak c$, $B=B(v,q)$ and
$A=A_{\bar z}$ as in \eqref{eq:jetdeficit}. In degree $e-1$
put $S_e=b_e\cap j_{u,e}^{-1}A_z$, where $j_{u,e}$ takes the
first $q$ coefficients at $u$. Reduction of the pure lattice
in $S_e$ has rank $r(S_e)$ and is contained in
$B_e\cap j_{v,e}^{-1}A$. It follows that
\[
 \begin{aligned}
 r(j_{u,e} b_e)-r(j_{u,e} b_e\cap A_z)
 &=r(b_e)-r(S_e)\\
 &\ge r(B_e)-r(B_e\cap j_{v,e}^{-1}A)\\
 &=r(j_{v,e}B_e)-r(j_{v,e}B_e\cap A).
 \end{aligned}
\]
Intersecting with a fixed space commutes with increasing joins
in rank. Since $B\subseteq J$, passage to the limit gives
\[
 \begin{aligned}
 q r_b-r(J_u^q\mathfrak b\cap A_z)
 &\ge r(B)-r(B\cap A)\\
 &\ge q r_b-O_v(q,\mathfrak b)-r(J\cap A).
 \end{aligned}
\]
Rearranging and subtracting $Rr_b=Rr_c$ gives
\[
 r(J_u^q\mathfrak b\cap A_z)-Rr_b
 \le r(J\cap A)-Rr_c+O_v(q,\mathfrak b).
\]
By \eqref{eq:jetdeficit} this is the first comparison on steps.

For the second inequality filter this last intersection by
its first nonvanishing coefficient.
Division by the corresponding
power of the local parameter puts that coefficient in
$\mathfrak c(v)\cap\bar z_{R-i}$ at position $i$.
Thus
\[
 r(J\cap A)-Rr_c
 \le\sum_{i=0}^{2R-1}r(\mathfrak c(v)\cap\bar z_{R-i})-Rr_c
 =[\one_{\mathfrak c(v)},\bar z].
\]
The last equality uses the integral jumps of $z$. Integrate
both comparisons over $W_a$, subtracting the mean of $z$ on
$a<0$ on both sides, since reduction preserves this mean.
The losses vanish on the zero and full steps. This proves
\eqref{eq:ordlocal}.
\end{proof}

For a datum $y$ of radius $R$ at infinity and $v$ finite we have
\begin{equation}\label{eq:ordinfty}
 \ell_\infty(y,W)-D(W)+\sum_{w\in\mathbb F_p}O_w(q)
 \le [H_v,\bar y].
\end{equation}
Indeed, integrate Lemma~\ref{res:fljets} with length $2R$
at infinity and $q$ at each finite rational point. Then
\[
 D(C)+O_\infty(2R)+\sum_{w\in\mathbb F_p}O_w(q)\le D(W).
\]
By Lemma~\ref{res:sfljet} the left side of \eqref{eq:ordinfty}
is therefore at most $\ell_\infty(\bar y,C)-D(C)$.
Apply \eqref{variational} to the sole datum $\bar y$ at infinity
with test $C$. Evaluation at $v$ preserves norms and contracts
distances, hence increases the pairing weakly. This gives
\[
 \ell_\infty(\bar y,C)-D(C)\le[H_v,\bar y].
\]
Here the interpolant
on the affine line is the constant $\bar y$, by the monomial
description of sections.

Finally for every rational test $w$,
\begin{equation}\label{eq:ordconstant}
 \sum_i[z_i,w]\le[H_v,\bar w].
\end{equation}
For a constant test step $S$, use the constant graded space
with coefficients in $S$ in \eqref{variational}.
It has degree
zero and the local terms are $[z_i,\one_S]$ by the direct
sum formula for jets.
The generic intersection rank of
$\mathfrak b$ with this space is
$\lim_e r(b_e\cap S^{\oplus e})/e$ by saturation.

Pure reduction and the filtration by order of vanishing at $v$ give
\[
 r(b_e\cap S^{\oplus e})\le r(C_e\cap\bar S^{\oplus e})
 \le e\,r(\mathfrak c(v)\cap\bar S).
\]
Indeed, at order $i<e$ division by the $i$th power of the
linear form vanishing at $v$ puts the quotient in $C_{e-i}$
by saturation, with coefficients still in $\bar S$. Evaluation
embeds the corresponding graded piece in $\mathfrak c(v)\cap\bar S$.
Divide by $e$ and pass to the limit to obtain \eqref{eq:ordconstant}
on steps.
The full step gives equality by the mean formula,
so integrate and use continuity for general tests.

\paragraph{Data for the comparison.}
For the two triangular changes of Section~\ref{sec:highproof}
we require $|\operatorname{range}X|\ge t^{10c}|\operatorname{range}U|$.
In each of the two external blocks we couple the input to
independent residues $E_i$ and an independent remainder $R_b$
such that
\begin{equation}\label{eq:coupleblocks}
 \Pr(E_i\ne\widetilde U_i\bmod P^n)\le t^{-6c},\qquad
 d(U_P(T_b),U_P((E_i)_{i\in b},R_b))\le t^{-2c}.
\end{equation}
Here $T_b$ is the underlying uniform of block $b=0,1$,
$U$ belongs to block one, and the two couplings and $X$
are independent.
The letter $U$ without an argument denotes
the selected variable.
The estimates hold in both applications.

Couple each side $d$ on its full periods and redraw on the remainder.
Use the quotients for $R_b$. For $W$ apply the triangular map to
the residues. For the small change use the independent transformed
variables, including $D$ when it occurs. Then
\begin{align*}
 \Pr(\text{redraw on side }d)
 &=1-P^n\lfloor d/P^n\rfloor/d\le Y^n/d,\\
 \Pr(\text{any redraw or wrap})
 &\le(m+2)(Y^n/\min d+2p/u_0)\le t^{-7c}
\end{align*}
after increasing the powers in the minimum side bound.

Outside this event the old and new indices determine each
other, since the transformation on residues is invertible.
Recording the event and the symbol
on failure bounds each conditional entropy by
$e_{\rm bin}(t^{-7c})+t^{1-7c}$.

This proves \eqref{eq:coupleblocks}
by \eqref{observation}.
Couple $X$ separately in the same way,
with residue $E$ and remainder $R_X$.

Put $k=\lceil t^{60}\rceil$ and choose distinct integers
$c_1,\ldots,c_k$ and lifts $u_v$ with
\[
 c_i\in[1,k+2]\setminus\{0,u\},\qquad
 k+2<u_v\le k+2+p,\qquad u_v\equiv v\pmod p
 \quad(v\in\mathbb F_p).
\]
Write $l=\inf I_0$, $h=\sup I_0$ and assume $l<h$.
At an auxiliary prime $P$, define $B_s$ for each finite direction
$s$ as $\beta$ times the sum of the following flags.
\begin{itemize}
\item the two rectangles of depths $j,j-1$ on
$E+sE_U,E_U$, where $E_U$ corresponds to $U$,
\item the unchanged rectangles on all other $E_i$.
\end{itemize}
An integral lift of $s\bmod P$ suffices, since a shear by
a multiple of $P$ leaves the sum unchanged. Put
\[
 M_b=\beta\log(h/l)\sum_{i\in b}j_i,\quad
 M_2=M_0+\beta j\log(h/l),\quad
 Z_2=\beta(M_1+M_2),\qquad D_1=\beta(h-l).
\]
Thus $\|B_s\|^2=Z_2$ by \eqref{eq:digitpair}. The two
additional data to be used separately are
\[
 hF_1=hU(T_1),\qquad
 lF_{2,v}=lU(X+u_v U\bmod q,T_0).
\]

Their reductions are within $\beta t^{-c}$ of the corresponding
full partitions on the coupled variables, with the first
residue $E$ in the latter replaced by $E+u_v E_U$.
Indeed on the event of successful coupling and no wrap in
$X+u_v U$, the full periods decomposition of this sum may
change its quotient. To control that quotient use the following
choice of coupling for this comparison.

For the comparison with $F_{2,v}$ start with
$X'=X+u_v U\bmod q$.
It is independent of both external blocks.
Couple it in full periods with residue $E'$ and quotient $R_X$,
and set $E=E'-u_v E_U$.
This is still jointly uniform with all
external residues and remainders.

Outside the redraw of $X'$, a mismatch for $U$, and a wrap
in $X+u_v U$, we have $E=\widetilde X\bmod P^n$.
Conditionally on $U$, uniformity of $X$ bounds the wrap
probability by $u_v|\operatorname{range}U|/q$. Hence
\[
 \Pr(E\ne\widetilde X\bmod P^n)
 \le 2t^{-6c}+(k+2+p)t^{-10c}.
\]
Only the comparison at this one $v$ uses this coupling.
Thus
the full data in the residue calculation are exactly approximated
by
\[
 hU_P((E_i)_{i\in1},R_1),\qquad
 lU_P(E+u_v E_U,R_X,(E_i)_{i\in0},R_0)
\]
respectively. This avoids assuming joint independence of a
quotient before a shear and the low digits after the shear.

\paragraph{The rational data.}
At $c_i$ take the sum of the chosen individual realizations
on $X+c_iU\bmod q$ and the external variables. Each is
uniform. Form a rational approximation to this sum by the
construction of \eqref{eq:listname}, dilate by $\beta$, clip
to radius $\beta t^4$ and round to integral weights. Call
the result $z_i$. For sufficiently large fixed $c$ we have
\begin{equation}\label{eq:ordinputs}
 R(z_i)\le2\beta t^4,\qquad
 d(\bar z_{i,P},B_{c_i})\le\beta t^{-190}
\end{equation}
outside weight $t^{-190}$ for each coupling above.
Indeed the
extra wrap probability for any $c_i$ is at most $(k+2)t^{-10c}$,
so the tuple in \eqref{eq:listname} is compatible.
In its proof
the actual exceptional weight is
$\le t(e+16tG G_*/(e^2\Lambda))$, less than $t^{-200}$.

Write $y_i$ for the rational datum after dilation and before
clipping.
Let $C_a$ clip weights to $[-a,a]$, $a=\beta t^4$.
There are at most $t$ residue coordinates and $n\log P\le t$
by the full periods condition.

Thus the comparison deviation
in \eqref{eq:budgettail} is at most $\beta t$.
For a standard
normal $G'$ the squared excess satisfies
\[
 d(B_{c_i},C_a B_{c_i})^2
 \le\beta^2t^2\,\mathbb E((|G'|-t^3)_+^2)
 \le 2^{3/2}\beta^2 t^2 e^{-t^6/4}.
\]
Use $d(\bar y_{i,P},B_{c_i})\le\beta e_*$ and invariance of
the weight law under reduction. Since clipping contracts,
\[
 d(y_i,C_a y_i)\le 2\beta e_*+\beta t^{-250}.
\]
One good prime suffices for this estimate. Center the clipped
datum and round on a unit mesh. Averaging over the offset and
translating the rounded values to integers keeps the height
from increasing. Centering contracts distance to $y_i$, and
rounding contributes at most two.

Thus at every good prime and for every compatible coupling,
\[
 d(\bar z_{i,P},B_{c_i})
 \le 3\beta e_*+\beta t^{-250}+2\le\beta t^{-190}.
\]

The mean of the clipped datum before centering has absolute
value at most $2\beta e_*+\beta t^{-250}$. This gives the
radius in \eqref{eq:ordinputs}. Clipping and centering do
not increase height, so the heights are $\le\beta G_*$.
For $c_i$ we need individual realizations only on the
existing sides, regardless of the size of $u$.

Use integer approximations $y,x_v$ to $hF_1,lF_{2,v}$ of
error $\le3$ and radius $\le R=\lceil\beta^2 t^6\rceil$.
They exist by \eqref{eq:gaussianround} with unit mesh, since
the standard deviations are $\le\beta t\sqrt{2t}$ and the
fourth moment bounds the tail error by
$\sqrt3(2\beta^2t^3)/R$. Put $W=W((z_i)_i)$ and write
$W_\infty,W_v$ for the interpolants after adjoining $y$ at
infinity or $x_v$ at $u_v$, respectively.

\paragraph{The norm calculation.}
\begin{lemma}[Norms after adjoining one interpolation datum]
Let\label{res:sflnorm} $W,W_\infty,W_v$ be the interpolants just constructed from
the rational data satisfying \eqref{eq:ordinputs} and the prescribed
rounding bounds. With $E_0=\beta^2t^{16}$, we have
\begin{align}
 \left|\|W\|^2-(k^2 Z_2-2kD_1)\right|&\le E_0,\label{eq:ordnorm}\\
 \|W_\infty\|^2&\ge k^2 Z_2+2kh M_1-E_0,\notag\\
 \|W_v\|^2&\ge k^2 Z_2-2kD_1+2kl M_2-E_0.\notag
\end{align}
\end{lemma}
\begin{proof}
Before evaluation, compute the norms at any ordinary point.
Choose an auxiliary prime good for the coupling and
\eqref{eq:ordinputs} at all $k$ nodes. The excluded weight is
$\le kt^{-190}$, and $P>k+p+2$ keeps all nodes and the added
point distinct.
We can also require the reduction error in evaluation at zero
to be at most one.
Indeed the argument of \eqref{eq:evweighted}
works with the reciprocal chart at infinity, which just reverses
coefficients.

For nodes of absolute value $\le k+p+2$ replace
$\log(2n_0)$ in that argument by $O(\log(2n_0(k+p+2)))$
from the bound for the Taylor matrix.
Here
\[
 n_0\le 2k\beta t^4+R,\qquad
 \sum_i\operatorname{ht}(z_i)+
 \operatorname{ht}(\text{additional datum})\le k\beta G_*+100\beta t^2.
\]
Thus \eqref{eq:evdefect} and Markov's inequality exclude
weight at most
\[
 O\left(n_0^2(k\beta G_*+100\beta t^2+
 n_0^2\log(2n_0(k+p+2)))/\Lambda\right)<1/10
\]
for each evaluation.
Infinity as an added point presents no
problem at zero.
The argument can be made separately for each
$v$.
The norms in \eqref{eq:ordnorm} consequently differ from
the ideal residue norms by $\le 5+k\beta t^{-190}+\beta t^{-c}$
by contraction in the node data.

The ideal norms are
$\le 3k\beta t$.
Indeed the entropy of the joint list of
independent residues is at most $3t$ since the underlying
sides were shortened to full periods before the bijective
changes.
Thus $Z_2\le3t\beta^2$, and the additional datum
has norm $\le\beta t\sqrt{2t}$.
Putting $\delta=5+k\beta t^{-190}+\beta t^{-c}$, we obtain
the following bound for the error in each squared norm,
\[
 \delta(6k\beta t+\delta)=o(E_0)
 \qquad(k=\lceil t^{60}\rceil,\ \beta\ge t^{1000}).
\]

In the residue calculation use a projective coordinate system avoiding
infinity for the specified directions, possible because
$P>k+p+2$. Make the choice separately for each enlarged
list. In the ring $\Z/P^n\Z$ take as first coordinate
\[
 D=\begin{cases}
 E_U &\text{for the insertion at infinity},\\
 E+u_v E_U &\text{for the insertion at }u_v .
 \end{cases}
\]
Choose $D'$ lifting a direction outside the list. Since
$\det(D,D')\in(\Z/P^n\Z)^\times$, the chart $D+tD'$ places
the inserted direction at $0$ and all required directions at
finite points. The full partition at $0$ uses $D$ modulo $P^n$,
including its higher digits.

On the interpolation line use the corresponding projective
change over the residue field.
Substitution on homogeneous
forms preserves each Taylor condition since a local parameter
changes by a unit multiple and the permitted coefficient
spaces are nested.

The inverse substitution gives equality
and the same evaluated flag.
For an ordinary node or the
test direction, changing the complement by a multiple of the
first coordinate preserves the pair by the ordered shear.

After unit scaling, changing the lift of the first direction
adds a multiple of $P$ times its complement.
This preserves
the pair since the two depths differ by at most one at
each level.
Indeed, an invertible change preserving the first direction
modulo $P$ factors as
\[
 \begin{pmatrix}a&b\\c&d\end{pmatrix}
 =
 \begin{pmatrix}1&0\\c/a&1\end{pmatrix}
 \begin{pmatrix}a&0\\0&d-cb/a\end{pmatrix}
 \begin{pmatrix}1&b/a\\0&1\end{pmatrix},
 \qquad b\equiv0\pmod P,
\]
with $a$ and $d-cb/a$ units.
Write
\[
 f_i=\beta\one_{I_0}\one_{i<j},\qquad
 g_i=\beta\one_{I_0}\one_{i<j-1}.
\]
In \eqref{eq:gradednorm} only the last unequal digit has a
nonzero gap, equal on $I_0$ to $k\beta/y-2$ by the
many-node calculation of Section~\ref{split:digitplane},
since $k\beta>2h$.

At this digit the contribution to the
upper bound in \eqref{eq:gradednorm} is
\[
 \frac12\int_l^h
 \left((k\beta)^2+(k\beta-2y)^2\right)\frac{\dd y}y
 =k^2\beta^2\log(h/l)-2kD_1+h^2-l^2.
\]
Here the sum of the two functions is $k\beta$ and the gap in
the original units is $k\beta-2y$.
The other function terms
outside the plane are constant across nodes and contribute
$k^2$ times their
squared norms.

Indeed each is a multiple of an initial segment with
function $\one_{I_0}$.
It has an opposite on its own block
by adding the complementary function on that initial segment to the
full negative on the initial segment.

The plane inputs pair to zero
with both signs by \eqref{eq:resind}.
Thus on adding
each such term at the nodes, \eqref{eq:reslineshift}
adds $k$ copies at the output, with zero cross pairing
by the accompanying pairing identity.
Hence the squared
norm without the additional datum is at most
\[
 k^2 Z_2-2k\int_l^h\beta y\,\frac{\dd y}y+
               2\int_l^h y^2\,\frac{\dd y}y
 \le k^2 Z_2-2kD_1+h^2.
\]

For the lower bounds take $K$ auxiliary directions outside
the specified list, $t^{300}\le K\le2t^{300}$.
Use the test constructed
on page~\pageref{par:test} for $(f,g)$, with the other
rectangles added as constant flags.

In using that construction
one may divide the target by $\beta$ and multiply the test
back by $\beta$, since the functional is homogeneous in the
test.
Denote the result by $\xi$.
By the assembly there and
\eqref{eq:phiplus}, the degree term is at most $D_1$, and
$\|\xi\|\le\sqrt{Z_2}+\beta t^{-250}$.

For the norm assertion, the test in the plane is fixed over
the two variables at evaluation, by equivariance.
The other
terms are independent flags of zero projection.
The argument
for adding the constant term in that assembly therefore applies
also to these terms, with cross pairing zero.

At each ordinary node take $a=f$, $c=g$, and $\rho=f-g$ in
the single-node calculation following \eqref{eq:singlecell}.
The pairing before the degree term is at least
$Z_2-\beta^2 t^{-240}$, since
\[
 (f+g,g)_P+(g+\rho,f-g)_P=\|f\|_P^2+\|g\|_P^2 .
\]
At the additional node the full flag of the indicated block
splits over its independent components.
On the plane take
the first direction to be $E_U$ at infinity and $E+u_v E_U$
at $u_v$.
For the former take $a_i=h$ for $0\le i<n$,
$c_i=0$, $\rho_i=y\one_{I_0}$, and for the latter take
$a_i=l$, $c_i=0$, $\rho_i=l\one_{I_0}$.

These are the
second case of \eqref{eq:singlecell}, since $\rho_i\le y$
and $\rho_i\le a_{n-1}$.
The contributions from the plane,
up to error $\beta^2 t^{-240}$, are respectively at least
\[
 h\beta(j-1)\log(h/l)+D_1,\qquad
 l\beta j\log(h/l).
\]
In each calculation the loss $4n(\rho,f-g)_P/K$ is
$O(\beta^2 t^3/K)$, and the partition tolerance can be chosen
arbitrarily small for the finite list.
The other constants
contribute their masses times $h$ or $l$ on the observed
block by \eqref{eq:digitpair}, zero on the other.

For the
plane test the extra full terms have nonnegative constant
pairings by \eqref{eq:fixedpos} and \eqref{eq:constanttest},
so they can be inserted by \eqref{eq:jetincrement}.
Consequently the extra contributions are at least
$hM_1+D_1-\beta^2t^{-240}$ and $lM_2-\beta^2t^{-240}$.

Write $A=0,hM_1+D_1,lM_2$, respectively, for the three
choices of data. The degree occurs once in $\Phi(\xi)$.
By homogeneity and the preceding bounds,
\[
 \begin{aligned}
 2\Phi(k\xi)-\|k\xi\|^2
 &\ge k^2 Z_2-2kD_1+2kA-2k(k+1)\beta^2t^{-240}\\
 &\qquad -k^2(2\sqrt{Z_2}\,\beta t^{-250}+\beta^2t^{-500}).
 \end{aligned}
\]
Both error terms are $o(E_0)$ since $Z_2\le3t\beta^2$.
By \eqref{variational} the left side is bounded above by the
squared norm of the corresponding interpolant. The term
$2kD_1$ cancels at infinity. Combining the three lower bounds
with the upper bound for the original list, $h^2=o(E_0)$,
and the squared norm comparison proves \eqref{eq:ordnorm}.
\end{proof}

\paragraph{Using all residue classes.}
Since the reduction preserves norms, \eqref{eq:ordinputs}
gives $\|z_i\|\le\sqrt{Z_2}+\beta t^{-190}$. By
\eqref{variational} and the local ceiling,
\[
 D(W)=\sum_i\ell_{c_i}(z_i,W)-\|W\|^2
 \le\tfrac12\big((\textstyle\sum_i\|z_i\|)^2-\|W\|^2\big)
 \le kD_1+E_0 .
\]
When a node $(a,z)$ is added, write $W'$ for the new output.
The old functional on $W'$ is at most $[W,W']$. Hence
\[
 \|W'\|^2\le[W,W']+\ell_a(z,W')
 \le\tfrac12(\|W\|^2+\|W'\|^2)+\ell_a(z,W').
\]
Subtract and use $d(W,W')\le\|z\|$ to obtain
\[
 \tfrac12(\|W'\|^2-\|W\|^2)\le
 \ell_a(z,W')\le\ell_a(z,W)+\|z\|^2
\]
by \eqref{eq:jetmixed} and contraction under insertion.
The two additional data satisfy
\[
 \max(\|y\|,\max_v\|x_v\|)^2
 \le(\beta t\sqrt{2t}+3)^2\le E_0
\]
by the entropy bounds on the two blocks. In particular
\[
 \ell_\infty(y,W)\ge kD_1+khM_1-2E_0,\qquad
 \ell_{u_v}(x_v,W)\ge klM_2-2E_0
\]
by Lemma~\ref{res:sflnorm}. Subtracting the upper bound for
$D(W)$ in the first estimate gives
\begin{align*}
 \ell_\infty(y,W)-D(W)&\ge kh M_1-3E_0,\\
 \ell_{u_v}(x_v,W)&\ge kl M_2-2E_0.
\end{align*}

Let $T^+$ be the full flag of $(X,T_0,T_1)$ and $T^-$
its opposite in this placement. We need
\begin{equation}\label{eq:ordopp}
 h\sum_i[z_i,T^-]\ge-kh(M_1+M_2)-E_0 .
\end{equation}

To see this, approximate the negative path by
\eqref{eq:gaussianround} with mesh $(\beta G_*)^{-1}$ and
clipping radius $(\beta G_*)^2$.
Its variance is
$\le3t$, so the error is $\le2/(\beta G_*)$ and the
height is $O(\sqrt t+1)$.

Enlarge the prime mass in advance to
$\Lambda\ge(\beta G_*)^{40}$, still a fixed power condition.
Put $B=\beta G_*$.
Apply the distance estimate after
\eqref{eq:retainres} directly to $z_i$ and this approximant,
with parameters $H=B^3$ and precision $B^{-1}$.

Here $H^{10}\le\Lambda$ and both radii and heights are
$\le H$.
By contraction, including the errors of approximation,
off a set of weight at most $B^{-1}$ we have
\[
 0\le d(z_i,T^-)-d(\bar z_{i,P},\overline{T^-}_P)
 \le 5/B.
\]
The individual norms are preserved, so the pairing increases
by at most $5(\|z_i\|+\|T^-\|)/B=O(1)$.
At a prime also good for \eqref{eq:ordinputs}, apply
\eqref{eq:fixedpos} to the sum of residue functions and the
reduced negative path. The error in this pairing is at most
$\sqrt{3t}\,\beta t^{-190}$. Multiplication by $kh$ gives
\eqref{eq:ordopp}.

Take $q_1=2R$ in \eqref{eq:ordinfty}. In the next formulas
bars refer to $p$, not to an auxiliary prime. By
\eqref{eq:ordlocal}, \eqref{eq:ordinfty} and the errors
of at most three in rounding the extra observations,
\begin{align*}
 khM_1-4E_0+\sum_w O_w(q_1)&\le h[H_v,\bar F_1],\\
 klM_2-3E_0-O_v(q_1)&\le l[H_v,\bar F_{2,v}].
\end{align*}
Here $3\|W\|\le E_0$. The two full partitions on the
right record independent blocks and their joint variable
recovers $X,T_0,T_1$. Thus
\[
 \bar F_1\boxplus\bar F_{2,v}=\overline{T^+},\qquad
 \overline{T^+}\boxplus\overline{T^-}=0.
\]
Put $\alpha=h/l$ and $\mathcal E=\sum_w O_w(q_1)$.
Multiply the finite inequality by $\alpha$ and add it to the
one at infinity. Superadditivity and \eqref{eq:ordconstant} give
\begin{align*}
 kh(M_1+M_2)+\mathcal E-\alpha O_v(q_1)-(4+3\alpha)E_0
 &\le h[H_v,\overline{T^+}]\\
 &\le-h[H_v,\overline{T^-}]\\
 &\le-h\sum_i[z_i,T^-].
\end{align*}
By \eqref{eq:ordopp} the last expression is at most
$kh(M_1+M_2)+E_0$. Thus
\[
 \mathcal E\le\alpha O_v(q_1)+(5+3\alpha)E_0 .
\]

Choose $v$ minimizing $O_v(q_1)$ over $\mathbb F_p$. Then
\[
 O_v(q_1)\le\mathcal E/p,\qquad
 \mathcal E/t\le(1-\alpha/p)\mathcal E\le(5+3\alpha)E_0.
\]
By nonnegativity and monotonicity, $O_w(q')\le O_w(q_1)\le
\mathcal E$ for every $w$ and $0\le q'\le q_1$. Thus
\begin{equation}\label{eq:ordsmall}
 O_w(q')\le t(5+3\alpha)E_0\le\beta^2 t^{19}
 \qquad(0\le q'\le2R).
\end{equation}
Only here is a strict gap from $p$ in the ratio of the
endpoints needed.

\paragraph{Comparing two evaluations in one residue class.}
Take $R_0=\lceil2\beta t^4\rceil$, $L=2R_0$.
The next two lemmas apply to any positive integer $R_0$
bounding all input radii. Indeed $W$ has weights in
$[-kR_0,kR_0]$, so rounding $W(a_0)/k$ down preserves
the bounds $-R_0,R_0$ and changes it by at most one in distance.
For a step $\mathfrak b$ and integer $s$, let
\[
 I_s(\mathfrak b)=\inf_e
 \ell_p\left(L_p(\mathfrak b(s)),\
 \operatorname{ev}_s L_p(b_e)+[L]_p L_p(\mathfrak b(s))\right),
 \qquad I_s=\int I_s(W_a)\dd a .
\]
We use ordinary affine polynomials of degree $<e$. The
lattices in the second argument increase with $e$. Relative
length measures the part of the fiber missing from integral
evaluation through depth $L$.

The fiber here is always that of the saturated step, including
when $s$ is one of the $c_i$. The off-node estimate
\eqref{eq:offjet} will be used only at $0,u$, both excluded
from the list of nodes.
\begin{lemma}[Average defect of evaluation in one residue class]
For\label{res:sflavg} the saturated steps of the interpolant $W$ above, take an integer
$q'\ge1$ and $s_i=pi$ for $0\le i<q'$. Then
\begin{equation}\label{eq:ordaverage}
 \sum_{i<q'} I_{s_i}\le
 4kR_0(q')^2+L O_0(q').
\end{equation}
\end{lemma}
\begin{proof}

Take remainders of the integral sections modulo
\[
 \prod_{i<q'}(X-s_i)\equiv X^{q'}\pmod p .
\]
Let $J_e\subset o^{q'}$ be the image under the remainder map.
Its reduction modulo $p$ consists of the first $q'$ coefficients
at zero of the reduced integral sections. Write $r_e$ for its rank.
Multiplication by $p^j$ identifies
\[
 o^{q'}/p o^{q'}\simeq p^j o^{q'}/p^{j+1}o^{q'} .
\]
In the latter quotient the image of $J_e\cap p^j o^{q'}$
contains that of $p^j J_e$, of rank $r_e$. Summing for
$0\le j<L$ gives length at least $Lr_e$ through depth $L$.
Evaluation at the
$s_i$ is the Vandermonde matrix on the remainders.
Normalize rank so that one full coordinate has rank one.
Modulo depth $L$, multiplication by $p^a$ on such a coordinate
has kernel of length $\min(a,L)$.

Integral changes of basis
preserve length, and restriction to a submodule can only
decrease the kernel. Hence the loss on any submodule is at most
\[
 \operatorname{ord}_p\prod_{i<j}(s_j-s_i)
 =\sum_{j<q'}(j+\operatorname{ord}_p(j!))\le2(q')^2 ,
\]
by Smith normal form \cite[Art.~14, (67)]{smith1861}. Indeed
$\operatorname{ord}_p(j!)=\sum_{h\ge1}\lfloor j/p^h\rfloor
\le j/(p-1)$. Write $l_{e,i}$ for the length of the image
of integral sections at $s_i$ through depth $L$.
The joint image is contained in the direct sum of the separate
images, whence
\[
 \sum_{i<q'}l_{e,i}\ge Lr_e-2(q')^2 .
\]
Put $I_i=L_p(\mathfrak b(s_i))$. By saturation,
$I_i\cap[L]_p o=[L]_p I_i$. The length of $I_i$ through
depth $L$ is $Lr_b$, and its submodule of evaluations
has length $l_{e,i}$ there. Hence
$I_{s_i}(\mathfrak b)\le Lr_b-l_{e,i}$, so
\[
 \sum_{i<q'} I_{s_i}(\mathfrak b)
 \le L(q'r_b-r_e)+2(q')^2 .
\]
Let $e$ tend to infinity, so that
$r_e\to q'r_b-O_0(q',\mathfrak b)$.
Both extreme
steps have zero defect and the steps of $W$ vary in an
interval of length $\le2kR_0$.
Integration proves
\eqref{eq:ordaverage}.
\end{proof}

Put $Y_s=W(s)/k$, $m_*=m(Y_s)$ independent of $s$, and
$n_s=\iota_p(Y_s)$.
\begin{lemma}[Local distance between congruent evaluations]
Let\label{res:sflmove} $a_0\in\{0,u\}$ and let $s$ be any integer divisible by $p$.
With $W,R_0,L$ as above and $p\mid u$, one has
\begin{equation}\label{eq:ordmove}
 d(n_s,n_{a_0})^2\le 4R_0+2 I_s/k .
\end{equation}
\end{lemma}
\begin{proof}
For $s=a_0$ this is immediate. Otherwise put $d=s-a_0$,
$w=\operatorname{ord}_p(d)\ge1$, and round $Y_{a_0}$ down to
an integral flag $z$ of radius $R_0$. Put
\[
 N=[wR_0]_p\Lambda_p(wz),\qquad
 A=J_{a_0}^{L}\mathfrak b,\qquad
 A'=A\cap\bigoplus_{j<L}z_{R_0-j}.
\]
Here $\Lambda_p$ is the uncentered lattice of
Section~\ref{sec:rays}. Both jet spaces are stable under the
truncated shift $T$ given by multiplication by the parameter.
For $A'$ use $z_{R_0-j}\subset z_{R_0-j-1}$. Evaluation of
integral jets at $d$ modulo $N$ kills both $L_p(A')$ and
$(d-T)L_p(A)$. Indeed the $j$th term of the former lies in
$[wj]_pL_p(z_{R_0-j})$, and the end term of the latter lies in
$[wL]_p o\subset N$.

For $0\le i\le L$ set
\[
 A_i=A\cap\bigoplus_{j<L}z_{R_0-j-i},\qquad
 M_i=L_p(A_i),\qquad
 B_i=N+\operatorname{ev}_d M_i .
\]
Then $A_0=A'$, $A_L=A$, $B_0=N$. The shift sends
$A_{i+1}$ into $A_i$, since the coefficient of index $j$
moves to index $j+1$. Thus $TM_{i+1}\subset M_i$ and
\[
 \operatorname{ev}_d(dM_{i+1})\subset B_i,\qquad
 M_i\cap dM_{i+1}=dM_i.
\]
The first inclusion follows by writing $d=T+(d-T)$.
For the equality use purity of $M_i$ in the ambient integral
lattice and $dM_{i+1}=[w]_pM_{i+1}$. Hence by the relative
image formula and modularity,
\begin{align*}
 \ell_p(B_{i+1},B_i)
 &\le\ell_p(M_{i+1},M_i+dM_{i+1})\\
 &=\ell_p(M_{i+1},dM_{i+1})-\ell_p(M_i,dM_i)\\
 &=w\{r(A_{i+1})-r(A_i)\}.
\end{align*}
Summation gives
\begin{equation}\label{eq:jetlengthshift}
 \ell_p(\operatorname{ev}_d L_p(A),N)
 \le w\{Lr_b-r(A')\}.
\end{equation}
This applies to all integral sections in
$b_e$, since Taylor expansion at $a_0$ is integral, and terms
of index $\ge L$ vanish modulo $N$ after evaluation at $d$.

Put $I=L_p(\mathfrak b(s))$, $E_e=\operatorname{ev}_s L_p(b_e)$
and $C_j=E_e+[jL]_p I$. For $0\le j<w$ multiplication by
$p^{jL}$ induces a surjection $I/C_1\twoheadrightarrow C_j/C_{j+1}$.
Since $C_0=I$ and $[wL]_p I\subset N$,
\[
 \ell_p(I,N)\le\ell_p(I,C_w)+\ell_p(C_w,N)
 \le w\ell_p(I,C_1)+\ell_p(E_e,N).
\]
Apply \eqref{eq:jetlengthshift} to bound the last term and take
the infimum over $e$. This gives
\[
 \ell_p(I,N)\le w(Lr_b-r(A')+I_s(\mathfrak b)).
\]

Put $a=w(R_0-m(z))\ge0$. Since $N\subset o$ and $I$ is pure,
\[
 N\cap[-b]_p I=N\cap I\quad(b\ge0),\qquad
 \iota_p(wz)=[-a]_p N.
\]
Hence for $\phi\ge a$ the intersection with $[-\phi]_p I$
in the definition of $\partial_p$ is $[-a]_p(N\cap I)$.
Using $r(A')-R_0r_b=\ell_{a_0}(z,\one_{\mathfrak b})$
and $L=2R_0$ gives
\begin{align*}
 \partial_p(\mathfrak b(s),\iota_p(wz))
 &=a r_b-\ell_p(I,N)\\
 &\ge w\big(\ell_{a_0}(z,\one_{\mathfrak b})-
                       m(z)r_b-I_s(\mathfrak b)\big).
\end{align*}

For the full step the jet contribution is $m(z)$ and the rank
is one. Thus the two subtractions at negative indices cancel in
\[
 \int_{\mathbb R}\!\big(\ell_{a_0}(z,\one_{W_b})-m(z)r(W_b)\big)\dd b
 =\ell_{a_0}(z,W)-m(z)m(W).
\]
Apply \eqref{intpair} with $(Y_s)_{b/k}=W_b(s)$ to obtain
\[
 b_p(Y_s,\iota_p(wz))\ge
 \frac wk\{\ell_{a_0}(z,W)-m(z)m(W)-I_s\}.
\]

Write $r=\|Y_s^\circ\|=\|Y_{a_0}^\circ\|\le R_0$.
By \eqref{eq:longjets} translating the test by a scalar $c$
adds $c\,m(z)$ to $\ell_{a_0}(z,W)$.
Since $d(z,Y_{a_0})\le1$, \eqref{eq:jetmixed} and
\eqref{eq:offjet} at $c=k$ give
\begin{align*}
 \ell_{a_0}(z,W)-m(z)m(W)
 &=\ell_{a_0}(z,W^\circ)\\
 &\ge\ell_{a_0}(Y_{a_0},W^\circ)-\|W^\circ\|\\
 &\ge k r^2-kr .
\end{align*}
Here $[W,W^\circ]=\|W^\circ\|^2=k^2r^2$. Therefore
$b_p(Y_s,\iota_p(wz))\ge w(r^2-r-I_s/k)$.
Since $d(\iota_p(wz),\iota_p(wY_{a_0}))\le w$, the Lipschitz
bound after \eqref{rayineq}, applied with centered first argument,
decreases this lower bound by at most $wr$. By homogeneity,
\[
 b_p(wY_s,\iota_p(wY_{a_0}))
 \ge w^2(r^2-2r-I_s/k).
\]
Contract the two rays to parameter one and use \eqref{rayineq}.
Since $w\ge1$,
\[
 d(n_s,n_{a_0})^2
 \le w^{-2}d(\iota_p(wY_s),\iota_p(wY_{a_0}))^2
 \le4r+2I_s/k .
\]
This proves \eqref{eq:ordmove} uniformly in $w$.
\end{proof}

Take $q'=\lceil\beta/t^{10}\rceil\le 2R$. By Lemma~\ref{res:sflavg}
some $s=pi$, $0\le i<q'$, satisfies
$I_s\le4kR_0q'+LO_0(q')/q'$.
Use this same $s$ in Lemma~\ref{res:sflmove} for both $a_0=0,u$.
Since $d(n_0,n_u)^2\le 2d(n_0,n_s)^2+2d(n_u,n_s)^2$,
\eqref{eq:ordsmall} gives
\begin{align}
 d(n_0,n_u)^2
 &\le 4\left(4R_0+8q'R_0+
            \frac{2L\beta^2t^{19}}{kq'}\right)
 =o(\beta^2/t^2).\label{eq:orddone}
\end{align}
In fact it suffices here to use the weaker bounds
$R_0\le3\beta t^6$ and $O_0(q')\le\beta^2t^{40}$.
For $B=\beta/t^{10}$ one has
\[
 B\le q'\le2B,\qquad
 \frac{O_0(q')}{kq'}\le\frac{\beta^2t^{40}}{t^{60}B}=B,
 \qquad R_0B\le3\beta^2t^{-4}.
\]
Thus the distance itself is $O(\beta/t^2)$, uniformly in
the multiplier $u$ and its valuation.

\paragraph{Identification of the two evaluations.}
For $s=0,u$ let $x_s$ be the flag in \eqref{eq:rectcong}.
We finish by showing
\begin{equation}\label{eq:ordreturn}
 d(Y_s^\circ,\beta x_s)=o(\beta/t).
\end{equation}
The height of $Y_s^\circ$ is $\le(\beta G_*)^3$. Indeed
translate the nodes by $-s$ and use \eqref{eq:bandheight}
with reference flag zero, $b=R_0$, and $\log(2H)=O(t)$.
The resulting bound before division by $k$ is
\[
 k\beta G_*+O((kR_0)^2t+kR_0\log(24kR_0)).
\]
The radius is $\le2R_0$ after division and centering.
The second term in \eqref{eq:ordreturn} admits a rational
approximation of radius and height at most $2\beta G_*$
within $\beta e_*$, allowing for centering.

The two-summand
distance calculation following \eqref{eq:retainres}, with
size $(\beta G_*)^4$ and precision $t^{-2}$, therefore
bounds the left side of \eqref{eq:ordreturn} by the distance
of the two reductions plus $2\beta e_*+t^{-2}$ off weight
$t^{-2}$.
This uses the mass enlargement in the proof of
\eqref{eq:ordopp}.

Choose a prime in this good set also satisfying
\eqref{eq:listname} for $x_s$, \eqref{eq:ordinputs} at all
the nodes, and the evaluation comparison used in
\eqref{eq:ordnorm}, now at $s$.
In that comparison the
evaluation matrix has height bounded by $\exp(O(n_0t))$,
so the same estimate holds with $O(t+\log(2n_0(k+p+2)))$
in place of the logarithm.

Primes dividing
$\prod_i(s-c_i)$ have total weight
$\le\sum_i\log|s-c_i|/\Lambda=O(kt/\Lambda)$.
These exclusions together have weight less than one.
Use the original full periods coupling of $X$.
The residue
$E+sE_U$ fails to agree with the distinguished integer index
with probability at most $\tau_*/4+2t^{-6c}$, since errors
in either summand are counted only once.
Thus
$d(\beta\bar x_{s,P},B_s)\le\beta e_*$.

Let $W^P$ interpolate the ideal data at this prime.
The reduction of $Y_s^\circ$ is within
$1/k+\beta t^{-190}$ of $W^P(s)/k$ by contraction and
centering.
For the ideal data the upper estimate in the proof of
\eqref{eq:ordnorm} is
\[
 \|W^P\|^2\le k^2 Z_2-2kD_1+h^2-l^2\le k^2 Z_2,
\]
since $2kD_1-(h^2-l^2)=(h-l)(2k\beta-h-l)\ge0$.
To compare with $B_s$, use the same test $\xi$, choosing
its auxiliary directions also away from $s$.

Its evaluation at $s$ is within $\beta t^{-250}$
of $B_s$, by the assembly starting on page~\pageref{par:test}.
By \eqref{variational} and the preceding bounds,
\begin{align*}
 d(W^P,k\xi)^2
 &\le\|W^P\|^2+k^2\|\xi\|^2-2k\Phi(\xi)\\
 &\le k^2 Z_2+k^2(\sqrt{Z_2}+\beta t^{-250})^2
       -2k\{k(Z_2-\beta^2 t^{-240})-D_1\}\\
 &\le 2kD_1+\beta^2 .
\end{align*}
Evaluating at $s$, dividing by $k$ and adding the comparison
errors gives
\[
 d(Y_s^\circ,\beta x_s)\le
 3\beta e_*+t^{-2}+1/k+\beta t^{-190}
 +k^{-1}\sqrt{2kD_1+\beta^2}+\beta t^{-250}.
\]
Since $D_1\le\beta^2t$ and $k\ge t^{60}$, the radical term
including its factor $k^{-1}$ is $O(\beta t^{-59/2})$.
This proves \eqref{eq:ordreturn}.
By nonexpansion of $\iota_p$, \eqref{eq:orddone} now gives
\eqref{eq:rectcong} for the two triangular changes.
Consequently the application of \eqref{eq:highonly} in
\eqref{eq:hidebottom} is justified under the stated size
conditions.

\section{Comparison of polynomial flags on smaller boxes}\label{split:sides}
We compare the three flags of Section~\ref{sec:polynomial} as
the side lengths decrease. The prime-power estimate of
Section~\ref{split:primepower} controls the high digits.
For the lower comparison we use Taylor expansion to verify
the upper bounds \eqref{eq:derivupper} required to deduce
\eqref{eq:derivlower}.

\subsection{Observations on smaller sides}\label{sec:smallcell}\label{part:149}
We construct a flag on a uniform variable $D$ of side $W$ by
projecting a realization on a larger box. The high-digit estimate
of Section~\ref{sec:highproof} makes this construction independent
of the larger side up to the error in \eqref{eq:cellsmall}.

Put $T=\mathcal T$ and $T'=T^{40}$. Use precision $T'$ for the
large sides, with the fixed polynomial lower bounds on the grid,
mass and side lengths. Write
\[
 m(A)=\sum_i\int A_i(y)\frac{\dd y}y,\qquad
 g(A)=\sum_i\int A_i(y)^2\frac{\dd y}y .
\]

\begin{proposition}[Realization on a smaller side]
Let\label{res:flcell} $A$ be a mesh array decreasing in the digit index, with
\[
 0\le A_i(y)\le\one_{i<m}\one_{I_0}(y)
 \qquad(i\ge0),
\]
where $I_0,p,m$ satisfy the rectangle hypotheses of
Section~\ref{sec:highproof}. Take a uniform $D$ of side $W$ with
\[
 W\ge p^m\max(4/\tau,T^{1000}),\qquad \log W\le T^{1/1000}.
\]
There is a centered equivariant flag $\zeta(D)$ fixed over $D$
with the following property. For every individual realization $J$
on side $Q$ and every uniform $B$ on that side independent of $D$,
if $WT^{10}\le Q$ and $\log Q\le T/2$, then
\begin{equation}\label{eq:cellsmall}
 d(J(B+\widetilde D)\boxplus U(B),
       \zeta(D)\boxplus U(B))\le T^{-1}.
\end{equation}

We require the large-side conditions of
Section~\ref{sec:scalarchange} for $J$,
including the modulus bound for the construction of other
functions on that side. Moreover
\begin{equation}\label{eq:cellmoments}
 |\|\zeta(D)\|^2-g(A)|,\quad
 |[\zeta(D),U(D)]-m(A)|\le T^{-1}
\end{equation}
and $\zeta(D)$ has a rational approximation of error $\le T^{-1}$
with radius and height bounded by a fixed power of $\beta T$.
These are the admissibility conditions we use on a smaller side.

\end{proposition}
\begin{proof}
If two uniforms
$X,X'$ on the same side disagree with probability $r$, then
\begin{equation}\label{eq:cellcontinuity}
 d(J(X),J(X'))\le 16e+4\Delta(r+2\tau,n\log Y)
\end{equation}
for $r+2\tau\le1/2$. Indeed use \eqref{eq:twicereduce} with
constant index, then the two full periods couplings at one
good prime and the continuity estimate in Section~\ref{sec:layers}.
In particular $r\le2T^{-10}$ contributes $O(T^{-7/2})$, since
$n\log Y\le T$.

Take $Q_*=\lceil\exp(3T/4)\rceil$ and set
\[
 \zeta(D)=\Pi_D\big(J_*(C+\widetilde D)\boxplus U(C)\big)
\]
with a fresh independent uniform $C$ of this side. Two choices
of $C$ with the same joint law with $D$ differ by a permutation
fixing $D$ on a common refinement. Equivariance of the projection
and uniqueness of the nearest point thus make the definition
independent of $C$ and equivariant in $D$. The projection is
centered since its fixed set is stable under scalar translations.
In Lemma~\ref{res:flbox} use the independent triple $(B,D,C)$
in place of $(B,Z,D)$, with $C'=C+\widetilde B\bmod Q_*$
in place of the translated variable. Since $C'$ is uniform
independently of $D$, the second projection there is $\zeta(D)$.
The first comparison in
\eqref{eq:boxerrors} has error
\[
 h\le16e+16e+4\Delta(W/Q+2\tau,n\log Y)=O(T^{-7/2}).
\]
Indeed the first step of \eqref{eq:htransport} uses
$Q/Q_*\le\tau/4$. For the second use \eqref{eq:cellcontinuity}
on the two arguments on side $Q_*$, which disagree with
probability at most $W/Q\le T^{-10}$. This avoids requiring
$W/Q\le\tau/4$.

To apply \eqref{eq:hidebottom} at precision $T'$, put $R=p^m$
and take $\lambda=T^{15}$, $\delta\le 1/T'$. We have
\[
 R/Q\le\min(T^{-1010},\tau T^{-10}/4),\qquad
 \log Q+\log\lfloor W/R\rfloor\le 2T.
\]
The latter bound holds also with $Q_*$ in place of $Q$.
Retaining the term $\|F_0\|^2/(2\lambda)$ as in
Section~\ref{sec:scalarchange} gives
\[
 [J(B+\widetilde D),U(B)]
 \le T^{15}\big(T^{-40}+4T^{20}\sqrt{e_{\rm bin}(R/Q)}
                     +150e T^{20}\big)+T^{-14}\le T^{-12}.
\]
Thus, since $H(B)=\log Q\le T/2$, the error in
\eqref{eq:boxchange} satisfies
\[
 e_0\le h+\sqrt{2T^{-12}+2h\sqrt{T/2}}=O(T^{-3/2}),
\]
proving \eqref{eq:cellsmall}.

For the moment calculation use a single intermediate $Q$ with
$\log Q$ near $T/3$.
Both wrap probabilities are smaller than
$\tau/4$, and the same proof gives error $O(T^{-5})$.
Put $a=J(B+\widetilde D)$, $F=U(B)$, $L=U(B,D)$.

Using zero as lower array in \eqref{eq:monofull}, the preceding
upper bound and \eqref{eq:scalarname} give
\[
 -50e\sqrt{T'}\le[a,F]\le T^{-12},\qquad
 \big|\|a\|-\sqrt{g(A)}\big|\le e .
\]
Since $F$ and $\zeta(D)$ are on independent coordinates,
\[
 \left|\|\zeta(D)\|^2-\|a\|^2-2[a,F]\right|
 \le O(T^{-5})\big(2\|a\boxplus F\|+O(T^{-5})\big).
\]
Now $g(A)\le n\log Y\le T$ and $\|F\|\le\sqrt T$, giving
the first estimate in \eqref{eq:cellmoments}. For the second use
\[
 [a\boxplus F,L]=[a,L]+H(B),\qquad
 [a,L]=[J(B+\widetilde D),U(B+\widetilde D)].
\]
The first identity holds because both flags are fixed over
the joint block and thus in the parallel set of its full
line.
For the second, use the independent coordinates
$(B+\widetilde D,D)$.
In computing the last pairing, couple
the uniform $B+\widetilde D$ to its complete periods modulo
$P^n$ as in \eqref{eq:coupleblocks}.

The full partition is
within $2\Delta(P^n/Q,\log Q)$ of the sum of the full
residue and the independent quotient observations, by recording
the failure binary digit and the symbol on failure.
Hence the pairing
is $m(A)+O(T^{-5})$ by \eqref{eq:digitpair} and the same
two-approximant reduction estimate as in \eqref{eq:monofull}.
On the other side, $L=F\boxplus U(D)$ gives
$[\zeta(D)\boxplus F,L]=[\zeta(D),U(D)]+H(B)$.
The error in testing the comparison against $L$ is at most
$O(T^{-5})\sqrt{\log Q+\log W}$. Subtract $H(B)$ to obtain
the second estimate.

For the approximation of $J_*(C+\widetilde D)\boxplus U(C)$
we record the radius separately, for use in
Section~\ref{sec:foldmask}. As in Section~\ref{sec:highproof}
take $G\ge t/e$, $t=(T')^6$. Use \eqref{eq:gaussianround}
for $U(C)$ with mesh $e/2$ and clipping radius $G/4$.
The tail has norm $\le4\sqrt3\log Q_*/G\le e/2$ by the
fourth moment. After centering, the radius and height are
at most $G$ and the error is at most $e$.
Apply Lemma~\ref{res:sitsum} with size $G/e$ and tolerance
$e$ to this flag and the individual rational approximant.
The total error is $\le3e$, the radius is $\le2G+e$ and
the height is $\le B_*=(G/e)^2$ by the additive bound there.
In \eqref{eq:bothproj} take
\[
 \delta=T^{-2},\qquad J=\lceil4B_*^2T^4\rceil,\qquad
 \sigma=1,\qquad \Lambda\ge(2J+B_*+T^2+2000)^{140},
\]
using size $2J+B_*+T^2+2000$ and $J$ translates.

The global estimate gives error $\le3e+2T^{-2}$,
radius $\le2G+e+T^{-2}\le3G$ and height $\le G^{18}$,
since $B_*\le G^4$, $J\le G^{13}$ and the size is
$\le G^{14}$. The mass condition follows from
Section~\ref{sec:primes}.
\end{proof}

\paragraph{Translating by a smaller observation.}
\begin{lemma}[Translation by an observation on a smaller side]
Let\label{res:sflshift} $A\le A'$ with $A'$ as above. Let $J_Q$ be an individual
realization of $A$, and let $\zeta(D)$ be a centered equivariant
flag fixed over $D$ satisfying \eqref{eq:cellsmall} for $A'$.
Suppose $A'$ admits an individual realization on an intermediate
side $Q_1$ with $WT^{10}\le Q_1$, $\log Q_1\le T/2$ and
$4Q_1\le\tau Q$. Then on independent uniforms $B,D$ of sides
$Q,W$,
\begin{equation}\label{eq:cellshift}
 d(J_Q(B+\widetilde D)\boxplus\zeta(D),
           J_Q(B)\boxplus\zeta(D))\le 3/T.
\end{equation}
\end{lemma}
\begin{proof}
First consider independent uniforms $C,H$ of sides $Q,Q_1$
and $J_1$ realizing $A'$ on $Q_1$. We have
\begin{equation}\label{eq:largeshear}
 d(J_Q(C+\widetilde H)\boxplus J_1(H),
   J_Q(C)\boxplus J_1(H))\le T^{-3}.
\end{equation}
In fact couple $C,H$ to independent residues by full periods.
The sum of the residues is uniform and agrees with the
residue of the representative of $C+\widetilde H$ except
with probability $\le\tau/10+\tau/10+Q_1/Q$.

At a good
prime both local sums agree to within $4e$ by the ordered
array shear.
Apply the two-summand calculation twice as in
\eqref{eq:twicereduce}, this time using the rational
approximants of $J_1$ in both sums.

It contributes at most $14e$.
The proof allows any integer multiplier $b$ with
$4|b|Q_1\le\tau Q$ by the same counting argument.

Take now $H_0$ of side $Q_1$ independently of $(B,D)$.
Add $U(H_0)$ to both sides of the comparison in
\eqref{eq:cellshift}.
This preserves distance.
On the translated side
replace $\zeta(D)\boxplus U(H_0)$ by
$J_1(H_0+\widetilde D)\boxplus U(H_0)$ with error $1/T$.

Set $H=H_0+\widetilde D\bmod Q_1$, $C=B-\widetilde H_0\bmod Q$.
Conditional on $(H_0,D)$, the variable $C$ is a translate of
a uniform variable, so is independent of $(H_0,D)$ and hence
of $H$. With the representatives starting at zero,
\[
 \widetilde H=\widetilde H_0+\widetilde D-
 Q_1\one_{\widetilde H_0+\widetilde D\ge Q_1}.
\]
Thus $C+\widetilde H$ agrees modulo $Q$ with $B+\widetilde D$
except with probability at most $W/Q_1\le T^{-10}$.
By \eqref{eq:cellcontinuity} and
\eqref{eq:largeshear} we may replace $J_Q(B+\widetilde D)$
by $J_Q(C)$ with error $O(T^{-3})$ with $J_1(H)$ retained.

In this comparison add $U(H_0)$ last, since each of the
three large inputs is individually independent of $(H_0,D)$.
Finally replace $J_Q(C)$ by $J_Q(B)$ with $U(H_0)$ retained
using \eqref{eq:modtransport}.

For this regrouping note
that $H$ is generally dependent on $H_0$.
We justify it
by first undoing the replacement of $\zeta(D)$ on the
$C$ side.
Then $D$ is independent of $(C,H_0)$ and the
regrouping is legitimate.

In particular the final comparison uses
$B=C+\widetilde H_0\bmod Q$ with $Q_1/Q\le\tau/4$.
The two uses of \eqref{eq:cellsmall} contribute $2/T$, so
the total error is at most
\[
 2/T+O(T^{-7/2})+T^{-3}+16e\le3/T
\]
for sufficiently large $T$. This proves \eqref{eq:cellshift}.
\end{proof}

\paragraph{Translation of the projected test.}
Return to the box of Section~\ref{sec:flagcompare}. Take $T$
a sufficiently large power of $\Theta$ so that
\[
 d_0=|I|\le T^{1/1000},\qquad
 H(Z),H(B)\le T^{1/100}.
\]
For $\log W=o(T^{1/2000})$, the separated sides allow an
intermediate side of logarithmic size $T^{1/2000}/2$.
Let $D$ be an independent uniform box of side $W$ in each
coordinate and set
\[
 Z'=NE+\widetilde{(X+D\bmod N)},\qquad F=U(B),\qquad
 v(Z)=\Pi_Z(J(B+Z)\boxplus F).
\]

We use $W T^{10}\le N$. On both inputs \eqref{eq:boxrecovery}
gives error $\le T^{-4}$, since $h,o\le T^{-10}$.
In Lemma~\ref{res:sflshift} use $B_i+Z_i$ in place of $B$
and sum on the independent pairs $(B_i+Z_i,D_i)$.
In each coordinate
\[
 \Pr(B_i+Z_i+\widetilde D_i\ne B_i+Z'_i)
 \le W/N\le T^{-10}.
\]
By \eqref{eq:cellcontinuity} this replacement contributes
$O(T^{-7/2})$ per coordinate. Hence
\[
 d(J(B+Z)\boxplus\xi_W(D),J(B+Z')\boxplus\xi_W(D))
 \le 4d_0/T,
 \qquad \xi_W(D)=\mathop{\boxplus}_i\zeta_i(D_i).
\]
Each of the three lists of arguments is uniform on its box
independently of $D$.

Add $F$ last. Since $D$ is independent
of both $(B,Z)$ and $(B,Z')$, we may regroup at both ends,
apply \eqref{eq:boxrecovery} and cancel $F$. Thus
\begin{equation}\label{eq:vtranslate}
 v\preceq_{5d_0/T}\xi_W(R_n).
\end{equation}
Replacing $\xi_W(D)$ by $U(D)$, we apply \eqref{eq:modtransport}
directly, with wrap probability at most $W/Q_i$. This gives
$v\preceq_{5d_0/T}U$ without any realization on side $W$.
By \eqref{eq:cutsplit}, subtracting one on both sides gives,
for $w(Z)=[v(Z)-1]$,
\begin{equation}\label{eq:vstable}
 d(w(Z),w(Z'))\le5d_0/T .
\end{equation}

\paragraph{Size after subtraction.}
Use $W=\lfloor N/T^{10}\rfloor$ in this last comparison,
increasing the lower bound on $N$ so that $W$ satisfies the
size conditions for \eqref{eq:hidebottom}. Put
\[
 C=B+Z,\quad a=J(C+\widetilde D),\quad x=v(Z'),
 \quad H_0=U(Z),\quad L=H_0\boxplus F=H_0\boxplus U(C).
\]
The pair $(C,D)$ is independent of $Z$. In particular
$[a,H_0]=0$ and, by \eqref{eq:hidebottom} on the independent
coordinate pairs,
\[
 [a,L]=[a,U(C)]\le d_0 T^{-12}.
\]
From recovery and the same wrap estimate as before we have
\[
 d(a\boxplus F,x\boxplus F)\le T^{-3}=:\eta .
\]
Also $\|x\|,\|a\|\le T^{1/100}$, by projection and the
norm bounds on the functions.

Set $\lambda=T$, $P=H_0\boxplus\lambda F$. Then
$P\boxplus(\lambda-1)H_0=\lambda L$, whence
$[a,P]\le\lambda d_0 T^{-12}$. As in \eqref{eq:hidebottom},
independence of $B$ from $(Z,Z')$ gives
\begin{align*}
 [x,H_0]+\lambda\|F\|^2&=[x\boxplus F,P]\\
 &\le\lambda d_0T^{-12}+(\|F\|+\eta)\|P\|,\\
 [x,H_0]&\le\lambda d_0T^{-12}+\|H_0\|^2/(2\lambda)+
            \eta(\|H_0\|+\lambda\|F\|)\le T^{-9/10}.
\end{align*}
To test with an arbitrary centered flag $z$ fixed over $Z$,
put $P_1=(a\boxplus F)\boxplus H_0$ and $P_2=a\boxplus L$.
The expansion used in \eqref{eq:boxchange} gives
\[
 d(P_1,P_2)^2\le2[H_0,a\boxplus F]
 \le2([H_0,x]+\eta\|H_0\|).
\]
Here $[H_0,a]=[H_0,F]=0$. Since
$P_2=(a\boxplus U(C))\boxplus H_0$ by independence of $Z$
from $(C,D)$, $[P_2,z]=[H_0,z]$. Superadditivity gives
\[
 [x,z]=[x\boxplus F,z]\le[P_1,z]-[H_0,z]+\eta\|z\|
 \le T^{-2/5}\|z\|.
\]

Take $z=w(Z)$. Projection in the definition of subtraction
gives $\|w(Z)\|^2=[v(Z),w(Z)]-[H_0,w(Z)]$, and the last
pairing is nonnegative by the full-partition shear in
Section~\ref{sec:ratcut}. The same statements hold at $Z'$.
Using \eqref{eq:vstable} yields
\[
 \|w(Z)\|^2=\|w(Z')\|^2\le[x,w(Z')]
 \le T^{-2/5}\|w(Z)\|+5d_0 T^{-1}\|x\|.
\]
In particular $w_0=\|w(Z)\|$ satisfies
\[
 w_0^2\le T^{-2/5}w_0+5T^{-989/1000},\qquad
 w_0\le T^{-2/5}+\sqrt5\,T^{-989/2000}\le T^{-1/3^6}
\]
for large $T$. This proves the required bound in \eqref{eq:auxv}.

\subsection{Translation and the entropy pairing for the three flags}
\label{sec:polyshift}\label{part:150}
For the three Taylor filtrations of Section~\ref{sec:initial},
a shift along a common line passes through evaluation as the
sum of the shifts at the nodes. We use this identity to compare
the translated flags and to compute their pairing with the
full partition before subtraction.

\paragraph{Integral shifts along a line.}
Write $J$ for evaluation at a fixed point off the nodes.
\begin{lemma}[Evaluation along a common line]
Let\label{res:flshift} $H,H^-$ be opposite flags. Suppose the $z_v$ are
bounded integral flags parallel to this line, in the sense
that $[z_v,H]+[z_v,H^-]=0$ for each $v$. This holds in
particular on a uniform block when $H,H^-$ are its full
directions and the inputs are supported there, by
\eqref{eq:fullparallel}.

For bounded nondecreasing
integer-valued functions $c_v$ we have
\begin{align}
 J((z_v\boxplus c_v(H))_v)
 &=J(z)\boxplus\Big(\sum_v c_v\Big)(H),\label{eq:integralshift}\\
 [J(z),H]&=\sum_v[z_v,H].\label{eq:integralpair}
\end{align}
\end{lemma}
\begin{proof}
A constant shift $c$ at one node adds $c$ to the output.
Indeed take the radius there from $R_v$ to $R_v+c$ with
$R_v$ sufficiently large. The Taylor conditions are unchanged
and the degree allowance at weight $u+c$ is the old one at
$u$. This also works for leading coefficient evaluation at
infinity.

The following splitting argument also applies to real weights.
Write $H_{>a}=\lim_{b\downarrow a}H_b$. Opposition gives joint
weights $(h,-h)$, so $H_a$ and $H^-_{>-a}$ are complementary.
For a step $S$ the joint rank formula gives
\[
 -[\one_S,H]-[\one_S,H^-]
 =\int_{\R}\big(r(S)-r(S\cap H_a)-r(S\cap H^-_{>-a})\big)\dd a .
\]
Indeed the two tail integrals use opposite cuts.
The
integrand is nonnegative.
With $S=z_b$, integration in
$b$ gives $-[z,H]-[z,H^-]$, since the scalar terms cancel.
One can first clip $z$ to $[-M,M]$ and then let $M$
increase, using monotone convergence on the right and
the second moment bound on the left.

For a parallel input the integral vanishes. For $a'\uparrow a$
and $b'\uparrow b$ the change of the integrand is bounded by
\[
 3\big(r(z_{b'})-r(z_b)\big)+r(H_{a'})-r(H_a)
 +r(H^-_{>-a})-r(H^-_{>-a'}).
\]
Indeed intersection with a fixed step contracts rank distance.
This bound tends to zero, so a positive value would give a
positive integral on a rectangle immediately below $(a,b)$.
Thus for every $S=z_b$ and every $a$, taking also right limits in $a$,
\begin{align*}
 S&=(S\cap H_a)\oplus(S\cap H^-_{>-a})\\
  &=(S\cap H_{>a})\oplus(S\cap H^-_{-a}).
\end{align*}

Take a finite list of cuts giving the steps of the $c_v(H)$,
using strict cuts where necessary.
The projections onto
these upper spaces along the indicated complements are
nested, since the images decrease and the kernels increase.
Indeed for two such projections $P,Q$ with
$\operatorname{im}Q\subset\operatorname{im}P$ and
$\ker P\subset\ker Q$, one has $PQ=QP=Q$. The first
identity follows on the image of $Q$, the second from
$\operatorname{im}(1-P)=\ker P$. Each projection preserves
$S$ by the two decompositions above.

Write these projections as $1=P_0,P_1,\ldots,P_m=0$ in
decreasing order. Then $Q_i=P_{i-1}-P_i$ satisfies
\[
 Q_i^2=Q_i,\qquad Q_iQ_j=0\ (i\ne j),\qquad \sum_iQ_i=1 .
\]
Each $S$ is the direct sum of the $Q_i S$.
All Taylor conditions and evaluation act separately
on the bands, since their scalar matrices commute with
these projections.

The shifts are constant on each band,
proving \eqref{eq:integralshift}.
On each band of positive rank apply the mean formula for $J$
with ranks divided by the band rank. Multiply by that rank and
the value of a nondecreasing step function $f$ on the band.
Summation gives
\[
 [J(z),f(H)]=\sum_v[z_v,f(H)] .
\]
Approximating $H$ by such $f(H)$ in second moment gives
\eqref{eq:integralpair}.
\end{proof}

\paragraph{Real shifts in characteristic $P$.}
For real inputs parallel to the same line and numbers
$\alpha_v\ge0$, the residue evaluation satisfies
\begin{equation}\label{eq:reslineshift}
 \mathcal I_P((z_v\boxplus\alpha_v H)_v)
 =\mathcal I_P(z)\boxplus\Big(\sum_v\alpha_v\Big)H .
\end{equation}
In fact take $q=P^f$ and $D_f$ as after \eqref{eq:frobinterp}.
The steps of $qD_f z_v$ split as above. Apply
\eqref{eq:integralshift} at the inverse Frobenius images
of the nodes and evaluation point, with shifts
$qD_f(\alpha_v H)$. Divide by $q$.

The error of replacing
the input sums by $qD_f(z_v\boxplus\alpha_v H)$, in these
normalized units, is at most
\[
 \sum_v\Big(d(D_f z_v,z_v)+d(D_f(\alpha_v H),\alpha_v H)
       +d(D_f(z_v\boxplus\alpha_v H),z_v\boxplus\alpha_v H)\Big)
 \longrightarrow0
\]
by Lemma~\ref{lem:evlip} and contraction of addition.
The shifts on the output converge in the weight law of
$H$, proving \eqref{eq:reslineshift}. The same limit in
\eqref{eq:integralpair} gives the pairing identity with
$H$ and likewise with $H^-$.

\paragraph{Clipping the three inputs.}
Here the modulus in $Z=NE+\widetilde X$ is $N$.
Write $a_\infty=4$, $a_{-2}=a_{-1}=3$, so $a_v=5b_v$
in the notation of Lemma~\ref{lem:threeflags}.
Let $b$ denote the centered evaluation before subtraction,
so $u=[b-K]$, $K=5n$. At the nodes $0,1,2$, in this order, use
\[
 z_v=\lfloor\max(-R,\min(R,\varpi a_vY_v))\rfloor,\qquad
 b=J(z;\infty)^\circ/\varpi .
\]
Here the functions are applied to the weights.
Write
$E_z=\sum_v d(z_v/\varpi,a_vY_v)$.
We have $H(Z)\le d\log(3M)$ since the index is injective
and $|Z_i|\le M$ with $M\ge1$.
Thus $H(Z)\le\Theta^5$
after enlarging $\Theta$.

Each $Y_v$ is the flag of the
path of its nested observations, by \eqref{eq:pathsum}.
Its weight is Gaussian with
standard deviation at most $n\sqrt{H(Z)}$.
For
$\varpi\ge T$, $R\ge\varpi\Theta^8$ we therefore have
\[
 E_z\le 3/\varpi+
 3\max_v\|(|a_vY_v|-R/\varpi)_+\|_2\le 4/T .
\]
Here the last norm refers to the weight law. The exponential
Gaussian tail absorbs every fixed power of $T$ since
$\log T=O(\log\Theta)$. This also gives
$\|b\|,\|u\|\le 10n\sqrt{H(Z)}+4/T$ by contraction,
so $v_6\|u\|\le1$ for $T$ above a sufficiently large power
of $\Theta$.

For an independent $D$ of side $W$, $W T^{10}\le N$, put
$Z'=NE+\widetilde{(X+D\bmod N)}$. Write $F=U(D)$.
Then
\begin{equation}\label{eq:polyshift}
 d(Y_v(Z)\boxplus nF,Y_v(Z')\boxplus nF)\le T^{-2}.
\end{equation}
Outside the event of a wrap, of probability at most
$dW/N\le dT^{-10}$, we have
\[
 J_{v,i}Z'=J_{v,i}Z+J_{v,i}\widetilde D.
\]
Put $A=(J_{v,i}Z,D)$ and $A'=(J_{v,i}Z',D)$. On the
complement of the exceptional event each determines the other.
Both ranges have cardinality at most $\exp(H(Z)+H(D))$.
Indeed the underlying pairs $(Z,D)$ and $(Z',D)$ are uniform
on the same product, since addition modulo $N$ preserves the
conditional law given $D$. Passing to their respective images
cannot increase the number of values. Recording the event
and then the missing value on it gives
\[
 \max\{H(A\mid A'),H(A'\mid A)\}
 \le e_{\rm bin}(dT^{-10})+dT^{-10}(H(Z)+H(D)).
\]

By \eqref{observation} the squared distances to the joint
observation $U(A,A')$ are the two conditional entropies.
The triangle inequality thus bounds the distance between
$U(A)$ and $U(A')$ by
\[
 2\sqrt{e_{\rm bin}(dT^{-10})+dT^{-10}(H(Z)+H(D))}.
\]
On each side the sum of these flags is the sum of the
$J_{v,i}$ observations plus $nF$, by independence of $D$
and the corresponding input. Sum the errors over $i<n$
and use $H(D)\le H(Z)$ to prove \eqref{eq:polyshift}.

Use the integral flags
\[
 l_v=\lfloor\max(-R,\min(R,\varpi a_v nF))\rfloor,\qquad
 E_l=\sum_v d(l_v/\varpi,a_v nF)\le 4/T
\]
by $H(D)\le H(Z)$.
In \eqref{eq:polyshift} multiply by
$a_v\varpi$ and replace the two sides by
$z_v(Z)\boxplus l_v$ and $z_v(Z')\boxplus l_v$.
By contraction of addition, the sum of the three distances
after division by $\varpi$ is at most
$10T^{-2}+2E_z+2E_l$.

Here $Z'$ has the law of $Z$.
Evaluate these integral lists at infinity using nodes $0,1,2$.
By \eqref{eq:evindep} below, applicable since $D$ is independent
of either input separately, the normalized centered evaluations
are
\[
 b(Z)\boxplus J(l)^\circ/\varpi,\qquad
 b(Z')\boxplus J(l)^\circ/\varpi .
\]
The same distance bound holds by Lemma~\ref{lem:evlip}
and contraction of centering. By Lemma~\ref{res:flshift}
with zero original inputs, $J(l)$ is the sum of the three
functions of $F$. Thus $d(J(l)^\circ/\varpi,10nF)\le E_l$.
We have proved
\[
 b\preceq_{10T^{-2}+2E_z+4E_l}10nU,\qquad
 10T^{-2}+2E_z+4E_l\le10T^{-2}+24/T.
\]
Subtract $K$ on both sides to get $u\preceq_{v_6} K U$.

For the entropy calculation use the full flag
$\mathcal I=U(Z)$. Every input is fixed over $Z$ and
$m(\mathcal I)=0$. Therefore by \eqref{eq:integralpair},
\begin{align}
 [b,\mathcal I]&=\sum_v [z_v/\varpi,\mathcal I]\notag\\
 &\le \sum_v a_v[Y_v,\mathcal I]+E_z\sqrt{H(Z)}\notag\\
 &=5\sum_v b_v\sum_{i<n}H(J_{v,i}Z)+E_z\sqrt{H(Z)}\notag\\
 &\le K H(Z)+5\kappa B_n c_a+5n(\log(4d)+4)
       +\frac4T\sqrt{H(Z)} .
 \label{eq:polyent}
\end{align}
Indeed, each $J_{v,i}Z$ is a function of $Z$. In the nested
path of \eqref{eq:pathsum} adjoin $Z$ as the last observation
with coefficient zero. Polarization with $U(Z)$ gives
\[
 [Y_v,\mathcal I]=\sum_{i<n}[U(J_{v,i}Z),U(Z)]
 =\sum_{i<n}H(J_{v,i}Z)
\]
by \eqref{observation}. The last bound uses
Lemma~\ref{lem:threeflags}. To deduce \eqref{eq:topflags}
it suffices to prove
\begin{equation}\label{eq:polyrecover}
 d(b,u\boxplus K\mathcal I)\le v_6 .
\end{equation}
Indeed the latter sum has pairing $[u,\mathcal I]+KH(Z)$
with $\mathcal I$. The term $(v_6+4/T)\sqrt{H(Z)}$ is at
most one after enlarging the scale exponent. It fits within
the extra $10n(\log(4d)+4)$ of \eqref{eq:topflags}.

\paragraph{Recovery from a faithful translation.}
\begin{lemma}[Recovery by an injective translation]
Fix\label{res:sflfaith} $K,\delta\ge0$. Let $Z$ index an entire uniform block, let $\iota$ inject its
index set into a finite abelian group $G$, and take a fresh
uniform $A\in G$. If $b$ is fixed over $Z$ and $\sigma$
is the substitution $A\mapsto A+\iota(Z)$, then
\begin{align}
 d(\sigma(KU(A)\boxplus b),KU(A)\boxplus b)&\le\delta
 \quad\Longrightarrow\notag\\
 d(b,[b-K]\boxplus K U(Z))&\le4\delta .
 \label{eq:faithful}
\end{align}
\end{lemma}
\begin{proof}
Indeed $w=b\boxplus K U_Z^-$ is supported on the $Z$ block.
Using the full opposite on the joint block gives
\[
 w=(KU(A)\boxplus b)\boxplus K U_{A,Z}^- .
\]
The joint opposite splits on the product and is unchanged
under internal permutations. Thus $d(w,\sigma w)\le\delta$.

We show that every finite permutation fixing $Z$ moves $w$
by at most $4\delta$.
By moving its other coordinates off $A$
via an external swap fixing $w$, we may write it as
$L\mapsto g_Z L$ for a disjoint finite block $L$.

Extend $g_Z$ to $f\colon G\to\operatorname{Sym}(L)$ by
$f(\iota(Z))=g_Z$ and the identity elsewhere, writing $L$
also for its index set.
Adjoin independent uniform permutations
$P_h\in\operatorname{Sym}(L)$ for $h\in G$.
Consider the changes
\[
 \beta\colon P_h\mapsto P_h f(h-A),\qquad
 \pi\colon L\mapsto P_A L .
\]
Both fix $w$ since they act on the independent coordinates
only. In the convention of composition from right to left set
$\gamma=\sigma\beta\sigma^{-1}$. Its effect is
$P_h\mapsto P_h f(h-A+\iota(Z))$, fixing $A,Z,L$. Hence
\[
 d(w,\gamma w)\le d(w,\sigma w)+d(w,\sigma^{-1}w)\le2\delta.
\]
Applying in succession
$\gamma,\pi,\gamma^{-1},\pi^{-1}$ restores every $P_h$
and acts on $L$ by $P_A^{-1}P_A f(\iota(Z))=g_Z$.

For isometries $g,h$ one has
$d(w,ghw)\le d(w,gw)+d(w,hw)$, and inversion preserves
displacement. The two occurrences of $\gamma^{\pm1}$ therefore
give a total bound $4\delta$. For a finite subgroup of
the stabilizer let $p$ be the projection of $w$ onto its
fixed set. The orbit mean is fixed
by uniqueness and minimizes the mean squared distance, which
on the fixed set equals the squared distance to $w$. Thus
the mean equals $p$ and $d(w,p)\le4\delta$ by comparison
with the mean squared distance at $w$.
For an increasing exhaustion by finite subgroups write $p_j$
for the projections. For $i\le j$,
\[
 d(p_i,p_j)^2\le d(w,p_j)^2-d(w,p_i)^2 .
\]
Thus $p_j$ converges to the projection onto the intersection
of the fixed sets, giving $d(w,\Pi_Z w)\le4\delta$.
Translate by $K U(Z)$ and cancel
the opposite to get \eqref{eq:faithful}.
\end{proof}

\paragraph{Evaluation of sums on independent blocks.}
\begin{lemma}[Evaluation on independent blocks]
For\label{res:sfleval} bounded integral initial flags $x_s,y_s$ in the rational
model on two independent blocks and a common off-node
evaluation point, write $L$
for interpolation followed by evaluation. Then
\begin{equation}\label{eq:evindep}
 L((x_s\boxplus y_s)_s)=L(x)\boxplus L(y).
\end{equation}
This applies before centering and hence also after centering.
\end{lemma}
\begin{proof}
For the coefficient spaces $S=V_e(x)$ and $D=V_f(y)$,
$e,f\ge1$, compute on the arrays $S*D$ of
Section~\ref{sec:prodwords}.

Evaluation in both variables
has image
\[
               (\operatorname{ev}S)\cap(\operatorname{ev}D).
\]
Indeed evaluating columns first has kernel
$(S\cap\ker\operatorname{ev})*D$, and image contained in
$(\operatorname{ev}S)*D$.
By \eqref{eq:indprod} the rank of the image is
\[
 r(S)r(D)-r(S\cap\ker\operatorname{ev})r(D)
 =r(\operatorname{ev}S)r(D).
\]
This equals the rank of $(\operatorname{ev}S)*D$, proving
equality. Applying the same kernel calculation in the second
variable gives $(\operatorname{ev}S)*(\operatorname{ev}D)$,
which on a single coordinate is the asserted intersection.
For flags supported on disjoint blocks this rank calculation
extends from words by approximation.

At continuity levels
approximate steps in rank, moving the extra coordinates in the two
approximations apart by permutations off their respective
blocks.
For other levels take monotone limits of continuity
steps.

All the conditions defining a fixed coefficient space
are finite matrix conditions, continuous in the rank metric
by the sum of the input rank errors with multiplicities.

Restrict the bivariate polynomial to the diagonal. Its degree
is $<e+f-1$, and at $s$ its Taylor coefficient of order $j$
belongs to
\[
 \sum_{i+k=j}(x_s)_{R_s-i}\cap(y_s)_{R'_s-k}
 \ \subseteq\ (x_s\boxplus y_s)_{R_s+R'_s-j}.
\]
At infinity use the leading coefficient in the prescribed
degree, which likewise restricts to the joint evaluation.
Thus the output at weight
$(R_\Sigma+1-e)+(R'_\Sigma+1-f)$ contains the intersection
of the two corresponding steps. Summing these inclusions
gives containment of the right side of \eqref{eq:evindep}
in the left. The means agree by the interpolation sum rule.
Since the integral weights are bounded, the difference of
the means is a finite sum of nonnegative step rank differences.
Each difference vanishes, so strictness of rank gives equality
of every pair of steps.
\end{proof}

\subsection{Taylor transformations on separated sides}\label{sec:taylorlarge}\label{part:151}
We choose the coefficient moduli so that the terms of higher
degree in a Taylor expansion rarely cause a wrap. This transfers
the translation estimates of Section~\ref{sec:polyshift} to the
large box. A second choice of mesh recovers the full partition
from its low and high binary digits.

Take a depth $h$, with $h\log Y_{\rm sc}\le T^{1/10000}$
and $h\le\Theta^4$.
We use the notation of
Section~\ref{sec:smallcell}, at precision $T'=T^{40}$,
with $e\le T^{-100}$ and $\tau=(e/T')^4$.
Here $e$ is a fixed inverse power of $T$.

Choose
$\varpi\ge T^{30}$ and take $G\ge\max(\varpi T^{100},t/e)$,
$t=(T')^6$, large enough for all the individual approximation
bounds, a fixed
power of $\beta T$ for $\varpi\le\beta T$.
Require $\Lambda\ge G^{1000}$.

In particular
$(G/e)^{20}\le G^{40}$ and, for $\beta\le G$,
$(\beta G_*)^{40}\le G^{360}$ with $G_*=(Gt/e)^4$.
The powers can be chosen
in this order since the individual construction uses bounds
independent of the final prime mass.

Use dyadic sides $Q_i$, repeated in every family, with
\[
 T^{1/2000}\le\log Q_i\le T^{1/1000}/2,\qquad
 Q_i\ge T^{100}\tau^{-2}
 \left(Y_{\rm sc}^{h}+ 6^{2n}M+
 \sum_{j>i}\binom ji 3^{j-i}Q_j\right).
\]
Also impose the lower bounds for the scalar constructions.
These conditions are compatible for large $T$. Starting
at $i=n$ one needs total logarithmic increase
$O((n+1)(n+\log M+\log T+h\log Y_{\rm sc}
+(h+1)\log(\beta T)))$, with the fixed powers of the
construction included in the constant. Here and below
$\log(\beta T),\log Y_{\rm sc}=O(\log x)$ and $T$ dominates
the requisite fixed powers of $\Theta$.

Let $B$ be uniform on this box and independent of $Z$.
At $v=-2,-1$ use the Taylor change
\[
 C_{v,i}(B)=
 \left(\widetilde B_i+\sum_{j>i}\binom ji v^{j-i}
                          \widetilde B_j\right)\bmod Q_i
\]
in each family. At infinity use $C_{\infty,i}=B_{n-i}$ with
side $Q_{n-i}$. Each list is jointly uniform, by back
substitution. Take the same rectangle of depth $h$ and
interval $\mathcal J$ on every side, with individual
realizations $J_i$. Set
\[
 D_v(B)=\mathop{\boxplus}_{\text{families},i}
          (n-i)J_i(C_{v,i}(B)),
 \qquad D(B)=\mathop{\boxplus}_{\text{families},i}J_i(B_i),
\]
using $J_{n-i}$ in the first formula at infinity.
\begin{lemma}[Translation of the Taylor coefficients]
For\label{res:fltaylor} the separated sides $Q_i$ and rectangle realizations above,
let $B$ be uniform and independent of the degree $n$ input $Z$
of Section~\ref{sec:initial}. For $v=\infty,-2,-1$ and the action
$B\mapsto B+Z$ one has
\begin{equation}\label{eq:taylorle}
 D_v\preceq_{T^{-10}} Y_v .
\end{equation}

\end{lemma}
\begin{proof}
First, \eqref{eq:modtransport} also holds for a possibly
nonuniform finite random variable $c$ of a uniform index set of
entropy $\le T'$.
The proof of \eqref{eq:twicereduce} uses
only the Gaussian law of the partition path and its height
bound, both valid for partitions.

For the shear, $D-k(c)$
is uniform independently of $c$ and of $E'$ even jointly,
and $U_P(D,c)=U_P(D-k(c),c)$ by equality of partitions.
The extra $c$ term adds independently in both calculations.
Here, as in \eqref{eq:modtransport}, we require $X'$ independent
of $c$ and no independence of $X$ from $X'$.

For $l<n$ let $c=J_{v,l}Z$ be the list of coefficients
through degree $l$ in all families at $v$. The underlying
uniform index $Z$ satisfies
\[
 H(c)\le H(Z)\le d\log(2M+1)\le T'
\]
by Section~\ref{sec:initial} and $\log M\le\Theta^2$.
In each family and for $i\le l$,
outside wraps at an input or the output,
\[
 \widetilde{C_{v,i}(B+Z)}=\widetilde{C_{v,i}(B)}+k_{v,i}(c)
 \qquad(k_{v,i}(c)\in\Z).
\]
For each family the sum of the absolute values of the output
increments, before reduction, is at most
\[
 M\sum_{j=0}^n\sum_{i=0}^j\binom ji |v|^{j-i}
 \le M\sum_{j=0}^n3^j\le 6^n M\qquad(n\ge1)
\]
at either finite point, and at most $(n+1)M$ at infinity.
Conditional on $Z$, each input and each unshifted output is
uniform on its side. Summing over all families gives
\[
 \Pr(\text{a wrap at an input or at the output})
 \le \frac{(d+\kappa 6^n)M}{\min_i Q_i}<\frac{\tau}{4},
\]
since $\min_i Q_i\ge T^{100}\tau^{-2}6^{2n}M$ and $\kappa\le d\le T$.

First put $\widehat C_i=C_{v,i}(B)+k_{v,i}(c)$ modulo
the corresponding side. Its representative agrees with the
integer sum off the output wraps above. Thus
\eqref{eq:modtransport} applies with $m=1$, $X=\widehat C_i$,
$X'=C_{v,i}(B)$. Conditional on $c$, any choice of one of
these two variables at each position has the same uniform
product law. In particular the remaining entries are jointly
independent of $(c,C_{v,i}(B),\widehat C_i)$.

Hence
addition of all remaining terms preserves the distance by
\eqref{eq:disjointmetric} and \eqref{eq:disjointassoc}.
Replacing the exact modular shifts by the actual transformed
entries contributes at most $16e$ per entry by \eqref{eq:modtransport}
with constant index, since both lists are uniform and raw
wraps have probability $<\tau/4$.

Indeed the actual list has the uniform product law since
$B+Z$ is uniform conditionally on $Z$. Compare these two lists
in a fixed order by contraction, adding $U(c)$ last.
Summing over $l$ by Lemma~\ref{res:sflrules} gives
\[
 32e\kappa\sum_{l=0}^{n-1}(l+1)=16e\,n d\le T^{-10},
 \qquad \sum_{l=0}^{n-1}\one_{i\le l}=n-i .
\]
This proves \eqref{eq:taylorle}.
\end{proof}

\paragraph{Rational approximations and reductions.}
Let $b_B$ denote the centered evaluation on the data
$\varpi a_v D_v$, in the order $\infty,-2,-1$ at
$0,1,2$, evaluated at infinity. Clip each input to
$[-R',R']$, $\varpi G^2\le R'\le G^4$, with $R'$ integral,
then round down. Divide the centered result by $\varpi$.
Write $D_v^P,V^P$ for the corresponding
$B_v(\one_{\mathcal J}),V(\one_{\mathcal J})$ of
Section~\ref{sec:higheval} at the auxiliary prime $P$,
using the full periods coupling on each original coordinate.

Use also a sum $J(B)$ of realizations of arbitrary decreasing
arrays bounded by one of depth $h$ on the original coordinates,
and write $J^P$ for the sum of the corresponding residue
arrays.
Denote the evaluation on the exact data
$\varpi a_v D_v^P$ by $W^P$.

For $x=D,J,b_B$ let $x_P$ denote $V^P,J^P,W^P/\varpi$,
respectively. For each $x$ we construct a single centered
rational approximant $x'$ independent of $P$ such that
\[
 R(x'),\operatorname{ht}(x')\le G^{12},\qquad
 d(x,x')\le T^{-12},\qquad d(\overline{x'}_P,x_P)\le T^{-12}.
\]
The last bound holds outside a common set of weight $<1/10$.

Besides the individual exceptions in \eqref{eq:scalarname},
we must account for the reduction of the Taylor coefficients.
Apart from the failure of the original full periods coupling,
whose probability is at most $dY_{\rm sc}^h/\min Q_i$,
the only discrepancy comes from reducing the Taylor sums
modulo $Q_i$ before reduction modulo $P^h$.

Conditional on
the higher coordinates this contributes at most
$\sum_{j>i}\binom ji 3^{j-i}Q_j/Q_i$ at entry $i$.
For each finite basis the sum over all $d$ entries is
$\le dT^{-100}\tau^2$. At infinity there is no such error.
Including the original coupling, the union over all three
bases has failure probability $\le3dT^{-100}\tau^2<\tau$.
The residue tuple is uniform in each Taylor basis, since
the finite changes are unitriangular and the change at infinity
is a permutation. We use this single coupling for all lists.
There are at most $5d$ applications of \eqref{eq:scalarname},
excluding weight at most $5de$. No independence between
different bases is required.

For each entry choose the rational approximant in the
definition of a realization. Its reduction has error at most
$2e$ against the prescribed array, by contraction.
Round these approximants by \eqref{rounding} on a common mesh
of spacing $T^{-50}$. This adds at most $2T^{-50}$ to either
error. Form each sum in a fixed order, repeating an entry
according to its multiplicity. There are at most $(3n+2)d<T$
terms over the five sums.

For each partial sum $S$ before centering, \eqref{eq:arithbox} gives
\[
 R(S)\le2TG,\qquad \operatorname{ht}(S)\le G^3,\qquad
 \Delta\operatorname{ht}\le192TG\log(4T^{51}G)
\]
where the last bound is the additional height per addition.
For an addition let $E_P$ be the defect in \eqref{eq:arithbox}.
By the distance bound following that formula, the weight
excluded for error $>T^{-40}$ is at most
\[
 8(2TG)T^{80}\Lambda^{-1}\sum_P E_P\log P
 \le 16T^{81}G^4/\Lambda\le G^8/\Lambda .
\]
All intermediate sums stay on the same mesh. By contraction
at every addition and then at centering, the two errors are
bounded by
\[
 T(2e+2T^{-50}+T^{-40})\le T^{-35}.
\]
Centering preserves height and gives radius $\le4TG$.

Multiply the Taylor approximants by $\varpi a_v$, then
round down to integers.
Their radii are below $R'$.
By contraction of clipping and the unit rounding error,
the normalized distance to the actual clipped inputs is
at most $4T^{-35}+2/\varpi$.

The same estimate holds at
good primes against the exact local inputs without clipping.
To bound height after rounding, choose a translated unit
mesh of no larger height and translate its values to integers.

This changes each error bound by at most $2/\varpi$.
Evaluation at infinity can be put at zero with nodes
$-2,-3,-6$ by $t\mapsto6/(t-3)$.
Thus \eqref{eq:bandheight}
with reference zero bounds the height before division by
$12\varpi G^3+O(G^8+G^4\log G)\le G^{10}$.

The radius after centering is $\le6G^4$.
By \eqref{eq:evdefect} and \eqref{eq:evweighted}, with
$n_0\le 10G^4$, the weight excluded for an unscaled evaluation
error $>T^{-20}$ is bounded by
\[
 \frac{4n_0 T^{40}}{\Lambda}\sum_P(\log P)\Delta_P
 \ll_M\frac{T^{40}G^{16}\log G}{\Lambda}
 \le\frac{G^{30}}{\Lambda}.
\]
Thus the total excluded weight is at most
$5de+(TG^8+G^{30})/\Lambda<1/10$.

The changes of variable are invertible at
$P\ge7$.
Contraction of evaluation and centering now
gives the stated bounds.
This proof also gives
\begin{equation}\label{eq:btaylor}
 b_B\preceq_{T^{-1/2}} b .
\end{equation}
Indeed, after dividing by $\varpi$, clipping and rounding
on the large side contribute at most $T^{-15}$ per input by
comparison with the bounded approximants.
On the small
side they contribute at most $4/T$ per input by Section~\ref{sec:polyshift}.

Multiply the comparison of Lemma~\ref{res:fltaylor} by $a_v$,
allowing twice these errors.
On each side the two clipped integral lists are
on independent blocks, since $B+Z$ is independent of $Z$.
Apply Lemma~\ref{res:sfleval} followed by contraction for evaluation
on the two lists of sums.

Center and divide by $\varpi$.
The sum of the three errors is at most $T^{-1/2}$ for large $T$.

\paragraph{Recovery on a dyadic group.}
For this paragraph alone use a second mesh with first
endpoint $10\varpi$ and one cell interval
$\mathcal J=(10\varpi,20\varpi(1-2/T)]$, subdividing it
into equal logarithmic cells to meet the mesh bound.
Use
\[
 h=\lceil\log_2(4MT^{20})\rceil,\qquad R_0=2^h.
\]
The new depth meets the size requirements above by
$\log M\le\Theta^2$ and $\log T=O(\log\Theta)$.
In the proof of \eqref{eq:highonly} take $p=2$, $m=h$,
$S=Q_i$, with scalar depth $h$ in place of the number
of layers $n$ there.

Use $e=t^{-c-6}$ as in the two
triangular changes.
With $t=(T')^6$ the ratio of endpoints is
$\le2(1-1/t)$.
To check the absolute size, write
$h_{\rm sc}$ for $h$ in the scale choice of
Section~\ref{sec:primes}.
Taking $B\ge6000$ in the
lower bound for the first endpoint there gives
\[
 \beta=10\varpi=4H'\ge h_{\rm sc}T^{-2}
       \ge(T')^{6000}=t^{1000}.
\]

The condition $\Lambda\ge(\beta G_*)^{40}$ used in
\eqref{eq:ordreturn} imposes only a fixed power of $\beta T'$
since $G_*=(Gt/e)^4$. The lower bound on
$B_0=S/s^m$ in that proof holds since
\[
 (3h+3)\log s+h\log(2Y_{\rm sc})
       +C_{\rm side}\log(10\varpi t)=o(T^{1/2000}) .
\]
Thus $\log S=\log Q_i\ge T^{1/2000}$ dominates the left side.
This is the only use of the lower bound on $\log S$ in the two
triangular changes. The upper bound $\log S\le T'$ still holds.

For the uniform coordinate $B_i$ put
$H_i=\lfloor\widetilde B_i/R_0\rfloor$. With $J_i$ the
realization of the rectangle,
\[
 [J_i,U(H_i)]\le1/T',\qquad
 \|J_i\|^2,\ [J_i,U(B_i)]
   =h\log(2(1-2/T))+O(T^{-5})
\]
where the last estimate applies to both quantities. This is
the same full periods comparison as in \eqref{eq:cellmoments},
now with $P^h/Q_i$ smaller than every fixed inverse power of
$T$. Since the sides are dyadic and
$h\log2=o(T^{1/2000})\le\log Q_i$ for large $T$, we have
$R_0\mid Q_i$. Hence $H(H_i)=H(B_i)-h\log2$ and
$[U(H_i),U(B_i)]=H(H_i)$. Put $V=U(H_i)$ and $F=U(B_i)$.
Superadditivity gives
\[
 \begin{aligned}
 d(J_i\boxplus V,F)^2
 &\le \|J_i\|^2+\|V\|^2+2[J_i,V]+\|F\|^2
           -2[J_i,F]-2[V,F]\\
 &=h\log2+\|J_i\|^2-2[J_i,F]+2[J_i,V].
 \end{aligned}
\]
Consequently
\[
 d(J_i\boxplus U(H_i),U(B_i))^2
 \le h\log2-h\log(2(1-2/T))+2/T'+O(T^{-5}).
\]
By independence the squared distances add, so for $H=(H_i)$
we obtain
\[
 d(D(B)\boxplus U(H),U(B))^2
 \le d\big(-h\log(1-2/T)+2/T'+O(T^{-5})\big)\ll dh/T .
\]

The reduction estimates above and \eqref{eq:higheval} give
\[
 d(b_B,K D(B))\le
 (2K+4)T^{-12}+\varpi^{-1}
 \sqrt{\kappa(n+1)n^2 h\log Y_{\rm sc}}\le T^{-9}.
\]
Indeed apply the constant-index case of \eqref{eq:twicereduce}
to the two rational approximants, scaling that of $D$ by $K$.
Take size $G^{14}$ and precision $T^{-14}$, so that
$14T^{-14}\le T^{-12}$ and $(G^{14}T^{14})^{20}\le\Lambda$.
The additional exceptional weight is at most $3T^{-14}$.
At a common good prime the two global replacements and two
local replacements contribute at most $2(K+1)T^{-12}$.
Thus $K D(B)\preceq_{2T^{-1/2}} b$
by \eqref{eq:btaylor}.

The joint high part $H$ changes under translation
by $Z$ with probability $\le dM/R_0=:p_0$, since a change
in a coordinate requires crossing a multiple of $R_0$.
Writing $H^+$ for the translated high part, we have
\[
 Kd(U(H),U(H^+))\le
 2K\sqrt{e_{\rm bin}(p_0)+p_0 H(B)}\le T^{-4}
\]
by comparison with the joint observation, since
$p_0\le d/(4T^{20})$ and $H(B)\le T^{1/100}$.
Thus $KU(H)\preceq_{T^{-4}}0$. Adding the two comparisons
and replacing both endpoints incurs total error
$2T^{-1/2}+T^{-4}+O(K\sqrt{dh/T})$, giving
\[
                KU(B)\preceq_{T^{-1/3}}b ,
\]
since $K\sqrt{dh}=o(T^{1/6})$.
Write $B$ as the independent
pair of its low digits $A$ modulo $R_0$ and $H$.
Replacing
the translated high part by the original high part contributes
at most $T^{-4}$ again.
Now $H$ is independent of $(A,Z)$,
so its contribution cancels isometrically by
\eqref{eq:disjointmetric}.

The remaining translation is
$A\mapsto A+Z\bmod R_0$, with $Z\bmod R_0$ injective by
$R_0>2M$.
Lemma~\ref{res:sflfaith} proves
\[
 d(b,u\boxplus K\mathcal I)\le8T^{-1/3}\le v_6 .
\]
This proves \eqref{eq:polyrecover} and hence \eqref{eq:topflags}.

\paragraph{Comparison after subtraction on the original mesh.}
Return to $h=n$, using the entire interval from
$H'\exp(\eta\lfloor\log\epsilon/\eta\rfloor)$ to
$H'\exp(\eta\lceil\log2/\eta\rceil)$ for $\mathcal J$.
In this paragraph take $J$ to be the sum on the original
coordinates with array $R_n$. Use the very same separated
sides for the definition of $v$. We prove
\begin{equation}\label{eq:largecontact}
 \xi'=[b_B-K]\preceq_{T^{-1/2}}u,\qquad
 [\xi',J]\ge5\kappa B_n(c_a-\epsilon/2)-1 .
\end{equation}
The first assertion follows from \eqref{eq:btaylor} and
\eqref{eq:cutsplit}. We give details for the second, since
the uniform random variable $B$ need not decompose exactly as the
residue tuple and an independent quotient.

Use $\Lambda\ge G^{20000}$ by increasing the fixed power
in the prime mass. At a prime of simultaneous approximation
write $E$ for the coupled residue tuple, and set
\[
 Y=W^P/\varpi\boxplus K U_{B,P}^-,
 \qquad x=\Pi_B Y .
\]
Here the opposite is on the original block $B$ in the residue
model. We first check that
\begin{equation}\label{eq:approxproj}
              [\xi',J]\ge[x,J^P]-T^{-2}.
\end{equation}
Approximate the negative path on $B$ as in \eqref{eq:ordopp}
with mesh $T^{-30}$ and radius $G$, multiplying afterwards
by $K$.
The fourth moment bound gives error $<T^{-20}$
also after reduction, since $H(B)\le T^{1/100}$.

Combine with the approximant to $b_B$ by the two-summand
calculation following \eqref{eq:retainres}, using size
$G^{14}$ and precision $T^{-12}$.
The new radius and
height are $\le G^{28}$ and the errors globally and against
$Y$ locally are $\le 6T^{-12}$ off additional weight
$T^{-12}$.

Apply \eqref{eq:bothproj} with observation $B$,
size $G^{64}$, $\delta=\sigma=T^{-10}$ and
$\lceil G^{60}\rceil$ translates.
Indeed the two errors in \eqref{eq:bothproj} beyond $\delta$
are at most $2G^{-2}T^5$, and the new height is bounded by
\[
 G^{28}+400\lambda\lceil G^{60}\rceil(G^{28}+1)\log(G^{64})
 \le G^{95}.
\]
Here $\lambda$ is the fixed height constant and
$(G^{64})^{140}\le\Lambda$. This gives a rational flag
of radius and height $\le G^{95}$ approximating $\xi'$ and
after reduction $x$ within $3T^{-10}$, off additional weight
$2T^{-10}$.

Denote the resulting approximant by $u_0$ and the one for
$J$ by $j_0$. In the constant-index case of
\eqref{eq:twicereduce} use size $G^{96}$ and precision $T^{-10}$.
Indeed $(G^{96}T^{10})^{20}\le\Lambda$, and
the combined exceptional weight is less than one.
At a common good prime put $D_0=d(u_0,j_0)$ and
$D_P=d(\bar u_{0,P},\bar j_{0,P})$. Then
\[
 0\le D_0-D_P\le14T^{-10},\qquad
 [u_0,j_0]=[\bar u_{0,P},\bar j_{0,P}]
                 -\tfrac12(D_0-D_P)(D_0+D_P).
\]
Here reduction preserves norms. By \eqref{eq:digitpair},
contraction and $H(B)\le T^{1/100}$, the norms of the flags
being compared are $\le T$. Hence $D_0+D_P\le4T$, and
\[
 [x,J^P]-[\xi',J]\le
 28T^{-9}+2T(3T^{-10}+T^{-12})\le40T^{-9}.
\]
This proves \eqref{eq:approxproj}.

For each triangular test $Z_U$ used in \eqref{eq:localcontact}
the array comparison can be applied to $x$ even though $x$
is fixed over $B$.
Indeed in \eqref{eq:arraycompare} take
the fresh $D$ independent of $(B,E)$ on extra coordinates.

Conditionally on $(B,E)$, both $D$ and $F=E-D$ are
uniform. Moreover $(D,E)$ and $(D,F)$ each have product law.
Consequently $[x,X(D)]=[x,Y(F)]=[x,U(D)]=0$ in the notation
of \eqref{eq:arraycompare}. For the last cancellation put
$W(D)=X(D)\boxplus cU(D)$. Since $D$ is independent of
the \emph{pair} $(B,E)$, \eqref{eq:resind} gives
\[
 [W(D),x]=[W(D),Y(E)]=[W(D),x\boxplus Y(E)]=0.
\]
Indeed refine $(B,E)$ to a uniform block before adjoining $D$.
Thus Lemma~\ref{lem:orth} gives
$[x,Y(E)\boxplus W(D)]=[x,Y(E)]$. The same proof applies
after any fixed invertible change of Taylor basis.

We justify the initial projection inequality with one error
for the whole list of tests.
Take the disjoint sets $U$
where $h(\mu/L)>0$ in the notation of Lemma~\ref{lem:floorint},
partitioned by the triples of floors, with
$\epsilon L/2\le\mu\le L$, $L=5\varpi$.

There are
$O(1/\epsilon)$ such sets since each floor is monotone.
Each $Z_U$ is within $T^{-20}$ of $\Pi_B Z_U$.
Indeed
every permutation fixing $B$ takes $E$ to a copy disagreeing
with it with probability $\le2dY_{\rm sc}^n/\min Q_i$.

Put $\rho=2dY_{\rm sc}^n/\min_i Q_i$. An invertible change of
basis preserves equality of tuples. Hence for every such
permutation $\pi$, Lemma~\ref{res:intcontinuity} gives
\[
 d(\pi Z_U,Z_U)\le
 4d\sqrt{3\rho^{3/4}+\rho n\log Y_{\rm sc}}\le T^{-20},
\]
since $\rho\le2dT^{-100}\tau^2$. The closed ball of this
radius about $Z_U$ contains the orbit and hence its closed
convex hull, including $\Pi_B Z_U$. The bound is uniform in $U$.
Consequently
\[
 [x,Z_U]\ge[Y,Z_U]-2T^{-19}
 \ge [W^P/\varpi,Z_U]-K m(Z_U)-2T^{-19},
\]
where $m(Z_U)$ denotes the total function integral.
Indeed $[x,\Pi_B Z_U]\ge[Y,\Pi_B Z_U]$ by the projection
inequality applied to $t\Pi_B Z_U$ and division by $2t$
as $t\to\infty$. Replacing $\Pi_B Z_U$ by $Z_U$ on both
sides contributes at most $(\|x\|+\|Y\|)T^{-20}\le2T^{-19}$.
The second inequality uses superadditivity and
\eqref{eq:fixedpos} on the actual placement of $B$.

For omitted pieces, positivity against $x$ follows directly
from \eqref{eq:fixedpos}. Thus the integration and enlargement
of tests following \eqref{eq:arraycompare} give
\[
 [x,J^P]\ge 5\kappa B_n(c_a-\epsilon/2)-O(T^{-19}/\epsilon).
\]
Together with \eqref{eq:approxproj} this proves
\eqref{eq:largecontact}. Finally $\|\xi'\|\le\|b_B\|$ by
contraction of subtraction and $[0-K]=0$. The norms of
$b_B$ and $J$ are bounded by a fixed power of $\Theta$
by reduction at a good prime, using \eqref{eq:digitpair}
on $\mathcal J$ of logarithmic length $O(1+|\log\epsilon|)$.
This supplies the norm bounds in Section~\ref{sec:flagcompare}.

\subsection{Projection for a change of the smaller side}\label{sec:smallproj}\label{part:152}
We prove the scalar projection formula underlying the recursion
\eqref{eq:thinflags}. The moment estimates in
Section~\ref{sec:smallcell} give the pairings on each side.
We then compare the two projections by the midpoint inequality.

Take two smaller sides $Q,W$ as in Section~\ref{sec:smallcell},
with
\[
 T=\mathcal T,\qquad WT^{10}\le Q,\qquad \log Q\le T^{1/2000}.
\]
All arrays decrease in the digit index, take values in $[0,1]$
and lie under the same rectangle as in that section.
For an array $a$ write $a(X)$ for its observation on a uniform
variable $X$ of either size. Put
\[
 (a,b)=\sum_i\int a_i(y)b_i(y)\,\frac{\dd y}{y}.
\]
Norms of
all flags below involving a bounded number of these
observations or full flags are at most $T^{1/100}$.
As in Section~\ref{sec:smallcell} we take the scale powers
large enough for the indicated direct realizations. All
arrays used for \eqref{eq:smallgram} and \eqref{eq:smalladd},
including the half sums, are decreasing and bounded by the
same rectangle. We work over $\Q$, so centering suffices for
\eqref{eq:disjointmetric} by \eqref{eq:invtrace}.

\paragraph{Four comparisons.}
For any one such side,
\begin{align}
 [a(X),b(X)]&=(a,b)+O(T^{-9/10}),\label{eq:smallgram}\\
 d((a+b)(X),a(X)\boxplus b(X))&\le T^{-2/5}
                   \quad(a+b\le1).\label{eq:smalladd}
\end{align}
For \eqref{eq:smallgram} compare the two sums with $U(C)$
for the same fresh side with $\log|C|$ near $T^{3/4000}$,
writing $|C|$ for the cardinality.
By \eqref{eq:cellsmall} of Proposition~\ref{res:flcell},
the distance between $a(X),b(X)$ agrees to $2/T$ with
that between $J_a(C+\widetilde X)\boxplus U(C)$ and
$J_b(C+\widetilde X)\boxplus U(C)$.

Put $F=U(C)$ and
\[
 (A,B,M)=\big(J_a,J_b,J_{(a+b)/2}\big)(C+\widetilde X).
\]
At a common good prime, \eqref{eq:twicereduce} with constant
index, contraction under reduction, and \eqref{eq:scalarname}
compare the distance of $A,B$
with that of their residue arrays on the same argument to
$O(e)$. Comparing also with zero and using \eqref{eq:digitpair}
gives
\[
 [A,B]=(a,b)+O(eT^{1/100}).
\]
By \eqref{eq:hidebottom} and \eqref{eq:monofull},
\[
 \max_{V\in\{A,B,M\}}|[V,F]|\ll T^{-10}.
\]
Common reduction with the two-summand estimate and $\Lambda$ of
Section~\ref{sec:taylorlarge} gives
\[
 d(A\boxplus B,2M)\ll T^{-10},\qquad
 |[A\boxplus B,F]|\le2|[M,F]|+O(T^{-10}\|F\|)\ll T^{-9}.
\]

To see why this suffices, write
$\Delta(f,g;h)=[f\boxplus g,h]-[f,h]-[g,h]\ge0$.
For $L=(f\boxplus g)\boxplus h$, $R=f\boxplus(g\boxplus h)$,
\begin{equation}\label{eq:assocdefect}
 d(L,R)^2\le2\Delta(f,g;h),\qquad
 2(\Delta(g,h;f)-\Delta(f,g;h))=\|R\|^2-\|L\|^2 .
\end{equation}
Twice applying superadditivity gives
\begin{align*}
 [L,R]&\ge [L,f]+[L,g\boxplus h]\\
 &\ge \|f\|^2+[g,f]+[h,f]+[f,g\boxplus h]+\|g\boxplus h\|^2 .
\end{align*}
Substitute in $d(L,R)^2=\|L\|^2+\|R\|^2-2[L,R]$ and expand both norms.

Use this with $(f,g,h)=(A,B,F)$, then $(B\boxplus F,A,F)$.
The first defect is $O(T^{-9})$ and the second is at most
\[
 \Delta(A,B;F)+\|F\|\sqrt{2\Delta(A,B;F)}
\]
by replacing $A\boxplus(B\boxplus F)$ by
$(A\boxplus B)\boxplus F$ against $F$. Indeed
$[V\boxplus F,F]=[V,F]+\|F\|^2$ in the apartment of $V,F$,
both for $V=B$ and for $V=A\boxplus B$.

For either triple, with $\Delta=\Delta(f,g;h)$,
\eqref{eq:assocdefect} gives
\[
 \Delta(g,h;f)\le\Delta+
 \tfrac12(\|L\|+\|R\|)\sqrt{2\Delta}.
\]
The first defect is $O(T^{-9})$, so the second is
$O(T^{-9/2+1/100})$. Since $\|L\|+\|R\|\ll T^{1/100}$,
\[
 \Delta(B,F;A)+\Delta(A,F;B\boxplus F)
 \ll T^{-9/4+3/200}\ll T^{-2}.
\]
Expanding first in $A,F$ and then in $B,F$ gives
\[
 [A\boxplus F,B\boxplus F]=[A,B]+[A,F]+[B,F]+\|F\|^2+O(T^{-2}).
\]
Write $U=a(X)$ and $V=b(X)$. Independence of $C$ from
$X$ and the two errors in \eqref{eq:cellsmall} give
\begin{align*}
 [U,V]+\|F\|^2
 &=[U\boxplus F,V\boxplus F]\\
 &=[A\boxplus F,B\boxplus F]+O(T^{-99/100})\\
 &=(a,b)+\|F\|^2+O(T^{-99/100}),
\end{align*}
proving \eqref{eq:smallgram}. If $a+b\le1$, put $W_0=(a+b)(X)$.
By superadditivity,
\begin{align*}
 d(W_0,U\boxplus V)^2
 &\le\|W_0\|^2+\|U\|^2+\|V\|^2+2[U,V]\\
 &\qquad -2[W_0,U]-2[W_0,V]\\
 &=(a+b,a+b)+(a,a)+(b,b)+2(a,b)\\
 &\qquad -2(a+b,a)-2(a+b,b)+O(T^{-9/10})
 =O(T^{-9/10}).
\end{align*}
This proves \eqref{eq:smalladd}. Likewise for $0\le r\le1$,
\[
 d((ra)(X),rU)^2=(ra,ra)+r^2(a,a)-2r(ra,a)+O(T^{-9/10})
 \le T^{-4/5}.
\]
For the zero function take the zero flag.

Let $B,D$ be independent uniforms of sides $Q,W$, and
$A=B-\widetilde D\bmod Q$. Write $U_B=U(B)$, $U_D=U(D)$.
We need
\begin{align}
 d(a(A)\boxplus U_D,a(B)\boxplus U_D)&\le 5/T,\label{eq:keepsmall}\\
 d(a(A)\boxplus U_B,a(D)\boxplus U_B)&\le T^{-1/5}.\label{eq:keeplarge}
\end{align}
For \eqref{eq:keepsmall} add $F=U(C)$ on a fresh side as
above.
Use \eqref{eq:cellsmall} to lift $a(A),a(B)$ to
$J_a(C+\widetilde A),J_a(C+\widetilde B)$ retaining $F$.
This is allowed since $D$ is independent of each pair
$(C,A),(C,B)$.

Up to a wrap of probability $\le W/Q$,
the new first argument is $C+\widetilde B-\widetilde D$.
Use \eqref{eq:cellcontinuity} for the wrap. For
\eqref{eq:modtransport} take $c=D$, $k(c)=-\widetilde D$,
$m=1$, $X'=C+\widetilde B$ and $X=X'-\widetilde D$.
Here $H(D)=\log W\le T$, and the representatives fail to
satisfy the affine identity with probability at most
$W/|C|\le\tau/4$.
Throughout the
change each argument is independent of $D$, and the
intermediate one is independent of $(B,D)$ by uniformity
of $C$.
During the affine change retain $U_D$ and add $F$ last
by contraction. Regroup at each end by \eqref{eq:disjointassoc}
and cancel $F$. The total error is
$2/T+16e+O(T^{-7/2})\le5/T$, since $W/Q\le T^{-10}$.

For \eqref{eq:keeplarge} put
$C'=C+\widetilde B$, $j=J_a(C'-\widetilde D)$.
This time $B$ is independent of $(C',D)$. The same wrap
comparison and \eqref{eq:cellsmall} give
\[
 d(j\boxplus F,a(A)\boxplus F)\le2/T,\qquad
 d(j\boxplus U(C'),a(D)\boxplus U(C'))\le2/T .
\]

For the second estimate first use $-C'$ as the auxiliary variable in \eqref{eq:cellsmall}, so the lifted argument
is $-C'+\widetilde D$.
Write $X=C'-\widetilde D$ and $X'=-X$ on the auxiliary
side. Except at $X=0$ we have
$\widetilde X=|C|-\widetilde{X'}$. In \eqref{eq:modtransport}
the index is constant, $k=|C|$, $m=-1$ and the failure
probability is $1/|C|\le\tau/4$ by the direct side bound.
Thus $d(j,J_a(X'))\le16e$. Since $U(-C')=U(C')$, contraction
gives the asserted estimate.

Write $H=U_B$, $L=H\boxplus F=H\boxplus U(C')$.
We have $[j,H]=0$, $[j,F]\ge-50e\sqrt{T'}$ and
$[j,L]=[j,U(C')]\le 2T^{-10}$ by independence,
\eqref{eq:monofull}, reflection and \eqref{eq:hidebottom}.
For $P=H\boxplus\lambda F$, $\lambda=\sqrt T$, independence
of $B,C$ gives $P\boxplus(\lambda-1)H=\lambda L$. Hence
\[
 [j,P]\le\lambda[j,L]-(\lambda-1)[j,H]=\lambda[j,L].
\]
Independence and superadditivity alone give
\[
 [a(A),H]+\lambda\|F\|^2
 \le[j\boxplus F,P]+(2/T)\|P\|.
\]
Here we keep the error $2/T$, so that any admissible
observation on the smaller side is allowed. Since
$\|H\|,\|F\|\le T^{1/100}$, we have
\[
 \frac2T\|P\|\le4T^{-49/100},\qquad
 \frac{\|H\|^2}{2\lambda}\le \tfrac12T^{-48/100}.
\]
To bound the first term one needs an upper estimate.
Apply the pairing bound to the difference of the first
arguments $j\boxplus F$ and $j$.
Their distance is
$\|F\|$, hence this term is at most
$2\lambda T^{-10}+\|F\|\|P\|$.

Using $\|F\|\|P\|\le\lambda\|F\|^2+\|H\|^2/(2\lambda)$
gives $[a(A),H]\le T^{-9/20}$ for large $T$.
Since $C$ is independent of $(A,B)$ and $[j,H]=[F,H]=0$,
\[
 \Delta(j,F;H)=[j\boxplus F,H]
 \le[a(A)\boxplus F,H]+(2/T)\|H\|
 =[a(A),H]+(2/T)\|H\|\le2T^{-9/20}.
\]
By
\eqref{eq:assocdefect} we may replace
$(j\boxplus F)\boxplus H$ by $j\boxplus L$ with error
$\le2T^{-9/40}$.

As $B$ is independent of $(C',D)$, the latter flag is
$(j\boxplus U(C'))\boxplus H$. Thus the two displayed
approximations give
\[
 d\big((a(A)\boxplus F)\boxplus H,
       (a(D)\boxplus U(C'))\boxplus H\big)
 \le4/T+2T^{-9/40}.
\]
On the left endpoint $C$ separates from $(A,B)$.
At the right endpoint regroup to $a(D)\boxplus L$, use
$L=H\boxplus F$, and separate $C$ from $(D,B)$.
Cancel $F$ by \eqref{eq:disjointmetric}. This proves
\eqref{eq:keeplarge}.

\begin{proposition}[Projection after changing the smaller side]
Assume\label{res:flthin} the side and support conditions of this subsection.
For $0\le\lambda\le1$ take decreasing indicator arrays $g,g'$ and a
decreasing array $p$ with
\[
 g\le g',\qquad \lambda g'\le p\le\lambda.
\]
Put
\[
 r=(1-\lambda)g,\quad r'=(1-\lambda)g',
 \qquad a=p+r',\quad b=p+r .
\]
For independent $B,D$ as above, $A=B-\widetilde D\bmod Q$,
we claim
\begin{equation}\label{eq:thinproj}
 d\big(\Pi_B(a(A)\boxplus(r(D)\boxplus\lambda U_D)),b(B)\big)
 \le T^{-1/200}.
\end{equation}

\end{proposition}
\begin{proof}
First for any allowed test $z$ put $Y=r'(A)\boxplus r(D)$.
Then
\begin{equation}\label{eq:thinlower}
                 [Y,z(B)]\ge(r,z)-T^{-4/5}.
\end{equation}
Take a fresh uniform $C$ with $\log|C|$ near $T^{3/4000}$.
For both applications of Lemma~\ref{res:sflshift} use
$Q_1=\lceil\exp(T^{1/1600})\rceil$. Indeed
\[
 WT^{10}\le QT^{10}\le Q_1,\qquad
 \log Q_1\le T/2,\qquad 4Q_1\le\tau |C|
\]
since $\log(1/\tau)=O(\log T)$ and
$1/2000<1/1600<3/4000$.
Apply \eqref{eq:cellshift} successively to the translations by
$\widetilde A,\widetilde D$, using $r\le r'$ and $r\le r$, respectively.
At each step the translated $C$ is uniform conditionally
on $(A,D)$. Thus the unused term separates by
\eqref{eq:disjointassoc}, first on the blocks $(C,A),D$
and then on $(C+\widetilde A,D),A$. Since
$B=A+\widetilde D\bmod Q$, replacing
$\widetilde A+\widetilde D$ by $\widetilde B$ changes the
argument with probability at most $W/Q\le T^{-10}$,
contributing $O(T^{-7/2})$ by \eqref{eq:cellcontinuity}. Hence
\[
 d(J_r(C+\widetilde B)\boxplus Y,J_r(C)\boxplus Y)\le7/T .
\]

Apply Lemma~\ref{res:fltransfer} with retained index $(A,D)$,
shift $\widetilde B$, $F=U(C)$, $v=z(B)$, $\xi=J_r$ and $u=Y$.
The required distance estimate for $J_z(C+\widetilde B)$ is
\eqref{eq:cellsmall}, and $C$ is independent of $(A,D)$ before
and after the shift.
By \eqref{eq:pairtransport} the loss is at most
\[
 T^{-1}\big(7\|J_z\|+\|J_r\|+\|Y\|\big)
 \ll T^{-99/100}.
\]
Common reduction as for \eqref{eq:smallgram} identifies
$[J_r,J_z]$ with $(r,z)$ up to $O(T^{-9/10})$.
The sum of these errors is at most $T^{-4/5}$.

On flags fixed over $(B,D)$ consider the contraction
\[
 \mathcal L_s(x)=[((x\boxplus sU_B)\boxplus sU_D)-s].
\]
It fixes every product $x_B\boxplus x_D$ by
\eqref{eq:disjointassoc} and \eqref{eq:cutsplit}.
By homogeneity and \eqref{eq:keeplarge},
\[
 \mathcal L_{ts}(tx)=t\mathcal L_s(x)\quad(t\ge0),\qquad
 d(\mathcal L_1(r'(A)),r'(D))\le T^{-1/5}.
\]
For the second conclusion, add $U_D$ to the two sides of
\eqref{eq:keeplarge} for $a=r'$ and subtract one over $(B,D)$.
The second endpoint is fixed by \eqref{eq:cutsplit}.
By \eqref{eq:thinlower} with $z=r$, \eqref{eq:cellmoments}
and independence of $A,D$,
\begin{align*}
 d(Y,2r(B))^2&=\|Y\|^2+4\|r(B)\|^2-4[Y,r(B)]\\
 &\le(r',r')+(r,r)+O(T^{-4/5}),\\
 d(Y,2r'(A))^2&=\|r'(A)\|^2+\|r(D)\|^2 .
\end{align*}
Apply $\mathcal L_2$ and replace the two endpoints by
$2r(B)$ and $2r'(D)$. The squared distances increase by
$O(T^{1/100-1/5})$ at most. The squared distance between
these new endpoints is $4((r',r')+(r,r))+O(1/T)$
by independence and \eqref{eq:cellmoments}. Since $Y'$ below
is the midpoint of the new endpoints, the CAT(0) inequality
subtracts one quarter of their squared distance from the
mean of the two squared distances. Thus the terms
$(r',r')+(r,r)$ cancel and the remainder is $O(T^{-19/100})$.
Taking square roots gives
\[
 d(\mathcal L_2(Y),Y')\le T^{-9/100},
 \qquad Y'=r(B)\boxplus r'(D).
\]
Put
\[
 X=p(A)\boxplus\lambda U_D,\qquad X'=p(B)\boxplus\lambda U_D .
\]
For $\lambda>0$ apply \eqref{eq:keepsmall} to $p/\lambda$
and use the scaling estimate to obtain
\[
 d(X,X')\le 2T^{-2/5}+5\lambda/T\le3T^{-2/5}.
\]
For $\lambda=0$ both flags vanish.
By \eqref{eq:smallgram} and \eqref{eq:cellmoments} on the
independent pairs $(A,D)$ and $(B,D)$,
\begin{align*}
 [X,Y]&=(p,r')+\lambda m(r)+O(T^{-9/10}),\\
 [X',Y']&=(p,r)+\lambda m(r')+O(T^{-9/10}).
\end{align*}
Also $\|X\|=\|X'\|$ and
$\|Y\|^2-\|Y'\|^2=O(T^{-1})$. Thus
\[
 d(X,Y)^2-d(X',Y')^2
 =-2(p,r'-r)+2\lambda(m(r')-m(r))+O(T^{-9/10})
 =O(T^{-9/10}).
\]

Indeed $r'-r$ vanishes off $\{g'=1\}$ and $p=\lambda$ there.
Apply $\mathcal L_4$ to the midpoint $X\boxplus Y$ of
$2X,2Y$. The two distances to $2X',2Y'$ are at most
$d(X,Y)+O(T^{-9/100})$, since
$\mathcal L_4(2Y)=2\mathcal L_2(Y)$ and $X'$ is fixed.
The squared distance to the new midpoint is at most
\[
 \big(d(X,Y)+O(T^{-9/100})\big)^2-d(X',Y')^2
 =O(T^{-8/100}),
\]
since $d(X,Y)\ll T^{1/100}$. It follows that
\[
 d(\mathcal L_4(X\boxplus Y),X'\boxplus Y')\le T^{-3/100}.
\]

Let $y=a(A)\boxplus(r(D)\boxplus\lambda U_D)$.
The pairs $(A,D)$ and $(B,D)$ are each independent.
In particular \eqref{eq:disjointassoc} gives
\begin{align*}
 X\boxplus Y&=(p(A)\boxplus r'(A))\boxplus
                     (r(D)\boxplus\lambda U_D),\\
 X'\boxplus Y'&=(p(B)\boxplus r(B))\boxplus
                     (r'(D)\boxplus\lambda U_D).
\end{align*}
Since $0\le b\le a\le1$, \eqref{eq:smalladd} gives
$d(y,X\boxplus Y)\le T^{-2/5}$ and
$X'\boxplus Y'$ is within $T^{-2/5}$ of
$b(B)\boxplus(r'(D)\boxplus\lambda U_D)$.

Finally write $m_0=\Pi_B y$, $b_0=b(B)$.
Minimization on the ray of $m_0$ gives $[y,m_0]=\|m_0\|^2$.
Since $\mathcal L_4(t m_0)=t m_0$ for $t>0$, contraction gives
\[
 2t\big([y,m_0]-[\mathcal L_4(y),m_0]\big)
 \le\|y\|^2-\|\mathcal L_4(y)\|^2 .
\]
Let $t\to\infty$. The term on $D$ pairs to zero with $m_0$,
so the preceding approximations yield
\[
 \|m_0\|^2=[y,m_0]\le[\mathcal L_4(y),m_0]
 \le[b_0,m_0]+2T^{-3/100}\|m_0\|.
\]

Conversely $d(m_0,tb_0)\le d(y,tb_0)$ by contraction of
$\Pi_B$. Expand, divide by $2t$ and let $t\to\infty$ to get
$[m_0,b_0]\ge[y,b_0]$. Replacing $y$ by $X\boxplus Y$
and then $X$ by $X'$ in the pairing contributes at most
$4T^{-2/5}\|b_0\|$. Use superadditivity,
\eqref{eq:thinlower} with $z=b$, and
$[X',b_0]=(p,b)+O(T^{-9/10})$ by \eqref{eq:smallgram}.
Since $(p,b)+(r,b)=(b,b)$, this gives
\[
 [m_0,b_0]\ge[y,b_0]\ge[X',b_0]+(r,b)-O(T^{-39/100})
 \ge\|b_0\|^2-O(T^{-39/100}).
\]
As $\|m_0\|\le\|y\|\ll T^{1/100}$, we obtain
\[
 d(m_0,b_0)^2\le 2T^{-3/100}\|m_0\|+O(T^{-39/100})
 =O(T^{-2/100})=o(T^{-1/100})
\]
for large $T$, proving \eqref{eq:thinproj}.
\end{proof}

\subsection{Obtaining the upper bound on a differentiated family}
\label{sec:freshupper}\label{part:153}
The Taylor comparison of Section~\ref{sec:taylorlarge} applies
in degree $m=r-k$. Increasing the multiplicities at infinity by
$k$ adds $4k$ times the full partition on the smaller box.
We use independent copies to obtain a bound for one family.

Fix the residue depth $h=n$. We prove \eqref{eq:derivupper}
with error $\Theta^{-A}$ outside a set of primes of weight
$\le\Theta^{-A}$, simultaneously for
\[
           1\le r\le n,\qquad 0\le k\le r,\qquad m=r-k .
\]
Here $A\ge1$ is fixed before the power defining $T$ and
$n\log Y_{\rm sc}\le\Theta$. Let $\mathcal J$ be the union of
the cells defining $P_i$ in Section~\ref{sec:initial}, or
any fixed subunion. We may suppose it is nonempty.
Recall that $H'=5\varpi/2$, so
$\mathcal J\subset [3\varpi,4\varpi]$.

\paragraph{Translation on two large sides.}
Let $C,D$ be independent uniforms of sides $L,W$, with
$W\le L/2$, and use any direct realizations of a common
array $a$ from \eqref{eq:scalarname}. Put
\[
 \mathcal R(t)=16e+4\Delta(t+2\tau,n\log Y)
 \quad (t+2\tau\le1/2).
\]
\begin{lemma}[Comparison of direct realizations on unequal sides]
With\label{res:sfldirect} $C,D$ and the two direct realizations above, assume
$W/L+2\tau\le1/2$. Then
\begin{equation}\label{eq:directpair}
 d\big(J_{a,L}(C+\widetilde D)\boxplus U(C),
       J_{a,W}(D)\boxplus U(C)\big)\le\mathcal R(W/L).
\end{equation}
\end{lemma}
\begin{proof}
In Lemma~\ref{res:sflwrap} take $c=C$, $k(c)=\widetilde C$,
$m=1$, $X'=D$, $X=C+\widetilde D\bmod L$. For each
$d\in\{0,\ldots,W-1\}$ there are exactly $d$ representatives
of $C$ for which the sum wraps. Hence the exceptional
probability is $\sum_{d=0}^{W-1}d/(WL)=(W-1)/(2L)$.
This argument only uses the direct realization bounds on the
two sides. In particular there is no requirement $W/L\le\tau/4$.
\end{proof}

\begin{lemma}[Descent between direct realizations]
In\label{res:fldescent} each coordinate take direct realizations of the same array
$a_i$ on both sides, and denote their sums by $\mathcal J_L(a)$
and $\mathcal J_W(a)$. Let $C,D$ be independent uniform boxes of sides
$L_i,W_i$, and let $X$ be independent of $(C,D)$. Suppose
$\mathcal J_L(a)\preceq_\alpha y(X)$ for the translation
$C\mapsto C+Z(X)$ by an integral vector. Set
\[
 D'=D+Z(X)\bmod W,\qquad
 t_i=\Pr(\widetilde D_i+Z_i(X)\ne\widetilde D_i').
\]
If $\max(t_i,W_i/L_i)+2\tau\le1/2$ for every $i$, then
\begin{equation}\label{eq:descenddirect}
 \mathcal J_W(a)\preceq_{\alpha'} y(X),\qquad
 \alpha'=\alpha+\sum_i
          \big(2\mathcal R(W_i/L_i)+\mathcal R(t_i)\big)
\end{equation}
for the translation $D\mapsto D'$.
\end{lemma}
\begin{proof}
Conditionally on $X,D$, addition of $\widetilde D$ permutes
the large box. Thus $C+\widetilde D$ is uniform independently
of $X$. Use the assumed comparison there and add $U(C)$
to both outputs by contraction. At the translated end put
\[
 A=C+\widetilde D+Z(X),\qquad A'=C+\widetilde{D'} .
\]
Both are uniform and $\Pr(A_i\ne A_i')\le t_i$. Hence replacing
$A$ by $A'$ introduces an error at most $\sum_i\mathcal R(t_i)$ by
\eqref{eq:cellcontinuity} and contraction.

For each fixed $X$ the map $D\mapsto D'$ permutes the
smaller box. Hence for either $E=D$ or $E=D'$ the joint
law of $(C,E,X)$ is the product of its marginals, so
\[
 (\mathcal J_L(a,C+\widetilde E)\boxplus y(X))\boxplus U(C)
  =(\mathcal J_L(a,C+\widetilde E)\boxplus U(C))\boxplus y(X)
\]
by \eqref{eq:disjointassoc}. For each $i$, $H(C_i)=\log L_i$ is bounded by the precision parameter
by the direct realization hypothesis, as required for the
index $C_i$ of Lemma~\ref{res:sflwrap}. Apply
Lemma~\ref{res:sfldirect} to the independent pairs $(C_i,E_i)$
and sum the errors. Each endpoint contributes at most
$\sum_i\mathcal R(W_i/L_i)$. Regroup back and cancel $U(C)$
by \eqref{eq:disjointmetric}, since $C$ is independent of
the joint input $(D,D',X)$. This proves \eqref{eq:descenddirect}.
\end{proof}
With $e\le T^{-100}$, $n\log Y\le T$ and $\tau\le T^{-100}$,
$\mathcal R(2T^{-10})=O(T^{-15/4})$ and
$\mathcal R(2T^{-16})=O(T^{-6})$.

If $W$ also admits the small-side observation of
\eqref{eq:cellsmall} with $\log W\le T^{1/1000}$, then
\begin{equation}\label{eq:directsmall}
 d(\zeta_a(D),J_{a,W}(D))\le2/T .
\end{equation}

Take $\log L$ between $2T^{1/1000}$ and $3T^{1/1000}$,
apply \eqref{eq:cellsmall} and \eqref{eq:directpair}
with this same $C$, and cancel its full partition.
The two errors are $1/T$ and $o(T^{-1})$, respectively.

\paragraph{Auxiliary degree and precision.}
If $m=0$, the sole datum is at infinity and evaluation
after normalization gives the rectangle of height $4k$ on
$\mathcal J$. Take this rectangle as the upper array.
For $m=r-k>0$ choose
\[
 \epsilon_0=\Theta^{-2A-20},\qquad
 \kappa_0=\lceil\epsilon_0^{-2}\rceil,\qquad
 d_0=(m+1)\kappa_0 .
\]
Extend the mesh to the left down to index
$\lfloor\log\epsilon_0/\eta\rfloor$ if necessary.
This needs
only a fixed power of $\Theta$ in the ratio of endpoints.
Use $P^+_m$ of Section~\ref{sec:initial} in degree $m$
with this new left endpoint.

On the right the mesh still
ends at $\lceil\log 2/\eta\rceil$.
Extend the array by zeros
to depth $n$.
In particular its negative cells use $\one_{j<m}$
even if $m<n$.
The full partition added at infinity will
use all $n$ digits.

Put $b_0=4A+50$. Choose a dyadic $W$ with
$\log W=\Theta^{b_0}+O(1)$ and set $N=W^2$. Here and below
$T$ is a fixed power of $\Theta$ whose exponent is chosen
after $b_0$.
All the lower bounds for the smaller side in
Section~\ref{sec:flagcompare} hold, including those with
$\epsilon_0$ in place of $\epsilon$.
Indeed the extra
logarithms required are
$O_{A}(n\log\Theta+\log T+\log(\beta T)+h\log Y_{\rm sc})$,
with fixed constants from the scalar construction allowed.

We may use $\Theta_0=\max(\Theta,d_0,\lceil 3\log W\rceil)$
for the elementary size bounds on $M$ and the entropy,
but keep $d_0$ and the inverse accuracy bounded by fixed
powers of the original $\Theta$.
More explicitly,
$\log M\le 3\log W$, $H(Z)\ll d_0\log W$ and the total
logarithmic increase for the separated sides of
Section~\ref{sec:taylorlarge} is $o(T^{1/2000})$.

The dyadic recovery there uses
$h_0=\lceil\log_2(4MT^{20})\rceil$.
To check uniformity, take $T$ so large a power of $\Theta$
that $n,d_0,\epsilon_0^{-1},\eta^{-1}\le T^{1/10^6}$.
With fixed powers in the scale construction, we then have
\[
 \begin{aligned}
 \log M,\ h_0&\ll T^{1/20000},&
 h_0\log Y_{\rm sc}&\le T^{1/10000},\\
 H(Z)&\ll T^{51/10^6},&
 H(B)&\le 2d_0 T^{1/2000},\\
 m\sqrt{d_0h_0}&=o(T^{1/6}),&
 v_6 m\sqrt{H(Z)}&=o(1).
 \end{aligned}
\]
Indeed the logarithmic increase in choosing the sides of $B$
is $O((m+1)(m+\log M+(h_0+1)\log(\beta T Y_{\rm sc})))$
even at the larger depth.
This is $o(T^{1/2000})$ and
also gives the required room in the dyadic recovery.

The same bounds hold on restriction to degree $l<m$,
since $N_l=W\lceil T\rceil^c\le N$ and the same upper
bound for $M$ works.
For the clipping in
Section~\ref{sec:polyshift} one can use
$R=\lceil\varpi\Theta_0^8\rceil$ throughout these auxiliary
calculations.

In particular $\Theta_0\ll\Theta^{b_0}$ since
$d_0\ll\Theta^{4A+41}$. Thus any fixed lower bounds on $T$
by powers of $\Theta_0$ in the comparison and recovery
arguments can be imposed simultaneously. Enlarging the
exponent defining $T$ preserves the lower bounds on $W$,
since $\log T=O(\log\Theta)$.

Form the degree $m$ input $Z$ on $\kappa_0$ families by
Lemma~\ref{lem:threeflags}.
Let $b,u$ be the observations
of that degree before and after subtraction of $5m$.
Independently take the separated box $B$ of
Section~\ref{sec:taylorlarge} in degree $m$.

In the
construction of $b_B$ take depth $h=n$ and interval
$\mathcal J$.
At infinity increase each multiplicity
$m-i$ to $m-i+k$.
Denote this modified evaluation by $w_B$,
including the division by $\varpi$.
For translation by $Z$ we have
\begin{equation}\label{eq:freshfirst}
 w_B\preceq_{T^{-1/3}} b\boxplus 4kU(Z).
\end{equation}
Indeed each additional copy of the full list of $J_i$
at infinity is controlled by one copy of $U(Z)$ by the
argument of \eqref{eq:taylorle} with all the entries present.
The factor at this node is four.
Apply \eqref{eq:btaylor}
with these extra terms, first approximating the extra full
flag by a clipped integral flag as in the proof of
\eqref{eq:degreerestrict}.

More precisely, put $F=U(Z)$ and let $c(F)$ be the integral
flag obtained by clipping $4k\varpi F$ at $R$ and rounding down.
Since $4k\sqrt{H(Z)}\ll\Theta_0^{7/2}$, the Gaussian tail gives
\[
 d(c(F)/\varpi,4kF)\le 1/\varpi+
       \|(|4kF|-\Theta_0^8)_+\|_2\le 2/T .
\]
Use $z_\infty\boxplus c(F)$ at infinity on the small side,
leaving the two finite data unchanged. By
\eqref{eq:fullparallel} and \eqref{eq:integralshift} the uncentered
evaluation is exactly $J(z)\boxplus c(F)$. On the large side
clip and round the modified datum once. The full list uses
$\kappa_0 k(m+1)$ additional summands before the factor four.
Thus the total number of terms is $O(nd_0)<T$, as required in
the approximation preceding \eqref{eq:btaylor}.
Since both $B$ and $B+Z$ are independent of $Z$, apply
\eqref{eq:evindep} at both ends. Allowing for the comparisons
of the added lists, clipping, and the final replacement of
$c(F)/\varpi$ after centering, the distance is at most
\[
 T^{-1/2}+4kT^{-10}+O(T^{-1}+T^{-15})\le T^{-1/3}.
\]

On one family its
reduction target is $W_{m,k}$.
We will separate the families
over $\Q$ before comparing with that target.

\paragraph{Returning to one family.}
Let $D$ be independent of side $W$ in all coordinates.
By \eqref{eq:polyrecover}, \eqref{eq:freshfirst} holds
with $u\boxplus(5m+4k)U(Z)$ on the right with additional error
$2v_6$. Write $X'=X+\widetilde D\bmod N$. The bijection
$(E,X,D)\mapsto(E,X',D)$ and injectivity of the coding of $Z$
give
\[
 U(Z(E,X))\boxplus U(D)=U(E,X,D)
  =U(Z(E,X'))\boxplus U(D).
\]
Here $(E,X)$ and $(E,X')$ are each independent of $D$.
Apply the upper comparison of Section~\ref{sec:flagcompare}
in degree $m$ and \eqref{eq:directsmall} to obtain, for
translation of $B$ by $\widetilde D$,
\begin{align}
 w_B&\preceq_\rho (5m+4k)U(D)\boxplus 5m J_{P^+_m,W}(D),
 \label{eq:freshsecond}\\
 \rho&\ll n^3\sqrt{\epsilon_0\kappa_0}+v_7+
                     n d_0/T + T^{-1/3}. \notag
\end{align}
Here $J$ is the sum over all coordinates.

In the composition
through $(E,X)$ the shift satisfies
\[
 \Pr\big(Z(E,X+D\bmod N)-Z(E,X)\ne\widetilde D\big)
 \le d_0W/N=d_0/W .
\]
Given the two shifts, the translated boxes and their Taylor
lists remain uniform. Corresponding entries disagree with
probability at most $d_0/W$. By \eqref{eq:cellcontinuity},
contraction of clipping and evaluation, and unit rounding,
the additional error for $w_B$ is
\[
 \ll nd_0\mathcal R(d_0/W)+\varpi^{-1}\le T^{-1/2}.
\]

Separate the families in the rational model.
Use identical choices
in corresponding coordinates of all families.
At each node,
compare the clipped integral input with the sum of the
separately clipped integral inputs.

Before clipping or rounding
the data agree by \eqref{eq:disjointassoc}.
By the estimates
preceding \eqref{eq:btaylor} each clipping and rounding contributes
at most $T^{-15}$ after normalization, both on the whole list
and on each family.

Thus contraction, followed by \eqref{eq:evindep}
on the separately rounded integral data, gives the sum of the
family evaluations with error $\le T^{-10}$.
The right side separates exactly by \eqref{eq:disjointassoc}.

For one family let $L,L'$ be the two sums in the translation
comparison and $s=d(L,L')$. The translation permutes the
joint input, so $\Pi L=\Pi L'$ by invariance. This equality
also holds for the sums over all families, since the product
of the translations is a permutation. Write $L_a,L'_a$ for
the two endpoints in family $a$, with perpendicular components
$L_a^\perp,(L'_a)^\perp$. By \eqref{eq:perpsplit} and
\eqref{eq:disjointmetric},
\[
 \begin{aligned}
 d\left(\mathop{\boxplus}_a L_a,\mathop{\boxplus}_a L'_a\right)^2
 &=\sum_a d(L_a^\perp,(L'_a)^\perp)^2\\
 &=\sum_a d(L_a,L'_a)^2=\kappa_0 s^2 .
 \end{aligned}
\]
The first equality uses independence of the pairs $(B,D)$
across families. Consequently
\[
 \kappa_0s^2\le(\rho+2T^{-10})^2.
\]
Restrict $B,D,w_B,J$ to one family.

For a prime $p$, put $l=p^n$. In each coordinate of side $s$
of $B,D$ use the first $l\lfloor s/l\rfloor$ representatives
to read off the residue and quotient. On the remainder redraw
the pair uniformly on the product, independently in each
coordinate. Write $B_p,D_p$ for the residue tuples and $R_D$
for the quotient tuple of $D$. Thus $B_p,D_p,R_D$ are mutually
independent. The total probability of a redraw or a wrap of
$B+\widetilde D$ is bounded by
\[
 d_0\left(\frac{Y_{\rm sc}^n}{W}+
          \frac{Y_{\rm sc}^n+W}{\min_i Q_i}\right)<\tau/2.
\]
Off this event the translated residues are $B_p+D_p$.
The Taylor sums modulo the sides introduce probability at most
\[
 \sum_{i=0}^m\sum_{j>i}\binom ji3^{j-i}Q_j/Q_i
 \le (m+1)T^{-100}\tau^2
\]
at either finite point on either copy, by conditional uniformity.
Thus \eqref{eq:scalarname} applies on the two copies.
The partition of $D$ and that of $(D_p,R_D)$ recover each
other off a set of probability $a\le d_0Y_{\rm sc}^n/W$. As in
\eqref{eq:coupleblocks}, the distance between the corresponding
full flags is at most
\[
 2\sqrt{e_{\rm bin}(a)+a d_0\log W}\le T^{-12}
\]
for large $T$, since $\log(Y_{\rm sc}^n)\le\Theta$ and
$\log W=\Theta^{b_0}+O(1)$. Split the latter full flag into
the independent terms on $D_p$ and $R_D$. The
right side then has array
\[
 b^{(k)}_{ij}(\mu)=(5m+4k)\one_{j<h}
                  +5m(P^+_m)_i(j,\mu)
\]
on each family, with the independent quotient term added.
To justify the transfer of the distance, use the rational
approximants of radius and height $\le G^{12}$ for $w_B$
on both copies, the same bounds for the direct sum $J$,
and Gaussian rounding of $U(D)$ as in \eqref{eq:twicereduce}.

Apply the two-summand estimate following \eqref{eq:retainres}
first on the right and then on each of the two sums
being compared.
At precision $T^{-8}$, successive size
bounds $G^{14},G^{29},G^{60}$ suffice, since all multipliers
are $\le T$.

The exceptional weights in the approximation
of $w_B$ can here be taken $\le T^{-6}$.
The scalar exceptions
contribute at most $T e$, the sum errors at most $T\cdot T^{-12}$
using precision $T^{-12}$ on partial sums, and the evaluation
exception at most $G^{30}/\Lambda$.

Using
$\Lambda\ge G^{20000}$ the further exceptional weights total
$\le 10T^{-8}$. Indeed Lemma~\ref{res:sitsum} requires only
$(G^{60})^{10}\le\Lambda$. On both sums contraction of
reduction bounds their reduced distance by their rational
distance. The changes from approximating the summands,
forming the sums and replacing the quotient at both ends
give total distance error $O(T^{-8}+T\cdot T^{-12})\le T^{-3}$.
Thus the local comparison holds off weight $3T^{-6}$.
The common term $(5m+4k)U_p(R_D)$ has zero invariant
projection and is independent of $(B_p,D_p)$. Regroup and
cancel it by the isometry following \eqref{eq:resind}.
The error is at most
\[
 (\rho+2T^{-10})/\sqrt{\kappa_0}+T^{-3}
 \ll n^3\sqrt{\epsilon_0}+v_7+n d_0/T+T^{-1/3}
 \le\Theta^{-A}.
\]
A single independent uniform pair suffices by equivariance,
since two placements of the same joint uniform law are
related by a permutation on a common refinement.
Indeed the quotient in this calculation is the one left
after taking $n$ digits.

Taking only the first $m$ digits
in the second term gives the prescribed uniform law, since
reduction from depth $n$ has constant fibers of size $p^{n-m}$
per coordinate.
In the common digit basis we therefore have
\[
 b^{(k)}_{ij}\big|_{\mathcal J}
  =(5r-k)\one_{j<n}+(m-i-j)_+,\qquad 5m+4k=5r-k .
\]
On $\mathcal J$ and $i+j<n$ we have $j<n$, so the preceding
expression equals $5r-k+(m-i-j)_+=A_{ij}$ there.
Everywhere else $A_{ij}=0$ and $b^{(k)}_{ij}\ge0$.
This verifies \eqref{eq:derivupper}. For each $r$ the case
$m=0$ has no exception, leaving $r$ choices of $k$. Thus
the total excluded weight is at most
\[
 3T^{-6}\sum_{r=1}^n r\le3n^2 T^{-6}\le\Theta^{-A}.
\]
In this estimate the set of cells is fixed. We make no
union over all truncation functions on the mesh.

\subsection{The lower comparison on the prescribed side}
\label{sec:returnlower}\label{part:154}
We deduce the first comparison of Section~\ref{sec:initial}
from the derivative bounds of Section~\ref{sec:freshupper}.
The key identity is $(D-5n)_+=nP$ on the central cells.
We show that it survives subtraction on a box even when the
last residue period is incomplete.

For fixed $A_0\ge1$ choose the error and the precision exponent
in Section~\ref{sec:freshupper} as follows.
\[
 \alpha=\Theta^{-A_0-10},\qquad A=4A_0+100.
\]

With $h=r=n$ and $\delta=\Theta^{-A}\ge T^{-1}$,
discard the primes excluded in Section~\ref{sec:freshupper}
and those in \eqref{eq:pairresidue} for the $n+1$ derivative
comparisons.
The total discarded weight is at most
$\Theta^{-A}+(n+1)T^{-6}$.

Since $N_*\ll\Theta^4$, enlarging
$\Theta$ to cover $n\log Y_{\rm sc}$ as usual, the error in
\eqref{eq:derivlower} satisfies
\[
       5(n+1)\sqrt{\delta N_*}\ll\Theta^{3-A/2}\le\alpha
\]
with the implicit constant absorbed for large $\Theta$.
Here $f=\one_{\mathcal J}$ as in Section~\ref{sec:freshupper}.
It will suffice to transfer this one direction of comparison.

\paragraph{Two independent large boxes.}
Use $B$ as in Section~\ref{sec:taylorlarge}, now with the
original $\kappa$ families and translation index $Z$.
Choose
its sides with $\log Q_i\le 2T^{1/2000}$ by the construction
there.
In the definition of $b_B$ use only $\mathcal J$
and depth $n$.

Put $K=5n$ and $L=6n$.
Use another box $C$ with all sides equal to the same dyadic
integer $S$ with $\log S=2T^{1/1000}+O(1)$.
On $C$ use the sum $J_D$ of individual realizations
of $D/L$ multiplied by $L$, where $D$ is the array in
\eqref{eq:derivlower}.

Write $J_P$ for the sum for the
original $P_i$.
We claim for translation of $C$ by
$\widetilde B$ that
\begin{equation}\label{eq:largefromrow}
                 J_D\preceq_{2\alpha\sqrt{\kappa}} b_B .
\end{equation}

First do this on a single family.
Couple $C,B$ independently
to $C_p,B_p$ by full periods.
The residue of $C+\widetilde B$
may be taken to be $C_p+B_p$, since the wrap probability
is at most $(n+1)\max Q_i/S$, in addition to the two
period errors.

For $b_B$ the Taylor coupling uses $B_p$
as in Section~\ref{sec:taylorlarge}.
Consequently, off
exceptional weight $<1/2$, the approximants of the three
flags $J_D(C+\widetilde B),J_D(C),b_B(B)$ agree after
reduction within $T^{-9}$ with
\[
 Z(D,C_p+B_p),\qquad Z(D,C_p),\qquad W_{n,0}(B_p).
\]
The size bounds are $\le G^{14}$, by the calculation for
\eqref{eq:freshsecond}.
Use the two-summand calculation
following \eqref{eq:retainres} on both sums at precision
$T^{-8}$ and then the distance estimate of
\eqref{eq:twicereduce} with constant index on the results,
using size $G^{30}$ and precision $T^{-6}$.

The extra
exceptional weight is $<1/4$, so we can use a prime also
satisfying \eqref{eq:derivlower}.
This bounds the rational
distance by $\alpha+T^{-4}$.
Add the families on the rational
side, allowing an error of $2T^{-10}$ for separate clipping and rounding
as above.
This proves \eqref{eq:largefromrow}.

By \eqref{eq:btaylor} and the composition rule,
for translation of $C$ by $Z$,
\[
 J_D\preceq_{5\alpha\sqrt{\kappa}} b .
\]
Indeed the difference of representatives of $B$ is exact
except with probability $\le dM/\min Q_i$. Apply
\eqref{eq:cellcontinuity} in every coordinate, with factor
$L$, for this error. Subtraction now gives
$[J_D-K]\preceq_{5\alpha\sqrt{\kappa}}u$.

\begin{lemma}[Subtraction with an incomplete period]
On\label{res:flpositive} the auxiliary box $C$ above, take $D$ from \eqref{eq:derivlower}
with $h=r=n$ on the central cells and let $K=5n$.
For the sums $J_D,J_P$ of the preceding construction one has
\begin{equation}\label{eq:boxpositive}
                 d([J_D-K],nJ_P)\le T^{-2}.
\end{equation}

\end{lemma}
\begin{proof}
Take the same coupling of $C,C_p$ and let
$X=Z(D,C_p)$, $X_+=Z((D-K)_+,C_p)$, summed over all
families. As in \eqref{eq:approxproj}, the negative on $C$
can be approximated by Gaussian rounding, then added to
the rational approximant of $J_D$ before applying
\eqref{eq:bothproj}. With the sizes $G^{14},G^{28},G^{64}$
there, this gives simultaneous approximations of $[J_D-K]$
and of
\[
 x=\Pi_C(X\boxplus K U_C^-)
\]
within $3T^{-10}$, by a flag of size $\le G^{95}$.
Here $H(C)=d\log S<T^{1/100}$ and the factor $L$ can
be included in the initial bound $G^{14}$.
Thus it suffices to compare $x$ with $X_+$ at a good prime,
since $(D-K)_+=nP$, and we may compare distances with
precision $T^{-8}$ at size $G^{96}$.

Outside the incomplete periods, $C_p$ equals the coordinatewise
reduction of the representatives of $C$. For a permutation
fixing $C$, the original and moved tuples therefore agree unless
at least one of the two placements falls in the exceptional
set. Each has exceptional probability at most $dY_{\rm sc}^n/S$.
The continuity and orbit argument following \eqref{eq:approxproj},
with the extra factors $L,n$, gives
\[
 \widehat X=\Pi_C X,\quad \widehat X_+=\Pi_C X_+,\qquad
 \max\{d(X,\widehat X),d(X_+,\widehat X_+)\}\le\gamma=T^{-20}.
\]
Let $F$ be a full uniform refinement of $C,C_p$. By contraction,
\[
 \widehat x=\Pi_C(\widehat X\boxplus K U_C^-),\qquad
 d(\widehat x,x)\le\gamma .
\]
For any test $z$ fixed over $C$,
\begin{align*}
 [\widehat X\boxplus K U_C^-,z]
 &=[\widehat X,z]-K[U(C),z]\\
 &\le [X\boxplus K U_F^-,z]+\gamma\|z\|
 \le [X_+,z]+\gamma\|z\| .
\end{align*}
Indeed $\widehat X,z$ are parallel to the full line on $C$,
and $X,z$ to that on $F$. The complementary independent
uniform in $F$ pairs to zero with $z$. The final inequality
is projection over $F$ and \eqref{eq:positivecut}.

Put $Y=\widehat X\boxplus K U_C^-$. The cone projection
inequalities give $[Y,z]\le[\widehat x,z]$ for $z$ fixed
over $C$, with equality for $z=\widehat x$. Hence
\[
 \|\widehat x\|^2=[Y,\widehat x]
 \le [X_+,\widehat x]+\gamma\|\widehat x\|
 \le(\|X_+\|+\gamma)\|\widehat x\|.
\]
Conversely take $z=\widehat X_+$.
Replacing $\widehat X$ by $X$ in $[\widehat X,z]$ changes the
pairing by at most $\gamma T$. Replacing $z$ by $X_+$ in
$[X,z]-K[U(C),z]$ changes it by at most $2\gamma T$. Thus
\[
 [\widehat x,\widehat X_+]\ge
 [X,X_+]-K[U(C),X_+]-4T\gamma
 \ge\|X_+\|^2-4T\gamma .
\]
Here $\|X\|,\|X_+\|,K\|U(C)\|\le T$ and
$[U(C),X_+]\le m((D-K)_+)$ by \eqref{eq:fixedpos} applied
to the complementary uniform in $F$, followed by the mass
formula on $F$. In fact \eqref{eq:digitpair} gives
\[
 [X,X_+]-K m((D-K)_+)
 =\sum_{\text{families},i,j}\int_1^p
     (D_{ij}-K)(D_{ij}-K)_+\,\frac{\dd y}{y}
 =\|X_+\|^2 .
\]
Since $\|\widehat X_+\|\le\|X_+\|$, we obtain
\[
 d(\widehat x,\widehat X_+)^2
 \le 2\gamma\|X_+\|+\gamma^2+8T\gamma\le12T\gamma .
\]
Hence $d(x,X_+)\le2\gamma+\sqrt{12T\gamma}$. Adding the
approximation and transfer errors gives
\[
 d([J_D-K],nJ_P)\le
 2\gamma+\sqrt{12T\gamma}+O(T^{-8})\le T^{-2}.
\]
Only the upper bound uses projection on the larger block.
\end{proof}

\paragraph{Descent to $Q$.}
Let $A$ be independent uniform of the side $Q$ in
Section~\ref{sec:initial}. The size hypotheses ensure
$Y_{\rm sc}^n/Q\le\tau/10$ and $dM/Q\le T^{-100}$
by taking $Y_{\rm sc}$ sufficiently large in the indicated
hierarchy. For either $A'=A$ or $A'=A+Z\bmod Q$,
\[
 d(J_P(C+\widetilde {A'})\boxplus U(C),
                 \xi_Q(P,A')\boxplus U(C))\le d T^{-4}.
\]
Use \eqref{eq:directpair} with $C$ as auxiliary side.
Here
$Q/S$ and $Y_{\rm sc}^n/S$ are smaller than every fixed
inverse power of $T$, so the conclusion for two direct
realizations holds with the indicated precision.

Lemma~\ref{res:flpositive} and the preceding comparison for
$[J_D-K]$ give $nJ_P\preceq_{5\alpha\sqrt\kappa+2T^{-2}}u$.
Apply this
to $C+\widetilde A$, adding $nU(C)$ by contraction.
The shifted argument equals $C+\widetilde{A+Z\bmod Q}$
except for wraps at $Q$, of probability $\le dM/Q$.

Use \eqref{eq:cellcontinuity} for the replacement.
At the two ends $(C,A')$ is independent of the input of
$u$, so regroup and use the displayed estimate.
Cancel the independent $nU(C)$ by \eqref{eq:disjointmetric}.
This proves
\[
                n\xi_Q(P)\preceq_{\Theta^{-A_0}\sqrt{|I|}}u .
\]

\subsection{Removing the auxiliary index and capping the weights}
\label{sec:capbox}\label{part:155}
The lower comparison of Section~\ref{sec:returnlower} translates
by $Z=NE+\widetilde X$. We first cancel $NE$ and project onto
$X$. A second projection caps the upper array at $1/5$ before
rescaling, as required in Section~\ref{sec:initial}.

Write $T=\mathcal T$, $K=5n$, $d=|I|$ and $\theta=1/5$.
Let $\xi_s(a)$ denote the sum for $a$ on a box of side $s$,
using \eqref{eq:cellsmall} on the smaller sides. We allow
distinct large sides $Q_i$ in the range of Section~\ref{sec:initial}.

Only the last descent in Section~\ref{sec:returnlower}
depends on the prescribed sides. For \eqref{scalartranslate}
we take arbitrary integers $Q_i$ satisfying
\[
 3n\log Y_{\rm sc}\le\log Q_i\le(2/5)T^{1/1000}
 \quad(i\in I),
\]
and arbitrary direct realizations of $P_i$ on them.
For $T$ large choose a common power of two $Q^+$ with
\[
 T^{20}\max_i Q_i\le Q^+<2T^{20}\max_i Q_i,\qquad
 \log Q^+\le(2/5)T^{1/1000}+30\log T
                   \le(9/20)T^{1/1000}.
\]

The direct realization bound holds on $Q^+$ since
$Q^+\ge Y_{\rm sc}^{3n}$. Use the preceding comparison
on $Q^+$ with $A_0=A_b+3$. Divide both flags by $n$,
apply Lemma~\ref{res:fldescent} with shift $Z$, and restore
the factor $n$. Take $M=N(1+d^2 C^n)$, increasing $C$
so that $M$ bounds the entries of both $Z$ and $NE$.
The additional absolute displacement is at most
\[
 n\sum_{i\in I}\big(2\mathcal R(Q_i/Q^+)+\mathcal R(M/Q_i)\big)
 \ll nd T^{-6}.
\]
Indeed the side conditions in Section~\ref{sec:initial},
with the fixed exponents increased if necessary, give
\[
 \frac{W}{Q_i}\le\frac{N}{Q_i}\le\frac M{Q_i}
 \le \frac{N(1+d^2 C^n)}{Y_{\rm sc}^{3n}}\le T^{-20}.
\]
Since $n\log Y\le T$, we have $\mathcal R(T^{-20})\ll T^{-7}$.

\begin{lemma}[Translation of the large box]
Let\label{res:sfltrans} $B$ be uniform on the large box and $F$ an independent
uniform index. Suppose
\[
 v(F)\in\Z^I,\qquad \max_i|v_i(F)|\le M,\qquad H(F)\le T.
\]
For the given direct realizations,
\begin{equation}\label{eq:captranslate}
 d\big(\xi_Q(P,B+v(F))\boxplus U(F),
        \xi_Q(P,B)\boxplus U(F)\big)\le d\,\mathcal R(T^{-20}).
\end{equation}
\end{lemma}
\begin{proof}
Conditionally on $F$, the probability of a wrap at coordinate
$i$ is at most $M/Q_i$. Apply \eqref{eq:wraptransport} with
$m=1$ one coordinate at a time. The remaining coordinates,
including those already translated, have the same product law
for every $F$, independently of $F$ and the two arguments
being compared.

Thus they can be added by
\eqref{eq:disjointassoc} and \eqref{eq:disjointmetric},
as in \eqref{eq:taylorle}.
Only one $U(F)$ occurs.
\end{proof}
The same argument with \eqref{eq:cellcontinuity} and
contraction bounds the error from changing a large box
on an event of probability at most $2dT^{-10}$ by
$d\,\mathcal R(2dT^{-10})$, provided both marginals are uniform.

This last bound is $\le T^{-3}$ on increasing the fixed
power of $\Theta$ in $T$.
Since $n,d$ are bounded by fixed powers of $\Theta$,
the sum of the displacement in descending from $Q^+$
and $\Theta^{-A_b-3}\sqrt d$ is at most
$\Theta^{-A_b-2}\sqrt d$ by the choice of $T$.

Thus the same small flag works simultaneously for all
these choices.
Write $\xi_Q$ for the large sum.

Take $q_1$ dyadic, rounding up the larger of
\[
 n^{(C_2+4+2a_0)n},\qquad (C/\epsilon)^n T^{c}
\]
for sufficiently large absolute $C$ and fixed $c$.
Take
$q,W$ successively by rounding up $T^{20}$ times the preceding
side to a power of two.
Finally round up
$W C^n(\kappa n)^C T^{3c+20}$ in the same way for $N$,
increasing $c$ to cover all the smaller-side requirements.

Then $\log N=O(n\log n)$ since $\log T=O(\log n)$.
The bound involving $Y_{\rm sc}^{3n}$ follows on increasing
the fixed exponent in the choice of $Y_{\rm sc}$, as
$\log H'\gg\log n$.
These choices leave room for the
degree restrictions of Section~\ref{sec:flagcompare}.

\paragraph{Projection and continuity.}
\begin{lemma}[Continuity under projection]
Let\label{res:sflcouple} $X,X'$ be uniform on the same finite set, with $D$ independent
of $(X,X')$. For an equivariant rule $f(X,D)$ fixed over
$(X,D)$, set $a(X)=\Pi_X f(X,D)$. Then
\begin{equation}\label{eq:pushcouple}
 d(a(X),a(X'))\le d(f(X,D),f(X',D)).
\end{equation}
\end{lemma}
\begin{proof}
For a support pair $(x,x')$ of probability $p_{xx'}$ give it
$Np_{xx'}$ copies, with $N$ a common denominator. Lift the
pair to a uniform index $F$ on these copies, independently of $D$
conditional on the pair. The lifted index is independent of
$D$ since the pair is. If the alphabet has size $m$, every
fiber over $X$ and every fiber over $X'$ has size $N/m$.
Enumerating gives $F=(X,H)$ with $H$ independent of $(X,D)$,
and likewise $F=(X',H')$ with $H'$ independent of $(X',D)$.

In either calculation
$\Pi_F$ gives the desired projection by \eqref{eq:jointfix}
with a zero flag on the extra block.
Apply contraction.
In particular the rule is independent of the placement of
the hidden uniform since these placements are related by
permutations fixing the retained input.
\end{proof}

For a random variable on a uniform index set of entropy $\le S$
use the modulus
\[
 \Delta(t,S)=\sqrt{3t^{3/4}+tS},\qquad 0\le t\le1.
\]
A full flag changes by at most $2\Delta(t,S)$ when the inputs
disagree with probability $\le t$.
This follows by the
failure-binary digit bound, using $e_{\rm bin}(s)\le3s^{3/4}$ for
$s\le t$ (use $-s\log s\le(4/e)s^{3/4}$).

The same bound holds for a function of that input.
For $u=Y_*$, contraction as in \eqref{eq:polyshift} gives
a modulus $20n\Delta(t,H(Z))+8/T$, including subtraction.
In what follows a wrap of probability $\le 2dT^{-10}$
therefore contributes at most $T^{-1/2}$, even after fixed
polynomial losses in $\Theta$ absorbed by increasing $T$.

\paragraph{The first projection.}
Put
\[
 y(X)=K^{-1}\Pi_X\big(u(E,X)\boxplus KU(E)\big),\qquad
 \delta=\Theta^{-A_b-2}\sqrt d,\quad
 \delta_1=C n^3\sqrt{\epsilon\kappa}+v_7 .
\]
Then, with the natural translations by representatives,
\begin{equation}\label{eq:between}
 \theta\xi_Q(P)\preceq_{(\delta+T^{-1/2})/K}y,\qquad
 y\preceq_{\delta_1/K}\xi_W(P^+).
\end{equation}

For the first comparison translate successively by $Z$ and $-NE$,
so the total shift is $Z-NE=\widetilde X$. At the first step add
$KU(E)$ to the retaining flag. The translated box remains uniform
and independent of $(E,X)$. Since $H(E)\le H(Z)\le T$, at the second
step Lemma~\ref{res:sfltrans} with $F=E$ controls $n\xi_Q(P)$ by
$nU(E)$ with error
\[
 nd\,\mathcal R(T^{-20})\le T^{-1/2}.
\]
Add the remaining $(K-n)U(E)$ and $u$ to the retaining flag by the
addition rule of Section~\ref{sec:ratcut}, using zero on the translated side.
Project over the large
box and $X$.
This joint variable is unchanged up to
recoding by the total shift, so \eqref{eq:jointfix} applies
at both ends.
For the second comparison $E$ is unchanged
when translating $X$.

Add $KU(E)$ with zero on the right,
then project over $X$ and the translating box.
This proves
\eqref{eq:between}.
By Lemma~\ref{res:sflcouple}, using the same
$E$, the preceding continuity bound divided by $K$ applies
to $y$.

\paragraph{The cap.}
For an independent box $D$ of side $W$ define
\[
 w(X)=5\Pi_X\big(y(X+\widetilde D)\boxplus\theta U(D)\big).
\]
For this argument projection alone suffices. The modulus for
$w$ is at most five times that for $y$ by \eqref{eq:pushcouple}.
\begin{proposition}[Capping the upper array]
Let\label{res:flcap} $\theta=1/5$, let $y$ be the projected flag in
\eqref{eq:between}, and take $D$ independent of $X$ as above.
For the chosen sides $q,W,N$ and $Q_i$, the flag $w$ satisfies
\begin{equation}\label{eq:aftercap}
 \xi_Q(P)\preceq_{5\delta/K+T^{-1/3}}w,\qquad
 w\preceq_{5\delta_1/K+v_7}\xi_W(\widehat P).
\end{equation}

\end{proposition}
\begin{proof}
Put $B=X+\widetilde D\bmod N$. Translate the large box successively
by $\widetilde B$ and $-\widetilde D$, retaining the independent
flags $y(B)$ and $\theta U(D)$, respectively. Apply \eqref{eq:between}
and \eqref{eq:captranslate} with $F=D$ to $\theta\xi_Q(P)$, adding
the unused term at each step. Since
\[
 \Pr(\widetilde B-\widetilde D\ne\widetilde X)\le dW/N ,
\]
use \eqref{eq:cellcontinuity} on the two large inputs to replace
the total shift by $\widetilde X$. Projecting over the large box
and $X$ gives the first assertion.

For the upper comparison let $V$ be uniform of side $W$,
$R$ uniform of side $q$, with all initial inputs independent.
Put $A=V-\widetilde R\bmod W$, $B=X+\widetilde D\bmod N$.
The pairs $(B,A)$ and $(D,R)$ are independent.
Apply the second comparison of \eqref{eq:between} on the
first pair, and translate $D$ by $-R$ retaining $U(R)$
on the second pair. Consequently the sum
\[
 \big(y(B)\boxplus\theta U(D)\big)
 \boxplus\big(\xi_W(P^+,A)\boxplus\theta U(R)\big)
\]
changes by at most $\delta_1/K$ on replacing $(B,D)$ by
$(B+\widetilde A,D-\widetilde R)$. Indeed the second pair
contributes no error, since the map $(D,R)\mapsto(D-R,R)$
is bijective and
\[
 U(D)\boxplus U(R)=U(D,R)=U(D-R)\boxplus U(R)
\]
with subtraction modulo $W$.
Put $D'=D-\widetilde R\bmod W$. Outside wraps in $V-R$ and $D-R$,
\[
 B+\widetilde A=X+\widetilde V+\widetilde{D'}\pmod N .
\]
The two wrap events have total probability at most
$2dq/W\le2dT^{-20}$. By the modulus of $y$ the replacement
contributes at most $T^{-1/2}$. Conditionally on $(V,R)$,
the map $(X,D)\mapsto(X+\widetilde V,D')$ is a product of
translations. Thus $(X+\widetilde V,D')$ is a uniform pair
independent of $(V,R)$.
Project over $(X,V)$, equivalently $(X+\widetilde V,V)$.
By \eqref{eq:jointfix} the first factor becomes $w/5$ at
the respective arguments.
The second factor projects over $V$ coordinate by coordinate.
Indeed the independent blocks before projection are
$(X,D),(V,R)$ at the first endpoint and
$(X+\widetilde V,D'),(V,R)$ at the second.
Apply Proposition~\ref{res:flthin} on the sides $W,q$ with
\[
 \lambda=\theta,\quad p=\theta\widehat P,\quad
 g'=\one_{\text{negative cells of }\widehat P}\one_{j<n},
 \quad g=0 .
\]
Then $p+(1-\lambda)g'=P^+$ and $p=\theta$ on $g'=1$.
The projected right side is within
$\sqrt d(T^{-1/200}+T^{-2/5})$ of $\theta\xi_W(\widehat P)$
by the scaling estimate after \eqref{eq:smalladd}.
The projected flag is replaced at both endpoints. Since
$W\ge qT^{20}$, $\log W\le T^{1/2000}$ and $d$ is
polynomially bounded in $\Theta$, we may take the power
defining $T$ so large that
\[
 5T^{-1/2}+10\sqrt d(T^{-1/200}+T^{-2/5})\le v_7=T^{-1/3^7}.
\]
Multiplication by five proves \eqref{eq:aftercap}.
\end{proof}

\paragraph{The two final sides.}
For an independent box $B$ of side $q$ let
\[
 z(B)=\Pi_B\big(w(X+\widetilde B)\boxplus U(X)\big),
 \qquad e_1=5\delta_1/K+v_7 .
\]
In \eqref{eq:pushcouple} use $Y=X+\widetilde B$ as the
hidden variable, so only $U(Y-\widetilde B)$ varies.
The resulting modulus is $2\Delta(t,T^{1/1000})$, with
no additive error, since $d\log N\le T^{1/1000}$.

For the lower comparison repeat the first argument of
Proposition~\ref{res:flcap}, translating first by the representative
of $X+\widetilde B$ and then by $-\widetilde X$,
using \eqref{eq:captranslate} with $F=X$ in the second step.
Both here and for $F=D$ we have $H(F)\le d\log N\le T$.
The wrap probability is $\le dq/N$, so
\[
 \xi_Q(P)\preceq_{5\delta/K+2T^{-1/3}}z .
\]

For the upper comparison translate $X$ first by an independent
$V$ of side $W$.
Translate $V$ by an independent input of
side $q_1$ retaining $\xi_{q_1}(\widehat P)$, with error at
most $6\sqrt d/T$ by the last comparison in
Section~\ref{sec:flagcompare}.

The composition rule and
\eqref{eq:aftercap} thus control $w$ for translation by
that input with error $2e_1+12\sqrt d/T+T^{-1/2}$, allowing
for wraps at $W$.
Apply this to $X+\widetilde B$ with
$U(X)$ added by contraction.

In regrouping, this full
flag need not be independent of $X+\widetilde B$.
More precisely the translating input is independent of
$(X,B)$, hence the initial sum regroups by
\eqref{eq:disjointassoc}.
On the translated side first
replace $\widetilde B$ plus the shift by its representative
modulo $q$, with error $\le T^{-1/2}$ by continuity.

The input
is then again independent of the pair consisting of $X$ and
the new $B$.
Project over $B$ and the translating input.
This proves $z\preceq_{2e_1+T^{-1/3}}\xi_{q_1}(\widehat P)$.

For the norm, write $a=\xi_W(\widehat P,V)$ and apply
\eqref{eq:aftercap} backwards, starting at $X+\widetilde B$.
Add $U(X)$ last by contraction. The flag
\[
 (w(X+\widetilde B)\boxplus a)\boxplus U(X)
\]
projects over $B$ to $z(B)$ since $V$ is independent of
$(X,B)$ and its centered flag projects to zero over the
trivial observation.
It lies within $e_1+\|a\|$ of
$w(X+\widetilde B-\widetilde V)\boxplus U(X)$, by dropping
$a$ after the comparison.

Replace $\widetilde V-\widetilde B$
by its representative modulo $W$, with error $\le T^{-1/2}$.
The result is on a block independent of $B$, hence projects
to zero.
Thus by \eqref{eq:cellmoments},
\[
 \|z\|\le e_1+T^{-1/2}+
 \sqrt{dn(\log\epsilon^{-1}+\log2+2\eta)+d/T}.
\]
These estimates give the asserted $\nu_*,\delta_*,\delta_{*,1}$
after normalizing the two displacements by $\sqrt d$.

\paragraph{Height estimates for the projections.}
Choose $R=\lceil\varpi\Theta^8\rceil$. The clipped integral
data $z_v$ of Section~\ref{sec:polyshift} have
\[
 \operatorname{ht}(z_v)\ll \varpi n\sqrt{H(Z)}+1,\qquad
 \|z_v\|^2\ll\varpi^2 n^2 H(Z)+1 .
\]
Use \eqref{eq:gaussianround} on the scaled nested path
with unit mesh and offset zero, and the second moment of
its Gaussian weight.
Apply \eqref{eq:Jheight} in the
coordinate $6/(t-3)$ with nodes $-2,-3,-6$ and evaluation
point zero.

The change is an isomorphism of the projective
line fixing the prescribed orders in the local parameters.
Centering and division by $\varpi$ give a rational flag
of radius $\le6R/\varpi$ and height
\[
 \operatorname{ht}(b)\ll
 \varpi n^2 H(Z)+1+\Theta^8\log(2R).
\]
Here $H(Z)\le d(\log N+Cn+C\log(\kappa n))$ by the
support bound on $\mathcal E$.

All remaining operations involve a bounded number of
projections, additions of full flags or the negative full
flag, and dilations.
We give the estimates to distinguish
the radius needed for replication from the height.

For a full flag of either sign in these operations the
variance is at most $\Theta^5$ after enlarging the original
size bound.
Clip at $\Theta^8$, use mesh $T^{-4}$ and center.
The Gaussian tail and \eqref{eq:gaussianround} give error
$\le2T^{-4}$ and height $O(\Theta^3)$.

For addition round both flags onto this mesh with offsets
of no greater height, then translate to the common mesh.
Indeed integrating the step heights over a uniform offset
gives the original integral.
Each change contributes $\le2T^{-4}$.

At common radius $R_0$, \eqref{eq:arithbox} gives
\[
 \Delta\operatorname{ht}\le96R_0\log(2R_0T^4),\qquad
 R_{\rm centered}\le4R_0 .
\]
For each projection use the rational part of \eqref{eq:bothproj} with
\[
 \delta=T^{-3},\quad J=\lceil4(R_0+1)^2T^6\rceil,\quad
 D>\max\{\operatorname{ht},R_0,J,T^3\}.
\]
Choose the size $D$ to be a fixed power of $H'T$, enlarging the mass
in advance. The error is at most $2T^{-3}$ and the radius increases
by at most $T^{-3}$. The added height satisfies
\[
 \Delta\operatorname{ht}\le 400\lambda J(R_0+1)\log D
 \ll (R_0+1)^3T^6\log(H'T).
\]
In particular this is polynomial in $T$ for $R_0$ bounded by
a fixed power of $\Theta$, since $\log H'=O(\log x)$.

For clarity, write $B_0=\operatorname{ht}(b)$ and $K_0=5n$.
The four successive projections are onto the observations
$Z,X,X,B$, with added terms
\[
 K_0 U_Z^-,\qquad K_0 U(E),\qquad
 \tfrac15 U(D),\qquad U(X)
\]
respectively. The changes of variables $X\mapsto X+\widetilde D$
and $X\mapsto X+\widetilde B$ preserve height by permutation
of the uniform indices. At each operation the radius is at
most a constant times the preceding radius plus $O(n\Theta^8)$,
apart from the explicit dilations. The errors from addition
and projection at each stage total $O(nT^{-4}+T^{-3})$ before
dilation. The added height is $T^{O(1)}$ at each stage by the
preceding bounds. Thus for rational approximants $u',y',w',z'$
to $[b-5n],y,w,z$ one has, componentwise,
\[
 \big(\operatorname{ht}(u'),\operatorname{ht}(y'),
      \operatorname{ht}(w'),\operatorname{ht}(z')\big)
 \le B_0(1,K_0^{-1},5K_0^{-1},5K_0^{-1})
     +T^{O(1)}(1,1,1,1).
\]
By contraction and the same dilations this gives
\[
 R_*\le\Theta^K,\qquad
 D_*\le\operatorname{ht}(b)/n+T^{O(1)},\qquad
 o_*\ll T^{-2},
\]
where $K$ now denotes the fixed exponent in the replication
estimate. Since $H'$ dominates the fixed powers of $T$ in
the additive terms, this gives the bounds of Section~\ref{sec:initial}.

\section{Real layers and intermediate exponents}\label{split:real}
We pass from the capped weights of \eqref{eq:aftercap} to real
layers on finite boxes. Splitting the boxes gives the dyadic
estimates \eqref{eq:dyadresult}. For variable depth we prove
\eqref{eq:midreturn} and then obtain \eqref{eq:midcap}.

\subsection{Real layers on finite boxes}\label{sec:foldmask}\label{part:156}
To prove the interpolation estimate following \eqref{eq:twoexcess},
we evaluate the three Taylor transforms at zero. We first work
on separated sides, then project onto the smaller boxes of
Section~\ref{part:36}. In the notation of Section~\ref{sec:taylorlarge},
\[
 T=\mathcal T,\qquad h=n,\qquad L=uH',\qquad D=J+2r,\qquad
 \varpi=LD,\qquad v\in\{1,2,-1\}.
\]

On each of the $|\Phi|(r+1)$ families the integral Taylor matrix
$T_v$ is upper triangular, with
\[
 (T_v)_{ij}=\binom ji v^{j-i}\quad(0\le i\le j\le J),\qquad
 \sum_{j=0}^J\sum_{i=0}^j |(T_v)_{ij}|
 \le (J+1)3^J\le 4^J
\]
for large $J$. Increase the exponent defining $T$ so that,
for every small side $s$,
\[
 d=|\Phi|(r+1)(J+1),\qquad
 \max\{\log s,d,\eta^{-1},n\log Y_{\rm sc}\}\le T^{1/10000}.
\]
We require the lower bound
on the small sides in Section~\ref{sec:smallcell} for the
rectangle
\[
 R(j,k)=\one_{j<r}\one_{k_-\le k<\lceil\log2/\eta\rceil}.
\]
The required lower bound on $\log s$ is
$O(r(1+|\log\epsilon_1|)+\log T)$, whereas $\log s\gg n(\log x)^3$.
For the intermediate sides $Q_i$ impose the separation of
Section~\ref{sec:taylorlarge} in degree $J$ and
\[
 T^{1/2000}\le\log Q_i\le T^{1/1000}/2.
\]

Write $\mathcal J_C(a)$ for the sum of realizations of
$0\le a_i\le R$ on a large separated box $C$, all arrays
decreasing in the digit index. The triangular map
$C_v=T_v\widetilde C\bmod Q$ permutes the box since $T_v$
has diagonal entries one. Put
\[
 x_v(C)=\mathcal J_C(a)(C_v),\qquad
 w(C)=\frac1{3\varpi}J\big((\lfloor\varpi x_v(C)\rfloor_*)_v;0\big)^\circ .
\]
Here the star includes clipping at an integral radius in
$[\varpi G^2,G^4]$, and the superscript removes the mean.
We use the same normalization for other triples below.
The calculation preceding \eqref{eq:btaylor} applies with
all multiplicities one.

In particular the normalized flags
have rational approximations of radius and height $\le G^{12}$
within $T^{-12}$, with residue errors $\le T^{-12}$ off
exceptional weight $<1/10$.
In the residue description use
$T_v E$ on independent uniform residues modulo $p^h$ and
evaluate the exact data $\varpi Z_p(a,T_v E)$, dividing
by $3\varpi$.
The reduction of the integral matrix is
invertible for every $p$.

\begin{lemma}[Pairing after a translation]
Let\label{res:powPair} $X$ be uniform of admissible small side $s$ and
independent of the separated box $C$. Assume
$0\le a_i(j+1,k)\le a_i(j,k)\le R(j,k)$ for every $i,j,k$.
For $F=U(C)$ and $C'=C+\widetilde X$ on the large sides,
each $v\in\{1,2,-1\}$ satisfies
\begin{equation}\label{eq:maskbound}
       [x_v(C'),F],\quad [w(C'),F]\le T^{-6}.
\end{equation}
\end{lemma}

\begin{proof}
For the local calculation write $b(E)=Z_p(R,E)$ on all
the original entries.
An identical rectangle on every
coordinate is invariant under the change $T_v$ by the
array shear and triangular elimination. More explicitly, if $E,B$
are independent uniform residue tuples, the shear on $(T_vE,T_vB)$
and $a_i\le R$ give
\[
 a_v(E+B)\boxplus b(B)=a_v(E)\boxplus b(B),
 \qquad b(T_vB)=b(B).
\]
Here $a_v(E)=Z_p(a,T_vE)$, and the common rectangle in
the second identity allows every elementary shear in $T_v$.

So is the normalized evaluation
$a_*(E)$.
Indeed on an independent copy use $\varpi b$
at all three nodes.
Evaluation there gives $3\varpi b$,
by the simultaneous steps formula.
To justify the splitting
with the other inputs, on each independent coordinate let $H$
be the full partition of the initial segment of length $r$.

Add the
complementary function inside this initial segment to its negative full
direction to obtain the opposite of the rectangle.
Indeed
the two positive functions sum to $H$ by \eqref{eq:digitpair}
and lie in the parallel set of $H,H^-$ by
\eqref{eq:fullparallel} in the residue model.

The opposite
sums over the coordinates are again opposite by superadditivity
and the independent norm formula.
Every original node datum
pairs to zero with both directions on the independent copy,
by \eqref{eq:resind} or by superadditivity on the indicated
decomposition and opposition.

Both $(E,B)$ and $(E+B,B)$ have the uniform product law.
Apply \eqref{eq:reslineshift} to the three equalities above
after multiplication by $\varpi$. Division by $3\varpi$ gives
\[
 a_*(E+B)\boxplus b(B)=a_*(E)\boxplus b(B).
\]

The normalized evaluation $a_*$ is fixed over $E$.
At a good prime its projection onto the invariant cone satisfies
\[
                         \|\Pi a_*\|\le T^{-8}.
\]
Let $y$ be the centered rational approximant of $w$.
By \eqref{eq:invtrace} over $\Q$, $\Pi y=0$.
Apply \eqref{eq:bothproj} with constant observation and
\[
 D=G^{60},\qquad J=\lceil G^{50}\rceil,\qquad
 \delta=\sigma=T^{-10}.
\]
As in \eqref{eq:approxproj}, take $\Lambda\ge G^{20000}$.
Since $R(y),\operatorname{ht}(y)\le G^{12}$, the resulting
approximant $y_0$ satisfies
\[
 \|\bar y_0\|=\|y_0\|\le2T^{-10},\qquad
 d(\bar y_0,\Pi\bar y)\le2T^{-10}
\]
outside a set of weight at most $2T^{-10}$.

Contraction of $\Pi$ gives
\[
 \|\Pi a_*\|\le d(a_*,\bar y)+d(\Pi\bar y,\bar y_0)+\|\bar y_0\|
 \le T^{-9}+4T^{-10}\le T^{-8}.
\]
More generally, keep $D=G^{60}$ and $J=\lceil G^{50}\rceil$
when $R(y),\operatorname{ht}(y)\le G^{14}$ and both approximation
errors are at most $T^{-9}$. Indeed
$2R(y)/\sqrt{J\sigma}\le 2G^{-11}T^5\le T^{-10}$.

Take $D$ independent of $(C,E)$ and put $D'=E-D$ as in
\eqref{eq:monofull}. For $a=a_*$ or $a_v$ and every
invariant flag $P$, the parallel set of the full line of
$D$ contains both $a(D)$ and $P$. Each direction of this
line pairs to zero with $P$. Hence
\[
 [a(D)\boxplus U(D),P]=[a(D),P],\qquad
 \|\Pi(a(D)\boxplus U(D))\|=\|\Pi a(D)\|\le T^{-8}.
\]
The norm identity follows by taking the supremum over
$\|P\|\le1$. For $a_v$ both projections vanish.
Indeed $a_v$ and $b$ have zero invariant projection by
Proposition~\ref{res:sabsMetric}. Since $D$ is independent
of $(E,C)$, both $D$ and $D'$ are separately independent of
$C$. Thus $b(D')$ and $U(D)$ each pair to zero with $U_p(C)$.
Use the identities
\[
 a(E)\boxplus b(D')=a(D)\boxplus b(D'),\qquad
 b(D')\boxplus U(D)=b(E)\boxplus U(D),
\]
the second by the array shear with $R\le1$.
By superadditivity,
\begin{align*}
 [a(E),U_p(C)]
 &\le [(a(D)\boxplus b(D'))\boxplus U(D),U_p(C)]\\
 &=[b(E)\boxplus(a(D)\boxplus U(D)),U_p(C)]\\
 &\le [b(E),U_p(C)]+T^{-8}\sqrt{H(C)} .
\end{align*}

For the middle equality regroup along the independent
directions $b(D')$ and $b(E)$, respectively.
For the
last inequality use \eqref{eq:smallinvterm}.
Choose $E$ by full periods from $C'$.
Compare the right
side with $[\mathcal J_C(R)(C'),F]$ by the two-approximant
calculation of \eqref{eq:twicereduce} with precision
$T^{-10}$ and bound $G^{12}$, choosing a prime also good
for the left side.

For clarity let $B_0=\mathcal J_C(R)(C')$, $U=U(C)$.
The constant-index case of \eqref{eq:twicereduce} with
$x=B_0,x'=U$ gives
\[
 0\le d(B_0,U)-d(\bar B_0,U_p(C))\le14T^{-10}.
\]
For $U$ use the Gaussian approximation in that proof with
clipping radius $G^{10}T^{10}/4$ and mesh $T^{-10}/2$,
so both radius and height are below $G^{12}$.
Since reduction preserves norms, the increase in pairing
on this side is at most $14T^{-10}d(B_0,U)$.
On the left, nonexpansion gives the required lower bound
on the reduced pairing. All norms are $\le T^{1/100}$,
so the approximation and projection errors total $O(T^{-7})$.
Thus for $z\in\{x_v,w\}$,
\[
 [z(C'),F]\le[\mathcal J_C(R)(C'),F]+O(T^{-7})
            \le dT^{-12}+O(T^{-7})\le T^{-6}.
\]
The second inequality sums \eqref{eq:hidebottom} over the
$d$ coordinates as in \eqref{eq:cellsmall}.
\end{proof}

\paragraph{Taylor changes followed by projection.}
Take $A$ an independent uniform box of common small side
$q\ge 4^JT^{20}s$. Group the coordinates into columns
$A_l$ indexed by $0\le l\le J$, one entry from each family.
For $D=J+2r$ put
\begin{align*}
 \gamma_l&=\frac{J-l+2r}{D},\\
 \Gamma(A)&=\frac1D\left(
 \left(\mathop{\boxplus}_{i<J}U(A_0,\ldots,A_i)\right)
                  \boxplus 2rU(A)\right)
 =\mathop{\boxplus}_{l=0}^J\gamma_l U(A_l).
\end{align*}
The columns are independent, and column $l$ occurs in $J-l$
initial segments.

For $y$ fixed over $A$, define
\[
 H_v(y;X)=\Pi_X\big(y(A+T_v\widetilde X)\boxplus\Gamma(A)\big).
\]
Here addition is modulo $q$. We require $a_l\le\gamma_l R$
in each column and retain $F=U(C)$ with coefficient one.
Then
\begin{align}
 d(H_v(y;X),H_v(y';X))&\le d(y,y'),&
 \|H_v(y;X)\|&\le\|y\|.\label{eq:foldop}
\end{align}
The first follows from contraction twice, the second by
taking $y'=0$ and using independence.

\begin{lemma}[Translation in Taylor coordinates]
Assume\label{res:powShift} $q\ge 4^JT^{20}s$ and $a_l\le\gamma_l R$.
Suppose that for the usual coordinate translation
$\mathcal J_C(a)\preceq_\delta y$. Then for the translation
of $C$ by $X$ we have
\begin{equation}\label{eq:foldshift}
          x_v\preceq_{\delta+T^{-3}} H_v(y;\cdot).
\end{equation}
\end{lemma}

\begin{proof}
Put $V=A+T_v\widetilde X\bmod q$. In Taylor coordinates
the two successive shifts are
\[
 C_v\longmapsto C_v+\widetilde V
 \longmapsto C_v+\widetilde V-\widetilde A ,
\]
retaining $y(V)$ and $\Gamma(A)$, respectively.
For the second shift apply \eqref{eq:modtransport} to
$a_l/\gamma_l\le R$ in column $l$ and multiply by $\gamma_l$.

Replacing the scaled realization by that
of $a_l$ at either end contributes at most $16e$ per entry.
Indeed both have the same radius and height bounds and
their residue targets agree by homogeneity, so apply
\eqref{eq:twicereduce} with constant auxiliary index.

The starting Taylor coordinates and $A$ are independent,
so the estimates add in square on the coordinate pairs.
At either step add
the other retaining flag with zero on the translated
side by the addition rule following \eqref{eq:cutsplit}.

Conditional on $(A,X)$, each intermediate Taylor coordinate
tuple is uniform, since it is a translate of the permutation
$C_v$ of $C$. In the second step the shift is
$-\widetilde A_i$ and the exceptional probability in
\eqref{eq:modtransport} is at most $q/Q_i\le\tau/4$.
The two retaining flags are both fixed over $(A,X)$.
No independence of $V$ and $A$ is needed.
A crossing in $A$ or $C$ is the only possible discrepancy, so
\[
 \Pr(C_v+\widetilde V-\widetilde A\not\equiv C'_v\bmod Q)
 \le \frac{d4^Js}{q}+\frac{ds}{\min_i Q_i}.
\]
The bound uses absolute values of the Taylor coefficients.
The bound is $\le2dT^{-20}$. By \eqref{eq:cellcontinuity}
the extra distance is at most $d\mathcal R(2dT^{-20})$,
which together with $48de$ is $\le T^{-3}$.
Write $P=y(V)\boxplus\Gamma(A)$. The first and last
tuples $C,C'$ are each independent of $(A,X)$, and
$(C,X)$ and $(C',X)$ determine one another. Thus
\eqref{eq:jointfix} gives
\[
 \Pi_{C,X}(x_v(W)\boxplus P)
   =x_v(W)\boxplus\Pi_X P\qquad(W=C,C').
\]
Contraction proves \eqref{eq:foldshift}.
\end{proof}

\begin{lemma}[Recovery at a Taylor node]
With\label{res:powNode} the boxes and arrays of Lemma~\ref{res:powShift},
take $y=\xi_q(a)$ and $h_v(X)=H_v(y;X)$. Then
\begin{equation}\label{eq:foldnode}
 d(x_v(C')\boxplus F,h_v(X)\boxplus F)\le T^{-2/5}.
\end{equation}
\end{lemma}

\begin{proof}
Set $z=\Pi_X(x_v(C')\boxplus F)$.
For
\eqref{eq:boxrecovery} use the independent uniform $C_v$
in place of $C$ and the integer shift $T_v\widetilde X$.
This shift gives $C'_v$ unless a coordinate crosses the end
of its interval. The error is $\le T^{-10}$ by \eqref{eq:cellcontinuity} since the
ratio of the sides is smaller than every inverse power of
$T$.

The large uniform flag is unchanged by the triangular
permutation.
For \eqref{eq:htransport} put $M=4^Js$ and take
$Q_*=\lceil\exp(3T^{1/1000}/4)\rceil$. Then
$4M\le\tau\min Q_i$ and $4\max Q_i\le\tau Q_*$.
Both signs of the integer shift are allowed.
In \eqref{eq:boxerrors} one may therefore take
$h\le32ed+T^{-10}$ and $o=T^{-6}$ by
Lemma~\ref{res:powPair}. Since $\sqrt{H(C)}\le T^{1/100}$,
\eqref{eq:boxrecovery} gives
\[
 d(x_v(C')\boxplus F,z\boxplus F)\le T^{-2}.
\]

By \eqref{eq:cellshift} we can take $\delta=3\sqrt d/T$
in Lemma~\ref{res:powShift}. Apply \eqref{eq:pairtransport}
with both large flags equal to $x_v$. We find
\[
 [h_v,z]\ge\|x_v\|^2-T^{-9/10},\quad
 \|z\|\le\|x_v\|,\quad
 \|h_v\|^2\le \|x_v\|^2+2d/T
\]
by \eqref{eq:cellmoments} and contraction. Indeed
$\Pi_X F=0$ by independence, so
$\|z\|\le d(x_v(C')\boxplus F,F)\le\|x_v\|$.
For the pairing the loss in \eqref{eq:pairtransport} is at most
\[
 (3\sqrt d/T+T^{-3})\|x_v\|
       +T^{-2}(\|x_v\|+\|h_v\|)\le T^{-9/10}.
\]
Consequently
\[
 d(h_v,z)^2\le2d/T+2T^{-9/10},\qquad
 T^{-2}+\sqrt{2d/T+2T^{-9/10}}\le T^{-2/5}.
\]
Adding the independent $F$ preserves $d(h_v,z)$.
The triangle inequality now gives \eqref{eq:foldnode}.
\end{proof}

\paragraph{Recovering the evaluated flag.}
\begin{lemma}[Recovery after evaluation at zero]
Under\label{res:spowEval} the hypotheses of Lemma~\ref{res:powNode}, let
$w_s(X)$ be the normalized evaluation on $h_v(X)$
with the same clipping and rounding convention as for $w$.
Put $F=U(C)$ and $C'=C+\widetilde X$. For $G$ sufficiently large,
\[
 d(w(C')\boxplus F,w_s(X)\boxplus F)\le T^{-1/6}.
\]
\end{lemma}
\begin{proof}
To check the clipping radius, use the approximants at the
end of the proof of \eqref{eq:cellmoments} for the $d$ terms
of $\xi_q(a)$, each of radius $\le3G$ and height $\le G^{18}$.
For each full column in $\Gamma(A)$ use the same Gaussian
approximation with clipping radius $G/4$ before scaling,
since $H(A_l)\le d\log q\le T$. By Lemma~\ref{res:sitsum}
at tolerance $T^{-4}$ and size $G^{40}$ the sum before
projection has an approximant of radius $\le 6dG$, height
$\le G^{22}$ and error $O(d/T)$. Indeed there are at most
$2d$ summands, and each addition contributes
$O(\lambda dG\log G)$ in height.
Use \eqref{eq:bothproj} with size $G^{40}$, tolerance $T^{-2}$,
$\sigma=1$ and averaging length
$\lceil4(6dG+1)^2T^4\rceil$. These sizes are allowed by
$\Lambda\ge G^{20000}$.
The approximant to $h_v$ now has radius $\le 6dG+1<G^2$
and error $O(d/T)$. Thus clipping $\varpi h_v$ at any
radius $\ge\varpi G^2$ and rounding changes the normalized
datum by at most $O(d/T)+1/\varpi\le T^{-3/4}$.

For $F$ itself ordinary Gaussian clipping and rounding
after multiplication by $\varpi$ give normalized error
$\le T^{-10}$.
By Lemma~\ref{res:powNode},
\[
             d(x_v(C'),h_v(X)\boxplus F)
             \le \|F\|+T^{-2/5}.
\]
Write $X_v^*,H_v^*,F^*$ for the clipped integral inputs
of $x_v(C'),h_v(X),F$ at scale $\varpi$. The preceding
bounds and the large-side approximation give
\[
 \frac{d(X_v^*,H_v^*\boxplus F^*)}{\varpi}
 \le \|F\|+T^{-2/5}+T^{-3/4}+2T^{-10}.
\]
Sum over the three nodes and divide by three. By
\eqref{eq:evindep}, the second evaluation splits on the
independent pair $(X,C)$, and the constant list $(F^*)_v$
evaluates to $3F^*$. Contraction of evaluation and centering,
and one last replacement of $(F^*)^\circ/\varpi$ by $F$, give
\[
 d(w(C'),w_s(X)\boxplus F)\le\|F\|+2T^{-2/5}.
\]
Put $z=w_s(X)\boxplus F$. Since $[F,z]=\|F\|^2$,
superadditivity and Lemma~\ref{res:powPair} give
\begin{align}
 d(w(C')\boxplus F,z)^2
 &\le d(w(C'),z)^2-\|F\|^2+2[w(C'),F]\notag\\
 &\le 4T^{-2/5}\|F\|+4T^{-4/5}+2T^{-6}
 \le T^{-1/3} .\label{eq:foldrecover}
\end{align}
Taking square roots proves the assertion.
\end{proof}

\paragraph{The two arrays of Taylor coefficients.}
For each family $(\phi,i)$ put
\[
 \widehat P_i(j,k)=
 \begin{cases}
 \one_{j<r}& k_-\le k<0,\\
 (1-(i+j)/r)_+& k\ge0\text{ on the mesh},\\
 0&\text{otherwise}.
 \end{cases}
\]
The two arrays to be compared are
\[
 c_l=\frac{J-l+r}{D},\quad
 a_l=c_lP_i,\qquad
 a_l^+=
 \begin{cases}
 c_lP_i&\text{on the full central cells},\\
 (J-l+2r-j)\one_{j<r}/D&\text{on the other mesh cells},\\
 0&\text{elsewhere}.
 \end{cases}
\]
On a full central cell use $c_l\le\gamma_l$. Elsewhere on the
mesh, $0\le j<r$ implies
\[
 c_l\le (J-l+2r-j)/D\le \gamma_l .
\]
Hence $a_l\le c_l\widehat P_i\le a_l^+\le\gamma_l R$.
Write $w,w^+$ for the two large evaluations and
$w_s,w_s^+$ for the corresponding evaluations after
projection, allowing different auxiliary sides $q$ in
the two projections. Use $K,K'$ of \eqref{eq:twoexcess}
and set
\[
 \rho=C\eta\sqrt{dn(1+|\log\epsilon_1|)}+T^{-1/8}
\]
with a sufficiently large absolute constant.

\begin{proposition}[Evaluation of the two Taylor arrays]
Take\label{res:powArrays} $a,a^+$ and the separated box $C$ as above. Use the
projections of Lemma~\ref{res:powNode} on side $s$, allowing
different auxiliary sides $q$ for the two arrays. Then
\begin{align}
 d(w(C),\mathcal J_C(K)(C))&\le \rho,\label{eq:foldlarge}\\
 d(w_s(X),\xi_s(K,X))&\le 2\rho,\label{eq:foldsmall}\\
 w_s^+&\preceq_{2\rho}\xi_{s'}(K')
       \qquad(s'T^{20}\le s).\label{eq:foldup}
\end{align}
For the last comparison we use $s'\ge Y_{\rm sc}^{3n}$.
\end{proposition}

\begin{proof}
For both large comparisons separate the families $(\phi,i)$
before choosing the auxiliary primes.
In detail, replace each
clipped integral datum by the sum of the separately clipped
and rounded integral data on the families.

Before clipping the
flags coincide.
The normalized change is $\le T^{-10}$ in all
by the estimates preceding \eqref{eq:btaylor}, applied both
to the whole list and to each family.
Contraction and
\eqref{eq:evindep} on these rational integral flags therefore
replace $w,w^+$ by sums of family evaluations within $T^{-10}$.

The same is true after a translation.
For the comparison with
a retaining box $B$, the blocks consisting of one family of $C$
and the same family of $B$ are independent.
The two flags on
each block may therefore be added there first by
\eqref{eq:disjointassoc}.

In both comparisons the squared
distances of the resulting sums add by \eqref{eq:disjointmetric}.

For \eqref{eq:foldlarge} on a single family take a prime good
for the two approximations and their distance as in
\eqref{eq:maskbound}.
Here $p>\max(10L,J+7)$ by the choice of primes.
The support of $P_i$ satisfies $5/7\le\mu/L\le3/2$ and
\eqref{commonlinear} supplies the digit inequalities.
Indeed $\varpi c_l P_i=(J-l+r)LP_i$, the prescribed
input of \eqref{eq:foldeq}, and $P_i(n,k)=0$ since $r\le n$.
Apply \eqref{eq:foldeq} with the change to the upper
endpoint. On this family the normalized error is
\[
 \ll(\eta+p^{-1})\sqrt{(J+1)n(1+|\log\epsilon_1|)}+T^{-9}.
\]
Here $\mu/L\le3/2$ in the integral, and the last term
includes the errors of approximation and reduction.

There are $d/(J+1)$ independent families. Summing in
square and using the lower bound on $\min p$, the terms
in $p^{-1}$ and the rounding errors contribute
$o(T^{-1/8})$. This gives \eqref{eq:foldlarge}.

Apply it at $C'$ and add $F$. By Lemma~\ref{res:spowEval}
and \eqref{eq:cellsmall}, cancellation of $F$ gives
\[
 d(w_s(X),\xi_s(K,X))\le T^{-1/6}+\rho+\sqrt d/T\le2\rho .
\]

For \eqref{eq:foldup} first translate $C$ by an independent
box $B$ of side $s'$, retaining the direct realization
of $K'$ on $B$.
The full periods couplings of $C,B$
give the sum coupling at $C+\widetilde B$ except for
the additional raw wraps of probability at most
$ds'/\min Q_i$.

On each family apply \eqref{eq:outercontrol}
to this shear, then the two-summand comparison used in
\eqref{eq:largeshear} with the approximants of
\eqref{eq:maskbound}.
In detail, round each sum with
error $3T^{-10}$ at bound $G^{12}/T^{-10}$ as in
\eqref{eq:twicereduce}, compare the two resulting
approximants at the same prime and use the triangle
inequality.

The total exceptional weight is less than
one on that family by $\Lambda\ge G^{1000}$ and the individual
bounds.
The family error has the same bound as above since
$\int_{\rm mesh}\dd\mu/\mu\le\log2+|\log\epsilon_1|+2\eta$.

Summing in square gives the comparison with the direct
realization on $B$. By \eqref{eq:directsmall}, replacing it
at both ends contributes $\le4\sqrt d/T$, absorbed in
$T^{-1/8}$ together with the preceding smaller errors.
Thus $w^+\preceq_\rho\xi_{s'}(K')$. Start at $C'$.
By \eqref{eq:cellcontinuity} and contraction, the replacement
\[
 \widetilde X+\widetilde B\longmapsto
 \widetilde{X+B\bmod s}
\]
has error at most $T^{-2}$. Indeed the probability of
disagreement is $\le ds'/s\le dT^{-20}$. After the Taylor
permutation the two arguments are still uniform and disagree
with at most this probability. The distance at each node is
bounded by $d\mathcal R(dT^{-20})$ before clipping, and
normalized rounding at the two ends adds at most $2/\varpi$.

Add $F$ last as in \eqref{eq:vtranslate}. Both $(C,X)$
and $(C,X+B\bmod s)$ are independent of $B$.
Using \eqref{eq:foldrecover} at each end and cancelling
$F$ gives \eqref{eq:foldup}, since
$\rho+T^{-2}+2T^{-1/6}\le2\rho$.
\end{proof}

\paragraph{Application to an approximate input.}
Use the sides
\[
 q=2^{u_0},\quad q_1=2^{u_1},\quad b=2^e,\quad
 t=2^{u_1-n},\quad s=2^{e_b+n},\quad s'=2^{e_b}.
\]
Here $b$ denotes a side. For large $x$,
\[
 \min(q/b,t/s)\ge4^JT^{20},\qquad
 \min(q_1/t,b/s,s/s')\ge2^n,\qquad
 \min(q,q_1,b,t,s,s')\ge Y_{\rm sc}^{3n}.
\]

Suppose $y$ on the box of $d_0=d/(J+1)$ entries of side $q$
satisfies
\[
 \mathcal J_C(P)\preceq_{\delta\sqrt{d_0}} y
 \preceq_{\delta_1\sqrt{d_0}}\xi_{q_1}(\widehat P),
 \qquad d(y,\xi_q(P))\le\epsilon\sqrt{d_0}.
\]
The first comparison is required for all the indicated
large boxes, with sides repeated as needed. Suppose also
that a mismatch on a set of probability $\le 2dT^{-20}$
changes $y$ by at most $T^{-1/3}$, as follows from
the continuity estimate in Section~\ref{sec:capbox}
with the polynomial losses allowed here.

On $J+1$ independent copies put $Y=\boxplus_l c_l y_l$.
For $B$ uniform of side $b$ let $u(B)$ denote the normalized
evaluation of $H_v(Y;B)$, with clipping radius
$\lceil\varpi\Theta^5\rceil$ before rounding.

Write $o$
for the absolute rational approximation error of $y$,
assumed $\le T^{-1/2}$, with radius $\le\Theta$ and
height $\le D_P$. We take $D_P\le(H'T)^2$ for the rational
projection in \eqref{eq:bothproj}. Indeed, in
Sections~\ref{sec:initial} and~\ref{sec:shorten}, $D_P/H'$
is bounded by a fixed power of $x$ before the choice of the
power defining $T$, by the bounds on $D_1/H'$ and on
$\mathcal W(P)u_0+|P|(E_1+n^2)$, respectively.
Take $\Theta$ large enough to dominate
$d,n,J$ and the logarithms of the six sides.
For the lower comparison take the direct realizations on
the sides $Q_i$ of \eqref{scalartranslate}, so in particular
$Q_i\ge bT^{10}$. These output sides need not be separated.
Then
\begin{align}
 \xi_Q(K)&\preceq_{\delta\sqrt d+4\rho}u
       \preceq_{8\delta_1\sqrt d+8\rho}\xi_{s'}(K'),
             \label{eq:foldorder}\\
 d(u,\xi_b(K))&\le\epsilon\sqrt d+4\rho .
             \label{eq:folddistance}
\end{align}

\begin{lemma}[Rational approximation of the Taylor evaluation]
With\label{res:spowClip} the above bounds on the rational approximation to $y$,
suppose $\|y\|^2\le d_0M$. Then $u$ has an approximant of
height $D_K$ satisfying \eqref{eq:foldheight}, radius
$\le\Theta^6$ and error $\le\sqrt{J+1}\,o+T^{-2}+3/\varpi$.
For inputs differing with probability $z\le1/2$, the
distance between the two values of $u$ is at most
$2\Delta(z,d\log q)+2/\varpi$.
\end{lemma}
\begin{proof}
Use the rational
approximation to $y$ in $Y$, moving its extra coordinates on
successive copies to pairwise disjoint fresh coordinates off the
input blocks.
Each move fixes the corresponding input, so
the errors add in square by \eqref{eq:disjointmetric}.

Apply the mesh addition and projection estimates of
Section~\ref{sec:capbox}.
For $\Gamma(A)$ clip each full column observation at
$\Theta^2$ before multiplying by $\gamma_l$.
This contributes
$\le T^{-4}$ per column by the Gaussian tail since
$d\log q\le\Theta^2$ and $\Theta$ grows as a positive
power of $x$.

For the radius estimate clip the initial segments in the
first formula for $\Gamma(A)$ instead. Their coefficients
sum to $(J+2r)/D=1$. For each $v$ we obtain an approximant
$P_v$ to $H_v(Y;B)$ with
\[
 R(P_v)\le\Theta^5/2,\qquad
 d(P_v,H_v(Y;B))\le\sqrt{J+1}\,o+T^{-2},
\]
\[
 \operatorname{ht}(P_v)\le
 D_P\sum_{l=0}^J\frac{J-l+r}{J+2r}+O(T^{c_*})
 =\frac{J+1}{2}D_P+O(T^{c_*}),
\]
where $c_*$ is independent of the exponent defining $H'$.
Indeed use mesh $T^{-4}$ and radius
$O((J+1)\Theta+\Theta^2)$ in each partial sum, and center
once at the end. If $R_0$ is the resulting radius, use
\eqref{eq:bothproj} with size $(H'T)^4$, tolerance $T^{-3}$
and averaging length $\lceil4(R_0+1)^2T^6\rceil$.
The input height is bounded by
$(J+1)D_P+O(T^{c_*})\le(H'T)^4$ on taking $H'$ sufficiently
large. Section~\ref{sec:primes} gives $(H'T)^{560}\le\Lambda$.
The projection contributes at most $2T^{-3}$ in distance
and $O((R_0+1)^3T^6\log(H'T))$ in height.

Consequently clipping and rounding contribute $\le T^{-1/3}$
in normalized units at each node, by comparison with this
bounded approximation.
Also $H_v(Y;B)$ has modulus
$2\Delta(z,d\log q)$ for mismatch probability $z$, by
\eqref{eq:pushcouple} using $A+T_v\widetilde B$ as hidden
uniform.

Indeed take a single uniform $V$ independent of $(B,B')$
and set
\[
 A=V-T_v\widetilde B\bmod q,\qquad
 A'=V-T_v\widetilde{B'}\bmod q .
\]
The two rules in \eqref{eq:pushcouple} have the common term
$Y(V)$. Each initial segment of $A$ changes with probability
at most $z$, and the coefficients in the first formula for
$\Gamma$ sum to one.
Thus the modulus of $u$ is at most
$2\Delta(z,d\log q)+2/\varpi$ by contraction including
clipping, allowing one rounding at each end.

For the height use the rational approximants just obtained,
multiply by $\varpi$ and round onto a translated unit mesh
of no greater height, translating its values to integers.
The resulting normalized evaluation approximates $u$ within
$\sqrt{J+1}\,o+T^{-2}+3/\varpi$ by contraction.

Its
radius is $\le\Theta^6$.
If $\|y\|^2\le d_0 M$, the squared
norm of each integral input is at most
$2\varpi^2(d M+1)$ by \eqref{eq:foldop}.
Apply
\eqref{eq:Jheight} and divide by $3\varpi$.
Since
$\varpi=u_{\rm sc} H'D$ with $u_{\rm sc}=7/5$, we obtain
\begin{equation}\label{eq:foldheight}
        D_K\le\frac{J+1}{2}D_P+O(H'Dd(M+1)).
\end{equation}
The polynomial term and $\Theta^5\log(2\varpi\Theta^5)$
are absorbed by $H'$. By the distance assumption,
\eqref{eq:cellmoments} and the bounded logarithmic support of $P$,
\[
 d_0^{-1/2}\|y\|\le d_0^{-1/2}\|\xi_q(P)\|+\epsilon
                     \ll \sqrt{r+1}+\epsilon .
\]
Thus we may take $M\ll r+1+\epsilon^2$, in particular
$M\ll r+1$ when $\epsilon\le1$.
\end{proof}

\paragraph{Proof of the comparisons.}
\begin{proposition}[Transfer of the three Taylor estimates]
For\label{res:spowTransfer} the six sides and input $y$ specified above, the
normalized evaluation $u$ satisfies \eqref{eq:foldorder}
and \eqref{eq:folddistance}. The upper logarithmic endpoint
for $Q$ may be shortened by $O((J+1)(J+\log T))$.
\end{proposition}
\begin{proof}
First, \eqref{eq:smallgram} and the scaling estimate
following \eqref{eq:smalladd} give
\[
 d(Y,\xi_q(a))\le\epsilon\sqrt d+\sqrt d\,T^{-2/5}.
\]
Apply \eqref{eq:foldop} at the three nodes. Pass to the
integral data on both sides using the bounds on clipping
and rounding in Lemmas~\ref{res:spowClip} and~\ref{res:spowEval}. Thus
$d(u,w_b)\le\epsilon\sqrt d+T^{-1/4}$ by contraction.
Proposition~\ref{res:powArrays} now gives \eqref{eq:folddistance}.

For the lower comparison let $Q_i$ denote the desired sides.
Choose the sides $|C_i|$ in the translation range of $y$ with
\[
 \min_i |C_i|\ge T^{100}\tau^{-2}\max_i Q_i .
\]
Take the smallest side dyadic, rounding up the maximum of
this lower bound, $qT^{10}$, $\exp(T^{1/2000})$ and the
original lower bounds. From $l=J$ down to $1$, multiply
by at least $2(J+1)6^JT^{100}\tau^{-2}$ and round upwards
to a power of two. This suffices for the triangular sum
since $\binom jl3^{j-l}\le6^J$. The lower bounds involving
the shift and the prime powers in Section~\ref{sec:taylorlarge}
are absorbed by $\exp(T^{1/2000})$ for large $T$.
As $\log(1/\tau)=O(\log T)$, this construction fits after
shortening the upper logarithmic endpoint by
$O((J+1)(J+\log T))\le\Theta^3$ in the stated range.

Scaling is exact after reduction by \eqref{eq:digitpair}.
Comparison of the reductions therefore bounds the total
error from scaling the large observations by $T^{-5}$.
The product metric now gives
\[
              \mathcal J_C(a)\preceq_{\delta\sqrt d+2T^{-5}}Y.
\]
Apply \eqref{eq:foldshift} with $X=B$ at each node.
The two inputs being added are on independent blocks
at either end of the shear, so \eqref{eq:evindep}
and the clipping estimates give
$w\preceq_{\delta\sqrt d+T^{-1/4}}u$.

Replace $w$ by $\mathcal J_C(K)$ using \eqref{eq:foldlarge}.
For an independent box $V$ of sides $Q_i$ start at
$C+\widetilde V$ and add $U(C)$ last. As in
Section~\ref{sec:returnlower}, use
\[
 \Pr(\widetilde V+\widetilde B\ne\widetilde{V+B\bmod Q})
 \le \sum_i b/Q_i\le dT^{-10}.
\]
By \eqref{eq:descenddirect} this descent adds at most
$d(2\mathcal R(T^{-100})+\mathcal R(T^{-10}))$.
The total error is bounded by
\[
 \delta\sqrt d+T^{-1/4}+2\rho+
 d(2\mathcal R(T^{-100})+\mathcal R(T^{-10}))
 \le \delta\sqrt d+4\rho ,
\]
which proves the first half of \eqref{eq:foldorder}.

For the upper comparison write $y_1=\xi_{q_1}((c_l\widehat
P_i)_l)$. Then
\[
 Y\preceq_{\delta_1\sqrt d+T^{-1/3}}y_1,\qquad
 y_1\preceq_{6\sqrt d/T}\xi_t(a^+),\qquad
 y_1\preceq_{\sqrt d\,T^{-1/3}}\Gamma_t .
\]
Here $\Gamma_t$ is the same weighted sum on side $t$.
The first estimate uses scaling on the small side, the
second the last comparison in Section~\ref{sec:flagcompare}.
For the third, apply \eqref{eq:keepsmall} in column $l$
to $c_l\widehat P_i/\gamma_l\le R$ and multiply by
$\gamma_l$.

The scaling comparison after \eqref{eq:smalladd}
contributes at most $T^{-2/5}$ at each end.
Now sum in square
over the independent pairs.
Apply the composition
rule separately to the last two retaining flags.

A wrap at $q_1$ has probability $\le dt/q_1$ and contributes
at most $\sqrt{J+1}\,T^{-1/3}$ by continuity.
Thus each
of the two comparisons for $Y$ on the $t$ side contributes
$\le 2\delta_1\sqrt d+T^{-1/4}$.

Let $A,D_1,X$ be independent uniforms of sides $q,t,s$,
independent also of $B$. Start at $A+T_v\widetilde B$.
Translate by the representative of $D_1+T_v\widetilde X$
modulo $t$ and then by $-\widetilde D_1$, retaining
\[
 \xi_t(a^+,D_1+T_v\widetilde X)\boxplus\Gamma(D_1).
\]
As in \eqref{eq:foldshift}, pad the first comparison by
the second retaining flag and conversely.
The two changes
contribute $\le4\delta_1\sqrt d+2T^{-1/4}$.
Replace the result
by $A+T_v\widetilde{B+X}$, where the inner addition is
modulo $b$.

Since $\Pr(\text{a wrap in either operation})\le d4^Js/t+ds/b$,
the error is $\le\sqrt{J+1}\,T^{-1/3}$.
Add $\Gamma(A)$ last.
Put $B'=B+X\bmod b$ and
$P=\xi_t(a^+,D_1+T_v\widetilde X)\boxplus\Gamma(D_1)$.
For $W=B,B'$ the pair $(A,W)$ is independent of $(D_1,X)$.
Thus we can regroup the sum with $P$ and use
\eqref{eq:jointfix} over $(W,X)$ to obtain
\[
 H_v(Y;W)\boxplus \Pi_X P,\qquad
 \Pi_X P=H_v(\xi_t(a^+);X).
\]
The fixed cones for $(B,X)$ and $(B',X)$ coincide.
By contraction this gives
\[
 H_v(Y;\cdot)\preceq_{4\delta_1\sqrt d+T^{-1/5}}
                  H_v(\xi_t(a^+);\cdot).
\]
Apply \eqref{eq:evindep} on the integral data once more.
We have $u\preceq_{4\delta_1\sqrt d+T^{-1/6}}w_s^+$.
Compose with \eqref{eq:foldup}. The wrap has probability
$\le ds'/s\le dT^{-20}$, so by Lemma~\ref{res:spowClip}
the resulting error is at most
\[
 2(4\delta_1\sqrt d+T^{-1/6})+4\rho
     +2\Delta(dT^{-20},d\log q)+2/\varpi
 \le8\delta_1\sqrt d+8\rho .
\]
This proves the remaining bound of \eqref{eq:foldorder}.
\end{proof}
In the application $n(1+|\log\epsilon_1|)\eta=o(1)$ and
$T^{-1/8}=o(\sqrt\eta)$. Hence $8\rho\le\sqrt{d\eta}$
eventually. Together \eqref{eq:foldheight},
\eqref{eq:foldorder} and \eqref{eq:folddistance} give
the claimed normalized estimates.

\subsection{Splitting on two rational boxes}\label{sec:boxcut}\label{part:157}
For $0<\theta\le1$ we separate the two functions
$\min(a,\theta)$ and $(a-\theta)_+$ on independent boxes.
This lets us apply the translation estimates of
Section~\ref{sec:foldmask} to the second function alone.

Throughout this subsection the flags are centered over $\Q$.
Thus for every invariant $w$, \eqref{eq:invtrace} gives
$[x,w]=m(x)m(w)=0$, so $\Pi x=0$. In particular an independent
summand disappears under projection by \eqref{eq:jointfix}.

Let $A,B$ be independent uniform boxes of respective sides
$q,q'$ with $q_i'T^{20}\le q_i$ for each $i$. For $\theta$
in $[T^{-1},1]$ and $y$ fixed over the first box put
\begin{align}
 D&=A+\widetilde B\bmod q,\qquad
 M=y(D)\boxplus\theta U(B),\notag\\
 \mathcal L_2(M)&=[((M\boxplus 2U(A))\boxplus 2U(B))-2],
       \notag\\
 S_\theta y(A,B)&=[(\mathcal L_2(M)\boxplus\theta U(A))-\theta].
       \label{eq:boxcut}
\end{align}
Both subtractions use the joint variable. This rule is
nonexpanding in $y$. Suppose $0\le a\le1$ is a decreasing
array on each coordinate, and set $c=\min(a,\theta)$,
$f=(a-\theta)_+$.

\begin{proposition}[Splitting at a fixed level]
For\label{res:powSplit} $m$ coordinates with $q'T^{20}\le q$ and $a,c,f$
as above, the split in \eqref{eq:boxcut} satisfies
\begin{equation}\label{eq:boxcutdist}
 d(S_\theta\xi_q(a),\xi_q(c)\boxplus\xi_{q'}(f))
            \le \sqrt m\,T^{-1/20}.
\end{equation}
Use either the two small sides of Section~\ref{sec:smallproj}
or direct sides satisfying
\[
 \max_i\{\log q_i,\log q_i'\}\le T^{1/1000},\qquad
 Y_{\rm sc}^n/\min_i q_i'\le\tau/10 .
\]
Here and below one may use a direct realization on any side
admitting one.
\end{proposition}

\begin{proof}
We first compare the flags on one coordinate.
Use subscripts for arguments and write $g_A=\xi_q(g,A)$,
$g_B=\xi_{q'}(g,B)$. We need
\begin{align}
 d(c_D\boxplus\theta U(B),c_A\boxplus\theta U(B))
 &\le T^{-1/3},\notag\\
 d(f_D\boxplus U(A),f_B\boxplus U(A))
 &\le 2T^{-1/5}.\label{eq:boxcutpair}
\end{align}
For the first bound use \eqref{eq:keepsmall} on $c/\theta$
and scale, using \eqref{eq:smallgram}.
For the second use
\eqref{eq:keeplarge} with positive shift.
Explicitly in that
proof put $C'=C+\widetilde A$ and $j=J_f(C'+\widetilde B)$.

The comparison with $f_D$ contributes at most $2/T$ with $U(C)$
retained, by \eqref{eq:cellsmall} and \eqref{eq:cellcontinuity},
since the wrap has probability $\le q'/q\le T^{-20}$.
The comparison with $f_B$ retaining $U(C')$ now uses
\eqref{eq:cellsmall} directly.

Independence of $A$ from
$(C',B)$ gives $[j,U(A)]=0$, and \eqref{eq:hidebottom}
bounds $[j,U(C')]$ as before.
Thus the calculation with
$H=U(A)$ and $F=U(C)$ applies without reflection.

For two direct sides the argument must allow $q'/q>\tau/4$.
Couple $A,B$ to independent residues $E,H$ by full periods.
For the residue $E_D$ obtained from $D$ by its own full
periods, the three incomplete periods and the crossing at
$q$ give
\[
 \Pr(E_D\ne E+H)\le q'/q+3\tau/10\le T^{-20}+3\tau/10 .
\]
The error is $O(T^{-6})$ by continuity.
In \eqref{eq:boxcutpair} replace each full flag by the
sum of the full residue and independent quotient flags
as in \eqref{eq:coupleblocks}.
Choose the couplings on
the two blocks independently.

The identities now follow
from the shears $c\le\theta$, $f\le1$, including the
quotients as independent summands.
On these same sides
\eqref{eq:smallgram}, \eqref{eq:smalladd} and the moment
estimates follow directly by the two-approximant estimate
and \eqref{eq:digitpair}, with the same quotient
comparison for a pairing with the full flag.

For the first comparison use a direct realization $b$ of
the function $c/\theta\le1$. The shear for this function and
\eqref{eq:twicereduce} give
\[
 d(b_D\boxplus U(B),b_A\boxplus U(B))=O(T^{-6}).
\]

By \eqref{eq:smallgram}, expanding the square for the two
functions $c,c/\theta$ gives
$d(c_E,\theta b_E)^2=O(T^{-9/10})$ for $E=A,D$,
uniformly in $0<\theta\le1$.
Thus multiplication by $\theta$
followed by two replacements contributes at most
$\theta O(T^{-6})+2T^{-2/5}$.

For the second comparison
apply \eqref{eq:twicereduce} directly with the function $f$
and index $A$.
This gives error $O(T^{-6})$ for every
function between zero and one in place of $f$.

Put
\[
 X=c_D\boxplus\theta U(B),\qquad
 X'=c_A\boxplus\theta U(B),\qquad Y=f_D,\qquad Y'=f_B .
\]

By \eqref{eq:smalladd} on $D$ and \eqref{eq:disjointassoc}
on $(D,B)$, $d(M,X\boxplus Y)\le T^{-2/5}$ for $y=a_A$.
The map $\mathcal L_2$ fixes both $2X'$ and $2Y'$.
Indeed on a sum supported separately on $A,B$, its two
additions act on the corresponding summands by
\eqref{eq:disjointassoc} and cancel by \eqref{eq:cutsplit}.
Hence \eqref{eq:boxcutpair} gives
\[
 d(\mathcal L_2(2X),2X')\le2T^{-1/3},\qquad
 d(\mathcal L_2(2Y),2Y')\le4T^{-1/5},
\]
using contraction after the first addition for $2Y$.
By the product metric on $(D,B)$ and $(A,B)$,
\[
 d(X,Y)^2=d(c_D,f_D)^2+\theta^2\|U(B)\|^2,\qquad
 d(X',Y')^2=\|c_A\|^2+d(\theta U(B),f_B)^2 .
\]
Thus \eqref{eq:smallgram} and the full flag pairing give
\[
 d(X,Y)^2-d(X',Y')^2
    =-2(c,f)+2\theta m(f)+O(T^{-9/10})=O(T^{-9/10}),
\]
where $m(f)$ is the digit integral of Section~\ref{sec:smallcell}.
Indeed $cf=\theta f$ pointwise.

Put $Z=\mathcal L_2(X\boxplus Y)$. Since
$\max\{d(Z,2X'),d(Z,2Y')\}\le d(X,Y)+4T^{-1/5}$,
the midpoint inequality gives
\[
 d(Z,X'\boxplus Y')^2
 \le (d(X,Y)+4T^{-1/5})^2-d(X',Y')^2=O(T^{-19/100}).
\]
Here $d(X,Y)\ll T^{1/2000}$, by the moment estimates,
$\log q'\le T^{1/1000}$ and the bound on the depth.
Thus the cross term is $O(T^{-1/5+1/2000})$.
By \eqref{eq:disjointassoc} on $(A,B)$,
\[
 (X'\boxplus Y')\boxplus\theta U(A)
 =(c_A\boxplus f_B)\boxplus\theta U(A,B).
\]
Use \eqref{eq:cutsplit} and contraction. The error in one
coordinate is $\le T^{-2/5}+O(T^{-19/200})\le T^{-1/20}$.
The general bound in \eqref{eq:boxcutdist} follows by
\eqref{eq:disjointassoc}, \eqref{eq:cutsplit} and the
product metric.
\end{proof}

\begin{lemma}[Translation of a split flag]
Suppose\label{res:powAction} $A,B,C,E$ are independent uniform boxes with
the two splits $S_\theta$ defined on $(A,B)$ and $(C,E)$.
Let $y,z$ be fixed over $A,C$ respectively, and suppose
$y\preceq_\alpha z$ for translating $A$ by $\widetilde C$.
Translate $(A,B)$ by $(\widetilde C,\widetilde E)$
componentwise. Then
\begin{equation}\label{eq:cutaction}
 S_\theta y\preceq_{\alpha+\chi}S_\theta z ,
\end{equation}
where $\chi$ is a continuity error for $y$ at probability
\[
 \sum_i\left(\frac{|E_i|}{|C_i|}+
                   \frac{|E_i|}{|B_i|}\right),
\]
with vertical bars denoting cardinalities.
\end{lemma}

\begin{proof}
In the first line of \eqref{eq:boxcut} put
\[
 D=A+\widetilde B,\quad L=C+\widetilde E,\quad
 A'=A+\widetilde C,\quad B'=B+\widetilde E
\]
with each sum reduced on its first box. The joint full
partition is unchanged by $(B,E)\mapsto(B',E)$, so
$\theta U(B)\boxplus\theta U(E)=\theta U(B')\boxplus\theta U(E)$.

By uniformity of $A,C$ the pairs $(D,L)$ and
$(A'+\widetilde B',L)$ are each independent of $(B,E)$.
In particular, writing $M_y,M_z$ for the respective first
lines of \eqref{eq:boxcut}, \eqref{eq:disjointassoc} gives
\[
 M_y(A,B)\boxplus M_z(C,E)
 =(y(D)\boxplus z(L))\boxplus\theta U(B,E).
\]
After translation the same formula holds with $D$ replaced
by $A'+\widetilde B'$. First change $D$ to $D+\widetilde L$
at distance $\le\alpha$ with $z(L)$ retained.
Only crossings in $C$ and $B$ can affect the subsequent change,
so, with both sums reduced on the first box,
\[
 \Pr(D+\widetilde L\ne A'+\widetilde B')
 \le\sum_i\left(|E_i|/|C_i|+|E_i|/|B_i|\right).
\]
The error for $M$ is therefore at most $\alpha+\chi$.
The two additions inside $\mathcal L_2$ preserve
it by the addition rule following \eqref{eq:cutsplit},
using the exact comparisons of $U(A)$ with $U(C)$
and of $U(B)$ with $U(E)$.

Apply that rule for subtraction,
then for the last addition and subtraction.
This proves
\eqref{eq:cutaction}.
\end{proof}
Let $\omega_y(t)$ be the supremum of the distances between
realizations of $y$ on coupled inputs whose probability of disagreement
is at most $t$.
By contraction of subtraction on a common refinement and the
full partition bound on each summand,
\[
 \max\{H(A),H(B)\}\le S
 \quad\Longrightarrow\quad
 \omega_{S_\theta y}(t)\le\omega_y(t)+20\Delta(t,S).
\]

\paragraph{The comparisons on the second box alone.}
\begin{lemma}[Translation on the second box]
For\label{res:spowSecond} $u$ as in Proposition~\ref{res:spowTransfer}, take
$2^e=b$, $2^{e_b}=s'$ in \eqref{eq:foldorder},
$e_x=e-2n$, $e_c=e_b-4n$, and assume $2^n\ge T^{20}$
and $T^{-1/20}=o(\eta)$. Use the admissible small sides for
the indicated arrays and assume $e_x\ge e_b$.
Put $|A_i|=2^e$, $|B_i|=2^{e_x}$, $v=S_\theta u$ and
$Z=(K-\theta)_+=(K'-\theta)_+$. Denote the two normalized
errors in \eqref{eq:foldorder} by $\alpha,\alpha_1$.
For translations of $B$ alone, retaining $A$ in $v$, we have
\begin{align}
 \xi_Q(Z)&\preceq_{(2\alpha+\eta)\sqrt d}v,\qquad
 v\preceq_{(2\alpha_1+\eta)\sqrt d}\xi_{2^{e_c}}(Z).
 \label{eq:cutorder}
\end{align}
Here $Q_i\ge 2^{e_x}T^{10}$ in the translation range,
whose upper logarithmic endpoint can be reduced by
$O(\log T)$.
\end{lemma}
\begin{proof}
For the lower comparison take a pair $C,E$
of independent large boxes, $|E_i|=Q_i$ and
$|C_i|=\lceil T^{30}\max(2^e,Q_i)\rceil$.

Translate them
by $A,B$, respectively.
Apply Lemma~\ref{res:powAction} to
$\xi_{|C|}(K)\preceq_{\alpha\sqrt d}u$.
Here $\xi_{|C|}$ uses the individual sides of $C$.
The continuity term is $\le T^{-2}$ by
\eqref{eq:cellcontinuity}.

Replace the first split flag at both ends by the product
from Proposition~\ref{res:powSplit}. The cap is on $C$
or $C+\widetilde A$, each independent of $(E,A,B)$.
Projection over this triple removes the cap by
\eqref{eq:jointfix}. Since $(E+\widetilde B,A,B)$ determines
$(E,A,B)$ and conversely, the same projection retains both
remaining sums. The lower comparison thus has error at most
\[
 \alpha\sqrt d+T^{-2}+2\sqrt d\,T^{-1/20}
 \le(\alpha+\eta)\sqrt d .
\]

For the upper comparison take instead $|C_i|=2^{e_b}$,
$|E_i|=2^{e_b-n}$.
Apply \eqref{eq:cutaction} to
$u\preceq_{\alpha_1\sqrt d}\xi_{2^{e_b}}(K')$.
Here the two ratios in Lemma~\ref{res:powAction} give
\[
 \sum_i\left(\frac{|E_i|}{|C_i|}+\frac{|E_i|}{|B_i|}\right)
 =d(2^{-n}+2^{e_b-n-e_x})\le 2dT^{-20}.
\]
By Lemma~\ref{res:spowClip} the continuity term is
$\le T^{-1/2}$. After \eqref{eq:boxcutdist} the retaining flag
is the sum of the cap on $C$ and $\xi_{2^{e_b-n}}(Z,E)$,
with total comparison error
$h=\alpha_1\sqrt d+T^{-1/2}+2\sqrt d\,T^{-1/20}$.

Translate only $E$ by a fresh uniform of side $2^{e_c}$
retaining $\xi_{2^{e_c}}(Z)$, with error $6\sqrt d/T$ by
Section~\ref{sec:flagcompare}.
Write $R$ for this fresh uniform. In the composition rule
of Section~\ref{sec:flagcompare} the net shift is
\[
 (0,\widetilde{E+\widetilde R}-\widetilde E)
 =(0,\widetilde R)
\]
except on a set of probability $\le d2^{-3n}$.
By the modulus of $v$ and Lemma~\ref{res:spowClip} the
exceptional set contributes at most $T^{-1/2}$. Thus
$2h+12\sqrt d/T+T^{-1/2}\le(2\alpha_1+\eta)\sqrt d$,
as required.
\end{proof}
Contraction and \eqref{eq:boxcutdist} show that the
absolute distance error relative to the product of the cap
and $Z$ increases by at most $\sqrt d\,T^{-1/20}$.
The rational approximation used in \eqref{eq:boxcut}
has error at most $o_u+T^{-9/10}$ and height at most
$D_K+H'$, if $o_u$ denotes the input approximation error.

Indeed apply the clipping, mesh and projection calculations
of Section~\ref{sec:capbox} to the displayed formula for
$S_\theta$.
Its four additions have bounded coefficients,
and subtraction is addition of the indicated negative full
flag followed by projection.

Thus the old height enters once,
the added heights are polynomial in $T$ and the radius is
polynomial in the input radius and the box entropies.
For an explicit radius when all these bounds are $\le R_0$
one may clip each full flag at $(R_0+1)\log T$,
keep the sums uncentered up to each projection and use
a radius $\le 1000(R_0+1)\log T$ after centering, for
large $T$.
The Gaussian tail is $o(T^{-4})$.

\begin{proposition}[Recovery on a smaller box]
Suppose\label{res:powRecovery} $v$ on $m$ entries of side $b$ has
\[
 \xi_Q(Z)\preceq_{\lambda\sqrt m}v
       \preceq_{\lambda_1\sqrt m}\xi_a(Z),
 \qquad b\ge aT^{20},\qquad a\ge sT^{20}.
\]
Require the lower comparison for all admissible $Q$ with
$Q_i\ge bT^{10}$, including sides with logarithm near
$T^{1/2000}$ above $\log b$.
Let $Z$ be a decreasing array of depth at most $n$ with
values in $[0,1]$ supported in a logarithmic interval of
length at most two. Assume the small sides $a,s$ are
admissible for $Z$ as in Section~\ref{sec:smallcell},
$m\le T^{1/1000}$ and $T^{-1/4}=o(\eta)$.

Suppose the modulus of continuity of $v$ is bounded by
\[
 C_*\Delta(t,T^{1/1000})+e_0,\qquad
 C_*\le T^{1/100},\qquad e_0\le T^{-1/3}.
\]
For an independent uniform box $X$ of side $s$ put
\[
 v_s(X)=\Pi_X\big(v(B+\widetilde X)\boxplus U(B)\big),
           \qquad |B_i|=b .
\]
Then, for $0\le\lambda,\lambda_1\le1$,
\begin{align}
 d(v_s,\xi_s(Z))&\le
       \sqrt{30mn(\lambda+\lambda_1+\eta)},\notag\\
 \xi_Q(Z)&\preceq_{(\lambda+\eta)\sqrt m}v_s.
\label{eq:sideback} \end{align}
The second conclusion holds for $Q_i\ge sT^{10}$ in the same
range after shortening the upper logarithmic endpoint by $O(\log T)$.
\end{proposition}

\begin{proof}
For the norm let
$D$ be independent of $(X,B)$ with side $a$, and put
\[
 V=B+\widetilde X\bmod b,\quad W=D-\widetilde X\bmod a,
 \quad Y=\xi_a(Z,D),\qquad F=U(B).
\]
Use the upper comparison in reverse, starting at $V$,
and add $F$ last on both sides. Thus
\begin{align*}
 E_0&=(v(V)\boxplus Y)\boxplus F,\\
 E_1&=(v(V-\widetilde D)\boxplus Y)\boxplus F,
 & d(E_0,E_1)&\le\lambda_1\sqrt m .
\end{align*}
Read the arguments of $v$ modulo $b$ and set
$E_2=v(B-\widetilde W)\boxplus F$. By independence of
$D$ from $(X,B)$ and of $(B,W)$ from $X$,
\eqref{eq:disjointassoc} and \eqref{eq:jointfix} give
\[
 E_0=(v(V)\boxplus F)\boxplus Y,\qquad
 \Pi_X E_0=v_s,\qquad \Pi_X E_2=0 .
\]
Indeed $E_2$ is independent of $X$ and $\Pi E_2=0$
by centering over $\Q$. For
$E'_1=v(V-\widetilde D)\boxplus F$ contraction gives
$d(E_1,E'_1)\le\|Y\|$. Modulo $b$,
$V-\widetilde D=B-\widetilde W$ unless
$\widetilde W\ne\widetilde D-\widetilde X$, an event
of probability $\le ms/a$. Hence
\[
 d(E_1,E_2)\le \|Y\|+C_*\Delta(ms/a,T^{1/1000})+e_0
              \le \|Y\|+T^{-1/4}.
\]
Consequently $\|v_s\|\le\|\xi_a(Z)\|+\lambda_1\sqrt m+T^{-1/4}$.

For the lower comparison take a fresh large box $C$ of
sides $Q_i\ge bT^{10}$. Compare the sums of $\xi_Q(Z)$
with $v(V)\boxplus F$ at successive large arguments
\[
 C,\qquad C_1=C+\widetilde V,\qquad
 C_2=C_1-\widetilde B,\qquad C'=C+\widetilde X .
\]
All four arguments are independent of $(B,X)$ separately.
For the first shift retain $v(V)$ and for the second retain
$F$.
In each case use the addition rule after
\eqref{eq:cutsplit} with zero on the large side and the other
retaining term on the small side.

This does not require
independence of $V$ and $B$.
The first term is $\lambda\sqrt m$.
In the second shift the ratio $b/Q_i$ can be as large as
$T^{-10}$.
Use \eqref{eq:wraptransport} with $r=b/Q_i$,
$c=B$, replacing coordinates successively as in
\eqref{eq:taylorle}.

Its total term is $O(m T^{-7/2})$.
The wrap at $b$ in forming $B+\widetilde X$ has probability
$\le ms/b\le mT^{-20}$.
By \eqref{eq:cellcontinuity}
the errors of the last two changes together are at most
$T^{-2}$.

Project over $(C,X)$, equivalently $(C',X)$.
At either end \eqref{eq:jointfix} leaves the large flag
unchanged and replaces the retaining sum by $v_s$.
This
gives the second comparison of
\eqref{eq:sideback}, in fact with $T^{-1}$ in place of
$\eta$ for $Q_i\ge bT^{10}$.
For arbitrary requested sides in the large range with
$Q_i\ge sT^{10}$, first use
\[
 L_i=\lceil T^{30}\max(b,Q_i)\rceil .
\]
Here the large range includes sides of logarithm near
$T^{1/2000}$ above $\log b$ in our applications.
Thus
$L_i$ is available on shortening the upper logarithmic
endpoint by $O(\log T)$.
Apply \eqref{eq:descenddirect}
with shift $\widetilde X$, side ratios $Q_i/L_i\le T^{-30}$
and wrap probabilities $\le s/Q_i\le T^{-10}$.

The additional error is $O(mT^{-7/2})\le T^{-1/2}$.

For the pairing use the stronger comparison before descent.
Put $g=\sum_i g(Z_i)\le2mn$. On the large sides,
\eqref{eq:pairtransport} and \eqref{eq:cellsmall} give
\[
 [v_s,\xi_s(Z)]\ge g-(\lambda+T^{-1})\sqrt m
       (\sqrt g+\sqrt{m/T})-O(m\sqrt n/T).
\]
Indeed take $\xi=J=\xi_Q(Z)$ and $u=v_s$ in
\eqref{eq:pairtransport}, with $\log Q_i$ near
$\log b+T^{1/2000}$. Then $h_0\le\sqrt m/T$ by
\eqref{eq:cellsmall} and $|\|J\|^2-g|\le m/T$.
For $h=\lambda_1\sqrt m+T^{-1/4}$, the norm bound gives
\[
 \|v_s\|^2\le g+m/T+2h\sqrt{g+m/T}+h^2.
\]
Thus $h_0(\|J\|+\|v_s\|)=O(m\sqrt n/T)$, and using
$\|\xi_s(Z)\|^2\le g+m/T$ yields
\[
 d(v_s,\xi_s(Z))^2
 \le 2(\lambda+\lambda_1)\sqrt{mg}+m\lambda_1^2
       +O\big(m\sqrt n\,T^{-1/4}\big).
\]
Since $g\le2mn$, $\lambda_1^2\le\lambda_1$ and
$T^{-1/4}=o(\eta)$, this proves \eqref{eq:sideback}.
\end{proof}
By the same height calculation as for \eqref{eq:boxcut}
the final projection increases the term by at most $H'$
and the absolute rational approximation error by at most
$T^{-9/10}$.

\subsection{The initial real layers and the dyadic levels}
\label{sec:initialreal}\label{part:158}
Starting from the norm and the two translation inequalities of
Section~\ref{sec:initial}, we first derive the distance bound
\eqref{eq:firstreal}. Repeated splitting at $\theta=1/2$ as in
Section~\ref{sec:boxcut} then yields the dyadic truncations of
Section~\ref{part:37}.

Keep the six sides used in \eqref{eq:foldorder}, with
$q=2^{u_0}$ and $q_1=2^{u_1}$ as in Section~\ref{sec:initial}.
In particular
\[
 e=u_0-3J-2n,\qquad e_b=u_1-3J-4n,\qquad
 (e-2n)-e_b=u_0-u_1\ge20\log_2 T .
\]
The last inequality follows from the dyadic rounding in
Section~\ref{sec:capbox}. The smaller sides need not satisfy
\eqref{eq:scalarname}, so we must extend the upper comparison
before applying Proposition~\ref{res:powRecovery}.

Use $J=1200n$, $r=n$, $\gamma=1/20$, and $k_-$ defined
using $\epsilon$ of Section~\ref{sec:initial} in place
of $\epsilon_1$.
The support of $P_i$ there satisfies
$5/7\le\mu/L\le3/2$ and contains the full central cells.

The inequality $P_i(j,k)\le n(P_i(j,k)-P_i(j+1,k))$
is immediate.
All intermediate sides of exponent at least
$u_*=u_1-3J-6n$ satisfy the rectangle size condition after
increasing the absolute constant $C$ of Section~\ref{sec:capbox}.

Indeed one can take a prime $p$ between $4/\epsilon$ and
$10/\epsilon$ for that condition, and it suffices to have
\[
             2^{u_1}\ge 2^{3J+6n}(10/\epsilon)^nT^{c}
\]
for fixed sufficiently large $c$. Since $J/n=1200$ this
changes only the constant in $(C/\epsilon)^n$.

\begin{lemma}[Initial comparisons from a norm bound]
Take\label{res:spowInitial} the initial layers of Section~\ref{sec:initial} with
the exponents above. Assume the two translation bounds of
normalized errors $\delta,\delta_1$ and
$\nu_1^2\le C'Mn\log n$. The normalized errors in the two
comparisons at $e,e_b$ are at most
$\delta+\sqrt\eta$ and $8\delta_1+\sqrt\eta$, respectively.
\end{lemma}
\begin{proof}
For the comparisons in Proposition~\ref{res:spowTransfer}
the distance hypothesis supplies only the norm bound
for Lemma~\ref{res:spowClip}.
Use instead $\nu_1^2\le C'Mn\log n$
there.
The descent in the lower comparison still uses
direct realizations at the large sides.

For the upper comparison assume $s'T^{20}\le s$, with $s'$
a small side. Translate $C$ by a fresh box $V$ of
common logarithmic side near $T^{1/2000}/2$. The proof of \eqref{eq:foldup}
before substituting $C'$ and then \eqref{eq:cellshift} with
intermediate logarithmic side near $T^{1/2000}/4$ give
\[
 w^+\preceq_\rho\mathcal J_V(K')
 \preceq_{3\sqrt d/T}\xi_{s'}(K').
\]
Composition gives error at most $2\rho+6\sqrt d/T+T^{-2}$.
For the wraps use
\eqref{eq:cellcontinuity} and contraction on the Taylor
coordinates.
Now substitute $C'$, add $F$ and use
\eqref{eq:foldrecover} exactly as before.

The result
is \eqref{eq:foldup} with $4\rho$ in place of $2\rho$.
The resulting multiple of $\rho$ in \eqref{eq:foldorder}
is still $\le\sqrt{d\eta}$ eventually.
This proves the asserted bounds.
\end{proof}

Apply \eqref{eq:boxcut} to the flag of
Lemma~\ref{res:spowInitial} at $e$ with second exponent $e-2n$.
For the upper bound repeat the proof of Lemma~\ref{res:spowSecond}
with the two retaining exponents
$e_b,e_b-\lfloor n/2\rfloor$ and the final retaining
exponent $e_b-n$.

All ratios used to control wraps still
exceed $T^{20}$.
In particular the split comparison
on the two retaining boxes is the small case of
\eqref{eq:boxcutdist}.
Project the result of
\eqref{eq:boxcut} over its second input.

This preserves
both comparisons by \eqref{eq:jointfix}, since the
discarded input does not enter the translations.
The
modulus is preserved by \eqref{eq:pushcouple}.
In the
lower comparison one may keep $\alpha+\eta$ in place
of $2\alpha+\eta$, by its proof.

Apply Proposition~\ref{res:powRecovery}
with target exponent $u_*=e_b-2n$.
We obtain the array
$Z$ of \eqref{foldprofile}, with normalized errors
\begin{align}
 \epsilon_Z&\le C\sqrt{n(\delta+\delta_1+\sqrt\eta)},&
 \delta_Z&\le\delta+2\sqrt\eta .\label{eq:firstreal}
\end{align}
The two errors here concern distance and lower translation.
In particular no distance assumption on the initial linear
layers has entered. The added term after \eqref{eq:foldheight}
is $O(H')$, and the absolute approximation error is at most
$\sqrt{J+1}\,o_1'+O(T^{-9/10})$. This gives the initial
height bound stated in Section~\ref{sec:initial}.

\begin{lemma}[Descent with a distance estimate]
Let\label{res:powDescent} $A,B$ be independent uniform boxes with $m$ coordinates
and smaller sides as in Section~\ref{sec:smallproj}, with
$T^{20}|B_i|\le |A_i|$ and $\log |A_i|\le T^{1/2000}$.
For decreasing arrays $0\le a_i\le1$ under the common
support rectangle of that section, suppose $y$ is fixed
over $A$ and $d(y,\xi_A(a))\le E$, where subscripts denote
the corresponding boxes. Put
\[
                 y'(B)=\Pi_B(y(A+\widetilde B)\boxplus U(A)).
\]
Then
\[
 d(y',\xi_B(a))\le E+2\sqrt m\,T^{-1/5}.
\]
For $T$ larger than the required fixed powers of $m$,
\[
 \xi_Q(a)\preceq_\alpha y
 \quad\Longrightarrow\quad
 \xi_Q(a)\preceq_{\alpha+T^{-1/3}}y' .
\]
Assume the hypothesis for every admissible large box
with $Q_i\ge |A_i|T^{10}$, including the intermediate
sides used below. The conclusion holds for $Q_i\ge |B_i|T^{10}$
in the same large range after decreasing the upper logarithmic
endpoint by $O(\log T)$.
\end{lemma}

\begin{proof}
The second inequality of \eqref{eq:boxcutpair} uses only
$0\le f\le1$. Apply it with $f=a_i$ and sum in square.
By \eqref{eq:jointfix} and contraction,
\[
 d(y',\xi_B(a))\le d(y,\xi_A(a))+
       \left(\sum_{i=1}^m4T^{-2/5}\right)^{1/2}.
\]
For the lower comparison take a fresh independent box with coordinates
$C_i$ of sides $L_i=\lceil T^{30}\max(|A_i|,Q_i)\rceil$.
Set $V_i=A_i+\widetilde B_i\bmod |A_i|$. As in
\eqref{eq:sideback}, retain $y(V)\boxplus U(A)$ and compare
the realizations on
\[
 C,\quad C+\widetilde V,\quad
 C+\widetilde V-\widetilde A,\quad C+\widetilde B.
\]
The first step uses the hypothesis at sides $L_i$, since $V$
is uniform and independent of $C$. For the second,
$C+\widetilde V$ is uniform conditionally on $(A,B)$.
Thus \eqref{eq:wraptransport} applies with $c=A$.
In each step add the other retaining summand by the rule
after \eqref{eq:cutsplit}, with zero on the large side.
Each large argument is uniform independently of $(A,B)$,
even though $V$ and $A$ may be dependent.
The last two arguments differ only at carries, since
\[
 \widetilde V_i-\widetilde A_i=\widetilde B_i-
 |A_i|\mathbf1_{\{\widetilde A_i+\widetilde B_i\ge |A_i|\}}.
\]
The carry probability is at most $|B_i|/|A_i|$.
Since $H(A)\le mT^{1/2000}\le T$, by \eqref{eq:wraptransport} and
\eqref{eq:cellcontinuity} the displacement is thus bounded by
\[
 \alpha+\sum_i\big(\mathcal R(|A_i|/L_i)
                      +\mathcal R(|B_i|/|A_i|)\big).
\]
Project over $(C,B)$, equivalently $(C+\widetilde B,B)$.
By \eqref{eq:jointfix} the retaining sum becomes $y'(B)$.
Now \eqref{eq:descenddirect} with $t_i\le |B_i|/Q_i$
adds at most
\[
 \sum_i\big(2\mathcal R(Q_i/L_i)+\mathcal R(|B_i|/Q_i)\big).
\]
The total increase is $O(mT^{-7/2})\le T^{-1/3}$.
Neither bound requires an upper comparison. For the rational
approximants used below the height increment is polynomial
in $T$ by the proof of \eqref{eq:boxcut}.
\end{proof}

\paragraph{Successive bisections.}
Let $0\le Z\le1$ be supported on $0\le k<\lceil\log2/\eta\rceil$.
Take $u\ge7n$ and $h_0$ bisections with $D_0=2^{h_0}$
polynomial in $x$. At stage $j$ use the common exponent
\[
 \tilde u_j=u-2j\ell,\qquad \ell=\lceil30\log_2 T\rceil .
\]

\begin{lemma}[Propagation through dyadic bisection]
Start\label{res:spowBisect} with the decreasing digit arrays $Z$ above and an
approximation on side $2^u$ of height
$D_{\rm in}\le (H'T)^2$ and polynomially bounded radius.
Use the scales of Section~\ref{sec:foldmask}, with the
number of entries, $D_0$, $u$ and the initial radius
bounded by fixed powers of $x$ before choosing the power
defining $T$. Assume $n\ge x^\vartheta$ for fixed $\vartheta>0$,
as in the application, and use the lower comparison throughout
the large-side range of Lemma~\ref{res:powDescent}, with room
to decrease its upper logarithmic endpoint by
$O((h_0+1)\log T)$. Write $E_j,L_j$ for the
normalized distance and lower translation errors at stage
$j$. For $j<h_0$ the passage to exponent $\tilde u_{j+1}$
produces the arrays $Z_{j+1,p}=\min(1,(2^{j+1}Z-p)_+)$,
$0\le p<2^{j+1}$, with
\[
 \max\{E_{j+1}-2E_j,L_{j+1}-2L_j\}\le T^{-1/25}.
\]
The upper logarithmic endpoint decreases by $O(\log T)$
per stage. The final height is at most $D_0(D_{\rm in}+H')$.
\end{lemma}
\begin{proof}
Apply \eqref{eq:boxcut}
simultaneously to the list with $\theta=1/2$ and the
second exponent smaller by $\ell$.
Multiply the result
by two, then decrease both exponents to $u-2(j+1)\ell$
by Lemma~\ref{res:powDescent}.
Since $h_0=O(\log x)$ and $\ell=O(\log x)$,
$2h_0\ell=O((\log x)^2)=o(n)$. Put $m_j=2^jm_{\rm in}$
for $m_{\rm in}$ initial entries. At stage $j<h_0$ the two sides
after splitting, and the common side after descent, are
\[
 q=2^{\tilde u_j},\qquad q'=2^{-\ell}q,\qquad
 q''=2^{-\ell}q'\ge2^{6n}.
\]
Thus $q/q'=q'/q''=2^\ell\ge T^{30}$ and
$\log q\le u\log2\le T^{1/2000}$ by the choice of $T$.
For the smaller sides
use $p=5$ in Proposition~\ref{res:flcell}. The interval has
endpoint ratio at most $2e^\eta\le5(1-1/t)$, and
\[
 2^{6n}/5^n=(64/5)^n\ge\max\{4/\tau,T^{1000}\}
\]
eventually since $\tau^{-1}$ is polynomial in $T$.
The function rule on each old entry is
\[
            z\longmapsto\big(\min(2z,1),(2z-1)_+\big).
\]
Thus the entries at stage $j$ are
\[
 Z_{j,p}=\min(1,(2^jZ-p)_+),\qquad 0\le p<2^j,
\]
since the two images of $Z_{j,p}$ are $Z_{j+1,2p}$ and
$Z_{j+1,2p+1}$.

For the lower comparison take independent large boxes of
sides $Q_i,Q'_i$ for the two split components, with
$Q_i\ge T^{30}Q'_i$ and $Q'_i\ge T^{30}q$.
In Lemma~\ref{res:powAction} use the pairs of sides
$(Q_i,Q'_i)$ and $(q,q')$. The probability there is at most
\[
 \sum_{i\le m_j}(q'/q+q'/Q'_i)\le 2m_j T^{-30}.
\]
Thus the continuity error is $O(m_j T^{-7/2})$ by
\eqref{eq:cellcontinuity}, before normalization.
Apply
\eqref{eq:boxcutdist} on the pair of large boxes, retaining
both components this time.
On either small side the scaling estimate after
\eqref{eq:smalladd}, applied to $2f$ with factor $1/2$, gives
\[
 d(2\xi(f),\xi(2f))\le 2T^{-2/5}
 \qquad(0\le f\le1/2).
\]
It applies to both split functions. The same estimate on the
direct sides follows from the direct version of \eqref{eq:smallgram}
in the proof of Proposition~\ref{res:powSplit}.

We justify the order of the two descents. Given final direct
sides $W_i,W'_i\ge q''T^{10}$ in the large range, set
\[
 C_i=\lceil T^{30}\max(q,W_i)\rceil,\qquad
 C'_i=\lceil T^{30}\max(q',W'_i)\rceil .
\]
Choose the sides in the split comparison above to be
\[
 Q'_i=\lceil T^{30}\tau^{-2}\max(q,C_i,C'_i)\rceil,\qquad
 Q_i=\lceil T^{30}Q'_i\rceil .
\]
First apply \eqref{eq:descenddirect} to the doubled arrays
on the entire list, from $(Q_i,Q'_i)$ to $(C_i,C'_i)$.
The side ratios and the bounds
$q/C_i,q'/C'_i$ for the wrap probabilities are all $\le T^{-30}$.
This removes the ordering restriction on the two direct sides.
The resulting comparison is precisely the hypothesis used
at the intermediate sides in the proof of
Lemma~\ref{res:powDescent}. Apply that proof to the list
with small sides $(q,q')$, common new side $q''$ and
requested direct sides $(W_i,W'_i)$. Since $\tau^{-1}$ is
polynomial in $T$, the total decrease in the upper logarithmic
endpoint is $O(\log T)$.

More explicitly, put $b_j=\sqrt{m_j}\,T^{-1/20}$ and
$c_j=2\sqrt{2m_j}\,T^{-2/5}$. The error in splitting a list
of realizations is at most $b_j$ and the error in replacing
the dilated realizations by those of the dilated arrays is
at most $c_j$. For distance, use contraction on the small
side, then Lemma~\ref{res:powDescent}. For translation, the
replacement on the large side occurs at both ends of the
comparison. Thus
\[
\begin{aligned}
 \sqrt{2m_j}\,E_{j+1}
 &\le 2(\sqrt{m_j}E_j+b_j)+c_j+2\sqrt{2m_j}\,T^{-1/5},\\
 \sqrt{2m_j}\,L_{j+1}
 &\le 2\sqrt{m_j}L_j+4b_j+2c_j+O(T^{-1/3}).
\end{aligned}
\]
Here $m_j\le D_0m_{\rm in}$, so the wrap and descent
errors are absorbed uniformly by choosing the power of $T$
after the bounds on the list lengths. Dividing by
$\sqrt{2m_j}$ gives
\[
 \max(E_{j+1}-\sqrt2 E_j,L_{j+1}-\sqrt2 L_j)
 \le 2\sqrt2\,T^{-1/20}+4T^{-2/5}+2T^{-1/5}
       +O(T^{-1/3})\le T^{-1/25}.
\]

Write $d_j$ for the height at stage $j$, with $d_0=D_{\rm in}$.
With accuracy $O(T^{-2})$ at each stage, the mesh calculation
gives
\[
 d_{j+1}\le2d_j+H',\qquad o_{j+1}\le2o_j+T^{-1},
 \qquad o_{h_0}\le D_0o_0+(D_0-1)T^{-1}.
\]

For $m_{\rm in}$ initial entries, clip all full partitions
at the common radius
\[
 R_F=(1+\sqrt{H_*})\log T,\qquad H_*=4m_{\rm in}D_0u\log 2 .
\]
Indeed at stage $j<h_0$ the split uses $2^jm_{\rm in}$
pairs of arguments and the subsequent projection uses
$2^{j+1}m_{\rm in}$ pairs, all of sides $\le2^u$.
The larger boxes used to prove the lower comparison
do not occur in either sum.

For the old approximants
no clipping is necessary.
Each addition increases the
radius before centering by at most $2R_F+1$ and each
projection by at most one.
To apply \eqref{eq:bothproj},
center the mesh sum just before each projection.

Each sum has mean zero before rounding by additivity.
The change in mean is at most $4T^{-4}$, so centering
and projection together increase the radius by at most one.

The output of \eqref{eq:bothproj} is centered.
The split
uses four positive full terms and two negative full terms,
each of coefficient at most two.
The change to the common
side uses one more full term, on the joint box.

Including the dilation by two gives
\[
 R_{j+1}\le4R_j+100(R_F+1),\qquad
 R_{h_0}\le D_0^2R_0+\tfrac{100}{3}(D_0^2-1)(R_F+1).
\]
In particular the radii are polynomial in $x$.
Take size $(H'T)^4$ in \eqref{eq:bothproj}, allowed by
Section~\ref{sec:primes}. Indeed the height through the
previous stages satisfies the sharper induction bound
\[
d_j\le2^jD_{\rm in}+(2^j-1)H'.
\]
The bounded number of additions and projections in the
next stage contributes only a polynomial in $T$ times
$\log(H'T)$ by Section~\ref{sec:capbox}. This is $o(H')$
for the chosen exponent in $H'$, so even after dilation
the height is $\le 2^{j+1}(D_{\rm in}+H')<(H'T)^4$.
This justifies the size at every intermediate projection
and gives the asserted bound $D_0(D_{\rm in}+H')$.
\end{proof}

Keep the approximating flag fixed and replace the target by
\[
 \lfloor Z_{h_0,p}\rfloor=\mathbf1_{\{p+1\le D_0Z\}} .
\]
For fixed digit and parameter write $D_0Z=b+\rho$,
$b=\lfloor D_0Z\rfloor$.
The entries with $p<b$ are one and those with $p>b$ are
zero. Only $p=b<D_0$ can contribute the squared error $\rho^2$.
Consequently
\[
 \frac1{D_0}\sum_{p<D_0}\sum_{j<n}\int
 \big|Z_{h_0,p}-\lfloor Z_{h_0,p}\rfloor\big|^2\frac{\dd\mu}{\mu}
 \le\frac{n(\log2+\eta)}{D_0}<\frac n{D_0}.
\]
By \eqref{eq:smallgram} the normalized distance increases
by at most $\sqrt{n/D_0}+T^{-1/3}$.

To retain the lower comparison
translate first a larger box with the fractional functions
by the small input.
A still larger box with the integer
functions is controlled by the fractional box by
\eqref{eq:largeshear}.

In detail, let $X$ be the small input, $B$ the auxiliary
box for the fractional functions and $A$ the larger box for
their integer parts, all independent. Take their sides with
$|B_i|\ge T^{30}|X_i|$ and
$|A_i|\ge T^{30}\tau^{-2}|B_i|$, increasing them if necessary
for the requested final sides. Write $B'=B+\widetilde X$
and $A_0=A-\widetilde B$, with sums reduced on their own boxes.
Compare the sum of the integer realization, the fractional
realization and the retained flag on $X$ along
\[
 (A,B),\quad (A_0,B),\quad (A_0,B'),\quad
 (A_0+\widetilde B',B'),\quad (A_0+\widetilde B',B).
\]
The first and third changes use \eqref{eq:largeshear} since
the integer arrays are bounded by the fractional ones.
The second and fourth use the lower comparison for $B$,
in opposite directions. Indeed $A_0$ and $A_0+\widetilde B'$
are each uniform independently of $(B,X)$, so the additional
summand is allowed by \eqref{eq:disjointassoc}.
Modulo $|A_i|$ the final argument of the integer realization is
\[
 A_i+\widetilde X_i-|B_i|
 \mathbf1_{\{\widetilde B_i+\widetilde X_i\ge |B_i|\}}.
\]
Replacing it by $A_i+\widetilde X_i$ therefore changes it
with probability at most $|X_i|/|B_i|\le T^{-30}$.
Now $B$ is independent of $(A,X)$, so its summand cancels
by \eqref{eq:disjointmetric}. Apply \eqref{eq:descenddirect}
to pass to the requested sides. By \eqref{eq:cellcontinuity}
and the bounds on the list length, the normalized error
apart from $2L_{h_0}$ is $O(T^{-1/3})$.
Iterating the bounds in Lemma~\ref{res:spowBisect} gives
\[
 E_{h_0}\le D_0E_0+(D_0-1)T^{-1/25},\qquad
 L_{h_0}\le D_0L_0+(D_0-1)T^{-1/25}
\]
before taking integer parts. The final composition doubles
the latter bound at most, up to the wrap and descent errors.
Since $T^{-1/25}=o(\eta)$, the final errors are at most
\begin{equation}\label{eq:dyadresult}
      D_0(E_0+\eta)+\sqrt{n/D_0},\qquad 2D_0(L_0+\eta).
\end{equation}
The new common exponent is in $[u-n,u]$.

\subsection{From the residue calculation to the intermediate function}
\label{sec:midtransfer}\label{part:159}
The depth $g(\mu)$ in Section~\ref{sec:shorten} can vary
from one family to another. We use the residue identity
\eqref{eq:varydepth} to pass from $\one_{j<g(\mu)}$ to
$D^g/(10r)$, keeping track of the distance, translation
and height bounds through this change.

Write $d_0$ for the number of families before adjoining the
coefficient index and $d=(r+1)d_0$. Put
\[
 q=2^{e_{\rm side}},\quad b=2^{e'},\quad
 b(r+1)3^rT^{10}\le q,\qquad \varpi=2H'/5 .
\]
Use the scale assumptions of Section~\ref{sec:foldmask}, now
with $h=n$ and with $q,b\ge Y_{\rm sc}^{3n}(H'T)^c$
for a sufficiently large fixed $c$.
Enlarge $\Theta$ to
bound $d,n\log Y_{\rm sc},\log q,\eta^{-1}$ and the old
radius, before choosing the power of $T$.

Take $1\le r\le n$. In each family let $g$ be integer valued,
constant on the mesh cells, $0\le g\le n$, and zero outside
the permitted central cells $\mathcal J\subset[3\varpi,4\varpi]$
of \eqref{eq:varydepth}. Set
\[
 a_j(\mu)=\one_{j<g(\mu)},\qquad B=\frac{D^g}{10r},\qquad
 c_i=\frac{r-i}{r}\quad(0\le i\le r).
\]
Suppose $y$ on side $q$ satisfies
\[
 d(y,\xi_q(a))\le\epsilon\sqrt{d_0},\qquad
 \mathcal J_Q(a)\preceq_{\delta\sqrt{d_0}} y
\]
throughout the large-side range, with $\epsilon\le1$. Suppose
$y$ has a rational approximation of error $o\le T^{-1/2}$,
height $D_y\le(H'T)^2$ and radius $\le\Theta$.
This height bound holds in Section~\ref{sec:shorten} since
$X_1\ll E_1+n^2$, and both the number of retained entries
after repetition and $n e_{\rm side}$ are bounded by fixed
powers of $x$ before choosing the exponent in $T$.

Apply the construction of Section~\ref{sec:shorten} to obtain
$u$ on side $b$. We claim that for any prescribed $A_0$,
\begin{align}
 d(u,\xi_b(B))&\le\epsilon\sqrt d+\lambda,\qquad
 \mathcal J_Q(B)\preceq_{\delta\sqrt d+\lambda} u,
                    \label{eq:midreturn}\\
 D_u&\le \tfrac{r+1}{2}D_y+O(H'drn),\qquad
 \lambda=C r^2 o+\Theta^{-A_0}.\label{eq:midcost}
\end{align}
In the second comparison $Q_i\ge bT^{10}$ and we shorten
the upper logarithmic limit by $O((r+1)(r+\log T))$.
The distance estimate holds for any admissible family.
By \eqref{eq:cellmoments} and $\epsilon\le1$,
\[
 \|y\|\le\|\xi_q(a)\|+\epsilon\sqrt{d_0}\ll\sqrt{d_0 n},
 \qquad \int_{\operatorname{supp}g}\frac{\dd\mu}{\mu}\le1.
\]

\paragraph{Normalizations and height.}
Let $A$ have independent columns of side $q$, and write
\[
 Y_0(A)=\mathop{\boxplus}_{i=0}^r c_i y(A_i),\qquad
 F_0(A)=\mathop{\boxplus}_{i=0}^r c_i U(A_i).
\]
In fact $rF_0$ is the sum of the $r$ successive full
initial segment observations by independence. Thus the projected
data divided by $r$ are
\[
 h_v(X)=\Pi_X\big(Y_0(A+T_v\widetilde X)\boxplus F_0(A)\big).
\]
They satisfy $\|h_v\|\le\|Y_0\|$ and the distance
inequality of \eqref{eq:foldop} by the same proof.
Use the integral inputs obtained by clipping and rounding
$a_v r\varpi h_v$ and divide the centered evaluation by
$10r\varpi$, with $(a_\infty,a_{-2},a_{-1})=(4,3,3)$.

The coefficients in the two normalizations satisfy
\[
 \sum_v\frac{a_vr\varpi}{10r\varpi}=1,\qquad
 \sum_{i=0}^r c_i=\frac{r+1}{2},\qquad
 \sum_{i=0}^r c_i^2=\frac{(r+1)(2r+1)}{6r}.
\]
For two coupled $X,X'$ with mismatch probability $z\le1/2$,
use $A+T_v\widetilde X$ as the common hidden variable
in \eqref{eq:pushcouple}.
In each of the $r$ initial segments the
old and new indices agree off the mismatch, giving
\begin{equation}\label{eq:midmod}
 d(u(X),u(X'))\le 2\Delta(z,d\log q)+2/\varpi .
\end{equation}
Here we applied the entropy bound before averaging the
initial segments, then contraction for clipping and evaluation.

As in \eqref{eq:foldheight}, use disjoint auxiliary coordinates
for the rational approximations to $y$ on the independent
columns. Their total error is at most
$o(\sum_i c_i^2)^{1/2}$ by \eqref{eq:disjointmetric}.
Round the individual full flags on a mesh of size $T^{-4}$
after Gaussian clipping at $\Theta^2$. Use \eqref{eq:bothproj}
with the same size and tolerance as for \eqref{eq:foldheight},
now with incoming height at most $(r+1)D_y+O(T^{c_*})$.
The resulting approximant $P_v$ satisfies
\[
 d(P_v,h_v)\le\sqrt{r+1}\,o+T^{-2},\qquad R(P_v)\le\Theta^5,
\]
\[
 \operatorname{ht}(P_v)\le D_y\sum_i c_i+O(T^{c_*})
                 =\frac{r+1}{2}D_y+O(T^{c_*}).
\]
All sums before projection have radius $O(d\Theta^2)$
and the number of mesh intervals is polynomial in $T$.
Use an integral clipping radius $\lceil10r\varpi\Theta^6\rceil$
for the input data, increasing the exponent if needed for
the auxiliary projections below.

Rounding the approximations
after multiplication gives normalized error at most
$\sqrt{r+1}\,o+T^{-2}+3/\varpi$ for $u$.
Their squared
norms before division are $\ll r^2\varpi^2 dn$ by
\eqref{eq:foldop}.
Consequently \eqref{eq:Jheight} gives
\[
 D_u\le
 \frac{\sum_v a_v r\varpi}{10r\varpi}\sum_i c_iD_y
 +O\left(r\varpi dn+T^{c_*}+\Theta^6\log(2r\varpi\Theta^6)\right).
\]
Use $\sum_i c_i=(r+1)/2$ and choose the power in $H'$
last. This gives \eqref{eq:midcost} with polynomial
normalized radius.

\paragraph{The large auxiliary evaluation.}
Use the same separated sides of degree $r$ from
Section~\ref{sec:taylorlarge} in every family.
Let $C$ be uniform on this box, $C'=C+\widetilde X$ and
$F=U(C)$. With the Taylor permutations of that section,
reversing the sides at infinity, put
\[
 x_v(C)=\mathop{\boxplus}_{i=0}^r c_i\mathcal J_i(a)(C_{v,i}) .
\]
Here $\mathcal J_i$ sums all the families in column $i$ on
its Taylor output side.

Write $w(C)$ for their evaluation
with the weights and divisor used for $u$, allowing
the large clipping radius of Section~\ref{sec:foldmask}.
\begin{lemma}[Evaluation with varying depths]
For\label{res:spowVary} the arrays $a,B$ above, allow a different depth function
$g$ in each family. With $X$ uniform on side $b$ independently
of $C$, the evaluation $w$ satisfies
\begin{align}
 d(w(C),\mathcal J_C(B)(C))&\le\Theta^{-A_0-3},
                    \label{eq:midlarge}\\
 [x_v(C'),F],\quad [w(C'),F]&\le T^{-6} .\label{eq:midpair}
\end{align}
\end{lemma}
\begin{proof}
The reduction argument of Section~\ref{sec:taylorlarge}
uses only the scalar bounds for each entry and the probability
of crossing a side under the Taylor change. Both bounds are
uniform in the choice of rectangle for each family.

In the residue output the integral
multipliers give exactly $a_v(r-i)\varpi$ before evaluation.
Separate the families over $\Q$ by \eqref{eq:evindep} before
reducing.
Separate clipping and integral rounding on the families
contribute $O(T^{-12})$ per family after division, by the same bounded
approximants used in \eqref{eq:btaylor}.

Apply
\eqref{eq:varydepth} with exponent $A_0+6$ on each family at
a good prime for that family.
As in \eqref{eq:foldlarge} the
comparison of the two rational approximants there contributes
$O(T^{-10})$.
Write $w_\ell$ for the evaluation on family $\ell$ with
separate clipping and rounding, and $J_\ell$ for the
corresponding summand of $\mathcal J_C(B)(C)$. The clipping
and rounding estimate and \eqref{eq:evindep} give
\[
 d\Big(w(C),\mathop{\boxplus}_\ell w_\ell\Big)
 \ll d_0T^{-12}.
\]
Each $d(w_\ell,J_\ell)$ is a distance over $\Q$.
The prime used to bound it may therefore depend on $\ell$.
By \eqref{eq:disjointmetric},
\[
\begin{aligned}
 d(w(C),\mathcal J_C(B)(C))
 &\le O(d_0T^{-12})+
       \Big(\sum_\ell d(w_\ell,J_\ell)^2\Big)^{1/2}\\
 &\le O(d_0T^{-12})+
       \sqrt{d_0}\big(\Theta^{-A_0-6}+O(T^{-10})\big)
 \le\Theta^{-A_0-3}
\end{aligned}
\]
for $d_0\le\Theta$ and the power of $T$ chosen after $A_0$.

For \eqref{eq:midpair} use
\eqref{eq:maskbound} with the rectangle of depth $n$
on the whole interval $\mathcal J$.
In its proof take
$a_v r\varpi$ copies, in the sense of scalar multiplication,
of that rectangle at each node.

After normalization its
evaluation is one rectangle.
This verifies the required
upper comparison also when the depths vary from family to family.
\end{proof}

\paragraph{Two comparisons with different uniform terms.}
For translation by $X$ we have
\begin{equation}\label{eq:midshift}
 x_v\preceq_{\delta\sqrt d+T^{-3}} h_v.
\end{equation}
Indeed at each column use the assumed lower comparison,
scaled by $c_i$.
The product displacement is at most
$\delta\sqrt{d_0\sum c_i^2}$.
Now apply the two shifts
in the proof of Lemma~\ref{res:powShift}.
The second, by $-\widetilde A$,
uses $c_i U(A_i)$ in column $i$, by multiplying
\eqref{eq:modtransport} by $c_i$.

They combine to give
$F_0(A)$.
The coefficient family sums are at most $(r+1)3^r$,
so the probability of wraps is at most
$d((r+1)3^rb/q+b/\min Q_i)$ and the total term
is at most $T^{-3}$ by \eqref{eq:cellcontinuity}.
Projection over $(C,X)$ gives \eqref{eq:midshift}.

\begin{lemma}[Recovery with a common full partition]
In\label{res:spowCommon} the setting of Lemma~\ref{res:spowVary} use $y=\xi_q(a)$
to define $h_v^0$ in place of $h_v$. With the same $F=U(C)$
at all three nodes we have
\begin{equation}\label{eq:midnode}
 d(x_v(C')\boxplus F,h_v^0(X)\boxplus F)\le T^{-2/5}.
\end{equation}

\end{lemma}
\begin{proof}
Put $z=\Pi_X(x_v(C')\boxplus F)$. Use
\eqref{eq:boxrecovery} with $C_v$ as initial box
and shift $T_v\widetilde X$. As in \eqref{eq:foldnode}
the change to $C'_v$ contributes $\le T^{-10}$.
In \eqref{eq:htransport} use the arrays $c_i a$ and
the full uniform term with coefficient one. This is
legitimate since on the large sides
\[
 d(c_iJ(a),J(c_i a))\le 14e+(1+c_i)e\le16e .
\]
Indeed scaling the centered rational approximant by $c_i\in[0,1]$
preserves its bounds.
Use \eqref{eq:twicereduce} with a
constant index and choose a prime also good for both
instances of \eqref{eq:scalarname}.

On the same full periods
coupling the targets satisfy
$Z_P(c_i a,E)=c_i Z_P(a,E)$ by \eqref{eq:digitpair}.
The same argument applies on the larger comparison side.
These two changes of scale contribute at most $32de$ together.

Including the $32de$ in \eqref{eq:htransport}, the total
is at most $64de\le T^{-10}$ by the size and precision bounds.
Neither the supporting interval
nor its depth has increased.
Therefore \eqref{eq:midpair}
and \eqref{eq:boxrecovery} give
$d(x_v(C')\boxplus F,z\boxplus F)\le T^{-2}$.

In \eqref{eq:midshift} for $h_v^0$ one can take
$\delta=3/T$ by \eqref{eq:cellshift}.
The pairing transfer
\eqref{eq:pairtransport} with both large flags $x_v$ gives
\[
 [h_v^0,z]\ge\|x_v\|^2-T^{-9/10},\qquad
 \|z\|\le\|x_v\|,\qquad
 \|h_v^0\|^2\le\|x_v\|^2+2d/T .
\]
The last bound uses \eqref{eq:cellmoments} with weights $c_i^2$.
Expanding the square gives
$d(h_v^0,z)^2\le2d/T+2T^{-9/10}$.
Since $F$ is independent of $X$, we obtain
\[
 d(x_v(C')\boxplus F,h_v^0(X)\boxplus F)
 \le T^{-2}+\sqrt{2d/T+2T^{-9/10}}\le T^{-2/5}.
\]
\end{proof}

\paragraph{Evaluation and return.}
\begin{proposition}[Return to the prescribed sides]
Let\label{res:spowReturn} $y$ satisfy the distance, translation and approximation
bounds at the start of this subsection. For each fixed $A_0$,
the flag $u$ satisfies \eqref{eq:midreturn} with $\lambda$
as in \eqref{eq:midcost}, uniformly for $Q_i\ge bT^{10}$
in the shortened range.
\end{proposition}
\begin{proof}
For the auxiliary data $h_v^0$ one need not use the small
clipping radius of the actual construction.
Apply
\eqref{eq:cellmoments} and \eqref{eq:bothproj} as for
\eqref{eq:foldnode}, with the large radius, and call the
resulting normalized evaluation $u^0$.

The normalized
initial errors are $\le T^{-3/4}$.
By Lemma~\ref{res:spowCommon}
the distances from $x_v(C')$ to $h_v^0(X)\boxplus F$
are at most $\|F\|+T^{-2/5}$.
Interpolating, with
the common term multiplied at each node by $a_v r\varpi$,
gives
\[
 d(w(C'),u^0(X)\boxplus F)\le\|F\|+2T^{-2/5}.
\]
Here \eqref{eq:evindep} and the simultaneous steps formula
give the common term $F$ after division. Put
$Z=u^0(X)\boxplus F$. Then $[F,Z]=\|F\|^2$ by independence.
As in \eqref{eq:foldrecover}, superadditivity and
\eqref{eq:midpair} imply
\[
\begin{aligned}
 d(w(C')\boxplus F,Z)^2
 &\le d(w(C'),Z)^2-\|F\|^2+2[w(C'),F]\\
 &\le4T^{-2/5}\|F\|+4T^{-4/5}+2T^{-6}\le T^{-1/3}.
\end{aligned}
\]
Use Lemma~\ref{res:spowVary}, then \eqref{eq:cellsmall} on $B$ and
cancel $F$. Finally
\[
d(h_v,h_v^0)\le\epsilon\sqrt{d_0\sum_i c_i^2}
 =\epsilon\sqrt{\frac{d_0(r+1)(2r+1)}{6r}}
 \le\epsilon\sqrt d .
\]
In units of $h_v$ the clipping radius is at least $\Theta^6$,
so clipping fixes $P_v$. If $\bar h_v$ is the rounded input
divided by $a_vr\varpi$, contraction gives
\[
 d(\bar h_v,h_v)
 \le 2d(P_v,h_v)+O(\varpi^{-1})
 \le 2\sqrt{r+1}\,o+2T^{-2}+O(\varpi^{-1}).
\]
Using the unrounded inputs between the two rounded ones
and summing with weights $a_v/10$ yields
\[
 d(u,u^0)\le\epsilon\sqrt d+2\sqrt{r+1}\,o
                +O(T^{-3/4}+\varpi^{-1}).
\]
This proves the distance assertion of \eqref{eq:midreturn}.

For the lower comparison use \eqref{eq:midshift} directly
with the actual input. The two summands before and after
each shear are on independent blocks. Thus
\eqref{eq:evindep}, contraction and the clipping bounds give
\[
 w\preceq_{\delta\sqrt d+C\sqrt{r+1}\,o+T^{-1/4}} u.
\]
Replace $w$ by the large realization in \eqref{eq:midlarge}.
For prescribed sides $Q$ start the separated sides above
$T^{100}\tau^{-2}\max_i Q_i$, as well as above the old
lower bounds.
The ratio construction of
Section~\ref{sec:taylorlarge} uses at most the stated
logarithmic loss.

Start at $C+\widetilde V$ with $V$
uniform on the prescribed sides independently of $(C,X)$,
add $F$ last and descend as in \eqref{eq:foldorder}.
The representative of $V+X$ differs from
$\widetilde V+\widetilde X$ with probability at most
$db/\min Q_i\le dT^{-10}$, within the allowance in
\eqref{eq:cellcontinuity}.

Here \eqref{eq:descenddirect}
applies with $t_i\le b/Q_i$ and side ratios $\le T^{-100}$.
This proves the remaining assertion of \eqref{eq:midreturn}.
\end{proof}

\paragraph{The upper comparison before cutting.}
As in Section~\ref{sec:shorten}, partition the families into
groups of $\kappa=\lceil\epsilon_1^{-2}\rceil$.
Let $P^+$ be the upper function of Section~\ref{sec:initial}
of degree $r$ and parameter $\epsilon_1$.
Here we specialize to $e'=e_{\rm side}-4n$ as in
Section~\ref{sec:shorten}, so that $\log b\asymp n(\log x)^3$.
For a sufficiently large integer $L$ independent of $x$, put
\[
                   W=b2^{-2Ln},\qquad N=b2^{-Ln}.
\]

\begin{lemma}[Upper comparison for the intermediate flag]
Suppose\label{res:powUpper} $u$ is constructed from $y$ as in \eqref{eq:midreturn},
with $\kappa$ families per group and sides $W,N$ as above.
Let $V$ have side $W$ in all $d$ entries. Then
\begin{equation}\label{eq:midupper}
 u\preceq_{\alpha_1\sqrt d}
       \tfrac12\big(U(V)\boxplus\xi_W(P^+,V)\big),\qquad
 \alpha_1\ll r^3\sqrt{\epsilon_1}+r^2o+\Theta^{-A_0}.
\end{equation}
The functions $g$ may vary within each group.
\end{lemma}

\begin{proof}
For each group take an independent copy of
$Z=NE+\widetilde D$ from Lemma~\ref{lem:threeflags} in degree
$r$ with side $N$. Here $D$ is the uniform box in that lemma.
Each group has $d'=\kappa(r+1)$ entries.
The required inequalities are
\[
 W\ge (C/\epsilon_1)^r T^c,\quad
 N\ge W C^r(\kappa r)^C T^{3c},\quad
 M=N(1+(d')^2 C^r)\le b T^{-20}.
\]
Indeed
\[
 \log(N/W)=\log(b/N)=Ln\log2,\quad
 \log W\asymp n(\log x)^3,\quad \log(\kappa T)=o(n).
\]
Take $L$ sufficiently large. For the upper comparison
of Section~\ref{sec:flagcompare} choose separated sides
above $M$ as in Section~\ref{sec:taylorlarge}, using
$\log M\le\Theta^2$.

The bound involving
$Y_{\rm sc}^{3n}$ on the right of the size inequalities in
Section~\ref{sec:initial} was for the return to the prescribed
lower comparison sides.
For this $N$ the Gaussian estimates of Section~\ref{sec:polyshift}
still apply since $H(Z)\le\Theta^5$ in each group.

Let $J_{v,i}Z$ denote the first $i+1$ Taylor coefficients
on every family, and write $Y_v(Z)=\boxplus_{i<r}U(J_{v,i}Z)$.
By independence the observations add over the groups.
For the translation $X\mapsto X+Z\bmod b$ we have
\begin{equation}\label{eq:midprefix}
                    r h_v\preceq_{T^{-2}} Y_v .
\end{equation}
Indeed in the unprojected expression replace $A$ by
$A'=A-T_v Z\bmod q$. Then
\[
 rF_0(A)\boxplus Y_v(Z)=rF_0(A')\boxplus Y_v(Z),
\]
since the two pairs $(A_{\le i},J_{v,i}Z)$ and
$(A'_{\le i},J_{v,i}Z)$ generate the same partition.
Sum along the nested sequences, using that $A$ and $A'$
are each independent of $Z$. In the joint sum we may add
$Y_v$ to $rF_0$ first, since $Z$ is independent of both
$(X,A)$ and $(X+Z,A')$.

To account for reduction modulo $b$, set $X'=X+Z\bmod b$ and
\[
 A''=A+T_v(\widetilde X-\widetilde{X'})\bmod q,\qquad
 A''+T_v\widetilde{X'}\equiv A+T_v\widetilde X\pmod q .
\]
Thus the argument of $Y_0$ is unchanged, $(X',A'')$ is
uniform independently of $Z$, and
\[
 \Pr(A''\ne A')\le dM/b,
\]
\[
 d(rF_0(A'),rF_0(A''))\le2r\Delta(dM/b,d\log q)\le T^{-2}.
\]
Project onto $(X,Z)$, equivalently $(X',Z)$, to obtain
\eqref{eq:midprefix}.

Apply \eqref{eq:evindep} to the integral approximations,
using \eqref{eq:midcost} for the initial errors on the first
block and the clipping estimate of Section~\ref{sec:polyshift}
on the second. On the latter block round in each group
before summing. This gives
\[
 u\preceq_{C r^2o+T^{-1/3}}
\frac1{10r}\mathop{\boxplus}_{\rm groups} b_{\rm pol},
\]
where $b_{\rm pol}$ is the centered evaluation before
subtraction, divided by $\varpi$.
Use \eqref{eq:polyrecover}
to replace it by $Y_*\boxplus 5rU(Z)$ in each group.
For translating $D$ by $V$ modulo $N$ with $E$ fixed,
Section~\ref{sec:flagcompare} controls $Y_*$ by
$5r\xi_W(P^+)$ with error $O(r^3\sqrt{\epsilon_1\kappa}+v_7)$
per group.

The joint full flag of $Z,V$ is unchanged.
Add the two comparisons and compose with the preceding one.
The difference in the two integer indices is $\widetilde V$
except for probability $\le dW/N$, covered by
\eqref{eq:midmod}.

Summing the squared errors over $d/d'$ independent groups
bounds the normalized polynomial contribution by a constant times
\[
 \frac{\sqrt{d/d'}}{10r\sqrt d}
 \left(r^3\sqrt{\epsilon_1\kappa}+v_7\right)
 = \frac{r^2\sqrt{\epsilon_1}}{10\sqrt{r+1}}
      +\frac{v_7}{10r\sqrt{\kappa(r+1)}} .
\]
This proves \eqref{eq:midupper}.
\end{proof}

\paragraph{Cutting the intermediate flag.}
Let $b_0=b2^{-n}$, $W_0=W2^{-n}$ and $W_1=W2^{-2n}$.
Use $S_{1/2}$ of \eqref{eq:boxcut} on boxes of sides
$b,b_0$. On the upper side use independent boxes $C,E_1$
of sides $W,W_0$ and put
\[
 z(C)=\tfrac12\big(U(C)\boxplus\xi_W(P^+,C)\big).
\]
\begin{lemma}[Splitting a half sum with the full partition]
For\label{res:spowHalfSum} the independent boxes $C,E_1$ and the upper function
$P^+$ of Lemma~\ref{res:powUpper}, the flag $z$ satisfies
\begin{equation}\label{eq:miduppercut}
 d\left(S_{1/2}z,\tfrac12 U(C)\boxplus
            \tfrac12\xi_{W_0}(P^+,E_1)\right)
 \le \sqrt d\,T^{-1/20}.
\end{equation}
\end{lemma}
\begin{proof}
It suffices to work on one entry. Set $D=C+\widetilde E_1$
modulo $W$, $a_D=\xi_W(P^+,D)$,
$a_E=\xi_{W_0}(P^+,E_1)$. In the midpoint proof of
\eqref{eq:boxcutdist} take
\[
 X=X'=\tfrac12 U(C,E_1),\qquad Y=\tfrac12 a_D,\quad
 Y'=\tfrac12 a_E .
\]
Indeed $M=X\boxplus Y$ by independence of $D,E_1$.
The map $\mathcal L_2$ fixes $2X$, and takes $2Y$
within $2T^{-1/5}$ of $2Y'$ by the second argument of
\eqref{eq:boxcutpair} applied to $P^+$ with the positive
shift.

In that argument increasing the coefficient of the
common $U(C)$ from one to two can only decrease the distance,
by adding $U(C)$ to both sums.
Each addition along the
same ray associates by the two-flag calculation.
Finally
\[
 4[X,Y]=[U(D),a_D],\qquad 4[X',Y']=[U(E_1),a_E].
\]
These differ by $\le2/T$ by \eqref{eq:cellmoments}, as
do the squared norms of $2Y,2Y'$. Thus for $Z=\mathcal L_2(M)$,
\[
 d(Z,X'\boxplus Y')^2
 \le (d(X,Y)+2T^{-1/5})^2-d(X',Y')^2
 \ll T^{-1}+T^{-1/5}T^{1/2000}.
\]
In the last line of \eqref{eq:boxcut}, addition of
$U(C)/2$ is nonexpanding and subtraction removes
$U(C,E_1)/2=X'$. The remaining terms are
$U(C)/2$ and $a_E/2$ on independent variables.
Summing the squared errors over the entries proves
\eqref{eq:miduppercut}.
\end{proof}

Write $v=S_{1/2}u$ and $B^-=\min(B,1/2)$,
$B^+=(B-1/2)_+$. Proposition~\ref{res:spowReturn}
and the contraction in \eqref{eq:boxcutdist} give
\[
 d(v,\xi_b(B^-)\boxplus\xi_{b_0}(B^+))
 \le (\epsilon+T^{-1/20})\sqrt d+\lambda .
\]
As in the proof of \eqref{eq:cutorder}, the comparisons
on the second input alone are
\begin{equation}\label{eq:midsecond}
 \mathcal J_Q(B^+)\preceq_{\alpha_2\sqrt d} v
       \preceq_{\alpha_3\sqrt d}\tfrac12\xi_{W_1}(P^+),
\end{equation}
where $\alpha_2\le 2\delta+O(\lambda+T^{-1/21})$ and
$\alpha_3\le 2\alpha_1+O(T^{-1/21})$.
Indeed use
\eqref{eq:midreturn} on larger paired sides and project
away the first large input as in \eqref{eq:cutorder}.

For the other comparison apply Lemma~\ref{res:powAction}
with Lemma~\ref{res:powUpper}.
Use Lemma~\ref{res:spowHalfSum} to replace $S_{1/2}z$,
then translate $E_1$ alone by
the side $W_1$ retaining the indicated half function,
using the final small-side comparison in
Section~\ref{sec:flagcompare}.

On composing, the shift
of the first input cancels.
All the wrap probabilities
are $O(dT^{-10})$ or smaller, so \eqref{eq:midmod} and
the modulus following \eqref{eq:cutaction} apply.

\paragraph{Deleting the cap and normalizing.}
The height contribution from the decomposition is at most $D_u+H'$ by
the calculation after \eqref{eq:cutorder}.
Its step
approximation error increases by at most $T^{-9/10}$.
Take $N'$ copies and delete the first box by
Section~\ref{sec:savebox}, with $\beta=H'$,
$z=\log b$, $S$ a fixed power of $x$ dominating
$d,z$, the number of mesh cells and the incoming radius,
and $N'=\lceil S^{30}\rceil$.

This choice is possible since
\eqref{eq:midcost} uses the clipping radius
$\lceil10r\varpi\Theta^6\rceil$ before division by $10r\varpi$,
and \eqref{eq:boxcut} then uses only full partitions
of entropy $\le2d\log b$ in its additions.
For each cell write $t=g(k)$. The involution
$(i,j)\mapsto(r-i,t-1-j)$ for $0\le i\le r$, $0\le j<t$
in Section~\ref{sec:shorten} gives
\[
 \mathcal W(B^-)+\mathcal W(B^+)=\mathcal W(B)
   =\tfrac{r+1}{2}\mathcal W(a).
\]
Consequently the leading term from \eqref{eq:midcost} is
\[
 H'\tfrac{r+1}{2}\mathcal W(a)\log q
 = H'(\mathcal W(B^-)+\mathcal W(B^+))\log b+O(H'dn^2),
\]
since $\log(q/b)=4n\log 2$ and $\mathcal W(a)\le2nd_0$.
Apply Lemma~\ref{res:sraydelete} with $N=N'$ and
$m=2N'd$. Indeed $q'_\alpha=2^{6n}$ on the discarded
coordinates gives, for every fixed $c_{\rm side}$,
\[
 \frac{q'_\alpha}{5^n T^{c_{\rm side}}}
   =\frac{(64/5)^n}{T^{c_{\rm side}}}\longrightarrow\infty,
 \qquad
 \frac{q'_\alpha(H'T)^{2c_{\rm side}}}{b}\longrightarrow0 .
\]
Here $n\ge x^\vartheta$, $\log(H'T)=O(\log x)$ and
$\log b\asymp n(\log x)^3$. Since $I(a)=H'W(a)$,
division by $N'$ gives the subtraction
$H'\mathcal W(B^-)\log b$ up to $O(H'd n^2)$, since
\[
 (\epsilon+\lambda+T^{-1/20})n(\log b)^2=O(n^2)
\]
by Section~\ref{sec:shorten}. Moreover $I(a)\le2H'n$ per
entry, so
\[
 H'\mathcal W(B^+)\log(b/b_0)
 \le 2H'dn^2\log 2 .
\]
Thus the remaining principal term is
\[
 H'\mathcal W(B^+)\log b_0+O(H'd n^2).
\]

Denote the remaining flag by $v_0$ and put $D_*=N'd$.
For $m=2D_*$ in \eqref{eq:saveheight} the distance divided
by $\sqrt m$ is bounded by
\[
 \frac{\epsilon+T^{-1/20}+\lambda/\sqrt d}{\sqrt2}
      +2/T ,
\]
including the change to the direct observations. The absolute
distance before this change is at most
$\sqrt{N'}((\epsilon+T^{-1/20})\sqrt d+\lambda)$
by the product metric. The error $T^{-1/4}$ in
Lemma~\ref{res:sraydelete} is in units of $\sqrt{2D_*}$,
whereas the return to the retained observations costs
$2\sqrt{D_*}/T$. Hence
\[
 \frac{d(v_0,\xi_{b_0}(B^+)^{\boxplus N'})}{\sqrt{D_*}}
 \le \epsilon+T^{-1/20}+\lambda/\sqrt d+
       \sqrt2(2/T+T^{-1/4})+2/T .
\]
The superscript denotes addition on independent copies.

The product metric bounds the absolute errors in
\eqref{eq:midsecond} by $\alpha_i\sqrt{D_*}$ for $i=2,3$.
Both translations act only on the retained coordinates,
so the two projections in Section~\ref{sec:savebox} preserve
these bounds.

For the upper comparison
after replication all the copies translate separately.
For a change of arguments of probability $t$, its modulus
is bounded by $N'(22\Delta(t,T^{1/1000})+2/\varpi)$,
by the projection and replication bounds.

Let $X_0$ be the retained input, $D_1$ independent of
side $W_1$ in each of its entries. Take
\begin{equation}\label{eq:midcap}
 w_0=10\Pi_{X_0}\big(v_0(X_0+\widetilde D_1)
                               \boxplus\tfrac1{10}U(D_1)\big).
\end{equation}
Here $10B^+=P$ by \eqref{commonlinear}.
For the ideal
input $\xi_{b_0}(B^+)$ the result is within normalized
distance $O(T^{-1/3})$ of $\xi_{b_0}(P)$ by scaling and
\eqref{eq:keepsmall}.
Thus the normalized distance for
$w_0$ is $\le10(\epsilon+\lambda)+O(T^{-1/21})$.

For the lower comparison put $B=X_0+\widetilde D_1\bmod b_0$.
Then $B,D_1$ are independent. Translate the large argument
first by $\widetilde B$, using \eqref{eq:midsecond}, then
by $-\widetilde D_1$, retaining $U(D_1)/10$ by
\eqref{eq:captranslate} scaled by $1/10$. Since
\[
 \Pr(\widetilde B-\widetilde D_1\ne\widetilde X_0)
 \le D_* W_1/b_0=D_*2^{-(2L+1)n},
\]
we may replace the shift by $\widetilde X_0$ by
\eqref{eq:cellcontinuity}. Project as in \eqref{eq:aftercap}
and multiply by ten. The normalized lower error for
$\mathcal J_Q(P)$ is at most $10\alpha_2+O(T^{-1/3})$.

For the upper comparison apply the second argument of
\eqref{eq:aftercap} to $2v_0$. Its upper function is $P^+$
and the coefficient of the auxiliary full flag is now
$1/5$. More explicitly take a further side $W_1 2^{-n}$
for the variable $R$ there. In \eqref{eq:thinproj} use
\[
       \lambda_{\rm cut}=1/5,\quad
       p=\widehat P/5,\quad g=0,\quad
       g'=\one_{k_-\le k<0}\one_{j<r}.
\]
We have $0\le p\le1/5$ and $p=g'/5$ on negative cells.
Elsewhere $g'=0$, so $p\ge g'/5$ throughout and
$p+4g'/5=P^+$. In particular the projected comparison
has target $p$ on every cell, including the negative ones.

For \eqref{eq:thinproj} choose a prime
$4/\epsilon_1\le p_0\le10/\epsilon_1$.
The endpoint ratio is at most $2e^{2\eta}/\epsilon_1\le3p_0/4$.
For every fixed $c$,
\[
 W_1 2^{-n}=b2^{-(2L+3)n}\ge p_0^r T^c,\qquad
 \log W_1\le T^{1/2000},\qquad 2^{-n}\le T^{-20}
\]
eventually, since $\log b\asymp n(\log x)^3$ and
$\log(p_0T)=O(\log x)$.
For \eqref{eq:aftercap} let $V$ be independent of side $W_1$,
and $R$ independent of side $W_1 2^{-n}$. Put
$A=V-\widetilde R$, $D'=D_1-\widetilde R$ modulo $W_1$.
Then $(B,A)$ is independent of $(D_1,R)$. Except on a set
of probability at most $D_*2^{1-n}$ from the two subtractions,
\[
 B+\widetilde A=X_0+\widetilde V+\widetilde{D'}\pmod{b_0}.
\]
The preceding modulus at this probability is at most $T^{-1/2}$
since $N',d$ are polynomial in $x$ and $\varpi=2H'/5$.

Indeed the change $(D_1,R)\mapsto(D',R)$ preserves the joint
full partition. On the other pair the comparison for $2v_0$
contributes $2\alpha_3\sqrt{D_*}$. After the replacement above,
project onto $(X_0,V)$. Conditionally on $(V,R)$ the map
$(X_0,D_1)\mapsto(X_0+\widetilde V,D')$ is a product of
translations. Thus by \eqref{eq:jointfix} the projected first term is
$w_0/5$ at $X_0$ or at $X_0+\widetilde V$.
The common second term is
\[
 \Pi_V\big(\xi_{W_1}(P^+,A)\boxplus U(R)/5\big),
\]
within $\sqrt{D_*}\,T^{-1/200}$ of $\xi_{W_1}(p,V)$ by
\eqref{eq:thinproj}. The scaling estimate after \eqref{eq:smalladd}
gives
\[
 d\big(\xi_{W_1}(p,V),\tfrac15\xi_{W_1}(\widehat P,V)\big)
 \le\sqrt{D_*}\,T^{-2/5}.
\]
Replacing the projected term on both sides
and multiplying by five gives upper function $\widehat P$
with normalized error at most
\[
 10\alpha_3+10(T^{-1/200}+T^{-2/5})+5T^{-1/2}/\sqrt{D_*}
 \le10\alpha_3+O(T^{-1/201}).
\]
This is
where the coefficient on the negative cells is reduced
from five to one.

The mesh addition and projection bounds give height
$\le10(D_{v_0}+H')$ for \eqref{eq:midcap} with polynomial
radius.
The leading weight is multiplied by ten, exactly
as for its function.
Take $N''$ copies as in the replication
calculation of Section~\ref{sec:initial}, with $N''$ a
fixed power of $x$ larger than the squared radius.

The normalized errors are unchanged.
The norm bound per
square root of the number of entries is $O(\sqrt{r+1})$
by the distance estimate and \eqref{eq:cellmoments}.
For the approximation error start just after the first
increase with $o'\le T^{-7/10}$.

Projection away from index zero,
the $N_0\kappa$ repetitions and the first deletion give
\[
 o\le \sqrt{N_0\kappa}(o'+O(T^{-9/10}))+O(T^{-9/10}).
\]
Use the normalized evaluation bound
$\sqrt{r+1}\,o+T^{-2}+3/\varpi$ above, the split and
deletion bounds, and the factor ten in \eqref{eq:midcap}.
After the last repetition the absolute error satisfies
\[
 o_P\ll
 \sqrt{(r+1)N_0\kappa N'N''}\,(T^{-7/10}+T^{-9/10})
 \le T^{-13/20}.
\]
Here each clipping contributes $T^{-1}\le T^{-9/10}$.
Choose the power of $x$ defining $T$ after bounding the
factors under the radical by fixed powers of $x$. Then
\[
 (r+1)N_0\kappa N'N''\le T^{1/20},\qquad
 T^{1/40}T^{-7/10}=T^{-27/40}=o(T^{-13/20}).
\]

We have obtained the exponents $u_0=\log_2 b_0$,
$u_1=\log_2 W_1$ of Section~\ref{sec:shorten}, with
$e'=e_{\rm side}-4n$.
The total loss in the logarithmic range of translations is
$O(n^2+n\log T)$ and hence at most $U'/2$.

\section{Distances for adjacent exponents}\label{split:adjacent}
We estimate the distance from the output of a single transfer
in Section~\ref{sec:grow} to the flag on the new sides.
The residue comparison gives the main step in the proof of
\eqref{eq:adjdist}, which we use in Section~\ref{sec:adjfinish}.

\subsection{Interpolation for a change of two adjacent exponents}
\label{sec:adjplane}\label{part:160}
One step of Section~\ref{sec:grow} replaces
$(q_-,q_+)$ by $(q_-/2,2q_+)$. We interpolate the shears
at $1,\ldots,k$ and evaluate at $w+1/2$. The distance
estimate \eqref{eq:adjdist} preserves the coefficient one
on the initial error. We use
\[
 T=\mathcal T,\qquad \varpi=\sqrt{10\log V/V},\qquad
 \lambda=kt,\qquad t\le H',\qquad \lambda\ge16H'.
\]

Let $a$ denote the family of initial arrays of amplitude $A$. On each
changed digit the new array $a'$ has entries
$(\phi_j,A-\phi_j)$ in lower and upper order.
Use subscripts $-,+$ for these coordinates and write $S_v$
for the shear in Section~\ref{sec:grow}.
For an independent uniform tuple
$D$ on the original sides put
\[
 d_v(D)=\left(\left\lfloor
 \frac{\widetilde D_++v\widetilde D_-}{q_+}
                    \right\rfloor\right)_{\rm pairs},\qquad
 y_v(D)=y(S_vD)\boxplus U(d_v(D)).
\]
For a new input $X$ write $D=D(X)$ for the bijection
there and put
\[
 d_*(X)=\left(\left\lfloor
 \frac{2\widetilde D_++(2w+1)\widetilde D_-}{2q_+}
                    \right\rfloor\right)_{\rm pairs}.
\]
Write $X_-$ for all lower coordinates in the pairs,
$X_*$ for all remaining coordinates. For a flag $z$
over the new box define
\[
 \mathcal L(z)=
 [((z\boxplus U(X_*))\boxplus U(X_-))-1].
\]
The subtraction uses $U(X)$.

To form $J_s^t$, multiply the data by $t$, clip at a common
integral radius and round down. Evaluate at $s$, center the
result and divide by $\lambda$. The new flag is
\begin{equation}\label{eq:adjoutput}
 y'(X)=\mathcal L\big(J_{w+1/2}^t((y_v(D(X)))_v)
                              \boxplus U(d_*(X))\big).
\end{equation}

In particular $\mathcal L$ fixes sums on the two separate
blocks by \eqref{eq:cutsplit}. We keep $0\le w\le k$
integral. All estimates except the height selection hold
for every such $w$.

\begin{lemma}[Evaluation on one residue pair]
Let\label{res:powResidue} $a,a'$ be the neighboring arrays above, with
$\lambda=kt$ and $0\le w\le k$ integral.
For a uniform pair $(E_+,E_-)$ modulo $p^n$ use the
following bases, with the upper coordinate first,
\[
 (b_s(E_++sE_-),E_-),\qquad
 b_s=\begin{cases}
  1 & s\in\{1,\ldots,k,k+1\},\\
  2 & s=w+1/2 .
 \end{cases}
\]
For $p>4k+5$ either output $s=k+1,w+1/2$ is distinct
modulo $p$ from the mutually distinct nodes $1,\ldots,k$.
Write $Z_s$ for the observation in this basis and
$\mathcal I$ for the residue evaluation. Then
\begin{equation}\label{eq:adjres}
 \lambda^{-1}\mathcal I((t Z_v(a))_v;s)
     =Z_s(a^{\rm ex}),\qquad
 d(Z_s(a^{\rm ex}),Z_s(a'))\le 4\eta .
\end{equation}
The exact array uses $\mu/\lambda$ in place of the upper
cell endpoint divided by $\lambda$.
\end{lemma}

\begin{proof}
Apply Section~\ref{sec:unequaljet} in degree one.
In upper and lower order the dilated digit weights are
$(tA,tA)$ or $(0,0)$ except possibly at the unique digit
where the depths differ, with weights $(tA,0)$.
The bounds of Section~\ref{sec:grow} give
\[
 tA\le H'\le\mu,\qquad
 2\mu\le3.6H'<8H'\le\lambda A .
\]

On the unequal digit put $\omega=tA/\mu$. Then
$0<\omega\le1$, $k\omega>2$ and $k\ge3$.
For $q=p^r$ let $B_q=2\lfloor q\omega/2\rfloor\le q$.
As $(X-v)^q=X^q-v$ for every node, the score of $X^q$
divided by $q$ is
\[
 kB_q/q-2\longrightarrow k\omega-2>0 .
\]
By the positive case in the proof of Lemma~\ref{res:kermany}
this map maximizes the score for all large $r$. Thus in
Proposition~\ref{res:skerplane} the direction is $s$ and the gap
is $k\omega-2$. Multiplication by $\mu$ gives the two weights
$\mu(k\omega-1),\mu$. Equal digits contribute a common
translation at every node. Consequently
\[
 (tA,0)\longmapsto(\lambda A-\mu,\mu),\qquad
 (tB,tB)\longmapsto(\lambda B,\lambda B)\quad(B=0,A).
\]

Let $W$ denote the unnormalized evaluation, $c=\lambda a^{\rm ex}$.
Apply Lemma~\ref{res:intdigits} to the upper and lower arrays
multiplied by $t$ at the $k$ nodes. On the unequal digit the
integrand in \eqref{eq:gradednorm}, including the factor $1/2$, is
\[
 \tfrac12\big((\lambda A)^2+(\lambda A-2\mu)^2\big)
 =(\lambda A-\mu)^2+\mu^2 .
\]
On an equal digit it is $2(\lambda B)^2$ since the gap at zero
vanishes. Summation and integration give $\|W\|^2\le(c,c)$.

Conversely the two depths differ by at most one.
At fixed $\mu$ the successive columns of $c$ in digit order
are copies of $(\lambda A,\lambda A)$, at most one column
$(\lambda A-\mu,\mu)$, and zero columns.
As $\lambda A\ge2\mu$ on the support of the unequal column,
each column decreases from top to bottom and its bottom
entry dominates the top entry of the next column.
Thus $c$ satisfies \eqref{eq:diagonalstep}, and
$t(a_{0j}-a_{1j})\le tA\le\mu$ on its support.
In \eqref{eq:arrayjet} take $a^v=ta$, $b^v=0$.
Then
\[
 (\lambda a-H+H^\vee,c)=(c,c).
\]
Indeed $H-H^\vee=(\mu,-\mu)$ on each digit. This gives
$c$ on the unequal digit after subtraction, and pairs to zero
with $c$ on every equal digit. Therefore
\[
 d(W,Z_s(c))^2
 =\|W\|^2+(c,c)-2[W,Z_s(c)]\le0 .
\]
Multiplication of the first coordinate by two preserves every
initial segment partition, since it permutes the residues
modulo $p^j$ for every $j$.

On each occupied cell the mean value theorem bounds the error
on each of the two changed entries by $2H'\eta/\lambda$.
The index of the unequal digit may vary with the cell, but
at each $\mu$ there is at most one such digit. Since the
logarithmic support has length $<1$,
\[
 d(Z_s(a^{\rm ex}),Z_s(a'))^2\le2(2H'\eta/\lambda)^2\le16\eta^2 .
\]
On an unpaired coordinate all nodes are identical and
give the original flag after normalization.
\end{proof}

\paragraph{Evaluation on an auxiliary box.}
Let $C$ be uniform on a box of direct sides $Q$ satisfying
\[
 2\mid Q_-,\qquad Q_+\ge kT^{40}Q_-,\qquad
 \max_i\log Q_i\le T^{1/1000}.
\]
Require the lower bounds for direct realizations also
after halving $Q_-$. Put
\[
 j_v(C)=\mathcal J_Q(a)(S_v C),\qquad
 w_s(C)=J_s^t((j_v(C))_v).
\]
Take $(b,s)=(2,w+1/2)$ or $(1,k+1)$ and put $d_s=bs$.
Introduce the independent uniform coordinates
\[
 V_+=bC_++d_s C_-\pmod {bQ_+},\qquad
 V_-=\lfloor\widetilde C_-/b\rfloor .
\]
Use representatives whenever the modulus changes.
For each pair the change is a bijection. Indeed
$d_s\equiv1\bmod b$ and
\[
 \widetilde C_-=b\widetilde V_-+(\widetilde V_+\bmod b),
 \qquad
 C_+\equiv(\widetilde V_+-d_s\widetilde C_-)/b\pmod{Q_+}.
\]
The first formula recovers an integer in $[0,Q_-)$ and
the numerator in the second is divisible by $b$.
Thus the transformed tuple is uniform on the product
of sides $bQ_+,Q_-/b$ and the unchanged sides.

Denote by $j_s^*$ the sum over pairs of
\[
 \mathcal J_{bQ_+}(a'_+)(V_+)\boxplus
                   \mathcal J_{Q_-}(a'_-)(C_-)
\]
and over the unchanged entries of their direct realizations.
The two indices within a pair need not be independent.
\begin{lemma}[Evaluation on separated sides]
For\label{res:powLarge} the direct sides and output coordinates above, take
$J,k,n,\log T\le T^{1/10000}$, $t\ge T^{30}$ and
$\Lambda\ge G^{20000}$, with $G$ dominating $H'T^{100}$
and the individual bounds in Section~\ref{sec:taylorlarge}.
With clipping radius $\lceil tG^5\rceil+2$ we have
\begin{equation}\label{eq:adjlarge}
              d(w_s,j_s^*)\le(4\eta+T^{-1/3})\sqrt J .
\end{equation}
\end{lemma}

\begin{proof}
Use approximating flags of radius
$\le G$ on individual coordinates and round after scaling,
as in \eqref{eq:btaylor}.
Before reduction the initial errors
in units of $t$ are $O(J(e+1/t))$, where $e\le T^{-100}$.

Approximate a sum by adding all the rounded inputs on disjoint
coordinates, using the exact product of steps on separate
blocks.
The sum of their radii is $<tG^5$, so comparison
with the clipped sum contributes at most one more unit, apart
from the approximation errors.

Its height is $\le G^{10}$
by the mesh estimate.
To compare the reduction of this sum
with the sum of the reduced entries, use the unit mesh in
\eqref{eq:retainres} on successive partial sums.
Here the
radii are $\le G^7$, the heights $\le G^{10}$.

Thus the
squared distance at each addition has weighted average
$\ll G^{20}/\Lambda$ by the calculation after that formula.
An unscaled error of one per addition suffices.
For the
evaluation use \eqref{eq:evdefect}--\eqref{eq:evweighted}.

Indeed, put $R=\lceil tG^5\rceil+2$ and $n_0=kR$.
Since $t\le H'$ and $G\ge H'T^{100}$, we have $2n_0\le G^7$.
Require $p>4k+5$ as in Lemma~\ref{res:powResidue}. At $(d_s,b)$
the numbers $b$ and $d_s-bv$ for $1\le v\le k$ are units.
Thus the off-node kernel formula applies over both fields.
Reduction takes an admissible polynomial to an admissible
polynomial, but the reduced kernel may acquire extra dimensions.
For this discrepancy use \eqref{eq:evweighted} with the
variable node bound $H_*=2k+2$. For the combined data, or
for a single block, we get
\[
 \sum_p(\log p)\Delta_p
 \ll n_0\big(kG^{10}+n_0^2\log(2n_0H_*)\big)\le G^{40}.
\]
By \eqref{eq:evdefect} the excluded weight at distance $T^{-10}$
is at most $4n_0 T^{20}G^{40}/\Lambda\ll G^{60}/\Lambda$.
The height of the evaluation for this comparison alone
is bounded by $G^{40}$ by projecting each $V_e$ at
$(bs,b)$, using entries of logarithmic size
$O(n_0\log(2k))$ and the jet kernel bound, then summing
over the $O(n_0)$ steps.
This rough bound suffices for
the reduction of distances.

At a common good prime fix one independent residue tuple
$(E_+,E_-)$ on the original full periods of each pair.
At every node $v$ use $E_++vE_-$, and at the evaluation
use $bE_++d_sE_-$. These have the required uniform laws
since $b$ is a unit. To compare with a full-period coupling
on each transformed side it suffices that both couplings
agree with the corresponding integer residue outside their
incomplete periods and the wrap event.

For each upper entry,
\[
 \Pr(\text{incomplete period})\le2Y_{\rm sc}^n/\min_i Q_i,
 \qquad
 \Pr(\text{wrap}\mid C_-)\le(2k+2)Q_-/Q_+ .
\]
Indeed for $V_+$ the number of possible $C_+$ causing a wrap
is at most $\lceil d_s\widetilde C_-/b\rceil\le(k+1)Q_-$,
and the same bound holds at every node. The side hypotheses
make the wrap probability $O(T^{-40})$. Each of the two
original couplings and the coupling on the transformed side
has failure probability $\le\tau/10$. Thus the disagreement
probability is $O(T^{-40}+\tau)$ and \eqref{eq:cellcontinuity},
in its residue form in Section~\ref{sec:layers}, gives an
error $O(T^{-10})$ per entry.

We detail the comparison for
the entire list, since for $b=2$ the integer representatives
of $V_+$ and $C_-$ have the same parity.

Index pairs and unpaired entries by $a$.
Let $L_a$ be
the centered evaluation, divided by $\lambda$, of the
rounded rational node data of block $a$.
Use disjoint
auxiliary coordinates in the approximations to distinct blocks,
by moving them off the other blocks while fixing their
own input.

Thus \eqref{eq:evindep} applies before
normalization and $\boxplus_a L_a$ differs from $w_s$
by $O(J(e+1/t))$.
Write $R_a^{\rm ex},R_a'$ for the
residue flags with the exact and rounded functions in
\eqref{eq:adjres}, on the linear forms of the original
independent residues.

On an unpaired entry take the two
flags equal.
The preceding evaluation estimate on each
block and Lemma~\ref{res:powResidue} give
\[
 d(\bar L_{a,p},R_a^{\rm ex})\ll T^{-9}.
\]
Here we have used the same couplings on the original
coordinates for all the nodes. For the flags of $j_s^*$
use the individual rational approximants on the output
indices. Their reductions are within $O(T^{-9})$ of
the respective entries of $R_a'$ by the wrap estimate.

For each of the two lists form a rational approximation
to its sum with the specified parentheses, applying the
two-summand estimate after \eqref{eq:retainres} at each
addition with size $G^{100}$ and tolerance $T^{-12}$.

In Lemma~\ref{res:sitsum} take $H=G^{100}$, $h=T^{-12}$
and the fixed field constant for the height estimate.
Then $h\ge H^{-1}$ and $H^{10}\le\Lambda$. Starting with
radii and heights $\le G^{40}$, after at most $J$ additions
the radius is $\le2JG^{40}$ and the height is
$O_M(J^2G^{40}\log G)<G^{100}$.
Contraction at each addition and the union bound give at most
$2JT^{-12}$ in distance and excluded weight per list.

Compare the
two rational sums by the distance part of the same
estimate.
Its mass condition $G^{1000}\le\Lambda$ holds,
and the union of all the exclusions still has weight
less than one.
Consequently at a common good prime
\[
 d(w_s,j_s^*)\le
 d\left(\mathop{\boxplus}_a R_a^{\rm ex},
         \mathop{\boxplus}_a R_a'\right)+O(JT^{-9}).
\]
On each pair the residue map is
\[
 (E_+,E_-)\longmapsto (bE_++d_sE_-,E_-),
 \qquad \det\begin{pmatrix}b&d_s\\0&1\end{pmatrix}=b .
\]
It preserves the product law since $p\nmid b$.
Independence across pairs is preserved as well. Thus
\eqref{eq:digitpair} and \eqref{eq:adjres} give
\[
 d\left(\mathop{\boxplus}_a R_a^{\rm ex},
         \mathop{\boxplus}_a R_a'\right)^2
 =\sum_a d(R_a^{\rm ex},R_a')^2\le16J\eta^2 .
\]
This proves \eqref{eq:adjlarge}.
\end{proof}

\begin{proposition}[Lower comparison after an adjacent transfer]
Take\label{res:powLower} $b=2$ and the scales of Section~\ref{sec:grow}.
Write $q'$ for the new sides and $\operatorname{clip}_R$
for clipping at the radius in \eqref{eq:adjoutput}. Assume
\[
 \mathcal J_Q(a)\preceq_{\delta_1\sqrt J}y
 \quad\text{throughout the original range},
\]
\[
 \max_{1\le v\le k}t^{-1}d(ty_v,\operatorname{clip}_R(ty_v))
 \le o+T^{-2}.
\]
Then
\begin{equation}\label{eq:adjlower}
 \mathcal J_{Q'}(a')\preceq_{(\delta_1+
      4o+10\eta+T^{-1/50})\sqrt J} y'
\end{equation}
for $Q_i'\ge q_i'T^{10}$, with the lower logarithmic
endpoint unchanged and the upper one decreased by
$\log k+100\log T$.
\end{proposition}

\begin{proof}
Choose $Q_-$ even, above both $Q'_-$ and the original
lower bounds by a factor $T^{16}$, and $Q_+$ above
$Q'_+T^{16}$, its original lower bounds and $kT^{40}Q_-$.
Take the least integers with these properties and use
the analogous single bounds for unchanged entries.

To see that they fit, write $U'=U-\log k-100\log T$
for the new upper endpoint. Since $q_iT^{10}\le 2Q'_i$
and $e^L=Y_{\rm sc}^{3n}\le Q_i'$, we have
\[
 Q_-\le 3T^{16}e^{U'},\qquad
 Q_+\le 4kT^{56}e^{U'}\le e^U .
\]
Unchanged entries satisfy the first upper bound. The lower
bounds also allow the direct realizations on the halved sides.
We start with translation of $C$ by $D$.
The shear of the translated index on the upper side is
\[
 (S_v C)_++(S_v D)_++q_+ d_v(D)
                        \pmod {Q_+}
\]
except when $C_-+D_-$ wraps.
This exception has probability
$\le q_-/Q_-$.
First change the sheared argument by
$S_vD$, retaining $y(S_vD)$, then by the carry term,
retaining $U(d_v)$.
For this second shift use \eqref{eq:wraptransport} with
index $d_v$, multiplier one and shift $q_+d_v$ on the given
pair. The nonuniform version in the proof of \eqref{eq:taylorle}
applies unchanged with the exceptional set of
\eqref{eq:wraptransport}. Indeed $d_v$ is a function of
$D$, $H(D)\le Jz\le T^{1/1000}$ and, conditionally on $D$,
the sheared large coordinates are independent uniforms.
The upper wrap has probability at most $q_+/Q_+\le T^{-10}$.
Thus the carry shifts and the lower wraps together contribute
at most
\[
 2J\mathcal R(T^{-10})\le T^{-3}
\]
by \eqref{eq:cellcontinuity} and the estimate following
\eqref{eq:descenddirect}.

All other entries can
be adjoined by independence as in \eqref{eq:taylorle}.
The unused flag on the retaining side is added with zero
on the translated side in both steps.
We have proved
\[
 j_v\preceq_{\delta_1\sqrt J+2T^{-3}}y_v .
\]
At the two endpoints the large tuples are $C$ and
$C+\widetilde D$, each independent of $D$. For each tuple
the entire list of large flags lies on a block independent
of the list of small flags. Clip and round the two lists
separately, then add their integral data at each node.
The error per endpoint in units of $t$ is at most
\[
 o+T^{-2}+O(J(e+1/t))
\]
by the clipping hypothesis and the bounded approximations in
Lemma~\ref{res:powLarge}. Thus Lemma~\ref{lem:evlip} and
\eqref{eq:evindep}, after centering and division by $kt$,
give comparison error at most
\[
 \delta_1\sqrt J+2T^{-3}+2o+2T^{-2}+O(J(e+1/t)).
\]
Replacing $w_s$ by $j_s^*$ at both endpoints adds at most
$2(4\eta+T^{-1/3})\sqrt J$. Consequently
\[
 j_s^*\preceq_{(\delta_1+3o+8\eta+3T^{-1/3})\sqrt J}
                 J_s^t((y_v)_v).
\]

Use $(V_-,V_+)$ and $(X_-,X_+)$ to express the two
arguments. For the moment replace the pair of large
variables by the indices $(C_-,V_+)$, which are uniform
subject to equality of parity. The translation changes
them to
\[
       C_-+D_-,\qquad V_++X_++2q_+d_*(X)
\]
on their respective sides, except for the wrap of
$C_-+D_-$.
Its effect on the upper coordinate is an
even translation, so the upper marginal is still
uniform with or without the wrap correction.
The
distance term is $\le T^{-3}$ by \eqref{eq:cellcontinuity}.

The shear $(C_-,V_+)\mapsto(C_-,V_+-2q_+d_*)$
respects the parity condition.
With $U(d_*)$ retained
it contributes $\le T^{-3}$ on $j_s^*$.
Put $c=d_*(X)$, so that $H(c)\le H(X)\le Jz$.
Change one pair at a time. Conditionally on $X$, every
partial change is a permutation of the product of the
large pair spaces, since the upper translations are even.
The other pairs are therefore jointly independent of $c$
and of both versions of the pair being changed.

Write $c_i$ for the carry of this pair. At a good odd prime
couple $(C_+,C_-)$ by independent full periods to $(E_+,E_-)$,
independently of $X$. The residues
\[
 R=2E_++(2w+1)E_-,\qquad R'=R-2q_+c_i\pmod {p^n}
\]
are each uniform independently of $(E_-,c)$.
Moreover $E_-$ is independent of $(R,R',c)$.
The shear from the proof of \eqref{eq:modtransport} gives
\[
 Z_p(a'_+,R)\boxplus U_p(c)
   =Z_p(a'_+,R')\boxplus U_p(c).
\]
By the independent addition rule after \eqref{eq:resind},
we may insert $Z_p(a'_-,E_-)$ inside each sum before
adjoining $U_p(c)$.

For \eqref{eq:scalarname} use separate full-period couplings
$\widehat R,\widehat R'$ of the two upper arguments.
The initial reduction modulo $2Q_+$ crosses an endpoint
with probability at most $(k+1)Q_-/Q_+$. The second translation
crosses with probability at most $2q_+/Q_+$ since $c_i\le2$.
Including the incomplete periods gives
\[
 \Pr(\widehat R\ne R)+\Pr(\widehat R'\ne R')
 \ll \tau+kQ_-/Q_++q_+/Q_+\ll T^{-10}.
\]
This bound can exceed $\tau$. Lemma~\ref{res:intcontinuity}
and $n\log p\le T$ give error $O(T^{-15/4})$ for the two
replacements in the residue flags.
Compare the rational sums at precision $T^{-10}$ as in
\eqref{eq:adjlarge}, first forming each pair, then adjoining
the Gaussian approximation to $U(c)$, and finally comparing
the distances. This adds $O(T^{-10})$ per pair.
By the independence above and \eqref{eq:disjointassoc},
the other pairs may be adjoined with $U(c)$ retained.
The total error is $O(JT^{-15/4})\le T^{-3}$.

Compose the two shifts by Lemma~\ref{res:sflrules}.
In the first comparison adjoin $U(d_*)$ with zero on the
large side. In the second adjoin $J_s^t((y_v)_v)$ with zero
on the large side. At the common endpoint the large tuple
is uniform independently of $X$, so the same two comparisons
apply successively with the same retaining flag.
The upper coordinate changes by $X_+$. Thus $V_*$,
consisting of the upper and unchanged coordinates, is translated
by $X_*$. Add $U(V_*)$ on the left and $U(X_*)$ on the right.
The left flag is then within $T^{-3}$ of
\begin{equation}\label{eq:adjparity}
 \mathcal J_{Q_-/2}(a'_-)(V_-)\boxplus
             \big(\mathcal J_*(a'_*)(V_*)\boxplus U(V_*)\big).
\end{equation}
Here each expression denotes the sum on the indicated block.

Since $\widetilde C_-=2\widetilde V_-+(\widetilde V_+\bmod2)$,
couple $V_-$ by full periods independently of $V_+$.
On $V_+$ use the Chinese remainder isomorphism for odd $p$,
\[
 \Z/(2p^n)\Z\simeq\Z/p^n\Z\times\Z/2\Z .
\]
On complete periods parity and residue are independent.
Extend the coupling on the incomplete period by redrawing the
entire product of residue, parity and quotient uniformly.

Couple $V_+$ to the product on the complete periods, retaining
the complete portion. With $h=\lfloor2Q_+/(2p^n)\rfloor$
quotient values,
\[
 \Pr(\text{failure})\le\frac{2Q_+-2p^nh}{2Q_+}\le\frac{p^n}{Q_+}.
\]
If $r=p^n/Q_+$, recording the failure and the missing symbol
bounds each conditional entropy by
$e_{\rm bin}(r)+r\log(2Q_+)$. By \eqref{eq:obsdist} the
full partition of $V_+$ is within
\[
 2\sqrt{e_{\rm bin}(r)+r\log(2Q_+)}=O(T^{-10})
\]
of the sum of the three independent full partitions.
Here $r\le Y_{\rm sc}^{-2n}$ and $\log(2Q_+)\le T^{1/1000}$.
Write $E_-,E_+$ for the two uniform residues,
$\pi$ for the parity and $H$ for the quotient in the product
coupling.
These four variables are independent.
In particular
\[
 \Pr\big(\widetilde C_-\not\equiv2E_-+\pi\bmod p^n\big)
 \le 2p^n/Q_-+p^n/Q_+\le\tau/4 .
\]
At a good prime abbreviate
\[
 L(e)=Z_p(a'_-,e),\qquad Y=Z_p(a'_+,E_+),\qquad
 F_0=U_p(\pi),\qquad F_1=U_p(E_+,H).
\]
For $e=2E_-+\pi$ and for $e=E_-$, the pair $(e,\pi)$ is
uniform, independently of $(E_+,H)$. Hence
\begin{align*}
 (L(e)\boxplus Y)\boxplus(F_0\boxplus F_1)
 &=(L(e)\boxplus F_0)\boxplus(Y\boxplus F_1),\\
 L(2E_-+\pi)\boxplus F_0&=L(E_-)\boxplus F_0 .
\end{align*}
The first equality uses the rectangle identity following
\eqref{eq:resind}.
On the first block the cone of sums
of nonnegative multiples of $L(e),F_0$ has zero invariant
projection by independence.
The second equality is the
residue shear in \eqref{eq:modtransport} with multiplier
two and index $\pi$, since $p$ is odd.

For $e=E_-$ we
can finally separate $L(E_-)$ from the whole upper block.
Thus the equality at the prime has exactly the parentheses
in \eqref{eq:adjparity}.

Use the two-summand comparison of \eqref{eq:adjlarge}
at precision $T^{-10}$ for both additions on each side,
including the full partition by Gaussian rounding.
The identified residue indices have error probability
$\le\tau/4$ on each side.

Together with the error from replacing the full partition this gives $O(T^{-9})$
in distance per pair.
The pairs are independent and the
unpaired entries are unchanged.
Summing over at most
$J$ pairs proves \eqref{eq:adjparity}.

There is still one carry. In the lower coordinate the
translation on $V_-$ now reads
\[
 V_-\longmapsto V_-+X_-+
 \left\lfloor\frac{(\widetilde V_+\bmod2)+
                        (\widetilde X_+\bmod2)}{2}\right\rfloor .
\]
Write $B_*=V_*+X_*$ on the large nonlower sides and
$B_-=V_-+X_-$ on the large lower sides.
Since the upper moduli are even, the binary carry in each
pair is
\[
 \chi=\one_{\widetilde B_+\bmod2=0}\,
       \one_{\widetilde X_+\bmod2=1}.
\]
The vector of carries is determined by $(B_*,X_*)$.
Conditional on $X$, the map $(V_-,V_*)\mapsto(B_-,B_*)$
is a translation.

Thus $B_-$
and $B_-+\chi$ are each uniform and independent of $(B_*,X)$.
Put $F=U(B_*)\boxplus U(X_*)=U(B_*,X_*)$ and denote the
lower sum in \eqref{eq:adjparity} by $L$.
Entry by entry,
\eqref{eq:modtransport} with index $(B_*,X_*)$ gives
\[
 d(L(B_-+\chi)\boxplus F,L(B_-)\boxplus F)
       \le 16Je\le T^{-3}.
\]
Here each wrap has probability at most $2/Q_-\le\tau/4$,
and at each replacement the unchanged lower entries are
independent of the changed entry and the index together.

For clarity let $A$ be the large nonlower sum on $B_*$ and
$Z=J_s^t((y_v)_v)\boxplus U(d_*)$ on $X$. For either lower
argument $B$ the required parentheses follow from
\eqref{eq:disjointassoc},
\[
 \begin{aligned}
 &\big(L(B)\boxplus(A\boxplus U(B_*))\big)
          \boxplus\big(Z\boxplus U(X_*)\big)\\
 &\hspace{12mm}=(L(B)\boxplus F)\boxplus(A\boxplus Z).
 \end{aligned}
\]
Indeed on the independent blocks $B_*,X$ one has
\[
 (A\boxplus U(B_*))\boxplus(Z\boxplus U(X_*))
 =(A\boxplus Z)\boxplus F .
\]
Separating the independent block $B$ in both expressions
now gives the displayed identity. Thus the comparison for
$L(B)\boxplus F$ removes the binary carries by contraction.
This leaves ordinary coordinate
translation on all entries.
For the remaining translation
$U(V_-)\boxplus U(X_-)=U(B_-)\boxplus U(X_-)$.
Add these full partitions and subtract one by
Lemma~\ref{res:sflrules}.

By \eqref{eq:cutsplit} the large
flag is the desired product on the adjusted sides, and
the small flag is precisely \eqref{eq:adjoutput}.
Descend to $Q'$ by the independent variable argument of
\eqref{eq:foldorder}.

For the auxiliary sides $\widehat Q_i$ after adjustment,
\[
 q_i'/Q_i'\le T^{-10},\qquad Q_i'/\widehat Q_i\le2T^{-16}.
\]
The first ratio bounds the mismatch probability per entry.
With $t_i\le T^{-10}$, \eqref{eq:descenddirect} contributes
$O(J(T^{-15/4}+T^{-6}))\le T^{-2}$.
This proves \eqref{eq:adjlower}.
\end{proof}

\begin{lemma}[Norm after an adjacent transfer]
Assume\label{res:powNorm} the side separation $kVq_-\le q_+$ in every pair
and the size bounds of Section~\ref{sec:grow}.
Let $y^0=\xi_q(a)$ on the old sides and $y^{0\prime}$
be the output of \eqref{eq:adjoutput} for $y^0$, with the
large clipping radius of \eqref{eq:adjlarge}. Set
$G(a)=\sum_i g(a_i)$ with $g$ as in \eqref{eq:cellmoments}.
Then
\begin{equation}\label{eq:adjnorm}
 \|y^{0\prime}\|\le\sqrt{G(a')}+
          O\big((\varpi+\eta+T^{-1/20})\sqrt J\big).
\end{equation}
\end{lemma}

\begin{proof}
We compare with $G(a')$ so that the norm bound remains
sharp when the carries vanish. Condition on the lower
coordinate at each node and on the original lower coordinate
at the output. Counting the upper representatives in the
last interval gives, for each carry $c$,
\[
 \Pr(c\ne0)\le\frac{2kq_-}{q_+}\le\frac2V,\qquad
 H(c)\le\frac{10\log V}{V}=\varpi^2 .
\]
Indeed with $r=\Pr(c\ne0)$ there are at most two nonzero values,
so for $V$ large
\[
 H(c)\le e_{\rm bin}(r)+r\log2
 \le r\log(2\exp(1)/r)
 \le 2(1+\log V)/V.
\]
Subadditivity of entropy gives norm at most $\varpi\sqrt J$
for the joint observation at each node and at the output.
Since $\mathcal L$ fixes zero, it suffices to bound the
norm before adding the last carry.

The norm is independent
of the off-node evaluation point by the kernel computation
preceding Lemma~\ref{lem:evlip}.
We may take $s=k+1$.

Choose the large sides now with logarithms between
$T^{1/2000}$ and $T^{1/1000}/2$, with
$Q_+\ge kT^{100}\tau^{-2}Q_-$, leaving room for the
larger index set of \eqref{eq:htransport}. Let
\[
 C'=C+\widetilde D,\qquad F=U(C),\qquad
 h_v=\Pi_D(j_v(C')\boxplus F).
\]
For $s=k+1$ we have
\begin{equation}\label{eq:adjmask}
 [j_v(C'),F],\quad [w_s(C'),F]\le T^{-6},\qquad
 d(j_v(C')\boxplus F,h_v\boxplus F)\le T^{-2}.
\end{equation}

For the pairings use the proof of Lemma~\ref{res:powPair}
with the common rectangle $\one_{j<m}$ on the occupied
interval.
The shears $S_v$ preserve this rectangle.
Its multiples by $t$ give the same rectangle after
evaluation and division by $\lambda$.

Hence the normalized
residue evaluation is controlled by the rectangle by
translation on the line of its independent copy, as in
\eqref{eq:maskbound}.
For the projection estimate take the centered rational
approximant to the whole evaluation in the proof of
\eqref{eq:adjlarge}, before changing the mesh endpoint.
It has radius and height $\le G^{40}$. In \eqref{eq:bothproj}
use the constant observation with $D=G^{100}$,
$J_{\rm proj}=\lceil G^{90}\rceil$ and $\delta=\sigma=T^{-10}$.
Indeed
\[
 D^{140}\le\Lambda,\qquad
 \frac{2G^{40}}{\sqrt{J_{\rm proj}\sigma}}
 \le 2G^{-5}T^5\le T^{-10}.
\]
The rational invariant projection vanishes by \eqref{eq:invtrace}.
With the reduction error $O(T^{-9})$ above, contraction therefore
bounds the invariant projection of the exact residue evaluation
by $T^{-8}$ at a common good prime.

Write $R$ for the common rectangle. For $z=j_v,w_s$ the
two shears of Lemma~\ref{res:powPair} now give
\[
 [z(C'),F]\le[\mathcal J_Q(R)(C'),F]+O(T^{-7})
 \le JT^{-12}+O(T^{-7})\le T^{-6}.
\]
Here $H(C)\le JT^{1/1000}$ and the last pairing splits into
the individual translations $C_i\mapsto C_i+\widetilde D_i$.
Use \eqref{eq:hidebottom} as in the proof of
Proposition~\ref{res:flcell} with prime $5$, since the
support ratio is at most $1.8$ and the old sides are at
least $5^{m+1}T^c$ for sufficiently large $c$.
For the last assertion of \eqref{eq:adjmask} use
\eqref{eq:boxrecovery} with $S_v C$ as uniform box.
The shift has upper entry $\widetilde D_++v\widetilde D_-$,
and the other entries are unchanged representatives.

Only a wrap of $C_-+\widetilde D_-$ affects the upper entry.
Its probability is at most $q_-/Q_-$, so these replacements
together contribute at most $T^{-10}$ by \eqref{eq:cellcontinuity}.
Use \eqref{eq:htransport} with $M=2\max_i q_i$ and common
side $\lceil\exp(3T^{1/1000}/4)\rceil$. The logarithms of
$M$ and $1/\tau$ are $o(T^{1/2000})$, so both side ratios
required there hold. Thus we may use
\[
 h\le T^{-10}+32Je,\qquad
 2h+2\sqrt{2T^{-6}+2h\sqrt{H(C)}}\le T^{-2}
\]
in \eqref{eq:boxerrors} and \eqref{eq:boxrecovery}.

Put $B=S_vC$, $E=S_vD$. These are independent product
tuples on their respective sides. Outside the lower wraps the
upper argument in a pair is
\[
 B_++\widetilde E_++q_+d_{v,+}(D)\pmod {Q_+},
 \qquad d_{v,+}(D)\in\{0,1\}.
\]
Use this expression on the whole space. The lower wraps contribute
at most the preceding error $T^{-10}$.
Conditionally on $D$, all the translated large coordinates
are independent uniforms. Thus $B_++\widetilde E_+$ modulo
$Q_+$ is independent of $d_v(D)$. In passing to representatives
the last translation by $q_+d_{v,+}(D)$ wraps with probability
at most $q_+/Q_+\le\tau/4$, by the choice of large sides and
$\log(q_+/\tau)=o(T^{1/2000})$.

Apply the nonuniform form of \eqref{eq:modtransport} proved
with \eqref{eq:taylorle}, retaining $U(d_v(D))$ throughout.
Here the underlying index has entropy $H(D)\le Jz$.
The other translated large coordinates are independent of the
changed pair of arguments and the carry tuple, by conditioning
on $D$. Thus they can be adjoined at each step. Adjoin $F$
by contraction after all these changes. Removing the retained
observation at both ends gives total error at most
\[
 T^{-10}+16Je+2\|U(d_v(D))\|
 \le 2\varpi\sqrt J+T^{-5}.
\]
Now the shifts form $S_vD$
in the coordinates of $S_vC$.
As $S_v$ is a bijection, $U(S_vC)=F$ and the entries of
$S_vD$ are independent. Hence \eqref{eq:cellsmall} and
\eqref{eq:disjointmetric} give an error at most $\sqrt J/T$
for the sum. Project onto $D$, using \eqref{eq:jointfix}
and $\Pi_D F=0$. Adding the carry observation on the small
side gives
\[
                   d(h_v,y_v^0)\le(3\varpi+2/T)\sqrt J.
\]

In particular we can compare the integral evaluations
by contraction. To see that clipping does not affect
this comparison, $y_v^0$ has bounded approximants from
\eqref{eq:cellmoments} and the clipped Gaussian law of
the carry. For $h_v$ one may project the sum of the
bounded approximants to $j_v$ with a clipped $F$, by
\eqref{eq:bothproj}. In each case the radius before
multiplication is $<G^5/2$ with error $\le T^{-3/4}$.

Let $h$ be the normalized evaluation of the $h_v$ at $s$.
Round $tF$ separately on the $C$ block at every node.
By \eqref{eq:adjmask} the initial distance from $j_v(C')$
to $h_v\boxplus F$ is at most $\|F\|+T^{-2}$.
Thus \eqref{eq:evindep} and Lemma~\ref{lem:evlip}, including
the clipping and rounding errors, give for $z=h\boxplus F$
\[
 d(w_s(C'),z)\le\|F\|+T^{-1/2}.
\]
Since $[F,z]=\|F\|^2$, the argument of \eqref{eq:foldrecover}
gives
\[
 d(w_s(C')\boxplus F,z)^2
 \le 2T^{-1/2}\|F\|+T^{-1}+2T^{-6}\le T^{-1/3}.
\]
Projecting $z$ and $F$ over $D$ gives $h$ and zero,
respectively. Hence
\[
 \|h\|\le d(z,F)\le T^{-1/6}+d(w_s(C')\boxplus F,F)
 \le T^{-1/6}+\|w_s\|.
\]
For $b=1$ the two final indices are independent. Thus
Lemma~\ref{res:powLarge} and the individual norm estimate
following \eqref{eq:scalarname} give
\[
 \|h\|\le\|w_s\|+T^{-1/6}
 \le\sqrt{G(a')+J/T}+(4\eta+T^{-1/3})\sqrt J+T^{-1/6}.
\]
The bounds for $d(h_v,y_v^0)$, clipping and the last carry
now give \eqref{eq:adjnorm}.
\end{proof}

\subsection{Distance after a change of exponents}
We use Lemma~\ref{res:powNorm} to keep the coefficient of the initial distance equal to one in \eqref{eq:adjdist}.
\begin{proposition}[Distance after a change of exponents]
Assume\label{res:spowDist} the separation and scales of Lemma~\ref{res:powNorm}.
Let $d(y,\xi_q(a))\le\varepsilon\sqrt J$, $t\ge T^{30}$,
$o\le T^{-1/2}$ and impose the clipping bound of
Proposition~\ref{res:powLower} at the radius of
Section~\ref{sec:adjfinish}. For every integer $0\le w\le k$
the output in \eqref{eq:adjoutput} satisfies \eqref{eq:adjdist}.
\end{proposition}
\begin{proof}
For $y^0$ we use the proof of Proposition~\ref{res:powLower}
at one choice of direct sides. Indeed, for prescribed $Q'$
it uses the initial comparison only at the $Q$ chosen at the
start of that proof. Take $\log Q_i'=T^{1/2000}+O(1)$.
The enlargements there give
$\log Q_i=T^{1/2000}+O(\log k+\log T)$, allowing the
parity restriction on $Q_-$.
In applying
\eqref{eq:cellshift} to each old side $Q_i$, we can take
the intermediate side of logarithm near $T^{1/2000}/2$.

Indeed $\log q_i\le(\Theta+2)\log 2$,
$n\log Y_{\rm sc}+\Theta+\log(1/\tau)=o(T^{1/2000})$,
so this side is at least $q_iT^{10}$, satisfies the
direct realization bounds and is at most $\tau Q_i/4$.
Thus the squared initial error is at most
$\sum_{i=1}^J(3/T)^2$ by \eqref{eq:cellshift} and independence.
For the radius $R_+=\lceil tG^5\rceil+2$ of
Lemma~\ref{res:powNorm}, choose the bounded approximants
$b_v$ there. Since $tb_v$ has radius $<R_+$,
\[
 t^{-1}d(ty_v^0,\operatorname{clip}_{R_+}(ty_v^0))
 \le d(y_v^0,b_v)\le T^{-3/4}.
\]
Here the clipped flag minimizes distance among flags
of radius at most $R_+$ by the joint rank law.
In particular the error in \eqref{eq:adjlower} is at most
\[
 \sqrt J\left(3/T+4T^{-3/4}+10\eta+T^{-1/50}\right).
\]

Write $x=\xi_{q'}(a')$, $u=y^{0\prime}$ and
$P=\mathcal J_{Q'}(a')$.
In \eqref{eq:pairtransport} take both large flags equal to
$P$ and the two small flags equal to $u,x$ in that order.
For the translation by the representatives of the new small
coordinates, \eqref{eq:cellsmall} gives $h_0^2\le J/T^2$
by the product metric. Thus by \eqref{eq:adjlower} we can take
\[
 h_0\le\sqrt J/T,\qquad
 \delta\ll(\eta+T^{-1/50})\sqrt J .
\]
The direct norm estimate from \eqref{eq:scalarname} and
the smaller side estimate \eqref{eq:cellmoments} give
$\|P\|^2,\|x\|^2=G(a')+O(J/T)$. Indeed the logarithmic
support has length less than one, there are at most $m$
digits per entry and all weights lie in $[0,1]$. Thus
$G(a')\le Jm$. By Lemma~\ref{res:powNorm},
$\|u\|+\|P\|\ll\sqrt{J(m+1)}$, and
\begin{align*}
 [u,x]&\ge\|P\|^2-\delta\|P\|-h_0(\|P\|+\|u\|)\\
 &\ge G(a')-O\big(J\sqrt{m+1}(\eta+T^{-1/50})\big),\\
 d(u,x)^2&=\|u\|^2+\|x\|^2-2[u,x]\\
 &\ll J\sqrt{m+1}(\varpi+\eta+T^{-1/50}).
\end{align*}

Let $R$ be the actual radius of Section~\ref{sec:adjfinish}.
Recall that $G$ in $R_+$ is the size bound of Lemma~\ref{res:powLarge}.
Since $R/t\ll\sqrt J\Theta^4$ and $G\ge H'T^{100}$,
we have $R\le R_+$.
Write $C_r$ for clipping to $[-r,r]$ followed by rounding
down. For $z_v=ty_v$ and $z_v^0=ty_v^0$ we have
\begin{align*}
 d(C_R z_v,C_{R_+}z_v)&\le t(o+T^{-2})+2,\\
 d(C_{R_+}z_v,C_{R_+}z_v^0)&\le t\varepsilon\sqrt J+2 .
\end{align*}
Indeed the distance between the two clippings is bounded
by the smaller radius tail. At a common radius clipping
contracts by the joint rank law, the shear is a permutation
and the same carry is added to both inputs. Each rounding
contributes at most one. Apply Lemma~\ref{lem:evlip}, center,
and add the same final carry before applying $\mathcal L$.
Thus
\[
 d(y',u)\le\frac1{kt}\sum_{v=1}^k
 d(C_Rz_v,C_{R_+}z_v^0)
 \le\varepsilon\sqrt J+o+T^{-2}+4/t .
\]
Taking square roots in the estimate for $d(u,x)^2$ gives
\[
 \frac{d(y',x)}{\sqrt J}
 \le \varepsilon+\frac{o+T^{-2}+4/t}{\sqrt J}
 +O\big((m+1)^{1/4}(\sqrt\varpi+\sqrt\eta+T^{-1/100})\big).
\]
Using $o\le T^{-1/2}$ and $t\ge T^{30}$ we obtain
\begin{equation}\label{eq:adjdist}
 d(y',\xi_{q'}(a'))\le
 \big(\varepsilon+C(m+1)
       (\sqrt\varpi+\sqrt\eta+T^{-1/100})\big)\sqrt J .
\end{equation}

In particular the coefficient of the incoming error is one.
\end{proof}

\paragraph{Restoring the indicator arrays.}
After \eqref{eq:adjdist} we must restore the indicator arrays.
\begin{lemma}[Subtraction on one coordinate]
On\label{res:spowSubtract} a single coordinate of side $q$ write $a(X)=\xi_q(a,X)$.
Assume that $q$ and $\lfloor q/T^{24}\rfloor$ satisfy the
small-side hypotheses of Section~\ref{sec:smallproj} for
the same support and depth, in particular $\log q\le T^{1/2000}$.
Put
\[
 0\le a\le1,\quad 0<\theta\le1,\quad l=\lfloor q/T^{24}\rfloor,
 \qquad c=a\wedge\theta,\quad f=(a-\theta)_+ .
\]
For a decreasing array $a$ we have
\begin{equation}\label{eq:adjsubtract}
             d([a(X)-\theta],f(X))\le T^{-1/20}.
\end{equation}
The same bound holds for direct sides satisfying the
conditions of Proposition~\ref{res:powSplit}.
\end{lemma}
\begin{proof}
For a fresh input $Y$ of side $l$ let
$X'=X+\widetilde Y\bmod q$, $v(X)=[c(X)-\theta]$.
The pairs $(X,Y)$ and $(X',Y)$ are both independent
uniform pairs and generate the same full partition.
Apply \eqref{eq:keepsmall} with $B=X'$, $D=Y$ to the
function $c/\theta$, then multiply by $\theta$.

Replacing
the two scaled observations by those of $c$ contributes at most
$2T^{-2/5}$ by \eqref{eq:smallgram}.
In the joint variable \eqref{eq:cutsplit} gives
\[
 [ (c(E)\boxplus\theta U(Y))-\theta ]=v(E)
 \qquad(E=X,X'),
\]
since $[\theta U(Y)-\theta]=0$. Hence
$d(v(X),v(X'))\le5/T+2T^{-2/5}\le4T^{-2/5}$.
The positive shift version of \eqref{eq:keeplarge} gives
\[
 d(c(X')\boxplus U(X),c(Y)\boxplus U(X))\le 2T^{-1/5}.
\]
Pair with $v(X)$. Independence gives
$[c(Y)\boxplus U(X),v(X)]=[U(X),v(X)]$, so
\[
 \begin{aligned}
 [c(X'),v(X)]+[U(X),v(X)]
 &\le[c(X')\boxplus U(X),v(X)]\\
 &\le[U(X),v(X)]+2T^{-1/5}\|v\|.
 \end{aligned}
\]
Here $\|v\|=\|v(X)\|=\|v(X')\|$ by equivariance.
In the projection defining $v(X')$, minimize along its
own ray. The pairing formula in the proof of
Lemma~\ref{res:sflcut} gives
\[
 \|v(X')\|^2=[c(X'),v(X')]-\theta[U(X'),v(X')].
\]
The last pairing is nonnegative by the full partition
shear in Section~\ref{sec:ratcut}.

Thus
\[
 \|v\|^2\le[c(X'),v(X')]\le
             2T^{-1/5}\|v\|+4T^{-2/5}\|c(X')\|.
\]
Since $\|c(X')\|\ll\sqrt{m+1}$ by \eqref{eq:cellmoments},
solving this quadratic inequality yields
\[
 \|v\|\le C T^{-1/5}(1+(m+1)^{1/4})\le T^{-1/6}
 \qquad (m\le T^{1/1000})
\]
for large $T$. Now $a-c=f$, so
$d(a(X),c(X))^2=g(f)+O(T^{-9/10})$ by \eqref{eq:smallgram}.
By contraction,
\[
 \|[a(X)-\theta]\|\le d(a(X),c(X))+\|v\|
                  \le\sqrt{g(f)}+2T^{-1/6}.
\]
The projection inequality against $f(X)$ bounds the
pairing from below by that before projection. By
\eqref{eq:smallgram} and \eqref{eq:cellmoments},
\[
 [[a(X)-\theta],f(X)]\ge[a(X),f(X)]-\theta[U(X),f(X)]
                           \ge g(f)-O(T^{-9/10})
\]
since $a=f+\theta$ where $f>0$. Hence
\[
 d([a(X)-\theta],f(X))^2
 \ll T^{-1/6}(1+\sqrt{g(f)})\ll T^{-1/6+1/100},
\]
which proves \eqref{eq:adjsubtract}. On the direct sides use the two
estimates proved after \eqref{eq:boxcutpair} with the same
normalized function $c/\theta$ in the first and $c$ in
the second. The calculation is unchanged.
\end{proof}

Write $z=[y'-\theta]$ and $f=(a'-\theta)_+$.
Lemma~\ref{res:spowSubtract} and \eqref{eq:cutsplit} give
\[
 d(z,\xi_{q'}(f))
 \le d(y',\xi_{q'}(a'))+\sqrt J\,T^{-1/20}.
\]
For the lower comparison use Lemma~\ref{res:sflrules}.
If $\mathcal J_{Q'}(a')\preceq_\alpha y'$, then
\[
 [\mathcal J_{Q'}(a')-\theta]\preceq_\alpha z,\qquad
 \mathcal J_{Q'}(f)\preceq_{\alpha+2\sqrt J\,T^{-1/20}}z .
\]
Indeed the large flag is replaced at both ends of the
comparison, with error at most $\sqrt J\,T^{-1/20}$ each.
Now write $\gamma=A-2\theta$, which
is bounded away from zero, and cap the subtracted flag $z$
by the operation
\[
                z\longmapsto \Pi_X S_\gamma z(X,Y)
\]
using the smaller sides just chosen.

Write $q$ for $q'$ from now on. By contraction,
\eqref{eq:boxcutdist} and \eqref{eq:jointfix},
\[
 \frac{d(\Pi_X S_\gamma z,\xi_q(f\wedge\gamma))}{\sqrt J}
 \le \frac{d(z,\xi_q(f))}{\sqrt J}+T^{-1/20}.
\]
To pass the lower comparison through
it, use \eqref{eq:cutaction} on the two direct sides
$Q,\lfloor Q/T^{22}\rfloor$ and the two small sides
$q,l$, translating the first pair by the second.

By Section~\ref{part:169}, with $U,B_1$ as there,
$Y_{\rm sc}/U^{B_1}\ge T^{100}$ uniformly on the grids
for $T$ large. Both the subtraction and the cap thus admit
the required direct realizations, since for $Q\ge Y_{\rm sc}^{3n}$
and $n\ge1$,
\[
 \left\lfloor Q/T^{22}\right\rfloor
 \ge\left\lfloor Q/T^{24}\right\rfloor
 \ge\frac{Y_{\rm sc}^{3n}}{2T^{24}}
 \ge Y_{\rm sc}^{n}U^{B_1(n+1)} .
\]
For each pair in \eqref{eq:cutaction} we have
\[
 \frac lq+\frac{l}{\lfloor Q/T^{22}\rfloor}
 \le T^{-24}+2T^{-2}\frac qQ
 \le T^{-24}+2T^{-12}.
\]
Hence the total mismatch probability is at most $3JT^{-12}$.
Since $J\le T^{1/1000}$ this is at most $2T^{-10}$.
Equation \eqref{eq:cellcontinuity} on each direct coordinate
and the triangle inequality bound the wrap term by
$O(JT^{-7/2})\le T^{-2}$.

Write the two pairs in \eqref{eq:cutaction} as $(B,D)$
and $(X,Y)$, with $B,X$ the first coordinates. Project
onto $(B,X)$, equivalently $(B+\widetilde X,X)$.
The two pairs remain independent after translation by
bijectivity on the first pair for each value of the second.
Thus \eqref{eq:jointfix} applies at both ends. On the large
side the second summand in \eqref{eq:boxcutdist} projects
to zero by independence and centering. Replacing the projected
split by $\mathcal J_Q(f\wedge\gamma)$ at both ends gives
additional normalized error at most
\[
 T^{-2}/\sqrt J+2T^{-1/20}\le 3T^{-1/20}.
\]

In particular neither operation multiplies an incoming
distance or translation error by a factor greater than one.

For the reset of index zero, project off all its inputs
and extend by ignoring the new zero-function inputs.
One may use the zero flag as their realization.
In a
lower comparison this choice on the large sides contributes
at most $2T^{-1/2}$ in normalized error, by the norm
estimate, and projection preserves the comparison on
all retained inputs.

Finally let $b$ be the amplitude-one array and
$A_*\ge1/2$ as in Lemma~\ref{res:anPasses}. For either
realization $F$ use the comparison following \eqref{eq:smalladd}
on the smaller sides and the common-prime comparison in the
paragraph on restoration of amplitude after Lemma~\ref{res:anPasses} on the direct sides. Thus
\[
 \frac{d(A_*^{-1}F(A_*b),F(b))}{\sqrt J}
 \le A_*^{-1}T^{-2/5}\le 2T^{-2/5}.
\]
The incoming error is multiplied by $A_*^{-1}$.
Even allowing one replacement on the small side and two
on the direct side, the additional normalized error is
at most $6T^{-2/5}$.

\section{Heights for adjacent exponents}\label{split:averageheight}
To complete the comparison of Section~\ref{split:adjacent}, we
average the height over the evaluation points. We estimate the
contribution of the finite places and the loss of jets in the
auxiliary interpolation separately, then combine the bounds
in Section~\ref{sec:adjfinish}.

\subsection{A height inequality averaged over evaluation points}
\label{sec:adjheight}\label{part:161}
For the adjacent transfer of Section~\ref{sec:adjplane}, we
bound the mean of $\operatorname{ht}W(w+1/2)$ over $1\le w\le k$.
The finite-place term in the degree inequality of
Section~\ref{sec:degree} will cancel part of the contribution
from the differences of the nodes.

We work over $\Q$.
Write $\tau(g,S)=\sum_p(\log p)d_p(g,S)$ for the index
term $D(g,S)$ there. Extend it to rational matrices by
\[
 \tau(g,S)=\tau(bg,S)-r(gS)\log b
\]
for a positive common denominator $b$. By
Lemma~\ref{res:smodscalar} replacing $b$ by any positive integral
multiple leaves this expression unchanged. Comparison at a common
multiple proves independence of $b$ and gives
\[
 \tau(cg,S)=\tau(g,S)+r(gS)\log|c|\qquad(c\in\Q^\times).
\]
The sign has no effect on the image lattices.
\begin{lemma}[Composition of rational indices]
Let\label{res:powIndex} $s,t$ be composable rational matrices and $S$ a word
in the domain of $t$. Then
\begin{equation}\label{eq:ratindex}
 \tau(s,tS)+\tau(t,S)=\tau(st,S)+\tau(t,S\cap\ker(st)).
\end{equation}
\end{lemma}

\begin{proof}
Apply \eqref{eq:defcomp} to $as,bt$ integral, multiply by
$\log p$ and sum. The coefficients of $\log a$ on both
sides are $r(stS)$, and those of $\log b$ agree since
\[
 r(tS)=r(stS)+r(tS\cap\ker s),\qquad
 tS\cap\ker s=t(S\cap\ker(st)).
\]
\end{proof}
The last term of \eqref{eq:ratindex} can have either sign.
For a rational matrix $g$ of full column rank and a word $S$
in its domain, apply the degree inequality to the integral
injection $bg$. This gives
\[
 \deg(gS)\ge\deg S+\tau(g,S)-r(S)\log R(g)-L(g),
\]
since $L(bg)=L(g)$, $R(bg)\le bR(g)$ and $r(gS)=r(S)$.
Thus the size term uses the rational entries themselves.

Use integral word flags $z_v$ of common integral radius $R\ge1$
at $v=1,\ldots,k$, with $k\ge2$. Put $h=2R$, $N=kh$, and
\[
 P(X)=\prod_v(X-v),\quad P_v=P/(X-v),\quad
 L_v=\log|P_v(v)|,\quad
 A_v=\bigoplus_{0\le j<h}(z_v)_{R-j},\quad S=\bigoplus_v A_v .
\]

Let $B$ have columns $(X-v)^jP_v(X)^h$ in the monomial basis
of degree $<N$. Write $W$ for the interpolant and $Y$ for
its norm away from the nodes. At $v$ use the saturated
fiber $W(v)$ of \eqref{eq:jetdeficit}. We prove
\begin{align}
 \frac1k\sum_{w=1}^k\operatorname{ht}W(w+1/2)
 &\le\sum_v\operatorname{ht}z_v+(\log2)\mathcal B
     +\tfrac12\sum_v L_v\|z_v+R\|^2-\tau(B,S)\notag\\
 &\qquad +O\big(k h^2\log(2k)+k^2h\log(2kh)\big),
                                      \label{eq:adjmean}\\
 \mathcal B
 &=(1-1/k)\sum_v[z_v,W(v)]
           -(1-1/(2k))Y^2+\tfrac12\sum_v\|z_v\|^2 .\notag
\end{align}
Here $z_v+R$ translates weights by the scalar $R$.

\begin{lemma}[Index of evaluation at a half integer]
Fix\label{res:powHalf} $w\in\{1,\ldots,k\}$ and retain the integral data
and the jet spaces $A_v$ above.
For $1\le e\le N$ use $V_e$ and $\mathfrak b=B[e]$
as in the proof of \eqref{variational}. In this paragraph
$B[e]$ denotes the saturated step generated by $V_e$,
distinct from the matrix $B$. Write $u=r_b$ and
$H_v(e)=r(J_v^h\mathfrak b\cap A_v)$. For the integral
evaluation $\mathcal E_{w,e}$ on forms of degree $e-1$
at $(2w+1,2)$ we have
\begin{equation}\label{eq:adjindex}
 \tau(\mathcal E_{w,e},V_e)
 \ge \sum_v(hu-H_v(e))\log|2(w-v)+1| .
\end{equation}
This accounts for coincident residue classes of different
nodes, so the summation is over all nodes even at one prime.
\end{lemma}

\begin{proof}
For $0\le m_v\le h$ let $F_m(l)$ consist of the sections
in $b_l$ for which multiplication by
$\prod_v(X-v)^{m_v}$ gives a section satisfying the original
jet conditions.
In Taylor coordinates at $v$ the first $h-m_v$ coefficients
of a section in $F_m(l)$ must satisfy
\[
 [T^j]F(v+T)\in(z_v)_{R-j-m_v}\qquad(0\le j<h-m_v).
\]
The remaining coefficients are unrestricted within $b_l$.
Indeed the other factors act by invertible triangular matrices
preserving each condition, since the spaces increase with $j$.
In particular $F_m(l)$ increases with each $m_v$.

We have $F_0(e)=V_e$ and $F_{(h,\ldots,h)}(e)=b_e$.
For $l\ge e$ and an off-node point $s$ with vanishing form
$L_s$, division gives
\[
 \ker(\operatorname{ev}_s|_{F_m(l+1)})=L_s F_m(l),\qquad
 r(F_m(l+1))-r(F_m(l))=u .
\]

Indeed division preserves $b_l$ by saturation and the local
conditions since $L_s$ is a unit at the nodes. For a linear form
$M$ nonvanishing at $s$, one has
\[
 M^{l+1-e}V_e\subset F_m(l+1),\qquad
 \operatorname{ev}_s V_e=\mathfrak b(s)
\]
by Lemma~\ref{res:sitfiber}. Thus the image has rank $u$.
Let $m'$ agree with $m$ away from $v$, with
$m_v=0$ and $m'_v=h$. The increments just proved give
\[
 r(F_{m'}(e))-r(F_m(e))
 =\lim_{l\to\infty}\big(r(F_{m'}(l))-r(F_m(l))\big)
 =hu-H_v(e).
\]
Indeed, let $J_l$ denote the simultaneous jet map on $b_l$
with target $\bigoplus_t J_t^h\mathfrak b$, and let $C_m$
be the direct sum of the allowed jet spaces in this target.
Then $F_m(l)=J_l^{-1}(C_m)$, so
\[
 r(F_m(l))=r(\ker J_l)+r(C_m\cap\operatorname{im}J_l).
\]
By the simultaneous jet calculation in the proof of
\eqref{eq:jetdeficit},
\[
 0\le r(C_m)-r(C_m\cap\operatorname{im}J_l)
 \le khu-r(\operatorname{im}J_l)\longrightarrow0 .
\]
The common kernel of $J_l$ cancels in the difference of
the two ranks. At $v$ the allowed space increases from
$J_v^h\mathfrak b\cap A_v$ to $J_v^h\mathfrak b$ and all
other summands are unchanged.

Increase $m_v$ by one at a time. Write $F\subset F'$
for the two successive spaces at $e$ and $a=2(w-v)+1$.
At $p\mid a$ put $E=\mathcal E_{w,e}$ and $K=F'\cap\ker E$.
We use only local lattices for the intermediate spaces.
The extension of \eqref{eq:purekernel} to the completed lattice
in Section~\ref{part:131} gives the equality in
\[
 K_p=F'_p\cap\ker E\ \subset\ F_p+a F'_p .
\]
Indeed in homogeneous coordinates divide on $\ker E$ by
$L=2X-(2w+1)Y$.
The division map $Q$ has denominators
powers of two, by eliminating the coefficients in descending
powers of $X$, and $p$ is odd.
For $e=1$ the kernel is zero.

Otherwise saturation gives $QK\subset b_{e-1}$.
At every
node $L$ is a unit in the rational Taylor ring, so the quotient
satisfies the relaxed conditions.
Multiplying by $X-vY$
restores the missing order at $v$, while $Y$ preserves the
relaxed conditions.
Hence
\[
 2(X-vY)QK\subset F,\qquad YQK\subset F'.
\]
Both inclusions pass to the integral lattices by clearing
denominators prime to $p$. On $K$ we have
$1=LQ=2(X-vY)Q-aYQ$, proving the inclusion. In particular no
division by a node difference modulo $p$ is involved.

The inverse image of $EF_p$ inside $F'_p$ is $F_p+K_p$.
The relative image formula and purity therefore give
\begin{align*}
 r_p(EF'_p,EF_p)
 &=r_p(F'_p,F_p+K_p)\\
 &\ge r_p(F'_p,F_p+aF'_p)\\
 &=r_p(F'_p,aF'_p)-r_p(F_p,aF_p)
   =\ord_p(a)\big(r(F')-r(F)\big).
\end{align*}
Here $F_p\cap aF'_p=aF_p$, since $F_p$ is pure.
For $p\nmid a$ the same lower bound is zero.
Sum over the successive relaxations. For fixed $p$ all
rational images equal $\mathfrak b(w+1/2)$ since the smallest
already has rank $u$. Hence the relative lengths telescope
inside one saturated image lattice. The initial defect is
the sum of these lengths and the final nonnegative defect.
In particular it is at least
\[
 \sum_v\ord_p(2(w-v)+1)\big(hu-H_v(e)\big).
\]
Multiplying by $\log p$ and summing proves \eqref{eq:adjindex}.
\end{proof}

\paragraph{A matrix of small archimedean size.}
Arrange the points $w=1,\ldots,k$ cyclically starting
at any one of them. Write $w_i$ for the point in
position $i=0,\ldots,N-1$ and $l_i=\lfloor i/k\rfloor$.
For column $(v,j)$ set $d_j=h-j$ and use the matrix
\[
 M_{i,vj}=(-1)^{l_i}\binom{d_j+l_i-1}{l_i}
                (2(w_i-v)+1)^{-d_j-l_i}.
\]
\begin{lemma}[Successive kernels of the cyclic evaluation matrix]
The\label{res:spowMatrix} cyclic matrix $M$ above is invertible with $|M_{i,vj}|\le4^h$.
On $S$ the kernel of the first $i$ forms identifies with
$V_{N-i}$ for $0\le i<N$. In these coordinates the next form
is $\mathcal E_{w_i,N-i}$ multiplied by a scalar of absolute
value \eqref{eq:adjfactor}.
\end{lemma}
\begin{proof}
The denominator has absolute value at least one and
$\binom{d_j+l_i-1}{l_i}\le2^{2h-2}$. For a vector $c$ form
\[
 F(X)=\sum_{v,j}2^{-d_j}c_{vj}(X-v)^jP_v(X)^h .
\]
The linear forms are the successive Taylor coefficients at $T=0$
of $F(w_i+(1+T)/2)/P(w_i+(1+T)/2)^h$, of orders $l_i$.

In the Taylor expansion at $v$ the coefficient of order
$j<h$ is
\[
 2^{-d_j}P_v(v)^h c_{vj}
 +\sum_{a<j}2^{-d_a}c_{va}[T^{j-a}]P_v(v+T)^h .
\]
Since $(z_v)_{R-a}\subseteq(z_v)_{R-j}$ for $a<j$ and
the diagonal scalar is nonzero, successive solution for $c_{vj}$
identifies $S$ with $V_N$. The preceding linear forms vanish
precisely when
\[
F=\prod_{j<i}(2X-2w_j-1)\ G,\qquad G\in V_{N-i}.
\]
Each occurrence of $w$ requires the next order of vanishing at
$w+1/2$, and division by these factors preserves the conditions at
the nodes because the factors are units there. At $X=w_i+(1+T)/2$
the product contributes $T^{l_i}$ times a unit with constant term
$\prod_{j<i,\ w_j\ne w_i}2(w_i-w_j)$.
Reading off the indicated coefficient shows that the
$i$th linear form on this kernel equals $\mathcal E_{w_i,N-i}G$
times a rational scalar of absolute value
\begin{equation}\label{eq:adjfactor}
 2^{2i+1-l_i}
 \prod_{j<i,\ w_j\ne w_i}|w_i-w_j|
 \prod_v|2(w_i-v)+1|^{-h}.
\end{equation}
The other previous points, the reciprocal denominator and
homogenization of $G$ respectively contribute the factors
\[
 2^{i-l_i}\cdot 2^N\cdot 2^{-(N-i-1)}=2^{2i+1-l_i}.
\]

To prove invertibility of $M$ on the entire coefficient space,
suppose all $N$ linear forms vanish. There are $h$ full cycles
and $P(w+1/2)\ne0$, so
\[
 \prod_{w=1}^k(X-w-1/2)^h\mid F,\qquad
 \deg F<kh\quad\Longrightarrow\quad F=0 .
\]
Reducing at $v$ now gives
\[
 0\equiv P_v(X)^h\sum_{j<h}2^{-d_j}c_{vj}(X-v)^j
                           \pmod{(X-v)^h}.
\]
The first factor is a unit in this quotient, so all the
coefficients vanish. This argument imposes no conditions
from the word $S$.
\end{proof}

Write $S_i$ for the kernel of the first $i$ linear forms on $S$,
$\tau_i$ for the index of the next linear form on $S_i$.
The degree inequalities give
\[
 \sum_i\deg(M_i S_i)
 \ge\deg S+\sum_i\tau_i-O(Nh+N\log(2N)).
\]
In detail apply the injection inequality to $M$ after
clearing denominators and project out the linear forms in order,
using a balanced tree. The injection inequality is used
only at the root. At a cut let $g=(g_1,g_2)$ be the
current list of linear forms, $U$ the subspace remaining after
the preceding linear forms have vanished, and $U'=U\cap\ker g_1$.

By Lemma~\ref{res:powIndex},
\[
 \tau(g,U)+\tau(\pi,gU)=\tau(g_1,U)+\tau(g_2,U').
\]
The last index uses the identification $gU'=0\oplus g_2U'$
by an integral inclusion with integral left inverse. Thus
the projection defect added by the degree inequality is
exactly the correction needed to continue with the two groups.
More explicitly, for $m$ linear forms the cut gives
\begin{align*}
 \deg(g_1U)+\deg(g_2U')&-\tau(g_1,U)-\tau(g_2,U')\\
 &\ge\deg(gU)-\tau(g,U)-m\log2 .
\end{align*}
This holds even when the two linear form groups have nontrivial
kernels.
At the leaves the remaining spaces are precisely $S_i$ in
the original order. The groups at each depth use at most $N$
coordinates in total. By Proposition~\ref{degword} and the
rational injection inequality the total loss is at most
\[
 N\lceil\log_2 N\rceil\log 2+r(S)\log R(M)+L(M)
 \le N\big(\lceil\log_2 N\rceil\log2+h\log4+\log(1+N)\big).
\]

For the second calculation let $T_i$ be the rational matrix
sending $c$ to the quotient of $F$ by
$\prod_{j<i}(2X-2w_j-1)$, discarding the remainder. Thus
$T_N=0$ and $T_i:S_i\to V_{N-i}$ is an isomorphism for $i<N$.
The spaces $S_i$ are words by the kernel construction.
Use \eqref{eq:ratindex} with $t=T_i$ and $s$ the scaled
evaluation. On $S_i$ one has $st=M_i$, so the kernel in the
last term is $S_{i+1}$ and $\tau(st,S_i)=\tau_i$. Indeed,
after clearing common denominators the difference vanishes on
the integral lattices by \eqref{eq:purekernel}.

On $S_{i+1}$ we have $T_i=(2X-2w_i-1)T_{i+1}$. Hence
$\tau(T_i,S_{i+1})=\tau(T_{i+1},S_{i+1})$, since
multiplication by each primitive factor $2X-2w_j-1$
has index zero on every subspace. At odd primes recover the
quotient from its highest coefficients downwards, dividing
by $2$. At $2$ recover it from the constant coefficient
upwards, dividing by $-(2w_j+1)$. These integral left
inverses at the respective primes preserve purity of the
image of every saturated lattice.
Hence with
$u_i=r(B[N-i])$ and $\lambda_i$ the value in
\eqref{eq:adjfactor},
\[
 \tau_i=\tau(T_i,S_i)-\tau(T_{i+1},S_{i+1})+
 u_i\log\lambda_i+\tau(\mathcal E_{w_i,N-i},V_{N-i}).
\]
Since $S_N=0$ and $T_0=B\operatorname{diag}(2^{-d_j})$,
summation gives
\begin{align*}
 \sum_i\tau_i={}&\tau(B,S)-(\log2)
          \sum_{v,j}d_j r((z_v)_{R-j})\\
 &+\sum_i\big(u_i\log\lambda_i+
             \tau(\mathcal E_{w_i,N-i},V_{N-i})\big).
\end{align*}
Here the diagonal map preserves $S$ and its index is the sum
of the scalar indices on its summands. Also
$\deg S=\sum_{v,j}\deg (z_v)_{R-j}=-\sum_v\operatorname{ht}z_v$.
For each fixed $i$, as the initial point varies, $w_i$ takes
each value once. By Lemma~\ref{res:sitfiber},
\[
 M_i S_i=B[N-i](w_i+1/2)=W(w_i+1/2)_{i+1-kR}.
\]
Consequently
\[
 -\frac1k\sum_{\text{initial points}}\sum_{i=0}^{N-1}\deg(M_i S_i)
 =-\frac1k\sum_{w=1}^k\sum_{j=1-kR}^{kR}\deg W(w+1/2)_j
 =\frac1k\sum_{w=1}^k\operatorname{ht}W(w+1/2).
\]

\paragraph{Collecting the logarithms.}
\begin{proposition}[Mean height at half integers]
For\label{res:spowMean} the integral flags $z_v$ of radius $R$ at $1,\ldots,k$,
the mean of the heights at $w+1/2$, $1\le w\le k$, satisfies
\eqref{eq:adjmean}, with the saturated values at the nodes
in $\mathcal B$.
\end{proposition}
\begin{proof}
Use the degree inequality for the images of the forms in
Lemma~\ref{res:spowMatrix} and the preceding index identity, averaging over the $k$ cyclic orders.
Put $Z_v=z_v+R$, $W^+=W+kR$, $y=\|W^+\|$ at an
off-node point. An integral weight $a\ge0$ contributes
$\sum_{i<a}(2i+1)=a^2$ to the first sum below and
$\sum_{d=1}^a d=a(a+1)/2$ to the second, since $d_j=h-j$
indexes the positive levels of $Z_v$. Thus
\begin{align*}
 \sum_i(2i+1)u_i&=y^2,\qquad \sum_i u_i\le N,\\
 \sum_j d_j r((z_v)_{R-j})&=
                  \tfrac12\|Z_v\|^2+\tfrac12 m(Z_v),\\
 H_v^*=\sum_i H_v(N-i)&\le [Z_v,W^+(v)]\le\|Z_v\|y .
\end{align*}

For the last line filter the intersection of jets by
successive vanishing of the initial coefficients. Its
$j$th image is contained in $B[N-i](v)\cap(z_v)_{R-j}$
by saturation. In fact a jet vanishing through order $j-1$
can be divided by $(X-v)^j$ in the saturated step, and the
constant coefficient of the quotient is the old coefficient
of order $j$. Thus
\[
 H_v^*\le\sum_{i=0}^{N-1}\sum_{j=0}^{h-1}
 r\big(W(v)_{i+1-kR}\cap(z_v)_{R-j}\big)=[Z_v,W^+(v)]
\]
by counting the positive integral levels of both translated
weights in their joint law. Apply Cauchy--Schwarz.
Put $a_{wv}=2(w-v)+1$ and let $\mathbb E$ denote averaging
over the initial points. At position $i$ every other point
has already occurred at least $l_i$ times. Thus
\[
\begin{aligned}
 &\mathbb E\big[u_i\log\lambda_i+
    \tau(\mathcal E_{w_i,N-i},V_{N-i})\big]\\
 &\quad\ge (2i+1-l_i)u_i\log2
  +\frac{l_i u_i}{k}\sum_w L_w
  -\frac1k\sum_v H_v(N-i)\sum_w\log|a_{wv}|.
\end{aligned}
\]
Here $l_i\ge i/k-1$. Also
\[
 \sum_w\log|2(w-v)+1|\le
       (k-1)\log2+L_v+2\log(ek),
\]
since the summand vanishes at $w=v$ and otherwise
\[
 \log|2(w-v)+1|\le\log2+\log|w-v|+\frac1{2|w-v|}.
\]
The cancellation used above takes place before averaging.
For $w=w_i$, Lemma~\ref{res:powHalf} gives
\[
 \tau(\mathcal E_{w,N-i},V_{N-i})-hu_i\sum_v\log|a_{wv}|
 \ge -\sum_v H_v(N-i)\log|a_{wv}|.
\]

After changing sign the contribution of $L_v$ to the
average is at most
\[
 L_v\left(\frac{H_v^*}k-\frac1k\sum_i(i/k-1)u_i\right)
 \le L_v\left(\frac{\|Z_v\|y}k-\frac{y^2}{2k^2}+2h\right)
 \le L_v\left(\tfrac12\|Z_v\|^2+2h\right).
\]
Here $-\frac1k\sum_i(i/k-1)u_i
=-y^2/(2k^2)+(1/k+1/(2k^2))\sum_i u_i$ and $\sum_i u_i\le kh$.
The harmonic sums contribute at most
$2k^{-1}\log(ek)\sum_v H_v^*\le 2kh^2\log(ek)$.
Since $l_i=\lfloor i/k\rfloor\le (2i+1)/(2k)$,
\[
 \sum_i(2i+1-l_i)u_i\ge (1-1/(2k))y^2 .
\]
Thus the coefficient of $\log2$,
apart from an error $\le N$, is at most
\[
 \tfrac12\sum_v\|Z_v\|^2+
       (1-1/k)\sum_v[Z_v,W^+(v)]-(1-1/(2k))y^2 .
\]
This is $\mathcal B$. Indeed with $m=m(W)=\sum_v m(z_v)$,
the added terms in $R$ sum to
\[
 \big(Rm+\tfrac12 kR^2\big)
 +(1-1/k)(2kRm+k^2R^2)
 -(1-1/(2k))(2kRm+k^2R^2)=0 .
\]
As $\sum_v L_v\le k^2\log k$, this proves \eqref{eq:adjmean}.
\end{proof}

In particular for any $Y_0\le Y$ with $Y_0\ge0$,
\begin{equation}\label{eq:adjlog}
 \mathcal B\le \tfrac12(\sum_v\|z_v\|)^2-\tfrac12Y_0^2+
                                      \tfrac12\sum_v\|z_v\|^2 .
\end{equation}
Indeed $\|W(v)\|=Y$ by saturation and the rank identity
for every step, and $2Y\sum_v\|z_v\|\le Y^2+(\sum_v\|z_v\|)^2$.
The coefficient of the squared output norm left after
this estimate is exactly $-1/2$.

\subsection{Height at one large integer}\label{sec:heightfixed}\label{part:162}
The modulus increase in \eqref{eq:sharpstep} requires a height
bound at a prescribed integer $D\ge1$. We adapt the index
calculation of Section~\ref{sec:adjheight} to this evaluation.

Let $k\ge1$ and let $z_v$ be integral word flags of common
integral radius $R\ge1$ at $v=0,-1,\ldots,1-k$.
Write $W$ for the interpolant, with saturated fibers at the nodes.
For every integer $D\ge1$ we have
\begin{align}
 \operatorname{ht} W(D)
 &\le\sum_v\operatorname{ht}z_v+
 \left(\sum_v[z_v,W(v)]-\|W(D)\|^2\right)\log D\notag\\
 &\qquad +O_M\big(k^3R^2\log(4d k^2R)\big).
 \label{eq:evalsingle}
\end{align}
Put $h=2R$ and $N=kh$. For data over $M$ restrict scalars
and divide ranks, degrees and indices by $d$. Each rational
matrix acts by the same entries on every basis coordinate.
Thus the Taylor conditions, multiplication by forms and
division on the kernel are computed coordinatewise, and the
rank and index comparisons still apply. We give a finite
presentation of the node fibers below.

Use $P_v=\prod_{t\ne v}(X-t)$ and
$S=\bigoplus_v\bigoplus_{0\le j<h}(z_v)_{R-j}$.
The integral coefficient map
\[
 B\colon c\longmapsto F(X)=\sum_{v,j}c_{vj}(X-v)^jP_v(X)^h
\]
identifies $S$ with $V_N$ over $M$. Indeed modulo $(X-v)^h$
only the $v$ summand survives. Multiplication by $P_v^h$
and its inverse preserve the jet conditions, since the allowed
coefficient spaces increase with $j$. The Chinese remainder
theorem gives the assertion in degree $<N$.
In the coordinate $r=1/X$ take the first $N$ Taylor coefficients
at $1/D$ of
\[
 \frac{r^{N-1}F(1/r)}{\prod_v(1-vr)^h}
   =\sum_{v,j} c_{vj}\frac{r^{h-j-1}}{(1-vr)^{h-j}}.
\]
The denominator is a unit at $1/D$. If the first $N$
coefficients vanish, the numerator, of degree $<N$, is zero.
Thus $F=0$. Reducing modulo $(X-v)^h$ and cancelling the unit
$P_v^h$ gives $c_{vj}=0$ for every $j<h$ and every $v$.
Hence the matrix of the $N$ forms $\ell_i$, $0\le i<N$,
is injective on the ambient coefficient space.
Only the archimedean absolute values of the entries enter the
size estimate. For $a=h-j$ the absolute coefficient of order
$i$ is bounded by
\[
 \sum_{0\le l\le\min(i,a-1)}
 \binom{a-1}{l} D^{-(a-1-l)}
 \binom{a+i-l-1}{i-l}
 \frac{|v|^{i-l}}{(1-v/D)^{a+i-l}},
\]
and $1-v/D\ge1$. The two binomial coefficients are at most
$2^N$ and $2^{2N}$, respectively, so every entry has absolute
value at most $(N+1)2^{3N}k^N$. After restriction of scalars
the matrix consists of $d$ copies up to permutation. With the
degree divided by $d$, the injection therefore contributes
$O_M(N^2\log(2k)+N\log(2dN))$. Group the $d$ components
of each form together. The cuts contribute at most
$N\lceil\log_2N\rceil\log2$ as in Section~\ref{sec:adjheight}.

Vanishing of the first $i$ coefficients is equivalent to
$(X-D)^i\mid F$. Since $X-D$ is a unit in every node jet
ring over $M$, division identifies this kernel in the
coefficient domain with $V_{N-i}$. For $F=(X-D)^iG$ one has
\[
 r^{N-1}F(1/r)=(1-Dr)^i r^{N-i-1}G(1/r).
\]
Thus the coefficient of order $i$ is $G(D)$ times a scalar
of absolute value
\[
 D^i D^{-(N-i-1)}\prod_v(1-v/D)^{-h}
   =D^{2i+1}\prod_v(D-v)^{-h}.
\]
Multiplication by $L=X-DY$ has an integral left inverse,
obtained by eliminating coefficients in descending powers of
$X$, and hence has index zero on every subspace.
For the evaluation index in Lemma~\ref{res:powHalf} put
$a=D-v$ and let $Q$ denote this division on the evaluation
kernel. For each relaxation $F\subset F'$ at $v$ and
$K=F'\cap\ker\operatorname{ev}_D$, one has
\[
 1=(X-vY)Q-aYQ\quad\text{on }K,\qquad
 (X-vY)QK\subset F,\qquad YQK\subset F'.
\]
The quotient retains the relaxed conditions since $L$ is
invertible in the node jets over $M$. Both inclusions pass to
the lattices at every prime, including $2$. Thus
$K_p\subset F_p+aF'_p$ and the same relative lengths telescope.

Let $S_i=S\cap\bigcap_{j<i}\ker\ell_j$ and let
$T_i:S_i\to V_{N-i}$ be the division map, with $V_0=0$.
Put $\tau_i=\tau(\ell_i,S_i)$ and
$u_i=r(\operatorname{ev}_D V_{N-i})$ for $0\le i<N$.
The preceding argument gives
\[
 \tau(G\mapsto G(D),V_{N-i})\ge
 \sum_v(hu_i-H_v(N-i))\log(D-v).
\]
On $S_i$ one has
$\ell_i=(-1)^i D^{2i+1}\prod_v(D-v)^{-h}\operatorname{ev}_D T_i$.
Since $T_i|_{S_{i+1}}=L T_{i+1}$, the last index in
\eqref{eq:ratindex} is $\tau(T_{i+1},S_{i+1})$. Hence
\[
 \begin{aligned}
 \tau_i\ge{}&\tau(T_i,S_i)-\tau(T_{i+1},S_{i+1})\\
 &+u_i\left((2i+1)\log D-h\sum_v\log(D-v)\right)\\
 &+\sum_v(hu_i-H_v(N-i))\log(D-v).
 \end{aligned}
\]
The terms in $hu_i$ cancel separately for each $v$, even when
several differences $D-v$ have a common prime factor.

Write $U$ for the weight of $W(D)$. Then
\[
 u_i=r(W(D)_{i+1-kR})=\Pr(U+kR>i),\qquad
 \sum_{i=0}^{N-1}(2i+1)u_i
 =\mathbb E\sum_{0\le i<U+kR}(2i+1)=\|W(D)+kR\|^2 .
\]
Since $\tau(T_0,S_0)\ge0$ by integrality of $T_0=B$
and $S_N=0$, summation gives
\[
 \sum_{i=0}^{N-1}\tau_i\ge
 \|W(D)+kR\|^2\log D-\sum_v H_v^*\log(D-v).
\]
Use $0\le\log(D-v)-\log D\le\log k$ and the jet bounds
$H_v^*\le hN$, $H_v^*\le[z_v+R,W(v)+kR]$. Equality of the
fiber laws and $m(W)=\sum_v m(z_v)$ give
\[
 \sum_v[z_v+R,W(v)+kR]-\|W(D)+kR\|^2
 =\sum_v[z_v,W(v)]-\|W(D)\|^2 .
\]
The successive images are $W(D)_{i+1-kR}$. Their degrees
sum to $-\operatorname{ht} W(D)$, while $\deg_M S$ is
$-\sum_v\operatorname{ht}z_v$. Thus the degree inequality
with the preceding cuts gives
\[
 \operatorname{ht} W(D)
 \le\sum_v\operatorname{ht}z_v-\sum_i\tau_i
 +O_M\big(N^2\log(2k)+N\log(2dN)\big).
\]
Substituting the lower bound for $\sum_i\tau_i$ and using
$\sum_v H_v^*\log k\le khN\log k=N^2\log k$
gives \eqref{eq:evalsingle}.

\paragraph{Recovering a fiber at a node.}
\begin{lemma}[A finite presentation of a saturated fibre]
For\label{res:spowFibre} a node $v$ let $L_v$ be a nonzero linear form vanishing
there and let $\mathcal P_j$ be the homogeneous forms of degree $j$.
At step $kR+1-e$, $1\le e\le N$, set
\[
 T=\{G\in\mathcal P_{e-1}\otimes\mathcal V:
           L_v^h G\in\mathcal P_h V_e\},
\]
where on the right we take the span of the products.
Then $W(v)_{kR+1-e}=\operatorname{ev}_v T$.
This identity also holds for the interpolation of the reduced
data when the reduced nodes are distinct.
\end{lemma}
\begin{proof}
For $\mathfrak b=B[e]$ put $U_j=\mathcal P_j V_e$ and
$F_j=b_{e+j}\cap V_{e+j}$ for $j\ge0$.
Then $U_j\subset F_j$ by closure under multiplication by
forms and the increasing order of the allowed jet spaces.
We show that $U_j=F_j$.

At an off-node point $s$, division and \eqref{eq:satfibre} give
\[
 \ker(\operatorname{ev}_s|_{F_{j+1}})=L_s F_j,\qquad
 \mathfrak b(s)=\operatorname{ev}_s V_e
 \subset\operatorname{ev}_s U_{j+1}
 \subset\operatorname{ev}_s F_{j+1}\subset\mathfrak b(s).
\]
For finite nodes one may take $s=\infty$, also after reduction.
Since $L_s U_j\subset U_{j+1}\cap\ker\operatorname{ev}_s$
and multiplication by $L_s$ is injective, we obtain
\[
 r(F_{j+1})=r(F_j)+r_b,\qquad
 r(U_{j+1})\ge r(U_j)+r_b.
\]
As $U_j\subset F_j$ and $U_0=F_0=V_e$, induction gives
\[
 U_j=F_j,\qquad r(F_j)=r(V_e)+j r_b .
\]
Multiplication by $L_v^h$ imposes all $h$ required zeros at
$v$ and is a unit on every other Taylor ring. By saturation,
$T$ therefore consists of the elements of $b_e$ satisfying
the conditions away from $v$.
For $e>1$ let $T^-$ be the analogous subspace of $b_{e-1}$
with those same conditions, and put $T^-=0$ if $e=1$.
For both $x=s$ and $x=v$ we have
\[
 \ker(\operatorname{ev}_x|_T)=L_xT^- ,
\]
since division by $L_x$ preserves each retained condition.
Thus the two evaluation ranks agree, and the rank at $s$
is $r_b$ since $V_e\subset T\subset b_e$.

Hence
$\operatorname{ev}_v T\subset\mathfrak b(v)$ has the full
rank $r_b$.
All these calculations also apply after reduction
at distinct nodes.
In particular they justify computing the
fiber over $M$ by rational matrices when the nodes are rational.
\end{proof}

\paragraph{Simultaneous reduction at the nodes.}
Here are explicit polynomial bounds for this operation.
Put $H_0=\sum_v\operatorname{ht}z_v$. For the nodes above
one has
\begin{align}
 \operatorname{ht}W(v)+
 \sum_{\mathfrak p}\omega_{\mathfrak p}\,
 d\big(\overline{W(v)},W'(v)\big)^2
 \ll_M (N+1)^5\big(H_0+1+\log(2N)\big),
 \label{eq:evalnode}
\end{align}
where $W'$ uses the reduced data, and the sum is over
unramified residue embeddings with distinct reduced nodes.
For a split prime this includes each of its embeddings
with weight $(\log p)/d$. To verify the bound, write out the
presentation of Lemma~\ref{res:spowFibre} with unknowns $G$
and $h+1$ forms $F_j$ of degree $e-1$, using
\[
 L_v^hG=\sum_{j=0}^h X^jY^{h-j}F_j,\qquad
 \operatorname{Taylor}(F_j)=w_j,\quad w_j\in\bigoplus_v A_v .
\]
Take $L_v=X-vY$ in homogeneous variables $X,Y$.
There are $(h+2)e+(h+1)N$ ambient coordinates and
$e+h+(h+1)N$ equations. Only the $h+1$ copies of
$\bigoplus_v A_v$ contribute to the negative degree,
giving $(h+1)H_0$. Their reductions are the direct sums
of the corresponding reduced steps. The Taylor entries
$\binom ab v^{a-b}$ for $0\le b\le a<e$, the coefficients
of $L_v^h$ and the evaluation entries $v^a$ all have
logarithmic size $O(N\log(2k))$.

Let $K$ be the kernel of these equations
on the indicated domain and $T_1$ its evaluation image.
Apply Lemma~\ref{res:modgraph}, equation~\eqref{eq:graphcost}, first to the equations and then
to evaluation on $K$.
For both maps the number of coordinates and equations is
$O(N^2)$ and the logarithm of the maximum absolute entry
of the graph matrix is $O(N\log(2k))$. Hence the two graph
terms are $O_M(N^3\log(2dN))$ in total. Adding the two
inequalities cancels $\deg_M K$. Nonpositivity of the other
degrees gives a bound
\[
 C_M\big((h+1)H_0+N^3\log(2dN)\big)
\]
for $-\deg_M T_1$ and the sum of the two normalized defects.
Indeed the first cut bounds both its defect and $-\deg_M K$,
and this last quantity is the input term of the second cut.
By \eqref{placebound} the reduced kernel contains $\bar K$
with total weighted excess at most the first defect, by
rank subtraction.

The images of $\bar K$ are contained in
both $\bar T_1$ and the new evaluation image, and their loss
from $\bar T_1$ is bounded by the second defect.
Explicitly,
with $K'$ the new kernel, $T'_1$ its evaluation image and
$J$ the image of $\bar K$, one has
\[
 \begin{aligned}
 r(T'_1,\bar T_1)&\le r(T'_1,J)\le r(K',\bar K),\\
 r(\bar T_1,T'_1)&\le r(\bar T_1,J).
 \end{aligned}
\]
Hence the sum of both directional rank errors is bounded
after weighting by the sum of the defects.
For weights $U,U'$ of the two flags in the joint law,
\[
 \mathbb E|U-U'|
 =\sum_{i=1-kR}^{kR}
 \big(r(W'(v)_i,\overline{W(v)}_i)
   +r(\overline{W(v)}_i,W'(v)_i)\big).
\]
Indeed each directional rank counts the mass crossing the
level in that direction. Put $C_N=(h+1)H_0+N^3\log(2dN)$.
Summing the degree and defect bounds over the $N$ levels
and using $|U-U'|^2\le N|U-U'|$ gives
\[
 \operatorname{ht} W(v)\ll_M N C_N,\qquad
 \sum_{\mathfrak p}\omega_{\mathfrak p}\,
 d\big(\overline{W(v)},W'(v)\big)^2\ll_M N^2 C_N .
\]
Since $h\le N$, this proves \eqref{eq:evalnode}.
Summing over $v$ bounds the total weight of places where
any one of the distances exceeds $1$ by $O_M(kN^2 C_N)$.

For $D$ distinct from the nodes modulo the prime, use
\eqref{eq:evdefect} and the unramified version
\eqref{eq:allpoints} of the estimate from \eqref{eq:evweighted},
with $H_*=k$, $n_0=kR$, $\Lambda=1$ and
$\lambda_{\mathfrak p}=\omega_{\mathfrak p}$.
Only the node Taylor matrix enters that defect bound, so
there is no dependence on $D$.
The primes where $D$ meets a node divide
$\prod_v(D-v)$ and have total logarithmic weight at most
$k\log(D+k)$.

\subsection{The finite-place term for nearby fibres}
\label{sec:adjindex}\label{part:163}
We return to the average over half integers in
Section~\ref{sec:adjheight}. To bound its finite-place term,
we approximate $z_v$ by the normalized fibres $D(v)/\kappa$
of an auxiliary interpolation. The estimate
\eqref{eq:adjfinite} depends on the mesh width, the distance
between the flags and the loss of jets under reduction.

Let $D$ be the graded flag interpolating integral data at
$\kappa$ distinct finite rational points outside $\{1,\ldots,k\}$.
Use $P,P_v,L_v,B,A_v,S$ from Section~\ref{sec:adjheight},
with $h=2R$ and $N=kh$. Let $b$ be a positive divisor of $h$.
Suppose that
\[
 \max_v d(z_v,D(v)/\kappa)\le\delta,\qquad
 \sum_{u\in\mathbb F_p}\int_{\R} O_u(b,D_l)\dd l\le E
 \quad\text{for each }p\le k .
\]
Here $O$ is the loss in Section~\ref{sec:resorder}.
Then
\begin{equation}\label{eq:adjfinite}
 \tfrac12\sum_v L_v\|z_v+R\|^2-\tau(B,S)
 \ll h k^2\log(2k)\left(b+\delta+\frac E{\kappa b}\right).
\end{equation}
Only the jumps of $D$ must be integral. Its radius is unrestricted.

\paragraph{Local modules.}
For now let $\mathfrak b_i$, $i=b,2b,\ldots,h$, be decreasing
saturated steps of ranks $r_i$ with finite deficits
$D_{\mathfrak b_i}$ as in Lemma~\ref{res:sitloss}.
Write $t_v=X-v$ and set
\[
 M_v=\sum_i t_v^{h-i} J_v^i\mathfrak b_i
       \pmod{t_v^h},\qquad M=\bigoplus_v M_v,\qquad
 \delta_v=r(M_v)-r(M_v\cap A_v).
\]
For $i=b,2b,\ldots,h$ the filtration by initial zeros gives
\[
 M_v\cap(t_v^{h-i})=\sum_{j\le i}t_v^{h-j}J_v^j\mathfrak b_j
 \quad\bmod t_v^h.
\]
Indeed in removing the summand with largest index $j$ the
kernel of its first $b$ coefficients is
$t_v^{h-j+b}J_v^{j-b}\mathfrak b_j$. Multiplication by
$t_v^b$ gives the inclusion in the kernel. Truncation onto
$J_v^b\mathfrak b_j$ has kernel of rank
$jr_j-br_j=(j-b)r_j$ by Lemma~\ref{res:sitloss}, giving equality.
For $j>b$ the kernel lies in
$t_v^{h-(j-b)}J_v^{j-b}\mathfrak b_{j-b}$ by nesting.
For $j=b$ it is zero.
Thus the next $b$ coefficients have space $J_v^b\mathfrak b_i$
and $r(M_v)=b\sum_i r_i$.

Fix $p$, put $d_v=\operatorname{ord}_p P_v(v)$ and write
$\bar v$ for reduction. We claim
\begin{align}
 d_p(B,S)&\ge
 \sum_i(ib-b^2/2)r_i\sum_v d_v
 -2h\sum_v d_v\left(\delta_v+
                  \sum_i O_{\bar v}(b,\mathfrak b_i)\right).
 \label{eq:adjlocalindex}
\end{align}
\begin{lemma}[Restriction of the local index]
For\label{res:spowRestrict} the jet modules $M_v$ above and $S=\bigoplus_v A_v$,
\[
 d_p(B,M)-d_p(B,S)\le 2h\sum_v d_v\delta_v .
\]
\end{lemma}
\begin{proof}
For an integral polynomial of degree $<N$ the $v$-component
of $B^{-1}$ is its Taylor expansion multiplied by $P_v^{-h}$
modulo $t_v^h$.
In the truncated ring put $a=P_v(v)$ and $u=P_v-a$.
Since $u^h=0$ there,
\[
 a^{2h}P_v^{-h}=\sum_{j=0}^{h-1}
 (-1)^j\binom{h+j-1}{j}a^{h-j}u^j
\]
is integral. The same denominator works for $P_v^{-i}$
when $0\le i\le h$, by multiplication by $P_v^{h-i}$.

For a rational subspace $T$ write
$\mathcal I(T)=(BT)_p/B(T_p)$, of length $d_p(B,T)$.
The length of a quotient of nested lattices is their relative
length. These lengths are finite, since the
componentwise denominator bound gives
\[
 p^{2h\max_v d_v}(BT)_p\subseteq B(T_p)\subseteq(BT)_p .
\]
If $T'\subset T$, the natural map
$\mathcal I(T')\to\mathcal I(T)$ is injective, since
$BT_p\cap(BT')_p=BT'_p$ by injectivity and compatibility
with inverse images.

Restrict $M$ to $M\cap S$ one component at a time. At the
step for $v$ let $T$ be the current direct sum and replace its
component $M_v$ by $A'_v=M_v\cap A_v$ to give $T'$.
Write $c=P_v(v)^{2h}$, $Q=c\,\pi_v B^{-1}$, an integral
matrix by the denominator bound. We have an exact sequence
at the first two terms
\[
 0\longrightarrow\mathcal I(T')\longrightarrow\mathcal I(T)
  \xrightarrow{\ Q\ }
  \frac{(M_v)_p}{(A'_v)_p+c(M_v)_p}.
\]
Indeed $QB=c\,\pi_v$, so $Q$ sends $(BT)_p$ into
$(M_v)_p$ by saturation and sends $BT_p$ into $c(M_v)_p$.
If $Qz$ is zero in the quotient,
subtract $Bx$ with $x$ integral supported in the $v$-component
to arrange $Q(z-Bx)\in(A'_v)_p$.
Inside $(BT)_p$ this
inverse image is precisely $(BT')_p$, since $c\ne0$ over
$\Q$.

Equivalently, with $L=(M_v)_p$ and $L'=(A'_v)_p$,
apply the relative image formula to $Q$ modulo $L'+cL$.
By purity $L'\cap cL=cL'$, so the last quotient has length
\[
 r_p(L,L'+cL)=r_p(L,cL)-r_p(L',cL')
 =\ord_p(c)\big(r(M_v)-r(A'_v)\big)=2hd_v\delta_v .
\]
Sum over $v$ and use the injection
$\mathcal I(M\cap S)\hookrightarrow\mathcal I(S)$.
\end{proof}

\paragraph{Two filtrations of the image.}
\begin{lemma}[Local index from successive jets]
For\label{res:spowJets} every prime $p$ and decreasing saturated steps
$\mathfrak b_b,\mathfrak b_{2b},\ldots,\mathfrak b_h$
of finite deficit, the local index of $B$ on $S$ satisfies
\eqref{eq:adjlocalindex}.
\end{lemma}
\begin{proof}
By Lemma~\ref{res:spowRestrict} it suffices to bound
$d_p(B,M)$ from below by the right side of
\eqref{eq:adjlocalindex} with every $\delta_v$ set to zero.
For $i=h,h-b,\ldots,b,0$ let $F_i$ be the polynomials
of degree $<N$ divisible by $P^{h-i}$. Put
\[
 T_i^+=(BM)_p\cap F_i,\qquad T_i^-=B(M_p)\cap F_i .
\]
Here $F_i$ imposes the equations of zero remainder under monic
division. For $i\ge b$ the map
\[
 \rho_i(f)=\big((f/P^{h-i})\bmod t_v^b\big)_v
\]
has kernel $F_{i-b}$ on $F_i$, since the $t_v$ are pairwise
coprime over $\Q$. Hence the relative image formula gives
\[
 r_p(T_i^+,T_i^-)=
 r_p(\rho_iT_i^+,\rho_iT_i^-)+r_p(T_{i-b}^+,T_{i-b}^-).
\]

For an integral polynomial the division is integral.
Write $\Lambda_v$ for the saturated lattice in
$J_v^b\mathfrak b_i$ and $\Lambda=\bigoplus_v\Lambda_v$.
If $f=Bg$ is divisible by $P^{h-i}$, then each $g_v$ is
divisible by $t_v^{h-i}$ since $P_v(v)\ne0$. In particular
\[
 \frac f{P^{h-i}}\equiv
 P_v^i\frac{g_v}{t_v^{h-i}}\pmod{t_v^b}.
\]
For $g\in M$ the last quotient modulo $t_v^b$ belongs to
$J_v^b\mathfrak b_i$ by nesting. This rational jet space
is stable under multiplication by polynomials and hence also
by the truncated inverse of $P_v^i$. Thus the integral elements
of the saturated image at this stage map into $\Lambda$.
The image from
the original domain lattice is contained in
\[
 U=\bigoplus_v P_v^i\Lambda_v\subset\Lambda .
\]
Indeed $g_w=t_w^{h-i}g'_w$ for every $w$. In the quotient
$f/P^{h-i}$ the contribution from $w$ is $P_w^i g'_w$.
For $w\ne v$ this is divisible by $t_v^i$, hence by $t_v^b$.
For $w=v$ the integral jet of $g'_v$ lies in $\Lambda_v$
by saturation.

Filter $\Lambda_v$ by order of vanishing. On each successive
coefficient image $C$, multiplication by $P_v^i$ induces
multiplication by the scalar $P_v(v)^i$.

Indeed the rational subspace vanishing through order $j-1$
is $t_v^j J_v^{b-j}\mathfrak b_i$, of rank $(b-j)r_i$,
by the kernel calculation in Lemma~\ref{res:sitjet}. Thus for
$0\le j<b$ the image $C$ at coefficient $j$ has saturated
rank $r_i$ by \eqref{eq:purekernel}. No purity of $C$ is needed.
For an integer $a\ge0$ and depth $m\ge a$ the image of $p^a C$
has length $h_C(m-a)$. Hence by \eqref{eq:incrementdepth},
\[
 r_p(C,p^a C)
 =\lim_{m\to\infty}\big(h_C(m)-h_C(m-a)\big)
 =\lim_{m\to\infty}\sum_{s=m-a}^{m-1} R_1(C_s)=a r_i ,
\]
where $C_s=o_d\cap[-s]C$ in the ambient integral module $o_d$.
Since the scalar is nonzero, multiplication by $P_v^i$
preserves the order filtration in both directions on its
image. The relative image formula thus adds the $b$ lengths
$i d_v r_i$ at $v$. Consequently
\[
 r_p(\Lambda,U)=ib r_i\sum_v d_v,\qquad
 U\supset\bigoplus_v p^{2hd_v}\Lambda_v .
\]
The inclusion follows by the same inverse expansion as before.

The larger lattice maps onto a space containing the simultaneous
$b$-jets of all integral sections of $\mathfrak b_i$.
For such a section $F$ take the remainder of $P^{h-i}F$
modulo $P^h$ in affine coordinates.

Indeed write $F=P^i A+F_0$, $\deg F_0<ki$. The desired
remainder is $P^{h-i}F_0$ of degree $<N$, integral by monic
division. Its inverse component is
\[
 t_v^{h-i}P_v^{-i}F_0\equiv
 t_v^{h-i}P_v^{-i}F\pmod{t_v^h}.
\]
It belongs to $M_v$ over $\Q$ by stability under the truncated
inverse. The divided remainder gives the jets of $F$, since
$F_0\equiv F\bmod t_v^b$. This argument uses integrality only
of the remainder, even when $p\mid P_v(v)$.
For $e\ge1$ let $G_e$ be the simultaneous
image of the integral sections of degree $<e$ in affine
coordinates.
At this stage put $L^\pm=\rho_i T_i^\pm$. We have
$G_e\subseteq L^+\subseteq\Lambda$ and $L^-\subseteq U$.
Thus $L^+/L^-$ maps onto $(L^++U)/U$, which contains
$(G_e+U)/U$. The contribution is at least
\[
 r_p(\Lambda,U)-r_p(\Lambda,G_e+U).
\]
As $F_0=0$ and $F_h$ is the entire space, the preceding
recursion gives $d_p(B,M)=\sum_i r_p(\rho_iT_i^+,\rho_iT_i^-)$.
The degree $e$ may therefore be chosen separately for each
$i$ at the given prime.

We give the finite degree choice in this estimate.
Put
$a_v=2hd_v$ and fix $\epsilon>0$.
Write $C_{v,E}$ for
the image of the integral sections of degree $<E$ on the
first $b$ Taylor coefficients at $v$.
By purity,
$\Lambda_v/p\Lambda_v$ embeds in the ambient residue
space and has rank $br_i$.

Taylor expansion commutes with
reduction, so the rank of the image of $C_{v,E}$ there
increases to $br_i-O_{\bar v}(b,\mathfrak b_i)$ by
Section~\ref{sec:resorder}. Put $\eta=\epsilon/\sum_v(1+a_v)$.
There are only $k$ nodes, so one degree bound $E$ suffices
for all the codimensions to be at most
$O_{\bar v}(b,\mathfrak b_i)+\eta$.

For $0\le j<a_v$, multiplication by $p^j$ identifies
$\Lambda_v/p\Lambda_v$ with
$p^j\Lambda_v/p^{j+1}\Lambda_v$. Under this identification
the image of $C_{v,E}$ in the first layer maps into the
image of $C_{v,E}\cap p^j\Lambda_v$ in layer $j$, since
$p^j C_{v,E}\subset C_{v,E}\cap p^j\Lambda_v$.
Thus
\[
 r_p(\Lambda_v,C_{v,E}+p^{a_v}\Lambda_v)
\le a_v\big(O_{\bar v}(b,\mathfrak b_i)+\eta\big).
\]

Take $e=E+kb$. After imposing zero at coordinates
$1,\ldots,v-1$ of $G_e+U$, its image at $v$ contains
\[
 Q_v C_{v,E}+p^{a_v}\Lambda_v,\qquad
 Q_v(X)=\prod_{w<v}(X-w)^b .
\]
Indeed multiplication by $Q_v$ gives the prescribed
vanishings and raises the degree by at most $(k-1)b$.
Put $C=C_{v,E}+p^{a_v}\Lambda_v$. Since
$Q_v C\subseteq Q_v C_{v,E}+p^{a_v}\Lambda_v$ and
$Q_v(v)\ne0$, the triangular calculation gives
\[
 r_p(\Lambda_v,Q_v C)
 =br_i\operatorname{ord}_p Q_v(v)+r_p(\Lambda_v,C).
\]
Here the second summand is unchanged by applying the same
injective map $Q_v$ to both lattices. Consequently
\begin{align*}
 r_p(\Lambda,G_e+U)
 &\le\sum_v\big(br_i\operatorname{ord}_p Q_v(v)
           +a_v O_{\bar v}(b,\mathfrak b_i)\big)+\epsilon\\
 &=\tfrac12 b^2r_i\sum_v d_v+
       2h\sum_v d_v O_{\bar v}(b,\mathfrak b_i)+\epsilon .
\end{align*}
Indeed let $L=G_e+U$ and let $L_v'$ be the projection to $v$
of members of $L$ vanishing in components $w<v$.
The successive projection formula gives
\[
 r_p(\Lambda,L)=\sum_v r_p(\Lambda_v,L_v')
 \le \sum_v r_p(\Lambda_v,Q_v C),
\]
where $C$ in each term is the lattice just defined at $v$.
The total error from the finite choice of $E$ is
$\eta\sum_v a_v\le\epsilon$. For the equality use
\[
 \sum_v\operatorname{ord}_p Q_v(v)
 =b\sum_{w<v}\operatorname{ord}_p(v-w)
 =\tfrac b2\sum_v d_v .
\]
Let $\epsilon\downarrow0$ at fixed $p,i$. Subtraction from
$r_p(\Lambda,U)$ and summation give
\[
 d_p(B,M)\ge
 \sum_i(ib-b^2/2)r_i\sum_v d_v
 -2h\sum_v d_v\sum_i O_{\bar v}(b,\mathfrak b_i).
\]
Lemma~\ref{res:spowRestrict} gives \eqref{eq:adjlocalindex}.
\end{proof}

\begin{proposition}[Averaging the auxiliary cuts]
Let\label{res:powCuts} $h=2R$, $b\mid h$ and let the auxiliary interpolant $D$
satisfy the distance and jet loss bounds at the start of
this subsection. Then the finite-place contribution in
\eqref{eq:adjmean} satisfies \eqref{eq:adjfinite}.
\end{proposition}

\begin{proof}
Take $\mathfrak b_i=D_{\kappa(i-R-\theta)}$ with
$0\le\theta<b$, and put $x_v=D(v)/\kappa$.
The finite deficit condition holds for every such step.
Indeed for the step generated by $V_e$ let $b_{e+j}$ denote
its sections in degree $e+j-1$. As in Lemma~\ref{res:spowFibre},
\[
 r(b_{e+j})\ge r(\mathcal P_jV_e)=r(V_e)+jr_i .
\]
Since $(e+j)r_i-r(b_{e+j})$ increases to the deficit by
Lemma~\ref{res:sitloss}, the latter is at most $er_i-r(V_e)$.
The full and zero steps have deficit zero.
We have
\[
 M_v\subset\bigoplus_{j<h}(x_v)_{R-j-\theta}.
\]
Indeed at an off-node point $v$ the order-$a$ Taylor
coefficient of a section in $D_l$ lies in $D(v)_{l-\kappa a}$.
Let $R_D$ be the sum of the auxiliary radii and $H$ the
monic polynomial of the $\kappa$ auxiliary nodes. For a
nonzero step $D_l$ put $e=R_D+1-\lceil l\rceil$. Let
$\partial^{[a]}F(X)$ be the coefficient of $T^a$ in $F(X+T)$.
For $F\in V_e$ we have
\[
 H^a\partial^{[a]}F\in V_{e+(\kappa-1)a}.
\]
Indeed the degree is at most $e-1+(\kappa-1)a$. At a node
$u$ the derivative replaces the coefficient of order $j+a$
by its multiple $\binom{j+a}a$ at order $j$. The factor
$(X-u)^a$ restores its order and the remaining unit preserves
the nested conditions. Since $H(v)\ne0$, \eqref{eq:satfibre}
gives
\[
 \partial^{[a]}F(v)\in D(v)_{\lceil l\rceil-(\kappa-1)a}
 \subseteq D(v)_{l-\kappa a}.
\]
For $0\le c<j$ the $j$-jets of $t_v^c V_e$ start at order
$c$ with image $\operatorname{ev}_v V_e$, of rank $r_i$ for
$D_l=\mathfrak b_i$. Their sum thus has rank at least $jr_i$,
the rank of $J_v^jD_l$. The coefficient bound passes to this
sum since a shift by $c$ uses only orders $\le a$ at position $a$.
In the
summand with $j=h-i+a$ we obtain exactly
\[
 \kappa(i-R-\theta)-\kappa a
   =\kappa(R-j-\theta)
\]
because $h=2R$.

For a weight $x$ put $n(x)=\min(h,\max(0,x+R))$ and
$N_\theta(x)=b\sum_i\one_{x\ge i-R-\theta}$. Then
\[
 N_\theta(x)=b\left\lfloor\frac{n(x+\theta)}b\right\rfloor,
 \qquad |N_\theta(x)-n(x)|\le b,
\]
\[
 N_\theta(x)^2=\sum_i(2ib-b^2)\one_{x\ge i-R-\theta}.
\]
Indeed $0\le n(x+\theta)-n(x)\le\theta<b$, and the
successive differences of $i^2$ are $2ib-b^2$.
In the joint law of $x_v,z_v$ write $x,z$ for the two weights.
By \eqref{eq:satfibre},
$\Pr\{x\ge i-R-\theta\}=r_i$, so the expectation of the
displayed sum is $\sum_i(2ib-b^2)r_i$ at every $v$.

Put $B_j=(x_v)_{R-j-\theta}$ and $Z_j=(z_v)_{R-j}$.
As $M_v\subseteq\bigoplus_j B_j$ and $A_v=\bigoplus_j Z_j$,
the map into $\bigoplus_j B_j/(B_j\cap Z_j)$ has kernel
$M_v\cap A_v$. Thus
\[
 \delta_v\le\sum_{j<h}\big(r(B_j)-r(B_j\cap Z_j)\big)
 =\sum_{j<h}\Pr\{z<R-j\le x+\theta\}.
\]
For a pair of weights $x,z$ these events require
$z<R-j\le x+\theta$, so their number is at most
$1+b+|x-z|$. Since $n$ is $1$-Lipschitz and $0\le n,N_\theta\le h$,
\[
 |N_\theta(x)^2-n(z)^2|\le2h(b+|x-z|).
\]
Now $\mathbb E|x-z|\le d(x_v,z_v)\le\delta$. Hence
\[
 \delta_v\le1+b+\delta,\qquad
 \left|\sum_i(2ib-b^2)r_i-\|z_v+R\|^2\right|
 \le2h(b+\delta).
\]
Here $n(z)=z+R$ on the support of $z_v$.

Average the bound of Lemma~\ref{res:spowJets} over $\theta$. For fixed
$p,v$ the intervals for consecutive $i$ have disjoint interiors,
so
\[
 \frac1b\int_0^b\sum_i O_{\bar v}(b,\mathfrak b_i)\,\dd\theta
 =\frac1{\kappa b}\int_{-\kappa R}^{\kappa R}
     O_{\bar v}(b,D_l)\,\dd l .
\]
Inserting the two estimates above into \eqref{eq:adjlocalindex}
and averaging gives
\begin{align*}
 \tfrac12\sum_v d_v\|z_v+R\|^2-d_p(B,S)
 &\le 5h(b+\delta)\sum_v d_v\\
 &\quad+\frac{2h}{\kappa b}
 \sum_v d_v\int_\R O_{\bar v}(b,D_l)\,\dd l .
\end{align*}
Here $h(b+\delta)+2h(1+b+\delta)\le5h(b+\delta)$ since
$b\ge1$. For consecutive nodes,
\[
 d_v\le\operatorname{ord}_p((k-1)!)\le k/(p-1),\qquad
 \#\{v:\bar v=u\}\le 2k/p\quad(p\le k).
\]
Indeed $P_v(v)=(-1)^{k-v}(v-1)!(k-v)!$ divides $(k-1)!$
and every residue occurs at most $\lceil k/p\rceil$ times.
For $p>k$ all $d_v$ vanish. For $p\le k$,
\[
 \sum_v d_v\int_\R O_{\bar v}(b,D_l)\,\dd l
 \le\frac{2k^2}{p(p-1)}
 \sum_{u\in\mathbb F_p}\int_\R O_u(b,D_l)\,\dd l
 \le\frac{2k^2 E}{p(p-1)} .
\]
Hence the contribution of the jet losses is
\[
 \ll\frac{hk^2 E}{\kappa b}\sum_{p\le k}
               \frac{\log p}{p(p-1)}
 \ll\frac{hk^2 E}{\kappa b}.
\]
Finally, writing $d_v(p)=\ord_p P_v(v)$ to display the prime,
\[
 \sum_p d_v(p)\log p=L_v,\qquad
 \sum_v L_v\le k\log((k-1)!)\le k^2\log(2k).
\]
Thus summing the averaged inequality with weights $\log p$
gives \eqref{eq:adjfinite}.
\end{proof}

\subsection{An auxiliary interpolation with small loss of jets}
\label{sec:auxsmall}\label{part:164}
To apply Proposition~\ref{res:powCuts} of Section~\ref{sec:adjindex}, we interpolate at
$k+1,\ldots,k+\kappa$. Adding data at infinity and, separately,
at $0$ and $1$ bounds the loss of jets simultaneously at every
prime. Proposition~\ref{res:powLoss} also estimates the distance
at the original nodes.

Keep the data of Section~\ref{sec:adjplane}. Assume
\[
 \kappa=\lfloor T^{1/100}\rfloor,\quad K=\kappa t,\quad
 3\le k\le\kappa,\quad t\ge T^{10},\quad K\ge16H',
\]
\[
 \max\{J,m,\Theta,\max_i\log q_i\}\le T^{1/1000},\qquad
 m+\max_i\log q_i\ll\Theta .
\]
Put
\[
 l=H',\qquad H=1.9H',\qquad
 \mathcal N=\{k+1,\ldots,k+\kappa\},\qquad
 L_i=m(a_i),\quad S=G(a).
\]
Thus $L_i$ is a function integral, distinct from the node
logarithm $L_v$ of Section~\ref{sec:adjheight}.
Partition the indices into the upper members of pairs
and the remaining indices. Write $M_2,M_1$ for the sums
of $L_i$ in these two sets, respectively, and put
\[
 B_1=\sum_{\rm pairs}\int_l^H\sum_j
            (a_{+,j}(\mu)-a_{-,j}(\mu))\,\dd\mu .
\]
All occupied cells are inside this interval.
The auxiliary datum at $v\in\mathcal N$ will use the
\emph{integer} shifts $X_++vX_-$ before reduction to a
large side. This avoids estimating the probability of a reduction
on the original sides uniformly for $v\in\mathcal N$.

Take $X$ uniform on the original box. For any of the
integers $0\le v\le k+\kappa$ put
\[
 h_v(X)=\Pi_X\big(j_v(C+\widetilde X)\boxplus U(C)\big)
\]
with $j_v$ as in Section~\ref{sec:adjplane}.
We can take
the large sides in two tiers with logarithms near
$T^{1/2000}$ and $3T^{1/2000}$, respectively.
For each pair on either tier choose
$Q_+/Q_-\ge4\kappa T^{100}\tau^{-2}$. This requires only
$O(\log T)$ additional logarithmic length.

This uses
$\log(1/\tau)=O(\log T)$ for the fixed polynomial precision
and $\log q_i+n\log Y_{\rm sc}=o(T^{1/2000})$, achieved by
the choice of $T$ in Section~\ref{sec:grow}.
Use the first
tier for $h_v$.
\begin{lemma}[Projection of the auxiliary translates]
For\label{res:powAux} $0\le v\le k+\kappa$ integral and $C$ on either of
the two separated boxes above, let $F=U(C)$ and
$C'=C+\widetilde X$. With $h_v$ defined on the first box,
\begin{align}
 d(j_v(C')\boxplus F,h_v(X)\boxplus F)&\le T^{-1},&
 \|h_v\|^2&\le S+T^{-1},\label{eq:auxmask}\\
 [h_v,U(X)]&=M_1+M_2+O(T^{-1/2}).\label{eq:auxmass}
\end{align}
\end{lemma}

\begin{proof}
The proof of \eqref{eq:adjmask} for $j_v$ counts crossings
only on the large box. In a sheared pair the upper shift satisfies
\[
 |\widetilde X_++v\widetilde X_-|
 \le(1+2\kappa)\max_i q_i .
\]
The other shifts are unchanged. With $Z=S_v\widetilde X$
computed over the integers, the identity
\[
 S_v(C+\widetilde X)=S_v C+Z\pmod Q
\]
can fail only on a lower wrap, of total probability at most
$\sum_{\rm pairs}q_-/Q_-$. This is smaller than every
fixed inverse power of $T$ on both tiers.
Use \eqref{eq:htransport} with the same auxiliary side
$Q_*=\lceil\exp(3T/4)\rceil$ for both boxes. In fact
\[
 4(1+2\kappa)\max_i q_i\le\tau\min_i Q_i,\qquad
 4\max_i Q_i\le\tau Q_*
\]
on either tier by logarithmic separation. The uniform
variable $S_vC$ has the same full partition as $C$.
Thus \eqref{eq:cellcontinuity} and \eqref{eq:adjmask}
give $h\le T^{-10}$ and $o\le T^{-6}$ in \eqref{eq:boxerrors},
with the same comparison flag on the auxiliary box.
In Lemma~\ref{res:flbox}, $\sqrt{H(C)}\le T^{1/100}$
on either tier. Thus
\[
 e_0\le T^{-10}+\sqrt{2T^{-6}+2T^{-10+1/100}}\le2T^{-3}.
\]
Both projections are within $e_0$ of the auxiliary
projection by \eqref{eq:boxchange}. The distance in
\eqref{eq:auxmask} is at most $2e_0+2e_0$ by
\eqref{eq:boxrecovery} and contraction.

On the first tier $\Pi_X F=0$. Thus
\[
 \|h_v\|\le d(j_v(C')\boxplus F,F)=\|j_v(C')\|,\qquad
 \|j_v(C')\|^2=S+O(Je\sqrt T),
\]
by independence of the sheared coordinates and
\eqref{eq:scalarname}. This gives the second assertion.
Pair the comparison in \eqref{eq:auxmask} with $U(C,X)$.
The full line identity contributes $H(C)$ on both sides.
In the coordinates $(S_v C',X)$, the full periods calculation
after \eqref{eq:cellmoments} thus gives
\[
 \left|[h_v,U(X)]-\sum_i L_i\right|
 \le T^{-1}\|U(C,X)\|+O(T^{-2})\ll T^{-1/2},
\]
since $\|U(C,X)\|\le T^{1/100}$. This proves \eqref{eq:auxmass}.
\end{proof}

Since $h_v$ is the projection onto the flags fixed over $X$,
Lemma~\ref{res:flline} gives
$[h_v,U(X)^-]=-[h_v,U(X)]$ on this block.

\begin{lemma}[Translation between the two auxiliary boxes]
For\label{res:spowMove} $0\le v\le k+\kappa$ integral take $h_v$ on the first
box as in Lemma~\ref{res:powAux}. On the second box, with
$C'=C+\widetilde X$, we have
\begin{equation}\label{eq:auxmove}
 d(j_v(C')\boxplus h_v(X),j_v(C)\boxplus h_v(X))
 \le T^{-1/2}.
\end{equation}
\end{lemma}
\begin{proof}
Use the proof of \eqref{eq:cellshift} with an independent
first-tier box $B$.
Add $U(B)$, use Lemma~\ref{res:powAux}
with $B$ and put $D=B+\widetilde X$, $E=C-\widetilde B$.
The vector $E$ is independent of $(B,X)$.

In the coordinates
$S_v E,S_v D$ use \eqref{eq:largeshear} entrywise.
In
comparing $S_v(E+\widetilde D)$ to
$S_v E+\widetilde{S_v D}$ one must allow the multiples of
the first-tier upper side from reducing $S_v D$.

Conditionally on $X$, $D$ is uniform. Given its lower
entry $d$, the proportion of upper entries with a wrap is
at most $vd/Q_+^{(1)}$. The probability per pair is therefore
at most $2\kappa Q_-^{(1)}/Q_+^{(1)}$.
The other errors are the wraps in $B+\widetilde X$
and the lower entries of $E+\widetilde D$, of probabilities
at most $q_i/Q_i^{(1)}$ and $Q_-^{(1)}/Q_-^{(2)}$.

Here superscripts denote tiers.
All are $\le T^{-20}$,
so \eqref{eq:cellcontinuity} applies.
For either $Z=C'$ or $Z=E$, independence of $Z$ from
$(B,X)$ permits the regrouping
\[
 j_v(Z)\boxplus\big(j_v(D)\boxplus U(B)\big)
 =\big(j_v(Z)\boxplus j_v(D)\big)\boxplus U(B).
\]
Thus we may add $U(B)$ last during the shear.
On the $E$ side first undo the replacement of
$h_v(X)\boxplus U(B)$ using Lemma~\ref{res:powAux}.
This order avoids any independence assumption on $D$ and $B$.

Finally pass from $E$ to $C$ with $U(B)$ retained.
The shifts in the sheared coordinates are $\widetilde B_-$
and $\widetilde B_++v\widetilde B_-$. Outside a wrap of
the lower coordinate their absolute sizes are bounded by
$L=(1+2\kappa)\max_i Q_i^{(1)}$. Thus the probability
of failure of the representative identity in
\eqref{eq:modtransport} for each pair is at most
\[
 \frac{Q_-^{(1)}}{Q_-^{(2)}}+
 \frac{L}{Q_+^{(2)}}=o(\tau).
\]
Conditionally on $B$, the sheared entries of $E$ are
independent uniforms. The same holds after translating
any subset of these entries by the indicated shifts.
Hence we may apply \eqref{eq:modtransport} one entry at a
time, allowing $O(T^{-3})$ for the lower wrap by
\eqref{eq:cellcontinuity}. The unpaired entries need
only their own shifts. Since $X$ is independent of $(E,B)$,
we can retain $h_v(X)$ throughout this last change and
cancel $U(B)$ by \eqref{eq:disjointmetric}. The errors
sum to $O(J/T)$, as asserted.
\end{proof}

\paragraph{Three interpolations.}
Round $t h_v$ at the nodes of $\mathcal N$ to integral
word flags $d_v^*$ with error $\le tT^{-1/2}$.
Indeed the proof of \eqref{eq:adjmask} gives the bounded
approximation before projection with height and radius
bounded by a fixed power of $G$, and we can apply
\eqref{eq:bothproj} as after \eqref{eq:cellmoments}.

Let $D$ interpolate these data.
Form $D_\infty$ by adding
at infinity an integral approximation to $H F_1(X)$, where
$F_1$ is the full partition of the lower and unpaired
entries.
Separately form $D_u$ for $u=0,1$ by adding at
$u$ an approximation to $l F_{2,u}(X)$, the latter observation
being full on the upper entries of $S_u X$.
Use error
$\le 2$ for each added datum by Gaussian rounding.
For some fixed $c_0$ put
\[
 E_0=J\Theta^{c_0}
        (KH'\varpi+(H')^2+K^2 T^{-1/10}).
\]
We claim
\begin{align}
 \|D\|^2&\le K^2S-2KB_1+E_0,\label{eq:auxupper}\\
 [D(s),h_s]&\ge KS-B_1-E_0/K,\label{eq:auxlower}\\
 [D_\infty(s),h_s]&\ge KS+HM_1-E_0/K,\notag\\
 [D_u(s),h_s]&\ge KS-B_1+lM_2-E_0/K.\notag
\end{align}
We use integers $0\le s\le k$ off the nodes of the respective
interpolation. The extra terms in the last two inequalities
will be used for the index, even though the original
evaluation uses neither extra datum.

First do the same interpolations on the second tier with
$j_v(C)$ in place of $h_v(X)$ and $C$ in place of $X$ in
the extra observations. Denote them by $W,W_\infty,W_u$.
Use integral approximations to $t j_v$ of error
$\le tT^{-8}$ and bounded height and radius as in the
proof of \eqref{eq:adjlarge}. Indeed rounding the direct
approximants separately before summing terms, after
division by $t$,
\[
 O(J(e+1/t))\le T^{-8}
\]
since $e\le T^{-100}$, $J\le T^{1/1000}$ and $t\ge T^{10}$.

For $W$ take the ordinary integral approximations separately
on each pair and each unpaired coordinate, with disjoint
auxiliary coordinates across these blocks, and add them at
each node. The preceding error estimate allows this choice.
\begin{lemma}[Pairings on the larger auxiliary box]
Use\label{res:spowBig} these approximations on the second box with
error $\le tT^{-8}$ at the ordinary nodes. For integers
$0\le s\le k$ outside the nodes of the respective interpolation,
\begin{align*}
 \|W\|^2&\le K^2 S-2KB_1+2JH^2+K^2T^{-1},\\
 [W(s),j_s]&\ge KS-B_1-KT^{-1},\\
 [W_\infty(s),j_s]&\ge KS+HM_1-KT^{-1},\\
 [W_u(s),j_s]&\ge KS-B_1+lM_2-KT^{-1}.
\end{align*}
Here $j_s$ is evaluated on the unshifted box.
\end{lemma}
\begin{proof}
The auxiliary
interpolation may have more than $T^{1/10000}$ nodes. There
are at most $\kappa+1$ in all, each at infinity or of height
at most $2\kappa$, with $\kappa\le T^{1/100}$.

The finite directions belong to $[0,2\kappa]$. Thus
$\min P>2\kappa$ preserves all distinctions, including
that of the test from the interpolation nodes. For any
chosen extra direction one may use a linear change of
coordinates sending it to zero and a missing direction to
infinity. Indeed at most $\kappa+2<P+1$ directions occur,
so the two defining linear forms are independent modulo
$P$ and the change is invertible modulo $P^n$.
Use the same residues at all ordinary nodes.
The exceptional
weight in \eqref{eq:scalarname} totals $O(J(\kappa+1)e)$.
On either box the probability of any upper crossing is at most
\[
 2J(\kappa+1)\kappa\max_{\rm pairs}Q_-/Q_+
 \le J(\kappa+1)\tau^2 T^{-100}
\]
with zero for an empty set of pairs. By the choice of sides,
for every fixed $A>0$ the incomplete periods contribute at most
\[
 2J(\kappa+1)Y_{\rm sc}^n/\min_i Q_i=o(T^{-A}).
\]

The extra rational flags have radii and heights polynomial
in $G$ by \eqref{eq:gaussianround}.
The reciprocal chart
at infinity only reverses the coefficient list.
For each
interpolation, including those on individual blocks,
let $n_0$ be the sum of input radii, $B_0$ the sum of
input heights, and choose a fixed $C$ with
$n_0+B_0+2\kappa+T\le G^C$.

Equations
\eqref{eq:evdefect}--\eqref{eq:evweighted}, with the variable
node bound, give for the squared distance between the two
orders of evaluation and reduction
\[
 \sum_P\omega_P d_P^2
 \ll \frac{n_0^2}{\Lambda}
       \big(B_0+n_0^2\log(4n_0\kappa)\big)
 \le \frac{G^{5C}}{\Lambda}
\]
for $n_0>0$, the zero case being immediate.
Thus even
before division by $K$ the exceptional weight for error
$T^{-10}$ over $O(J(\kappa+1))$ such comparisons is
$O(J(\kappa+1)T^{20}G^{5C}/\Lambda)$.
The same bound
covers the ordinary unit-mesh additions by
\eqref{eq:retainres}, enlarging $C$ if necessary.

It is $o(T^{-10})$ for $\Lambda\ge G^{20C}$.
As in \eqref{eq:ordnorm}, couple the
extra full partitions to full periods with their
independent quotients.
At $u=1$ start with the sheared
box in this coupling, leaving the lower entries unchanged.

Then the original upper residue is the difference of the
two residues except for incomplete periods and a wrap of
probability $\le Q_-/Q_+$.
The unused quotient observations
can be kept in the full input.
The norms of all the data
after division by $K$, summed over the nodes, are $\le
T^{1/100}$, including the extra observation.

For the
three lower bounds we must also bound the possible
\emph{increase} in pairing on reduction.
To see this,
let $U$ be the rational output at $s$ divided by $K$
and let $V$ be a centered rational approximation to $j_s$
of error $\le T^{-6}$.

Such a $V$ is obtained by adding
the individual approximants with tolerance $T^{-10}$
as in \eqref{eq:adjlarge}.
All radii and heights here
are at most $G^{C}$ for a fixed $C$, by the jet matrix
estimate there, also for the lists with one extra node.

Increase $C$ so that $G^{-C}\le T^{-6}$ and take
$\Lambda\ge G^{20C}$.
The distance estimate following
\eqref{eq:retainres}, with size $G^C$ and tolerance
$T^{-6}$, gives outside weight $T^{-6}$
\[
 d(U,V)\le d(\bar U,\bar V)+2T^{-6},\qquad
 [U,V]\ge[\bar U,\bar V]-O(T^{-6+1/100}),
\]
the latter by preservation of norms.
Centering $U$ here
does not affect either pairing.
Intersect these good
sets with those for reduction of the evaluations at
precision $T^{-5}$ in the normalized units, enlarging
the mass bound in \eqref{eq:evweighted} as necessary.

After division by $K$ the ordinary errors sum to at most
$\kappa tT^{-8}/K=T^{-8}$ and the extra rounding contributes
at most $2/K$. Allowing $T^{-3}$ in total for these and
the residue comparisons, the loss in each normalized
pairing is
\[
 O\big(T^{1/100}(T^{-3}+T^{-5}+T^{-6}+2/K)\big)=o(T^{-1}).
\]
Here we first choose a prime outside the union of the
exceptional sets for the given interpolation and $s$.
The resulting rational inequality is independent of that prime.

For the first bound use the chosen decomposition into pairs
and unpaired coordinates.

By \eqref{eq:evindep} over $\Q$, its evaluation is the sum
of the evaluations on the blocks.
For their centered
parts the squared norms add by Lemma~\ref{lem:orth}.
If the integral roundings have nonzero mean, the omitted
term in the squared norm of $W$ is the square of its
total mean.

This is at most $K^2T^{-6}$ by the sum of
the initial errors and the mean formula.
On a pair apply
\eqref{eq:adjres} after reduction, with $\kappa$ nodes
and the exact array.
Only distinctness of the nodes and
of the evaluation direction is used there.

For an unequal digit the change in squared norm is
\[
 (KA-\mu)^2+\mu^2-(KA)^2=-2K\mu A+2\mu^2.
\]
At each $\mu$ there is at most one such digit per pair.
Its amplitude $A$ is the difference of the two weights.
Thus integration against $\dd\mu/\mu$ over $[l,H]$ and
summation give $-2KB_1$ plus a term between zero and
$J(H^2-l^2)$.
For the other
bounds use \eqref{eq:arrayjet} in each plane with test
$c=a$, taking a projective coordinate system in which the specified
directions are finite.

As in \eqref{eq:ordnorm}, put the
extra observation at zero, with first coordinate precisely
the observed linear form modulo $P^n$.
Use interlacing of the
two depths only for the ordinary nodes and the test.

In each plane the ordinary arrays have first difference
at most $tA\le l\le\mu$ on the support of the test.
The depth difference of at most one gives
\eqref{eq:diagonalstep}. The ordinary nodes therefore give
$KS$ in total, before subtracting
\[
 \sum_{\rm pairs}\int_l^H
 \sum_j\mu(a_{+,j}-a_{-,j})\,\frac{\dd\mu}{\mu}=B_1 .
\]
At the added finite node the observed direction has
weight $l$ on every digit.
Use the bounded-slope part on
the support of $c$, since $l\le\mu$.
This adds $lM_2$.

For the observation from infinity, now at zero in the
chosen chart, use first-coordinate weights $\min(H,\mu)$
and $(H-\mu)_+$ for the two arrays in \eqref{eq:arrayjet},
with second-coordinate weights zero. Both arrays are
nonnegative on the entire parameter interval and constant
in the digit index. On the test support these weights are
$\mu$ and $H-\mu$, paired in the given and reversed orders.
Thus the contribution per digit is
\[
 \mu a_{+,j}+(H-\mu)a_{-,j}
   =H a_{-,j}+\mu(a_{+,j}-a_{-,j}).
\]
The unpaired entries give $H$ times their ordinary masses at
infinity. Extra independent quotients have zero pairing.
The three resulting lower bounds, before approximation errors,
are therefore
\[
 KS-B_1,\qquad (KS-B_1)+(HM_1+B_1)=KS+HM_1,\qquad
 KS-B_1+lM_2 .
\]
The estimates follow, since
pairing against the joint test dominates the sum of the
pairings by superadditivity.
\end{proof}

\paragraph{Returning to the original box.}
\begin{proposition}[Auxiliary estimates on the original box]
For\label{res:spowOriginal} $D,D_\infty,D_u$ constructed above and $c_0$ sufficiently
large, \eqref{eq:auxupper} and all three pairing bounds in
\eqref{eq:auxlower} hold for the stated off-node integers.
\end{proposition}
\begin{proof}
To transfer Lemma~\ref{res:spowBig} we need flags fixed over
their arguments.
The integral approximations used in the index
calculation may have extra coordinates.
We describe precisely the
replacement to be made here.

For each list on $X$ take the
original inputs $t h_v$, and, when present, $H F_1$ or
$l F_{2,u}$.
For the corresponding lists on $C$ take
$t j_v$ and the indicated multiples of the full partitions
on $C$.
Clip each original input at an integral radius
containing its approximant and round down, using the same
radius for all placements of that input.
These new data
are equivariant and fixed over their argument.

For an input $z$ with approximant $P$ of error $a$, the
clipped and rounded input $z'$ satisfies
\[
 d(z,z')\le a+1,\qquad d(z',P)\le2a+1.
\]
By contraction the change in the evaluation on $X$ is
$O(KT^{-1/2})$, and on $C$ it is $O(KT^{-8})$, including
the extra node since $K\ge T^{10}$.
The triangle inequality gives the same orders of error
when both arguments of a distance are replaced.
For the norm comparison the additional squared-norm
error is $O(K^2T^{-1/2+1/100})$.

For pairings against $j_s$
or $h_s$ it is $O(KT^{-1/2+1/100})$.
These errors fit in
$E_0$ and $E_0/K$, respectively.
We use the equivariant
versions in this paragraph and restore the original
approximants in the resulting inequalities.
In particular
no permutation invariance of a chosen word approximation
is needed.

For the upper bound compare $W(s)(C')$ with
$D(s)(X)\boxplus KF$. Indeed at each ordinary node
\eqref{eq:auxmask} gives distance at most
$t(\|F\|+3T^{-1/2})$ to $d_v^*\boxplus tF$.
Round $tF$ separately on its block. By \eqref{eq:evindep},
contraction and the proof of \eqref{eq:foldrecover},
\[
 d(W(s)(C')\boxplus KF,D(s)(X)\boxplus KF)
       \le K T^{-1/6}.
\]
Here is the pairing estimate needed for this argument with
$\kappa$ nodes. Before the replacement, write the centered
$W(s)(C')/K$ as the sum of the centered block evaluations
by \eqref{eq:evindep}, using the disjoint approximants of
Lemma~\ref{res:spowBig}. At a common good prime use the
same independent residues $E$ of $C'$ at every node.
For each pair, the exact residue evaluation divided by
$K$ is the array of \eqref{eq:adjres} with $\lambda=K$
in the basis $(E_++sE_-,E_-)$. Indeed
$K A\ge8H'$ and the $\kappa$ nodes and $s$ are distinct
modulo the prime. The unpaired arrays are unchanged.

To compare their sum, use Lemma~\ref{res:sitsum} with
tolerance $T^{-10}$ and size $G^C$ at each addition,
enlarging the fixed exponent $C$ of
Lemma~\ref{res:spowBig} to cover partial sums.
The additive bounds of Lemma~\ref{res:sitsum} and
$\Lambda\ge G^{20C}$ suffice. Here we use the
$T^{-10}$ comparison before division by $K$ in the proof
of Lemma~\ref{res:spowBig} and the direct approximants of
\eqref{eq:adjlarge}. Summing their errors over the ordinary
nodes multiplies the relative error per node by
$\kappa t/K=1$. Thus the error in normalized units is
\[
 O\big(J(e+1/t+T^{-10})\big)=O(T^{-9})
\]
including all additions. The exceptional weights still sum
to $o(1)$. The exact arrays are decreasing in the digit
index and bounded by the common rectangle of depth $m$ on
the occupied interval. Their sum has zero invariant
projection by \eqref{eq:digitpair} and \eqref{eq:resind}.
The rectangle on the entire tuple is unchanged by the shear
at $s$. Consequently the two shears in the proof of
\eqref{eq:maskbound} bound the residue pairing against
$U_P(C)$ by the pairing of this rectangle against $U_P(C)$.
Returning to the rational rectangle as in \eqref{eq:adjmask},
and using \eqref{eq:hidebottom} on each entry, gives
\[
 [W(s)(C')/K,F]\le JT^{-12}+O(T^{-7})\le T^{-6}.
\]
Centering does not affect this pairing. The replacement
contributes $O(T^{-8}\|F\|)$, so the resulting pairing
is at most $T^{-5}$.
For the equivariant data put $w=W(s)(C')/K$ and
$z=D(s)(X)/K\boxplus F$. Contraction at the $\kappa$
nodes and the rounding of $tF$ give
$d(w,z)\le\|F\|+2T^{-2/5}$, since $\kappa/K=1/t$.
By independence $[F,z]=\|F\|^2$. As in \eqref{eq:foldrecover},
\[
 d(w\boxplus F,z)^2\le d(w,z)^2-\|F\|^2+2[w,F].
\]
The right hand side is at most
\[
 4T^{-2/5}\|F\|+4T^{-4/5}+2T^{-5}\le T^{-1/3},
\]
as $\|F\|\le T^{1/100}$. For the equivariant data, independence
of $X,C$ and contraction under addition of $KF$ give
\[
 \|D\|=d(D(s)(X)\boxplus KF,KF)
 \le \|W\|+KT^{-1/6}.
\]
Squaring and restoring the word approximations adds
$O(K^2T^{-1/6+1/100})=o(K^2T^{-1/10})$. Thus
Lemma~\ref{res:spowBig} gives \eqref{eq:auxupper}
on increasing $c_0$.

For the lower bounds translate by $\widetilde X$.
At an ordinary node use Lemma~\ref{res:spowMove}. At infinity
the joint variable of the lower and unpaired entries
of $(C,X)$ is unchanged when $C$ is replaced by $C'$,
by translation on each fiber over $X$. Its flag is
$F_1(C)\boxplus F_1(X)$ by independence.

At $u=0,1$ write $P_u(C)=(S_u C)_+$ for the tuple
of upper entries with their large moduli, and $P_u(X)$
for the corresponding tuple with the small moduli.
Use the single observation $A=(P_u(X),d_u(X))$.
By \eqref{observation},
\[
 d(U(A),F_{2,u}(X))^2=H(d_u(X)\mid P_u(X))
 \le H(d_u(X))\le J\varpi^2 .
\]
In each pair, off a wrap of the lower entry of $C$,
\[
 P_u(C')\equiv P_u(C)+\widetilde{P_u(X)}
                         +q_+d_u(X)\pmod {Q_+}.
\]
Hence $(P_u(C),A)$ and $(P_u(C'),A)$ determine each other
outside a set of probability at most
\[
 \sum_{\rm pairs}q_-/Q_-=o(T^{-B})\qquad(B>0\text{ fixed}).
\]
Both logarithmic cardinalities are at most $2T$.
With $\delta$ the probability of this exceptional set, the
argument of \eqref{eq:polyshift} bounds the distance by
\[
 2\sqrt{e_{\rm bin}(\delta)+2T\delta}\le T^{-3}.
\]
Since both $C$ and $C'$ are independent of $X$ separately,
the two joint flags are $F_{2,u}(C)\boxplus U(A)$ and
$F_{2,u}(C')\boxplus U(A)$.

Replacing $U(A)$ at both
ends therefore gives
\[
 d\big(F_{2,u}(C)\boxplus F_{2,u}(X),
       F_{2,u}(C')\boxplus F_{2,u}(X)\big)
 \le T^{-3}+2\sqrt J\varpi .
\]
Multiply by $l$ at $u$ and by $H$ at infinity.
For the integral approximations the large and small boxes
are independent on each side. Thus \eqref{eq:evindep} and
contraction bound the translation error after evaluation by
\[
 O(KT^{-1/2}+H\sqrt J\varpi).
\]
Center the two evaluations before applying
\eqref{eq:pairtransport}. This preserves the translation
bound since the two sums have the same mean, and the tests
$j_s,h_s$ are centered. Take $J$ there equal to $j_s$ and
use \eqref{eq:auxmask} at $s$. As the two interpolants have
norms $\le K T^{1/100}$ and $\|j_s\|\ll\sqrt{Jm}$, the
pairing loss is
\[
 \ll (KT^{-1/2}+H\sqrt J\varpi)\sqrt{Jm}
        +KT^{-1+1/100}
 \ll J\sqrt{m+1}\,(KT^{-1/10}+H'\varpi).
\]
Increasing $c_0$ absorbs this and the approximation errors
in $E_0/K$, proving \eqref{eq:auxlower} and its two variants.
\end{proof}

\begin{proposition}[Jet loss and distance at the original nodes]
For\label{res:powLoss} the interpolations $D,D_\infty,D_u$ above, assume
\eqref{eq:auxupper}--\eqref{eq:auxlower} and
$d(y,\xi_q(a))\le\varepsilon\sqrt J$ as in
Proposition~\ref{res:spowDist}. For every prime
$p$ and positive integer $b$,
\[
 \sum_{w\in\mathbb F_p}\int_{\R} O_w(b,D_a)\,\dd a\ll E_0 .
\]
At every original node $1\le v\le k$,
\[
 d(D(v)/\kappa,t y_v)
 \le t(\varepsilon+3\varpi+2/T)\sqrt J+2\sqrt{E_0}/\kappa .
\]
\end{proposition}

\begin{proof}
From Lemma~\ref{res:powAux} and
\eqref{eq:auxupper}--\eqref{eq:auxlower},
\begin{align*}
 \|D\|^2&\ge K^2 S-2KB_1-3E_0,\\
 d(D(s),Kh_s)^2&\le4E_0,\\
 \|D_\infty\|^2&\ge K^2 S+2KHM_1-3E_0,\\
 \|D_u\|^2&\ge K^2 S-2KB_1+2KlM_2-3E_0 .
\end{align*}
For each $W\in\{D,D_\infty,D_0,D_1\}$ we may take $s=2$,
since $k\ge3$ and $\min\mathcal N=k+1$. At any admissible
$s$, expand $0\le d(W(s),Kh_s)^2$ and use
$\|W(s)\|=\|W\|$ and \eqref{eq:auxmask} to obtain
\[
 \|W\|^2\ge 2K[W(s),h_s]-K^2(S+T^{-1}).
\]
For $D$ every such $s$ is available. At each of them,
\[
 \begin{aligned}
 d(D(s),Kh_s)^2
 &\le K^2S-2KB_1+E_0+K^2(S+T^{-1})\\
 &\qquad -2K(KS-B_1-E_0/K)
 =3E_0+K^2/T\le4E_0.
 \end{aligned}
\]
Also $\sum_v\|d_v^*\|\le K(\sqrt{S+T^{-1}}+T^{-1/2})$.
Since $S\le Jm\le T^{2/1000}$,
\[
 \left(\sum_v\|d_v^*\|\right)^2-K^2S
 \le 2K^2\big(T^{-1}+T^{-1/2}\sqrt{S+T^{-1}}\big)
 \ll K^2T^{-1/2+1/1000}\le E_0 .
\]
In particular the left side is at most $E_0$ for large $T$.

By \eqref{variational},
\[
 \mathcal D(D)\le
 \tfrac12\big((\sum_v\|d_v^*\|)^2-\|D\|^2\big)
 \le KB_1+4E_0 .
\]
Write $y,x_u$ for the integral data added at infinity and
$u$, respectively. For either insertion $(a,z)$ the estimate
following \eqref{eq:ordnorm} gives
\[
 \ell_a(z,D)\ge
 \tfrac12\big(\|D_a^{\rm new}\|^2-\|D\|^2\big)-\|z\|^2,
 \qquad \|z\|^2\ll J\Theta H^2\ll E_0,
\]
where $D_a^{\rm new}$ denotes the enlarged interpolation.
Subtracting \eqref{eq:auxupper} from the corresponding
lower bounds yields
\begin{align*}
 \ell_\infty(y,D)&\ge KB_1+KHM_1-O(E_0),\\
 \ell_u(x_u,D)&\ge KlM_2-O(E_0).
\end{align*}
Thus $\ell_\infty(y,D)-\mathcal D(D)\ge KHM_1-O(E_0)$.
Fix a prime $p$. For $u=0,1$ take the same integer
\[
 q\ge\max\{b,2R(y),2R(x_0),2R(x_1)\},\qquad
 O_w=\int O_w(q,D_a)\,\dd a .
\]
With $H_{\bar u}$ as in Section~\ref{sec:resorder},
\eqref{eq:ordinfty} and \eqref{eq:ordlocal} give
\begin{align*}
 KHM_1+\sum_w O_w &\le
 H[H_{\bar u},\bar F_1]+O(E_0),\\
 KlM_2-O_{\bar u}&\le
 l[H_{\bar u},\bar F_{2,u}]+O(E_0).
\end{align*}
Indeed each rounding error is at most
$2\|D\|\le 2K(\sqrt{S+T^{-1}}+T^{-1/2})=o(E_0)$
by contraction and $K\ge T^{10}$.

The two observations are independent and together determine
$X$. Let $T^+=U(X)$ and $T^-$ be its opposite.
Apply \eqref{eq:ordconstant} to $T^-$ by continuity on its
path approximations. The joint partition is full, so
$\bar F_1\boxplus\bar F_{2,u}=\bar T^+$ and
$\bar T^+\boxplus\bar T^-=0$. Although $d_v^*$ may involve
extra coordinates, the estimate needed before reduction is
\[
 \left|\sum_{v\in\mathcal N}[d_v^*,T^-]
       -t\sum_{v\in\mathcal N}[h_v,T^-]\right|
 \le \kappa t T^{-1/2}\|T^-\| .
\]
Use \eqref{eq:auxmass} with the opposite on the original block
and superadditivity as in \eqref{eq:ordopp}.
Then
\[
 \begin{aligned}
 [H_{\bar u},\bar F_1]+[H_{\bar u},\bar F_{2,u}]
 &\le [H_{\bar u},\bar T^+]\le-[H_{\bar u},\bar T^-]\\
 &\le-\sum_{v\in\mathcal N}[d_v^*,T^-]\\
 &\le K(M_1+M_2)+O\big(KT^{-1/2}(1+\|T^-\|)\big).
 \end{aligned}
\]
Since $\|T^-\|^2=\sum_i\log q_i\ll J\Theta$ and $H\le K$,
the error after multiplication by $H$ is $O(E_0)$.

Multiply the second insertion inequality by $H/l=19/10$
and add it to the first. The two pairings together are at
most $KH(M_1+M_2)+O(E_0)$, so the principal terms cancel.
For both $u=0,1$ this gives
$\sum_w O_w-(19/10)O_{\bar u}\ll E_0$.
Since $O_0+O_1\le\sum_w O_w$ even for $p=2$, we conclude
\[
 \sum_w O_w\le (H/l)\min(O_0,O_1)+O(E_0)
            \le 0.95\sum_w O_w+O(E_0).
\]
The error constant $C$ in the last inequality is independent
of $p,q$. By nonnegativity and monotonicity in the jet length,
\[
 0\le\sum_{w\in\mathbb F_p}\int_{\R} O_w(b,D_a)\,\dd a
 \le\sum_w O_w\le \frac{C E_0}{1-19/20}=20C E_0 .
\]
For $1\le v\le k$ use $K=\kappa t$ and the comparison
following \eqref{eq:adjmask},
\begin{align*}
 d(D(v)/\kappa,t y_v)
 &\le\kappa^{-1}d(D(v),Kh_v)+t d(h_v,y_v^0)+t d(y_v^0,y_v)\\
 &\le 2\sqrt{E_0}/\kappa+t(3\varpi+2/T+\varepsilon)\sqrt J .
\end{align*}
Only the middle term uses the carry bound at the original nodes.
\end{proof}

\subsection{Change of height in one transfer}\label{sec:adjfinish}\label{part:165}
Combining the mean height estimate of Section~\ref{sec:adjheight}
with the jet bounds of Section~\ref{sec:auxsmall} selects a
half integer $w+1/2$. We show that the resulting height
increment has the principal term
$AH'(W_{s+1}-W_s)\log2$ of \eqref{adjacentcost}.

Use the parameters of Section~\ref{sec:grow}. The exponents
of $\Theta$ in the error bounds are absolute and may be
increased before choosing $k,V,T$. Choose the gap, the
power defining $T$ and the power defining $H'$ in that order.
Here $k$ is a fixed power of $\Theta$ up to rounding, and
\[
 \log k+\log T=O(\Theta),\qquad \rho\le\Theta^3,\qquad
 o\le T^{-1/2},
\]
where $\rho$ is the current radius parameter and $o$ the
absolute approximation error. Indeed the individual transfer
uses the bound $\Theta^4$ for $\rho$, and
\[
 k(\Theta^4)^c\varpi\le32\Theta^{a_*+4c-6B}=o(1).
\]
For the first increase, $U$ starts at $T^{1/1000}/3$ and
decreases by at most $O(\Theta\log T)$ in total. Hence
\[
 U+30\log T\le T^{1/1000},\qquad
 L+\log k+(70+c)\log T+20\Theta^4\le U
\]
by Section~\ref{sec:grow}. These bounds hold before each
application of the translation estimate.

Put
\[
 b=\left\lceil\sqrt{E_0/\kappa}\right\rceil,\qquad
 R=b\left\lceil\frac{t(\rho\sqrt J+20\sqrt{Jz}\log S_1)}b\right\rceil .
\]
Then
\begin{align}
 b+E_0/(\kappa b)&\ll
 1+\sqrt J\Theta^{c_0}\left(\sqrt{tH'\varpi}
      +H'/\sqrt\kappa+t\sqrt\kappa T^{-1/20}\right).
 \label{eq:auxlength}
\end{align}
Indeed $x=\sqrt{E_0/\kappa}$ satisfies
$x\le b\le x+1$ and $E_0/(\kappa b)\le x$. Substituting
$K=\kappa t$ into $E_0$ gives
\[
 x^2=J\Theta^{c_0}
 \left(tH'\varpi+(H')^2/\kappa+\kappa t^2T^{-1/10}\right).
\]
Since $H'/t=k/(2\Theta^{10})$, dividing
\eqref{eq:auxlength} by $t\sqrt J$ gives
\[
 \frac b{t\sqrt J}\ll
 \frac1{t\sqrt J}+\Theta^{c_0}\left(
 \frac{\sqrt{k\varpi}}{\Theta^5}
 +\frac k{\Theta^{10}\sqrt\kappa}
 +\sqrt\kappa\,T^{-1/20}\right)=o(1)
\]
by $\sqrt\varpi\le4\Theta^{-3B}$, $k\le2\Theta^{a_*}$
and $T\ge\Theta^{20000B}$ in Section~\ref{sec:grow}.
In particular $b/t\le\sqrt J$.

Let $D_0$ be the incoming height. For each original node
take a rational approximation $z_v$ to $ty_v$ with
\begin{align*}
 R(z_v)&\le R,& d(z_v,ty_v)&\le t(o+T^{-3})+4,\\
 \operatorname{ht}(z_v)&\le tD_0+O(R\log(2R)).
\end{align*}
Indeed let $P$ be the incoming centered approximation after
permutation by $S_v$. Round $tP$ by the weight map
$x\mapsto\lfloor x+u\rfloor$ for $0\le u<1$.
Since $\int_0^1\lfloor x+u\rfloor\,\dd u=x$, integration
of the finitely many successive weight differences gives
average height $t\operatorname{ht}(P)$. Choose an offset
with height no larger than this average.
Round the scaled carry on the unit grid with offset zero and
integral clipping radius
$A_{\rm clip}=\lceil10t\sqrt{Jz}\log S_1\rceil$.
For a standard normal $Z$ and $u=10\log S_1$,
\[
 \|(|Z|-u)_+\|_2^2
 \le \sqrt{\mathbb E Z^4}\Pr(|Z|>u)^{1/2}
 \le\sqrt6\,e^{-u^2/4}.
\]
The scaled carry has standard deviation at most $t\sqrt{Jz}$.
Since $Jz\le T^{1/1000}$ and $S_1=T^2$, the discarded tail
has norm at most $tT^{-3}$.
Both summands now have integral weights and
\[
t\rho\sqrt J+1+A_{\rm clip}\le R .
\]
Apply \eqref{eq:gaussianround} and \eqref{eq:arithbox} on this
common grid. Before rounding the input and the unclipped
carry are centered. Thus the sum after rounding has mean
of absolute value at most $2+tT^{-3}$.
We use these
integral flags only for the height selection.

Equivariance
of the actual construction follows from \eqref{eq:adjoutput}
using the radius $R$ at each node.
Clipping $ty_v$ there
contributes at most $t(o+T^{-3})$ by the same approximation
before rounding.

Let $Y$ be the off-node norm for the $z_v$ and put
$\alpha=\epsilon_*+\sqrt\varpi+\sqrt\eta+T^{-1/100}$.
For an absolute constant $C$,
\begin{align*}
 \sum_v\|z_v\|&\le\lambda
       \big(\sqrt{G(a)}+C(m+1)\alpha\sqrt J\big),\\
 Y&\ge\lambda
       \big(\sqrt{G(a')}-C(m+1)\alpha\sqrt J\big).
\end{align*}
The first bound follows from the small-side moments and the
carry norm. For the second, compare the inputs after common
clipping and allow both roundings. The resulting error after
normalized evaluation is $\le o+2T^{-3}+6/t$. Centering
and $\mathcal L$ contract towards zero, so
\[
 Y/\lambda\ge\|y'\|-\varpi\sqrt J-o-2T^{-3}-6/t .
\]
Apply Proposition~\ref{res:spowDist} and the small-side moments.

The auxiliary nodes $k+1,\ldots,k+\kappa$ are disjoint
from the original nodes. Since $b\mid R$, we have $b\mid h$
for $h=2R$. Proposition~\ref{res:spowOriginal} supplies the
hypotheses of Proposition~\ref{res:powLoss}. By the triangle
inequality,
\[
 \begin{aligned}
 d(z_v,D(v)/\kappa)
 &\le t(o+T^{-3})+4+t(\epsilon_*+3\varpi+2/T)\sqrt J\\
 &\quad+2\sqrt{E_0}/\kappa .
 \end{aligned}
\]
Since $t\ge T^{30}$ and $\varpi\le1$, the distance and jet
bounds in Proposition~\ref{res:powCuts} therefore hold with
\[
 \delta\ll t\sqrt J\alpha+\sqrt{E_0}/\kappa,\qquad E\ll E_0 .
\]
Put $u=C(m+1)\alpha\sqrt J$, $Y_0=\lambda(\sqrt{G(a')}-u)_+$.
As $G(a),G(a')\le Jm$, \eqref{eq:adjlog} yields
\[
 \begin{aligned}
 \frac{\mathcal B}{\lambda}
 &\le\frac{\lambda}2\left\{G(a)-G(a')
    +2u\big(\sqrt{G(a)}+\sqrt{G(a')}\big)+u^2\right\}
    +\frac1{2\lambda}\sum_v\|z_v\|^2 .
 \end{aligned}
\]
Here $u^2\ll J(m+1)^2\alpha$ since $\alpha\le1$ for large
$\Theta$. Also $\sum_v\operatorname{ht}(z_v)/\lambda
\le D_0+O((R/t)\log(2R))$. Choose a term at most the
average in Proposition~\ref{res:spowMean}. This gives some
$1\le w\le k$ with
\begin{align*}
 \lambda^{-1}\operatorname{ht}W(w+1/2)
 &\le D_0+\tfrac{\lambda}2(G(a)-G(a'))\log2\\
 &\quad+O\left(J\Theta^{c_3}
 \left(\lambda\alpha+t+\sqrt{k\lambda H'\varpi}
                      +\lambda T^{-1/300}\right)
           +T^3\log S_0\right)
\end{align*}
for a fixed $c_3$ independent of the exponent in $k$.
Indeed $h=2R\ll t\sqrt J\Theta^4$ and
$\sqrt{E_0}/\kappa\le\sqrt{E_0/\kappa}$. Dividing
\eqref{eq:adjfinite} by $\lambda=kt$ gives the bound
\[
 \ll k\sqrt J\Theta^4\log(2k)
           (t\sqrt J\alpha+1+\sqrt{E_0/\kappa}).
\]
In \eqref{eq:auxlength} use $k\le T^{1/1000}$,
$\kappa\asymp T^{1/100}$, $H'\le\lambda$ and $\lambda=kt$.
Then
\[
 \begin{aligned}
 k\sqrt{tH'\varpi}&=\sqrt{k\lambda H'\varpi},\\
 kH'/\sqrt\kappa&\ll\lambda T^{1/1000-1/200}
                   \le\lambda T^{-1/300},\\
 kt\sqrt\kappa T^{-1/20}&\le\lambda T^{-9/200}.
 \end{aligned}
\]
The separate sum of squares in \eqref{eq:adjlog} contributes
$O(tJ(m+1))$.

The remaining size terms in \eqref{eq:adjmean} satisfy
\[
 \frac{kh^2\log(2k)}{\lambda}\ll tJ\Theta^9,\qquad
 \frac{k^2h\log(2kh)}{\lambda}
 \ll k\sqrt J\Theta^4\log S_0\ll T^3\log S_0 ,
\]
since $kh\ll\lambda\sqrt J\Theta^4$ and
$\lambda=2H'\Theta^{10}$.
The positive part may be taken in the lower bound for
$Y$ before squaring, since $(x-e)_+^2\ge x^2-2xe$
for $x,e\ge0$.

Write $\mathcal C$ for the pairs $(\ell,j)$ at which
$f_{\ell,s+1}(j)=f_{\ell,s}(j)+1$. Only one digit changes
in each such cell. Its logarithmic length is $\eta$, so
\[
 \begin{aligned}
 G(a)-G(a')&=\eta\sum_{(\ell,j)\in\mathcal C}
    \big(A^2-\phi_j^2-(A-\phi_j)^2\big)
   =2\eta\sum_{(\ell,j)\in\mathcal C}\phi_j(A-\phi_j),\\
 W_{s+1}-W_s&=(1-e^{-\eta})
      \sum_{(\ell,j)\in\mathcal C}e^{(j+1)\eta}\le J .
 \end{aligned}
\]
Substituting $\lambda\phi_j=H'e^{(j+1)\eta}$ gives
\begin{align*}
 \tfrac{\lambda}2(G(a)-G(a'))
 &\le A H'\sum_\ell\sum_{j:\,f_{\ell,s+1}(j)>f_{\ell,s}(j)}
                         \eta e^{(j+1)\eta}\\
 &\le A H'(W_{s+1}-W_s)+O(JH'\eta),
\end{align*}
since $\eta/(1-e^{-\eta})=1+O(\eta)$.
This is the leading term in \eqref{adjacentcost}.

\paragraph{Arithmetic after evaluation.}
Center the rational evaluation and divide by $\lambda$.
Its radius is at most $R/t+4/t+T^{-3}$ by the mean
formula.
Use the remaining operations of \eqref{eq:adjoutput},
\eqref{eq:adjsubtract} and \eqref{eq:boxcut} on the
rational approximations, approximating each full partition
of either sign separately.

For these estimates a subtraction
of $c$ is addition of $cU^-$ followed by projection.
The entropies are $\le 4Jz$ and the multipliers are
$\le2$.
Put $\Delta=T^{-3}$ and clip each such Gaussian at
\[
 A_\Delta=\Delta\left\lceil40\sqrt{Jz}\log S_1/\Delta\right\rceil .
\]
With mesh $\Delta$ and offset zero in \eqref{eq:gaussianround},
both endpoints lie on $\Delta\Z$ and the error after centering
is $\le2\Delta$.

Before each addition round the
current centered approximant on the grid $\Delta\Z$ by
$x\mapsto\Delta\lfloor x/\Delta+u\rfloor$.
As in the initial rounding, some $u\in[0,1)$ does not increase
its height. Apply \eqref{eq:arithbox} before centering the
two rounded inputs, then center the sum. Constant translations
leave heights unchanged and the means add. The extra rounding
therefore contributes at most $\Delta$ in distance after centering,
and adds at most $2\Delta$ to the radius. The total radius
increase per addition is at most $41\sqrt{Jz}\log S_1$.

In \eqref{eq:bothproj}
take $\delta=T^{-3}$ and averaging length
$\lceil4(R_0+1)^2 T^6\rceil$ for current radius $R_0$.
The error is at most $2T^{-3}$, the increase of radius
at most $T^{-3}$.
In particular $R_0\le T^{1/100}$
throughout, by $R/t\ll\sqrt J\Theta^4$ and the bounds
on $J,\Theta$.

There are fewer than twenty additions
and twenty projections, each nonexpanding in the
incoming flag.

Here is the height bound needed to apply these projections
successively. Write $D_*=(H'T)^4$ and $\lambda_0$ for
the fixed model constant denoted by $\lambda$ in
\eqref{eq:bothproj}. For height $\le S_0=(H'T)^3$,
take size $D_*$ and $\sigma=1$, using $D_*^{140}\le\Lambda$
from Section~\ref{sec:primes}. For the averaging length
$J_0=\lceil4(R_0+1)^2T^6\rceil$ we have
\[
 2R_0/\sqrt{J_0}\le T^{-3},\qquad
 \max\{R_0,S_0,J_0,T^3\}\le D_*,
\]
since $J_0\ll T^{6+2/100}$ and $H'\ge T^{40}$.
Thus the height increment is
\[
 \le 400\lambda_0\lceil4(R_0+1)^2 T^6\rceil
                  (R_0+1)\log D_*\ll T^7\log S_0 .
\]
The Gaussian and grid terms per addition are
$O((1+\sqrt{Jz}+R_0)\log S_0)$.

For the height induction stop just before the first projection
whose input would exceed $S_0$, or at the end if there is none.
All projection bounds up to this point are applicable. A pass
ending at $i$ contributes at most
\[
 H'(\log2)\sum_{s=0}^{i-1}(W_{s+1}-W_s)=H'W_i\log2
\]
in principal terms, since $A\le1$. This also bounds an
unfinished pass through $i$. The completed passes ending at
$s$ number at most $e'_s-e_s$, so their total is bounded by
$H'(\log2)\sum_s W_s(e'_s-e_s)$.

Thus at any intermediate stage, after dividing the evaluation
by $kt$, the height is at most
\[
 \begin{aligned}
 &\mathcal D(H',f,e',E)+H'W_m\log2\\
 &\qquad{}+\Theta(\mathcal E+S_1^6\log S_0)
          \ll H'J\Theta=o(S_0).
 \end{aligned}
\]
This rules out a first failure. Here
$W_m\le m|\Lambda|$, with $\Lambda$ as in
\eqref{scalarcost}. The bounds on $\mathcal E$ and
$S_1^6\log S_0$ in Section~\ref{sec:grow} depend only on the
scales. The evaluation contributes the first group of terms in
$\mathcal E$ and $O(T^3\log S_0)$. This last error and all
subsequent additions and projections together contribute at
most $200S_1^6\log S_0$.

Write $o_{\rm new}$ for the absolute error after all
additions and projections. By the common clipping comparison
and $b/t\le\sqrt J$,
\[
 o_{\rm new}\le o+6/t+O(T^{-3}),\qquad
 R/t\le\rho\sqrt J+20\sqrt{Jz}\log S_1+\sqrt J .
\]

To sum these estimates over the whole iteration, write $L_*$
for the number of adjacent transfers and $P$ for the number
of passes as in Section~\ref{sec:grow}. For the second
increase in Section~\ref{part:33} we have, uniformly for
$x^2\le\log q\le x^3$,
\[
 P\le L_*=\sum_{s=1}^r s(e^\dagger-e_s^*)
 \le r^2e^\dagger=O(x^{4.9})\le x^K=\Theta .
\]
For the first increase $L_*\le m^2\max_s e'_s\le n^4=\Theta$.
In either case the contribution to height beyond the
principal terms, before restoration of amplitude, is
\[
 L_*\mathcal E+P S_1^6\log S_0
 \ll JH'\Theta^{-9}.
\]
We used $\mathcal E\ll JH'\Theta^{-10}$ from
Section~\ref{sec:grow}.

The distance and absolute errors likewise sum over $L_*$
transfers and $P$ resets. At each reset project onto the
remaining coordinates as at the end of
Section~\ref{split:adjacent}. With the preceding choices
in \eqref{eq:bothproj} the rational approximation incurs
increments at most
\[
T^{-3}\le S_1^{-1},\qquad 2T^{-3}\le S_1^{-1},\qquad
 O(T^7\log S_0)\le S_1^6\log S_0
\]
in radius, absolute error and height, respectively.
The new zero coordinates need no additional approximation.
Restoring the amplitude rescales the height
by the same factor as the approximant and preserves its steps.
This completes the proof of \eqref{adjacentcost}.

\part{Split primes and digit filtrations}\label{pt:digits}
\section{Split primes and the conditions on a realization}\label{sec:primes}\label{part:166}
In this section we choose one set of primes splitting completely
in $M$ for the rational approximations of Section~\ref{part:42}
and the local tests of Section~\ref{part:216}. We write $P$ for
an auxiliary prime in the construction of the filtrations.
The prime variable in $\mathcal B_k$ runs independently of $P$.

The weights $\omega_P$ and the scales of Section~\ref{arithmetic}
must work simultaneously over $\Q$ and $M$. Complete splitting
lets us identify the $d$ conjugate reductions with the coordinates
of $(\Z/P^N\Z)^d$.

\subsection{Small elements in nearby prime ideals}\label{part:167}
In this subsection we group split primes in $[V,2V]$ by the
size and residue class of a small element of $\PP_P$.
This gives the short interval and the common element $A$ used
in Section~\ref{part:168}. Write $\|a\|_\infty=\max_\tau|\tau(a)|$.
\begin{lemma}[Split primes and simultaneous congruences]
There\label{thinprimes} are constants $m_*\in\Z_{\ge1}$, $C_M>0$ and $V_0(M)$
depending only on $M$. For every $V\ge V_0(M)$ and
$V^{-1/(3d)}\le\zeta\le1$ one can choose
\[
V\le Y_0\le2V,\qquad
 A\in\OO_M,\qquad \mathcal P\subseteq(Y_0,(1+\zeta)Y_0],
\]
where $Y_0$ and all $P\in\mathcal P$ are split primes and
$\mathfrak a$ is a prime ideal, with
\begin{align*}
 &m_*\mathfrak a\subseteq(A),\qquad
 C_M^{-1}Y_0^{1/d}\le|\tau(A)|\le C_M Y_0^{1/d}\quad(\tau:M\to\C),\\
&\mathfrak a\mid Y_0,\qquad
 \Lambda:=\sum_{P\in\mathcal P}\log P\gg_M\zeta^{d+1}Y_0 .
\end{align*}

For each $P\in\mathcal P$ there are $\PP_P\mid P$ and $u_P\in\OO_M$
such that
\[
 A\notin\PP_P,\qquad
 \|u_P\|_\infty\le\zeta Y_0^{1/d},\qquad
 A+m_* u_P\in\PP_P\setminus\PP_P^2 .
\]
\end{lemma}
\begin{proof}
For each split $P\in[V,2V]$ choose $\PP_P\mid P$. In the integral basis,
\[
 \#\big(\{0,\ldots,\lfloor P^{1/d}\rfloor\}^d\big)
 =(\lfloor P^{1/d}\rfloor+1)^d>P=|\OO_M/\PP_P|.
\]
Two distinct vectors therefore agree modulo $\PP_P$. Their difference
$a_P$ satisfies
\[
 0<\|a_P\|_\infty\ll_M P^{1/d},\qquad
 (a_P)=\PP_P\mathfrak b_P,\qquad N\mathfrak b_P\ll_M1.
\]
Indeed $P N\mathfrak b_P=N((a_P))=|N_{M/\Q}a_P|$ by
\cite[Propositions~4.1(c) and~4.2(a)]{milneant}.
For every $\tau:M\to\C$,
\[
 P\le|N_{M/\Q}a_P|
 =|\tau(a_P)|\prod_{\sigma\ne\tau}|\sigma(a_P)|
 \ll_M|\tau(a_P)|P^{1-1/d}.
\]
Hence $|\tau(a_P)|\asymp_M P^{1/d}$. Choose an integer
$B_M$ bounding $N\mathfrak b_P$ and set
$m_*=\operatorname{lcm}(1,\ldots,B_M)$. The additive group
$\OO_M/\mathfrak b_P$ has order dividing $m_*$, so
$m_*\in\mathfrak b_P$. For $V>B_M$ we obtain
\[
 m_*\PP_P\subseteq \mathfrak b_P\PP_P=(a_P),\qquad
 N\mathfrak b_P<P\ \Longrightarrow\ \ord_{\PP_P}(a_P)=1 .
\]

Group these primes according to the following data.
\begin{enumerate}
\item The residue of $a_P$ modulo $m_*\OO_M$.
\item A box containing $a_P$ in the real Minkowski space of dimension
$d$, of diameter at most $m_*\zeta V^{1/d}$ in the house norm.
\item The interval containing $P$ in a partition of $[V,2V]$
into intervals of length $\zeta V$ and a possible shorter last interval.
\end{enumerate}
The first and third counts are bounded by $m_*^d$ and
$\lceil\zeta^{-1}\rceil$, respectively. For the second,
take real and imaginary parts at one embedding from each
complex pair, together with the real embeddings. All $d$
coordinates are $O_M(V^{1/d})$. Subdivision at spacing
$m_*\zeta V^{1/d}/2$ gives $O_M(\zeta^{-d})$ boxes of the
required diameter, since a complex coordinate varies by at
most $\sqrt2$ times the spacing.

For the fixed extension $M/\Q$, the
effective form of Chebotarev's density theorem
\cite{tschebotareff} due to Lagarias and Odlyzko gives
\[
 \sum_{V<P\le2V}a_1(P)\log P\sim V/d
\]
by \cite[Theorem~1.3]{lo} and partial summation. Indeed,
subtract Lemma~\ref{res:kercheb} at $V$ from its estimate at
$2V$ with $c=1$. The error is $O_M(Ve^{-b_0\sqrt{\log V}})=o(V)$.
Some class therefore has weight
$\gg_M V\zeta^{d+1}$.

Let $\mathcal C$ be this class. Set $Y_0=\min\mathcal C$,
$\mathfrak a=\PP_{Y_0}$, $A=a_{Y_0}$ and
$\mathcal P=\mathcal C\setminus\{Y_0\}$. Then
\[
 0<P-Y_0\le\zeta V\le\zeta Y_0\quad(P\in\mathcal P),
 \qquad
 \log Y_0=o(V\zeta^{d+1})
\]
uniformly since $V\zeta^{d+1}\ge V^{1/3}$. For each $P\in\mathcal P$,
\[
 |N_{M/\Q}A|=Y_0N\mathfrak b_{Y_0},\qquad
 N\mathfrak b_{Y_0}\ll_M1,\qquad P\nmid N_{M/\Q}A .
\]
The common residue class and the diameter of the box give
\[
 u_P=\frac{a_P-A}{m_*}\in\OO_M,\qquad
 \|u_P\|_\infty\le\zeta V^{1/d},\qquad
 A+m_*u_P=a_P\in\PP_P\setminus\PP_P^2 .
\]
\end{proof}

Use $\omega_P=\log P/\Lambda$ on $\mathcal P$, zero otherwise.
Complete splitting gives, for every $N\ge1$,
\[
 \PP_P^N\cap\Z=P^N\Z,\qquad
 |\OO_M/\PP_P^N|=P^N.
\]
Indeed $\ord_{\PP_P}(a)=\ord_P(a)$ for nonzero rational
integers $a$, and $N\PP_P=P$. Thus the natural map
$\Z/P^N\Z\to\OO_M/\PP_P^N$ is injective between sets of
the same cardinality. Its inverse $\rho_P$ commutes with
reduction in $N$, since the natural maps do. Moreover
\begin{equation}\label{splitbox}
 \OO_M/P^N\OO_M\xrightarrow{\ \sim\ }
 \prod_{\tau\in G}\Z/P^N\Z,\qquad
 a\longmapsto(\rho_P(\tau a))_\tau ,
\end{equation}
by the Chinese remainder theorem, since the decomposition group
is trivial \cite[Theorem~3.34]{milneant}. A prime density theorem in intervals of
relative width $\zeta$ is unnecessary.

\subsection{The scales in the block argument}\label{part:168}
In this subsection we choose the scales for Section~\ref{part:19}
so that the weight $\Lambda$ in Lemma~\ref{thinprimes} suffices
for every grid in the block argument.

For fixed integers $c\ge3$ and $c'\ge1$ let $c_+=c+c'$,
$a=5c+c'+4$, $W=(a+2)c_+$. Use
\[
 \mathcal T=x^c,\quad N=\lceil x\rceil,\quad e=\mathcal T^{-c},\quad
 \tau_0=(e/\mathcal T)^4,\quad h=\mathcal T^a,\quad
 G_0=\mathcal T^W,\quad \zeta=\mathcal T^{-c_+}.
\]
A single realization has height and radius at most $G_0$,
accuracy $e$ and probability of a residue error at most $\tau_0$.

Put
\[
 D\ge20(W+c)+Wc+c_+(d+1)+3dc_++1,\qquad V=\mathcal T^D .
\]
Choose $D$ after $c,c'$. More explicitly, for a finite list
of required powers $G_0^{r_i}\mathcal T^{s_i}$, with exponents
fixed independently of $D$, impose also
\[
 D\ge c_+(d+1)+1+\max_i(Wr_i+s_i).
\]
Then the lower bound for $\Lambda$ below exceeds each power
by a factor $\gg_M\mathcal T$. This includes $G_0^{3000}$
when using the height bound $G=G_0^3$ with $G^{1000}\le\Lambda$.
Enlarging $D$ leaves $\log(2Y_0)=O_D(\log\mathcal T)$.
Put $Y_{\rm sc}=2Y_0$.
Since $D\ge3dc_+$, we have
$\zeta=\mathcal T^{-c_+}\ge\mathcal T^{-D/(3d)}=V^{-1/(3d)}$.
Lemma~\ref{thinprimes} gives
\begin{align*}
 &\Lambda\gg_M \mathcal T^{D-c_+(d+1)}
     \ge\mathcal T^{20(W+c)+Wc+1},
 &&N\log(2Y_0)\le\mathcal T,\\
 &100\mathcal T/H\le\tau_0,\qquad
 \mathcal T^{c_+}\le H,\qquad
 (H\mathcal T)^{c_+}\le G_0\le Y_0
 &&(h/\mathcal T\le H\le hx)
\end{align*}
for large $x$. Indeed,
\[
 a-1\ge c_+,\qquad
 \frac{100\mathcal T^{2-a}}{\tau_0}=100\mathcal T^{2-c_+}=o(1),
 \qquad H\mathcal T\le\mathcal T^{a+2}.
\]

The complementary grid after \eqref{eq:lowergrid} also lies in this
range. For $\mathcal T\ge\exp(1)Z_*$ its initial scale satisfies
\[
 h/\mathcal T\le hx/(\exp(1)q_0^2)
 \le h\exp(-m'\eta')\le hx/q_0^2,
\]
and both its number of cells and its ratio are at most $Z_*$.
In particular,
\[
 \Lambda\ge\max\{(G_0/e)^{20},G_0^c\},\qquad
 \max\{hx,2Y_0\}\le x^{O_{c,c',D}(1)}.
\]
Choose the model constant $\lambda$ large enough to cover the fixed
bounds in Lemma~\ref{thinprimes}, before taking $x$ large, so
$\lambda^{10}\le\log x$.

These bounds hold for every grid starting at $H$ with at most
$\mathcal T$ cells and total ratio at most $\mathcal T$.
We fix the exponents for the mesh, number of inputs and radii
before bounding $Y_0$, so $c$ can dominate all three.
The thresholds for $x$ in the scalar and field estimates may
depend on the bound for $Y_0$.

\subsection{What a realization must satisfy}\label{part:169}
In this subsection we specify the reduction condition in
\eqref{upperH}. The scales of Section~\ref{part:168} allow a
single choice of $X$ for all conjugate reductions.
For a box of side $q$ with uniform random variable $X$, write $\widetilde X$
for its least-representative lift in the integral basis.
For each automorphism $\tau$ take an array $A_\tau(i,y)$
with values in $[0,1]$, decreasing in $i$ and vanishing
unless $0\le i<N$ and $1<y<Y_0$.
A realization assigns an equivariant filtration $Y_\tau(X)$
fixed by every pattern permutation fixing $X$. We require
\[
 \Pi Y_\tau(X)=0,\qquad d(Y_\tau(X),F_\tau)\le e
\]
for some centered rational filtration $F_\tau$ of radius and
height at most $G_0$.

For each $\tau,X$ we require, outside a set of auxiliary primes
of $\omega$-weight at most $e$ independent of the choice of $E$,
\begin{equation}\label{names}
 \operatorname{dist}\big(\overline{Y_\tau(X)}_P,
                  Z_P(A_\tau,E)\big)\le e
\end{equation}
for every uniform $E$ modulo $P^N$ with
$\Pr(E\ne\rho_P(\tau\widetilde X))\le\tau_0$.
Section~\ref{sec:resflag} defines $Z_P$, the one-coordinate
residue filtration used in Section~\ref{sec:transfer}.
All Galois coordinates use the same $X$. For the original
list take independent box inputs $X_\nu$. Fix the parentheses
in each of the two sums
\[
 Y_\nu=\mathop{\boxplus}_{\tau}Y_{\nu,\tau}(X_\nu),
 \qquad Y=\mathop{\boxplus}_{\nu}Y_\nu .
\]
For a realization in one direction set the other terms equal
to zero. In comparisons with transformed lists the inputs
may be dependent. For the choices $\mathcal Y$ on the sides
of \eqref{eq:linkside}, Proposition~\ref{res:arrayreduce}
compares the reduction of the sum with the residue sum in
precisely this order. Such a comparison for sums does not
follow by reducing the summands separately.

To construct the residues jointly, partition each coordinate
of the box into full periods modulo $P^N$ and a remainder.
Retain the residue on a full period and sample a fresh independent
uniform residue on the remainder. By \eqref{splitbox} the conjugate
reductions $E_\tau$ are independent and uniform. Moreover,
\[
 \Pr\big(\exists\tau\in G,\ E_\tau\ne\rho_P(\tau\widetilde X)\big)
 \le \frac{dP^N}{q}\le\frac{\tau_0}{10}
 \qquad\big(10d(2Y_0)^N\le\tau_0q\big).
\]
Indeed if $q=uP^N+v$, $0\le v<P^N$, each vector of residues
has exactly $u^d$ lifts in the product of complete periods.
On the complement draw one fresh uniform vector for this
input and use it for all conjugates. The discarded fraction is
\[
 1-(1-v/q)^d\le dv/q\le dP^N/q .
\]
Both parts give the same uniform law under \eqref{splitbox}.
Use independent copies of the construction on independent
inputs. On repeated occurrences of one input reduce the
same vector from the greatest depth by truncation. For
dependent inputs we assert only the separate uniform laws.
No joint distribution across primes is required.
Indeed, for $x^2\le\log q\le2x^2$,
\[
 \log\frac{10d(2Y_0)^N}{\tau_0}
 =O(x\log x)<\log q,\qquad
 d\log q\le2dx^2\le\mathcal T
\]
for large $x$, since $c>2$.

For the existence proof in Section~\ref{sec:layers}, fix $c$
and then the rectangle exponent $C$. With
$c'\ge8(c+3)+4C(c+3)+40$ and $T_2=\mathcal T^{c+3}$ we have
\[
 T_2^C\le H,\qquad \zeta\le T_2^{-C},\qquad
 (H\mathcal T)^C\le\min(Y_0,\Lambda).
\]
The modulus requirement follows from
\[
 N\log(2Y_0)+c'\log(H\mathcal T)=O(x\log x)<\log q.
\]
Its bounds on the rational radius and height fit in $G_0$.
The layers are indicators of mesh cells in $(1,Y_0)$, vanish above
depth $N$ and are bounded by one. This ensures the universal height
assertion in \eqref{upperH} can actually be applied to a realization
of the entire list.

\paragraph{Using the same primes over the rationals.}
The scalar calculations of Sections~\ref{sec:scalar}
and~\ref{sec:scalarchange} require the same measure
$\omega$ as the field calculation. For $\Q$ use the data
\[
  \mathfrak a=(Y_0),\qquad A=Y_0,\qquad m_*=1,\qquad
  u_P=P-Y_0,\qquad \PP_P=(P).
\]
Here $Y_0$ is itself a rational prime and
$0<u_P\le\zeta Y_0$, $P\nmid A$. In particular
\[
 A+m_*u_P=P,\qquad
 (A+m_*u_P)=m_*\PP_P,\qquad
 \ord_P(A+m_*u_P)=1.
\]
Only the lower bound on the mass enters the construction of
each flag. We can therefore use the same $\mathcal P$ with
$\Lambda\gg_M\zeta^{d+1}Y_0$ and $d=[M:\Q]$.

We check the extra powers needed in this use of
\eqref{rectsum}.
Put $T=\mathcal T$ and $T'=T^{40}$.
Write $b$ for the fixed precision exponent in
Section~\ref{sec:highproof}.
For direct realizations at
precision $(T')^{-b}$ take the rectangle parameter
$T_2=(T')^{b+3}$.

We may take $T$ so large a power of $x$
that the reciprocal of every left cutoff in the scalar
meshes, including $\epsilon_0$ in Section~\ref{sec:freshupper},
is at most $T^{1/2}$.
The meshes used there, including the
one for the dyadic recovery, have $\le T'$ cells and ratio
$\le T'$.
Their first endpoints $\beta$ satisfy
\[
 h T^{-2}\le\beta\le 10hx,\qquad
 (T')^{B}\le hT^{-2}
\]
for any fixed required $B$, on increasing $c'$ after
fixing $b$ and the exponents in the rectangle estimate.
The construction of \eqref{rectsum} with $T',b,\beta$
in place of $\mathcal T,c,H$ therefore gives the errors
$(T')^{-b}$, at tolerance $(T')^{-4b-4}$.

For $K,N\le T'$ with $N\log(2Y_0)\le T'$, the error before
increasing the tolerance is at most
\[
 30(KN+1)/T_2+(T')^{-b}/10
 \le 60(T')^{-b-1}+(T')^{-b}/10.
\]
For $\tau'=(T')^{-4b-4}$ the complete periods give a reference
residue at tolerance $T_2^{-4}$ under the side bound below.
Every other residue at tolerance $\tau'$ differs from it with
probability $\le2\tau'$. By Lemma~\ref{res:intcontinuity},
the increase for the entire array is at most
\[
 4\Delta(2\tau',T')
 \ll (T')^{-3(b+1)/2}+(T')^{-2b-3/2}
 =o((T')^{-b}).
\]
This comparison leaves the exceptional set unchanged.
Write $C_{\rm r}\ge1$ for the rectangle exponent of
Section~\ref{sec:layers} at precision exponent $b$, and put
\[
U=\beta T',\qquad r_0=(b+3)C_{\rm r},\qquad
 F=6000+8(b+3)+4r_0+100,\qquad G=U^F .
\]
In this calculation $G$ bounds the individual radii and heights.
Indeed, for $\beta\ge (T')^F$ the bounds following
\eqref{rectsum} give
\[
R_0=(T')^{r_0},\quad S_0\le6(T')^{2+r_0},\quad
 B_*\ll \beta(T')^{6+r_0},\quad 2S_0+B_*\le G .
\]
The mass exponent there is $8(b+3)+4r_0+40\le F$.
The same $F$ covers $T_2^{C_{\rm r}}\le\beta$,
$\zeta\le T_2^{-C_{\rm r}}$ if $\zeta\le(T')^{-F}$,
and the lower bound on $q$ in Section~\ref{sec:layers}
whenever $q\ge Y_{\rm sc}^N U^F$.

Write $t_0=(T')^6$ and $e'=(T')^{-b}$.
On the transfer grids $H'\le\beta T'$ and $\beta\ge t_0^{1000}$. Thus
\[
 Y_0\ge U^F\ \Longrightarrow\
 \min P>4t_0^{300},\qquad
 G\ge\max\{t_0/e',H'T^{102}\}.
\]
In Section~\ref{sec:foldmask} we have $J+2r\le T$, so
$\varpi T^{100}=(7/5)H'(J+2r)T^{100}\le G$.
For Section~\ref{sec:highproof}
and the dyadic recovery in Section~\ref{sec:taylorlarge},
\[
 G_*=(Gt_0/e')^4\le G^8,\qquad
 (G/e')^{20}\le G^{40},\qquad
 (G_*/e_*)^{20}\le G^{180},\qquad
 (\beta G_*)^{40}\le G^{360},
\]
where $e_*\ge e'$ is the list accuracy.
In Section~\ref{sec:smallcell} the bound $(G/e')^2\le G^4$
gives at most $G^{13}$ translates and size $\le G^{14}$.
For the projections in Sections~\ref{sec:taylorlarge}--\ref{sec:adjplane}
the sizes in \eqref{eq:bothproj} are at most $G^{100}$,
and in Section~\ref{sec:adjfinish} we have $(H'T)^4\le G^4$.

Thus $G^{20000}$ covers their $140$th powers and the
mass bounds $G^{1000}$ and $G^{20000}$ used there.
Let $C_{\rm a}\ge1$ denote the larger of the exponents $C$
for the input sums and the evaluated flags in
Section~\ref{sec:auxsmall}. Its additional mass bound is
$G^{20C_{\rm a}}$. These exponents are independent of $c'$,
since the transfer multiplier $t=\lambda/k$ is at most
$H'$, the number of auxiliary nodes is at most $1+T^{1/100}$,
and the height estimates there use only powers of $G$.

In the side bounds and in the choice of $D_0$ in
Section~\ref{sec:highproof} replace $Y^n$ by the larger
$Y_{\rm sc}^n=(2Y_0)^n$. This changes the required
logarithmic size by at most $n\log 2=o(T)$. The sampled
primes still lie in $(Y_0,Y_0(1+\zeta)]$.
Choose $C_{\rm side}$ there at least $F$ and set
\[
 B_1=\max\{20000F,20C_{\rm a}F,50(C_{\rm side}+1)\}.
\]
In the two triangular changes the additional factor in
the lower bound on $S$ satisfies
\[
 s^{3m+3}p^m(\beta t_0)^{C_{\rm side}}
 \le U^{B_1(n+1)}
\]
Indeed $t_0\le U^6$, $m\le n$, $p\le t_0$,
$s\le t_0^{2(C_{\rm side}+1)}$ and $\beta t_0\le U^6$.
The resulting exponent of $U$ is at most
\[
 36(C_{\rm side}+1)(m+1)+6m+6C_{\rm side}
 \le B_1(n+1).
\]
Thus $S\ge Y_{\rm sc}^n U^{B_1(n+1)}$ suffices.

Finally increase $c'$ so that
\[
 a-2\ge40B_1,\qquad c+c'\ge40B_1,\qquad
 W=(a+2)(c+c')\ge(a+42)B_1 .
\]
This is possible since $a=5c+c'+4$. Uniformly in the grids,
\[
 \beta\ge(T')^{B_1},\qquad \zeta\le(T')^{-B_1},\qquad
 U^{B_1}\le T^{(a+42)B_1}\le\min(Y_0,\Lambda).
\]
In fact $U^{B_1}\le T^W$ while $Y_{\rm sc}\ge T^D$
and $D-W\ge100$ by the choice of $D$.
Thus $Y_{\rm sc}/U^{B_1}\ge T^{100}$ uniformly.
For $n\ge1$,
\[
 U^{B_1(n+1)}\le Y_{\rm sc}^{n+1}\le Y_{\rm sc}^{2n},
 \qquad Y_{\rm sc}^nU^{B_1(n+1)}\le Y_{\rm sc}^{3n}.
\]
The smaller sides in Section~\ref{sec:grow}
are treated by Section~\ref{sec:smallcell}, with direct
realization only on the auxiliary large sides.

When the
depth is increased in the dyadic recovery the separated
sides there have logarithms at least $T^{1/2000}$,
whereas the required logarithm is
$O(T^{1/10000}+\log T)$.
All these assertions hold
eventually for the final fixed powers, since
$\log Y_{\rm sc}=O(\log x)$.

At $q_3$ one can therefore
use direct scalar realizations on this very prime set,
and extend the residue depth by zeros for
Section~\ref{sec:transfer}.
Indeed $\log q_3\ge x^2$ and $N=\lceil x\rceil$ give
\[
 dY_{\rm sc}^N/q_3\le\exp(-x^2+O(x\log x))
 \le\min\{\tau_0,(T')^{-4b-4}\}.
\]
The reduction of a uniform residue to any smaller depth
remains uniform and cannot increase the probability of
disagreement. The zero layers contribute nothing to the
residue flag.

\paragraph{Independence in the residue lattice.}\label{par:resind}
Work over the algebraic closure of the residue field. In all
finite powers, close the observation steps under sums,
intersections, images and inverse images by scalar matrices.
A word is a finite expression in these operations. We use
the completion in rank distance.

For generating flags $F,F'$ on disjoint coordinates, their
joint Gaussian law gives
\[
 r(F_a\cap F'_b)=r(F_a)r(F'_b).
\]

The sum of finitely many such
flags on mutually disjoint sets is the flag of the combined
path, with variance the sum of the variances.
Let $x$ be supported on a finite set $J$ and $I$ finite and
disjoint from $J$. Clip and round $x$ to a flag $X$ with
weights $-M\le c_1<\cdots<c_m\le M$. Write $\delta$ for rank
distance. Choose words $W_i$ within $\epsilon$ of $X_{c_i}$,
with $W_1$ the full space. For $V_{c_i}=\sum_{j\ge i}W_j$,
contraction of sums in each argument gives
\[
 \delta(V_{c_i},X_{c_i})\le\sum_{j\ge i}\delta(W_j,X_{c_j})
 \le m\epsilon .
\]
In the joint law this distance is the probability that the
two weights are separated by the threshold. Hence
\[
 d(V,X)^2\le 2M\int_{-M}^M\delta(V_a,X_a)\dd a
 \le4M^2m\epsilon .
\]
For fixed $X$ let $\epsilon\downarrow0$, then remove rounding
and clipping in $L^2$. At each stage move the finitely many
coordinates outside $J$ to fresh positions off $I\cup J$.
This fixes $x$ and preserves the error. The same argument
works for a single step in rank distance.

For $x$ supported on $I$, testing the distance to $tp$ for
$t\ge0$ gives
\[
 \Pi x=0\quad\Longleftrightarrow\quad
 [x,p]\le0\ \text{for every invariant }p.
\]
Taking constant weights of both signs gives $m(x)=0$ when $\Pi x=0$.
\begin{lemma}[Independence of residue flags]
Let\label{res:absind} $x$ be a residue flag supported on $I$. Then
\begin{equation}\label{eq:resind}
 [x,y]=0\qquad(\Pi x=0,\quad y\text{ supported off }I).
\end{equation}
This also holds for limits of such $y$. For independent flags
$x_1,\ldots,x_n$,
\[
 \Pi x_i=0\ (1\le i\le n)
 \quad\Longrightarrow\quad
 \Pi\left(\mathop{\boxplus}_{i=1}^n x_i\right)=0 .
\]
\end{lemma}
\begin{proof}
For a word $S$ in $d$ coordinates built off $I$, put
\[
 h_x(S)=[x^{\oplus d},\one_S].
\]
Let $J$ be the finite support of the expression for $S$.
Use the subgroup $G_J$ of pattern permutations supported
on finite sets of coordinates disjoint from $J$. Thus $S$
is fixed and every translate of $x$ by $G_J$ is supported
off $J$. Let $z$ be the least norm point in the closed
convex hull of $G_Jx$. Uniqueness makes $z$ fixed by $G_J$.
Approximate $z$ by finite geodesic combinations $z_i$ of
orbit points. Each is supported on a finite set off $J$.
Given a pattern permutation $h$, use fresh coordinates of
the same sizes to choose $g_i\in G_J$ moving this set off
the support of $h$. Then $hg_i z_i=g_i z_i$, whence
\[
 d(hz,z)\le2d(z,g_i z_i)=2d(z,z_i)\to0 .
\]
Thus $z$ is invariant. For $0<t<1$ minimality gives
\[
 \|z\|^2\le\|(1-t)z\boxplus tx\|^2
 =(1-t)^2\|z\|^2+2t(1-t)[x,z]+t^2\|x\|^2.
\]
Letting $t\downarrow0$ after division of the difference by $t$ gives
\[
 \|z\|^2\le[x,z]\le0\qquad(\Pi x=0).
\]
Direct sum with $d$ identical copies preserves geodesic
combinations, since distances are multiplied by $\sqrt d$.
Thus $h_x(S)$ is continuous and concave in $x$ by
\eqref{eq:superpair}. It is constant on the orbit, so
$h_x(S)\le h_z(S)=0$.

If $h_x$ vanishes on all generating steps off $I$, it vanishes
on all the words there. Indeed restriction to a subspace and
integration of ranks give
\[
 h_x(S)+h_x(T)\le h_x(S\cap T)+h_x(S+T),\qquad
 h_x(S)\le h_x(S\cap\ker A)+h_x(AS)
\]
for any scalar matrix $A$.
Indeed write $X_a=(x_a)^d$. The first inequality follows from
$(S\cap X_a)+(T\cap X_a)\subseteq(S+T)\cap X_a$
and modularity. For the second use
\[
 r(S\cap X_a)=r(S\cap X_a\cap\ker A)+r(A(S\cap X_a)),
 \qquad A(S\cap X_a)\subseteq AS\cap(x_a)^{d'}.
\]
In both inequalities the constant subtractions at negative
levels cancel by the corresponding rank identities without
$X_a$. For a scalar section $B$ of $A$ on its image,
\[
 A^{-1}T=\ker A+B(T\cap\operatorname{im} A).
\]

A scalar space $V$ has value $(\dim V)m(x)=0$, by a scalar
change of basis preserving every $X_a$. As every term on the
right of each inequality is nonpositive, vanishing on $S,T$
implies vanishing on $S\cap T$ and $S+T$, and vanishing on
$S$ implies vanishing on $AS$. The displayed formula for
$A^{-1}T$ then proves the induction for inverse images as well.
For $y$ a finite word filtration of weights
$b_1>\cdots>b_l$ and corresponding steps $S_j$,
\[
 [x,y]=b_l m(x)+\sum_{j<l}(b_j-b_{j+1})h_x(S_j)=0.
\]
Approximation gives the same conclusion for every $y$ supported
off $I$ whenever the generator test holds.

For a generating flag $F$ on $I$, take $N$ disjoint copies
$F_i$. For every invariant $p$,
\[
 N[F,p]\le\left[\mathop{\boxplus}_{i=1}^N F_i,p\right]
 \le\sqrt N\|F\|\|p\|.
\]
Thus $\Pi F=0$. The product law gives the generator test,
so $[F,y]=0$ for every $y$ supported off $I$.

For a step $U=F_a$ set $u=\one_U-r(U)$, subtracting a constant
weight. We claim $\Pi u=0$. For flags $y,z$ built off $I$ we
have $[F,y\boxplus z]=[F,y]+[F,z]=0$. Consequently
\[
 [u,y\boxplus z]=[u,y]+[u,z].
\]
Indeed, put
\[
 \Delta(a)=[\one_{F_a},y\boxplus z]-[\one_{F_a},y]-[\one_{F_a},z].
\]
Superadditivity gives $\Delta\ge0$. Integrating over $[-R,R]$
replaces the indicator in each pairing by the weight
$R+\max(-R,\min(R,F))$. The constant terms cancel by additivity
of the mean. The clipped weights tend to $F$ in $L^2$, so
\[
 \int_\R\Delta(a)\dd a
 =[F,y\boxplus z]-[F,y]-[F,z]=0 .
\]
For $b\uparrow a$ the squared distance of the indicator flags
is $r(F_b)-r(F_a)\to0$. Hence $\Delta(a)=0$ for every $a$.
Centering preserves this equality.
Take disjoint copies $u_i$ of $u$ and put $v_1=u_1$,
$v_j=v_{j-1}\boxplus u_j$. The identity just proved
applies to $u_j$ against sums on the preceding blocks.
Thus the product law gives
\[
 [u_j,v_{j-1}]=\sum_{i<j}[u_j,u_i]=0,
 \qquad \|v_j\|^2=j\|u\|^2.
\]
For invariant $p$ we have $j[u,p]\le[v_j,p]\le
\sqrt j\|u\|\|p\|$, hence $\Pi u=0$. For any generating
step $T$ off $I$ the product law also gives
$h_u(T)=r(U\cap T)-r(U)r(T)=0$.
The word argument and approximation apply again.
In particular for every step $T$ supported off $I$,
\[
 r(U\cap T)=r(U)r(T).
\]
Interchange the roles of the supports. If $U$ is now a
generating step off $I$ and $\Pi x=0$ on $I$, use the
identity with $T=x_a$ to obtain
\[
 h_x(U)=\int_\R\big(r(U\cap x_a)-r(U)\one_{a<0}\big)\dd a
       =r(U)m(x)=0.
\]
The word argument proves \eqref{eq:resind}.

The union of independent finite random variables can be represented
on disjoint sets of coordinates by matching equal-size fibers on a
common refinement.
Thus the same proof applies to flags fixed
over independent observations, meaning fixed by every permutation
preserving the indicated observation.

For fixed $x$ of zero
projection, translation by $x$ preserves distances on the
whole opposite block, by the flat triangle calculation of
Lemma~\ref{lem:orth} applied to $y,z,y\boxplus z$.
For the two-sided identities take cones on disjoint blocks
closed under dilation and $\boxplus$, with one cone consisting
entirely of flags of zero projection. Every cross pairing
then vanishes, including those involving sums within either
cone. Applying the flat triangle calculation in both directions
and the midpoint argument of Lemma~\ref{lem:orth} gives
\eqref{eq:disjointmetric} and \eqref{eq:disjointassoc}.

In particular sums of independent zero-projection flags
again have zero projection.
For an invariant $p$ and two independent
flags $x,y$ of zero projection, take independent copies $x_i$
also independent of $y$.

The closed convex hull of the copies contains zero.
Indeed let $z_1=x_1$ and let $z_n$ be the point at parameter
$1/n$ from $z_{n-1}$ to $x_n$. It is supported on the first
$n$ blocks, so \eqref{eq:resind} gives $[z_{n-1},x_n]=0$.
Consequently
\[
 n^2\|z_n\|^2=(n-1)^2\|z_{n-1}\|^2+\|x\|^2=n\|x\|^2 .
\]
Translation by $y$ is isometric on the block of the copies,
hence preserves the successive geodesic combinations. Since
the copies are obtained by permutations fixing $y$,
\[
 [p,z_n\boxplus y]\ge
 \frac1n\sum_{i=1}^n[p,x_i\boxplus y]=[p,x\boxplus y].
\]
Pass to the limit $z_n\to0$ to obtain
$[p,x\boxplus y]\le[p,y]\le0$. Induction on the number of
summands, separately in the two subexpressions at each addition,
proves the assertion for every choice of parentheses.
\end{proof}

\paragraph{Full lines and the ambient reduction.}
In this argument distinguish the lattice generated by reduced
path steps from the ambient lattice containing reductions
of all rational words.
The former is the completed lattice
used for the digit constructions.

The inclusion preserves finite operations and ranks, hence the
flag metric and midpoints. Its image $C$ is complete, thus closed
and convex. For a permutation group preserving $C$, let $p$ be
the ambient projection of $x\in C$ onto the fixed set. Uniqueness
makes nearest projection onto $C$ equivariant, so $p_C$ is fixed and
\[
 d(x,p)\le d(x,p_C)\le d(x,p).
\]
Uniqueness in the fixed set gives $p=p_C$.

The two generating properties used above follow from
\eqref{joinexact} and the joint Gaussian laws.
For generating steps $A,B$ denote first-layer reductions by bars.
Reducing \eqref{joinexact} gives
$\overline{A+B}=\bar A+\bar B$. Since
$\overline{A\cap B}\subseteq\bar A\cap\bar B$,
modularity and preservation of rank give
\[
 r(\bar A\cap\bar B)=r(A)+r(B)-r(\overline{A+B})
 =r(\overline{A\cap B}).
\]
Thus there is equality of the two subspaces, including at jumps.
For two independent
paths each reduced intersection at levels $a,b$ lies in the
reduced product step at $a+b$. Taking joins and left limits gives
inclusion of the sum flag in the reduced product flag at every
level. Both have the same mean by additivity and preservation of
the marginal laws. The nonnegative difference of the step ranks
has integral zero, hence vanishes everywhere by left continuity.
Strictness of rank gives equality. Induct on the number of paths,
using the combined path on the preceding coordinates as the first
generator at each step.

\begin{lemma}[Full lines in the residue lattice]
In\label{res:sabsFull} the completed lattice of reduced path steps, every flag
supported on a finite block $I$ belongs to the parallel set
of its full line. In particular \eqref{eq:fullparallel} holds
in this lattice.
\end{lemma}
\begin{proof}
For a finite pattern block $I$ write
$H,H^-$ for the reductions of its full paths. They are opposite
by the pair law. For a nonconstant block the same law and
absence of atoms show that the steps are complementary. Thus
\[
 H_a\cap H^-_{-a}=0,\qquad H_a+H^-_{-a}=\text{the full space}\qquad(a\in\R).
\]
The trivial index set needs no assertion.

For any generating step
$S$ on $I$,
\[
 r(S\cap H_a)+r(S\cap H^-_{-a})=r(S)
\]
by the pair laws for a path and the two full directions.
Indeed the two Gaussian pairs are related by changing
the sign of the full weight, whose law has no atoms.
Thus $S=(S\cap H_a)\oplus(S\cap H^-_{-a})$.

To propagate this splitting write $E=H_a$, $F=H^-_{-a}$
and $S_E=S\cap E^k$, $S_F=S\cap F^k$ in $k$ coordinates.
For split $S,T$, their sum is the direct sum of
$S_E+T_E$ and $S_F+T_F$. The inclusion
\[
 (S_E\cap T_E)\oplus(S_F\cap T_F)\subseteq S\cap T
\]
is equality by modularity applied to this sum. Scalar
matrices carry $E^k,F^k$ into the respective powers in
the target, so images split. Scalar spaces split by a
change of basis. Thus inverse images split by the section
formula used in Lemma~\ref{res:absind}. This proves the
claim for every word without taking any general reduction
of an intersection of words.

For a step $S$ in one coordinate the two centered integrands
for $[\one_S,H]$ and $[\one_S,H^-]$, evaluated at $a$ and
$-a$, sum to
\[
 r(S\cap H_a)+r(S\cap H^-_{-a})-r(S)=0
 \qquad(a\ne0).
\]
Integration and the expansion in successive weight differences
give cancellation for each finite word flag on $I$.

Now approximate $z$ by a finite word flag $w$ on $I\sqcup D$.
Put $F=U(D)$, $L=H\boxplus F$ and $L^-=H^-\boxplus U_D^-$.
Each full direction is a generating flag of zero projection.
The two rays on each block form a line closed under addition,
since they are opposite. Thus \eqref{eq:disjointassoc} on
these two lines gives
\[
 H^-=F\boxplus L^-,\quad F=H^-\boxplus L,\quad
 L\boxplus U_D^-=H,\quad d(F,L)=\|H\|.
\]
Since $[w,L^-]=-[w,L]$, superadditivity in the first two
identities gives $[w,H^-]=[w,F]-[w,L]$. By
Lemma~\ref{res:absind}, $[z,F]=[z,U_D^-]=0$, so the definition
of $L$ and the third identity give $[z,L]-[z,F]=[z,H]$.
Lemma~\ref{res:netquad} therefore yields
\[
 \begin{aligned}
 |[z,H]+[z,H^-]|
 &\le |[z,L]-[z,F]-[w,L]+[w,F]|+|[z,H^-]-[w,H^-]|\\
 &\le 2d(z,w)\|H\|.
 \end{aligned}
\]
The bound tends to zero even when $D$ varies.
\end{proof}

We also need a comparison with an ambient test. If $y$ is
the reduction of a centered rational flag on a disjoint block
and $F$ is a generating path on $I$, then
\[
                         [F,y]=0 .
\]
Write $F_0,y_0$ for the rational flags before reduction.
As $F_0$ is fixed by conjugation, \eqref{eq:invtrace} gives
\[
 [y_0,F_0]=[M:\Q]^{-1}
 \sum_{\sigma\in G}[y_0,\sigma F_0]=m(y_0)m(F_0)=0 .
\]
Nonexpansion and preservation of norms give $[F,y]\ge0$.
For $N$ independent translates $F_i$ of $F$ avoiding
the support of $y$,
\[
 0\le N[F,y]\le[\mathop{\boxplus}_i F_i,y]
 \le\sqrt N\|F\|\|y\|.
\]
Letting $N\to\infty$ proves the assertion even for $y$ in the
ambient lattice.

\begin{lemma}[Contribution of the invariant projection]
Suppose\label{res:absinv} $w$ is supported on one block, while $x,y$ are
supported on a disjoint block $J$ and $\Pi x=0$. Then
\begin{equation}\label{eq:smallinvterm}
 [x\boxplus w,y]\le [x,y]+\|\Pi w\|\|y\|.
\end{equation}
\end{lemma}
\begin{proof}
Let $z$ minimize the norm in the closed convex hull of the
translates of $w$ off $J$. As in Lemma~\ref{lem:orth}, $z$ is
invariant since the supports of finite geodesic combinations
can be moved off any finite set while fixing $J$.

By the projection inequality at $z$, $[w,z]\ge\|z\|^2$.
Since $z$ is invariant, the projection inequality at $\Pi w$
and the cone identity $[w,\Pi w]=\|\Pi w\|^2$ give
\[
 \|w\|^2-\|\Pi w\|^2=d(w,\Pi w)^2
 \le d(w,z)^2\le\|w\|^2-\|z\|^2.
\]
Thus $\|z\|\le\|\Pi w\|$. On the hull addition of $x$
is isometric by \eqref{eq:resind} and the flat triangle
calculation, first on finite combinations and then by
continuity. It therefore preserves geodesic combinations.

By concavity and invariance under permutations off $J$,
\[
 [x\boxplus w,y]\le[x\boxplus z,y]
 \le [x,y]+d(x\boxplus z,x)\|y\|
 \le [x,y]+\|\Pi w\|\|y\|.
\]
\end{proof}

\subsection{Residue flags and carries}\label{sec:resflag}\label{part:170}
We construct the residue flag $Z_P$ required in Section~\ref{part:169}, as specified in
\eqref{names}. Its metric comes from independent digits,
whereas the shear identity \eqref{eq:carry} concerns addition
modulo $P^N$. We pass from one to the other by the comparison
in \eqref{eq:gradedres}.

Fix an auxiliary prime $P\ge7$ as in Section~\ref{arithmetic}.
Then $0,2,3,6$ are distinct modulo $P$ and $\sqrt2$ has infinite
order in $\R_{>0}/P^\Z$. For $E$ uniform modulo $P^N$, put
\[
 E_j=E\bmod P^j,\qquad
 e_i=\lfloor\widetilde E/P^i\rfloor\bmod P\quad(0\le i<N),
 \qquad \dd\nu(y)=\frac{\dd y}{y}\quad(1<y<P).
\]
We use bounded nonnegative measurable functions on $(1,P)$,
extended by zero. For the completed measure we may choose
Borel representatives. For a decreasing array, successive
pointwise minima restore the order on any exceptional null set.
The distance formulas below make the resulting flags independent
of these choices.
For a layer array
$A_0\ge\cdots\ge A_{N-1}\ge A_N=0$ put
\begin{equation}\label{eq:resflag}
 Z_P(A,E)=\mathop{\boxplus}_{j=1}^N
       G_j(A_{j-1}-A_j,E_j).
\end{equation}
For $A_i=\one_{i<j}\gamma$ this gives $G_j(\gamma,E_j)$.
In the following formulas we suppress the reduction on an argument
of $G_j$. Write $U(E)=\mathcal F(E)$ for the full partition.

We specify the two families of flags used below. The first is
constructed in Section~\ref{split:directions} and the subsequent
sections on one digit. The second is obtained by the induction in
Section~\ref{split:carry} and Proposition~\ref{res:sabsExtend}.
In this subsection we deduce the metric of arrays from the
identities for individual initial segments.
\begin{enumerate}
\item The flags $D(\gamma,e)$ are equivariant with $D(1,e)=U(e)$.
For independent digits the flags
\[
 B(A)=\mathop{\boxplus}_{i<N}D(A_i,e_i)
\]
form a flat cone even without monotonicity of the $A_i$. We have
\[
 [B(A),B(A')]=\sum_{i<N}\int A_iA'_i\dd\nu,\qquad B(1)=U(E).
\]
\item The equivariant flags $G_j$
are unchanged by multiplication of the argument by a unit.
They satisfy $G_0=0$ and, for $(E,E')$ uniform on
$(\Z/P^N\Z)^2$ and $0\le j,k\le N$,
\begin{equation}\label{eq:carry}
 G_j(\gamma,E+P^a E')\boxplus G_k(\gamma,E')
 =G_j(\gamma,E)\boxplus G_k(\gamma,E'),
 \qquad a=0,1,\quad j\le k+a .
\end{equation}
For $B_j(\gamma)=B((\one_{i<j}\gamma)_i)$ and
$\Xi=\boxplus_{i<N}U(E_i)$ the comparisons are
\begin{align}
 d_\Xi(G_j(\gamma,E),B_j(\gamma))&=0,\qquad
 d_\Xi(x,y):=\inf_{t\ge0}d(x\boxplus t\Xi,y\boxplus t\Xi),
 \label{eq:gradedres}\\
 [G_j(\gamma,E),G_k(\delta,E)]&=
 \min(j,k)\int\gamma\delta\dd\nu .\label{eq:resgram}
\end{align}
The mass equation in the same construction is
$[U(E),G_j(\gamma,E)]=j\int\gamma\dd\nu$. In particular
$G_N(1,E)=U(E)$ since their two squared norms and mutual
pairing are all $N\log P$. Here $1$ as a function may be
restricted to $(1,P)$ since the endpoints have measure zero.
Thus the ordinary digits determine the metric. Equation
\eqref{eq:carry} requires control of addition on the whole
cyclic ring.
\end{enumerate}

\paragraph{Passing to sums.}
Put $T_t x=x\boxplus t\Xi$. For finite flags $x,\Xi$ with
joint weights $u,v$, the joint weights of $T_t x,\Xi$ are
$u+tv,v$. Indeed the two level conditions
$u+tv\ge a$ and $v\ge b$ determine a common lower set in
the indexing of \eqref{eq:lowerset}. Hence another translation
has weight $u+(t+s)v$ on the same lattice of steps, and
$d(T_t x,t\Xi)^2$ is the second moment of $(u+tv)-tv$. Thus
\[
 T_s T_t x=T_{s+t}x,\qquad d(T_t x,t\Xi)=\|x\|\qquad(s,t\ge0).
\]
Approximation gives both identities in the completion. Since
$T_s$ is contractive, $d(T_t x,T_t y)$ decreases to $d_\Xi(x,y)$,
which therefore satisfies the triangle inequality.
Every $B(A)$ belongs to the part on which these translations
are isometries. Indeed write
\[
 \Xi=\mathop{\boxplus}_{r<N}(N-1-r)U(e_r).
\]
Indeed $U(E_i)=\boxplus_{r<i}U(e_r)$ by the digit formula applied
to the first $i$ digits, with $U(E_0)=0$. Hence $T_t B(A)=B(A+tH)$ with
$H_r=N-1-r$, and
\[
 d(T_t B(A),T_t B(A'))^2=\sum_{r<N}\int (A_r-A'_r)^2\dd\nu.
\]

\begin{lemma}[Addition in the digit cone]
Let\label{res:absadd} $b,b'$ lie in the digit cone and suppose
$d_\Xi(x,b)=d_\Xi(x',b')=0$. Then
\[
 \|x\|=\|b\|,\quad\|x'\|=\|b'\|,\quad
 d(x,x')\ge d(b,b'),\quad [x,x']\le[b,b'].
\]
Equality of the pairings implies
\[
 d_\Xi(x\boxplus x',b\boxplus b')=0.
\]
\end{lemma}
\begin{proof}
Write $x_t=x\boxplus t\Xi$ and similarly for $x',b,b'$.
Since $d(x_t,b_t),d(x'_t,b'_t)\to0$,
\[
 \begin{aligned}
 \big|\|x\|-\|b\|\big|&=|d(x_t,t\Xi)-d(b_t,t\Xi)|\le d(x_t,b_t),\\
 d(b,b')&=\lim_{t\to\infty}d(x_t,x'_t)\le d(x,x').
 \end{aligned}
\]
The same argument for $x'$ gives the remaining norm identity.
Polarization proves the pairing bound.

Assume equality, so $d(x,x')=d(b,b')$. Put
$m=(x\boxplus x')/2$ and $m_t=(x_t\boxplus x'_t)/2$.
Contraction gives
$d(T_t m,x_t),d(T_t m,x'_t)\le d(x,x')/2$.
By the midpoint inequality the squared distance
$d(T_t m,m_t)^2$ is therefore at most
\[
 \tfrac14\{d(x,x')^2-d(x\boxplus t\Xi,x'\boxplus t\Xi)^2\}
 \longrightarrow0 .
\]
Put $n=(b\boxplus b')/2$. In the digit
cone the midpoint of $b_t,b'_t$ is $T_t n$. Convexity of distance
between geodesics gives
\[
 2d(T_t m,T_t n)\le
 \sqrt{d(x,x')^2-d(x_t,x'_t)^2}+d(x_t,b_t)+d(x'_t,b'_t)
 \longrightarrow0 .
\]
Now $2T_t m=T_{2t}(x\boxplus x')$, and likewise for $n$.
\end{proof}

\begin{lemma}[Restriction of the grading to consecutive digits]
Consider\label{res:sabsBlock} a block $[a,a+j)$ of the $N$ digits. Put
\[
 \Xi_N=\Xi,\qquad
 \Xi_j=\mathop{\boxplus}_{i<j}(j-1-i)U(e_{a+i}),\qquad
 U_j=\mathop{\boxplus}_{i<j}U(e_{a+i}).
\]
For $x,x'$ fixed over the block and $t\ge0$, the distance after
adding $t\Xi_N$ is unchanged if one replaces $\Xi_N$ by $\Xi_j$.
\end{lemma}
\begin{proof}
By independence of the digits,
\[
 \Xi_N=\Xi_j\boxplus (N-a-j)U_j\boxplus
   \mathop{\boxplus}_{i\notin[a,a+j)}(N-1-i)U(e_i).
\]
The coefficient at $a+i$ is $(j-1-i)+(N-a-j)$.

By Lemma~\ref{res:sabsFull}, $x,x',\Xi_j$ lie in the parallel
set of the full line of the block. Put $R=t(N-a-j)U_j$. By
Lemma~\ref{res:sabsTrans} the translates of $x$ and $t\Xi_j$
along the full line trace parallel lines at constant distance.
They coincide or bound a Euclidean strip
\cite[II.2, Theorem~2.13]{bh}. In the strip, translation by
$R/2$ takes the midpoint of $x,t\Xi_j$ to that of
$x,t\Xi_j\boxplus R$. Doubling gives
\[
 x\boxplus(t\Xi_j\boxplus R)=(x\boxplus t\Xi_j)\boxplus R .
\]
For $j=0$ the identity holds directly with $R=\Xi_j=0$.
Let $Q$ be the outside sum in the decomposition of $\Xi_N$.
The disjoint copies of each $U(e_i)$ have pairwise zero
pairing by independence. The norm of their average over $n$
copies is $(\log P/n)^{1/2}$, so the invariant ray test gives
$\Pi U(e_i)=0$. Lemma~\ref{res:absind} gives $\Pi Q=0$.
By \eqref{eq:disjointassoc},
\[
 T_t x=\big((x\boxplus t\Xi_j)\boxplus R\big)\boxplus tQ.
\]
The product metric removes the common coordinate $tQ$, and
translation by $R$ on the parallel set preserves distance. Thus
\[
 d(x\boxplus t\Xi_N,x'\boxplus t\Xi_N)
 =d(x\boxplus t\Xi_j,x'\boxplus t\Xi_j).
\]
More generally, if $b$ is an ordinary digit sum on the outside
positions, Lemmas~\ref{res:sabsTransport} and~\ref{res:absind}
give zero invariant projection throughout the outside digit cone
containing $b,Q$. The product metric replaces $tQ$ by
$b\boxplus tQ$ in the formula for $T_t(x\boxplus b)$, giving
the same distance for $x\boxplus b,x'\boxplus b$.
\end{proof}

\begin{proposition}[Metric of the residue arrays]
Assume\label{res:sabsMetric} the digit and residue families satisfy the two sets
of identities above, with zero invariant projection for the
one-digit flags. For decreasing arrays $A,C$ as in
\eqref{eq:resflag}, the sums are independent of parentheses,
have zero invariant projection and satisfy \eqref{eq:digitpair}.
\end{proposition}
\begin{proof}
Pair $G_j(\gamma,E)$ with $B_j(\gamma)$, including
$G_N(1,E)=U(E)$ paired with $B(1)$. For a pair $(x,b)$ of
expressions formed by the same nonnegative scalings and binary
sums, denote the generator occurrences by $(x_i,b_i)$ and the
products of their scalar factors by $c_i$. Include the empty
sum as $(0,0)$. For any two such expressions,
\[
 [x,x']\ge\sum_i c_i[x_i,x']
 \ge\sum_{i,k} c_i c'_k[x_i,x'_k]
 =\sum_{i,k} c_i c'_k[b_i,b'_k]=[b,b'] .
\]
The inequalities follow by induction first in $x$, then in $x'$,
using superadditivity. The equalities use \eqref{eq:resgram}
and the digit formula.

We now prove $d_\Xi(x,b)=0$ by induction on the expression.
For generators this is \eqref{eq:gradedres}. Scaling follows from
$T_t(cx)=cT_{t/c}x$ for $c>0$, with $c=0$ immediate.
For two summands already satisfying the assertion,
Lemma~\ref{res:absadd} gives the reverse pairing inequality.
Equality thus holds, and the same lemma proves the assertion
for their sum. Applying it once more to arbitrary expressions
gives equality of pairings and norms, hence $d(x,x')=d(b,b')$.
In particular $b=b'$ implies $x=x'$, independently of the order
and parentheses in \eqref{eq:resflag}. This argument also applies
to any subfamily for which only the lower bounds
$[x_i,x'_k]\ge[b_i,b'_k]$ and the comparisons
$d_\Xi(x_i,b_i)=0$ are known, by replacing the first equality
in the preceding pairing calculation by $\ge$.

At digit $i$ the resulting vector is
$\sum_{j>i}(A_{j-1}-A_j)=A_i$. Explicitly,
$\min(j,k)=\sum_{i<N}\one_{i<j}\one_{i<k}$ gives
\begin{align}
 [Z_P(A,E),Z_P(C,E)]&=\sum_{i<N}\int_1^P A_i C_i\,\frac{\dd y}{y},
 \label{eq:digitpair}\\
 Z_P(A+tC,E)&=Z_P(A,E)\boxplus tZ_P(C,E)\qquad(t\ge0).
 \nonumber
\end{align}
Indeed the two sides of the second identity have the same
ordinary digit vector $A+tC$. Taking $C_i=1$ for $i<N$,
$C_N=0$, gives $Z_P(C,E)=G_N(1,E)=U(E)$ and
\[
 [U(E),Z_P(A,E)]=\sum_{i<N}\int A_i\dd\nu .
\]
Write $x=Z_P(A,E)$ and take an invariant flag $w$. Since
\[
 B(A)\boxplus t\Xi=\mathop{\boxplus}_{i<N}
 D(A_i+t(N-1-i),e_i),
\]
the one-digit hypothesis and Lemma~\ref{res:absind} give zero
invariant projection for this sum and for $\Xi$. In particular
$[\Xi,w]=0$ by \eqref{eq:resind}, since $w$ is fixed over the
empty set. Superadditivity and the pairing inequality give
\[
 [x,w]\le [x\boxplus t\Xi,w]
 \le d(x\boxplus t\Xi,B(A)\boxplus t\Xi)\|w\|
 \longrightarrow0 .
\]
The ray test gives $\Pi x=0$. Arrays on independent variables
therefore occupy orthogonal factors.
\end{proof}

\section{Systems of directions on one digit}\label{split:directions}
We begin the construction of the residue flags of
Section~\ref{sec:resflag} with one uniform digit. We derive
the identities for compatible systems used in
Sections~\ref{split:invariant} and~\ref{split:lift}.

\subsection{The one-digit system and its measure}\label{sec:onespec}\label{part:171}
We seek a flag $D(\gamma,e)$ for a single
uniform digit $e$ as in Section~\ref{sec:resflag}. We first use
the variational formula \eqref{variational} of Section~\ref{sec:node}
and the centered identity \eqref{centerinterp} of
Section~\ref{split:digitplane}. Both arguments apply to abstract
flags through the removal of atoms in the latter section.
Neither requires digit functions or a measure on $[1,P)$.

We obtain a system of directions for each bounded nonnegative
Borel function $\gamma$ on $[1,P)$ with respect to a finite
measure $m$. We retain the value $\gamma(1)$ until we compare
two realizations of the unit function. This comparison gives
$\dd m(y)=\dd y/y$ in Proposition~\ref{res:absmeasure}.
Only then do we use \eqref{eq:dirweight} with this measure.

Work over the algebraic closure of
$\mathbb F_P$ in the normalized residue model. Put
$V=\mathbb F_P^{(\N)}$ and use covectors of finite support.
On independent uniform digits $e_i$ write
$e(d)=\sum d_i e_i$. The initial data are
\[
 F(d)=U(e(d)),\qquad
 H(\phi)=U((e(d))_{d\in\ker\phi\cap V_J})\boxplus U_J^- ,
\]
where $J$ is a finite set containing the support of $\phi$,
$V_J$ its coordinate space and $U_J^-$ the opposite full flag.
We take $d\ne0$, $\phi\ne0$. If $J$ is enlarged by a disjoint
block $K$, the kernel observation acquires the full factor
$U(K)$, and $U_{J\cup K}^-=U_J^-\boxplus U_K^-$. The two
new terms cancel by the product formula for generating paths
on disjoint blocks and \eqref{joinexact}. Enlarging
$J$ to contain the support of a linear change $g$, we obtain
\[
 gF(d)=F(gd),\qquad gH(\phi)=H(\phi g^{-1}),
\]
since $g$ preserves the full negative path on $J$ and carries
the kernel to the transformed kernel.

Write $F_i=F(\mathbf e_i)$ and $H_i=H(\mathbf e_i^*)$.
Taking $J=\{i\}$ gives $H_i=U_{\{i\}}^-$, opposite to $F_i$.
The flags are centered and distinct coordinates are orthogonal
by the joint Gaussian laws of the generating paths, preserved
under reduction by \eqref{joinexact}. In the first two positions, for every
invertible linear change $g$ on this plane,
\[
 g(F_0\boxplus F_1)=U(\{0,1\}),\qquad
 g(H_0\boxplus H_1)=U_{\{0,1\}}^- .
\]
Indeed the joint digit partition is unchanged and the two
negative paths add to its negative full path. Taking a shear
and its inverse transpose gives both shear identities.

\paragraph{Systems of directions.}
Call such a pair of projectively indexed families a system $X$,
subject to all of the preceding covariance, centering, opposition,
orthogonality and shear identities. In particular only scalar classes of the
arguments matter. Write
\[
 (X,Y)=[F_X(\mathbf e_0),F_Y(\mathbf e_0)],\qquad
 L_X(s)=\tfrac12\big(F_X(d_s)\boxplus H_X(\phi_s)\big),
\]
where $d_s=(1,s)$, $d_\infty=(0,1)$ and $\phi_s$ annihilates
$d_s$ in the plane, extended by zero.
For compatibility require
the four coordinate flags of $X$ in positions $0,1$ to belong
to the parallel set of the opposite pair of $Y$ in position $0$.

The same test holds in any finite basis and its dual, by
covariance. It is symmetric. Indeed if $a,a'$ and $b,b'$
are two such opposite pairs, the hypothesis gives
\[
 0=([a,b]+[a,b'])+([a',b]+[a',b'])
  =([a,b]+[a',b])+([a,b']+[a',b']).
\]
Both terms in the last sum are nonpositive by opposition, hence
both vanish. A system is compatible with itself by orthogonality.
For compatible systems use pointwise addition of the vector and
covector flags, justified below.
Use $X\le Y$ for
existence of a compatible summand $R$ with $X+R=Y$.
This order on systems is distinct from the shear on random inputs.

On compatible systems the pairing is nonnegative and additive
under compatible decomposition.

\paragraph{Subtraction of systems.}\label{par:paralleltranslation}
\begin{lemma}[Translation along opposite directions]
For\label{res:sabsTrans} an opposite pair $a,a'$ the parallel set
$\{b:[a,b]+[a',b]=0\}$ is closed and convex. On this set
$b\mapsto b\boxplus a$ is an isometry with inverse
$b\mapsto b\boxplus a'$. The translations for two lines lying in each
other's parallel sets commute on the intersection of these sets.
\end{lemma}
\begin{proof}
Write $C$ for the parallel set. By \eqref{eq:superpair},
$[a,x]+[a',x]\le[0,x]=0$. Thus $C$ is a closed convex cone
containing $a,a'$. For $x,y\in C$, superadditivity for both
$a$ and $a'$ gives
\[
 [a,x\boxplus y]=[a,x]+[a,y].
\]
Set $T_a x=x\boxplus a$. Since $\|a\|=\|a'\|$, we obtain
\[
 \begin{aligned}
 \|T_{a'}T_a x\|^2
 &=\|T_a x\|^2+\|a\|^2-2([a,x]+\|a\|^2)=\|x\|^2,\\
 [T_{a'}T_a x,x]&\ge [T_a x,x]+[a',x]\ge\|x\|^2 .
 \end{aligned}
\]
Hence $T_{a'}T_a x=x$, and likewise $T_aT_{a'}x=x$.
Both maps are contractions by convexity of distance
\cite[II.2, Proposition~2.2]{bh}, so they are isometries.
Applying \eqref{eq:superpair} to the translation and its
inverse gives
\[
 [T_a x,y]=[x,y]+[a,y]\qquad(x,y\in C).
\]

For the regrouping put $z=x\boxplus y$, $w=T_a x\boxplus y$.
The preceding formulas yield
\[
 \begin{aligned}
 \|w\|^2&=\|z\|^2+2[a,z]+\|a\|^2=\|T_a z\|^2,\\
 [w,T_a z]&\ge [T_a x,T_a z]+[y,T_a z]\\
 &= [x,z]+[y,z]+2[a,z]+\|a\|^2=\|T_a z\|^2 .
 \end{aligned}
\]
Here $[x,z]+[y,z]=\|z\|^2$ by the two-flag formula.
Thus $T_a x\boxplus y=T_a(x\boxplus y)$.
For a second opposite pair $b,b'$ in $C$ with $a,a'$
parallel to its line, the common parallel set is preserved
by all four translations. On it
\[
 T_aT_b x=(a\boxplus b)\boxplus x=T_bT_a x .
\]
The same formula with $a',b'$ gives the inverse. Evaluating
the composite at zero shows that $a\boxplus b$ and
$a'\boxplus b'$ are opposite. Every point in the intersection
is parallel to their line by \eqref{eq:superpair}.
\end{proof}

\begin{lemma}[Pairings of plane directions]
For\label{res:sabsPlanePair} compatible systems $Z,A$ the pairings between distinct
coordinate positions vanish, $(Z,A)\ge0$ and
\[
 [L_Z(s),L_A(t)]=(2\one_{s=t}-1)(Z,A)/2 .
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{res:sabsTrans}, pairings add along compatible
coordinate lines.
For example, pair the sum of $k$
distinct $F_Z$ coordinates away from position zero with $F_A$
at zero.
The pairing is $k$ times a fixed number by translation,
and is $O(\sqrt k)$ since the summands are orthogonal.
Thus the fixed number vanishes as $k\to\infty$.
Reversing the lines gives the other choices.

This also verifies closure under addition. In any chosen basis
the coordinate lines of both systems have commuting translations
by Lemma~\ref{res:sabsTrans}. The two sums at each position
are opposite, and the vanishing just proved gives orthogonality
at distinct positions. The vector sum on a plane can be regrouped
as the sum of the two original plane sums, each unchanged under
a shear. Regrouping in the transformed basis proves the vector
shear identity, and the dual basis gives the covector identity.
Centering and covariance are preserved by addition.

For a basis $d_s,d_t$ of a plane and its dual $\lambda,\mu$, put
\[
 V_Z=F_Z(d_s)\boxplus F_Z(d_t),\qquad
 V'_Z=H_Z(\lambda)\boxplus H_Z(\mu).
\]
These sums are opposite. They are basis independent since
shears, diagonal matrices and permutations generate the linear group
and preserve both sums. Thus
\[
 F_Z(d_s)=L_Z(s)\boxplus V_Z/2,\qquad
 H_Z(\phi_s)=L_Z(s)\boxplus V'_Z/2.
\]
Indeed take the basis $d_s,d_t$, $s\ne t$, and its dual.
In these coordinates $2L_Z(s)$ is the first coordinate
plus the opposite of the second. In particular distinct
$L_Z(s),L_Z(t)$ are opposite. Pairing the two decompositions
in the common basis gives the asserted formula.
Taking two distinct $t,u$ different from $s$ and using
$[L_Z(s),L_A(t)]+[L_Z(s),L_A(u)]\le0$ proves $(Z,A)\ge0$.
\end{proof}

\begin{lemma}[Criterion for a summand]
Let\label{res:abssub} $Z,A$ be compatible systems.
Put $B_{st}=L_Z(s)\boxplus L_A(t)$ for $s\ne t$.
Then
\[
 B_{st}\boxplus L_A(s)=L_Z(s),\qquad
 [B_{st},L_A(s)]=\tfrac12\big((Z,A)-(A,A)\big).
\]
Moreover,
\begin{equation}\label{eq:subsystem}
 -[L_A(u),B_{st}]\le ((Z,A)-(A,A))/2
 \quad(s,t,u\text{ distinct})\quad\Longrightarrow\quad A\le Z .
\end{equation}
\end{lemma}
\begin{proof}
The first two identities follow from
Lemmas~\ref{res:sabsTrans} and~\ref{res:sabsPlanePair} along
the line with opposite directions $L_A(s),L_A(t)$.
The projective linear group acts transitively on ordered triples
of distinct points. For one such triple, opposition gives
\[
 -[L_A(u),B_{st}]\ge[L_A(s),B_{st}].
\]
Under the hypothesis of \eqref{eq:subsystem} equality holds. Thus translation
along the line $L_A(s),L_A(u)$ gives
\[
 B_{su}=L_Z(s)\boxplus L_A(u)
       =(B_{st}\boxplus L_A(s))\boxplus L_A(u)=B_{st}.
\]

For $\phi(d)\ne0$ define
\[
 F_D(d)=F_Z(d)\boxplus H_A(\phi),\qquad
 H_D(\phi)=H_Z(\phi)\boxplus F_A(d).
\]
To prove independence of $\phi$, normalize two distinct
choices $\phi,\psi$ by $\phi(d)=\psi(d)=1$. Choose $w$ with
$(\phi-\psi)(w)=1$ and put $v=w-\phi(w)d$. Then
\[
 \phi(v)=0,\qquad\psi(v)=-1,\qquad
 V=\langle d,v\rangle\oplus(\ker\phi\cap\ker\psi).
\]
This basis change is supported on a finite block containing
the supports of $d,w,\phi,\psi$. In the basis $d,v$ the two
kernels in the plane have directions $\infty,1$, respectively.
The two candidates for $F_D(d)$ are therefore
\[
 B_{0,\infty}\boxplus(V_Z/2\boxplus V'_A/2),\qquad
 B_{0,1}\boxplus(V_Z/2\boxplus V'_A/2),
\]
which agree. For the dual assertion identify the plane with its
dual by $d\mapsto\det(d,\cdot)$. The dual centered flag at
this covector is $(H_X(\phi_s)\boxplus F_X(d_s))/2=L_X(s)$
when $d=d_s$, so the same identity proves independence of $d$.

This gives covariance and scalar invariance.
At the
coordinate positions these are opposite sums of commuting
lines, hence centered, orthogonal at distinct positions and
compatible with $A$.
For distinct $s,t$, $B_{st}$ and
$B_{ts}$ cancel in the basis $d_s,d_t$, so
\[
 F_D(d_s)\boxplus F_D(d_t)=V_Z\boxplus V'_A .
\]
This and the dual identity give both shears. Finally addition
of the coordinate flags of $A$ cancels the reversed terms.
Thus $A+D=Z$, proving \eqref{eq:subsystem}.
\end{proof}

In the interpolation notation of \eqref{centerinterp}, put
\[
 S(X)=\|\mathcal I_{\mathbb P^1(\mathbb F_P)}(L_X;\infty)\|.
\]
Call the equality $S(X)=(P-1)\|L_X(\infty)\|$ condition $(*)$.
Here evaluation uses the limiting filtration at the specified node.
We seek a dense set $\mathcal D\subset\R_{>0}$ and systems
$P_t$ such that $\{X\}\cup\{P_t:t\in\mathcal D\}$ is pairwise
compatible and
\begin{align*}
 &P_t\ \text{satisfying }(*),\qquad
 S(tX)=d((P+1)t L_X(\infty),2L_{P_t}(\infty)),\\
 &tX\le P_t\le PtX,\qquad
 P_s\le P_t\le P P_s\quad(0<s<t<Ps).
\end{align*}
Proposition~\ref{res:absbounds} gives $tX\le P_t\le PtX$ from
the first line. We first deduce the measure and generation properties
from such a family.
Section~\ref{split:invariant} proves the finite existence
assertion stated at the end of this section, using
Proposition~\ref{res:absplane}. Its iteration produces the
family in a degeneration. Section~\ref{split:lift} uses
Proposition~\ref{res:abslift} to construct choices after an
embedding, and generation then gives descent.

\paragraph{Recovering the original coordinate.}
Fix $l\in\mathcal D\cap(1,P)$ and put $P_0^*=P_l$.
On $\mathcal D\cup\{0,Pl\}$ set $A_0=P_0^*$ and
\[
 Q_t=\begin{cases}
 A_0 & 0\le t\le l,\\
 P_t & l<t<Pl,\\
 PA_0 & t\ge Pl .
 \end{cases}
\]
For $l<s<t<Pl$ we have $t<Ps$, so $Q_s\le Q_t$.
Comparison with $P_l$ gives monotonicity across both ends.
For $R=Q_t$ we have $A_0\le R\le PA_0$,
and all three systems satisfy $(*)$. Apply
\eqref{eq:choiceupper} with $Y=R,Q=PA_0$. This gives
\[
 (P-1)^2(R,R)\le (P+1)^2(R,R)-4P(P+1)(R,A_0)+4P^2(A_0,A_0),
\]
Equivalently,
\[
 0\ge (P+1)(R,A_0)-(R,R)-P(A_0,A_0)
       =(R-A_0,PA_0-R)\ge0 ,
\]
where the last inequality uses compatibility of the differences
as verified below.

For $s\le t$, write $PA_0-Q_s=(Q_t-Q_s)+(PA_0-Q_t)$.
Nonnegativity gives $(Q_s-A_0,Q_t-Q_s)=0$. Thus
\[
 Q_t=A_0+(P-1)E_t,\qquad
 E_s\le E_t,\qquad(E_s,E_t)=(E_s,E_s)\quad(s\le t).
\]
All the differences here remain compatible with $X$ and with
one another.
Indeed at any coordinate the vector flag for
$B-A$, $A\le B$, is the sum of the vector flag for $B$ and
the opposite coordinate flag for $A$, by cancellation.

The same formula with the roles reversed gives the covector
flag.
Thus any coordinate line compatible with both systems
is compatible with their difference.
Apply this twice for
two differences.
These formulas also show that the order
passes to limits of compatible pairs, since the summand and
its coordinate opposite converge and the system identities
are closed.

Take right limits along the dense set. For $s\le t$ the
squared distance at the first vector coordinate and at its
opposite is
\[
 (E_t,E_t)+(E_s,E_s)-2(E_s,E_t)=(E_t,E_t)-(E_s,E_s).
\]
The increasing bounded function $(E_t,E_t)$ has right limits,
so both coordinates are Cauchy from the right. We retain the
original $A_0$ even if $E_{l+}\ne0$.

Let $E_t$ now denote the right limit. Since $E_t=0$ for $t<l$
and $E_t=A_0$ for $t\ge Pl$, the right-continuous distribution
function $(E_t,E_t)$ defines a finite Stieltjes measure $n$
supported on $[l,Pl]$. For $s<t$,
\[
 n((s,t])=(E_t-E_s,E_t-E_s),\qquad
 n(\{l\})=(E_l,E_l).
\]
The second identity includes a possible jump at $l$.
Subtracting nested terms by compatible summands gives mutually
orthogonal increments on disjoint intervals.

For $l=t_0<\cdots<t_k=Pl$ put $D_0=E_l$ and
$D_j=E_{t_j}-E_{t_{j-1}}$ for $1\le j\le k$. For a
nonnegative step function with value $f_0$ at $l$ and
$f_j$ on $(t_{j-1},t_j]$ set
\[
 Jf=\sum_{j=0}^k f_jD_j,\qquad
 (Jf,Jg)=\sum_{j=0}^k f_jg_j(D_j,D_j)=\int fg\dd n.
\]
Refinement leaves $Jf$ unchanged by cancellation. These steps
are dense in the nonnegative $L^2(n)$ cone since their intervals
generate the Borel sets and $n$ is finite. Thus $J$ extends
isometrically and additively to that cone. In particular
$f\le g$ almost everywhere gives $Jg=Jf+J(g-f)$.
To see that completion gives systems, take the limits
at the first coordinate and its opposite, which are Cauchy
with identical distances.

Transport them by the linear action.
Every choice of transport gives the same result by continuity,
and the defining equalities and compatibility pass to the limit.
In particular $J1=A_0$ and $J\one_{(-\infty,t]}=E_t$ for the
right-continuous version.

Put
$h_t(u)=1+(P-1)\one_{u\le t}$.
Thus $Jh_t$ is the right
limit of $Q_s$ as $s\downarrow t$.
On the dense set we have
$\min(s,Pl)X\le Q_s$, and $Q_s\le PsX$ for $s\ge l$.
Indeed the constant end values satisfy these inequalities by
$lX\le A_0\le PlX$.
Passing to right limits gives, including
both endpoints,
\[
 tX\le Jh_t\quad(0\le t\le Pl),\qquad
 Jh_t\le PtX\quad(t\ge l).
\]

To recover $X$ from the coordinate $u$, we prove
$A=J(u^{-1})=X$, with $J1=A_0=P_l$.
By Lemma~\ref{res:abssub},
\[
 N(X,A;A)\le\tfrac12((X,A)-(A,A))\quad\Longrightarrow\quad A\le X,
 \]
where
\[
 N(X,A;Y)=-[L_Y(1),L_X(0)\boxplus L_A(\infty)] .
\]
The bracket defines $N$ for any three systems. It is
subadditive in $Y$ under compatible addition. For the
following bound take $X,A,Y$ mutually compatible and a common
summand $R$ of $X,A$ compatible also with $Y$. Then
\[
 N(X,A;Y)-\tfrac12((X,Y)-(A,Y))\le(A-R,Y).
\]
Indeed in the basis $0,\infty$ the common terms $L_R(0)$
and $L_R(\infty)$ cancel by Lemma~\ref{res:sabsTrans}, giving
\[
 L_X(0)\boxplus L_A(\infty)
 =L_{X-R}(0)\boxplus L_{A-R}(\infty).
\]
Apply \eqref{eq:superpair} with $L_Y(1)$ and then
Lemma~\ref{res:sabsPlanePair}. This bounds $N$ by
$((X-R,Y)+(A-R,Y))/2$. No regrouping with the third
direction is required.

On a cell $(t-\delta,t]$ of a partition of the support take
$R=J(h_t/(Pt))$. Then $R\le X$ by the upper bound for $Jh_t$,
and $R\le A$ since
\[
 \frac{h_t(u)}{Pt}=
 \begin{cases}1/t& u\le t,\\1/(Pt)&u>t\end{cases}
 \ \le\ 1/u\qquad(l\le u\le Pl,\ t\ge l).
\]
For $Y=Jg$ supported on the
cell, $g\ge0$, the right side is
\[
 \int (u^{-1}-t^{-1})g(u)\dd n(u)
 \le \delta l^{-2}\int g\dd n.
\]
For a partition of mesh $\le\delta$ include $l$ in the first
cell. Take $g(u)=u^{-1}$ on each cell and zero elsewhere.
Subadditivity of $N$ and additivity of the remaining pairings
give
\[
 N(X,A;A)-\tfrac12((X,A)-(A,A))
 \le\delta l^{-2}\int u^{-1}\dd n(u).
\]
Letting $\delta\downarrow0$ gives $A\le X$.

Conversely, for $s=t-\delta>0$, the inequality $sX\le Jh_s$
gives on this cell
\[
 0\le (X-A,Jg)\le \int(s^{-1}-u^{-1})g(u)\dd n(u).
\]
Use half-open cells with first left endpoint strictly below
$l$ and mesh $\le\delta<l/2$. Since $s\ge l/2$, summing
with $g$ the respective cell indicators gives
\[
 0\le(X-A,J1)\le 2\delta l^{-2}n([l,Pl]).
\]
Let $\delta\downarrow0$. Since $(l/2)X\le Jh_{l/2}=J1$,
\[
 0\le (l/2)(X-A,X-A)\le(l/2)(X-A,X)\le (X-A,J1)=0.
\]
Hence $X=A$.

Now set
\[
 \pi(u)=\begin{cases}u&u<P,\\u/P&u\ge P,\end{cases}
 \quad X_\gamma=J\big(u^{-1}\gamma(\pi(u))\big),\qquad
 m=\pi_*(u^{-2}n).
\]
It follows that $X_1=X$ and
$(X_\gamma,X_{\gamma'})=\int\gamma\gamma'\dd m$.
For $\gamma(y)=y\one_I(y)$ the pullback has values $1,1/P$
on the two pieces of $\pi^{-1}I$ separated by $P$, zero elsewhere.
The restriction of $(*)$ to orthogonal summands of $J1$ and
its invariance under multiplication by powers of $P$ give
$(*)$ for $X_\gamma$ by \eqref{eq:summandtest} and the orthogonal addition argument below.

This explains
both the factor $y$ and the use of a single multiplicative
period in the interpolation argument.

\subsection{Equality for the full line implies reproduction}
We derive a consequence of $(*)$ before identifying the measure.
The variational calculation in Section~\ref{sec:node} requires
only the rank lattice here. For every test $\xi$,
\begin{equation}\label{eq:localceiling}
 \ell_v(z,\xi)\le[z,\xi(v)] .
\end{equation}
For an integral datum and an indicator test, filter the intersection
$J_{2R}b\cap A_v$ by its first possible nonzero coefficient.
The image of the quotient at index $i$ is contained in
$b(v)\cap z_{R-i}$ by saturation.

Summing the ranks and
subtracting $Rr_b$ gives the bound.
More generally, for bounded real weights filter
$J_n b\cap T_n(z)_a$ by the number of initial zero coefficients.
By the truncation identity in Lemma~\ref{res:sitjet}, the
$i$th successive quotient maps injectively in rank into
$b(v)\cap z_{a-i}$. Thus
\[
 r(J_n b\cap T_n(z)_a)\le\sum_{i=0}^{n-1}r(b(v)\cap z_{a-i}).
\]
For $z=0$ equality holds, since only an initial block must
vanish. Subtract that equality and integrate in $a$. Each
summand on the right contributes $[z,\one_{b(v)}]$ by the
change of variable $a\mapsto a-i$. Division by $n$ and
\eqref{eq:longjets} give \eqref{eq:localceiling}.
For $b$ the full step all the coefficient spaces are unrestricted
and equality holds. Thus a finite flag, written as a constant
plus a nonnegative linear combination of nested indicators,
satisfies the same inequality. Passage through Frobenius levels
and continuity remove the finiteness and boundedness assumptions.

\begin{lemma}[Opposite data at two nodes]
Let\label{res:sabsOpp} $A,B$ be opposite flags at distinct nodes $i,j$.
Their interpolant has norm zero. For every test $\xi$ of
finite functional value,
\[
 \ell_i(A,\xi)+\ell_j(B,\xi)\le D(\xi).
\]
\end{lemma}
\begin{proof}
Put the nodes
at zero and infinity and take integral data of common radius
$R$.
For a polynomial of degree $<e$ the coefficient at $i$
must lie in $A_{R-i}\cap B_{R-e+1+i}$.

Its rank is the mass of
the event $R-i\le U$, $R-e+1+i\le V$ in the joint rank law.
Summing over $i$ gives $\mathbb E(e-2R+U+V)_+$, since the
bounds $0\le i<e$ are automatic.
The output law is therefore
the law of $U+V$, by taking successive differences.

For the original opposite flags the joint law is $(u,-u)$,
since the second moment of the sum is zero. Apply the integral
calculation to $qD_f A,qD_f B$ from \eqref{eq:frobinterp},
where $q=P^f$. With $w=\max(-f,\min(f,u))$ the integral
output weight has law
\[
 \lfloor qw\rfloor+\lfloor-qw\rfloor\in\{-1,0\}.
\]
Its normalized norm is at most $1/q$. Passing to the limit
proves the claim. In particular the sum of these two local
pairings is at most $D(\xi)$ for every test of finite
functional value.
\end{proof}

\begin{lemma}[Reproduction on triples]
Assume\label{res:sabsTriple} $(*)$ for $X$. Let $W$ interpolate $L_X(v)$ at all
$P+1$ nodes and let $W_T$ interpolate the same data on a
triple $T$. Then
\[
 W_T=W/(P-1),\qquad W_T(v)=L_X(v)\quad(v\in\mathbf P^1(\mathbb F_P)).
\]
\end{lemma}
\begin{proof}
Write $a=\|L_X(s)\|$, independent of $s$. For any distinct
$i,j$, Lemma~\ref{res:sabsOpp} and \eqref{eq:localceiling} give
\[
 \|W\|^2=\Phi(W)
 \le\sum_{v\ne i,j}\ell_v(L_X(v),W)
 \le(P-1)a\|W\|.
\]
Under $(*)$ all inequalities are equalities. For $a>0$ put
$\xi=W/(P-1)$, so $\|\xi\|=a$. For each $v$ choose $i,j\ne v$
distinct. Equality in the sum forces
\[
 a^2=\ell_v(L_X(v),\xi)=[L_X(v),\xi(v)],
 \qquad d(L_X(v),\xi(v))^2=2a^2-2a^2=0 .
\]
Equality in the first inequality, by homogeneity in the test,
gives
\[
 D(\xi)=\ell_i(L_X(i),\xi)+\ell_j(L_X(j),\xi)=2a^2.
\]
Thus $\Phi_T(\xi)=3a^2-2a^2=a^2$ for any triple $T$.
The same pair bound gives
$\|W_T\|\le a$ for its interpolant, whence
\[
 a^2\le[\xi,W_T]\le a\|W_T\|\le a^2 .
\]
Thus $W_T=\xi$. This proves reproduction on the whole rational
line for the three-node data. The case $a=0$ is immediate.
\end{proof}

\paragraph{Addition of tests.}
Write $\Phi_z(\xi)=L_z(\xi)-D(\xi)$.
\begin{lemma}[Superadditivity of the variational functional]
For\label{res:absphi} any fixed data $z$ one has
\begin{equation}\label{eq:phiplus}
 \Phi_z(\xi\boxplus\eta)\ge\Phi_z(\xi)+\Phi_z(\eta)
\end{equation}
for $D(\xi),D(\eta)<\infty$.
\end{lemma}
\begin{proof}
For steps at a common level, the
right side of \eqref{eq:jetdeficit} is supermodular.
Indeed
the intersection of the two spaces at $E$ is the corresponding
space for the meet, and their sum is contained in the space
for the saturated join.

The rank correction is modular. At level $f$ put
$D^\circ(G_fb)=P^{-f}D_b$ and
$\Phi^\circ_z(b)=L_z(\one_b)-D^\circ(b)$, writing $b$ also
for its image in the common space. Passing to a common
Frobenius level and approximating the data gives
\[
 \Phi^\circ_z(b\vee c)+\Phi^\circ_z(b\wedge c)
 \ge\Phi^\circ_z(b)+\Phi^\circ_z(c).
\]
If the two terms on the right are finite, the degrees on the
left are finite by nonnegativity and boundedness of $L_z$ on
indicators.

For $D(b),D(c)<\infty$ choose representatives $b_j,c_j$
converging in step distance with $D^\circ(b_j)\to D(b)$,
$D^\circ(c_j)\to D(c)$. The meets and joins converge in step
distance. By lower semicontinuity of $D$ and continuity of $L_z$,
\[
 \begin{aligned}
 \Phi_z(\one_{b\vee c})+\Phi_z(\one_{b\wedge c})
 &\ge \limsup_j\big(\Phi^\circ_z(b_j\vee c_j)
                     +\Phi^\circ_z(b_j\wedge c_j)\big)\\
 &\ge \Phi_z(\one_b)+\Phi_z(\one_c).
 \end{aligned}
\]
In particular both new steps have finite relaxed degree.

For finite flags with weights in $\epsilon\Z$ use
$\Phi_z(\xi+t)=\Phi_z(\xi)+t\Phi_z(\one)$ to make all weights
nonnegative. We may then write each flag as $\epsilon$ times
a sum of nested indicators.

Merge the two
lists by insertion, replacing a consecutive pair $b,c$ by
$b\vee c,b\wedge c$ with the larger step first.
This works
because the two chains generate a distributive lattice.
On
each cell of their joint rank table it is ordinary sorting of
zeros and ones.

Hence the output is the step list of the sum, and each comparison
weakly increases the sum of the $\Phi_z$ values. This proves
\eqref{eq:phiplus} for these flags.

For $D(\xi)<\infty$ clip at $\pm H$, with $H$ a positive
integer. Divide $[-H,H]$ into intervals $I$ of length
$\epsilon=1/k$. For each choose $a_I$ in its interior with
\[
 D(\xi_{a_I})\le\epsilon^{-1}\int_I D(\xi_a)\dd a+\epsilon .
\]
Put
$\xi^{H,k}=-H+\epsilon\sum_I\one_{\xi_{a_I}}$
along this chain. At each weight the number of selected levels
below it differs from the corresponding interval length divided
by $\epsilon$ by at most one. Thus for the truncation $\xi^H$,
\[
 d(\xi^{H,k},\xi^H)\le k^{-1},\qquad
 D(\xi^{H,k})\le D(\xi)+2H/k .
\]
Apply the finite inequality also using $\eta^{H,k}$.
First let $k\to\infty$, then $H\to\infty$.
Continuity of addition and $L_z$ and lower semicontinuity of
$D$ give \eqref{eq:phiplus}.
\end{proof}

We also have, at distinct $a,b$ and arbitrary $c$,
\begin{equation}\label{eq:twotest}
 \ell_a(U,\eta)+\ell_b(V,\eta)-D(\eta)
 \le [\overline{U\boxplus V},\eta]
 \le [U\boxplus V,\eta(c)] .
\end{equation}
Indeed put $S=U\boxplus V$ and let $W$ interpolate the two data.
The coefficient count above, without opposition, gives
$\|W\|=\|S\|$ for integral data. For general data the two clipped,
rounded weights after division by $P^f$ converge in $L^2$ of
the joint rank law to the original weights. Their sums converge
there as well, giving the same norm identity.
The constant test $\bar S$ has degree zero. By \eqref{variational},
\[
 \|S\|^2=[U,S]+[V,S]\le[\bar S,W]\le\|S\|^2 .
\]
Hence $W=\bar S$. Apply \eqref{variational} again and use that
evaluation at $c$ preserves norms and contracts distance.

\begin{proposition}[Bounds for a single parameter]
Let\label{res:absbounds} $X,B$ be compatible systems over an algebraically closed
field of characteristic $P$. If
\[
 B\text{ satisfies }(*),\qquad S(X)=
 d((P+1)L_X(\infty),2L_B(\infty))
\]
then $X\le B\le PX$.
\end{proposition}
\begin{proof}
Frobenius fixes every rational node. First replace the list
$(L_Y(v))_v$ by any list $(u_v)_v$ with $P^j u_v$ integral
for some common $j$. For $q=P^f$, $f\ge j$, interpolation of
$(Pu_v)_v$ at level $f$ and of $(u_v)_v$ at level $f+1$
uses the same data $(Pq u_v)_v$. The divisors of the outputs
are $q$ and $Pq$ respectively. Approximate the original list
by such lists by clipping and rounding. The interpolation
distance is bounded by the sum of the input distances, so
\[
 S(PY)=P S(Y),\qquad
 Y\text{ satisfies }(*)\ \Longleftrightarrow\
 PY\text{ satisfies }(*).
\]

Write $n=P+1$, $\alpha=1-2/n$. We treat together
\[
 (Y,\beta)=(B,2/n),\qquad (Y,\beta)=(B/P,2P/n).
\]
In both cases $S(\beta Y)=0$.
Since $\beta Y=2B/n$ in both cases, it suffices to show
$S((2P/n)B)=0$. Use reproduction for $B$ and
\eqref{centerinterp} with zero auxiliary data. At common
weight $\omega\in[1,P]$ on the full line
the gap is $|n\omega-2P|$, by the two maps $T^q,T^{qP}$
in \eqref{score}.

The maps fix the rational nodes with contact orders $q,qP$.
Their limiting scores are $2P-n\omega$ and $n\omega-2P$.
Since two distinct maps have nonpositive sum of scores,
the gap formula follows away from the common zero and there
by continuity. Taking $\omega=2P/n$ gives
$S(2B/n)=P^{-1}S((2P/n)B)=0$.

Set $x_v=L_X(v)$, $y_v=L_Y(v)$, $z_v=\beta y_v$ and write
\[
 m=\|y_v\|,\quad f=\|x_v\|^2,\quad t=[x_v,y_v],\quad
 d^2=f+\beta^2m^2-2\beta t .
\]
These numbers are independent of $v$. By reproduction there
is a test $w$ of norm $m$ with $w(v)=y_v$,
$\ell_v(y_v,w)=m^2$, $D(w)=2m^2$. Let $\varphi$ be the
interpolant of $x$ divided by $n$. Its norm is $d$ by the
assumed equality, since $n\beta y_\infty=2L_B(\infty)$.
The interpolant of $z$ has norm zero. By \eqref{variational}
and \eqref{eq:jetmixed},
\[
 \Phi_z(\varphi)\le0,\qquad
 \ell_v(x_v,\varphi)-\ell_v(z_v,\varphi)
 \le d(x_v,z_v)\|\varphi\|=d^2.
\]
Consequently
\[
 nd^2=\Phi_x(\varphi)\le\Phi_z(\varphi)+nd^2\le nd^2.
\]

Thus $\Phi_z(\varphi)=0$, and each local difference attains
$d^2$. For this difference and $\zeta=\varphi$ the radicand
in \eqref{eq:jetresidual} is $d^2+d^2-2d^2=0$, whence
\begin{equation}\label{eq:maxslope}
 \ell_v(x_v,\eta)-\ell_v(z_v,\eta)\ge[\varphi,\eta].
\end{equation}

Let $z_v(h)$ be the point at fraction $h$ from $z_v$ to $x_v$.
Its interpolant is $nh\varphi$ for $0<h\le1$. Indeed the
norm is at most $nhd$ by the distance bound from $z$, and
concavity in the datum gives $\Phi_{z(h)}(\varphi)\ge nhd^2$.
Thus for its interpolant $W_h$,
\[
 d(W_h,nh\varphi)^2
 \le (nhd)^2+(nhd)^2-2nh\Phi_{z(h)}(\varphi)\le0.
\]
Testing with $w$ and using the Lipschitz inequality at $y_v$ gives
\[
 nh[\varphi,w]\ge(n-2)m^2-m\sum_v d(y_v,z_v(h)).
\]
For $m>0$ use the squared distance inequality
\[
 d(y_v,z_v(h))^2\le
 \alpha^2m^2+h\{m^2+f-2t-\alpha^2m^2-d^2\}+h^2d^2 .
\]
Taking the tangent bound for the square root at $\alpha^2m^2$,
dividing by $nh$ and letting $h\downarrow0$ gives
\[
 [\varphi,w]\ge
 \frac{\alpha^2m^2+d^2-(m^2+f-2t)}{2\alpha}
 =\frac{1-\beta}{\alpha}(t-\beta m^2).
\]
For $m=0$ this holds directly.

When $\beta>1$, \eqref{eq:maxslope} and the Lipschitz
inequality give
$\ell_a(x_a,w)\ge\beta m^2-t+(2-\beta)m^2=2m^2-t$.
By \eqref{eq:twotest},
\[
 [y_c,x_a\boxplus y_b]\ge m^2-t\qquad(a\ne b).
\]
Thus \eqref{eq:subsystem} gives $B/P\le X$.

When $\beta<1$, concavity from zero and the local ceiling
give $\ell_v(z_v,w)=\beta m^2$. Applying
\eqref{eq:jetresidual} with base zero and test $\beta w$
gives $\ell_v(z_v,\eta)\ge\beta[w,\eta]$, also with $\beta$
replaced by one. Taking $\eta=w$ in \eqref{eq:maxslope}
and using the ceiling at $x_v$ now gives
$[\varphi,w]=t-\beta m^2$. Put $\eta=\varphi\boxplus\beta w$.
In the common apartment of $\varphi,w$,
\[
 [w,\eta]=[\varphi,w]+\beta m^2=t,\qquad
 \|\eta\|^2=d^2+2\beta(t-\beta m^2)+\beta^2m^2=f .
\]
The two local lower bounds therefore give
\[
 f=[\varphi,\eta]+\beta[w,\eta]\le\ell_v(x_v,\eta)
 \le[x_v,\eta(v)]\le f .
\]
Consequently $\eta(v)=x_v$. The test $\eta$ has finite degree
by Lemma~\ref{res:absphi}. Since $n\beta=2$,
\[
 \Phi_z(\eta)\ge\Phi_z(\varphi)+\beta\Phi_z(w)
 =\beta(n\beta-2)m^2=0,\qquad
 D(\eta)\le\sum_v[z_v,x_v]=2t .
\]
Finally
\[
 [x_c,y_a\boxplus x_b]\ge
 \ell_a(y_a,\eta)+\ell_b(x_b,\eta)-D(\eta)
 \ge t+f-2t=f-t .
\]
Apply Lemma~\ref{res:abssub} to obtain $X\le B$.
\end{proof}

\paragraph{Tests for a summand.}
Write $Z_a=L_Z(a)$ in this paragraph and put $n=P+1$.
\begin{lemma}[Test for a summand]
Suppose\label{res:abstest} $R$ satisfies $(*)$. For $c\ge0$ and $G\le cR$
there exists a test $\eta$ of finite degree such that
\begin{equation}\label{eq:summandtest}
 \eta(a)=G_a,\qquad D(\eta)=(R,G),\qquad
 \Phi_Z(\eta)=(n-2)(R,G)/2-nN(Z,R;G)
\end{equation}
for every node $a$ and every $Z$ compatible with $R$.
Here $\Phi_Z$ uses all $n$ centered directions of $Z$.
\end{lemma}
\begin{proof}
First suppose that $a,b,u$ are distinct and that a test $\eta$
satisfies
\[
 \ell_a(R_a,\eta)+\ell_b(R_b,\eta)=D(\eta),\qquad
 \ell_u(G_u,\eta)=\|\eta\|^2=\|G_u\|^2.
\]
For any $z$ in the parallel set of $R_a,R_b$,
\begin{equation}\label{eq:framepair}
 [\bar z,\eta]=[z,G_u],\qquad
 \ell_a(z,\eta)=\ell_a(R_a,\eta)+[z\boxplus R_b,G_u].
\end{equation}
Indeed interpolation of $R_a,R_b,hz$ at $a,b,u$ has norm
at most $h\|z\|$ for $h>0$ by the opposite pair bound.
The constant test $\overline{hz}$ attains its square by
parallelism, so the interpolant equals $\overline{hz}$.
Consequently
\[
 h[\bar z,\eta]\ge\ell_u(hz,\eta)
 \ge\|G_u\|^2-\|G_u\|d(G_u,hz)
 \ge h[G_u,z]-h^2\|z\|^2/2 .
\]

Let $h$ tend to zero and use evaluation at $u$ for the reverse
bound, since $\eta(u)=G_u$ by \eqref{eq:localceiling} and
equality in Cauchy's inequality. Put $z'=z\boxplus R_b$.
Then $z'\boxplus R_a=z$ and $z'$ is in the same parallel set.
By \eqref{eq:jetincrement} and \eqref{eq:twotest},
\[
 \begin{aligned}
 [z',G_u]=[\overline{z'},\eta]
 &\le\ell_a(z,\eta)-\ell_a(R_a,\eta)\\
 &=\ell_a(z,\eta)+\ell_b(R_b,\eta)-D(\eta)
 \le [z',G_u].
 \end{aligned}
\]

For $G\le R$ write $R=G+B$. Take $w$ as in the reproduction
argument for $R$ and put $\eta_e=w\boxplus\overline{B_e}$.
It has finite degree by Lemma~\ref{res:absphi}.
Choose $b,u$ so that $e,b,u$ are distinct. Apply
\eqref{eq:framepair} to $w$, with $G$ there equal to $R$,
using compatibility of $B$ with $R$. This gives
\[
 [w,\overline{B_e}]=[B_e,R_u]=-(R,B)/2,\qquad
 \|\eta_e\|^2=\tfrac12(R,R)-(R,B)+\tfrac12(B,B)=\tfrac12(G,G).
\]
For $a,e,u$ distinct, use
\eqref{eq:phiplus} for the three data $R_a,R_e,G_u$.
Since $G_u=R_u\boxplus B_e$, \eqref{eq:jetincrement} gives
$\ell_u(G_u,w)\ge (R,G)/2$. Therefore
\begin{align*}
 &\ell_a(R_a,\eta_e)+\ell_e(R_e,\eta_e)
       +\ell_u(G_u,\eta_e)-D(\eta_e)\\
 &\hspace{1cm}\ge (R,G)/2+[R_a,B_e]+[R_e,B_e]+[G_u,B_e]
 =(G,G)/2 .
\end{align*}
The opposite pair bound and the local ceiling force equality
in both hypotheses of \eqref{eq:framepair}. Hence
\[
 [\eta_e,\overline{B_a}]=-\tfrac12(G,B),\qquad
 [\eta_e,w]\ge [w,w]+[\overline{B_e},w]=\tfrac12(R,G).
\]
By superadditivity again,
\[
 [\eta_e,\eta_a]\ge\tfrac12(R-B,G)=\tfrac12(G,G)
 =\|\eta_e\|\|\eta_a\|,
\]
so $\eta_e=\eta_a$.

We now have the two hypotheses for every ordered triple.
With $z=G_a$ in \eqref{eq:framepair}, the last term is
$[B_b,G_u]=-(B,G)/2$.
It follows that
$\ell_a(R_a,\eta_e)=(R,G)/2$ and $D(\eta_e)=(R,G)$.
For $z=Z_a$ the hypothesis of \eqref{eq:framepair} follows
from compatibility of $Z$ with $R$ in the basis $d_a,d_b$.

The last bracket there equals $-N(Z,R;G)$ by projective
transitivity on ordered triples.
Thus summing gives
\eqref{eq:summandtest} without a further condition on $Z,G$.
For $G\le cR$ with $c>0$ multiply the test for $G/c$ by $c$.
For $c=0$ take zero.
\end{proof}

Suppose $R=G+B$ satisfies $(*)$ and $(B,G)=0$.
In Lemma~\ref{res:abstest} take $Z=G$.
Since $N(G,R;G)=(B,G)/2=0$,
\[
 (n-2)\|\eta\|^2=\Phi_G(\eta)
 \le S(G)\|\eta\|\le(n-2)\|\eta\|^2,
\]
where the last inequality is the opposite pair bound.
Thus $G$ inherits $(*)$, as does $B$ by symmetry.

Conversely let $G,B$ be compatible orthogonal systems satisfying
$(*)$. Then $Z=G+B$ satisfies $(*)$. Take the tests $w_G,w_B$
given by \eqref{eq:summandtest} with the whole of each system
as its own summand. Evaluation at a common node is contractive
and preserves both individual norms. Thus
\[
 [w_G,w_B]\le [G_a,B_a]=0,\qquad
 \|w_G\boxplus w_B\|^2\le (Z,Z)/2 .
\]
Cancellation gives $2N(Z,G;G)=(B,G)=0$ and likewise for
$B$. By \eqref{eq:phiplus} and \eqref{eq:summandtest},
\[
 S(Z)\|w_G\boxplus w_B\|
 \ge \Phi_Z(w_G\boxplus w_B)
 \ge (n-2)(Z,Z)/2 .
\]
Together with the opposite pair bound this gives equality
in $(*)$, including the zero case. Induction and continuity
give the assertion for a convergent orthogonal sum.

\paragraph{Comparison at different parameters.}
Say that $Q$ is a choice for $Y$ if it is compatible with $Y$,
satisfies $(*)$ and $S(Y)=d(nY_\infty,2Q_\infty)$. The
vanishing $S(2Q/n)=0$ and the Lipschitz bound show that
\begin{equation}\label{eq:choiceupper}
 S(Y)^2\le n^2(Y,Y)/2-2n(Y,Q)+2(Q,Q)
\end{equation}
whenever $Q$ satisfies $(*)$ and is compatible with $Y$.
Equality holds for a choice.

\begin{lemma}[Comparison of compatible systems]
Let\label{res:absthreshold} $A,R$ be compatible systems satisfying $(*)$. Assume
that for every $s,t\in\Q_{\ge0}$ some choice for $sA+tR$
is compatible with both $A$ and $R$. Then
\begin{equation}\label{eq:threshold}
 \theta A\le R,\qquad P\theta>1\quad\Longrightarrow\quad A\le R.
\end{equation}
\end{lemma}
\begin{proof}
Cancellation in the plane and permutation of the nodes give
\[
 N(U+W,V+W;G)=N(U,V;G)=N(V,U;G)
\]
for mutually compatible $U,V,W$. Moreover,
\[
 N(U,W;G)\le N(U,V;G)+N(V,W;G).
\]
Indeed add $V$ to both arguments and apply superadditivity
of the pairing in the flat for the two fixed directions.
Also $2N(U,V;G)=(V-U,G)$ when $U\le V$ and $G$ is compatible
with both, by cancellation.
Differences inside a pairing
here and below denote differences of real numbers.

A compatible difference is compatible with every system
compatible with both terms, by its coordinate formula as
a sum with a reversed line.
In particular inequalities may
be added and composed in a mutually compatible family.
The order is closed there by \eqref{eq:subsystem} and
the preceding equality.

Take $G\le cR$ compatible with $A$. Substitution of $Z=2A/n$
in \eqref{eq:summandtest} gives, since $S(Z)=0$,
\[
 (n-2)(R,G)/2\le N(2A,nR;G).
\]
Multiply by $\theta$ and use the triangle inequality through
$2R$ to obtain
\[
 (n-2)\theta(R,G)/2
 \le (R,G)-\theta(A,G)+|2-n\theta|(R,G)/2 .
\]
Equivalently
$\theta(A,G)\le\max(\theta,2-P\theta)(R,G)$.

For $\theta\ge1$ the conclusion is immediate. Otherwise,
by closedness we may replace $\theta$ by
$\max\{t\in[0,1]\mid tA\le R\}$. If $\theta<1$, then
$2-P\theta<1$, so we may choose rationals
\[
 \max(\theta,2-P\theta)<\sigma<1,\qquad
 \sigma\theta<\tau<\theta .
\]
We show $\tau A\le\sigma R$. Put $H=\tau A-\sigma R$
as a formal difference and for small positive rational
$\epsilon$ take a choice $Q$ for
$Y=\epsilon\tau A+(1-\epsilon\sigma)R$ compatible with $A,R$.
We have $Y\le (1+\epsilon)R$ since $\tau A\le\theta A\le R$, and by
Proposition~\ref{res:absbounds},
\[
 0\le G=Q-Y\le PY\le P(1+\epsilon)R .
\]
The difference formula makes $G$ compatible with both $A$ and
$R$. The preceding bound on $\theta(A,G)$ therefore gives
\[
 (H,G)\le
 \left(\frac{\tau}{\theta}\max\{\theta,2-P\theta\}-\sigma\right)
 (R,G)\le0 .
\]
Subtract \eqref{eq:choiceupper} for $R$ from the equality
for $Y$ to obtain
\begin{align*}
 S(Y)^2-S(R)^2
 &\ge n^2\epsilon(H,R)+n^2\epsilon^2(H,H)/2
       -2n\epsilon(H,Q)\\
 &\ge n(n-2)\epsilon(H,R)
      +(n^2/2-2n)\epsilon^2(H,H).
\end{align*}

For the converse bound let $W_Y,W_R$ be the interpolants.
Write $b=d(W_Y,W_R)$ and $a=n d(Y_\infty,R_\infty)$.
Put $\Psi=\Phi_Y-\Phi_R$ on finite-degree tests.
Summing \eqref{eq:jetmixed} at the $n$ nodes gives
\[
 |\Psi(W_Y)-\Psi(W_R)|
 \le \sum_v d(Y_v,R_v)d(W_Y,W_R)=ab .
\]
Since $\Phi_R(W_Y)\le[W_R,W_Y]$, we get
\[
 S(Y)^2\le [W_R,W_Y]+(\Phi_Y-\Phi_R)(W_R)+ab .
\]
Substitute $2[W_R,W_Y]=S(R)^2+S(Y)^2-b^2$ and use
$2ab-b^2\le a^2$. By reproduction $W_R=(n-2)w$, where
$w$ is the test for $G=R$. Hence \eqref{eq:summandtest} gives
\[
 \Psi(W_R)=-n(n-2)N(Y,R;R),\qquad
 a^2=n^2\epsilon^2(H,H)/2 .
\]
Substituting yields
\[
 S(Y)^2-S(R)^2\le
 -2n(n-2)\epsilon N(\tau A,\sigma R;R)
 +n^2\epsilon^2(H,H)/2 .
\]
Here the common term $(1-\epsilon\sigma)R$ cancels in $N$.
Divide by $n(n-2)\epsilon$ and pass to zero. We get
$2N(\tau A,\sigma R;R)\le(\sigma R-\tau A,R)$.
Put $D=R-\tau A$. Adding $D$ to both arguments gives
\[
 2N(\sigma R+D,R;R)\le(\sigma R+D-R,R).
\]
By \eqref{eq:subsystem}, $R\le\sigma R+D$. Write
$\sigma R+D=R+C$ with a compatible summand $C$.
Since $R=\tau A+D$, cancellation of the $D$ coordinate lines
gives $\sigma R=\tau A+C$. Here $C$ is compatible with
$\tau A$ by the difference formula. Thus
$\min(1,\tau/\sigma)A\le R$, contradicting maximality since
$\min(1,\tau/\sigma)>\theta$. This proves \eqref{eq:threshold}.
\end{proof}

In a pairwise compatible family closed under rational
nonnegative combinations and containing a choice for each
member, take choices $P_s,P_t$ for $sX,tX$ at positive
rational $s<t<Ps$. Then
\[
 \frac{t}{Ps}P_s\le tX\le P_t,\qquad
 \frac{s}{t}P_t\le PsX\le P P_s .
\]
Both $t/(Ps)$ and $s/t$ exceed $1/P$. The systems $P_s,P_t$
and $P P_s$ belong to the family and satisfy $(*)$ by
Frobenius scaling. Applying Lemma~\ref{res:absthreshold} to
the two inequalities gives $P_s\le P_t\le P P_s$.

\subsection{Generating functions by interpolation}
To generate functions from the unit system, we apply Lemma~\ref{res:sabsTriple} and \eqref{centerinterp}.
The same interpolation operations will be needed in two systems at once.
\begin{proposition}[Simultaneous generation of functions]
In\label{res:absgen} one or two systems with the preceding decomposition, let
$\mathcal C$ be a closed set of flags or pairs of flags.
Assume $0\in\mathcal C$ and that $\mathcal C$ is stable under
positive dilation, addition and interpolation. In the paired
case all operations act componentwise with common parameters,
nodes and evaluation point.

If the directions $L_X(s)$ of the unit function belong to
$\mathcal C$ for every $s$, then $L_{X_\gamma}(s)\in\mathcal C$
for every $s$ and every bounded nonnegative measurable function $\gamma$.
\end{proposition}
\begin{proof}
We first determine a set of functions on the multiplicative
circle which the operations generate. For $h>0$ put
\[
 b_h(y)=yP^{\lceil\log_P(h/y)\rceil},\qquad
 g_h(y)=|(P+1)h-2b_h(y)|.
\]
Then the full-line interpolation of the directions $hL_X(v)$
at $s$ is $L_{X_{g_h}}(s)$.
To check this use
\eqref{centerinterp} on the orthogonal pieces
$y\one_I$, for which $(*)$ gives three-point reproduction
by Lemma~\ref{res:sabsTriple}.

Represent the multiplicative circle by $1\le y<P$. Take a
positive simple approximation $\sum_j\omega_j\one_{I_j}$ to
$h/y$ on a finite measurable partition, common to both measures
in the paired case. Since $h/P\le h/y\le h$, the uniform
error may be arbitrarily small. Put $A=X_{y\one_{I_j}}$.
For a sum $z$
of the remaining centered inputs at any one node,
\[
 [z,L_A(i)]\ge0\quad(i\in\mathbb P^1(\mathbb F_P))
\]
by superadditivity and the pairing formula for systems,
since $\int_{I_j\cap I_l}y^2\dd m=0$ for $l\ne j$.
For two distinct directions the sum of these pairings is
also at most zero by opposition.
For every step $z_t$ the
corresponding sum on $\one_{z_t}$ is nonpositive.

Indeed, writing $U=z_t$, put
\[
 b(t)=[\one_U,L_A(i)]+[\one_U,L_A(i')],\qquad i\ne i'.
\]
The layer integral gives
$\int b(t)\dd t=[z,L_A(i)]+[z,L_A(i')]=0$.
For unbounded $z$ first integrate over $[-B,B]$.
The scalar correction has zero pairing by centering, and
the truncations converge in distance as $B\to\infty$.
Since $b\le0$, it vanishes almost everywhere and hence
everywhere by left continuity.
These are exactly the hypotheses
on the remaining data in \eqref{centerinterp}.

We may now
remove one piece at a time.
The output directions for
different pieces are parallel to one another's opposite
pairs by the same zero pairings, so the resulting sums can
be regrouped.
This proves the reduction to one piece for
the still undetermined measure $m$.

On a piece with common coefficient $\omega$ relative to
$y\one_I$ take the full set of rational points including infinity
in \eqref{score}.
At infinity use contact in the reciprocal
chart, as in the rank-two calculation there.
Choose $k\in\Z$
so that $P^{k-1}\le\omega\le P^k$.
At stage $q=P^r$ take $A_v=2\lfloor q\omega/2\rfloor$
at all $P+1$ nodes. The maps
\[
 X^{qP^{k-1}},\qquad X^{qP^k}
\]
are defined for large $r$, fix every rational point and have
contact orders equal to their degrees there.
For a power map of degree $D$ the score divided by $q$ is
\[
 (P+1)\bigl(2\min(\omega,D/q)-\omega\bigr)-2D/q+O_P(q^{-1}).
\]
The error is at most $2(P+1)/q$ since
$t\mapsto 2\min(t,D/q)-t$ is $1$-Lipschitz.
Writing $c=2P^k-(P+1)\omega$, the two limits are
$c$ and $-c$, respectively.
For distinct maps of degrees $D,D'$ the determinant of their
homogeneous pairs is a nonzero form of degree $D+D'$.
At every node, including infinity, its vanishing order is at least
$\min(m_v,m'_v)\ge m_v+m'_v-A_v$. Summing shows that the
two scores have nonpositive sum. Hence if one limiting score
is positive, the corresponding map uniquely maximizes the
score for all large $r$. Its value at $s$ is $s$.

When $c=0$ both scores are $O_P(1)$. The determinant bound
against the first map gives the same upper bound for every
other score, so the normalized maximum tends to zero.
Consequently the coefficient on a single piece is
\[
 G(\omega)=|2P^k-(P+1)\omega|
 \qquad(P^{k-1}\le\omega\le P^k).
\]
The adjacent formulas agree at the common endpoint, so $G$
is $(P+1)$-Lipschitz. Since $yG(h/y)=g_h(y)$,
\[
 \left\|y\sum_jG(\omega_j)\one_{I_j}-g_h\right\|_\infty
 \le P(P+1)\left\|\sum_j\omega_j\one_{I_j}-h/y\right\|_\infty .
\]
The pairing formula and Lemma~\ref{lem:evlip} give convergence
of outputs and inputs for both finite measures, including at atoms.

Abbreviate $L_{X_f}(s)$ to $L_f(s)$.
For $s\ne t$ write
$A_{s,t}(f-g)=L_f(s)\boxplus L_g(t)$, $f,g\ge0$.
This is well defined and additive for signed functions in a
fixed pair of directions.
Indeed $L_b(s)$ and $L_b(t)$ are
opposites for every $b$, and compatibility puts all the
directions for this pair in the parallel sets of these lines.

By Lemma~\ref{res:sabsTrans}, adding the same nonnegative
function to $f$ and $g$ therefore cancels. If $f-g=f'-g'$,
adding $g'$ to both entries of the first representation and
$g$ to both entries of the second makes them identical.
The commuting translations give
\[
 A_{s,t}(a)\boxplus A_{s,t}(b)=A_{s,t}(a+b),\qquad
 d(A_{s,t}(a),A_{s,t}(b))^2
 =\|A_{s,t}(a-b)\|^2=\tfrac12\int(a-b)^2\dd m ,
\]
where we used the pairing formula for the last equality.
For three distinct directions $s,t,u$ we have
\[
 \tfrac12\big(A_{s,t}(a)\boxplus A_{s,u}(a)\big)
       =L_{a_+}(s).
\]
In fact write $a=a_+-a_-$ and translate the two summands
along the opposite pair $L_{a_-}(t),L_{a_-}(u)$. The common
point $L_{a_+}(s)$ is in their parallel set since its two
pairings vanish by disjointness. The translations cancel at
the midpoint.

The signed functions for which all $A_{s,t}$ belong to the
closed set thus form a vector lattice containing $1$ and
all $g_h$.
Indeed negation exchanges $s,t$, and the preceding midpoint
gives the positive part. Thus
\[
 a\vee b=b+(a-b)_+,\qquad a\wedge b=a-(a-b)_+
\]
are available. The distance formula gives closure under $L^2$
convergence to bounded functions, using the sum of the two
measures in the paired case.

Each $g_h$ is continuous on the circle, since at a jump
\[
 |(P+1)h-2h|=|(P+1)h-2Ph|=(P-1)h.
\]
The maximum occurs precisely in the class of $h$, so the
functions separate points.

For a continuous target $f$ and points $x,y$, take an affine
function of a separating $g_h$ agreeing with $f$ at $x,y$.
Compactness gives a finite maximum $u_x$ over choices of $y$
with $u_x(x)=f(x)$ and $u_x>f-\epsilon$ everywhere.
A second finite subcover gives
\[
 f-\epsilon<\min_{1\le j\le r}u_{x_j}<f+\epsilon .
\]
Regularity of the finite Borel measure gives density in $L^2$,
including at atoms. Explicitly, approximate an indicator from
inside by a closed set and from outside by an open set with
arbitrarily small difference in measure, then interpolate
continuously between the two. Apply this first to simple
functions, using the sum measure in the paired case.
For $\gamma\ge0$ the resulting limit $A_{s,t}(\gamma)$
is precisely $L_\gamma(s)$.
\end{proof}

\paragraph{Recovering single directions.}
\begin{lemma}[Recovery from a tail of coordinates]
Let\label{res:sabsTail} $\mathcal C$ satisfy the closure assumptions of
Proposition~\ref{res:absgen}. Fix a nonzero $d_0$ and a tail
beyond its support. Suppose $\mathcal C$ contains
$F(c d_0+d)$ and $H(\phi)$ for all $c\in\mathbb F_P$ and all
nonzero $d,\phi$ supported in the tail. Then
$F_\gamma(d_0)\in\mathcal C$ for every bounded nonnegative
measurable $\gamma$. If all unit flags belong to $\mathcal C$,
then so do all $F_\gamma(d),H_\gamma(\phi)$.
\end{lemma}
\begin{proof}
For a basis vector $e_i$ in the tail take $a=c d_0+e_i$ and
$\lambda=e_i^*$.

For any $m>i$ in that tail the plane with
basis $a,e_m$ and dual coordinates $\lambda,e_m^*$ has all
the required unit directions.
Indeed the line data are
$a+s e_m,e_m$ and the annihilators are
$s\lambda-e_m^*,\lambda$.

Apply Proposition~\ref{res:absgen} in these coordinates.
More precisely, extend the displayed vectors and covectors
to a basis and its dual by choosing a basis of
$\ker\lambda\cap\ker e_m^*$ in a finite coordinate space
containing their supports. Pull $\mathcal C$ back by this
basis change, simultaneously in both components. The pullback
has the same closure properties by equivariance, and contains
the standard plane directions since the given flags occur in
their defining half sums. Transporting back gives at zero and
infinity the flags
\[
 \tfrac12(F_\gamma(a)\boxplus H_\gamma(e_m^*)),\qquad
 \tfrac12(F_\gamma(e_m)\boxplus H_\gamma(\lambda)).
\]
Average in the common coordinate flat over $n$ different $m$.
For either family of varying summands $z_m$, orthogonality gives
\[
 \left\|n^{-1}\mathop{\boxplus}_m z_m\right\|^2
 =n^{-2}\sum_m\|z_m\|^2=O(n^{-1}).
\]
Dilation by two and passage to the limit give $F_\gamma(a)$
and $H_\gamma(\lambda)$. Finally
\[
 F_\gamma(d_0)=
 \big(F_\gamma(d_0+e_i)\boxplus F_\gamma(e_i)\big)
             \boxplus H_\gamma(e_i^*)
\]
Indeed the shear replaces the parenthesized sum by
$F_\gamma(d_0)\boxplus F_\gamma(e_i)$.
Since $e_i^*(d_0)=0$, the first summand belongs to the parallel
set of $F_\gamma(e_i),H_\gamma(e_i^*)$. Their translations
cancel by Lemma~\ref{res:sabsTrans}.

This proves
the asserted generation from tail data. If the set contains
all unit flags, the same argument with any prescribed finite
dual pair $a,\lambda$ and fresh $e_m$ gives both flags of that
pair. In particular the construction passes through a closed
relation between two systems. It uses only operations common
to the two components.
\end{proof}

\paragraph{Passage between coefficient spaces.}
Use normalized complete rank lattices on all finite lists of
coordinates over the same algebraically closed field. The linear
group of the digit variables acts on these lattices preserving
ranks and commuting with the scalar matrix operations. We call
an equivariant family $D$ of order preserving maps a degeneration
if it preserves ranks, full spaces and external direct sums and
\[
 T(DA)\subset D(TA),\qquad D(T^{-1}B)\subset T^{-1}(DB)
\]
for every scalar matrix $T$.
An embedding preserves these operations and both lattice
operations exactly. For a degeneration,
\[
 D(A\cap B)\subseteq DA\cap DB
 \quad\Longrightarrow\quad
 \|Dx\|=\|x\|,\qquad d(Dx,Dy)\le d(x,y)
\]
by rank preservation and the joint rank formula. In detail,
apply $D$ to the steps of finite flags. The marginal laws
are unchanged, and the joint upper tail at each pair of
levels can only increase. Translating both weights to be
nonnegative and integrating the joint upper tail gives
$[Dx,Dy]\ge[x,y]$ since the marginal terms cancel.
The resulting contraction extends by density and commutes
with nonnegative dilation.

\begin{lemma}[Systems under degeneration]
Let\label{res:sabsDeg} $D$ be a degeneration and let the coordinate pairs of
a compatible family of systems remain opposite under $D$.
Then the image systems are compatible, their pairings and
compatible sums are preserved, and $S(DX)\ge S(X)$.
Embeddings preserve $S$ and commute with evaluation.
\end{lemma}
\begin{proof}
If $a,a'$ remain opposite and
$b$ belongs to their parallel set, then
\[
 0=[a,b]+[a',b]\le[Da,Db]+[Da',Db]\le0 .
\]

Thus both pairings are unchanged. For the midpoint $m$ of
$a,b$,
\[
 d(Da,Db)\le d(Da,Dm)+d(Dm,Db)
 \le d(a,m)+d(m,b)=d(a,b)=d(Da,Db).
\]
Hence $Dm$ is the midpoint of $Da,Db$. Dilation gives
$D(a\boxplus b)=Da\boxplus Db$, and likewise for $a'$.

Apply this in every coordinate basis, using covariance.
It gives orthogonality and the shear identities in the image,
as well as preservation of compatibility, sums of compatible
systems and their pairings whenever the constituent lines
stay opposite.
In particular $D(L_X(s))=L_{DX}(s)$.

We have $S(DX)\ge S(X)$. Here $DX$ denotes the image
system when its coordinate lines remain opposite. In the
integral Taylor construction
write $T_e$ for the simultaneous jet map and $A$ for the
external sum of the prescribed steps. Then
\[
 D V_e=D(T_e^{-1}A)\subset T_e^{-1}(DA)=V'_e .
\]
Consequently $r(V_e)=r(DV_e)\le r(V'_e)$. With $R$ the sum
of the radii, denote the two output weights by $Y,Y'$.

The
rank calculation in \eqref{eq:satfibre} gives
\[
 \mathbb E(Y-R+e)_+=r(V_e)\le r(V'_e)
     =\mathbb E(Y'-R+e)_+\qquad(0\le e\le2R).
\]
The means are equal by the jet count.
For $a=0,\ldots,2R$ one has
\[
 a^2=a+2\sum_{i=1}^{2R-1}(a-i)_+ .
\]
Take $a=Y+R$ and $a=Y'+R$, using $e=2R-i$ above.
The terms linear in the means cancel, giving
$\mathbb E Y^2\le\mathbb E(Y')^2$.
This argument uses only the ranks of the Taylor solution spaces
and therefore applies to any list of data.

Divide by the
square of the Frobenius scale and pass to real weights
by Lemma~\ref{lem:evlip}.
For
embeddings we have equality and the evaluated interpolants
commute with the embedding, since inverse images, finite
intersections and evaluation images in the same construction
are preserved exactly.

At a node use the finite presentation of
Lemma~\ref{res:spowFibre}. For unequal integral radii take
$h=2R_v$ in that presentation, since only the jets at $v$
are omitted. In homogeneous coordinates the proof works
also at infinity by taking the auxiliary point outside the
finite node set. Products by forms, their finite sums,
inverse images and evaluation commute with an embedding.
This proves commutation at a node as well.
\end{proof}

By Lemmas~\ref{res:sabsDeg} and~\ref{res:sabsOpp}, $(*)$ is
preserved under degeneration when the coordinate pairs survive.
If $Q$ is a choice for $Y$ and both survive, put $n=P+1$.
Then \eqref{eq:choiceupper} and preservation of the pairings
give
\[
 S(Y)\le S(DY)\le d(n(DY)_\infty,2(DQ)_\infty)
 =d(nY_\infty,2Q_\infty)=S(Y).
\]
This proves preservation of the choice relation.

Consider the following finite existence assertion.
Given a
finite compatible list and a distinguished member, there is
a degeneration preserving all its opposite pairs, in whose
target the distinguished image has a choice compatible with
the whole image list.

Assuming this assertion, start with $X$
and enumerate the requests to form a nonnegative rational
combination of two indexed members or a choice for one indexed
member.
Repeat every request infinitely often.

At step $j$
append one member, using a copy of the first if an index has
not yet been reached.
Use the identity map for combinations
and the stated degeneration for choices.

To realize all these systems together, take a nonprincipal
ultrafilter on the positive integers.
For each finite coordinate
list take sequences of subspaces in the successive targets
modulo zero ultralimit of the rank distance.

All ranks are
bounded by the length of the list.
The lattice and matrix
operations on sequences are well defined by the dimension
inequalities for the rank distance.
Indeed with $r(A,B)=r(A)-r(A\cap B)$ one has
\[
 r(TA,TB)\le r(A,B),\qquad
 r(T^{-1}A,T^{-1}B)=r(A\cap\operatorname{im}T,
 B\cap\operatorname{im}T)\le r(A,B).
\]
In the first calculation $T(A\cap B)\subset TA\cap TB$,
and in the second the common kernel cancels.

Rank identities pass to ultralimits and order is given
by zero directed distance.
The resulting metric is complete.
Indeed pass to a subsequence of a Cauchy sequence with successive
distances below $2^{-j}$.

At index $k$ use the last representative
among the first $k$ up to which all successive distances are
below $2^{1-j}$.
This index tends to infinity along the
ultrafilter and summing the geometric tail proves convergence.
Monotone sequences are Cauchy by convergence of ranks.
For an arbitrary family take finite joins with ranks tending
to the supremum of all finite join ranks and replace them by
their successive joins. Their limit contains every member,
since adjoining any one member adds zero rank in the limit.
Every upper bound contains this limit. The dual argument gives
arbitrary meets.

The map from stage $j$ given by composition to every subsequent
stage defines a degeneration to this space.
The maps from
successive stages agree after composition.
On the flags from
each stage this follows first for finite step sums and then
by approximation, with uniform error by contraction.

In particular all the retained pairs remain opposite. Indeed
at every later stage both norms and the distance between the
two flags have their original values. For finite approximations
within $\epsilon$ of each flag the error in the distance is
at most $2\epsilon$ at every stage. For these approximations
the distance passes to the ultralimit by the finite joint rank
formula. Letting $\epsilon\downarrow0$ gives the assertion.

Lemma~\ref{res:sabsDeg} now preserves compatibility and sums.
For a choice made at any stage, the two inequalities following
that lemma preserve the choice in the limit. This uses no
commutation of interpolation with ultralimits. Every request
with fixed indices occurs after those indices have appeared.
Thus the union is pairwise compatible, closed under nonnegative
rational combinations and contains a choice for every member.
For rational $0<s<t<Ps$ we have
\[
 (t/(Ps))P_s\le P_t,\qquad (s/t)P_t\le P P_s .
\]
Both multipliers are $>1/P$. All rational nonnegative
combinations of each pair have compatible choices in the
family. Lemma~\ref{res:absthreshold} therefore gives
$P_s\le P_t\le P P_s$, as required for the measure construction
with $\mathcal D=\Q_{>0}$ in this target.

\section{Invariant flags and simultaneous approximation}\label{split:invariant}
We prove the finite existence assertion of Section~\ref{split:directions}.
Proposition~\ref{res:sabsSplit} reduces the comparison to invariant
flags. We then compare two grids to approximate all members of
a finite list simultaneously.

\subsection{Reduction to invariant flags that split}
For the compatible lists of Section~\ref{split:directions},
we construct a degeneration in which each invariant flag
admits a splitting after a further embedding.
\begin{proposition}[Splitting invariant flags]
For\label{res:sabsSplit} a finite compatible list there is a degeneration $D$
preserving its coordinate pairs with the following property.
Work in the closed rank
lattices generated by the steps of the image systems.
For every invariant flag $U$ in these lattices a further
embedding $\iota$ admits a flag $U'$
with
\[
 \iota U\boxplus U'=0,\qquad
 [\iota x,\iota U]+[\iota x,U']=0
 \quad\text{for every flag }x\text{ in the generated lattices}.
\]
The embedding may depend on $U$ and need not be equivariant.
\end{proposition}
\begin{proof}

To prove this, for a degeneration $D$ preserving the specified
coordinate pairs record all the numbers
\[
 r\left(T\left(\bigoplus_{i=1}^k D A_i\right)\right)
\]
for scalar matrices $T$ of arbitrary finite size and arbitrary
one-coordinate subspaces $A_i$ in the initial space.
The index set is fixed independently of the target. For any
further degeneration $C$, putting $A=\bigoplus_i DA_i$ gives
\[
 r(T(CA))\le r(C(TA))=r(TA).
\]
We minimize the resulting vector in the pointwise order.

Indeed the identity gives a nonempty set.
For any descending
chain index the targets by the chain times $\N$, repeating
each target in the second variable.
Use an ultrafilter
containing the final segments in the decreasing direction
and the sets with second index $\ge k$ for every $k$.

Form the metric ultraproduct as above, using the second
index for the completeness argument.
Each scalar matrix, meet and finite direct sum acts on
representatives and is continuous for rank distance.
All defining inclusions pass to the limit since inclusion is
equivalent to vanishing of the directed rank distance. For any
one coordinate of the vector and any $\epsilon>0$, a final
segment of the chain has that coordinate within $\epsilon$ of
its infimum. Thus one degeneration realizes the simultaneous
pointwise infima. For each prescribed pair, clip
both flags symmetrically and round their weights by the same
odd nondecreasing function of finite range. Their rounded images
are opposite on every factor and hence in the ultraproduct.
The approximation error is uniform in the factors by preservation
of the two weight laws. The original images are therefore opposite.
Apply
Zorn's lemma.
Fix a minimizer $D$.

If $C$ is any further degeneration preserving those pairs,
its restriction to the closed lattices generated by the
$D A_i$ is an embedding. To see this, express each finite
lattice expression in the form
\[
 B=S\left(\ker T\cap\bigoplus_i D A_i\right).
\]
Full and zero spaces are allowed among the factors. The
description is closed under sums by concatenation of variables,
under intersections by requiring equality of two outputs,
under images by composition and under inverse images by
adjoining a free variable with the prescribed image.

Its rank is
\[
 r\left(\binom{T}{S}\bigoplus_i D A_i\right)-
 r\left(T\bigoplus_i D A_i\right)
\]
by the rank formula for projection onto the first block.
Write $A=\bigoplus_i D A_i$. Minimality preserves both
matrix ranks on the right separately. In particular
\[
 C(A\cap\ker T)\subseteq CA\cap\ker T,\qquad
 r(CA\cap\ker T)=r(A)-r(TA)=r(C(A\cap\ker T)).
\]
Thus the inclusion is an equality. Applying the image
inclusion to $S$ now gives
\[
 S(CA\cap\ker T)=S C(A\cap\ker T)\subseteq CB.
\]
The two sides have the same rank by the formula for $r(B)$.
Thus $CB$ is exactly the expression obtained by replacing
$DA_i$ by $CDA_i$ in the presentation of $B$. Applying this
also to the presentation of an intersection gives
\[
 C(B\cap B')=CB\cap CB',\qquad
 r(CB)+r(CB')-2r(CB\cap CB')
 =r(B)+r(B')-2r(B\cap B').
\]
All finite operations are therefore preserved on expressions
and, by continuity in rank distance, on their closure.

For the splitting criterion, let $x,x'$ be opposite and $t$ a
cut of zero mass. The spaces
$E=x_t$, $E'=x'_{-t}$ are complementary by the joint law
$(u,-u)$. A subspace $B$ satisfies
$[\one_B,x]+[\one_B,x']=0$ precisely when
\[
 B=(B\cap E)\oplus(B\cap E')
\]
for all such cuts.
Indeed integration of the upper steps of the two weights gives
\[
 -[\one_B,x]-[\one_B,x']
 =\int_\R\!\big(r(B)-r(B\cap x_t)-r(B\cap x'_{-t})\big)\dd t .
\]
One may first integrate over $[-M,M]$, which clips both
weights symmetrically, then let $M\to\infty$ in $L^2$.
The integrand is nonnegative and continuous at every cut
of zero mass. Integrating the same identity over the steps
of a third flag gives the criterion for parallelism.
Indeed the full and zero steps contribute zero, and the
defect is continuous in both cuts at any pair of continuity
steps. Thus its integral vanishes precisely when the splitting
holds at all such steps.

For fixed $E,E'$ write $B_H=B\cap H^{\oplus l}$ for
$H=E,E'$ on $l$ coordinates. Sums of split subspaces split,
with $(B+C)_H=B_H+C_H$. For intersections use
\[
 r(B\cap C)=r(B)+r(C)-r(B+C)
          =\sum_{H=E,E'}r(B_H\cap C_H).
\]
Hence $B\cap C$ splits as well. A scalar matrix maps each
component into the corresponding component on the output
coordinates, so images split. For inverse images write
\[
 T^{-1}B=\operatorname{pr}_1\big(
   \operatorname{im}\tbinom{I}{T}\cap(\mathbf 1\oplus B)\big),
\]
where $\mathbf 1$ is the full input space. This proves
stability under all finite operations. The equality
$r(B)=r(B_E)+r(B_{E'})$ is closed in rank distance.

Apply this to the closed system generated by the steps of the
finite list in the target of $D$.
It is stable under the group,
and is contained in the lattices just considered.
Every finite
expression in these steps splits for each coordinate pair of
each listed system at every sufficiently remote position.

Indeed all vectors and covectors used in the expression have
finite support.
For each generator separately, a change of basis on this
finite support carries its vector or covector to a coordinate
distinct from the remote position and fixes the remote pair.
Compatibility gives splitting at every continuity cut.
At an atom take the limit of cuts from below to recover the
closed upper step, using continuity of the splitting identity
in rank distance.

If $B$ in this closure is
invariant, approximate it by such an expression and interchange
a remote position with position zero.
The error is unchanged since $B$ is invariant and the
interchange preserves rank distance. The new expression
splits at zero, so $B$ splits there by closure. Conjugating
by the other interchanges gives splitting at every position.

Thus every invariant $U$ in
the generated system lies in the parallel sets of the
specified pairs.

Finally take the associated graded for $U$ in the whole
target. For finitely many cuts of $U$ this means the product
of the subquotient lattices for successive steps, with ranks
added, and the map
\[
 B\longmapsto
 \left(((B\cap U_i)+U_{i-1})/U_{i-1}\right)_i
 \quad(0=U_0\subset\cdots\subset U_k=1).
\]
On lists of coordinates take the repeated chain.
More explicitly, on a quotient $H/L=U_i/U_{i-1}$ use
the interval $L^{\oplus l}\subseteq B\subseteq H^{\oplus l}$
with rank $r(B)-l\,r(L)$ on $l$ coordinates. For a scalar
matrix $T$ with $l$ inputs and $m$ outputs its image and
the inverse image of an output subspace $B'$ are represented by
\[
 TB+L^{\oplus m},\qquad T^{-1}B'\cap H^{\oplus l},
\]
respectively. The rank formula on the quotient follows from
\[
 r(TB+L^{\oplus m})-m\,r(L)
 =r(B)-r(B\cap T^{-1}L^{\oplus m}).
\]
The component of the graded image of $A$ has rank
\[
 r(A\cap H^{\oplus l})-r(A\cap L^{\oplus l}).
\]
These differences telescope. The map preserves order and
external direct sums. The inclusion
$T(A\cap H^{\oplus l})\subseteq TA\cap H^{\oplus m}$
gives the required image inclusion, hence also the inverse
image inclusion by applying it to $T^{-1}B'$. This is an
equivariant degeneration since the group fixes every $U_i$.
Use only continuity cuts. In fact, for any one of the specified
pairs $x,x'$ and a continuity cut $t$, put $E=x_t$, $E'=x'_{-t}$.
In $U_i/U_{i-1}$ the two image steps are complementary since
\[
 U_j=(U_j\cap E)\oplus(U_j\cap E')\qquad(j=i-1,i).
\]
Their graded flags therefore have opposite weights in the joint
law. Indeed the events of weights $\ge t$ and $\ge -t$ for the
two flags are complementary up to null sets for a countable
dense set of such $t$. This argument also shows that if the
steps of a third flag split at the same cuts, their images split
on each quotient, by intersecting first with $U_i$ and then
projecting modulo $U_{i-1}$. Hence parallelism to the pair
is preserved.
Choose finite nondecreasing approximations $u_n$ to the
identity, constant between successive continuity cuts of $U$,
with $u_n\to\mathrm{id}$ in $L^2(\mu_U)$. For instance,
take cuts of mesh at most $1/n$ between two continuity points
beyond $-n$ and $n$ and use the outer endpoints on the tails.
Write $D_n$ for the corresponding gradings and $D_U$ for
their metric ultraproduct along a nonprincipal ultrafilter.
The prescribed pairs remain opposite, first for the finite
gradings and then in the limit as above. Minimality therefore
makes the restriction of $D_U$ to the generated system an
embedding.

We give the construction of the opposite in the target,
including the assertion on repeated coordinates.
At stage $n$
let $c_n$ be the approximation, scalar of weight $u_{nj}$ on
the $j$th quotient, and let $c'_n$ have weights $-u_{nj}$ on
the very same quotients.

The laws of $c_n$ come from $L^2$ approximations to one square
integrable variable. Hence
\[
 \sup_n\int_{|x|>m} x^2\dd\mu_{c_n}(x)
 =\sup_n\int_{|x|>m} x^2\dd\mu_{c'_n}(x)\longrightarrow0 .
\]
Clip at $\pm m$ and round toward zero to multiples of $1/m$.
The finitely many steps pass to the ultraproduct for fixed $m$.
The uniform tail bound and rounding error $1/m$ make the resulting
flags Cauchy as $m\to\infty$. Write $c,c'$ for their limits.
Since $c_n=D_n(u_n(U))$,
\[
 d(c_n,D_nU)\le\|u_n-\mathrm{id}\|_{L^2(\mu_U)}
 \longrightarrow0,\qquad c=D_U U .
\]

At every truncation the weights on each quotient are negatives
of each other, so $c\boxplus c'=0$.
The construction commutes
with the group fixing $U$.

For any finite number $l$ of coordinates and any subspace
$A$ there one has
\begin{equation}\label{eq:centralgrade}
 [\one_A,c^{\oplus l}]+[\one_A,(c')^{\oplus l}]=0 .
\end{equation}
Indeed represent $A$ by subspaces $A_n$ with components
$A_{nj}$ in the quotient factors.
Before taking the limit,
the two pairings are $\sum_j u_{nj}r(A_{nj})$ and its negative.
This holds with the rounded scalars too, so it passes first
to the ultraproduct and then to the limit, since
$\|\one_A\|\le\sqrt l$.

The splitting criterion now applies
to every step of every flag in the target.
In particular
addition of $c$ is an isometry with inverse addition of $c'$
by the calculation in \S\ref{par:paralleltranslation}.
We call
such an opposite pair central. Take $\iota$ to be the restriction
of $D_U$ above and $U'=c'$.
\end{proof}

\paragraph{Distance after grading.}
Write $D_b$ for the degeneration just constructed for a flag
$b$, retaining only the subgroup that fixes it. For a finite
chain of continuity cuts write $D_C$ for its graded map.
\begin{lemma}[Distance under grading]
For\label{res:absgrade} flags $x,y$ in the source of $D_b$,
\begin{align}
 [D_bx,D_bb]&=[x,b],\qquad
 D_b(x\boxplus tb)=D_bx\boxplus tD_bb,\quad t\ge0,
 \label{eq:grtrans}\\
 d(D_bx,D_by)&=\lim_{t\to\infty}d(x\boxplus tb,y\boxplus tb).
 \label{eq:grmetric}
\end{align}
\end{lemma}
\begin{proof}
For every step $B=b_s$ and each interval $[L,H]$ of $C$,
the spaces $L,H,B$ are ordered by inclusion. Hence for any $A$
the intersection of the graded images of $A,B$ on that
quotient has rank
\[
 r(A\cap B\cap H)-r(A\cap B\cap L).
\]
This is immediate if $B\subseteq L$ or $H\subseteq B$.
For $L\subseteq B\subseteq H$ use the modular identity
$((A\cap H)+L)\cap B=(A\cap B)+L$.
Summing over the intervals preserves the joint law of $x,b$.
In particular $[D_Cx,D_Cb]=[x,b]$ and
$d(D_Cx,tD_Cb)=d(x,tb)$ for $t\ge0$.
Contraction therefore sends the midpoint of $x,tb$ to the
midpoint of their images. By dilation
\[
 D_C(x\boxplus tb)=D_Cx\boxplus tD_Cb .
\]
Passing to the ultraproduct gives \eqref{eq:grtrans}.
Since translation in the target is isometric,
\[
 d(D_bx,D_by)=d(D_b(x\boxplus tb),D_b(y\boxplus tb))
 \le d(x\boxplus tb,y\boxplus tb).
\]

For the other bound fix $C$ and first take $x,y$ with weights
in $[-M,M]$. Write $A=x\boxplus tb,B=y\boxplus tb$.
At each level $s$,
\[
 (tb)_{s+M}\subseteq A_s\cap B_s,\qquad
 A_s+B_s\subseteq(tb)_{s-M}.
\]
Grading on $C$ changes the squared distance by $o(1)$ as
$t\to\infty$. Indeed with $r(\cdot)$ denoting rank,
\[
 \begin{aligned}
 d(A,B)^2=2\int_{s<u}\!\big(&r(A_u)-r(A_u\cap B_s)\\
                        &+r(B_u)-r(B_u\cap A_s)\big)\dd s\,\dd u .
 \end{aligned}
\]
For joint weights $\alpha>\beta$ the first difference counts
$\beta<s<u\le\alpha$, of area $(\alpha-\beta)^2/2$.
The second difference gives the reverse case.
The integrand vanishes for $u-s>2M$.
If $[s-M,u+M]$ contains no scaled cut, the two steps in
each intersection lie between the same consecutive chain
steps.
The rank of their intersection is then preserved
exactly by taking the quotient on that interval.

Else some cut $c\in C$ satisfies
$|s-tc|,|u-tc|\le3M$. All four steps lie between
$(tb)_{tc+4M}$ and $(tb)_{tc-4M}$. The grading preserves
inclusions and the ranks of these two extremes, so each
directed rank before and after grading is bounded by
$\mu_b([c-4M/t,c+4M/t])$, where $\mu_b$ is the weight law of $b$.
Thus
\[
 \big|d(A,B)^2-d(D_CA,D_CB)^2\big|
 \ll M^2\sum_{c\in C}\mu_b([c-4M/t,c+4M/t])=o_{C,M}(1)
\]
since each square has area $36M^2$ and $C$ consists of
continuity cuts.

By the finite-chain sum identity proved above and contraction,
\[
 d(D_CA,D_CB)=d(D_Cx\boxplus tD_Cb,D_Cy\boxplus tD_Cb)
 \le d(D_Cx,D_Cy).
\]
Consequently the upper limit of $d(A,B)$ as $t\to\infty$ is
at most $d(D_Cx,D_Cy)$ for every fixed $C$. Now take the
ultralimit over the approximating chains to obtain the reverse
bound in \eqref{eq:grmetric}.

This proves \eqref{eq:grmetric} for bounded inputs.
Clipping $x,y$ contributes at most the sum of their clipping errors
on either side, uniformly in $t$.
\end{proof}

\paragraph{Means of symmetric sequences.}
\begin{lemma}[Mean of a symmetric sequence]
Let\label{res:sabsMean} $x_i$ be a sequence in a complete filtration cone for which
every finite permutation is induced by a homogeneous isometry.
There is a unique minimizer $b$ of $\limsup_i d(y,x_i)^2$.
For $a_1=x_1$, $ka_k=((k-1)a_{k-1})\boxplus x_k$, one has
\[
 [b,x_i]=\|b\|^2,\qquad
 d(a_k,b)^2\le d(x_1,b)^2/k .
\]
\end{lemma}
\begin{proof}
Write $f(y)=\limsup_i d(y,x_i)^2$ and $\alpha=\inf f$.
All $x_i$ have the same norm, so $f$ is finite and continuous
on bounded sets. The squared midpoint inequality gives
\[
 \tfrac14d(y,z)^2\le\tfrac12(f(y)+f(z))-\alpha .
\]
Thus any minimizing sequence is Cauchy, and completeness
gives a unique minimizer.

The minimizer is fixed by every
isometry fixing the sequence eventually, in particular by
finite permutations.
Its distances to the $x_i$ are a common
number $r$.
For $0<s<1$ the segment inequality gives
\[
 r^2\le f((1-s)b\boxplus sy)
 \le (1-s)r^2+sf(y)-s(1-s)d(b,y)^2 .
\]
Divide by $s$ after subtracting $r^2$ and let $s\downarrow0$.
Together with minimization on the ray through $b$ this gives
\[
 d(b,y)^2+r^2\le\limsup_i d(x_i,y)^2,\qquad
[b,x_i]=\|b\|^2 .
\]
Indeed $f(ub)=\|x_1\|^2-2u[b,x_i]+u^2\|b\|^2$ for
$u\ge0$, with its minimum at $u=1$. We claim
\[
 d(a_k,b)^2\le r^2/k .
\]
Indeed $d(a_{k-1},x_j)$ is constant for $j\ge k$. The squared
segment inequality and the variance bound at $a_{k-1}$ give
\[
 \begin{aligned}
 k^2d(a_k,b)^2
 &\le k(k-1)d(a_{k-1},b)^2+kr^2-(k-1)d(a_{k-1},x_k)^2\\
 &\le (k-1)^2d(a_{k-1},b)^2+r^2 .
 \end{aligned}
\]

Induction gives the asserted rate. The same argument applies
to every subsequence with the same $b$, since the distances
to $b$ are still $r$ and any interchange beyond the first
$k-1$ chosen indices fixes their successive mean. Hence all
subsequences have mean $b$. Isometric embeddings preserve the
successive means by uniqueness of segments. Moreover
\[
 [a_k,y]\ge k^{-1}\sum_{i=1}^k[x_i,y],
 \qquad [b,y]\ge\liminf_i[x_i,y]
\]
by superadditivity and passage to the limit.
For uniformly bounded norms and uniformly vanishing squared
tails, first pass the finite averages to the ultraproduct by
clipping and rounding the $k$ inputs. Indeed the error in
the average is at most the average of their errors, and
bounded inputs have bounded successive means. Then let
$k\to\infty$, using $r\le\|x_1\|$ uniformly.
\end{proof}

\begin{lemma}[Pairings after centering by the mean]
In\label{res:sabsCenter} Lemma~\ref{res:sabsMean} put $r=d(x_1,b)$, $D=D_b$ and let
$b'$ be the central opposite of $Db$. Suppose that for every
sufficiently large $j$ a homogeneous isometry of the graded
space fixes $\xi,b'$ and takes $Dx_1$ to $Dx_j$.
Then $[Dx_1\boxplus b',\xi]\le0$. In particular this holds
when the transpositions of $1$ with all sufficiently remote
positions act on the rank lattices and fix $\xi$ after grading,
since they preserve $b$ and the construction of $b'$.
\end{lemma}
\begin{proof}
For $t\ge0$, the sequence $x_i\boxplus tb$ has radius at most
$r$ by contraction. If $z$ is its mean, comparison with $(1+t)x_i$
gives
\[
 d\big(z/(1+t),x_i\big)\le\frac{r+tr}{1+t}=r .
\]
Uniqueness implies $z=(1+t)b$, and the two-flag law gives
$d(x_i\boxplus tb,z)=r$.

Fix $i$. Let $K_i$ consist of those $y$ fixed, for every
sufficiently large $j$, by every homogeneous isometry inducing
the transposition of $i,j$ on the sequence. This set contains
$b$ and $x_l$ for $l<i$, and is closed under nonnegative
dilation and addition by uniqueness of midpoints. For $y\in K_i$
the distances $d(x_j\boxplus tb,y\boxplus tb)$ equal
$d(x_i\boxplus tb,y\boxplus tb)$ eventually. The variance
bound at $y\boxplus tb$ for the translated sequence gives
\[
 d(x_i\boxplus tb,y\boxplus tb)^2\ge r^2+d(y,b)^2
\]
since $d(y\boxplus tb,(1+t)b)=d(y,b)$ by the two-flag law.
Write $D=D_b$, let $b'$ be the opposite of $Db$ supplied by
grading, and put $q_i=Dx_i\boxplus b'$. Lemma~\ref{res:absgrade}
gives
\[
 [q_i,Dy]\le0,\qquad [q_i,Db]=[q_i,b']=0.
\]
Indeed \eqref{eq:grmetric} gives
$d(Dx_i,Dy)^2\ge r^2+d(Db,Dy)^2$ and
$d(Dx_i,Db)=r$ by \eqref{eq:grtrans}. Subtraction gives
$[Dx_i,Dy]\le[Db,Dy]$. Central translation subtracts
$[Db,Dy]$ from the left side. We have $[q_i,Db]=0$
by $[x_i,b]=\|b\|^2$.
Since $[q_i,b']=0$, central translation gives
$[q_i,Dy\boxplus s b']=[q_i,Dy]\le0$ for $y\in K_i$, $s\ge0$.
The same inequality holds throughout
\[
 \mathcal C_i=\overline{\{Dy\boxplus s b':y\in K_i,\ s\ge0\}} .
\]
This set contains $q_l$ for $l<i$ and is closed under
nonnegative dilation. For closure under addition take
$y,z\in K_i$ and set $y_t=y\boxplus tb$, $z_t=z\boxplus tb$.
Their sum belongs to $K_i$. Apply the squared midpoint
inequality to $Dy_t,Dz_t$ at $D((y_t\boxplus z_t)/2)$.
By contraction and \eqref{eq:grtrans},
\[
 d\big(D(y_t\boxplus z_t),Dy_t\boxplus Dz_t\big)^2
 \le d(y_t,z_t)^2-d(Dy,Dz)^2\longrightarrow0 .
\]
For $s,s'\ge0$, translate both flags by $(2t+s+s')b'$.
The first belongs to $\mathcal C_i$, while the second becomes
$(Dy\boxplus s b')\boxplus(Dz\boxplus s'b')$ by centrality.
Thus the latter sum belongs to $\mathcal C_i$. Continuity
extends addition to the closure.

Choose increasing indices $i_j$ among those in the hypothesis
and form $Q_0=0$, $Q_j=Q_{j-1}\boxplus q_{i_j}$.
As $Q_{j-1}\in\mathcal C_{i_j}$ and $\|q_{i_j}\|=r$,
\[
 \|Q_j\|^2=\|Q_{j-1}\|^2+r^2+2[Q_{j-1},q_{i_j}]
 \le\|Q_{j-1}\|^2+r^2.
\]
The assumed isometries give $[q_{i_j},\xi]=[q_1,\xi]$.
Superadditivity and Cauchy--Schwarz now yield
\[
 k[q_1,\xi]\le[Q_k,\xi]\le\sqrt{k}\,r\|\xi\|,
 \qquad [q_1,\xi]\le0 .
\]
\end{proof}

\subsection{A sharp bound and the shear identity}
The splitting of Proposition~\ref{res:sabsSplit} allows us to test equality in the interpolation bound.
For a list $z$ on $P+1$ nodes denote its interpolant norm by
$T(z)$.
\begin{lemma}[Equality in the interpolation bound]
Suppose\label{res:absshear} the $P+1$ flags satisfy $\|z_a\|^2=m$ for every $a$
and $[z_a,z_b]=t$ whenever $a\ne b$. Then
\begin{equation}\label{eq:sharpshear}
 T(z)^2\le(P^2+1)m+2Pt .
\end{equation}
In the equality case $z_a\boxplus z_b=z_a\boxplus z_c$ for
every three distinct nodes.
\end{lemma}
\begin{proof}
Write
$V=z_a\boxplus z_b$, $k=P-1$, and let $W$ be the interpolant.
Write $\ell_i=\ell_i(z_i,W)$. By \eqref{variational},
\[
 T(z)^2=\ell_a+\ell_b-D(W)+\sum_{c\ne a,b}\ell_c .
\]
There are $k$ possible $c$. For each of them,
\eqref{eq:twotest} bounds the first three terms by $[V,W(c)]$,
and $\ell_c\le[z_c,W(c)]$. Summing the first bound and
multiplying the second sum by $k$, then using
\eqref{eq:superpair} and $\|W(c)\|=T(z)$, gives
\[
 k T(z)^2\le\sum_{c\ne a,b}
 \big([V,W(c)]+k[z_c,W(c)]\big)
 \le T(z)\sum_{c\ne a,b}\|V\boxplus k z_c\|.
\]

The two-flag law gives $d(V,z_a)^2=m$ and $[V,z_a]=m+t$.
By \eqref{eq:rankquad},
\[
 [V,z_c]-t\le d(V,z_a)\|z_c\|=m .
\]
Thus
\[
 \|V\boxplus k z_c\|^2
 \le 2m+2t+k^2m+2k(t+m)=(P^2+1)m+2Pt .
\]
Let $M=(P^2+1)m+2Pt$. Since $t\ge-m$, we have
$M\ge(P-1)^2m$. The preceding bounds give
$kT(z)^2\le kT(z)\sqrt M$, proving \eqref{eq:sharpshear}.
If $m>0$ and $T(z)^2=M$, then
\[
 0\le\sum_{c\ne a,b}\big(\sqrt M-\|V\boxplus kz_c\|\big)\le0 .
\]
Each summand vanishes, so $[V,z_c]=t+m$ for every
$c\ne a,b$. Hence
\[
 [V,z_a\boxplus z_c]\ge[V,z_a]+[V,z_c]
 =2m+2t=\|V\|^2=\|z_a\boxplus z_c\|^2 .
\]
This gives $V=z_a\boxplus z_c$. The case $m=0$ is immediate.
\end{proof}

\begin{lemma}[Construction of the dual system]
Let\label{res:absdual} $Q(d)$ be vector flags satisfying covariance, scalar invariance,
centering, orthogonality for independent vectors, the vector
shear identity and the inequality
\begin{equation}\label{eq:tailnegative}
 [Q(\mathbf e_0),z]\le0
 \quad\text{if }(0\,j)z=z\text{ for all sufficiently large }j .
\end{equation}
Fix any list of systems for which each $Q(\mathbf e_i)$
lies in the parallel sets of all their coordinate lines.
After a degeneration the images of $Q(d)$ admit covector
flags forming a system compatible with the images of every
system on the list.
\end{lemma}
\begin{proof}
For a finite dimensional space $B$ of directions let $q(B)$
be the successive sum over a basis, starting at zero.
Put
$m=\|Q(\mathbf e_0)\|^2$.
At each step the pairing with
the next vector flag is nonnegative by superadditivity and
at most zero by \eqref{eq:tailnegative}, after changing basis
to make the new vector $\mathbf e_0$ and all previous ones
other coordinate vectors.

Thus $\|q(B)\|^2=m\dim B$.
For any two orders on a fixed basis $v_1,\ldots,v_r$,
the corresponding sums $x,y$ satisfy
\[
 mr=\|x\|\|y\|\ge[x,y]\ge
 \sum_{i,j=1}^r[Q(v_i),Q(v_j)]=mr
\]
by repeated superadditivity. Thus $x=y$, without assuming
associativity of $\boxplus$. To apply a basis shear put the
two affected vectors first. The vector shear identity then
preserves their sum. Together with scalar invariance and
permutations these operations generate all basis changes.
Furthermore
\[
 [q(B),q(C)]\ge m\dim(B\cap C),\qquad
 [q(B),q(C)]=m\dim B\quad(B\subset C).
\]

For the first bound begin both sums with a basis of $B\cap C$.
If $B\subset C$, expand $q(C)$ starting with $q(B)$.
Each remaining vector contributes at least $m$, so
\[
 m\dim C=\|q(C)\|^2
 \ge[q(C),q(B)]+m(\dim C-\dim B).
\]

Fix a coordinate space $E$ of dimension $k$ and grade by
$b=q(E)$, writing $D=D_b$. Put $U_B=Dq(B)\boxplus b'$
for $B\subset E$, where $b'$ is opposite $Db$. Then
\[
 \|U_B\|^2=m(k-\dim B),\quad
 [U_B,U_C]\ge m(k-\dim(B+C)),\quad
 [DQ(v),U_B]\ge0\quad(0\ne v\in B).
\]
Indeed, put $r_B=\dim B$. Translation along the central line,
\eqref{eq:grtrans} and contraction give
\[
 \begin{aligned}
 [U_B,U_C]
 &= [Dq(B),Dq(C)]-m(r_B+r_C)+mk\\
 &\ge m\big(\dim(B\cap C)-r_B-r_C+k\big),\\
 [DQ(v),U_B]&=[DQ(v),Dq(B)]-m
 \ge [Q(v),q(B)]-m=0\quad(0\ne v\in B).
 \end{aligned}
\]
The first formula is an equality throughout for $C=B$.
For $v\in E\setminus B$ the equality
\[
 [b,q(B+\langle v\rangle)]=[b,q(B)]+[b,Q(v)]
\]
implies by \eqref{eq:flatold} and \eqref{eq:grmetric} that
$D$ preserves the distance between $q(B)$ and $Q(v)$.
It therefore preserves their midpoint, giving
\[
 Dq(B+\langle v\rangle)=Dq(B)\boxplus DQ(v).
\]
For $\dim B=k-1$ the left side is $Db$. Translation by
the central opposite $b'$ on one summand translates the
sum by $b'$, so $U_B\boxplus DQ(v)=0$.

For independent $u,v\in E$, choose a hyperplane $B$ with
$u\in B$, $v\notin B$. Contraction and opposition give
\[
 0=[Q(u),Q(v)]\le[DQ(u),DQ(v)]
 \le-[DQ(u),U_B]\le0.
\]
This also gives $[DQ(u),U_B]=0$ whenever $0\ne u\in B$.

For distinct hyperplanes $B,C$ use $u\in C\setminus B$ to
obtain $[U_B,U_C]\le-[DQ(u),U_C]=0$, hence equality.
Put $I=B\cap C$. Since $B+I=B$ and $C+I=C$, we obtain
\[
 [U_B\boxplus U_C,U_I]\ge[U_B,U_I]+[U_C,U_I]\ge2m
 =\|U_B\boxplus U_C\|^2=\|U_I\|^2 .
\]
Thus
\[
 U_B\boxplus U_C=U_{B\cap C}.
\]
This gives the dual shear identity.

Take $E$ increasing through the initial coordinate spaces and
pass to the metric ultraproduct.
Any fixed finitary linear
change eventually preserves $E$ and $q(E)$, and hence acts
on the graded spaces.
Use the identity at exceptional indices. For any two fixed
changes $g,h$, all three of $g,h,gh$ preserve $E$ eventually,
so the group law and equivariance of the grading hold in
the ultraproduct.

Take $F(v)=DQ(v)$ in the limit. For a nonzero covector
$\phi$ put $B_E=E\cap\ker\phi$ and take $H(\phi)$ to be
the limit of $U_{B_E}$, setting the latter to zero before
$\phi|_E$ is nonzero. Choose $v$ with $\phi(v)\ne0$.
Once $v\in E$ the law of $U_{B_E}$ is the reflection of the
fixed law of $Q(v)$, proving uniform decay of the squared tails
and centering in the limit. Covariance follows from
$g B_E=E\cap\ker(\phi\circ g^{-1})$ for $gE=E$.
The preceding calculations give opposition if $\phi(u)\ne0$
and orthogonality if $\phi(u)=0$, for $u\ne0$.
For independent $\phi,\psi$ choose two vectors on which
their matrix of values is invertible. Once $E$ contains
both vectors, the restrictions are independent and
\[
 U_{B_E}\boxplus U_{E\cap\ker\psi}
 =U_{E\cap\ker\phi\cap\ker\psi}
 =U_{B_E}\boxplus U_{E\cap\ker(\psi+\lambda\phi)}
 \quad(\lambda\in\mathbb F_P).
\]
This proves the covector shear.
The vector shear passes to the limit by the preserved sum
formula for $B=\langle u\rangle$ and $v\notin B$.

Finally each old coordinate line survives
because $q(E)$ lies in its parallel set.
Both $Db$ and
$b'$ belong to the parallel set of its image line by the
splitting criterion, using the same projections on each
graded piece.

For coordinate covectors the hyperplane sum
uses only coordinate vectors.
This proves compatibility
with all the retained systems.
\end{proof}

\paragraph{A sufficient estimate in three coordinates.}
We reduce the finite existence assertion to an approximation
problem. Keep position zero separate, and let the group on the
remaining positions act with its indices shifted by one.
Write $f_i=F_X(\mathbf e_i)$, $h_i=H_X(\mathbf e_i^*)$,
$n=P+1$, $a=\|f_0\|^2$, $s=S(X)^2$, and
\[
 v=T((F_X(d_j))_j)^2=n^2a/2+s .
\]
\begin{lemma}[A common shift of all node data]
Let\label{res:sabsShift} $n=P+1$ and let each $z_j$ belong to the parallel set
of an opposite pair $c,c'$. Then
\[
 T((z_j\boxplus c)_j)^2=T(z)^2+
 2n\sum_j[z_j,c]+n^2\|c\|^2 .
\]
\end{lemma}
\begin{proof}
Split into bands of $c$ by continuity cuts as in the
splitting criterion in Proposition~\ref{res:sabsSplit}.

The Taylor conditions and images split
on the same bands.
On a band with constant shift $l$, the output weights
increase by $nl$. Indeed for integral data choose the old
radii $R_j$ large enough that $R_j+l$ are admissible for the
shifted data. At order $i$ the constraint is unchanged since
\[
 (z_j+l)_{R_j+l-i}=(z_j)_{R_j-i}.
\]
If the jet lengths differ, the extra orders impose the
full space, since both radii are admissible.
Thus the same degree spaces occur with total radius increased
by $nl$. At a common Frobenius level this argument also
applies to weights and shifts in $\Z[1/P]$. Approximation
on the given bands gives the assertion for real data.

Let $W_I$ and $z_{j,I}$ denote the unshifted output and
inputs on a band $I$ of rank $r_I$. Write $m_I$ for the
mean with the original rank measure on this band. The full
jet count gives $m_I(W_I)=\sum_j m_I(z_{j,I})$. Hence the
change in squared norm there is
\[
 2nl\,m_I(W_I)+n^2l^2r_I
 =2n\sum_j l\,m_I(z_{j,I})+n^2l^2r_I .
\]
Sum over $I$ and pass to the $L^2$ limit using continuity
of the pairing and the interpolation bound.
\end{proof}
For each $j$ put $x=F_X(d_j)$ and complete $d_j$ to a
basis of the plane with second vector $d$. Then
$V_X=x\boxplus F_X(d)$ and $H_X(\phi_j)$ is opposite
to $F_X(d)$. Thus $L_X(j)\boxplus V_X/2=x$,
$[L_X(j),V_X]=0$ and $\|V_X\|^2=2a$.
Lemma~\ref{res:sabsShift} with $c=V_X/2$ now gives
$v=s+n^2a/2$.

Consider flags $A(d)$ indexed by nonzero tail directions,
projectively invariant and covariant under the tail group.
Write $A_i=A(\mathbf e_i)$ with tail indexing starting at
one. The conditions to be attained in the limit are
\begin{align}
 &m(A_1)=0,\quad \|A_1\|^2=v,\quad
 [A_1,f_0]+[A_1,f_1]=na,\label{eq:planeone}\\
 &(P^2+P+1)(v-Pa)\le
 T\left(\left(A(d_j^{\rm tail})\boxplus(P/n)h_0\right)_j\right)^2 ,
 \label{eq:planetwo}
\end{align}
where $d_j^{\rm tail}$ uses positions one and two.
Require $A_1$ to lie in the parallel sets of the coordinate
pairs of $X$ at $0,1,2$.

Let $b$ be the symmetric mean of the $A_i$ and put
\[
 u=b\boxplus(n/2)h_0,\qquad
 \sigma=A_1\boxplus(n/2)(h_0\boxplus h_1).
\]
We shall first show that these conditions imply
\begin{equation}\label{eq:planehalf}
 \|\sigma\|^2=s,\quad [\sigma,u]=\|u\|^2,\quad
 2\|u\|^2\ge s .
\end{equation}
Moreover, equality in the last inequality gives the required
choice after degeneration, provided the parallel set condition
holds also for the other members of the list.

The mean $b$ belongs to the parallel sets at all positions,
since for each position all but at most one term do, and
discarding any finite initial segment does not change the mean.
Writing $h=[A_1,f_0]$, we have
\[
 [b,f_0]=h,\quad [b,f_i]=0\ (i\ge1),\quad
 [A_1,b]=\|b\|^2,\qquad
 \|u\|^2=\|b\|^2-nh+n^2a/4.
\]
Indeed the first pairing is linear under averaging in the
parallel set. For either $w_i=f_i$ or $w_i=h_i$, invariance,
superadditivity and orthogonality give
\[
 k[b,w_1]\le [b,\mathop{\boxplus}_{i=1}^k w_i]
 \le \|b\|\sqrt{ka}.
\]
The two pairings sum to zero by parallelism, hence both vanish.
Lemma~\ref{res:sabsMean} gives the third identity. In particular
\[
 \begin{aligned}
 \|\sigma\|^2&=v-n(na)+n^2a/2=s,\\
 [\sigma,u]&=\|b\|^2-\tfrac n2(h+h)+n^2a/4=\|u\|^2.
 \end{aligned}
\]

Grade by $b$ for the tail action and put
$Q(d)=D_bA(d)\boxplus b'$.
Its squared norm is $v-\|b\|^2$
and it satisfies \eqref{eq:tailnegative} by Lemma~\ref{res:sabsCenter}.
For $i\ne j$ the transpositions of $i$ with all sufficiently
remote positions fix $Q(\mathbf e_j)$. Thus the common
off-diagonal pairing $t$ is nonpositive. By covariance
the same $t$ occurs for any two independent directions.

Each $Q(d)$ is in the parallel
sets at position zero and is orthogonal to $D_bb$ and to
$D_bf_0$, by the preceding identities and covariance.
Here the coordinate pair at zero stays opposite because
$b$ belongs to its parallel set.

Write $D=D_b$ and $c=Db\boxplus(P/n)Dh_0$.
Since $f_0,h_0$ remain opposite, the midpoint argument in
Lemma~\ref{res:sabsDeg} and central translation give
\[
 \begin{aligned}
 D(A(d)\boxplus(P/n)h_0)&=Q(d)\boxplus c,\qquad [Q(d),c]=0,\\
 n^2\|c\|^2&=n^2\|b\|^2+P^2a-2Pnh .
 \end{aligned}
\]
Apply degeneration monotonicity to \eqref{eq:planetwo} and
then Lemma~\ref{res:sabsShift}. Substituting
$v=n^2a/2+s$ and $nh=\|b\|^2+n^2a/4-\|u\|^2$ yields
\begin{align*}
 (P^2+P+1)(v-Pa)&\le T((Q(d_j^{\rm tail}))_j)^2
                 +n^2\|b\|^2+P^2a-2Pnh,\\
 (P^2+1)(v-\|b\|^2)+P(s-2\|u\|^2)
 &\le T((Q(d_j^{\rm tail}))_j)^2
 \le(P^2+1)(v-\|b\|^2)+2Pt .
\end{align*}
In particular $s-2\|u\|^2\le 2t\le0$, proving
\eqref{eq:planehalf}. At equality $t=0$ and the upper
bound is attained. Lemma~\ref{res:absshear} applied to
the directions of $\mathbf e_1,\mathbf e_2,\mathbf e_2+\lambda\mathbf e_1$ for
$\lambda\ne0$ gives the vector shear, and covariance gives
it on every plane.
The flags
are centered by additivity of the mean weight and passage
to the limit.
Each listed system restricted to the tail
survives, since $b$ lies in all its coordinate parallel sets.

For clarity, fix a listed system $G$ and two positive indices
$i,j$.
By a tail permutation the pair $(i,j)$ reduces to
$(1,1)$ or $(1,2)$.
Thus $A_i$ and $b$ split for each
continuity cut of the coordinate pair of $G$ at $j$.

On every quotient in the grading by $b$ the two complementary
projections still act and preserve the image of $A_i$.
They also preserve the bands defining $b'$.
Hence
$Q(\mathbf e_i)$ is parallel to that image pair.

In Lemma~\ref{res:absdual} the sums for coordinate hyperplanes
involve only such $Q(\mathbf e_i)$, so the same argument
applies to the new covectors.
This gives a system $B$
compatible with every retained tail system.

To regard the tail systems as images of the original list,
first embed the whole space in an ultrapower by the cycles
$\pi_k=(0\,1\,\cdots\,k)$. For every fixed finitary change
$g$, let $g^+$ be its shift fixing position zero. Once the
support of $g$ lies in $\{0,\ldots,k-1\}$,
\[
 \pi_k g\pi_k^{-1}=g^+,\qquad
 \pi_k(gx)=g^+(\pi_k x).
\]
Thus $x\mapsto(\pi_k x)_k$ intertwines the two actions.

Perform the grading and covector construction there
using the diagonal copies of $A(d)$ and the unshifted flags.
By covariance the resulting shifted coordinate flags are
exactly the images under the cycles.

Since $t=0$ and the
upper bound is attained before supplying the covectors,
monotonicity and the translation formula give
\[
 (P^2+1)(B,B)\le T((F_B(d_j))_j)^2
 =\tfrac12 n^2(B,B)+S(B)^2
 \le\tfrac12\big(n^2+(P-1)^2\big)(B,B).
\]
The last inequality is the opposite pair bound. The endpoints
agree, giving $(*)$. Before supplying
the covectors, $D_bf_1,D_bh_1$ remain opposite, so the two
pairings of $A_1$ with that pair are preserved by
the parallel set argument of Lemma~\ref{res:sabsDeg}.
Since $[b,f_1]=0$,
$[Q(\mathbf e_1),D_bf_1]=[A_1,f_1]=na-h$. Thus
\[
 d(Q(\mathbf e_1),(n/2)D_b f_1)^2
 =v-\|b\|^2+n^2a/4-n(na-h)=s-\|u\|^2=s/2 .
\]
The distance can only decrease in the last degeneration.
Writing $X'$ for the resulting image of $X$ we get
\[
 S(X)^2\le S(X')^2\le
 d(nL_{X'}(\infty),2L_B(\infty))^2
 =2d((n/2)F_{X'}(\mathbf e_0),F_B(\mathbf e_0))^2
 \le S(X)^2.
\]
Thus $B$ is a choice for $X'$.

\paragraph{Obtaining the reverse bound by duality.}
Denote the full target of the minimizing degeneration $D$
by $\mathcal M$ and the closed lattices generated by the
steps of the image list by $\mathcal G$. We have
\[
  (Dx)_t=D(x_t)
\]
at continuity cuts of a listed flag $x$, by approximation
with step flags and preservation of rank and order. One-sided
limits give the remaining steps. Thus $\mathcal G$ is contained
in the domain of the isometric restriction proved above.

We use $\mathcal G$ for the approximation.
To see why it
suffices, a projection onto $E$ along $E'$ sends $B$ to
$(B+E')\cap E$.
Thus grading with a specified splitting
uses only lattice operations.
The finite jet conditions,
images and their saturated spans use scalar matrices, lattice
operations and directed joins, all preserved by the inclusion
$\mathcal G\subset\mathcal M$.

The same holds for their
evaluations below.
Rounding, addition and limits in flag
distance therefore stay in $\mathcal G$, including the
symmetric means by Lemma~\ref{res:sabsMean}. Thus
Proposition~\ref{res:sabsSplit} applies to any invariant
mean so obtained.
We keep the full $\mathcal M$ as the domain of
the next degeneration of the list.

The following approximation would suffice.
For every
$\epsilon>0$ take two covariant projective families as above,
one for $X$ and one for the dual system $X^\vee$ obtained
by exchanging vector and covector data and using the inverse
transpose action.

Require \eqref{eq:planeone} and
\eqref{eq:planetwo} up to $\epsilon$, and the parallel set
identities up to $\epsilon$ in their pairing sums, for all
listed systems on the first side and for $X^\vee$ on the
second.

Require uniformly vanishing squared tails as
$\epsilon\to0$.
Use superscript $\vee$ on quantities from
the second family, and write $\tau$ for the swap of positions
zero and one.
The two additional bounds needed are
\begin{align}
 [\sigma,\tau u^\vee]&\ge[\sigma^\vee,u^\vee]-\epsilon ,
 \label{eq:crossplane}\\
 [A_1,c]&\ge\sum_j[F_X(d_j),c]-\epsilon\|c\| .
 \label{eq:invarplane}
\end{align}
In the latter inequality allow every embedding into another
coefficient space and every opposite pair $c,c'$ whose
parallel set contains all the embedded flags. The brackets
then use the embedded arguments.

Indeed for an invariant $z$ in $\mathcal G$ apply
Proposition~\ref{res:sabsSplit} to $\mathcal G$ and take
$c'=\iota z$. Pairing with $z$ is additive on $\mathcal G$
because its image and $c$ are opposite and all image flags
are parallel to the pair. For $w_i=f_i$ or $h_i$ we have
\[
 k|[z,w_0]|=\left|\left[z,\mathop{\boxplus}_{i=0}^{k-1}w_i\right]\right|
 \le\|z\|\sqrt{ka}.
\]
Hence $[z,w_i]=0$ and, by invariance under changes of basis,
$[z,F_X(d_j)]=0$ for each $j$.

Since $c$ is opposite to $\iota z$, \eqref{eq:invarplane}
gives $-[A_1,z]\ge-\epsilon\|z\|$. The same bound holds
for each $A_i$ by invariance. Pairing with $z$ is additive
and continuous, so for the successive means $b_k$ we have
\[
 [u,z]=[b,z]+\tfrac n2[h_0,z]
 =\lim_k[b_k,z]=\lim_k\frac1k\sum_{i=1}^k[A_i,z]
 \le\epsilon\|z\| .
\]
Both $u$ and $u^\vee$ are fixed
by the tail group.
Let $z$ be the symmetric mean of
$(0\,i)u^\vee$ over all positions $i$.

Write $z_i=(0\,i)u^\vee$. A finite permutation carries
$z_i$ to $z_{\pi i}$ since $(0\,\pi i)\pi(0\,i)$ fixes
position zero. Each finitary linear change fixes $z_i$
for all sufficiently remote $i$. Hence the mean $z$ is
invariant. Moreover $[u,z_i]=[u,\tau u^\vee]$ for $i>0$
by permutations fixing zero. Lemma~\ref{res:sabsMean}
and $\|z\|\le\|u^\vee\|$ give
\[
 [u,\tau u^\vee]\le[u,z]\le\epsilon\|u^\vee\|.
\]

Pass to an ultrapower along $\epsilon\downarrow0$, using
the embedding of the generated lattices into the ambient
minimal target before forming the ultrapower.
The tail bound
allows rounding and clipping uniformly.

Indeed clip and round the input flags in each space to a
common finite grid of mesh $1/q$, $q$ a power of $P$.
The finite lists of resulting steps give flags in the
ultrapower. Their distance from the original flags is bounded
by the uniform clipping error plus $1/q$, by the joint rank
formula. This procedure uses the sequences of rounded steps
even at atoms of the limiting laws.

At this fixed level the output norm is determined by finitely
many ranks of Taylor solution spaces, by the integral scaling
calculation below. These ranks pass to the ultralimit. The
Lipschitz bound then gives passage to the limit for $T$ as
the clipping radius and $q$ increase.

For finite sums, clipping the summands changes the sum by
at most the sum of the clipping errors. The clipped sums are
uniformly bounded in weight by the two-flag law, and pass
to the ultraproduct by finite rounding. For a symmetric mean
first use its first $k$ terms, with error bounded uniformly by
$\sup\|A_1\|/\sqrt{k}$ by Lemma~\ref{res:sabsMean}, and then
let $k\to\infty$. This applies also to the dual family.
Thus \eqref{eq:planehalf} holds for both families with the
same $s$. Indeed let $J(x,y)=(-y,x)$ and identify row
covectors with columns by transpose. The annihilator of
$d$ is represented by $Jd$, and $J^2d=-d$. Hence
$L_{X^\vee}([d])=L_X([Jd])$. The projective change $J$
preserves the interpolant norm, also in characteristic two.
Put $w=\tau u^\vee$.
In the limit
\[
 [u,w]\le0,\qquad [\sigma,w]\ge\|w\|^2,\qquad
 s\le\|u\|^2+\|w\|^2\le[\sigma,u\boxplus w]
 \le\sqrt{s}\sqrt{\|u\|^2+\|w\|^2}.
\]
Writing $D=\|u\|^2+\|w\|^2$, we obtain $s\le D$ and
$D^2\le sD$, so $D=s$ even when $s=0$.
By \eqref{eq:planehalf} each summand is at least $s/2$.
Hence $2\|u\|^2=s$. This proves the reduction to
the simultaneous approximation below.

\subsection{Evaluation using a split flag at a node}
We establish the estimate \eqref{eq:planetwo} for a particular
family. We need a modified evaluation of a saturated step $B$
at a point with local parameter $t$. Let $c,c'$ be opposite
integral flags with weights in $[-R,R]$. Their common splitting
is denoted by $C_j$, of weight $R-j$ for $c$, $0\le j\le2R$.
In a jet $\sum_i t^i b_i$ of $B$ impose
\[
 b_i\in c_{R-i+\one_{i<j}}\qquad(0\le i\le 2R).
\]

Take the image of $b_j$ modulo $c_{R-j+1}$ inside
$c_{R-j}/c_{R-j+1}=C_j$.
Denote the direct sum of the resulting
images by $E_c B$.
The splitting is part of the notation.
This operation preserves inclusion and rank.

Write $J^a B$ for the limiting jet image of length $a$,
with $J^0B=0$. It has rank $ar_B$ by the argument of
Lemma~\ref{res:sitloss}. Truncation onto $J^{a-1}B$ is
surjective, since it is so on the individual degree images
and these increase in a fixed trivialization. Its kernel
therefore has rank $r_B$. Also
\[
 \ker(J^a B\longrightarrow J^1B)=tJ^{a-1}B\qquad(a\ge1).
\]
Indeed multiplication by the linear form defining $t$ gives
inclusion, and both sides have rank $(a-1)r_B$.

Let $K_j$ be the subspace of $J^{2R+1}B$ with the displayed
constraints. The kernel of the projection at order $j$ to
$C_j$ is $K_{j+1}$. The first coefficient in $K_{2R+1}$
vanishes, so division by $t$ identifies this last space with
the shorter jets satisfying $b_i\in c_{R-i}$ for $0\le i<2R$.
Truncation of $K_0$ maps onto the same space with kernel of
rank $r_B$, since $c_{-R}$ is the full space. Thus
\[
 r(E_c B)=\sum_{j=0}^{2R}\big(r(K_j)-r(K_{j+1})\big)
 =r(K_0)-r(K_{2R+1})=r_B.
\]

Triangular change of parameter or multiplication
by a unit preserves the constraints and scales each quotient
image by a nonzero scalar.
On a constant step $Z$ the $j$th image is precisely the
projection of $Z\cap c_{R-j}$ onto $C_j$, since one may set
all other coefficients to zero. Thus $E_c$ gives the grading
by $c$ with the pieces identified by $c'$.
For any two finite-deficit steps $B,D$,
\[
 r(E_cB\cap E_cD)\ge r(E_c(B\cap D))=r_{B\cap D}.
\]
The individual ranks are unchanged. Hence the operation
preserves the laws of flags and contracts distance. Indeed
for finite flags, after a common translation to nonnegative weights, integration
of the intersection ranks increases the pairing while preserving
both norms. The translation does not affect distance.

Use $c$ at level $j_0$ with $q=P^{j_0}$.
At level $j_0+k$
use $P^kc$ and its scaled opposite.
This is consistent under
pullback.
For $l=P^k$ use parameters $t,T$ at the old point and its
inverse Frobenius image with $t=T^l$. Write $F_lB$ for the
pullback. The jet formula of Section~\ref{sec:node}, truncated
at length $2lR+1$, gives
\[
 J^{2lR+1}(F_lB)=(J^{2R+1}B)(T^l)\oplus
 \bigoplus_{a=1}^{l-1}T^a(J^{2R}B)(T^l).
\]
The only nonzero bands of $lc$ occur at indices $lj$,
$0\le j\le 2R$.
In class zero the conditions for this band are
\[
 (lc)_{lR-li+\one_{i<j}}=c_{R-i+\one_{i<j}}
 \qquad(0\le i\le 2R)
\]
by integrality. The class has exactly $2R+1$ coefficients,
and all other classes may be set to zero.
Thus
evaluation extends to the completed space of tests.
We denote
it by $E_{c,q}$, specifying the point when necessary.

We recall explicitly the scaling for the binary interpolation
itself.
For integral input and integer radii multiply all
weights and radii by $l=P^k$.
In a chart with infinity off
the nodes, write the polynomial as
$\sum_{i<l}X^i B_i(X^l)$.

At a root node $a$ the coefficients of orders $lh$ through
$lh+l-1$ are obtained from the order $h$ coefficients of the
$B_i$ at $a^l$ by the triangular matrix for $(a+t)^i$,
$0\le i<l$. Its diagonal entries are one. For $0\le a<l$
and an old datum $z$,
\[
 (lz)_{lR-lh-a}=z_{\lceil R-h-a/l\rceil}=z_{R-h}.
\]
Thus the inverse triangular matrix preserves the conditions,
so they separate on the $B_i$ even when their degree bounds
differ.

Thus the new degree $<e$ solution space splits
into the old spaces with degree bounds
$\max(0,\lceil(e-i)/l\rceil)$.
At the corresponding root
node use $a^l$ for the old argument.
At the level of saturated spans put $m=\lceil e/l\rceil$.
In homogeneous coordinates the class zero contains
$Y^{e-1-l(m-1)}F(X^l,Y^l)$ for every old solution $F$ of
degree $m-1$. Saturation removes the power of $Y$.
Every lower degree solution becomes one of degree $m-1$
after multiplication by a power of $Y$. Thus every class
lies in the saturated span of the pullbacks of these $F$.
Conversely a relation placing an old form in the saturation
pulls back to such a relation for its image. The pullback of
a saturated step is saturated by the division argument in
Section~\ref{sec:node}. Hence the two saturated spans agree.

Write $S$ for the sum of the old radii. At the new threshold
$lS+1-e$ the old threshold is
\[
 \left\lceil\frac{lS+1-e}{l}\right\rceil
 =S+1-\lceil e/l\rceil .
\]
Thus the new output is the pullback of the old output with
weights multiplied by $l$. At integral data the binary rank
counts therefore give the limiting law exactly.

\paragraph{The plane count.}
Put $n=P+1$, $N=P^2+P+1$. In the variables $X,Y,Z$ take the
$N$ linear forms over $\mathbb F_P$ up to scalars. Distinguish
$X$, and write the others as
\[
 L_{j,r}=Y_j+rX,\qquad
 Y_j=Y+jZ,\quad Y_\infty=Z,\qquad r\in\mathbb F_P .
\]
Give each form $L$ an integral flag $z_L$ with weights in
$[-R,R]$, with $z_X=c$ as above. For every pencil $\lambda$
of the $n$ forms through a rational point let $W_\lambda$
be their binary interpolant, using the coefficient directions
of the forms as nodes, or equivalently their kernels under
the projective duality of the line. For $\lambda_j$, the
pencil containing $X$ and the $L_{j,r}$, set
\[
 H_j=E_c W_{\lambda_j}\quad\text{at the node of }X,
 \qquad W=\mathcal I((H_j)_j),\qquad U=W(\infty)\boxplus P c'.
\]
The last interpolation uses the directions of $Y_j$.

Each $H_j$ splits over the $C_i$, so the output does also.
\begin{proposition}[Interpolation on pencils of lines]
For\label{res:absplane} the integral flags $z_L$ and modified evaluation at $X$ above,
\begin{equation}\label{eq:projectivecount}
 \sum_\lambda\|W_\lambda\|^2-P\sum_L\|z_L\|^2\le\|U\|^2.
\end{equation}
\end{proposition}
\begin{proof}
Let $\mathcal E_d$ consist of ternary forms of degree $d$
whose coefficient of order $i$ normal to $L=0$ lies in
$(z_L)_{R-i}$, for all $L,i$. In coordinates starting with
$L$ this applies to every monomial with exponent $i$ of $L$.
It is independent of the complementary coordinates since
the allowed spaces increase with $i$. Put
\[
 A(x,h)=\mathbb E(h-x),\qquad
 B(x,h)=\mathbb E\binom{h-x}{2},\qquad \binom{u}{2}=u(u-1)/2,
\]
where expectations use the rank law of the indicated flag.
For all large $d$ the codimension imposed by one line is
\[
 \mathbb E\sum_{0\le i<R-z_L}(d-i+1)
 =(d+1)A(z_L,R)-B(z_L,R).
\]

At each point of intersection retain jets of total degree
$<k$ with $k>2nR$.
At the point choose coordinates $U_1,U_2$ vanishing there
and a third coordinate equal to one in the affine chart.
The $n$ incident forms are linear in $U_1,U_2$ alone, so the
conditions separate by total degree $h<k$. In degree $h$
the joint solution space is the binary space $V_{h+1}$ for
the pencil. Summing \eqref{eq:satfibre} over the degrees gives
\[
 r(V_{h+1})=\sum_{e=1}^{h+1}r((W_\lambda)_{nR+1-e})
 =\mathbb E(h+1-nR+W_\lambda)_+ .
\]
For a single line the rank is $\mathbb E(h+1-R+z_L)_+$.
Since
\[
 \sum_{h=0}^{k-1}\min(h+1,u)=ku-\binom u2\quad
 (u=0,\ldots,k),\qquad
 m(W_\lambda)=\sum_{L\in\lambda}m(z_L),
\]
and $0\le nR-W_\lambda\le 2nR<k$, the joint local
codimension is $k A(W_\lambda,nR)-B(W_\lambda,nR)$.
The sum of the individual local codimensions exceeds it by
\[
 B(W_\lambda,nR)-\sum_{L\in\lambda}B(z_L,R).
\]
These excesses add as lower bounds for the redundancy of
the global constraints.
Indeed the jet map at a point on $L$ carries the global
condition at $L$ into the corresponding local condition.
It therefore induces a map from the individual global
quotient for $L$ to the sum of its local quotients at the
$n$ incident points. This map is onto for large $d$.

Explicitly, for each point $a$ take
$G_a=\prod_{b\ne a}L_{ab}^k$ with $L_{ab}(b)=0$ and
$L_{ab}(a)\ne0$. Multiply the prescribed jet at $a$ by
$G_a^{-1}$ in local coordinates modulo terms of degree $k$,
homogenize to degree $d-k(N-1)$ using a coordinate nonzero
at $a$, and multiply by $G_a$. This works for
$d\ge k(N-1)+k-1$.

For each point the global diagonal image maps into the joint
local image, since every line there sees the same jet.
The codimension of the global diagonal image in the sum
of the individual quotients is
\[
 \sum_L\big((d+1)A(z_L,R)-B(z_L,R)\big)
 -\binom{d+2}2+r(\mathcal E_d).
\]
By surjectivity this is at least the sum of the local
excesses. Each line belongs to $n=P+1$ pencils, so
\begin{align}
 r(\mathcal E_d)\ge{}&\binom{d+2}2-(d+1)\sum_L A(z_L,R)
 -P\sum_L B(z_L,R)+\sum_\lambda B(W_\lambda,nR).
 \label{eq:planebelow}
\end{align}

For the upper bound let $\mathcal E_d^{(i)}$ impose the
stronger condition $c_{R-u+1}$ at exponents $u<i$ of $X$,
retaining all the other conditions. Then
\[
 \mathcal E_d^{(0)}=\mathcal E_d,\qquad
 \mathcal E_d^{(d+1)}=X\mathcal E_{d-1}.
\]
Indeed $c_{R+1}=0$, and division by $X$ restores the original
thresholds. At each other line use $X$ as a complementary
coordinate, so divisibility by $X$ simply shifts a monomial
index without changing the normal order.

Take $\mathcal E_{-1}=0$.
For $0\le i\le d$ project the coefficient of $X^i$ onto
$C_i$ and denote the image of $\mathcal E_d^{(i)}$ by $I_i$,
taking $C_i=0$ for $i>2R$. Its kernel is
$\mathcal E_d^{(i+1)}$. Hence
\[
 r(\mathcal E_d)-r(\mathcal E_{d-1})=\sum_{i=0}^d r(I_i).
\]
The elements of $I_i$ are binary forms of degree $d-i$ in $Y,Z$.
At $Y_j$ their coefficients of normal order $k$ lie in
\[
 C_i\cap (H_j)_{nR-i-k}.
\]
Choose $Z_j$ so that $Y_j,Z_j$ form a basis of the linear
forms in $Y,Z$. In a representative in $\mathcal E_d^{(i)}$
take the coefficient of $Z_j^{d-i-k}$, a binary form in
$X,Y_j$ of degree $i+k$. Since the lines in $\lambda_j$
use only $X,Y_j$, the form satisfies their pencil conditions.
It therefore belongs to $V_{i+k+1}$ and hence to the saturated
step of $W_{\lambda_j}$ at $nR-i-k$.
In the parameter $X/Y_j$ its coefficients below order $i$
satisfy the stronger conditions at $X$. Projecting the
coefficient of order $i$ to $C_i$ is exactly the operation
defining $E_c$ and gives the asserted inclusion.

On $C_i$ these binary conditions are the ones for $H_j$
with every radius decreased from $nR$ to $nR-i$.
Indeed multiplication by $\prod_j Y_j^i$ raises the order at
each node by $i$ up to a unit, which preserves the nested
conditions. This embeds $I_i$ into the solution space of
degree $d-i+ni$ with the original radii. We claim
\[
r(I_i)\le\sum_{r=0}^{d-i}r\big(C_i\cap W(\infty)_{n^2R-ni-r}\big).
\]
For clarity, the last bound uses the divisibility by
$\prod_j Y_j^i$.
Filter the image by successive orders of
vanishing at a general point away from the nodes.
The order
is at most $d-i$ for a nonzero form.

Write $a=d-i+ni$ and let $j$ denote the vanishing order.
After division by the $j$th power of the general linear
form the quotient satisfies the same conditions at all
nodes, since the divisor is a unit there. The leading
coefficient thus belongs to the evaluation of the solution
space of degree $a-j$ on $C_i$. Its rank by
\eqref{eq:satfibre} is
$r(C_i\cap W(\infty)_{n^2R-a+j})$. Indeed the conditions
split over the $C_i$, and on each piece the saturated fibre
has the same rank at every point by Lemma~\ref{res:sitloss},
including at infinity.
Summing for $0\le j\le d-i$ and setting $r=d-i-j$ gives
the displayed bound.

On $C_i$ the weight of $c'$ is $i-R$. Translation by $Pc'$
therefore changes the threshold to
\[
 n^2R-ni-r+P(i-R)=NR-i-r .
\]
For $h=i+r$ the contributing pieces $C_i$ with $i\le h$
are disjoint. Their ranks at threshold $NR-h$ add to at
most $r(U_{NR-h})$. Thus
\[
 r(\mathcal E_d)-r(\mathcal E_{d-1})
 \le\sum_{h=0}^d r(U_{NR-h}).
\]
Sum again to obtain for large $d$
\[
 r(\mathcal E_d)\le
 \binom{d+2}2-(d+1)A(U,NR)+B(U,NR).
\]
Indeed $|U|\le(n^2+P)R$ in the weight law. For
$u=NR-U$ and $d\ge2n^2R$ the double sum on each weight is
\[
 \sum_{h=\max(0,u)}^d(d+1-h)
 \le\sum_{h=u}^d(d+1-h)
 =\binom{d+2}2-(d+1)u+\binom u2 .
\]
Now $m(U)=\sum_L m(z_L)$ since the first interpolation
counts $c$ once for each of $n$ pencils and the final
translation subtracts $P$ copies.

Also
$\sum_\lambda m(W_\lambda)=n\sum_L m(z_L)$.
Thus $A(U,NR)=\sum_L A(z_L,R)$. Comparing with
\eqref{eq:planebelow} gives
\[
 0\le 2B(U,NR)+2P\sum_L B(z_L,R)-2\sum_\lambda B(W_\lambda,nR).
\]
Insert $2B(x,h)=h(h-1)-(2h-1)m(x)+\|x\|^2$.
The constant term vanishes by $N+P=n^2$ and $1+P=n$.
The coefficient of $\sum_L m(z_L)$ is
$-(2NR-1)-P(2R-1)+n(2nR-1)=0$.
This proves \eqref{eq:projectivecount}.
\end{proof}

At level $q=P^{j_0}$ use $c/q$ at $X$ and arbitrary real
data elsewhere, and use $E_{c,q}$ in the first evaluation.
Apply Proposition~\ref{res:absplane} at levels $ql$ with $l$ a power
of $P$, using $lc$ at $X$ and rounding the remaining scaled
weights.

Enlarging the common radius by $h\ge0$ leaves the modified
evaluation unchanged. Its nonzero bands move from $j$ to $j+h$.
The first $h$ coefficients must vanish, and division by $t^h$
recovers the old constraints by saturation. Conversely extend
the old jet by $h$ coefficients using truncation surjectivity
in rank and multiply by $t^h$. The last $h$ orders impose no
further condition.
For unbounded real inputs first clip, then round on the
grid $(ql)^{-1}\Z$. For fixed clipping radius the error
per rounded flag is at most $(ql)^{-1}$. Divide the inequality
by $(ql)^2$ and let $l\to\infty$, then remove the clipping.
Both interpolations are continuous by the interpolation
distance bound, and the intervening evaluation is the same
contraction $E_{c,q}$ at all these levels. This proves the
inequality for the specified inputs, with final shift $Pc'/q$.

\paragraph{Why the modified evaluation is needed.}
Here is a rank-two example of \eqref{eq:projectivecount}.
Take $P=3$, $R=1$ and give each coordinate rank $1/2$.
Write $A_r=\langle(r,1)\rangle$ and
$A_\infty=\langle(1,0)\rangle$. Give $c$ weights $(1,-1)$
on the coordinate axes in this order and use the opposite
on the same splitting. On all other lines use weights $1,0$,
specifying the upper line by the table
\[
 \begin{array}{c|ccc}
  &r=0&r=1&r=2\\ \hline
 L_{j,r},\ j\ne\infty&A_0&A_1&A_2\\
 L_{\infty,r}&A_1&A_\infty&A_\infty
 \end{array}
\]
In a pencil the largest weight is $4-d_0$ if $d_0$ is the
least degree of a nonzero solution. The sum of the two weights
is the sum of the input weight sums by the mean formula.

For each finite $j$ the least degree in $\lambda_j$ is two,
with solution $X(-Y_j,X)$.
Indeed the second component must
be divisible by $X^2$, and if it vanishes the first must be
divisible by the three other forms.

The weights are $(2,1)$.
At $X=0$ the saturated upper step has generator $(-1,t)$
in the parameter $t=X/Y_j$.
Ordinary evaluation would give
$A_\infty$.
In a multiple $a(t)(-1,t)$ the condition
$b_1\in c_0=A_\infty$ forces $a(0)=0$.

Thus the image for
$C_0$ vanishes.
Taking $a(t)=t$ gives the second axis
at $C_2$.
Hence $H_j$ has weights $(1,2)$ in coordinate order.
In $\lambda_\infty$ the least degree is one with solution
$(Z,0)$, and both evaluations give weights $(3,0)$.

The nine remaining pencils have forms $D+jE,E$ with
$D=Y+aX$, $E=Z+bX$, $a,b\in\mathbb F_3$. For $b\ne0$
use $(aE-bD,E)$, and for $b=0$ use $E(a,1)$.
Indeed on $D+jE=0$ these specialize to $E(a+jb,1)$,
and on $E=0$ to $(-bD,0)$. A nonzero constant requires
$a+jb$ to be independent of $j$, hence $b=0$, and then the
direction at $E=0$ forces $a=1$. Thus eight pencils have weights $(3,1)$
and one has $(4,0)$. Doubling both sides to count dimensions,
we obtain
\[
 2\left(\sum_\lambda\|W_\lambda\|^2-P\sum_L\|z_L\|^2\right)
 =3\cdot5+9+8\cdot10+16-3(2+12)=78 .
\]
In the last binary interpolation the two coordinates
split, so their weights add separately. After the shift
by $3c'$ they give
\[
 3(1,2)+(3,0)+(-3,3)=(3,9),\qquad 2\|U\|^2=90 .
\]
The ordinary fibres instead give
$3(2,1)+(3,0)+(-3,3)=(6,6)$ and hence $72<78$.

\paragraph{Application to vector flags.}
Choose $c/q,c'/q$ by clipping and rounding $f_0,h_0$ on
their common splitting, with opposite rounding conventions,
so that both distances are at most $\delta$. Write
\[
 A(d)=E_{c,q}\mathcal I\big((F_X(\mathbf e_0+r d))_{r\in\mathbb F_P},
                              F_X(d)\big)
 \quad\text{at }r=0.
\]
Projective reparametrization proves scalar invariance, and
the tail group fixes the splitting, giving covariance.
All the flags have the law of the uncentered binary
interpolant in the distinguished plane.
Their mean weight
is zero and their squared norm is $v$, uniformly in the
rounding.

In \eqref{eq:projectivecount} take
$z_X=c/q$ and $z_{L_{j,r}}=F_X(d_j^{\rm tail}+r\mathbf e_0)$.
The $P^2$ pencils omitting $X$ have the form
\[
 D+jE,\ E,\qquad D=Y+\alpha X,\quad E=Z+\beta X,
 \qquad \alpha,\beta\in\mathbb F_P .
\]
Their vector directions are those of
$\mathbf e_1+\alpha\mathbf e_0$ and
$\mathbf e_2+\beta\mathbf e_0$ with the same projective
parametrization. By covariance each squared output norm is $v$.

The same holds for the remaining
pencils before rounding.
In these pencils inversion of the
parameter interchanges zero and infinity, so the modified
evaluations after rounding are at distance at most $\delta$
from $A(d_j^{\rm tail})$.

The evaluated output on the right
of \eqref{eq:projectivecount} consequently has norm at most
\[
 T((A(d_j^{\rm tail})\boxplus (P/n)h_0)_j)+(n+P)\delta .
\]
Indeed put $A_j=A(d_j^{\rm tail})$. The split flags $H_j$
allow the final shift $Pc'/q$ to be distributed equally
among the inputs, as in Lemma~\ref{res:sabsShift}. By
contraction of addition,
\[
 \sum_j d\big(H_j\boxplus (P/n)c'/q,\,
              A_j\boxplus(P/n)h_0\big)
 \le n\delta+P\delta .
\]
Applying Lemma~\ref{lem:evlip} gives the norm bound. Thus
\[
 n(\sqrt v-\delta)_+^2+P^2v
 -P\{(\sqrt a+\delta)^2+(N-1)a\}
 \le\big(T((A(d_j^{\rm tail})\boxplus (P/n)h_0)_j)
             +(n+P)\delta\big)^2 .
\]
Write $T_\delta=T((A_j\boxplus(P/n)h_0)_j)$ and
$e_\delta=(2P+1)\delta$. Since $n+P^2=N$,
\begin{align*}
 N(v-Pa)&\le T_\delta^2+2n\delta\sqrt v
       +P(2\delta\sqrt a+\delta^2)
       +2e_\delta T_\delta+e_\delta^2,\\
 T_\delta&\le n\sqrt v+P\sqrt a .
\end{align*}
The second bound follows by comparison with zero.
Thus the error tends to zero uniformly in the rounding for
fixed $P$. This gives \eqref{eq:planetwo} on passage to the
ultralimit, without requiring convergence of the $A_j$ in
the original space.

\paragraph{Refinement of the evaluation.}
We give the limiting argument needed to couple the two
families in \eqref{eq:crossplane}.
A grading by a finite
split integer weight $g$ will be denoted by $D_g$, with
each quotient identified with its band.

Explicitly it takes
a subspace $Z$ to the sum of the projections of
$Z\cap\{g\ge i\}$ to $\{g=i\}$.
Braces denote sums of bands.
All comparisons of several commuting weights use the common
refinement of their splittings.

Such a refinement exists
because the associated projections commute.
Indeed each
projection preserves both parts of every other cut and
hence commutes with its projection.
Their products give
the joint bands.

For real weights we need only countably
many cuts at a time, with their masses given by the joint
rank law.
At atoms use the one-sided limits of continuity
cuts, so the weight exactly at a threshold can consistently
be put in the upper band.

Let $h$ be an integer weight on the same splitting, with
values in a finite integer interval $I$. Set
$D^*_h(Z)=\sum_{i\in I}r(Z\cap\{h\ge i\})$.
Then
\begin{equation}\label{eq:gradeswitch}
 \delta(D_hD_g Z,D_gD_h Z)
 \le2\{D^*_h(D_g Z)-D^*_h(Z)\}.
\end{equation}
Indeed $D_g(Z\cap\{h\ge i\})\subset D_gZ\cap\{h\ge i\}$.
Projecting the smaller space to $\{h=i\}$ gives a subspace
of the $g$-grading of the projected $Z\cap\{h\ge i\}$,
since projection commutes with the $g$ cuts.

More precisely, put $A_i=D_g(Z\cap\{h\ge i\})$,
$B_i=D_gZ\cap\{h\ge i\}$ and let $\pi_i$ project to $\{h=i\}$.
Then $\bigoplus_i\pi_i A_i$ is contained in both iterated
gradings, and
\[
 \begin{aligned}
 r(Z)-\sum_i r(\pi_i A_i)
 &=\sum_i\big(r(\pi_i B_i)-r(\pi_i A_i)\big)\\
 &\le\sum_i(r(B_i)-r(A_i))
 =D_h^*(D_gZ)-D_h^*(Z).
 \end{aligned}
\]
Both gradings have rank $r(Z)$, proving \eqref{eq:gradeswitch}.
This also proves monotonicity of $D^*_h$
under grading.
A refinement of a grading followed in its
original order gives exactly the refined grading, by taking
successive quotients of the nested cuts.
In particular
$D_gD_{g_0}=D_g$ when the ordered bands of $g$ refine those
of $g_0$.

Here is a useful description on a single saturated step $B$
represented at level $q_0=P^f$. For a real split weight
$\alpha$ clipped to $[-\rho,\rho]$ put
\[
 x=\lfloor q_0\alpha\rfloor,\qquad
 \lambda=q_0\alpha-x,\qquad R_0=q_0\rho ,
\]
where $\rho$ is integral.
In its jets of length $2R_0+1$
take the subspace given by $b_i\in\{x\ge R_0-i\}$, and
project simultaneously to all the bands $\{x=R_0-i\}$
in the respective coefficients.
Identify their sum with
the coefficient space and call the image $Y$.

The kernel
imposes the strict inequalities everywhere, so $r(Y)=r_B$
by the previous jet calculation.
For $l$ a power of $P$
and an integer function $0\le g<l$ on a refinement of the
bands, one has
\begin{equation}\label{eq:residualgrade}
 E_{lx+g,lq_0}B=D_{-x}D_gY .
\end{equation}
To verify this take radius $l(R_0+1)$ and fix a target
band $x=x_*,\ g=g_*$.
Put $i_*=R_0-x_*$.
The index read
on this band is $l(i_*+1)-g_*$.
Only the residue class
$-g_*\bmod l$ matters, since the pullback jets split into
classes.

Write the indices in that class as $l(i+1)-g_*$.
For $g_*=0$ there is also an index zero. Its coefficient
vanishes since $lx+g\le l(R_0+1)-1$. Division by the
old parameter identifies the kernel of this constant
coefficient with the shorter jet space. For $g_*>0$ the
first index is $l-g_*$. In both cases $0\le i\le 2R_0$
therefore describes an ordinary old jet. Any further
coefficient is unrestricted, since for $i\ge 2R_0+1$,
\[
 l(x+i-R_0)+g-g_*\ge l-(l-1)=1 .
\]
Such tails exist by surjectivity of truncation.

On a component of weight $lx+g$ at old index $i$ the condition
is precisely
\[
 l(x+i-R_0)+g-g_*\ \ge\ \one_{i<i_*}.
\]
Since $0\le g,g_*<l$, this excludes $x+i<R_0$ and
allows $x+i>R_0$. On the boundary $x+i=R_0$ it says
\[
 g\ge g_*,\qquad
 g=g_*\ \Longrightarrow\ -x\ge -x_* .
\]
The boundary components together form $Y$.
Hence we first
intersect $Y$ with $\{g\ge g_*\}$ and project to $\{g=g_*\}$.
Within that image we intersect with $\{-x\ge -x_*\}$ and
project to $\{-x=-x_*\}$.
This is the indicated component of
$D_{-x}D_gY$.

Conversely lift through these two projections
and then to the old jet defining $Y$.
The displayed inequality
holds throughout the chosen residue class and we may take
all other classes zero.
This proves \eqref{eq:residualgrade}.

We record a uniform error convention.
If two integer
weights bounded by $Klq_0$ on a common splitting agree
off a set of rank $\epsilon$, the two evaluations on $B$
differ in step distance by at most
$2(2Kq_0+3)\epsilon$ for integral $K$.

Indeed in the old
jet of length $2Kq_0+1$ require all coefficients to avoid
the exceptional bands, with loss of rank at most
$(2Kq_0+1)\epsilon$.
To see the comparison explicitly,
put $R=lKq_0$.
In the pulled back jet, the class
$a\bmod l$, $0\le a<l$, uses the coefficients of indices
$li+a$ of the new jet, hence the coefficients of indices
$i$ of one old jet.

To read the band of weight $c_*$,
write $R-c_*=li_*+a$.
The constraints on the old jet
in this class are
\[
 li+c\ge R-a+\one_{i<i_*}
\]
on each component of weight $c$ at index $i$, and one
projects coefficient $i_*$ to the band $c_*$.
For $a>0$ the unused last old coefficient at $i=2Kq_0$
is unrestricted, since $li+c\ge R>R-a$. The other
residue classes can be set to zero.

Thus on a single old jet space, filter by increasing
$li+c$, breaking ties by increasing $i$. Keep precisely
the successive images for
\[
                  R-l<li+c\le R .
\]
For each band, $i=\lfloor(R-c)/l\rfloor$ is the unique index
in this range. The images sum to the modified evaluation.
On restricting to the good bands, each successive image loses
nonnegative rank. Summed over all weights these losses telescope
to the codimension of the restriction, which therefore also
bounds the sum over $R-l<li+c\le R$.
The restricted
images agree for the two weights, proving the bound.
Likewise
a change of an ordinary split grading off mass $\epsilon$
changes its image by at most $2\epsilon$, by first
restricting the argument to the common good bands.

Fix a finite partition whose projections commute with the
weight cuts and preserve every graded coefficient space of
the test. Allow a phase $\theta$ constant on each part,
$0\le\theta<1$. For powers $l,l'$ of $P$ put
\[
 c=\lfloor lq_0\alpha+\theta\rfloor,\qquad
 c'_{\!f}=\lfloor l'q_0\alpha\rfloor .
\]
Here the prime on $c'_{\!f}$ denotes a finer grid, not the
opposite. We claim that
\begin{equation}\label{eq:refineevaluation}
 \delta(E_{c'_{\!f},l'q_0}B,\,
      D_{c'_{\!f}}E_{c,lq_0}B)\longrightarrow0
\end{equation}
as $l$ increases and then $l'$ is taken sufficiently
large depending on the first grid. The estimate for the
first grid is uniform in the finite partition and phases,
provided the partition commutes with the splitting.

Here are details concerning boundary masses.
For the unshifted
grids $g_l=\lfloor l\lambda\rfloor$, the quantities
$D^*_{-x}(D_{g_l}Y)$ increase to a finite limit. Indeed
$l\mid l'$ implies $g_l=\lfloor g_{l'}/(l'/l)\rfloor$,
so $D_{g_{l'}}D_{g_l}Y=D_{g_{l'}}Y$. Apply monotonicity
in \eqref{eq:gradeswitch} and the upper bound
$(2R_0+1)r(Y)$. Fix $l_0$ so the remaining increase is
below $\epsilon$.

Work
separately on each part, using $g=\lfloor l\lambda+\theta\rfloor$.
Remove the portions strictly below and within $2/l$ of
the finitely many upper endpoints of the $l_0$ intervals,
including 1.
Their total mass tends to zero independently
of the phases, by continuity from above on the half-open
intervals excluding the endpoints.

On the remainder $g<l$
and its ordered bands refine the $l_0$ bands on each part.
After the partition and $g$ are fixed, remove also the
portions strictly below and within $2/l'$ of each upper
endpoint of a $g$ band on that part.

The additional mass
tends to zero.
The unshifted $g_{l'}$ now refines $g$ on
the remainder.
Write $\gamma$ for the mass of the union
of the two discarded sets, $d_0=2R_0+1$ and
\[
 \Phi_j(A)=D^*_{-x}(D_{g_j}A),\qquad I=[-R_0,R_0]\cap\Z .
\]

Let $Y_*$ be the intersection of $Y$ with the good bands.
It still splits over the partition. Since grading preserves
inclusions and ranks,
\[
 0\le r(Y)-r(Y_*)\le\gamma,\qquad
 0\le\Phi_j(Y)-\Phi_j(Y_*)\le d_0\gamma.
\]
The only possible carry $g=l$ lies in the first discarded
set. If $x=R_0$, clipping gives $\lambda=0$ and $g=0$.
Thus $c$ and $lx+\min(g,l-1)$ both lie in $[-lR_0,lR_0]$.
Replacing the former by the latter has error at most
$2(d_0+2)\gamma$ by the old jet bound with $K=\rho$.
In the two expressions furnished by \eqref{eq:residualgrade}
we may now replace $Y$ by $Y_*$ with total error at most
$2\gamma$, again by inclusion and conservation of rank.

Put $Z=D_gY_*$. The fine evaluation on these bands is
$D_{-x}D_{g_{l'}}Z$ and the graded coarse evaluation is
$D_{g_{l'}}D_{-x}Z$, since on an $x$ band the fine order
is the fractional order. Use \eqref{eq:gradeswitch} on each
part. The potential is additive over the parts and
$D^*_{-x}(Z)\ge\Phi_{l_0}(Y_*)$ by refinement there. Hence
\begin{align*}
 \delta(E_{c'_{\!f},l'q_0}B,D_{c'_{\!f}}E_{c,lq_0}B)
 &\le (2d_0+6)\gamma+2\big(\Phi_{l'}(Y_*)-\Phi_{l_0}(Y_*)\big)\\
 &\le (4d_0+6)\gamma+2\big(\Phi_{l'}(Y)-\Phi_{l_0}(Y)\big).
\end{align*}
For fixed $l_0$ the first discarded mass is uniformly small
for all large $l$. Only the threshold for $l'$ in the second
discard depends on the chosen partition and phases. The
last difference is at most $\epsilon$ for $l'\ge l_0$.
This proves \eqref{eq:refineevaluation}.

The assertion extends to the interpolant of a fixed finite
list if every partition considered splits its initial flags.
Indeed approximate by the interpolation at a fixed level
$q_0$ with integral rounded data.

This gives a finite flag
of saturated steps splitting over each such partition,
because all matrix, lattice and saturation operations
preserve the splitting.
Use \eqref{eq:refineevaluation}
on its finitely many steps.

Convergence in step distances
at fixed weights gives convergence in flag distance by
the finite joint rank formula.
The approximation error
on either side is bounded by the original error by contraction.

\paragraph{Coupling the two grids.}
Use the joint splitting of $\alpha=f_0$, $\beta=f_1$.
The centered interpolant $\xi$ of $L_X$ splits for
$V=\alpha\boxplus\beta$ and its opposite, since every input
does. We prove that for arbitrarily accurate roundings there
are levels $q,q'$ and a phase $0\le\theta<1$ such that
\begin{equation}\label{eq:phaseclose}
 d(E_{c',q'}\xi,D_{c'}E_{d,q}\xi)=o(1),
 \quad
 c'=\lfloor q'\alpha_\rho\rfloor,\qquad
 d=\lfloor-q\beta_\rho+\theta\rfloor ,
\end{equation}
at the node zero, where subscripts indicate clipping at
$\pm\rho$.
Again $c'$ denotes a refined weight.
Fix first a finite approximation as in the last paragraph
at level $q_0$.
Choose $\rho$ large.
For $q=lq_0$ partition
by the integer $m=\lfloor JqV\rfloor$, with the two extreme
tails combined into separate end bands beyond $2Jq\rho$.

For $0\le i<J$ use the phase
$\theta_m=\{(i-m)/J\}$ for $\alpha_\rho$ on each ordinary
band, and $i/J$ on each tail.
On every band the phases run through the same $J$ values once.
An integral shift of the weight on any one band of the
partition leaves its evaluation unchanged. Indeed the test
splits over this partition, so one can choose the radius
separately on each part. Increasing the radius by one
forces the first coefficient to vanish and leaves the last
unrestricted. Division by the parameter and truncation
recover the original constraints and images. For a shift
$c\mapsto c+b$ take radii $R$ and $R+b$ large enough for
the respective weights. The index $(R+b)-(c+b)=R-c$
and all inequalities on the coefficients are unchanged,
apart from an unrestricted tail.
On the ordinary band $m$, adding $\lfloor(i-m)/J\rfloor$
therefore gives the weight
\[
 \left\lfloor q\alpha_\rho+(i-m)/J\right\rfloor .
\]
Include $m=\pm 2Jq\rho$ among the ordinary bands. Where
$|\alpha|,|\beta|\le\rho$, the argument of the floor is
$-q\beta+i/J+\Delta$, with $\Delta=\{JqV\}/J\in[0,1/J)$.
The floors differ precisely when $\{-q\beta+i/J\}\in[1-\Delta,1)$.
Since $\Delta<1/J$, pointwise, even at an atom,
\[
 \sum_{i=0}^{J-1}\one_{\{\{-q\beta+i/J\}\in[1-\Delta,1)\}}\le1 .
\]
Averaging gives an $i$ for which the exceptional rank is at most
\[
 J^{-1}+\Pr(|\alpha|>\rho)+\Pr(|\beta|>\rho).
\]
The two weights have size at most $(3\rho+2)q$, taking no
shift on the tails.
Let $B_1,\ldots,B_m$ be the steps of the fixed approximation,
with weights in $[-H,H]$. By the old jet estimate the rank
distance between the two images at each step is at most
\[
 e=2\big(2(3\rho+2)q_0+3\big)
 \big(J^{-1}+\Pr(|\alpha|>\rho)+\Pr(|\beta|>\rho)\big).
\]
On the joint weight law, unequal weights are separated by
at least one of the step thresholds. A union bound gives
probability at most $me$, hence distance at most $2H\sqrt{me}$.
Since $\rho\Pr(|\alpha|>\rho)\to0$ and likewise for $\beta$,
choose $\rho$ first and $J$ next to make this error small.

Apply \eqref{eq:refineevaluation} with this clipping radius.
Choose $l$ large enough for all $m$ steps before fixing the
partition and the successful $i$, then take $q'$ sufficiently
large for the chosen partition and phases. With $\theta=i/J$
the preceding estimate compares the coarse evaluation with
$E_{d,q}$, since the integral shifts on the bands leave it
unchanged. Grading contracts this distance. The two replacements
of the original interpolant contribute at most twice the
initial approximation error, proving \eqref{eq:phaseclose}.

We check the other conditions of the approximation.
For
any listed $G$ all plane inputs of $X$ are parallel to
the line $V_G,V'_G$, and to the coordinate line at position
two.
This follows by taking a basis containing the specified
vector.

The rounding of the position zero line of $X$
respects those splittings.
Thus the evaluated $A_1$ is in
both parallel sets.
Pairing with $V_X$ gives $na$ by
additivity of mean weight on the bands.
For any embedding
and $c,c'$ in \eqref{eq:invarplane}, apply the same observation
on the bands of this line.

All input and evaluation steps
split there.
The first moment on each band is preserved by
modified evaluation and equals the sum of the input means.
This proves \eqref{eq:invarplane} with equality.
For $y=A_1$ put
$\Delta_i=-[y,f_i]-[y,h_i]\ge0$. Since $y$ splits for the
rounded line, the pairing estimate gives
\[
 \Delta_0\le 2\delta\sqrt v.
\]
Writing $f_1=V_X\boxplus h_0$ and $h_1=V'_X\boxplus f_0$
with $V'_X=h_0\boxplus h_1$, superadditivity gives
\[
 \Delta_1\le\Delta_0-[y,V_X]-[y,V'_X]=\Delta_0,\qquad
 na-\Delta_0\le[y,f_0]+[y,f_1]\le[y,V_X]=na .
\]
This gives \eqref{eq:planeone} with a vanishing error.
The same argument applies to the dual construction.

For the cross comparison, the uncentered interpolant equals
$\xi\boxplus(n/2)\bar V$ by splitting and translation.
The equality holds for graded tests as well as their laws.
For integral scalar shifts on a band, factoring the node
forms shifts the degree bound, and saturation removes the
common polynomial factor.

Pass to the limit on continuity
bands.
Modified evaluation preserves this translation since
it acts separately on these bands.
Hence the resulting
$\sigma$ is $E_{c',q'}\xi$.
For the dual centered data we have
\[
 \tau L_{X^\vee}(s)
  =\tfrac12\big(H_X((s,1))\boxplus F_X((1,-s))\big)=L_X(-s)
 \quad(s\in\mathbb F_P),\qquad
 \tau L_{X^\vee}(\infty)=L_X(\infty).
\]
Indeed the dual vector $(1,s)$ has annihilator $(-s,1)$
before the swap.
The change of parameter fixes zero and
scales the coefficient of order $i$ by $(-1)^i$, leaving
each quotient image unchanged.
The dual weight after the
swap rounds $-\beta$, so
$\tau\sigma^\vee=E_{d,q}\xi$.

The flag $\tau u^\vee$ splits for the rounded line $c'$
at position zero.
Indeed before the swap the dual tail
mean is parallel to the dual coordinate line at position
one, since the terms from every other tail position are
parallel to it by the position two calculation.

The added
coordinate term also splits there.
Thus $D_{c'}$ fixes
$\tau u^\vee$.
In particular, with $w=\tau u^\vee$ and
$\delta_1$ the distance in \eqref{eq:phaseclose}, we have
\[
 \begin{aligned}
 [\sigma,w]
 &\ge [D_{c'}(\tau\sigma^\vee),D_{c'}w]-\delta_1\|w\|\\
 &\ge [\sigma^\vee,u^\vee]
       -\delta_1\big(\sqrt v+\tfrac n2\sqrt a\big).
 \end{aligned}
\]
Indeed $D_{c'}$ contracts distance, preserves both norms and
fixes $w$. Also $\|w\|\le\sqrt v+\tfrac n2\sqrt a$ by
Lemma~\ref{res:sabsMean}. For \eqref{eq:crossplane} take
$\delta_1\le\epsilon/(1+\sqrt v+\tfrac n2\sqrt a)$.

Finally, on the first family perform ordinary grading by
successively finer finite roundings of the position zero
line of each listed system, once per system.
Each operation
acts in the same space by the chosen opposite, commutes
with the tail group, preserves laws and fixes the other
listed coordinate lines and their plane sums.

For a listed $G$ and a current output $y$, write
$\Delta_i(G,y)=-[y,f_i^G]-[y,h_i^G]$. Each grading fixes
both arguments $f_i^G,h_i^G$, so $\Delta_i(G,y)$ cannot
increase. If the two errors in rounding the opposite pair
at zero are at most $\eta$, the image splits on the rounded
bands, whence $\Delta_0(G,y)\le2\eta\sqrt v$ after this
grading. Since $y$ remains parallel to $V_G,V'_G$,
superadditivity gives
\[
 0\le\Delta_1(G,y)
 \le\Delta_0(G,y)-[y,V_G]-[y,V'_G]=\Delta_0(G,y).
\]
At position two the initial defect is zero. Thus the same bound
holds simultaneously for the whole list.

The invariant pairing condition persists since
the extra line in \eqref{eq:invarplane} splits every
embedded flag, so all these gradings preserve the means on
its bands.
The new $\sigma$ is the graded old one since
the line $V_X,V'_X$ splits both, and $\tau u^\vee$ is
fixed by every grading by the same tail argument applied
to the other listed systems.

Thus the cross inequality
persists.
For \eqref{eq:planetwo}, if $D$ is one of the
gradings and $y=A(d_j^{\rm tail})$, put $z=y\boxplus t h_0$.
Since $D$ fixes $h_0$, the midpoint bound and contraction give
\[
 \begin{aligned}
 d(Dz,Dy\boxplus t h_0)^2
 &\le \tfrac12 d(Dz,2Dy)^2+\tfrac12 d(Dz,2t h_0)^2
          -d(Dy,t h_0)^2\\
 &\le d(y,t h_0)^2-d(Dy,t h_0)^2 .
 \end{aligned}
\]
Expanding and using $[Dy,f_0]\ge[y,f_0]$ and
$[Dy,h_0]\le-[Dy,f_0]$ gives
\[
 d(D(y\boxplus t h_0),Dy\boxplus t h_0)^2
 \le 2t\{[Dy,h_0]-[y,h_0]\}
 \le -2t\{[y,f_0]+[y,h_0]\}.
\]
To sum the errors put $t=P/n$ and let
$\delta_0$ bound $-[y,f_0]-[y,h_0]$ on the initial $n$ inputs.
It also bounds this quantity after any number of these
gradings, since each fixes $f_0,h_0$ and can only increase
both pairings.

Grading all translated inputs can only increase their
interpolant norm by the first inequality of
\eqref{eq:gradeconv}. Its proof uses only the inclusions
for graded Taylor conditions and the fibre rank formula.
Moving the grading inside
the translation then contributes at most $n\sqrt{2t\delta_0}$ in
this norm by the interpolation Lipschitz bound.
Thus for
$r$ listed systems the total possible decrease of its square
is at most
\[
 2n(\sqrt v+t\sqrt a)\,rn\sqrt{2t\delta_0},
\]
since every interpolant norm here is bounded by the sum
of its input norms. The list and $P$ are fixed before the
choice of grids, and $\delta_0\to0$ by the position zero
calculation. This proves the simultaneous approximation
and hence the finite existence assertion.

\section{Lifting functions and identifying the measure}\label{split:lift}
Starting with the finite lists of Section~\ref{split:invariant},
we compute the norm of a lift and construct a family of functions
on one digit. Proposition~\ref{res:absmeasure} identifies the
measure used to compare interval constructions in
Section~\ref{sec:rescomp}.

\paragraph{Preservation of the norm for lifted functions.}
Let $D$ be a degeneration taking $X$ to the unit system $B_1$
of a family $B_\gamma$ as in Section~\ref{split:directions},
with measure $m$. In particular $B_{y\one_I}$ satisfies $(*)$
for each measurable $I\subseteq[1,P)$. A lift of $\gamma$
is a system $Y$ compatible with $X$ whose vector and covector
families map to those of $B_\gamma$.
\begin{proposition}[Norm of a lifted system]
For\label{res:abslift} a bounded nonnegative function $\gamma$ and any lift $Y$ of $\gamma$,
\begin{equation}\label{eq:lifteds}
 S(Y)^2=S(B_\gamma)^2
 =2\|n\gamma/2-c\|_2^2,\qquad c(y)=b_{\gamma(y)}(y),
 \quad b_0(y)=0 .
\end{equation}
\end{proposition}
\begin{proof}
For fixed $y$, the two limits of $nh-2b_h(y)$ at $h=yP^k$
are $(P-1)h$ and $-(P-1)h$. Hence $g_h(y)=|nh-2b_h(y)|$
is continuous and $n$-Lipschitz in $h$, including at zero
since $g_h(y)\le(P-1)h$. For simple $\gamma$ use the computation
of $g_h$ in Proposition~\ref{res:absgen} on each constant piece
and orthogonal addition. For simple $\gamma_i\to\gamma$ in $L^2(m)$,
\[
 \|g_{\gamma_i(\cdot)}-g_{\gamma(\cdot)}\|_2
 \le n\|\gamma_i-\gamma\|_2 .
\]
By continuity of interpolation this gives
\[
 S(Y)^2\le S(B_\gamma)^2
 =\tfrac12\int(n\gamma-2c)^2\dd m .
\]
The inequality is norm monotonicity under $D$.

Take a limiting family $A$ as in \eqref{eq:planeone} and
\eqref{eq:planetwo} for $Y$, retaining parallelism for $X$
as well.
This is possible by the finite approximation above,
which did not require the minimality reduction for the
construction of $A$.

Apply it in simultaneous ultrapowers
of source and target.
The degeneration acts on representatives
by contraction and all original systems embed diagonally.
Use $a,s,v,f_i,h_i$ for the quantities of $Y$ and put
\[
 g=[A_1,f_0]-na/2,\qquad
 z_j=D\big(A(d_j^{\rm tail})\boxplus(P/n)h_0\big).
\]
Thus $\|z_j\|^2=v+(P/n)^2a-2(P/n)(na/2+g)$ and
$T(z)^2\ge(P^2+P+1)(v-Pa)$. In the following plane on
positions one and two use $F_\psi,H_\psi,V_\psi,L_\psi$
for the flags of $B_\psi$.

We detail the orthogonality needed here.
If a flag $w$
belongs to the parallel sets of all unit pairs
$F_1(d),H_1(\phi)$ with $\phi(d)\ne0$ in a plane, their
pairings with $w$ are respectively a common number and
its negative.

Indeed the equalities connect any two vector
directions via a covector nonzero on both.
Superadditivity gives $[w,L_1(j)]\ge0$, since the two
summands defining $2L_1(j)$ have opposite pairings. For $i\ne j$,
\[
 0\le [w,L_1(i)]+[w,L_1(j)]
 \le [w,L_1(i)\boxplus L_1(j)]=0 .
\]
Thus every such pairing vanishes.
The closed set $\{u:[w,u]\ge0\}$ is stable under positive
dilation and addition. If $U$ interpolates data $u_i$ at
distinct nodes, \eqref{variational} on the constant test
$\bar w$ and contraction of evaluation give
\[
 \sum_i[w,u_i]=\Phi(\bar w)\le[\bar w,U]\le[w,U(s)] .
\]
Thus the set is stable under interpolation.
Proposition~\ref{res:absgen} on this plane now gives
$[w,L_\psi(j)]\ge0$ for every bounded nonnegative $\psi$,
hence equality by opposition.
If the same hypothesis
holds on the planes formed by a given dual pair and fresh
coordinates, average the centered flags as in
Lemma~\ref{res:sabsTail}. The varying summands on $k$ fresh
coordinates have mean of norm $\|\psi\|_2/\sqrt k$.
The two limiting function flags have nonnegative pairings
with $w$, hence both pairings vanish by opposition.

For $w=DA_1$ this applies to the pair in position two and
arbitrarily remote positions.
Indeed $A_1$ is parallel to
the unit pair of $X$ in position two, and the subgroup
fixing the first tail vector acts on all the other tail
positions.

These parallelisms survive under $D$.
This also
works for any transverse vector and covector in the tail
whose covector vanishes on the first tail vector, by
transport with that subgroup.
For $Db$ the same argument
works at every tail position by tail invariance.

The added term $(P/n)Dh_0$ is parallel and orthogonal to
the transverse pairs, since these are function pairs in
other coordinates.
Consequently for every $j$ we have
\[
 [z_j,F_\psi(e_j')]=[z_j,H_\psi(\phi_j)]=0,
\]
where $e_j'$ completes $d_j^{\rm tail}$ to a basis and
$\phi_j$ is dual to $e_j'$ in this basis. Here and below
when taking a sum along a line, additivity of pairing is
used with both other flags in its parallel set.

We may further grade by any finite succession of $V_\psi$
with nonnegative $\psi$.
At each step only the function pairs
in this plane are needed.
In any basis of it,
$V_\psi=F_\psi(d)\boxplus F_\psi(d')$ with opposite the
sum of the two dual flags.

Compatibility puts each of the
two coordinate lines of every function in the parallel set
of this sum.
Taking the basis adapted to a given transverse
pair proves the same assertion for that pair.
Grading
therefore keeps all these pairs opposite and preserves
all their compatible sums and pairings.

This argument
iterates, even if the full group action does not survive.
Write a tilde for the resulting images, allowing no further
grading.
The transverse equalities persist since neither
pairing can decrease and their sum is nonpositive.
Put
\[
 W(\psi)=\sum_j[\widetilde z_j,\widetilde V_\psi],\qquad
 C=\tfrac12\{n\sum_j\|z_j\|^2-T(z)^2\}-P\|c\|_2^2.
\]

By translation along the transverse line,
\[
 [\widetilde z_j,\widetilde V_\psi]
 =[\widetilde z_j,\widetilde F_\psi(d_j^{\rm tail})]
 =2[\widetilde z_j,\widetilde L_\psi(j)] .
\]
Take $\psi=c$ on a measurable set and $\psi=Pc$ on its
complement. Apart from $\{\psi=0\}$ the disjoint sets
$I_k=\{y:\psi(y)=P^ky\}$, $k\in\Z$, cover the domain.
On each the summand is $P^k B_{y\one_{I_k}}$.
Thus $(*)$ holds by scaling, orthogonal addition and passage
to the limit in $L^2$.
The images of its centered directions still reproduce.
Indeed their pairwise opposition gives the same upper bound
$(P-1)\|L_\psi(\infty)\|$ for the interpolant norm, while
degeneration gives the reverse inequality. The proof of
Lemma~\ref{res:sabsTriple} uses only these facts and the common
norm, so it applies without a group action on the graded target.

As in Proposition~\ref{res:absbounds}, reproduction and
\eqref{centerinterp} give gap $|n\omega-2P|=0$ at
$\omega=2P/n$. Homogeneity then gives
$T(((2/n)\widetilde L_\psi(j))_j)=0$.
Since $\|\widetilde L_\psi(j)\|^2=\|\psi\|_2^2/2$,
monotonicity on $z$, the distance bound and Cauchy's
inequality give
\[
 T(z)^2\le T(\widetilde z)^2\le n\sum_j
 d(\widetilde z_j,(2/n)\widetilde L_\psi(j))^2
 =n\sum_j\|z_j\|^2-2W(\psi)+2\|\psi\|_2^2.
\]
As $\psi^2=n\psi c-Pc^2$, it follows that
\begin{equation}\label{eq:profilecap}
 W(\psi)-n\langle\psi,c\rangle\le C
 \qquad(c\le\psi\le Pc).
\end{equation}
For the whole interval take $\psi=\sum_i t_i\psi_i$ with
endpoint selections $\psi_i$, $t_i\ge0$ and $\sum_i t_i=1$.
Grade successively along the images of $V_{\psi_i}$ and denote
the resulting functional by $W'$. Each such line becomes
central in its grading by \eqref{eq:centralgrade}. It remains
central in subsequent gradings since all their chain steps
split over its cuts and all subspaces in each quotient are
represented by subspaces between two chain steps. The compatible
sums are preserved, so
\[
 W(\psi)\le W'(\psi)=\sum_i t_iW'(\psi_i)
 \le C+n\langle\psi,c\rangle .
\]
The first inequality uses contraction and preservation of norms.
On $\{c>0\}$ put $a=(\psi-c)/((P-1)c)$ and set $a=0$
elsewhere. The endpoint selections
$\psi_j=c+(P-1)c\one_{\{a\ge j/k\}}$ satisfy
\[
 0\le\psi-k^{-1}\sum_{j=1}^k\psi_j\le (P-1)c/k .
\]
Pass to the limit in $L^2$.

Without further grading the summand
$[\smash{z_j},F_\psi(d_j^{\rm tail})]$ is unchanged on
removing $(P/n)Dh_0$. Indeed $D$ preserves the translation
along $f_0,h_0$, and $Dh_0$ is orthogonal to the second
argument. Hence by tail covariance and \eqref{eq:planeone},
\[
 W(\psi)=n[DA_1,F_\psi(\mathbf e_1)],\qquad
 W(\gamma)\ge n[A_1,f_1]=n(na/2-g).
\]
Since $n^2-(P^2+P+1)=P$ and $v=n^2a/2+s$, the plane
bound and the expression for $\|z_j\|^2$ give
\[
 \begin{aligned}
 2C+2P\|c\|_2^2
 &\le n^2v+P^2a-Pn^2a-2Png-(P^2+P+1)(v-Pa)\\
 &=P(v-2ng).
 \end{aligned}
\]
Use $c\le P\gamma\le Pc$ in \eqref{eq:profilecap}. We get
\[
 P\{n^2a/2-ng-n\langle\gamma,c\rangle\}
 \le C\le P\{n^2a/4+s/2-ng-\|c\|_2^2\}.
\]
As $D$ preserves norms, $a=\|F_\gamma(\mathbf e_0)\|^2
=\|\gamma\|_2^2$. Cancelling $ng$ gives
$s\ge2\|n\gamma/2-c\|_2^2$, proving \eqref{eq:lifteds}.
In particular \eqref{eq:profilecap} is an equality at
$\psi=P\gamma$ before further grading.
\end{proof}

Retain the notation of the proof of Proposition~\ref{res:abslift}.
\begin{lemma}[Splitting at a regular level]
Suppose\label{res:absregular} $\gamma=l>0$ is constant and
$m(\{y:l\in yP^\Z\})=0$. Then $c<Pl<Pc$ almost everywhere.
For $p_1=F_c(\mathbf e_1)$ we have $DA_1=Db\boxplus p_1$,
$[DA_1,Db]=[A_1,b]$ and $2\|u\|^2=s$.
\end{lemma}
\begin{proof}
The ceiling formula gives $l<c<Pl$ almost everywhere.
If $\|\psi-Pl\|_\infty\le K\epsilon$, put
$\psi_0=\max(c,\min(\psi,Pc))$. Then
\[
 \|\psi-\psi_0\|_2\le K\epsilon\,
 m\big(\{\min(Pl-c,Pc-Pl)\le K\epsilon\}\big)^{1/2}=o(\epsilon).
\]
The Lipschitz bound $\sqrt2\sum_j\|z_j\|+n\|c\|_2$ is
independent of all further gradings. Thus \eqref{eq:profilecap}
holds at $\psi$ with right side $C+o(\epsilon)$.
Without further grading, equality at $Pl$ and homogeneity
at $(1\pm\epsilon)Pl$ give $(1\pm\epsilon)C\le C+o(\epsilon)$,
hence $C=0$.

Next grade by $V_c$ and denote the new functional by $W'$.
Contraction and \eqref{eq:profilecap} force equality at $Pl$
again, and \eqref{eq:grtrans} gives $W'(c)=W(c)$.
The image of $V_c$ is central, so translation and the
preceding uniform estimate give
\[
 \begin{aligned}
 C+\epsilon\big(n\|c\|_2^2-W(c)\big)
 &= W'(Pl-\epsilon c)-n\langle Pl-\epsilon c,c\rangle\\
 &\le C+o(\epsilon).
 \end{aligned}
\]
Thus $W(c)\ge n\|c\|_2^2$.
We have proved, for $p_1=F_c(\mathbf e_1)$,
\begin{equation}\label{eq:liftedp}
 [DA_1,p_1]\ge\|p_1\|^2=n^2a/4+s/2-ng.
\end{equation}
Since $Db$ is parallel and orthogonal to the tail function
lines, $L=\|Db\boxplus p_1\|^2=\|b\|^2+\|p_1\|^2$.

By \eqref{eq:planehalf} and \eqref{eq:liftedp},
\[
 \begin{aligned}
 L&=v+\|u\|^2-s/2\ge v,\\
 L&=[A_1,b]+\|p_1\|^2
 \le [DA_1,Db]+[DA_1,p_1]\\
 &\le [DA_1,Db\boxplus p_1]\le\sqrt{vL}.
 \end{aligned}
\]
Here $[A_1,b]=\|b\|^2$ by Lemma~\ref{res:sabsMean} and
$[DA_1,Db]\ge[A_1,b]$ by contraction. Thus $L=v$ and
all the inequalities are equalities. Consequently
\begin{equation}\label{eq:liftedsplit}
 2\|u\|^2=s,\qquad DA_1=Db\boxplus p_1,\qquad
 [DA_1,Db]=[A_1,b].
\end{equation}
\end{proof}
\subsection{Variation at a regular level}
Keep $Y=lX$ with $l$ as in Lemma~\ref{res:absregular}. Use the
unmodified families from the plane count, before the extra
gradings for the finite list. For every old flag $z$ parallel
to $f_0,h_0$, the limiting family satisfies
\begin{equation}\label{eq:positivea}
 [A_1,z]\ge\sum_j[F_Y(d_j),z].
\end{equation}
Indeed the rounded split evaluation fixes the constant
$\bar z$ since $z$ splits over every rounded band. For the
uncentered interpolant $W_Y$, \eqref{variational} gives
\[
 \sum_j[F_Y(d_j),z]=\Phi_Y(\bar z)\le[W_Y,\bar z]
 \le[E_{e,q}W_Y,z].
\]
Pass to the limit through the chosen roundings.

Let $e,e'$ be opposite integral flags with weights in
$[-R,R]$ on the chosen splitting, $R$ a nonnegative integer.
For $q$ a power of $P$ we claim
\[
 \ell_0(y,W)-\ell_0(e/q,W)
 \le [E_{e,q}W,y\boxplus(e'/q)]
\]
whenever $y$ splits over the bands of $e$.
First take $q=1$, $W=\one_B$ for a saturated step $B$,
and bounded $y$.
In the jet of length $k$ grade by the total weights $e+i$
and within each weight by increasing coefficient index,
reading the earlier coefficients first.

The flag with weights
$y+i$ splits over these bands.
Grading can only increase
its pairing with the jet, and preserves the pairing for
$e+i$.
The difference after grading is therefore the sum
of the pairings with $y\boxplus e'$ on the successive
coefficient images.

Fix an integral total weight $a$ with $R\le a\le k-1-R$.
To read its component at $i_*=a-R+j$, $0\le j\le2R$, impose
\[
 b_i\in e_{a-i+\one_{i<i_*}}\qquad(0\le i<k).
\]
For $i<a-R$ this forces $b_i=0$. Divide by the local
parameter to the power $a-R$. The conditions on the next
$2R+1$ coefficients become
\[
 b_{a-R+s}\in e_{R-s+\one_{s<j}}\qquad(0\le s\le2R).
\]
The kernel formula for jets in the construction of $E_e$
justifies division by the local parameter, and surjectivity
of truncation gives all lifts of the next $2R+1$ coefficients.
There is no further restriction. Thus for each such $a$ the
sum of the quotient images is $E_eB$.
For $k>2R$ there are $k-2R$ such weights among
$-R,\ldots,k-1+R$. At any fixed total weight the ambient
summands are distinct bands of $e$, of total rank at most
one. Hence the other $4R$ weights contribute at most
$4R(\|y\|_\infty+R)$ in absolute value.

Divide by $k$ and use \eqref{eq:longjets} as $k\to\infty$.
Integrate over steps, using equality on the full step.
For a test at level $q'=P^f$ divisible by $q$, apply this
calculation to $q'y$ and $(q'/q)e$ with opposite $(q'/q)e'$.
Divide by $q'$ and use the consistency of the modified evaluation
under Frobenius pullback. Such levels are cofinal, so the bound
passes to all tests by \eqref{eq:jetmixed} and contraction.
Clipping $y$ on its bands and passing to the limit removes
the boundedness assumption.

For $Z$ compatible with $Y$, let $W_Z,W_Y$ be their uncentered
interpolants. Put
\[
 \begin{aligned}
 v(Z)&=T((F_Z(d_j))_j)^2,& b_*&=d(W_Z,W_Y),\\
 a_*&=n d(F_Z(\mathbf e_0),f_0),& \Delta&=\Phi_Z-\Phi_Y .
 \end{aligned}
\]
By \eqref{variational} and \eqref{eq:jetmixed},
\[
 v(Z)=\Phi_Y(W_Z)+\Delta(W_Z),\qquad
 |\Delta(W_Z)-\Delta(W_Y)|\le a_*b_*,
\]
since the $n$ distances at the nodes are equal by covariance.
Thus
\[
 \begin{aligned}
 v(Z)&\le [W_Y,W_Z]+\Delta(W_Y)+a_*b_*,\\
 2[W_Y,W_Z]&=v(Y)+v(Z)-b_*^2,\\
 v(Z)-v(Y)&\le 2\Delta(W_Y)+2a_*b_*-b_*^2
             \le 2\Delta(W_Y)+a_*^2.
 \end{aligned}
\]
A change of basis in the plane makes the local differences on
$W_Y$ equal at all nodes. Apply the preceding bound with
$y=F_Z(\mathbf e_0)$, which splits along the rounded line by
compatibility.

Put
$\delta=\max\{d(e/q,f_0),d(e'/q,h_0)\}$ and
$A_{1,q}=E_{e,q}W_Y$. By \eqref{eq:jetmixed} with the
zero test, and contraction of addition,
\[
 \begin{aligned}
 n^{-1}\Delta(W_Y)
 &\le [A_{1,q},y\boxplus(e'/q)]+\delta\|W_Y\|\\
 &\le [A_{1,q},y\boxplus h_0]+2\delta\sqrt{v(Y)} .
 \end{aligned}
\]
The error is independent of $Z$ and of the rounding phase.
Letting $\delta\to0$ gives
\[
 v(Z)\le v(Y)+2n[A_1,F_Z(\mathbf e_0)\boxplus h_0]
                 +n^2d(F_Z(\mathbf e_0),f_0)^2 .
\]
This holds in the extension for each $Z$ from the original
space, since the approximating estimate holds for every
such $Z$ along the same sequence.

Let $G$ be any old lift of a bounded function $\psi$, with
$G\le C_0X$. Write $C_0X=G+R$ in compatible systems.
For $t>0$ with $t(C_0+\|\psi\|_\infty)<l$ put
\[
 Z_+=lX+tG,\qquad Z_-=(l-tC_0)X+tR .
\]
The coordinate lines of $R$ are obtained by subtraction
on the common flats, so $R$ is compatible with $X$.
Applying the degeneration to these flats preserves the
subtraction since both opposite pairs survive. Thus $Z_\pm$
lift $l\pm t\psi$. On the line at zero one has
\[
 F_{Z_\pm}(\mathbf e_0)\boxplus h_0=tG_\pm,\qquad
 G_+=F_G(\mathbf e_0),\quad G_-=H_G(\mathbf e_0^*).
\]

In particular the two upper estimates give
\[
 \frac{v(Z_+)+v(Z_-)-2v(Y)}{2nt}
 \le [A_1,G_+]+[A_1,G_-]+nt\|G_+\|^2 .
\]

To evaluate the left side put
$g_h(y)=|nh-2b_h(y)|$. By \eqref{eq:lifteds} the
integrand for $v$ at function value $h$ is
$\Omega_y(h)=(n^2h^2+g_h(y)^2)/2$.
At $h=yP^j$ the two limiting values of $nh-2b_h(y)$
are $(P-1)h$ and $-(P-1)h$. Thus $g_h(y)$ is continuous,
with slopes of absolute value $n$ between its corners
and $0\le g_h(y)\le(P-1)h$. On $[0,2l]$ this gives
\[
 \left|\frac{\Omega_y(l+t\psi(y))+\Omega_y(l-t\psi(y))
                    -2\Omega_y(l)}{t}\right|
 \le 8n^2l\|\psi\|_\infty .
\]
Off the null set $l\in yP^\Z$ the function $\Omega_y$
is quadratic near $l$, even if $g_l(y)=0$.
The quotient
therefore tends to zero in $L^1(m)$.
We obtain
$0\le[A_1,G_+]+[A_1,G_-]$.
The reverse bound follows from opposition.

Apply \eqref{eq:positivea} at both ends of the plane line
of $G$ and of its coordinate line at position two.
For either pair the two lower bounds sum to zero, since
each input splits along that pair. Thus $A_1$ lies in both
parallel sets. For position one, write $G_i=F_G(\mathbf e_i)$
and $G_i'=H_G(\mathbf e_i^*)$. In the coordinate flat
\[
 G_1=V_G\boxplus G_0',\qquad G_1'=V_G'\boxplus G_0 .
\]
Superadditivity gives $[A_1,G_1]+[A_1,G_1']\ge0$ by the
plane and position zero equalities. Opposition gives equality.

In particular the limiting family is parallel in all the
required positions for every such old lift at once.

\paragraph{Selecting the image of the mean.}
For a bounded signed function $h$ write
\[
 R_i(h)=F_{h_+}(\mathbf e_i)\boxplus H_{h_-}(\mathbf e_i^*),
 \qquad r=nl/2-c .
\]
These signed coordinate maps are linear on their flats
and isometric for $L^2(m)$. We show that in an extension
by embeddings of source and target one may arrange
\begin{equation}\label{eq:meantarget}
 Du=R_0(r),\qquad Db=R_0(nl-c).
\end{equation}
All extensions here carry a degeneration agreeing on the
old spaces with the original one.

For the phase comparison this time use both evaluations
at the same level $q$.
In the proof of \eqref{eq:phaseclose}
keep all $J$ phases, without passing to the finer grid.
The mean over $i$ of the distances from the dual evaluation
to the evaluation using the bandwise phases tends to zero.

Indeed, fix an approximation with $m_0$ steps at level $q_0$
and weights in $[-H,H]$. Write $B_i,D_i$ for its evaluations
with bandwise phases and with the dual rounding after the
swap, respectively. The exceptional rank count in the proof
of \eqref{eq:phaseclose} gives
\[
 \begin{aligned}
 \frac1J\sum_{i<J}d(B_i,D_i)^2
 &\le 8H^2m_0\big(2(3\rho+2)q_0+3\big)\\
 &\quad{}\times
 \big(J^{-1}+\Pr(|\alpha|>\rho)+\Pr(|\beta|>\rho)\big).
 \end{aligned}
\]
First take $\rho$ large, then $J$ large. Cauchy's inequality
bounds the mean distance by the square root of this expression.
Returning to the interpolant adds at most twice the initial
approximation error by contraction.

Let $z$ be a fixed target flag in the parallel
set of $DV,DV'$ with $V=f_0\boxplus f_1$.
The average
pairing with $z$ after applying $D$ to the evaluations using
bandwise phases equals that for the ordinary phases $i/J$
on $\alpha$.

To see this, split at the finitely many cuts
of $V$ used for the partition.
At a boundary $a$ use the complementary steps for weights
$\ge a$ and $<a$ of $V$, the second given by the strict
cut of $V'$ at $-a$. They survive in the target since
$DV,DV'$ are opposite and $D$ preserves ranks and one-sided
limits. Write $E_m$ for the intervening bands. If a step $S$
splits over the bands then
\[
 \bigoplus_m D(S\cap E_m)\subseteq DS,\qquad
 \sum_m r(D(S\cap E_m))=r(S)=r(DS).
\]
Indeed the images lie in the corresponding disjoint target
bands. Thus the inclusion is equality, including at atoms.

Pairing with $z$ is the sum
of the band pairings.
On each band the phases are merely
permuted, since $i\mapsto i-m$ is a permutation modulo $J$.
Thus some common phase satisfies
\[
 [D\sigma,z]\ge[D(\tau\sigma^\vee),z]-o(1).
\]
The use of the centered interpolant and parameter negation
is exactly as in \eqref{eq:phaseclose}.

Choose $z=R_0(r)$, which splits along the indicated plane
line, and pass to simultaneous ultrapowers. For either
family \eqref{eq:liftedsplit} applies. Translation along
the surviving coordinate lines gives
\[
 D\sigma=Du\boxplus R_1(-r),\qquad
 D(\tau\sigma^\vee)=D(\tau u^\vee)\boxplus R_0(r).
\]
The mean $Db$ is orthogonal and parallel to all function
lines on the tail, as proved above, and the same holds for
$Du$.
For the swapped dual mean this applies at position
zero.
Hence
$[Du,R_0(r)]\ge\|R_0(r)\|^2=s/2=\|Du\|^2$.

This proves the first equality of \eqref{eq:meantarget},
and adding $(n/2)Df_0$ gives the second.
The families so
obtained also satisfy \eqref{eq:positivea} and the variation
argument, since neither required a particular choice of
phase.

\subsection{Lifting the vector family}
We use the norm identity \eqref{eq:lifteds} to extend a finite
family of lifts. Fix a positive regular level $l$ as in
Lemma~\ref{res:absregular}. Put $Y=lX$, $c(y)=b_l(y)$,
$n=P+1$, $a=(Y,Y)$, $s=S(Y)^2$ and $v=s+n^2a/2$.
In the plane calculation $f_i,h_i$ denote the two coordinate
flags of $Y$. Fix a finite list of old lifts $G$ of bounded
functions, each bounded in the system order by some multiple
of $X$.
Include $X$ itself. We construct, in an extension by embeddings,
vector flags $Q(d)$ mapping to $F_c(d)$, with the vector
identities and parallel to the listed coordinate lines. In
addition, for any old flag $z$ satisfying
\begin{equation}\label{eq:oldtest}
 [z,F_X(v)]+[z,H_X(\psi)]=0\quad
 \big(v_1=0,\ \psi(v)\ne0\big)
\end{equation}
we shall have $[z,Q(\mathbf e_0)]\ge0$.
It suffices for our use to impose this on any one given
old flag.

Embed source and target by the cycles shifting all old
coordinates into the tail, as in the construction of the
finite choice.
More explicitly take their simultaneous
ultrapowers, at first with the full action and all diagonal
systems.

For $\pi_k=(0\,1\,\dots\,k)$ and a fixed finitary change $g$,
the relations
\[
 \pi_k g=g^+\pi_k,\qquad D(\pi_k x)=\pi_k Dx
\]
hold for all sufficiently large $k$, where $g^+$ shifts
the action to positions $1,2,\ldots$. Thus the cycle
embeddings intertwine the old action with the tail action
and commute with degeneration. They identify each old
system with the tail restriction of the corresponding
diagonal system. We retain the full action on the diagonal
systems for the two mean constructions below.

Write $z$ also for the cycle image of the test.
It now
satisfies \eqref{eq:oldtest} with $v_2=0$, including vectors
and covectors using the new position zero.
Indeed $\pi_k^{-1}$ carries position two to one and
position zero to $k$. Thus for any fixed admissible pair
$(v,\psi)$ with $v_2=0$ we have
\[
 (\pi_k^{-1}v)_1=0,\qquad
 (\psi\pi_k)(\pi_k^{-1}v)=\psi(v)\ne0 .
\]
Apply \eqref{eq:oldtest} to these pairs and take the ultralimit.

In particular $z$ pairs to zero with every $F_X(v)$ for
$v_2=0$, $v\ne0$, and every $H_X(\psi)$ with $\psi$ nonzero
on that hyperplane.
Indeed two independent vectors in this hyperplane admit
a finite covector taking value one on both. For proportional
vectors use projective invariance. By \eqref{eq:oldtest}
all these vector pairings have a common value $t$, and the
corresponding covector pairings have value $-t$. For $k$
distinct indices other than two, superadditivity and the
coordinate norm law applied to the vector and covector sums
give
\[
 kt\le\|z\|\sqrt{k(X,X)},\qquad
 -kt\le\|z\|\sqrt{k(X,X)} .
\]
Let $k\to\infty$. This includes every nonzero covector with
coefficient zero at position two.

Apply \eqref{eq:meantarget} first to the dual system and
then to the original system in the resulting extension.
Denote the first residual by $u^*$, now viewed in the
original action. It is fixed by the tail group since inverse
transpose preserves this subgroup. Its image is $R_0(-r)$.

For the second application write $b,u,A_i$ as before. Set
\[
 b'=u^*\boxplus(n/2)h_0 .
\]
The variation argument for both applications gives
parallelism of the two means to all listed coordinate
lines, and also of $u^*$ to those lines.
Since $Dh_0=R_0(-l)$, the translation formula of
Lemma~\ref{res:sabsDeg} gives
\[
 Db'=R_0(-r-nl/2)=R_0(c-nl),\qquad Db=R_0(nl-c).
\]
Thus $\|b\|=\|b'\|$ and
$-\|b\|^2\le[b,b']\le[Db,Db']=-\|b\|^2$.
In particular $b,b'$ are opposite, and both are fixed
under the tail action. For either end $g$ of a listed
coordinate line, $[b,g]+[b',g]\le0$. Summing over both
ends gives zero by the parallelism just proved. Each
inequality is therefore an equality. This also applies
to the line at position zero.

Now restrict to the tail group. Embed source and target
diagonally in simultaneous ultrapowers. Separately, grade
the source by $b$, using finite continuity cuts whose scalar
approximations converge to $b$
in squared mean. Identify each successive quotient with its
band by the complementary cuts supplied by $b'$. Denote the
ultralimit of these split gradings by $C$. Its image consists
of flags parallel to $b,b'$ since each finite image splits
along the corresponding approximating line and both directions
converge.

Since both $b,b'$ are fixed, the cut subspaces and band
identifications are equivariant for the tail action.
The map $C$ satisfies \eqref{eq:grtrans}--\eqref{eq:grmetric}
by Lemma~\ref{res:absgrade}, since identification of each
quotient with its band preserves rank and intersections.
For a flag parallel to $b,b'$ each step splits over the
bands by Proposition~\ref{res:sabsSplit}. Each finite
grading then returns that step, so $C$ agrees with the
diagonal embedding on this parallel set.
Denote the extended degeneration by $D$ as
well.
We claim
\[
 D C A_1= D A_1
\]
where the right side is diagonally embedded.
Indeed
$DA_1=Db\boxplus p_1$ is parallel to $Db,Db'$ since
$Db,Db'$ are signed function lines at position zero.
By \eqref{eq:liftedsplit} the pairing with $b$ is preserved.

For $S=(A_1)_t$ and $B=b_w$ put
\[
 \epsilon(t,w)=r(DS\cap DB)-r(S\cap B)\ge0.
\]
Indeed $D(S\cap B)\subseteq DS\cap DB$. Integration on
$[-R,R]^2$ gives the difference of pairings of the two
pairs clipped at $\pm R$, since their marginal laws agree.
By $L^2$ convergence and \eqref{eq:liftedsplit},
\[
 \int_{\R^2}\epsilon(t,w)\dd t\,\dd w
 =[DA_1,Db]-[A_1,b]=0 .
\]
At any pair of continuity cuts $\epsilon$ is continuous by
contraction of intersections in rank distance. Hence it
vanishes there and $D(S\cap B)=DS\cap DB$ by strictness
of rank.

For consecutive nested cuts $B_1\subset B_2$ denote by
$B_1'$ the complementary cut from $b'$ and put
\[
 E=B_2\cap B_1',\qquad
 S_E=((S\cap B_2)+B_1)\cap E .
\]
The splitting $B_2=B_1\oplus E$ persists under $D$ because
$Db,Db'$ are opposite and all cut ranks are preserved. In
particular $DE=DB_2\cap DB_1'$. By the intersection equalities
at both cuts,
\begin{align*}
 D((S\cap B_2)+B_1)&=(DS\cap DB_2)+DB_1,\\
 r(S_E)&=r(S\cap B_2)-r(S\cap B_1)\\
 &=r(DS\cap DB_2)-r(DS\cap DB_1).
\end{align*}
Indeed the first inclusion from right to left is immediate,
and the ranks agree by modularity. It follows that
\[
 DS_E=((DS\cap DB_2)+DB_1)\cap DE
\]
by inclusion and the second rank identity. The images of these
steps for different bands lie in independent summands, so
$D(\bigoplus_E S_E)=\bigoplus_E DS_E$. Since $DA_1$ is parallel
to $Db,Db'$, each of its steps splits over the target bands.
The last sum is therefore $DS$. This proves commutation on
the continuity steps of $A_1$ for each finite grading.
Approximate $A_1$ by clipping and rounding at continuity levels.
Contraction on both sides and then passage to the ultralimit
give $DCA_1=DA_1$.

Put $Q(d)=CA(d)\boxplus b'$ for tail directions. Since $CA(d)$
is parallel to $b,b'$ and their images are opposite, the
translation argument of Lemma~\ref{res:sabsDeg} gives
\[
 DQ(d)=DCA(d)\boxplus Db'
      =(Db\boxplus F_c(d))\boxplus Db'=F_c(d)
\]
by covariance. For distinct projective directions $d,e$,
$t=[Q(d),Q(e)]\le[F_c(d),F_c(e)]=0$ by contraction.
The value $t$ is independent of the pair by tail covariance.

We give the common translation calculation for this grading.
Since $C$ fixes $b,b'$ and the position zero line, we have
\[
 [CA(d),b]=[A(d),b]=\|b\|^2,\qquad
 [CA(d),f_0]=[A(d),f_0]=[b,f_0]=:h.
\]
The first equality of pairings uses \eqref{eq:grtrans},
the second Lemma~\ref{res:sabsDeg} for $C$ and the line
$f_0,h_0$. Thus $\|Q(d)\|^2=v-\|b\|^2$ and $Q(d)$
pairs to zero with $b,b',f_0,h_0$. Put
\[
 w=b\boxplus(P/n)h_0,\qquad w'=b'\boxplus(P/n)f_0 .
\]
These are opposite by Lemma~\ref{res:sabsTrans}. Both
pairings of $Q(d)$ with $w,w'$ are nonnegative by
superadditivity, hence zero. Commutation of the translations
on their common parallel set gives
\[
 C(A(d)\boxplus(P/n)h_0)=Q(d)\boxplus w,\qquad
 n^2\|w\|^2=n^2\|b\|^2+P^2a-2Pnh .
\]
Applying degeneration monotonicity to \eqref{eq:planetwo}
and Lemma~\ref{res:sabsShift} gives
\[
 T((Q(d_j^{\rm tail}))_j)^2
 \ge (P^2+P+1)(v-Pa)-n^2\|w\|^2 .
\]
Substituting $nh=\|b\|^2+n^2a/4-\|u\|^2$ and
$2\|u\|^2=s$, then using \eqref{eq:sharpshear}, yields
\[
 (P^2+1)(v-\|b\|^2)
 \le T((Q(d_j^{\rm tail}))_j)^2
 \le (P^2+1)(v-\|b\|^2)+2Pt .
\]
Hence $t=0$ and Lemma~\ref{res:absshear} gives the vector
shear. Centering follows from the image law. The listed tail
coordinate lines are fixed by $C$. Both $CA_i$ and $b'$ lie
in their parallel sets by preservation of opposition and
parallelism, so the same holds for $Q(\mathbf e_i)$.

For $i\ge1$, $i\ne2$, let $g$ exchange positions one
and $i$, fixing zero. Apply \eqref{eq:positivea} to
$g^{-1}z$, which is still parallel to $f_0,h_0$. By
covariance,
\[
 [z,A_i]\ge\sum_j[z,F_Y(gd_j)]=0,
\]
since all $gd_j$ have zero coefficient at position two.

In the dual construction the vectors used off position two
are covectors nonzero on the original hyperplane, so the same
vanishing applies there. Write $A_i^*$ and $b^*$ for that
family and its mean. By Lemma~\ref{res:sabsMean},
\[
 [z,b]\ge\liminf_i[z,A_i]\ge0,\qquad
 [z,b^*]\ge\liminf_i[z,A_i^*]\ge0 .
\]
Indeed the successive means converge, and their pairings
with $z$ dominate the arithmetic means of the pairings;
the exceptional index two contributes $O(1/k)$ at length $k$.
The dual opposite at zero is $f_0$, so
\[
 [z,u^*]\ge[z,b^*]+(n/2)[z,f_0]\ge0,\qquad
 [z,b']\ge[z,u^*]+(n/2)[z,h_0]\ge0 .
\]
Since $[z,b]+[z,b']\le0$, both terms vanish. Hence
$Cz=z$ in the diagonal notation.
Consequently
\[
 [z,Q(\mathbf e_1)]\ge[Cz,CA_1]+[z,b']\ge[z,A_1]\ge0 .
\]
Renumbering the tail from zero proves the extra assertion.

\paragraph{Assembly of the lift.}
Apply the vector construction to the dual system, obtaining
covector flags $Q^*(\psi)$ mapping to $H_c(\psi)$.
In that
extension apply it to the original system, taking
$z=Q^*(\mathbf e_1^*)$.
This test satisfies
\eqref{eq:oldtest}.

It is parallel to the coordinate pair
at zero and fixed by the stabilizer of $\mathbf e_1^*$.
For $v_1=0$ normalize $\psi(v)=1$. Put
$w=\mathbf e_1-\psi(\mathbf e_1)v$. Then
\[
 \begin{pmatrix}\psi(v)&\psi(w)\\
 \mathbf e_1^*(v)&\mathbf e_1^*(w)\end{pmatrix}
 =\begin{pmatrix}1&0\\0&1\end{pmatrix}.
\]
Complete $v,w$ by a basis of $\ker\psi\cap\ker\mathbf e_1^*$
using only a finite change of coordinates. The first two dual
covectors are $\psi,\mathbf e_1^*$. Thus the corresponding
change $g$ fixes $z$ and carries the coordinate pair at zero
to $F_X(v),H_X(\psi)$. Pairing with $gz=z$ proves
\eqref{eq:oldtest}. Transport $Q^*$ by the embedding of
the second construction. Its image under degeneration is
still $H_c$ by commutation. The extra assertion and
contraction now give
\[
 0\le [Q(\mathbf e_0),Q^*(\mathbf e_1^*)]
 \le [F_c(\mathbf e_0),H_c(\mathbf e_1^*)]=0 .
\]
At position zero the two flags have equal norms, and
their pairing is bounded above by the negative of the
common squared norm, since their images are opposite.
Thus they are opposite. By a finite change of basis this
proves opposition whenever $\psi(v)\ne0$ and the displayed
orthogonality whenever $\psi(v)=0$ for nonzero $v,\psi$.
Together with centering, the two shears and the two
same-kind orthogonalities this gives a system $P_l$.
Both its vector and covector flags at coordinate positions
are parallel to every listed coordinate line, proving
compatibility. Its image is $B_c$.

Since $c(y)\in yP^\Z$, one has $b_{c(y)}(y)=c(y)$.
Proposition~\ref{res:abslift} applied first to $P_l$ and
then to $lX$ gives
\[
 S(P_l)^2=\tfrac12(P-1)^2\|c\|_2^2
         =(P-1)^2\|L_{P_l}(\infty)\|^2 .
\]
Thus $P_l$ satisfies $(*)$, and
\[
 S(lX)^2=2\|nl/2-c\|_2^2
       =d(nlL_X(\infty),2L_{P_l}(\infty))^2
\]
by preservation of compatible pairings.
Proposition~\ref{res:absbounds} gives $lX\le P_l\le PlX$,
so we may retain this lift at the next stage.
Two such compatible lifts at $s<t<Ps$ satisfy
$P_s\le P_t\le P P_s$.
Indeed $0<\log_P(t/y)-\log_P(s/y)<1$, so the two ceilings
differ by zero or one. Hence
\[
 \frac{b_t(y)}{b_s(y)},\quad\frac{P b_s(y)}{b_t(y)}
 \in\{1,P\},\qquad
 |n-2|=|n-2P|=P-1.
\]
For $(a,b)=(b_s,b_t)$ or $(b_t,P b_s)$ this yields
\[
 d(nL_{B_a}(\infty),2L_{B_b}(\infty))^2
 =\tfrac12\int(na-2b)^2\dd m
 =\tfrac12(P-1)^2\|a\|_2^2=S(B_a)^2.
\]
In both cases $b(y)\in yP^\Z$ and the lift of $b$,
respectively $P_t$ or $P P_s$, satisfies $(*)$.
The equality for the interpolant norm pulls back by
\eqref{eq:lifteds}, and that for the distance by
compatibility. The first inequality of
Proposition~\ref{res:absbounds} applied to $(P_s,P_t)$
and $(P_t,P P_s)$ proves the assertion.

The excluded positive levels are contained in the countable
union of the $P^\Z$ translates of the atoms of $m$.
Choose a countable dense list of the remaining positive
levels.
Write the list as $(l_j)_{j\ge1}$. At stage $j$ apply the
construction to $l_j$ with the images of $X$ and all $P_{l_i}$,
$i<j$, on the finite list. These are still lifts, since the
embeddings on source and target commute with the degeneration.
The inequalities $P_{l_i}\le P l_i X$ persist by transporting
the complementary systems, so the bound required for the
variation argument holds at every stage.

Take the simultaneous limit of the embeddings as in the
countable construction above. Each fixed pair $P_{l_i},P_{l_j}$
is present from stage $\max(i,j)$ onwards. Its compatibility
and the inequalities for $l_i<l_j<Pl_i$ persist in the limit,
as do $(*)$ and the distance identity by
Lemma~\ref{res:sabsDeg}. This gives the dense family required
in Section~\ref{split:directions} in a space containing the
original source isometrically and equivariantly. The coordinate
and measure construction there gives a function family for
the embedded unit system.
The following descent removes this last extension.

\paragraph{Descent along an embedding.}
If an embedding carries $X$ to the unit system of a function
family, its image on flags is complete and hence closed.
By Lemma~\ref{res:sabsDeg} the image is stable under
positive dilation, sums and interpolation. Apply
Lemma~\ref{res:sabsTail} in the target with this closed set.

Every
function flag of either kind is therefore in the image.
Pull them back uniquely.
Covariance follows by equivariance
and injectivity, all the metric, sum and compatibility
identities by isometry, and $(*)$ by preservation of $S$.

The measure is unchanged.
This proves descent along an
embedding.
For a general degeneration the closed image
argument does not apply, since distances may strictly decrease.

\subsection{Transport to an arbitrary digit}
We transport the lifted functions to the digit of Section~\ref{sec:resflag} and compute its measure.
\begin{lemma}[Transport of a digit flag]
For\label{res:sabsTransport} any uniform digit $e$ and bounded nonnegative Borel
function $\gamma$, transport of $F_{X_\gamma}(\mathbf e_0)$
to $e$ gives a well-defined equivariant flag $D(\gamma,e)$
with zero invariant projection. For independent uniform digits
$e,e'$ and $0\le\gamma\le\gamma'$ one has
\[
 D(\gamma,e+e')\boxplus D(\gamma',e')
 =D(\gamma,e)\boxplus D(\gamma',e').
\]
\end{lemma}
\begin{proof}
Choose a permutation $\sigma$ taking the first digit to $e$
by matching equal fibers on a common refinement. Set
\[
 D(\gamma,e)=\sigma F_{X_\gamma}(\mathbf e_0).
\]
To prove independence of $\sigma$, consider $F_{X_\gamma}(d_0)$.
Lemma~\ref{res:sabsTail} places it in every closed cone
stable under interpolation that contains the following flags
for some $i$ above the support of $d_0$.

\[
 F(c d_0+d),\qquad H(\phi),\qquad
 c\in\mathbb F_P,\quad d,\phi\ne0\ \text{supported in }[i,\infty).
\]
If a permutation $\tau$ fixes $e(d_0)$, take $i$ above its
support as well. Then
\[
 \tau e(c d_0+d)=c e(d_0)+e(d)=e(c d_0+d).
\]
The hyperplane observation and its full opposite can both be
formed on a finite block in the tail. Thus $\tau$ fixes $H(\phi)$
as well. Its fixed set is closed, contains zero and is stable
under dilation, addition and interpolation by equivariance.
Lemma~\ref{res:sabsTail} now gives
$\tau F_{X_\gamma}(d_0)=F_{X_\gamma}(d_0)$.
For two choices $\sigma,\sigma'$ in the definition of $D$,
apply this to $(\sigma')^{-1}\sigma$ and $d_0=\mathbf e_0$.
Replacing $\sigma$ by $\pi\sigma$ gives
$D(\gamma,\pi e)=\pi D(\gamma,e)$.

The linear action transports the result to every nonzero
$d_0$.
To compare two enumerations, use lists of distinct standard
digit coordinates, allowing sublists of the original list.
Take the
closure of the pairs of finite expressions formed from the
corresponding unit flags of both enumerations, using the same
parameters in every dilation, addition and interpolation.
This set contains zero and is stable under these operations
by continuity. The paired assertion of Lemma~\ref{res:sabsTail}
puts the two function flags for the designated coordinate
in this closure. Thus for every $\epsilon>0$ a \emph{single}
finite expression approximates both flags within $\epsilon$.

Choose $n$ containing the indices in the expression, including
the finite coordinate sets used to form its hyperplane flags.
The matching of the first $n$ positions extends to a finite
permutation of the union of the two coordinate sets.
It moves each whole supporting block of a hyperplane flag
to the corresponding block. Hence it carries both the
kernel observation and the negative full path to their
counterparts. Equivariance carries the first expression
to the second. If $x,x'$
are the two function flags and $\sigma_n$ this permutation,
\[
 d(\sigma_n x,x')\le 2\epsilon .
\]
For any fixed permutation $\sigma$ matching the designated
digits, $\sigma^{-1}\sigma_n$ fixes the designated digit, so
$\sigma_n x=\sigma x$ by the stabilizer argument. Letting
$\epsilon\downarrow0$ gives $\sigma x=x'$.

A single permutation can match any ordered list of $k$
independent uniform digits to the first $k$ coordinates, since
each joint fiber has relative size $P^{-k}$. Denote the
corresponding flags by $x_j=D(\gamma,e_j)$. The system identities
put them in a common flat with $[x_i,x_j]=0$ for $i\ne j$.
For invariant $w$, equivariance and superadditivity give
\[
 k[D(\gamma,e),w]=\sum_{j=1}^k[x_j,w]
 \le\left[\mathop{\boxplus}_{j=1}^k x_j,w\right],\qquad
 \left\|\mathop{\boxplus}_{j=1}^k x_j\right\|^2=k\|D(\gamma,e)\|^2 .
\]
Hence
\[
 k[D(\gamma,e),w]\le\sqrt k\,\|D(\gamma,e)\|\|w\|.
\]

Let $k\to\infty$. The invariant ray test gives zero projection.
Consequently Lemma~\ref{res:absind} gives the independent product
metric, and hence the flat digit cone in Section~\ref{sec:resflag}
with measure $m$.

For the ordered shear write $\gamma'=\gamma+\delta$, $\delta\ge0$.
Both $(e,e')$ and $(e+e',e')$ are independent pairs. In either
pair, with first digit $u$, the independent product rule gives
\[
 D(\gamma,u)\boxplus D(\gamma',e')
 =\big(D(\gamma,u)\boxplus D(\gamma,e')\big)\boxplus D(\delta,e').
\]
Choose one permutation matching the first two coordinates to
$(e,e')$. It also takes the sum of those coordinates to $e+e'$.
Thus the defining shear for $X_\gamma$ identifies the expressions
in parentheses for $u=e$ and $u=e+e'$.
\end{proof}

\begin{proposition}[Measure of a single digit]
For\label{res:absmeasure} the system obtained from the reduced observations of one
uniform digit, the measure on $[1,P)$ is $\dd m(y)=\dd y/y$.
\end{proposition}
\begin{proof}
For $c>0$ write
\[
 R_c(y)=cyP^{-\lfloor\log_P(cy)\rfloor},\qquad 1\le y<P.
\]
We compare the two flags
\[
 D(\gamma,e),\qquad
 q^{-1/2}\mathop{\boxplus}_{i=1}^q
                 D(\gamma\circ R_{\sqrt q},e_i).
\]
Here $q\ge1$ is an integer, $\gamma$ is bounded, nonnegative
and Borel, and the $e_i$ are independent uniform digits.
For $\gamma=1$ apply the replication rule of
Section~\ref{sec:changelimits} on the finite blocks carrying
the linear and hyperplane observations.
For any fixed finite list of paths the rule applies to their
dilations and the constant path with arbitrary shifts.

Apply the replication rule to the \emph{local} matrix function
in \eqref{eq:finitelev}, with the same copies for repeated
columns. The added columns $(O,-\phi)$ are unchanged.
Thus the finite-depth image lengths agree for every matrix
and every choice of shifts. For each integral matrix $T$
we now prove invariance of the length
\[
 \ell\left(T\bigoplus_i L_t(E_i,b_i),[1]o_{\rm out}\right)
\]
is unchanged.

Indeed put $B_i=[e^t b_i]U(e^t E_i)$ and let $\pi_1$ denote
projection to depth one. Then
\[
 \pi_1(o\cap B_i)=\pi_1(o)\cap\pi_1(B_i).
\]
Indeed the inverse image on the right is
$o\cap(B_i+[1]o)=(o\cap B_i)+[1]o$ by modularity.
Put $A=\bigoplus_i\pi_1(o)$, $B=\bigoplus_i\pi_1(B_i)$
and define $C(x,y)=x-y$, $D(x,y)=Tx$ on $A\oplus B$.
Then $D(\ker C)=T(A\cap B)$, and
\[
 r_1(T(A\cap B))=
 r_1\big((C,D)(A\oplus B)\big)-r_1\big(C(A\oplus B)\big).
\]
Indeed projection onto the first factor has kernel
$0\oplus T(A\cap B)$ on the joint image. The matrices
\[
 \begin{pmatrix}1&-1\\ T&0\end{pmatrix},
 \qquad \begin{pmatrix}1&-1\end{pmatrix}
\]
use identity blocks of the input size. Both ranks are given
by \eqref{eq:finitelev} with $\phi=1$ and indices $(O,0)$ and
$(e^t E_i,-e^t b_i)$, respectively for the two groups of
columns.
For the limit, let $Z_t=\bigoplus_i\pi_1(o\cap B_i)$
and let $Z$ denote the corresponding sum for the limiting meet.
Since $Z\subseteq Z_t$, we have
$r_1(Z\cap\ker T)\le r_1(Z_t\cap\ker T)$.
Thus $0\le r_1(TZ_t)-r_1(TZ)\le r_1(Z_t)-r_1(Z)$, and the
loss of image rank is at most
\[
 \sum_i\ell\big(L_t(E_i,b_i),L(E_i,b_i)+[1]o\big)\longrightarrow0
\]
by the decreasing meet rule.

Since $(\Phi(E_i)_{b_i})_P=L(E_i,b_i)$ and $[1]o=Po$,
\eqref{eq:firstlayer} now gives equal matrix image ranks
for the two lists of reduced generating steps.
For $T$ over $\mathbb F_{P^h}$, let $T_0$ represent the same
map by restriction of scalars to $\mathbb F_P$ and lift its
entries to integers. With $U_i=\Phi(E_i)_{b_i}$,
\[
 r\left(T\bigoplus_i\overline U_{i,P}\right)
 =\frac1h r\left(T_0\bigoplus_i\overline U_{i,P}^{\oplus h}\right),
\]
where $\overline U_{i,P}$ denotes the reduction of $U_i$.
Indeed after scalar extension, restriction of scalars splits
the matrix into its $h$ Frobenius conjugates. The input steps
are defined over $\mathbb F_P$, so all $h$ images have the
same rank. On the right use each original index $h$ times
in the depth-one calculation, with the same replication on
all occurrences as in \eqref{eq:copyrank}.

This
covers every matrix over $\overline{\mathbb F}_P$, since
its finitely many entries generate a finite extension.
More generally, write a presentation as $D(Z\cap\ker C)$,
where $Z$ is a direct sum of generating steps, including
copies of the full space. Its rank is
\[
 r((C,D)Z)-r(CZ).
\]
For a sum use separate variables and add the outputs.
For an intersection impose equality of the two outputs and
retain one of them. For an inverse image under $T$ add a free
variable $u$, impose $Tu=Dz$ and retain $u$. Thus induction
gives every required rank, including
\[
 d_*(A,B)=2r(A+B)-r(A)-r(B)
\]
for the rank distance. In particular two presentations
represent the same subspace in one model if and only if they
do in the other.
For the full flag of a copied path, group the copies two at a
time. At each stage both inputs are generating flags on disjoint
coordinates, since a partial product of paths is again a path.
By \eqref{joinexact} their pair intersections are preserved
under reduction. Thus every summand in \eqref{eq:rankadd} lies
in the corresponding reduced product step. Equality of means
gives equality of flags, as in Section~\ref{part:169}.
The same argument applies to the full opposite. In particular,
writing $t_i$ for placement in the $i$th copy, the hyperplane
flag for the replicated observation is
\[
 \left(q^{-1/2}\mathop{\boxplus}_{i=1}^q
    U((e(t_i d))_{d\in\ker\phi\cap V_J})\right)
 \boxplus
 \left(q^{-1/2}\mathop{\boxplus}_{i=1}^q U_{t_i J}^-\right)
 =q^{-1/2}\mathop{\boxplus}_{i=1}^q H(t_i\phi).
\]
Here the full lines split on the independent blocks, so each
translation by an opposite can be made in its own block.

Fix an infinite list of original coordinates and $q$ disjoint
lists for their copies.
Form one abstract lattice of
presentations using the linear and hyperplane paths and
their full opposites.
Each presentation uses only finitely
many coordinates.

Enlarging a finite block changes neither an old path nor its
replication on the old coordinates. Two presentations can
therefore always be compared on one finite block. On the union
the correspondence preserves $d_*$ and all the indicated
operations. In fact sums and intersections with a fixed space
are nonexpanding by modularity, and scalar images and inverse
images are nonexpanding by the kernel and image formulas.
Consequently the operations extend to the completion of the
quotient by $d_*=0$. This gives a common domain $\mathcal M$
with rank-preserving embeddings $\iota,\iota'$ into the
original and replicated models, respectively.

For the passage from unit data to arbitrary functions, first
use bounded nonnegative Borel representatives. No invariance
of $m$ under $R_c$ is assumed. The map $R_c$ is Borel since
on each of its finitely many pieces it is multiplication by
a constant. Use $q$ disjoint copies of the coordinate list,
with $t_i$ placing the coefficients of a vector or covector
in copy $i$. Use the diagonal linear action. For $c>0$ set
\[
 F'_\gamma(d)=c^{-1}\boxplus_{i=1}^q
       F_{\gamma\circ R_c}(t_i d),\qquad
 H'_\gamma(\phi)=c^{-1}\boxplus_{i=1}^q
       H_{\gamma\circ R_c}(t_i\phi).
\]
These are compatible systems.
To check the coordinate and shear
identities take the bases occurring in the identity separately
in each copy and concatenate them.
The copies are orthogonal,
and the opposite obtained by reversing the coordinate directions
splits on the same flat.

Taking pairings at a common vector direction $d$ gives
\[
 [F'_\gamma(d),F'_\delta(d)]
 =\frac{q}{c^2}\int(\gamma\delta)\circ R_c\,\dd m.
\]
Thus the measure is $qc^{-2}(R_c)_*m$. For $y\one_I$ the
function on each copy is
\[
 c^{-1}R_c(y)\one_I(R_c(y))
 =yP^{-\lfloor\log_P(cy)\rfloor}\one_I(R_c(y)).
\]
For each integer $j$ put
\[
 I_j=\{y\in[1,P):P^j\le cy<P^{j+1},\ R_c(y)\in I\}.
\]
The nonempty $I_j$ are finite in number. On each copy the
resulting function is $\sum_j P^{-j}y\one_{I_j}$.
Each summand satisfies $(*)$ by the equivalence for $Y,PY$
in the proof of Proposition~\ref{res:absbounds} and the restriction to orthogonal
summands following Lemma~\ref{res:abstest}. Distinct pieces in
one copy are orthogonal by disjointness, and distinct copies
are orthogonal by independence. The orthogonal addition
argument following the same lemma therefore gives $(*)$.

For a direct check of the interpolation output, start with
the individual pieces satisfying $(*)$. Lemma~\ref{res:sabsTriple}
gives the three-point reproduction required by
\eqref{centerinterp}. Apply that formula to each orthogonal
piece with coefficient one on the whole projective line.
At scale $Q=P^r$, the map $X\mapsto X^Q$ has
contact $Q$ at all $P+1$ rational points, including infinity.
With the common even rounding $A=2\lfloor Q/2\rfloor$ its score is
$(P+1)A-2Q$. Dividing by $Q$ gives the limiting gap $P-1$,
since the sum of the scores of distinct maps is nonpositive.
The output direction is the prescribed rational point.
The remaining pieces pair to zero with each direction of
the chosen piece. The nonpositive sum of the two pairings
against an opposite pair therefore integrates to zero on
their steps. By left continuity it vanishes at every cut,
as in Proposition~\ref{res:absgen}. Thus \eqref{centerinterp}
applies successively, giving the sum of the outputs.

For $c=\sqrt q$ the two lists of unit data are the images
of the same flags in $\mathcal M$. Use the relation
\[
 \{(\iota w,\iota' w):w\text{ a flag of }\mathcal M\}.
\]
It is closed by completeness and isometry. Both maps preserve
dilation and addition. For integral interpolation data they
preserve the Taylor spaces, being defined on every finite
number of coordinates and commuting with scalar inverse images.
For saturation, fix a denominator $H$. The condition that
$HF$ belong to the span of products of the original sections
by forms of a prescribed degree is a scalar inverse image
of a finite sum of scalar images. The embeddings preserve this
condition and the directed join over $H$, since rank is
preserved and the join is approximated in rank by finite sums.
Thus the two maps preserve evaluation also at a node. Common
Frobenius roundings and continuity give the same conclusion
for real data. Thus the relation satisfies the closure
conditions of Proposition~\ref{res:absgen}. It contains the
pairs of unit flags for all vectors and covectors by the
replication formulas. Apply Lemma~\ref{res:sabsTail} in the
paired form, using the finite measure
$\nu=m+(R_{\sqrt q})_*m$ for approximation. Indeed for two
bounded nonnegative Borel functions $\gamma,\delta$ we have
\[
 d(F_\gamma(d),F_\delta(d))^2+
 d(F'_\gamma(d),F'_\delta(d))^2
 =\int|\gamma-\delta|^2\,\dd\nu
 \qquad(d\ne0).
\]
The same approximants therefore work in both components.
In particular $(F_\gamma(d),F'_\gamma(d))$ belongs to the
relation without any prior identification of the measures.

Choose a prime $q\ne P$ for the number of copies. Orthogonality
gives
\[
 \int\gamma^2\dd m=q^{-1}\sum_{i=1}^q
    \int(\gamma\circ R_{\sqrt q})^2\dd m,\qquad
 m([1,P))=\|U(e)\|^2=\log P .
\]
Taking indicators gives invariance under $R_{\sqrt q}$.
Let $\mu$ be the image of $m$ under $\log$ on the circle
of length $\log P$. Thus
\[
 (1-\exp(-\pi i n\log q/\log P))\widehat\mu(n)=0 .
\]
For $n\ne0$, vanishing of the first factor would give
$q^{|n|}=P^{2|k|}$ for some integer $k$, impossible since
$q\ne P$ are primes. This includes $P=2$ by taking $q=3$.
The mass $\log P$ fixes the constant coefficient. By density
of trigonometric polynomials $\mu$ is Lebesgue measure.
The half-open interval $[0,\log P)$ represents the circle
bijectively, so pulling back by $\log$ gives
\[
 \dd m(y)=\frac{\dd y}{y}\qquad(1\le y<P).
\]
\end{proof}
The auxiliary measure is identified separately by
\eqref{eq:auxcompare} below.

\begin{proposition}[Gaussian law for a sum of digits]
Let\label{res:absnormal} $e_1,\ldots,e_d$ be independent uniform digits and
$\gamma_i$ bounded nonnegative measurable functions on $[1,P)$. Then
\begin{equation}\label{eq:digitnormal}
 \mu_{\boxplus_i D(\gamma_i,e_i)}
   =\operatorname{Law}(\sigma G),\qquad
 \sigma^2=\sum_i\int_1^P\gamma_i(y)^2\,\frac{\dd y}{y},
 \qquad G\sim N(0,1).
\end{equation}
Here $\mu$ denotes the weight distribution, with total
rank one. We include $\sigma=0$.
\end{proposition}
\begin{proof}
We use the transport of Lemma~\ref{res:sabsTransport} and
the normalization of Proposition~\ref{res:absmeasure}.

For a finite list of functions, possibly several on one
digit, take the independent digits to distinct coordinates
by a single permutation. Transport the coordinate opposites
by the same permutation. By compatibility each flag and its
opposite are parallel to every other such line.

To obtain the joint law, write $H,H^-$ for one pair and
$S$ for a step of either member of another pair. The cut
calculation in Lemma~\ref{res:flshift} gives
\[
 S=(S\cap H_b)\oplus(S\cap H^-_{>-b}) .
\]
The strict cut in the second term places any atom at $b$
in the first term alone. The projection onto $H_b$ along
$H^-_{>-b}$ therefore preserves both summands for every
other cut and commutes with its projection. On a finite
grid the products of the successive differences of these
projections give the joint bands. Assign each band probability
equal to its rank. Subdivision preserves the probabilities by
additivity. Taking increasing finite grids of continuity cuts
dense on the real line
gives the joint distribution by nested subdivision of the unit
interval in these proportions.

Each coordinate is finite almost
surely by its marginal law.
On these bands the weight of a
sum is the sum of the weights, first for clipped and rounded
flags and then in $L^2$.
A pairing is the expectation of the
product.

Independence of the original digits alone would not
justify independence of these real weights.

We need simultaneous replication with a possibly different
integer $q_i\ge1$ on each digit. In the joint distribution
one may replace the weight of each $D(\gamma,e_i)$ by that of
\begin{equation}\label{eq:digitcopy}
 q_i^{-1/2}\mathop{\boxplus}_{j=1}^{q_i}
       D(\gamma\circ R_{\sqrt{q_i}},e_{ij})
\end{equation}
on a jointly uniform array of digits.
In fact give each $i$
its own infinite list of coordinates starting with $e_i$, and use
$q_i$ disjoint copies of this list on the other side.
The replication rule of Section~\ref{sec:changelimits}
applies to these groups simultaneously.

Use the preceding
construction of $\mathcal M$ with the union of the lists
of unit generators. In any finite matrix test, enlarge each
group to contain the supports of all its columns. Use the
same $q_i$ copies for every occurrence of a column of group
$i$, and the constant path on all other groups. The rank
argument above therefore applies to the entire matrix, even
if its equations involve several groups. For each $i$ use
paired generation in this same closed relation with
$c=\sqrt{q_i}$.

Thus all the pairs in \eqref{eq:digitcopy}
are images under the same two embeddings.
In particular
the ranks of all finite intersections of upper steps agree.
These ranks are the joint upper-rectangle probabilities in
the common splittings. They determine the joint laws, including
at atoms by limits from below. Permutations matching uniform
tuples remove the choice of coordinates.

Write $X$ for the weight of $D(\gamma,e)$ on one digit
of the tuple $E$, say $e=E_i$. Put $x(E)=D(\gamma,E_i)$
and take an independent copy $E'$ of $E$. For every flag
$u$ fixed over $E$, the two terms on the left below vanish
by Lemma~\ref{res:absind}, since both $E+E'$ and $E'$ are
independent of $E$. The shear of Lemma~\ref{res:sabsTransport}
and the independent product formula give
\[
 \begin{aligned}
 0&=[u,x(E+E')]+[u,x(E')]\\
  &\le [u,x(E+E')\boxplus x(E')]\\
  &=[u,x(E)\boxplus x(E')]=[u,x(E)].
 \end{aligned}
\]
This applies in particular to the indicator of every step
fixed over the tuple.
For a weight $Y$ in the common splitting
whose flag is fixed over the tuple,
\[
 \mathbb E(XY)=0\quad\Longrightarrow\quad
 \mathbb E(X\one_{Y\ge b})=0\quad(b\in\R).
\]
Indeed $\mathbb EX=0$ and
\[
 \int_{\R}\mathbb E\big|X(\one_{Y\ge b}-\one_{0\ge b})\big|\dd b
 =\mathbb E|XY|<\infty,\qquad
 \int_{\R}\mathbb E(X\one_{Y\ge b})\dd b=\mathbb E(XY).
\]
The integrand in the second integral is nonnegative and
left continuous.
Suppose $Y,T$ both satisfy this orthogonality. Put
$A=\{Y\ge b\}$ and $B=\{T\ge a\}$. The intersection and sum
of the two steps are fixed over the tuple. In the common
splitting they represent $A\cap B$ and $A\cup B$, so
\[
 0\le\mathbb E(X\one_{A\cap B})
 \le\mathbb E(X\one_{A\cap B})+\mathbb E(X\one_{A\cup B})
 =\mathbb E(X\one_A)+\mathbb E(X\one_B)=0.
\]
The pushforward of $X\,\dd\Pr$ by $(Y,T)$ is a finite
signed measure. It vanishes on upper rectangles, including
those with an infinite side by monotone exhaustion and
integrability of $X$. These rectangles are closed under
intersection and generate the Borel sets, so the measure
vanishes. Integrate $y\one_{t\ge a}$ against it, first
truncating $y$ and then using $\mathbb E|XY|<\infty$.
In particular
\begin{equation}\label{eq:digitcross}
 \mathbb E(XY\one_{T\ge a})=0 .
\end{equation}

Fix a sum $T$ of function weights on the other digits. For
the distinguished digit put
\[
 H_a(\gamma)=\mathbb E(X_\gamma^2\one_{T\ge a}),
 \qquad X_\gamma\ \text{the weight of }D(\gamma,e).
\]
It is homogeneous of degree two and additive on functions
of disjoint support by \eqref{eq:digitcross} and the
function pairing formula. Also
\[
 |\sqrt{H_a(\gamma)}-\sqrt{H_a(\delta)}|
 \le\|\gamma-\delta\|_{L^2(m)},\qquad
 H_a(1)=(\log P)\Pr(T\ge a).
\]
Indeed for $B=\{T\ge a\}$ the last step calculation of
Lemma~\ref{res:absind} gives
\[
 \Pr(X_1\ge b,B)=\Pr(X_1\ge b)\Pr(B)
 \qquad(b\in\R),
\]
where $X_1$ here denotes the weight of $U(e)$.
One may first take the digit coordinates disjoint, using
Lemma~\ref{res:sabsTransport} with separate infinite lists
for the other digits. The identity extends from upper
half-lines to Borel sets and then to the second moment
by truncation.

In \eqref{eq:digitcopy} take $q$ copies on this digit and one
elsewhere, with the same prime $q\ne P$. Let $X_i$ denote the
new weights before division by $\sqrt q$, so $X_i$ has
function $\gamma\circ R_{\sqrt q}$. Each $X_i$ is orthogonal
to $T$ and to $X_j$ for $j\ne i$. The latter weights are
all fixed over the enlarged tuple, so \eqref{eq:digitcross}
annuls the terms with distinct indices. Each tuple formed
by retaining one new digit and all the other original digits
is jointly uniform. Thus by equivariance
\[
 H_a(\gamma)=q^{-1}\sum_{i,j=1}^q
   \mathbb E(X_i X_j\one_{T\ge a})
 =H_a(\gamma\circ R_{\sqrt q}).
\]
On indicators $\mu_a(I)=H_a(\one_I)$ is finitely additive.
Since $0\le\mu_a(I)\le m(I)$, continuity at the empty set
gives countable additivity. Its mass is $(\log P)\Pr(T\ge a)$.
The same rotation argument as for $m$ gives
$\mu_a=\Pr(T\ge a)m$.
Simple approximation now gives
\[
 H_a(\gamma)=\Pr(T\ge a)\|\gamma\|_{L^2(m)}^2 .
\]
Together with the first-moment calculation this proves
\begin{equation}\label{eq:digitcond}
 \mathbb E(X_\gamma\mid T)=0,\qquad
 \mathbb E(X_\gamma^2\mid T)=\|\gamma\|_{L^2(m)}^2 .
\end{equation}

Finally take $q_i=q=P^{2N}$ for all $i$ in
\eqref{eq:digitcopy}. Since $R_{P^N}$ is the identity,
the original sum has the law of $S=\sum_j X_j$, where $j$
now runs over all copies and the weights include the factor
$q^{-1/2}$. Put $T_j=S-X_j$ and $v_j=\mathbb E X_j^2$.
For $f(x)=\exp(itx)$ Taylor's inequality and
\eqref{eq:digitcond} give
\begin{align*}
 \left|\mathbb E X_j f(S)-v_j\mathbb E f'(S)\right|
 &\le t^2\left(\tfrac12\mathbb E|X_j|^3+
                               v_j\mathbb E|X_j|\right).
\end{align*}
Indeed \eqref{eq:digitcond} gives
\[
 \mathbb E(X_j f(T_j))=0,\qquad
 \mathbb E(X_j^2 f'(T_j))=v_j\mathbb E f'(T_j).
\]
Expand at $T_j$, using $|f''|\le t^2$ and
$|f'(T_j)-f'(S)|\le t^2|X_j|$.

For the third moment, take $M\ge\sup\gamma$ and $Y=X_{M-\gamma}$
on the same digit. The first shear test gives
$\mathbb E(Y\one_{X_\gamma\ge a})\ge0$, so
\[
 \mathbb E(X_\gamma-a)_+\le
 \mathbb E(X_\gamma+Y-a)_+ .
\]
Centering gives the corresponding comparison for negative parts.
Integrate at thresholds $a$ and $-a$ against $6a\,\dd a$ for
$a>0$. Since $X_\gamma+Y$ is the Gaussian weight of $MU(e)$,
\[
 \mathbb E|X_\gamma|^3\le\mathbb E|X_\gamma+Y|^3<\infty .
\]

For the fixed original list,
\[
 \sum_j\big(\mathbb E|X_j|^3+v_j\mathbb E|X_j|\big)
 \ll q\cdot q^{-3/2}=q^{-1/2},\qquad \sum_j v_j=\sigma^2 .
\]
As $N\to\infty$, the characteristic function $\chi$ of the
original sum therefore satisfies
\[
 \chi'(t)=i\mathbb E S e^{itS}=-\sigma^2 t\chi(t),
 \qquad\chi(0)=1 .
\]
Thus $\chi(t)=\exp(-\sigma^2t^2/2)$, so uniqueness of characteristic functions \cite[Theorem~5]{wichura} gives \eqref{eq:digitnormal}.
\end{proof}

\subsection{Comparing different interval constructions}\label{sec:rescomp}\label{part:172}
We deduce \eqref{eq:resgram} from two properties of the interval
flags $X_j^I$ constructed in Section~\ref{split:carry}. The
one-digit metric of Section~\ref{split:lift} bounds each pairing
from above. Two shear tests give the reverse inequality for
a family satisfying the joint nesting condition below.

For equivariant families on the same finite additive group
write $x\preceq y$ if, for jointly uniform $C,D$,
\[
 x(C+D)\boxplus y(D)=x(C)\boxplus y(D).
\]

We pull both families back to the largest modulus in use.
Consider intervals
\[
 I=(a,b),\qquad a=l(1-\eta/4),\quad b=l(1+\eta/2),
 \qquad 0<\eta\le1/5,\quad 1\le a<b\le P.
\]
Each nonempty open subinterval $(a',b')$ has the same form, since
\[
 l'=\frac{2a'+b'}3,\qquad
 0<\eta'=\frac{4(b'-a')}{2a'+b'}\le\frac{4(b-a)}{2a+b}=\eta .
\]

For each $I$ and $j$ suppose the interval flag $X_j^I(E)$ has
the following properties.
\begin{enumerate}
\item It is equivariant, invariant under units, has zero projection
on the invariant cone and satisfies \eqref{eq:gradedres} for
$\gamma=\one_I$ and $[X_j^I(E),U(E)]=j\nu(I)$.
\item It satisfies \eqref{eq:carry} and $X_j^I\preceq U$.
For $I\subseteq J$ and $j\le k$ one has $X_j^I\preceq X_k^J$.
\end{enumerate}
The nesting condition is imposed simultaneously on the whole
family. When comparing two constructions we impose it also
between the two families.

\begin{lemma}[Two tests for the shear]
For\label{res:abstests} $x=X_j^I$ and $u$ fixed by the stabilizer of $E$,
\begin{equation}\label{eq:sheartests}
 [x(E),u]\ge0,\qquad x\preceq y\ \Longrightarrow\
 [x(E),y(E)]\ge\|x(E)\|^2
\end{equation}
for an equivariant $y$.
\end{lemma}
\begin{proof}
Take $D$ independent of $E$ and put
$L=E+D$. Both $L$ and $D$ are independent of $E$.
Thus by superadditivity and the product formula
\[
 0=[u,x(L)]+[u,x(D)]\le[u,x(L)\boxplus x(D)]
 =[u,x(E)\boxplus x(D)]=[u,x(E)].
\]

For $x\preceq y$, put
$V=x(D)\boxplus y(E)=x(L)\boxplus y(E)$.
Since $L$ and $E$ are independent,
\[
 [x(L),V]=[x(L),x(L)\boxplus y(E)]=\|x(L)\|^2.
\]
Use $x\preceq U$ to obtain
\begin{align*}
 [x(L),V]+[U(D),V]
 &\le[x(L)\boxplus U(D),V]\\
 &=[x(E)\boxplus U(D),V]
 =[x(E),y(E)]+[U(D),V].
\end{align*}

Indeed $x(D)$ is parallel to the full line of $D$ by
Lemma~\ref{res:sabsFull}, and both full directions pair to
zero with $x(E),y(E)$ by independence. Thus $V$ and $x(E)$
belong to this parallel set, giving additivity along $U(D)$
by Lemma~\ref{res:sabsTrans}. Also
$[x(E),V]=[x(E),y(E)]$ by the independent product formula,
using the zero-projection ray through $x(D)$ on the other
block. Cancel $[U(D),V]$ to obtain the second test.
\end{proof}

\begin{lemma}[Pairing of interval flags]
Under\label{res:absinterval} the interval hypotheses above, for $j\le k$ one has
\[
 [X_j^I,X_k^J]=j\nu(I\cap J).
\]
In particular two choices for $X_j^I$ agree if their families
satisfy the joint nesting condition.
\end{lemma}
\begin{proof}
Use a common ambient block of length $k$.
Lemma~\ref{res:sabsBlock} transports the comparison at length
$j$ to that block, and Lemma~\ref{res:absadd} gives
\[
 [X_j^I,X_k^J]\le j\nu(I\cap J),\qquad
 \|X_j^I\|^2=j\nu(I).
\]

By Lemma~\ref{res:abstests} this is equality when $I\subset J$
or the intervals are disjoint. Split $I$ at one interior point
into $I_1,I_2$. Writing $x=X_j^I$, $x_i=X_j^{I_i}$ we have
\[
 \|x_1\boxplus x_2\|^2=\|x_1\|^2+\|x_2\|^2=\|x\|^2,\qquad
 [x,x_1\boxplus x_2]\ge\sum_i[x,x_i]=\|x\|^2 .
\]
Hence $x=x_1\boxplus x_2$. Cutting $I$ at the endpoints of
$J$ in its interior gives pieces $K$. By superadditivity,
\[
 [X_j^I,X_k^J]\ge\sum_K[X_j^K,X_k^J]
 =\sum_{K\subseteq J}j\nu(K)=j\nu(I\cap J).
\]
For two jointly nested choices at the same $j,I$, the second
test in \eqref{eq:sheartests} gives a pairing at least
$j\nu(I)$. Both squared norms are $j\nu(I)$, so the distance
vanishes.
\end{proof}

\paragraph{Completion in the function variable.}
\begin{proposition}[Extension from intervals to functions]
Under\label{res:sabsExtend} the two interval hypotheses above, the assignment
$\one_I\mapsto X_j^I$ extends by positive sums and continuity
to $G_j(\gamma,E)$ for bounded nonnegative measurable $\gamma$.
The extension has the symmetries, mass and pairings of
Section~\ref{sec:resflag} and satisfies \eqref{eq:carry}
and \eqref{eq:gradedres}.
\end{proposition}
\begin{proof}
Associate to $X_j^I(E)$ and $U(E)$ the digit vectors
$B_j(\one_I)$ and $B(1)$, respectively. Their pairings agree
by Lemma~\ref{res:absinterval} and the mass identity.
For two expressions $x,x'$ formed by positive dilations and
binary sums, write $b,b'$ for the same expressions in the
digit vectors. Superadditivity and additivity in the digit
flat give $[x,x']\ge[b,b']$.

We prove $d_\Xi(x,b)=0$ by induction. This holds for the
generators and is preserved by dilation. If it holds for
$x,x'$, Lemma~\ref{res:absadd} gives the reverse inequality,
hence equality and $d_\Xi(x\boxplus x',b\boxplus b')=0$.
Applying the lemma once more gives equality of the pairings
for any two expressions. In particular equal digit vectors
give equal flags.
First check that the entire cone of these expressions has
zero invariant projection. For an invariant $v$ we have
$[\Xi,v]=0$ and $[b\boxplus t\Xi,v]\le0$
by Lemma~\ref{res:absind} and the invariant ray test. Thus
\[
 [x,v]\le[x\boxplus t\Xi,v]
 \le d(x\boxplus t\Xi,b\boxplus t\Xi)\|v\|\longrightarrow0.
\]
This proves $\Pi x=0$ before applying the product identity.

To check \eqref{eq:carry} for a sum let $C=E+P^a E'$.
For two summands $x_j,y_j$ and their counterparts at level
$k$, \eqref{eq:disjointassoc} on the independent pair $(C,E')$
gives
\[
 \begin{aligned}
 &(x_j(C)\boxplus y_j(C))\boxplus(x_k(E')\boxplus y_k(E'))\\
 &\quad=(x_j(C)\boxplus x_k(E'))\boxplus(y_j(C)\boxplus y_k(E')).
 \end{aligned}
\]
Apply the individual shears and regroup on $(E,E')$.

By regularity, approximate $\gamma$ in $L^2(\nu)$ by
continuous functions on $[1,P]$, taking their positive parts.
For each continuous approximant use partitions of vanishing
mesh with $b/a\le11/10$ on every piece $(a,b)$. Then
\[
 \eta=\frac{4(b-a)}{2a+b}\le\frac{2}{15}<\frac15 .
\]
The corresponding step functions approximate the continuous
function uniformly off the partition points, which are
$\nu$-null. For any two resulting simple functions
$\gamma_m,\gamma_r$ the squared distance at level $j$ is
$j\|\gamma_m-\gamma_r\|_{L^2(\nu)}^2$.

Completeness gives $G_j(\gamma,E)$ independently of the sequence.
All shears and unit symmetries pass to the limit by continuity,
as do \eqref{eq:resgram} and the mass identity.
Finally
$d_\Xi\le d$ gives \eqref{eq:gradedres} by the triangle inequality.
\end{proof}

\section{Successive digits and carries}\label{split:carry}
Given the interval flags through depth $j$, we construct the
next digit and verify the residue identities of
Section~\ref{sec:resflag}. We compare the graded flags before
restoring the carry in \eqref{eq:carry}.

\subsection{Adjoining one digit}\label{sec:reslift}\label{part:173}
We construct $X_{j+1}^I$ from the interval
flags through depth $j$ in Section~\ref{sec:rescomp}.
We apply the one-digit calculation of Section~\ref{split:lift}
to the new quotient of the residue ring, identify its measure
and recover $\one_I$ by cutting off the tent in \eqref{eq:tentlift}.

The grading comparison \eqref{eq:gradeconv} uses only polynomial
spaces and \eqref{variational}. In \eqref{eq:auxcompare} the
ordinary digits after grading are independent, so we use
\eqref{eq:dirweight} only at depth one. The estimate
\eqref{eq:gradednorm} at arbitrary depth follows from the induction.
For a fixed $I=(a,b)$ put $G=X_j^I$ and
\[
 \widehat G(L)=U(e_0(L))\boxplus G(\lfloor\widetilde L/P\rfloor),
 \qquad L\bmod P^{j+1}.
\]
We continue to use variables with the prescribed finite uniform
laws. Starting with $G=0$, we impose the additional induction
condition
\[
 G(L\bmod P^j)\preceq\widehat G(L)
\]
on the two families. Write $g(L)=G(L\bmod P^j)$.
The relations $g\preceq g$ and $g\preceq U$ on the larger ring
follow already from depth $j$. Indeed, for independent $L,D$
write $D=D_-+P^jD_+$ with $0\le D_-<P^j$. Reduction of $L+D$
gives the old shear with $D_-$. For the second relation add
the independent summand $U(D_+)$ to both sides and use
$U(D)=U(D_-)\boxplus U(D_+)$. Similarly
\[
 [g(L),U(L)]=[G(L\bmod P^j),U(L\bmod P^j)]=j\nu(I).
\]
These assertions include $j=0$, when $g=0$.

\paragraph{The two coordinate descriptions.}
Before any arithmetic approximation, fix $r\ge0$ and a bounded
nonnegative Borel function $\beta$ on $[1,P)$. Use the same
representative for both measures until Proposition~\ref{res:absaux}
identifies them.

A lift $q$ of $(r,\beta)$ is equivariant, has zero invariant
projection and satisfies
\[
 q\preceq rU,\qquad [q(L),G(L\bmod P^j)]=rj\nu(I).
\]
Its ordinary digit vector in the sense of \eqref{eq:gradedres} is
\begin{equation}\label{eq:liftvec}
 r\one_{i<j}\one_I+\one_{i=0}\beta\one_{I^c}
                 +\one_{i=j}\beta\one_I,\qquad 0\le i\le j.
\end{equation}
For the second description fix independent uniform coordinates
$L_0,L_1,\ldots$ modulo $P^{j+1}$, leaving infinitely many
independent coordinates of the same size outside this list.
Let $R$ be the grading obtained from the partial sums
$\boxplus_{i<d}G(L_i\bmod P^j)$,
and $D^*$ the new one-digit family. We also require
\[
 Rq(L_0)=rRG(L_0\bmod P^j)\boxplus D^*(\beta,\mathbf e_0)
\]
where $\mathbf e_i$ denotes a coordinate vector over $\mathbb F_P$.
Thus $\mathbf e_0$ is fixed, whereas $e_0(L)$ is the random least
digit. For each fixed $(j,I)$ we keep the list $(L_i)$ and the
system $(R,D^*)$ fixed as $r,\beta$ and the tent parameters vary.
We may use the same list for another interval $I'$, but the grading
and the one-digit family may both change. Comparisons between
intervals will take place in the original space of flags.

Here are the properties used from the construction of $R$.
In any basis of the independent variables obtained by an invertible
finite linear change, the image of a sum of lifts on distinct
coordinates is the sum of the old terms with coefficients $r_i$
and the new digit terms on the reduced basis vectors.

On comparing
two such sums with the same weighted full partition
$\boxplus_i r_i U(L_i)$, equality of these images implies equality
of the sums.
Indeed, for a sum $u=\boxplus_i q_i(L_i)$ of such lifts,
independence and the definition give
\[
 u(L+D)\boxplus B_r(D)=u(L)\boxplus B_r(D),\qquad
 [H(L),u(L)]=j\nu(I)\sum_i r_i,
\]
with $H,B_r$ defined below. Thus both sums attain equality
in Lemma~\ref{res:sabsUpper} in one basis, by the change of
basis argument following that lemma.

Let $\nu^*$ denote the measure of the new system. For two
lifts $q,q'$ with the same $r$, write $B,B'$ for the ordinary
digit flags in \eqref{eq:liftvec}. Translation by $rRG$ in
the old grading is isometric on the new vector flags by the
orthogonality argument following Lemma~\ref{res:sabsInterp}.
Thus
\[
 \begin{aligned}
 \|\beta-\beta'\|_{L^2(\nu^*)}^2
 &=d(Rq,Rq')^2=d(q,q')^2\\
 &\ge d(B,B')^2\\
 &=\int_{I^c}|\beta-\beta'|^2\dd\nu+
   \int_I|\beta-\beta'|^2\dd\nu .
 \end{aligned}
\]
The inequality is Lemma~\ref{res:absadd} in the ordinary grading.
For $j=0$ the two differences occur at the same digit but have
disjoint supports. In particular two lifts with the same $r$
and the same $\beta$ almost everywhere for $\nu^*$ coincide.
The identification $\nu^*=\nu$ below gives equality throughout.

For instance, lifts of $(r,\beta)$ and $(s,\beta')$ with
$r\le s$ and $\beta\le\beta'$ pointwise satisfy $q\preceq q'$.
Under $L_0\mapsto L_0+L_1$ the weighted full partition is
unchanged, since it equals
$rU(L_0,L_1)\boxplus(s-r)U(L_1)$.
Likewise $rg(L_0)\boxplus sg(L_1)$ is unchanged. Indeed
split off $(s-r)g(L_1)$, using \eqref{eq:disjointassoc}
on the independent coordinates before and after the shear,
and apply $g\preceq g$ to the terms of weight $r$.
The remaining assertion is precisely the one-digit identity
\[
 D^*(\beta,\mathbf e_0+\mathbf e_1)\boxplus D^*(\beta',\mathbf e_1)
 =D^*(\beta,\mathbf e_0)\boxplus D^*(\beta',\mathbf e_1).
\]

For the shear by $P L_1$ the reduced basis does not change at all,
so we can take $\beta'=0$, $s=r$. Multiplication by a unit
also leaves the reduced direction unchanged projectively.
In particular the lift of $(r,0)$ is
$rG$ and that of $(r,r)$ is $r\widehat G$ by \eqref{eq:newgram}.

\paragraph{An isometry criterion for the old digits.}
To take averages before applying $R$ we use the following criterion.
\begin{lemma}[Isometry under translation]
For\label{res:absflat} any three flags $u,v,H$,
\begin{equation}\label{eq:flatold}
 [H,u\boxplus v]=[H,u]+[H,v]\quad\Longrightarrow\quad
 d(u\boxplus tH,v\boxplus tH)=d(u,v)\quad(t\ge0).
\end{equation}
\end{lemma}
\begin{proof}
For $m=(u\boxplus v)/2$ the hypothesis and the norm identity
give
\[
 d(tH,m)^2=\tfrac12d(tH,u)^2+\tfrac12d(tH,v)^2
               -\tfrac14d(u,v)^2 .
\]
This is the Euclidean comparison value.

Degenerate triangles give the
claim on a line.
Otherwise the comparison angles at $m$ in the
two triangles obtained by cutting along $[m,tH]$ sum to $\pi$.
The actual angles are bounded above by the comparison angles and
sum to at least $\pi$, since the directions towards $u$ and $v$
are opposite.

Thus both triangles are flat by \cite[II.2, Proposition~2.9, pp.~180--181]{bh}.
The angle at $u$ in the original triangle now equals its comparison
angle, so one more application gives flatness of the whole triangle.
The distance between the midpoints on the two sides issuing from
$tH$ is $d(u,v)/2$.
Dilation proves \eqref{eq:flatold}.
\end{proof}

On $d$ independent cyclic variables $L$ write
\[
 H(L)=\boxplus_{i<d}G(L_i\bmod P^j),\qquad
 B_\alpha(L)=\boxplus_{i<d}\alpha_i U(L_i),\quad\alpha_i\ge0.
\]
Set $m_G=j\nu(I)$. Take an independent copy $D$ of the block.
For a flag $u$ supported on the $L$ coordinates let $u(L+D)$
denote transport by the permutation $(L,D)\mapsto(L+D,D)$,
with the convention sending the first coordinate function to
$L+D$. Retain the second coordinate even if $u$ is only
supported on the first block.

\begin{lemma}[Upper bound for the old digit sum]
In\label{res:sabsUpper} the notation above suppose
\[
 u(L+D)\boxplus B_\alpha(D)=u(L)\boxplus B_\alpha(D).
\]
Then
\begin{equation}\label{eq:shearupper}
 [H(L),u(L)]\le m_G\sum_i\alpha_i.
\end{equation}
In a fixed basis the flags attaining equality for some
$\alpha\ge0$ form a cone. On its closure translation by
$tH(L)$ for $t\ge0$ and the limiting grading $R$ are isometries.
\end{lemma}
\begin{proof}
Put $Z=u(L)\boxplus B_\alpha(D)$. The shear fixes $Z$, so
superadditivity and \eqref{eq:resind} give
\[
 [H(L),u(L)]\le [H(L),Z]=[H(L+D),Z].
\]
Pair $Z$ with
\[
 H(L+D)\boxplus U(L)=H(D)\boxplus U(L),
\]
which holds coordinatewise by $g\preceq U$. By
Lemmas~\ref{res:sabsFull} and~\ref{res:sabsTrans},
$u(L)$ is parallel to the full line of $L$.
Both $H(D)$ and $B_\alpha(D)$ are parallel to that line by
independence, hence so is $Z$. Thus
\[
 \begin{aligned}
 [H(L+D),Z]+[U(L),Z]
 &\le [H(D)\boxplus U(L),Z]\\
 &=[H(D),Z]+[U(L),Z].
 \end{aligned}
\]
Finally each $U(D_i)$ acts by translation on its parallel set,
which contains $u(L)$, $H(D)$ and all $U(D_k)$. Consequently
\[
 [H(D),Z]=[H(D),u(L)]+\sum_i\alpha_i[H(D),U(D_i)]
 =m_G\sum_i\alpha_i .
\]

Take equality in \eqref{eq:shearupper} and allow the vector
$\alpha$ to vary in one fixed basis.
The resulting class is
closed under positive scaling and addition.
For addition the
two shear identities combine by grouping the two $L$ terms
and the two independent $D$ terms on each side, using the
independence of $L+D,D$.

Apply \eqref{eq:shearupper} to
$\alpha+\alpha'$ and superadditivity for the reverse inequality.
Thus the hypothesis of Lemma~\ref{res:absflat} holds for every pair
in the class, so translation by $tH(L)$ preserves their distance.
To make the regrouping precise, the cone of the
$B_\alpha(D)$ consists entirely of flags of zero invariant
projection by \eqref{eq:resind} and the independent sum rule.

Hence \eqref{eq:disjointassoc} applies with arbitrary flags
on the first block, first in the coordinates $L,D$, then
in $L+D,D$.
Extra independent coordinates with weight zero do
not change the calculation.

For two members $u,v$ of this class in the same basis, extend
both vectors of weights by zeros up to any sufficiently large
$n$. The additional independent terms of $H_n=H(L_0,\ldots,L_{n-1})$
pair to zero with $u,v$. Hence by \eqref{eq:grmetric},
\[
 d(D_{H_n}u,D_{H_n}v)
 =\lim_{t\to\infty}d(u\boxplus tH_n,v\boxplus tH_n)=d(u,v).
\]
Passing to the ultralimit gives the assertion for $R$ on the
union over finite blocks, and contraction extends it to the closure.
The image of the midpoint is
the midpoint, by contraction and uniqueness.
Consequently $R$
preserves pairings, sums and minimizers of finite sums of squared
distances on this closed convex cone.

For the last assertion one
can project a competitor onto the closed convex image, thereby
decreasing each distance.
Existence and uniqueness of a minimizer
follow by applying the midpoint inequality to a minimizing sequence.
\end{proof}

A change of basis over $\Z/P^{j+1}\Z$ leaves $H$ unchanged.
Indeed elementary shears preserve it by $G\preceq G$, and
permutations and unit multiples preserve it by equivariance
and unit invariance.
These operations suffice by elimination,
as a primitive column has a unit entry.

More generally suppose $B_\alpha(L)=B_{\alpha'}(ML)$
for an invertible basis change $M$. The same equality holds
on the independent copy $D$. Since $M(L+D)=ML+MD$, the shear
condition on $u$ is identical in the two bases.
The right sides of \eqref{eq:shearupper} agree as well,
being the pairings of the common full flag with $H$.
In particular for $r\ge c\ge0$,
\[
 \begin{aligned}
 rU(D)\boxplus cU(L+D)
 &=(r-c)U(D)\boxplus cU(D,L+D)\\
 &=(r-c)U(D)\boxplus cU(D,L)\\
 &=rU(D)\boxplus cU(L).
 \end{aligned}
\]

\paragraph{Subspaces of the reduced coordinates.}
We construct the auxiliary system. In this construction
write $g(L)=G(L\bmod P^j)$, $f(L)=\widehat G(L)$ and
\[
 C(L)=B(1-\one_I,\lfloor\widetilde L/P\rfloor),\qquad
 m=j\nu(I),\quad h=\log P.
\]
Here the same function is used at each of the $j$ upper digits.
\begin{lemma}[Splitting the upper and lower digits]
Assume\label{res:sabsDigits} the interval identities at depth $j$ and $g\preceq f$.
For $s,t\ge0$ the invariant projection of $sf\boxplus tg$
vanishes, and
\begin{equation}\label{eq:oldsplit}
 f\boxplus C=U,\qquad
 [f,g]=[U,g]=\|g\|^2=m,\qquad [C,g]=0,\quad
 [U,f]=\|f\|^2=m+h .
\end{equation}
\end{lemma}
\begin{proof}
For this computation use just the induction hypothesis
at length $j$. Put $L^+=\lfloor\widetilde L/P\rfloor$ and
$\Xi_a(E)=\boxplus_{i<a}U(E\bmod P^i)$. We have
\[
 \Xi_{j+1}(L)=jU(e_0(L))\boxplus\Xi_j(L^+)
             =\Xi_j(L\bmod P^j)\boxplus U(L\bmod P^j).
\]
The first equality splits each nonempty initial segment into independent
digits. Apply Lemma~\ref{res:sabsBlock} to the upper and lower
blocks of length $j$ when $j>0$. The ordinary arrays for this
common grading are
\[
 \begin{array}{c|c}
 &0\le i\le j\\ \hline
 f&\one_{i=0}+\one_{i>0}\one_I\\
 g&\one_{i<j}\one_I\\
 C&\one_{i>0}(1-\one_I)
 \end{array}
\]
by \eqref{eq:gradedres} on the upper and lower blocks of length
$j$, respectively. The formulas include $j=0$.

On the upper digits the first test in \eqref{eq:sheartests}
gives $[G(L^+),C]\ge0$ and the grading gives the upper bound
zero. Put $V=U(L^+)$ and $Y=G(L^+)\boxplus C$.
By the mass equation and the ordinary digit metric,
\[
 \|Y\|^2=m+j(h-\nu(I))=jh=\|V\|^2,\qquad
 [V,Y]\ge [V,G(L^+)]+[V,C]=jh.
\]
Thus $Y=V$. Adding the independent least digit gives
$f\boxplus C=U$.

For the other
pairings the array products give the upper bounds, while
$g\preceq f$ is the extra induction hypothesis. Hence
\[
 m=\|g\|^2\le[g,f]\le j\nu(I)=m,\qquad 0\le[g,C]\le0
\]
by the two tests of \eqref{eq:sheartests}. Here the first
test uses the self shear of $g$ on the larger ring and the
fact that $C$ is fixed over $L$. For $f$ independence gives
\[
 [U,f]=\|U(e_0(L))\|^2+[U(L^+),G(L^+)]=h+m=\|f\|^2.
\]
Moreover the sums $s f\boxplus t g$ have zero invariant
projection for $s,t\ge0$. Their ordinary vectors add under
grading since the pairing is preserved. Apply the invariant
test of Section~\ref{sec:rescomp}.
\end{proof}

\begin{lemma}[Shifts and composition of shears]
For\label{res:sabsShear} equivariant families of zero invariant projection the
relation $\preceq$ is transitive. If $x\preceq U$ and $E$ is
uniform and independent of $Z$, then
\[
 x(E+\kappa(Z))\boxplus U(Z)=x(E)\boxplus U(Z)
\]
for any shift $\kappa$.
\end{lemma}
\begin{proof}
Adjoin an independent copy $D$ of $E$ and put $K=\kappa(Z)$.
Both $(E+K,D)$ and $(E,D+K)$ are uniform pairs independent
of $Z$, since conditional on $Z$ the changes are translations.
Also $U(D+K,Z)=U(D,Z)$ by invertible recoding. Hence
\[
\begin{aligned}
 (x(E+K)\boxplus U(Z))\boxplus U(D)
 &=x(E+K+D)\boxplus U(D,Z)\\
 &=x(E+D+K)\boxplus U(D+K,Z)\\
 &=(x(E)\boxplus U(Z))\boxplus U(D).
\end{aligned}
\]
The first and last equalities use $x\preceq U$ on the two
pairs respectively. All regroupings use independent coordinates.
Since $D$ is independent of $(E,Z)$, the product metric
cancels $U(D)$.
For $x\preceq y\preceq z$ take independent uniform $E,L,D$
and write $B(a,b)=x(a)\boxplus y(b)\boxplus z(L)$.
Successively applying the two shears and their inverses gives
\[
\begin{aligned}
 B(E+L,D)&=B(E+L+D,D)=B(E+L+D,D+L)\\
         &=B(E,D+L)=B(E,D).
\end{aligned}
\]
Each pair $(a,b)$ in this calculation is an invertible affine
change of $(E,D)$ at fixed $L$. Thus $(a,b,L)$ is a product
tuple at every step. Group the terms on $(E,L)$ at the two
ends and cancel $y(D)$ to obtain $x\preceq z$.
\end{proof}

More generally, let $G_1\preceq G_2$ at depth $j$ and
$G_1\preceq U$, with both families equivariant and of zero
invariant projection. Write $L=d+PA$, $D=e+PB$ with
$0\le d,e<P$, and $K=\lfloor(d+e)/P\rfloor$.
In the sum $\widehat G_1(L+D)\boxplus\widehat G_2(D)$ the
least digits contribute $U((d+e)\bmod P,e)=U(d,e)$. Hence
\[
\begin{aligned}
 \widehat G_1(L+D)\boxplus\widehat G_2(D)
 &=U(d,e)\boxplus G_1(A+B+K)\boxplus G_2(B)\\
 &=U(d,e)\boxplus G_1(A+B)\boxplus G_2(B)\\
 &=\widehat G_1(L)\boxplus\widehat G_2(D).
\end{aligned}
\]
Indeed $(A+B,B)$ is independent of $(d,e)$, so
Lemma~\ref{res:sabsShear} removes $K$ before applying
$G_1\preceq G_2$. Taking both families equal to $G$ gives
$f\preceq f$. For a unit $u$, the new least digit and upper
variable are $ud\bmod P$ and $uA+\lfloor ud/P\rfloor$.
Remove the shift using $U(d)$ and apply unit invariance of $G$.
Finally $L+PD$ has least digit $d$ and upper variable
$A+(D\bmod P^j)$, so
\[
 f(L+PD)\boxplus g(D)=f(L)\boxplus g(D)
\]
by the self shear of $G$ on the upper variable.
To obtain $f\preceq U$ from $f\preceq f$ use
\[
 \begin{aligned}
 f(L+D)\boxplus U(D)
 &=(f(L+D)\boxplus f(D))\boxplus C(D)\\
 &=(f(L)\boxplus f(D))\boxplus C(D)
 =f(L)\boxplus U(D).
 \end{aligned}
\]
The two regroupings use \eqref{eq:disjointassoc} with the
ray generated by $f$ on the independent first coordinate.
That ray has zero invariant projection by Lemma~\ref{res:sabsDigits}.

For a subspace $W\le\mathbb F_P^d$ lift a basis adapted to $W$
to a basis of the cyclic module of exponent $P^{j+1}$.
Write
$A_d(W)$ for the sum of $f$ on the basis variables belonging
to $W$ and $g$ on the others.

Thus $A_d(0)=H_d$ is the old
sum and $A_d(\mathbb F_P^d)=T_d$ the sum of $f$.
\begin{lemma}[Flags of subspaces of the reduced module]
The\label{res:sabsAdapt} flag $A_d(W)$ is independent of the adapted basis.
For all $W,W'\le\mathbb F_P^d$ it satisfies \eqref{eq:oldgram}
and it attains equality in \eqref{eq:shearupper} for
$\alpha=(1,\ldots,1)$.
\end{lemma}
\begin{proof}
Within each block use
unit invariance and the two self shears.
One may add a first
block variable to a second by $g\preceq f$, and a multiple
of $P$ times a second block variable to a first by the last
display.

Indeed put the variables in a column. A change of adapted basis
has the following factorization over $\Z/P^{j+1}\Z$,
with $B\equiv0\bmod P$ and $S=D-CA^{-1}B$,
\[
 \begin{pmatrix}A&B\\C&D\end{pmatrix}
 =\begin{pmatrix}1&0\\CA^{-1}&1\end{pmatrix}
  \begin{pmatrix}A&0\\0&S\end{pmatrix}
  \begin{pmatrix}1&A^{-1}B\\0&1\end{pmatrix}.
\]
Both $A$ and $S$ are invertible since their reductions are
the two invertible diagonal blocks. The entries of $A^{-1}B$
are multiples of $P$. Repetition of each allowed elementary
addition gives all the required coefficients.
Extend a basis of $W\cap W'$ separately to bases of $W,W'$,
then extend their union to a basis of $\mathbb F_P^d$.
Any lift is invertible since its determinant is a unit.
For each coordinate the pair of summands is $(f,f)$ on
$W\cap W'$, $(f,g)$ or $(g,f)$ on the two complements,
and $(g,g)$ elsewhere. The first pairing is $m+h$, all
others are $m$. Each sum is unchanged on replacing the two
membership indicators by their maximum and minimum.
Regrouping over independent coordinates is valid by the
zero projection assertion of Lemma~\ref{res:sabsDigits}. Hence
\begin{align}
 [A_d(W),A_d(W')]&=dm+h\dim(W\cap W'),\label{eq:oldgram}\\
 A_d(W)\boxplus A_d(W')&=A_d(W+W')\boxplus A_d(W\cap W').
 \nonumber
\end{align}
Both $f$ and $g$ satisfy the shear with the full partition.
In the adapted basis their pairings with $g$ are both $m$,
so $[A_d(W),H_d]=dm$ as required.
\end{proof}

Put $C_d=\boxplus_{i<d}C(L_i)$ and let $U_d$ be the full partition
on the block. To sum \eqref{eq:oldsplit} over $i$, we need zero
invariant projection on the cone generated by $f$ and $C$ on
one coordinate. For an invariant flag $p_0$ set
\[
 \psi(t)=[p_0,(1-t)f\boxplus tC],\qquad 0\le t\le1 .
\]
By \eqref{eq:resind}, $\psi(0)=\psi(1)=0$ since $f$ and the
ordinary digit sum $C$ have zero invariant projection.
Also $2\psi(1/2)=[p_0,U]=0$. Concavity forces $\psi=0$
on the whole segment. Its nonnegative dilates form a cone
closed under addition by the two-flag calculation, so the
invariant ray test applies throughout. Hence
\eqref{eq:disjointassoc} on successive independent coordinates gives
\[
 T_d\boxplus C_d
 =\mathop{\boxplus}_{i<d}\big(f(L_i)\boxplus C(L_i)\big)=U_d .
\]
All three flags are parallel to the full line. Thus
$K_d=C_d\boxplus U_d^-$ is opposite to $T_d$.
We record the independence needed when extending
the block. If $p_0$ is invariant, it is parallel to this line
and pairs to zero with both directions by \eqref{eq:resind}.
Consequently
\[
 [p_0,sC_d\boxplus tU_d^-]=s[p_0,C_d]\le0\qquad(s,t\ge0).
\]
These sums form a convex cone by translation on the full line.

Thus their invariant projections vanish. On splitting the block
into its first $d$ coordinates and one new coordinate, the independent
sum rule and \eqref{eq:disjointassoc} give
\[
 K_{d+1}=(C_d\boxplus C(L_d))\boxplus(U_d^-\boxplus U_{\{d\}}^-)
        =K_d\boxplus(C(L_d)\boxplus U_{\{d\}}^-),
\]
using the opposite in the original product coordinates.
Take $x=A_d(W)$ or $x=g$ on any one basis variable.
Both have zero invariant projection and a self shear on
the entire block. For an independent copy $D$, the proof of
the first test in \eqref{eq:sheartests} gives
\[
 [C_d,x(L)]=[C_d,x(L+D)\boxplus x(D)]
 \ge [C_d,x(L+D)]+[C_d,x(D)]=0 .
\]
In the basis defining $x$, Lemma~\ref{res:sabsDigits} gives
$[x,T_d]=[x,U_d]=\|x\|^2$. Since $x$ is parallel to the full line,
\[
 0\ge [x,T_d]+[x,K_d]
 \ge [x,T_d]+[x,C_d]-[x,U_d]\ge0 .
\]
Thus $x$ is parallel to the pair $T_d,K_d$.
Old summands on extra independent coordinates pair to zero
with both flags by \eqref{eq:resind}, so adjoining them
preserves parallelism by Lemma~\ref{res:sabsTrans}.

\subsection{Removing the old sum}
We separate the contribution of the previous digits in \eqref{eq:oldgram} by passing to the associated grading.
Take the metric ultraproduct of the gradings $D_{H_n}$ along
a free ultrafilter on the integers, and denote the map on
fixed flags by $R$. At index $n$ use the stabilizer of $H_n$
in the group of finite cyclic basis changes. Each fixed group
element belongs to this stabilizer eventually, by invariance
of the old sum. For any two elements their actions therefore
satisfy the group law on a common tail, giving an action on
the ultraproduct. In the $n$th
grading write $-H_n'$ for the central opposite of
$H_n'=D_{H_n}H_n$, using \eqref{eq:centralgrade}.

For fixed $W\le\mathbb F_P^d$ put
\[
 J(W)=\lim_{\mathcal U}\big(D_{H_n}A_n(W)\boxplus(-H_n')\big),
 \qquad n\ge d .
\]
Here and below the limit denotes the class in the ultraproduct.
The individual translations are taken before passage to the
limit.
The weight distribution of the difference is the law
of the weight of $A_n(W)$ minus that of $H_n$ in their joint
law, by the construction on the chain of $H_n$.

\begin{lemma}[The centered subspace flags]
For\label{res:sabsNew} every $W\le\mathbb F_P^d$ the translated sequence defining
$J(W)$ has uniformly integrable squared weights. Its ultralimit
has mean zero, is parallel to the pair $RT_d,RK_d$ and
satisfies \eqref{eq:newgram}.
\end{lemma}
\begin{proof}
For flags $u,v$ and $M\ge0$ put
\[
 \begin{aligned}
 q_M(u,v)^2
 &=\int(s-t-M)_+^2\dd\mu_{u,v}(s,t)\\
 &=2\int_{b<a}\big(r(u_a)-r(u_a\cap v_{b-M})\big)\dd a\,\dd b .
 \end{aligned}
\]
Indeed the region $t+M<b<a\le s$ has area
$(s-t-M)_+^2/2$.
It vanishes for uniformly bounded relative shifts, that is,
$u_a\subset v_{a-M}$ at every continuity step.
This order is
preserved on adding any common flag by the step formula for
addition.
Let $u^0,v^0$ be obtained by clipping $A_d(W),H_d$ to
$[-M/2,M/2]$ and adding the same sum of old terms at
$d,\ldots,n-1$. Both relative shifts are at most $M$.

For the distance formula let $z\le v+M$. The rank integral gives
\[
 q_M(u,v)\le q_0(u,z)\le d(u,z).
\]
On taking $z_a=u_a\cap v_{a-M}$, the common two-flag lattice
gives the weight $\min(s,t+M)$, so $d(u,z)=q_M(u,v)$.
Thus $q_M$ is $1$-Lipschitz in $u$. For the second argument, if $z\le v+M$,
\[
 q_M(z,v')\le q_M(v+M,v')=q_0(v,v')\le d(v,v').
\]
Here monotonicity follows from
$r(A)-r(A\cap B)=r(A+B)-r(B)$. Minimizing first over flags
below $v'+M$ and then over $z\le v+M$ gives
$q_M(u,v')\le q_M(u,v)+d(v,v')$.
Apply the estimate in both orders. If $\epsilon_M$ is the
sum of the two clipping errors at $M/2$ for $A_d(W),H_d$,
then for $u=A_n(W)$ and $v=H_n$ contraction gives
\[
 q_M(u,v),q_M(v,u)\le d(u,u^0)+d(v,v^0)\le\epsilon_M .
\]
Consequently
\[
 \int_{|s-t|>2M}(s-t)^2\dd\mu_{u,v}
 \le4\int (|s-t|-M)_+^2\dd\mu_{u,v}
 \le8\epsilon_M^2\longrightarrow0
\]
uniformly in $n\ge d$.
Clipping and taking
limits now gives a flag, of mean zero by subtraction of means.

Write $D_n=D_{H_n}$ and $J_n(W)=D_n A_n(W)\boxplus(-H_n')$.
At each finite $n$ all $A_n(W)$ lie in the equality class of
Lemma~\ref{res:sabsUpper} by Lemma~\ref{res:sabsAdapt}.
Translation by $tH_n$ is isometric there, hence so is $D_n$
by \eqref{eq:grmetric}. In particular $D_n$ preserves their
midpoints and sums. Central translation and \eqref{eq:oldgram}
give
\[
 \begin{aligned}
 [J_n(W),J_n(W')]
 &=[A_n(W),A_n(W')]-[A_n(W),H_n]\\
 &\qquad -[H_n,A_n(W')]+\|H_n\|^2\\
 &=h\dim(W\cap W').
 \end{aligned}
\]
All terms involving the growing norm of $H_n$ have now cancelled.
We obtain
\begin{align}
 [J(W),J(W')]&=h\dim(W\cap W'),&
 RA_d(W)&=RH_d\boxplus J(W),\label{eq:newgram}\\
 J(W)\boxplus J(W')&=J(W+W')\boxplus J(W\cap W').\nonumber
\end{align}
For the middle identity use
$A_n(W)\boxplus H_d=A_d(W)\boxplus H_n$ by independence.
Both shorter flags lie in the same equality class with weights
one on the first $d$ coordinates and zero elsewhere. Applying
$D_n$ and translating by $-H_n'$ gives
$J_n(W)\boxplus D_nH_d=D_n A_d(W)$ before passage to the limit.
For the last identity translate the two sides of the graded
sum rule by $-2H_n'$.
For parallelism put $a=T_d$, $b=K_d$.
Since $[H_n,a]+[H_n,b]=0=[H_n,a\boxplus b]$,
\eqref{eq:flatold} and \eqref{eq:grmetric} give
$d(D_n a,D_n b)=d(a,b)$. The norms are preserved, so the
graded pair remains opposite. For $x=A_n(W)$ we now have
\[
 0\ge[D_nx,D_na]+[D_nx,D_nb]\ge[x,a]+[x,b]=0,
\]
by contraction. The same holds for $x=A_d(W)$.
Translation by $-H_n'$ preserves the first equality since
the central direction pairs additively and its two pairings
with the opposite pair sum to zero. Passing to the limit gives
parallelism of $J(W)$ and $RA_d(W)$ to $RT_d,RK_d$.
\end{proof}

The unit vector and covector data are
\[
 F^*(v)=J(\langle v\rangle),\qquad
 H^*(\phi)=RA_d(\ker\phi\cap\mathbb F_P^d)\boxplus RK_d
\]
for $d$ large enough to contain the supports. Increasing $d$
adds independent $f$ terms and their opposites which cancel.
In detail $K_{d+1}$ is the sum of $K_d$ and the new opposite,
by the independent splitting of the full partition.
Grading preserves these translations since $H_n$ is parallel
to both pairs.

We extend the middle identity in \eqref{eq:newgram} of
Lemma~\ref{res:sabsNew}. For $W\cap W'=0$ we have
\[
 J(W)\boxplus RA_d(W')=RA_d(W+W').
\]
Indeed for $n\ge d$ choose the first $d$ basis vectors
adapted to both subspaces. In each of those coordinates the two
sides of
\[
 A_n(W)\boxplus A_d(W')=A_d(W+W')\boxplus H_n
\]
contain either two copies of $g$ or one each of $f,g$.
Beyond $d$ there is a single copy of $g$. Regrouping follows
by the product metric. Grade by $H_n$, using the isometry
criterion on these four flags, translate by $-H_n'$ and
pass to the limit.

If $\phi(v)\ne0$, take $W=\langle v\rangle$ and $W'=\ker\phi$
in the block. Then
\[
 F^*(v)\boxplus H^*(\phi)
 =\big(J(W)\boxplus RA_d(W')\big)\boxplus RK_d
 =RT_d\boxplus RK_d=0.
\]
The first regrouping is translation in the parallel set of
$RT_d,RK_d$.
Thus the two flags are opposite, and both have
squared norm $h$ by \eqref{eq:newgram}.
For distinct hyperplanes $B,B'$ in a common block, the
isometries of grading on the equality class and of translation
by $RK_d$ give
\[
 d(RA_d(B)\boxplus RK_d,RA_d(B')\boxplus RK_d)^2
 =d(A_d(B),A_d(B'))^2=2h((d-1)-(d-2))=2h
\]
by \eqref{eq:oldgram}. Their translated flags are orthogonal.
For $W,W'\le\mathbb F_P^d$ we also have
\[
 \begin{aligned}
 [J_n(W),D_n A_d(W')]
 &=[A_n(W),A_d(W')]-[H_n,A_d(W')]\\
 &=[A_d(W),A_d(W')]-[H_d,A_d(W')]\\
 &=h\dim(W\cap W').
 \end{aligned}
\]
The first equality uses the same isometry, and the second
uses independence beyond $d$. Take $W=\langle v\rangle$ and
$\phi(v)=0$. In the limit the pairings with
$RA_d(\ker\phi)$ and $RT_d$ are both $h$. Translation by
$RK_d$ thus gives $[F^*(v),H^*(\phi)]=0$.

Distinct lines in a plane have the same sum of flags,
namely $J$ of that plane, since $J(0)=0$. For distinct
hyperplanes $B,B'$ the corresponding sum is
\[
 (RT_d\boxplus RA_d(B\cap B'))\boxplus 2RK_d .
\]
Indeed grade the sum rule in \eqref{eq:oldgram} and translate
both summands along the common line. The sum depends only on
$B\cap B'$. These are the two shear identities.

There is a detail concerning the group action. A lifted
basis change carries the $J$ and $RA$ terms to the indicated
terms in the new basis, but can change the opposite of $RT_d$.
We give the rank comparison explicitly. Let $b,b'$ be opposites
of a flag $a$ and suppose each $x_i$ is parallel to both
pairs. For any scalar matrix $V$, thresholds $\alpha_i$ and
$t_i\ge0$ one has
\begin{equation}\label{eq:changeoppositerank}
 r\left(\sum_i V_{\cdot i}(x_i\boxplus t_i b)_{\alpha_i}\right)
 =r\left(\sum_i V_{\cdot i}(x_i\boxplus t_i b')_{\alpha_i}\right).
\end{equation}

Take a finite chain of continuity cuts of $a$ and let $a_0$
be a finite approximation constant on its bands.
Use the
complementary cuts of $b$ to give the bands the negatives
of these weights, obtaining $b_0$, and likewise obtain $b'_0$.

The joint laws of opposite pairs give
$d(b,b_0)=d(b',b'_0)=d(a,a_0)$.
For each choice of complements
the steps of every $x_i$ split across the bands by parallelism.
In a band of weight $c$ for $a_0$, the step for the first
sum with $b_0$ is therefore the image of $(x_i)_{\alpha_i+t_i c}$
on the corresponding chain quotient.

The same holds for
$b'_0$.
These images are intrinsic to the quotient, since
for consecutive steps $E\subset F$ they are given by
$((F\cap (x_i)_{\alpha_i+t_i c})+E)/E$.
Scalar matrices act
componentwise and the ranks add, proving the formula with
$b_0,b'_0$.

Let $d(a,a_0)\to0$.
At thresholds of continuity
of the two limiting flags the steps converge in rank by the
joint distance formula.
For two lists of steps $S_i,S'_i$ the change in the rank
of the matrix image is bounded by
\[
 \sum_i \big(r(S_i)+r(S'_i)-2r(S_i\cap S'_i)\big),
\]
by comparison with the image of $\bigoplus_i(S_i\cap S'_i)$.
Approach arbitrary thresholds from below through common
continuity points to include all atoms.

Apply \eqref{eq:changeoppositerank} with $a=RT_d$, $b=RK_d$
and $b'$ its transport.
Use the vector terms $J(W)$ with
$t_i=0$ and the unshifted hyperplane terms $RA_d(W')$ with
$t_i=1$.
Both families are parallel to both pairs since the
basis change permutes each family and fixes $RT_d$.

For any finite collection of steps choose $d$ containing their
supports and the support of the basis change. Lift its matrix
to the cyclic ring, where its determinant is a unit.
The transported ranks agree with the original ranks, and the
preceding comparison removes the transported opposite. For a
presentation $D(Z\cap\ker C)$ on a direct sum $Z$ of steps,
\[
 r(D(Z\cap\ker C))=r((C,D)Z)-r(CZ).
\]
Thus the substitution preserves every such rank, including the
rank of a sum of two expressions. It preserves the rank distance
$2r(A+B)-r(A)-r(B)$ and descends to equal expressions.
Composition holds on generators, and hence on all expressions
and their completions by isometry. This gives the action of
the linear group over $\mathbb F_P$.
Thus Section~\ref{split:lift} applies
in these lattices and gives the family $D^*(\gamma,v)$,
initially with measure $\nu^*$ of mass $h$.

For the vector flags the actual cyclic basis changes act by
their reductions even after passing to functions.
For a fixed
change take the tail beyond its support.
All unit vector
flags transform as asserted, and all unit covector flags
on the tail are fixed, since they can be computed using just
the tail coordinates.

To justify the latter observation, include
the remaining coordinates as independent full $f$ terms and cancel
their opposites as above.
Write $b$ for the action of the actual change and $\bar b$
for its reduction on direction vectors. For fixed $v$ choose
the tail beyond the supports of the change and of $v,\bar b v$.
In the two systems indexed respectively by the original basis
and its transform by $\bar b$, use the closed relation $y=bx$
in the ambient lattice, restricted to the product of the two
generated systems.
It is preserved by scaling, addition and interpolation because
$b$ acts by lattice automorphisms commuting with scalar matrices.
The relation holds for $F^*(cv+d)$ and its transform for every
tail vector $d\ne0$, and for the tail covectors, which are
unchanged. Paired recovery as in Lemma~\ref{res:sabsTail} gives
\[
 bD^*(\gamma,v)=D^*(\gamma,\bar b v).
\]

\paragraph{Orthogonality and positivity.}
For a basis coordinate $i$ (in any fixed cyclic basis) put $g'_i=Rg(L_i)$.
There is an opposite $k_i$ obtained in the definition of $J$
by replacing $A_n(W)$ by the sum $H_n^{(i)}$ omitting $i$.
In the chosen basis $g_i=g(L_i)$ and $H_n^{(i)}$ satisfy
\eqref{eq:shearupper} with equality for the complementary
weight vectors $\mathbf e_i$ and $\one-\mathbf e_i$,
respectively. Indeed only the indicated coordinates contribute
to either side, by independence and $g\preceq U$. Thus
$D_n g_i\boxplus D_n H_n^{(i)}=H_n'$ by
Lemma~\ref{res:sabsUpper} and \eqref{eq:grmetric}. The translated
flag $D_nH_n^{(i)}\boxplus(-H_n')$ is opposite to $D_n g_i$.
Its law is the reflection of the fixed law of $g_i$, which
also proves the required uniform tail bound.

View $x_i(L)=g(L_i)$ and $y(L)=A_n(W)$ as families on the
whole block. In the chosen basis the self shear of $g$ gives
$x_i\preceq H_n$. In an adapted basis $g\preceq f$ and
$g\preceq g$ give $H_n\preceq y$, with $H_n$ unchanged.
Hence $x_i\preceq y$ by Lemma~\ref{res:sabsShear}.
The proof of the second test in \eqref{eq:sheartests} applies
to this block since $x_i$ has zero invariant projection and
$x_i\preceq U$ for the full block, by adjoining the independent
full partitions of the other coordinates to the shear on $i$.
Thus $[g(L_i),A_n(W)]\ge\|g(L_i)\|^2=m$ for every $i$, and
\[
 nm\le\sum_{i<n}[g(L_i),A_n(W)]\le[H_n,A_n(W)]=nm .
\]
Each summand is therefore $m$. In particular
\[
 [H_n^{(i)},A_n(W)]\ge(n-1)m,\qquad
 d(H_n^{(i)},A_n(W))^2\le m+h\dim W .
\]
Contract in the grading and translate by $-H_n'$. Then
\[
 d(k_i,J(W))^2\le m+h\dim W=\|k_i\|^2+\|J(W)\|^2,
\]
so $[k_i,J(W)]\ge0$. On the other hand $g_i$ and $A_n(W)$
belong to the equality class in the chosen basis, whence
\[
 [D_n g_i,J_n(W)]=[g_i,A_n(W)]-[g_i,H_n]=m-m=0 .
\]
Thus $[g'_i,J(W)]=0$.

For a covector, take the
block large enough to contain the basis change.
The old coordinate
is parallel to $T_d,K_d$ and pairs to $m$ with both $T_d$
and the hyperplane $A_d$.
By contraction and translation on the parallel set,
\[
 [g'_i,H^*(\phi)]
 =[g'_i,RA_d(\ker\phi)]-[g'_i,RT_d]\ge m-m=0 .
\]
Here $g_i,T_d$ lie in the same equality class in the chosen
basis, so their pairing is preserved.
For covectors supported beyond the basis change and coordinate $i$,
$[k_i,H^*(\phi)]\ge0$ as well.

In fact the covector is $Rz$ with
$z=A_d(\ker\phi)\boxplus K_d$ computed on its own block.
The two contributions pass through $R$ by parallelism.
Since $z,H_n^{(i)}$ are supported off $i$,
Lemma~\ref{res:absind} gives
$[H_n,z]=[H_n^{(i)},z]$. Consequently
\[
 \begin{aligned}
 [D_n H_n^{(i)}\boxplus(-H_n'),D_n z]
 &=[D_n H_n^{(i)},D_n z]-[H_n,z]\\
 &\ge [H_n^{(i)},z]-[H_n,z]=0
 \end{aligned}
\]
by \eqref{eq:grtrans} and contraction. Pass to the ultralimit.

\begin{lemma}[Pairing with an interpolated flag]
For\label{res:sabsInterp} every fixed flag $u$ the condition $[u,z]\ge0$ defines
a closed cone stable under interpolation. At every point $s$,
including the nodes, one has
\begin{align}
 [u,\mathcal I_N(z;s)]&\ge\sum_{v\in N}[u,z_v],
 \label{eq:interporder}\\
 D_u\mathcal I_N(z;s)&=\mathcal I_N(D_u z;s)
 \quad\text{if equality holds}.\nonumber
\end{align}
\end{lemma}
\begin{proof}
Closure under sums follows from superadditivity. For a subspace
$E$, interpolation on the intersections with
$E$ is contained step by step in the restriction of the output.
Projection of the output is contained in interpolation on the
quotients.
For integral inputs the inclusion and quotient maps carry
admissible polynomial coefficients to admissible coefficients.
This also holds for the saturated spaces. Indeed, if multiplication
by a nonzero scalar form puts a polynomial in the generated
space, the same form works after either map. Passage to the
directed join is valid by continuity in rank. Evaluating now
gives the two inclusions even at a node.

They pass to real inputs by approximation, since inclusion is
closed and restriction and projection contract by the joint
rank inequality.
Write $Y=\mathcal I_N(z;s)$, and let $m_E$ denote the mean
on $E$ with the original rank, without dividing by $r(E)$. Then
\[
 \Delta(E):=[\one_E,Y]-\sum_{v\in N}[\one_E,z_v]
 =m_E(Y|_E)-m_E\big(\mathcal I_N(z|_E;s)\big)\ge0 .
\]
Indeed $m_E(F|_E)=[\one_E,F]$ by integration of the intersection
ranks, and interpolation adds the means on $E$. Thus
\[
 [u,Y]-\sum_{v\in N}[u,z_v]=\int_\R\Delta(u_a)\dd a ,
\]
since the constant contributions for $a<0$ cancel by addition of
the full means.

In equality $\Delta(u_a)=0$ at every continuity cut of $u$,
by continuity of the pairing in the indicator flag. Include
also the two extreme subspaces $0,\one$. For nested cuts
$E\subset F$, the restriction inclusion on $F$ is equality
since its integrated rank difference is $\Delta(F)=0$.
Indeed the step ranks agree almost everywhere, and left
continuity and strictness of rank give equality at every step.
For $E\subset F$ apply the quotient inclusion to the data on
$F$. The projected output has mean $m_F(Y|_F)-m_E(Y|_E)$
by modularity. Subtracting the mean of the interpolant on
$F/E$ gives $\Delta(F)-\Delta(E)=0$. Thus this inclusion
also gives equality on every step.

This proves
commutation on every chain quotient and then in the grading.
We justify passage through the ultraproduct, including at
an interpolation node.
For fixed integral data of bounded
radius the Taylor solution spaces in any fixed degree commute
with the ultraproduct, since they involve only finitely many
matrix and lattice operations.

At an off-node point the
evaluation of the step generated by a solution space is its
ordinary evaluation, so the assertion holds there.
At a node
the saturated evaluation in the ultraproduct is contained
in the ultraproduct of the saturated evaluations.

Indeed,
the family of ultraproducts of the saturated spaces in each
degree contains the generators, is closed under multiplication
by forms and satisfies scalar division.
These assertions
use the matrix operations for each fixed form separately.

Evaluation of the generated saturated space in each degree
therefore gives the inclusion, which persists under the
increasing join over degrees. For a fixed step write $A(s)$
for its saturated evaluation in the ultraproduct, and $A_i(s)$
for the component evaluations. Choose $s_0$ outside the nodes
in the infinite coefficient field $\overline{\mathbb F}_P$,
even when every $\mathbb F_P$-rational point is a node.
Then, with $\mathcal U$ the ultrafilter,
\[
 r(A(s))=r(A(s_0))=\lim_{\mathcal U}r_i(A_i(s_0))
 =\lim_{\mathcal U}r_i(A_i(s)).
\]
The middle equality uses ordinary evaluation in a fixed degree
at $s_0$. The outer equalities use constancy of fibre rank.
Thus the inclusion is equality, without interchanging a
supremum over degrees with an ultralimit.
For the graded maps used here each input has a fixed law.
Given $\epsilon>0$, clip each input with norm error below
$\epsilon$ and round on a common grid of mesh $1/q$, $q=P^f$.
Use these same scalar operations on every graded image.
The error in either evaluated output is at most
$|N|(\epsilon+\sqrt{r(\one)}/q)$, by
Lemma~\ref{lem:evlip} and contraction of saturated evaluation.
For this fixed grid the Frobenius construction reduces to
integral data at level $q$, with inverse Frobenius applied to
the nodes and evaluation point as in \eqref{eq:frobinterp}.
Thus the preceding comparison applies. Let $q\to\infty$ and then $\epsilon\downarrow0$.
\end{proof}

Apply Lemma~\ref{res:sabsTail} to the two cones of
Lemma~\ref{res:sabsInterp} for $g'_i,k_i$.
Every new vector function is parallel and orthogonal
to this old line, since the sum of the two pairings is at most
zero.
Each old coordinate line in a fixed basis is parallel to
the others.

Indeed write $Q_i=H_n^{(i)}$. For $i\ne l$ all four flags
$g_i,g_l,Q_i,Q_l$ belong to the same equality class. Thus
after grading their pairings are still computed on the
independent coordinates. Since $[Q_i,H_n]=(n-1)m$,
\[
 \begin{aligned}
 [g'_i,g'_l]&=0,\qquad [g'_i,k_l]=m-m=0,\\
 [k_i,k_l]&=(n-2)m-2(n-1)m+nm=0 .
 \end{aligned}
\]
The right sides hold at every sufficiently large index before
taking the limit. This gives the product metric and permits
translation by any old terms of the basis.

Finally fix a primitive linear combination $T$ in the block
of size $d$. We have $[C(T),H_n]=0$ for $n\ge d$ by computing
in a basis containing $T$ and using \eqref{eq:oldsplit}.
The first shear test applies to $A_n(W)$ on the entire block.
Indeed, with $L$ the block and $D$ an independent copy, write
$A=A_n(W)$. The adapted basis gives $A\preceq A$ and zero
invariant projection. Thus for $z=C(T)$ the product formula
and superadditivity give
\[
 [z,A(L)]=[z,A(L+D)\boxplus A(D)]
 \ge [z,A(L+D)]+[z,A(D)]=0.
\]
Consequently $[D_n z,J_n(W)]\ge[z,A_n(W)]-[z,H_n]\ge0$.
The tail covectors pair nonnegatively with $RC(T)$ by
independence before contraction. Passing to the limit and
applying Lemmas~\ref{res:sabsInterp} and~\ref{res:sabsTail} gives
\begin{equation}\label{eq:comppos}
 [RC(T),D^*(\delta,v)]\ge0\qquad(\delta\ge0,\ v\ne0).
\end{equation}

\subsection{Equality of interpolated norms under grading}
For $s\notin N$ write $E(z)$ for the squared norm of the
interpolant at $s$. Its independence of $s$ follows from
the fibre calculation \eqref{eq:satfibre} for integral data
and approximation for general data, as in
Section~\ref{split:digitplane}.
\begin{proposition}[Interpolation and grading]
For\label{res:absconv} a grading $D_u$, data $z$ at the nodes $N$ and $s\notin N$,
\begin{equation}\label{eq:gradeconv}
 E(z)\le E(D_u z),\quad
 E(z)=E(D_u z)\ \Longrightarrow\
 D_u\mathcal I_N(z;s)=\mathcal I_N(D_u z;s).
\end{equation}
\end{proposition}
\begin{proof}
First take integral weights with common radii and put
$R=\sum_v R_v$. Use the same grading $u$ on each coefficient
space. At a finite stage,
\[
 A_i=\frac{(A\cap F_i)+F_{i-1}}{F_{i-1}},\qquad
 r(A_i)=r(A\cap F_i)-r(A\cap F_{i-1}),\qquad
 \sum_i r(A_i)=r(A).
\]
For every scalar matrix $T$ acting between coefficient spaces,
\[
 D_u(T^{-1}A)\subseteq T^{-1}D_u A,\qquad
 D_u(A\cap B)\subseteq D_u A\cap D_u B .
\]
Indeed $T$ preserves the filtration on the coefficient spaces.
If $x\in F_i$ and $Tx\in A$, its class maps into $A_i$.
A representative in $A\cap B\cap F_i$ gives the second
inclusion. Both persist in the rank limit, since inclusion
is equivalent to vanishing of the directed rank difference.

For the Taylor map $T_e$ let $A$ be the external sum of
the prescribed jet steps. Grading commutes with external sums,
so
\[
 D_uV_e=D_u(T_e^{-1}A)\subseteq T_e^{-1}D_u A=V'_e,\qquad
 r(V'_e)\ge r(V_e).
\]
If $Y$ is the output weight at an off-node point,
then \eqref{eq:satfibre} gives, for $0\le e\le2R$,
\[
 \begin{aligned}
 \mathbb E(Y-R+e)_+
 &=\sum_{i=1}^e\Pr(Y\ge R+1-i)\\
 &=\sum_{i=1}^e\big(r(V_i)-r(V_{i-1})\big)=r(V_e).
 \end{aligned}
\]
The two outputs have the same mean by the full jet count. For
integers $-R\le a\le R$ use
\[
 a^2=R^2+(1-2R)(a+R)+2\sum_{j=1-R}^{R-1}(a-j)_+ .
\]
Taking expectations, subtracting and setting $e=R-j$ gives
\[
 E(D_u z)-E(z)=2\sum_{e=1}^{2R-1}\big(r(V'_e)-r(V_e)\big)\ge0 .
\]

Grading preserves ranks and can only increase intersection
ranks, so it contracts distances. More precisely, for
$q=P^r$ choose integral approximants $z_v^{(q)}$ with
$q^{-1}z_v^{(q)}\to z_v$. Apply the integral inequality at the
nodes $v^{1/q}$, where $D_u z_v^{(q)}$ still has integral jumps.
Divide the squared norms by $q^2$. By \eqref{eq:frobinterp},
contraction of $D_u$ and Lemma~\ref{lem:evlip}, this gives the
inequality for real weights.

The output law is the same at a node by
saturation, so the norm comparison is independent of where
we evaluate.

We prove the implication by inserting one extra datum.
For any subspace $B$, set $w=\one_B$ and denote insertion of
$t w$ at $s$ by $(z,t w)$. We claim
\begin{equation}\label{eq:extraderiv}
 \lim_{t\downarrow0}\frac{E(z,t w)-E(z)}{2t}
 =[w,\mathcal I_N(z;s)] .
\end{equation}
First take bounded jumps in $P^{-r}\Z$ and $t=P^{-k}$,
$k\ge r$. At scale $Q=P^k$ use data $Qz_v$ at $v^{1/Q}$
and evaluate at $s_Q=s^{1/Q}$ by \eqref{eq:frobinterp}.
Let $V_e$ be the original spaces at this scale, and set
$Z=Q\mathcal I_N(z;s)$. Write $R$ for the sum of the radii
of $Qz_v$. Evaluation on $V_e$ at $s_Q$ has image
$Z_{R+1-e}$ and kernel $L_{s_Q}V_{e-1}$, since the vanishing
linear form $L_{s_Q}$ is a unit at the other nodes.
Thus the augmented space $V_e\cap\operatorname{ev}_{s_Q}^{-1}B$
has rank
\[
 r(V_e)-r(Z_{R+1-e})+r(Z_{R+1-e}\cap B),\qquad
1\le e\le2R+2 .
\]

Here the extra radius is one. Its two Taylor conditions are
membership in $B$ for the value and no restriction on the first
derivative. For a single datum $Z$ at any point distinct from
$s_Q$, the output is $Z$ itself. Hence before insertion its
degree $e-1$ space has rank
\[
 \sum_{i=1}^e r(Z_{R+1-i})=r(V_e)
\]
and evaluation image $Z_{R+1-e}$ at $s_Q$.
For $e>2R$ the multiples of the product of the original
vanishing forms to orders twice their radii already have
full image at $s_Q$. Thus the rank formula includes the two
extra degrees $e=2R+1,2R+2$. The augmented ranks agree for
both problems through $2(R+1)$, so their successive differences
give the same output law at total radius $R+1$.
The two-flag formula now gives
\[
 E(z,t w)=Q^{-2}\|Z\boxplus w\|^2
 =E(z)+2t[w,\mathcal I_N(z;s)]+t^2\|w\|^2 .
\]

To pass from the discrete scales to arbitrary data, let
$W,W_t$ be the interpolating filtrations before evaluation
for $z,(z,tw)$, respectively. Their squared norms are
$E(z),E(z,tw)$. Since $\ell_s(0,\xi)=0$, the functional
$\Phi$ of \eqref{variational} changes by $\ell_s(tw,\xi)$.
We claim
\[
 0\le E(z,t w)-E(z)-2\ell_s(tw,W)\le t^2\|w\|^2 .
\]

The lower bound follows from
$2\Phi_{(z,tw)}(W)-\|W\|^2=E(z)+2\ell_s(tw,W)$.
For the upper bound apply \eqref{variational} to the old
data with test $W_t$, and \eqref{eq:jetmixed} to $tw,0$.
With $d_t=d(W_t,W)$ this gives
\[
 \begin{aligned}
 E(z,t w)&\le E(z)-d_t^2+2\ell_s(tw,W_t)\\
 &\le E(z)+2\ell_s(tw,W)+2t\|w\|d_t-d_t^2 .
 \end{aligned}
\]
Complete the square. For the interpolant $W'$ of $z'$, apply
\eqref{variational} to each interpolant as a test for the other.
Adding the two inequalities and using \eqref{eq:jetmixed} gives
\[
 \begin{aligned}
 d(W,W')^2
 &\le\sum_v\big(\ell_v(z_v,W)-\ell_v(z_v,W')
       -\ell_v(z'_v,W)+\ell_v(z'_v,W')\big)\\
 &\le d(W,W')\sum_v d(z_v,z'_v).
 \end{aligned}
\]
The mixed bound extends from finite tests by the uniform
approximation following Lemma~\ref{res:sitmixed}. In particular,
uniformly in $t>0$,
\[
 \frac{|\ell_s(tw,W)-\ell_s(tw,W')|}{t}
 \le\|w\|d(W,W')\le\|w\|\sum_v d(z_v,z'_v).
\]

Consequently for every $z$,
\[
 \lim_{k\to\infty} P^k\ell_s(P^{-k}w,W)=[w,\mathcal I_N(z;s)].
\]
Indeed put $t=P^{-k}$ and let $z'$ have bounded jumps in
$P^{-r}\Z$. For $k\ge r$ the two-flag calculation and the
variational bounds give
\[
 0\le \frac{\ell_s(tw,W')}{t}-[w,\mathcal I_N(z';s)]
 \le \tfrac12t\|w\|^2 .
\]
Replacing $z'$ by $z$ changes the middle expression by at
most $2\|w\|\sum_v d(z_v,z'_v)$, uniformly in $k$, by the
mixed bound and Lemma~\ref{lem:evlip}. Let $k\to\infty$
first and then approximate $z$ arbitrarily closely.
To pass to arbitrary $t$ use concavity
in the datum, proved after \eqref{eq:jetincrement} from the
Taylor spaces, and $\ell_s(0,W)=0$. For $P^{-k-1}\le t\le P^{-k}$
we have
\[
 P^k\ell_s(P^{-k}w,W)
 \le \frac{\ell_s(tw,W)}t
 \le P^{k+1}\ell_s(P^{-k-1}w,W).
\]
The difference between the middle expression and the quotient
in \eqref{eq:extraderiv} is bounded by $t\|w\|^2/2$.
This proves the claim.

Let $B$ be a continuity step of $u$ and $w=\one_B$. In each
finite grading containing this cut, $D_uw$ is one on the
summands in $B$ and zero on the others. Indeed for a chain
$0=F_0\subset\cdots\subset F_l$ with $F_b=B$ and every
input step $A$ we have
\[
 \sum_{i=1}^b r(A_i)=r(A\cap B).
\]
The Taylor conditions split over the summands. Addition of
means on each summand, with the original ranks, and integration
of this identity over the input steps give
\[
 [D_uw,\mathcal I_N(D_u z;s)]
 =\sum_v[D_uw,D_uz_v]=\sum_v[w,z_v].
\]
The same computation holds in the limit by the passage through
the chain quotients in the proof of \eqref{eq:interporder}.

Under $E(z)=E(D_u z)$, subtract this common value in the
comparison $E(z,tw)\le E(D_u z,tD_uw)$, divide by $2t$
and use \eqref{eq:extraderiv}. Thus
\[
 [w,\mathcal I_N(z;s)]\le\sum_v[w,z_v].
\]
The reverse inequality is \eqref{eq:interporder}. Integrating
over the continuity cuts, with constant terms cancelled by
the mean identity, gives equality for $u$. The equality case
of \eqref{eq:interporder} proves \eqref{eq:gradeconv}.
\end{proof}

\paragraph{The measure of the auxiliary system.}
For a lift $x$ of $(r,\beta)$, consider
\[
 V_v=x(L_0+\widetilde v L_1)\boxplus r g(L_1),
 \qquad V_\infty=x(L_1)\boxplus r g(L_0).
\]
\begin{proposition}[Comparison of the two digit measures]
Let\label{res:absaux} $x$ be a lift of $(r,\beta)$ and $V$ the data above
at $k\ge1$ distinct nodes of $\mathbb P^1(\mathbb F_P)$.
Their interpolant belongs to the equality
class of \eqref{eq:shearupper} with weights $(kr,kr)$.
Moreover $\nu^*=\nu$, and equality holds in \eqref{eq:auxcompare}.
\end{proposition}
\begin{proof}
Write $N$ for the node set, $L=(L_0,L_1)$, take an independent copy $D$, and put
$B=rU(D_0,D_1)$. In the basis of each node the two shears
for $x$ and $rg$ give
\[
 V_v(L+D)\boxplus B=V_v(L)\boxplus B .
\]
Indeed $U(D_0,D_1)$ is unchanged by the basis change.
The block $D$ is independent of $L+D$ and of $L$ separately.
Its full line therefore acts by translations on either family.
Interpolating at the same $s$ on both sides gives
\[
 \mathcal I_N(V(L+D);s)\boxplus kB
 =\mathcal I_N(V(L);s)\boxplus kB .
\]
This translation rule follows
on finite cuts by splitting along the line, where on each
factor the translation is scalar and changes the degree
allowance by the sum of the shifts.

Pass by approximation. Put $W_s=\mathcal I_N(V(L);s)$.
Equivariance identifies the first interpolant with $W_s(L+D)$.
For $n\ge2$ extend the weights by zeros. In the basis of each
node $H_n$ is unchanged and the two occupied coordinates
contribute $[G,x]=rm_G$ and $[G,rG]=rm_G$, respectively.
Thus Lemma~\ref{res:sabsUpper} and \eqref{eq:interporder} give
\[
 2krm_G=\sum_{v\in N}[H_n,V_v]\le[H_n,W_s]\le2krm_G.
\]
Thus $D_{H_n}W_s=\mathcal I_N(D_{H_n}V;s)$ by the equality
case of Lemma~\ref{res:sabsInterp}. Passing through the
ultraproduct as in that lemma gives
\[
 RW_s=\mathcal I_N(RV;s).
\]
In the basis of the node $v$ the old terms add to $rRH_2$
by invariance of $H_2$, and the complementary coordinate has
zero new term. Thus $RV_v$ is
\[
 r RH_2\boxplus D^*(\beta,d_v).
\]
The old lines are parallel and orthogonal to the new directions,
and remain so for their interpolant by
\eqref{eq:interporder} with both signs. Translation by the
common term therefore gives
\[
 RW_s=krRH_2\boxplus
 \mathcal I_N\big((D^*(\beta,d_v))_{v\in N};s\big),\qquad
 \|RH_2\|^2=2m .
\]
Writing $E_\mu(\beta)$ for the squared norm with just the
one-digit inputs of function $\beta$ and measure $\mu$, we obtain
\begin{equation}\label{eq:auxcompare}
 E(V)=2(kr)^2m+E_{\nu^*}(\beta)
 \le 2(kr)^2m+E_\nu(\beta).
\end{equation}

For the inequality use the joint partial sum
\[
 \Xi=\mathop{\boxplus}_{a=1}^{j}U(L\bmod P^a)
 =\mathop{\boxplus}_{i=0}^{j}(j-i)U(e_i(L)),
\]
where $e_i(L)$ denotes the pair of digits at depth $i$.
An invertible basis change preserves each partition on the
left. Write $M$ for the corresponding matrix.
We justify separating the two coordinates under this grading.
On one coordinate put $H=\Xi(L_i)$ and suppose $d_H(z,B)=0$
with $B$ an ordinary digit flag. For an invariant test $p$,
$[p,H]=0$ and $[p,B\boxplus tH]=0$ by \eqref{eq:resind},
since the ordinary digit cone has zero invariant projection.
For $t\ge s\ge0$ the translation identity of
Section~\ref{sec:resflag} gives
\[
 [p,z\boxplus sH]\le[p,z\boxplus tH]
 \le\|p\|\,d(z\boxplus tH,B\boxplus tH)\longrightarrow0 .
\]
Thus $\Pi(z\boxplus sH)=0$. The whole cone
$\{a z\boxplus bH:a,b\ge0\}$ has this property.
It is closed under addition by the two-flag law, first for
finite flags by \eqref{eq:lowerset} and then by continuity.

In the basis of each node this applies to both $x$ and $rg$
by \eqref{eq:liftvec}. Hence Lemma~\ref{res:absind} permits
\eqref{eq:disjointassoc} with the partial sums on the two
coordinates. The distances to the respective translated digit
flags tend to zero, so the same holds for the joint sum.
We now remove the carries by translating along the lower
initial segments.

Indeed for $Z_i=(e_0(L),\ldots,e_{i-1}(L))$ we have
\[
 e_i(ML)=\bar M e_i(L)+\psi_i(Z_i).
\]
This follows by reducing $ML$ modulo $P^{i+1}$.
Replace the shifted digits by the linear ones in decreasing
order of $i$, one coordinate at a time.

Explicitly, take $t\ge\max(r,\|\beta\|_\infty)$.
The digit functions $\lambda_i$ in \eqref{eq:liftvec}
and those of $rg$ have values in $[0,t]$. For $a<i$,
\[
 \lambda_i+t(j-i)\le t(j+1-i)\le t(j-a).
\]
Thus the weight from $t\Xi$ on each earlier digit provides
the entire multiple $t(j+1-i)$ of the lower initial
segment needed to remove the shift at $i$.

For $i>0$ write $E$ for the current linear digit and
$\gamma=\lambda_i+t(j-i)$. By triangularity every intermediate
list is uniform on the product. The earlier digits generate
$Z_i$, and $E$ is independent of them. The ordered shear and
Lemma~\ref{res:sabsShear} give
\[
 D_{\rm ord}(\gamma,E+\psi)\boxplus t(j+1-i)U(Z_i)
 =D_{\rm ord}(\gamma,E)\boxplus t(j+1-i)U(Z_i),
\]
where $D_{\rm ord}$ denotes the ordinary one-digit flag and $\psi$ the
corresponding component of $\psi_i(Z_i)$. The unused terms
involve unchanged coordinates only. Regroup in the coordinate
flat before the replacement and then in the new flat after it.
Thus the same earlier digits can be used for the next coordinate.
At $i=0$ there is no shift. In particular, if $B_M$ denotes
the ordinary digit sum for the two functions at each depth
in the coordinates $e_i(ML)$, and $B_{\bar M}$ the same sum
in the coordinates $\bar M e_i(L)$, then
\[
 B_M\boxplus t\Xi=B_{\bar M}\boxplus t\Xi
 \qquad(t\ge\max(r,\|\beta\|_\infty)).
\]
Together with \eqref{eq:liftvec} this proves the required
separation using only the one-digit construction.

At each depth $i<j$ there is a common plane function
$r\one_I$ on both variables.
The remaining line functions are
$\beta\one_{I^c}$ at zero and $\beta\one_I$ at $j$.
They add
at the same depth for $j=0$.
The common planes act by translation
along compatible lines and are orthogonal to the remaining
terms by disjoint support or independent coordinates.

For $j>0$ place the two remaining line functions on the
planes of digits $0$ and $j$, respectively. For $j=0$
use their sum on one plane. To separate the two evaluations,
first take $\beta(y)/y$ simple on each of $I,I^c$.
The centered directions on one piece pair to zero with the
data on the other, for both signs of each opposite pair.
For distinct digit planes this follows from the orthogonal
coordinate systems, and on one plane from disjointness of
the functions. The step argument of Proposition~\ref{res:absgen}
therefore permits the other data in \eqref{centerinterp}.
After restoring the plane translations the squared norms add.

For $3\le k\le P$ move an unused rational point to infinity
by a projective change of coordinates and use \eqref{eq:dirweight}
on each piece. For $k=P+1$ use the full projective line
calculation of Proposition~\ref{res:absgen} on each piece.
For one or two nodes the result follows directly from the
single flag and two-flag formulas. Uniform simple approximation
of $\beta(y)/y$ and continuity give the assertion for bounded
$\beta$. The squared norm of the two pieces together is
$E_\nu(\beta)$, since the same separation applies on one plane.
Denote these separated data by $Y_v$. On each digit plane
$\Xi$ has constant weight, so $Y_v$ lies in the parallel set
of the grading line by Lemma~\ref{res:sabsFull} and the
independent product formula. Applying \eqref{eq:interporder}
to both directions of the line forces equality for $Y$, since
the two left sides sum to at most zero. Thus
\[
 D_\Xi\mathcal I_N(Y;s)=\mathcal I_N(D_\Xi Y;s),
 \qquad D_\Xi Y_v=D_\Xi V_v
\]
Indeed for an opposite $\Xi^-$ the two lower bounds of
\eqref{eq:interporder} for $Y$ sum to
$\sum_v([\Xi,Y_v]+[\Xi^-,Y_v])=0$.
The second identity follows from the carry calculation and
\eqref{eq:grmetric}. By norm preservation and
Proposition~\ref{res:absconv},
\[
 E(V)\le E(D_\Xi V)=E(D_\Xi Y)=E(Y)
       =2(kr)^2j\nu(I)+E_\nu(\beta),
\]
since each of the $j$ common plane terms contributes
$2(kr)^2\nu(I)$. This proves \eqref{eq:auxcompare}.
In equality, for $s\notin N$,
\[
 D_\Xi\mathcal I_N(V;s)=D_\Xi\mathcal I_N(Y;s),
 \qquad d_\Xi(\mathcal I_N(V;s),\mathcal I_N(Y;s))=0 .
\]

To identify the measures it suffices to apply this inequality
to the already available lifts $x=cf$, $\beta=r=c>0$, given by
\eqref{eq:oldsplit} and \eqref{eq:newgram}. Use all $P+1$
rational nodes, evaluating off them over $\overline{\mathbb F}_P$
when applying \eqref{eq:gradeconv}. Here only the inequality
is used. To compute the norm one may return to the node
$\infty$. At integral scale, for each saturated step
$\mathfrak b$ and each point $s$, the kernel of evaluation on
$b_e$ is $L_s b_{e-1}$ by scalar division. Hence
\[
 r(\mathfrak b(s))=\lim_{e\to\infty}
       \big(r(b_e)-r(b_{e-1})\big)
\]
is independent of $s$, including at the nodes, as in the proof
of Lemma~\ref{res:sitloss}. Contraction
gives the same norm identity at real scale. For either measure
$\mu$, the calculation of
$g_c$ in Proposition~\ref{res:absgen} gives
\[
 E_\mu(c)=\tfrac12(P+1)^2c^2h+
 \tfrac12\int g_c(y)^2\dd\mu(y).
\]
Indeed the unit plane has squared norm $2h$ and its centered
directions are orthogonal to the plane sum. The common plane
coefficient is $(P+1)c/2$, and the centered term has squared
norm $\tfrac12\int g_c^2\dd\mu$. This calculation applies to
the auxiliary measure before any assertion of absolute continuity.
Since
\[
 yP^{\lceil\log_P(c/y)\rceil}/c
 =\exp\big((\log y-\log c)\bmod \log P\big),
\]
where the representative is taken in $[0,\log P)$, we can
divide the comparison by $c^2$ and set $L=\log P$.
On the circle of length $L$ the kernel is the continuous
periodic extension of $K(t)=(P+1-2e^t)^2$ on $[0,L]$,
evaluated at $\log y-\log c$.

Let $\sigma=(\log)_*(\nu^*-\nu)$ on $\R/L\Z$. The comparison
for every $c>0$ gives
\[
 F(t)=\int K(u-t)\dd\sigma(u)\le0,\qquad
 \int_0^L F(t)\dd t=\sigma(\R/L\Z)\int_0^L K(t)\dd t=0
\]
since both measures have mass $h$. Thus $F=0$ by continuity.
For $\omega=2\pi n/L$, $n\ne0$, Fubini gives
\[
 0=\int_0^L F(t)e^{i\omega t}\dd t
 =\left(\int e^{i\omega u}\dd\sigma(u)\right)
  \left(\int_0^L K(v)e^{-i\omega v}\dd v\right).
\]
For $a=1,2$ one has
$\int_0^L e^{(a-i\omega)v}\dd v=(P^a-1)/(a-i\omega)$.
The constant term contributes zero, so the second factor is
\[
 4(P^2-1)\left(\frac1{2-i\omega}-\frac1{1-i\omega}\right)
 =\frac{-4(P^2-1)}{(2-i\omega)(1-i\omega)}\ne0 .
\]
The logarithmic measures agree on every character, hence on all
continuous functions by uniform trigonometric approximation
\cite[Ch.~2, Corollary~5.4]{steinFA}. Thus $\nu^*=\nu$, with $1$
representing the endpoint class.
In particular \eqref{eq:auxcompare} is always an equality.
\end{proof}

\subsection{A tent and a cutoff}
We recover the interval flag from the function in \eqref{eq:tentlift} by truncation.
Define
\[
 \psi(y)=\min(b-y,2y-2a)_+,\qquad \theta=2a=3l-b.
\]
The following interpolation
produces a lift $q$ of $(b,\psi)$ from $x=l\widehat G$.
To specify the operation put
\[
 V_t(x,r)=x(L_0+tL_1)\boxplus rG(L_1),\qquad
 \mathcal C_\theta(z)=\Pi_J(z\boxplus\theta U_J^-).
\]
Here $J$ denotes the two input coordinates, or both pairs
together when applying the cut to two tents. The flag $U_J^-$
is the opposite to the full partition in these coordinates.
The projection $\Pi_J$ is onto flags fixed by all permutations
preserving the observation on $J$. We compute the cut in
these coordinates and transport the result by equivariance.
The identity is
\begin{equation}\label{eq:tentlift}
 \mathcal C_\theta\big(\mathcal I_{\{0,2,3\}}
       ((V_t(x,l))_t;6)\big)=V_6(q,b).
\end{equation}
\paragraph{The full parameter range of the tent.}
For nesting we need \eqref{eq:tentlift} for every lift $x$ of
$(l,l\one_S)$ with $S$ measurable and $I\subset S$.

\begin{lemma}[The two output directions of the tent]
For\label{res:sabsTent} the three nodes $0,2,3$ and function $l\one_S$ above,
the one-digit calculation at $6$ has directions $6$ and $2$.
Their nonnegative functions $A$ and $B$ satisfy
\begin{equation}\label{eq:fulltent}
 A+B=3l\one_S,\qquad (A-\theta)_+=\psi,\qquad
 (B-\theta)_+=0 .
\end{equation}
\end{lemma}
\begin{proof}
Apply \eqref{eq:dirweight} at the three nodes. The involution
in the proof of \eqref{eq:tentformula} leaves only the output
directions $6$ and $2$.
At zero gap assign half the total to each direction. Both
functions vanish off $S$. For $y\in S$ put $\omega=l/y$.
At scale $P^r$ write $M_r=\lfloor P^r\omega\rfloor$,
factor off the Frobenius of degree $P^d$ and put
$t=M_r/P^d$. For positive score $R_r$ the Wronskian
calculation of Section~\ref{split:digitplane} gives a common
contact order $e$ and
\[
 0<R_r/P^d\le 1-3|t-e|\le t/e,
 \qquad yR_r/P^r\le l/e .
\]
Thus the limiting gap along terms with $e\ge2$ is at most
$l/2$. Since $A+B=3l$ on $S$, along such a subsequence
\[
 \max(A,B)\le 7l/4< (2-\eta/2)l=\theta .
\]

For $e=1$ the map is a Frobenius power and the larger
coefficient is in direction $6$. If the degree is $P^{r+k}$
at scale $P^r$, that coefficient is
\[
 \min(3l-z,2z),\qquad z=yP^k,
\]
up to a rounding error tending to zero.
Indeed the normalized score is $6\min(l,z)-3l-2z$,
and the larger coefficient is half the sum of $3l$ and
this score. Positivity requires $3l/4<z<3l/2$ in the
limit of strictly positive score, leaving only bounded $k$.
$\theta=2a=3l-b$,
\[
 \min(3l-z,2z)>\theta
 \quad\Longleftrightarrow\quad a<z<b
 \quad\Longleftrightarrow\quad k=0,\ y\in I,
\]
using $1\le a<b\le P$ and $1\le y<P$. For $y\in I\subset S$
the test $k=0$ has limiting score
$2\min(3l-y,2y)-3l>2\theta-3l>0$ and is consequently
the unique positive maximizer at large scales. Subtracting
$\theta$ from its larger coefficient gives
$\min(b-y,2y-2a)$. At $z=a,b$ the positive part vanishes.
This proves \eqref{eq:fulltent}, including the ends of the period.
\end{proof}

Write $E=(E_0,E_1)=(L_0+6L_1,L_0+2L_1)$, a basis since
$P\ge7$. Use these as the first two coordinates. Denote the
interpolated flag before the cut by $u$. By
Proposition~\ref{res:absaux} and \eqref{eq:auxcompare} its two descriptions are
\begin{align*}
 Ru&=3lRH_2\boxplus
 (D^*(A,\mathbf e_0)\boxplus D^*(B,\mathbf e_1)),\\
 d_{\Xi(E)}(u,B_E(\Gamma))&=0,\qquad
 \Gamma=(\Lambda(3l,A),\Lambda(3l,B)).
\end{align*}
Here $\Lambda$ denotes the array \eqref{eq:liftvec} and
$B_E$ sums the digit flags of the two arrays. In particular
\[
 \Gamma_+=(\Gamma-\theta)_+
 =(\Lambda(b,\psi),\Lambda(b,0)),\quad
 Y=bRH_2\boxplus D^*(\psi,\mathbf e_0),\quad
 \|Y\|^2=\|B_E(\Gamma_+)\|^2=:h_+ .
\]
Indeed on $I$ the old digits have weight $3l$, reduced to
$3l-\theta=b$, and the last weights reduce to $\psi,0$ by
\eqref{eq:fulltent}. Off $I$ only the least digit may occur,
and both weights there are at most $\theta$. Thus
\[
 h_+=2b^2m+\int\psi^2\dd\nu,\qquad m=j\nu(I).
\]
We prove that the cut has these two descriptions.

\paragraph{Averages of opposites.}
Take disjoint pairs $W_i$ of coordinates from $L_2,L_3,\ldots$
and write
\[
 N_i=U(E+W_i)\boxplus U(E,W_i)^-,\qquad
 z_i=u\boxplus\theta N_i .
\]
Here a superscript minus means the opposite belonging to the
specified coordinate block. In the basis $E,E+W_i$ the flag
$N_i$ is the opposite on the first block, since the full
opposite on the combined block is unchanged by an internal
permutation. Thus $N_i$ is opposite to $U(E)$. In particular
\begin{equation}\label{eq:tenttest}
 [z_i,w]=[u,w]-\theta[U(E),w]
\end{equation}
for every flag fixed by the stabilizer of $E$, by translation
on this parallel set.

The flags $z_i$ belong to the equality class of
\eqref{eq:shearupper} with weights $b,b$ on $E$ and zero
elsewhere. To verify the shear, put $J_i=E+W_i$ and take an
independent copy $(D,K_i)$ of $(E,J_i)$. The simultaneous
shear is
\[
 (E,J_i;D,K_i)\longmapsto(E+D,J_i+K_i;D,K_i).
\]
This preserves both coordinate blocks $(E,D)$ and
$(J_i,K_i)$ as partitions. In particular the full line
for $(E,D)$ with complementary coordinates $(J_i,K_i)$ is
the same on both sides.

All the terms are parallel to
this line, since they are supported on its block or
obtained by subtracting a full direction in that block.
For $Z=z_i\boxplus bU(D)$ we have
\[
 Z\boxplus\theta U(E,D)
 =u(E)\boxplus(b+\theta)U(D)
 =u(E)\boxplus3lU(D).
\]
Indeed $U(E,D)=U(E)\boxplus U(D)$ and $N_i$ cancels
$U(E)$ in the displayed product coordinates. The last
expression is fixed by the shear for $u$. Translating
back on the common line shows that $Z$ is fixed as well.

Since $H_n$ splits into old coordinates in this basis, translation
gives $[z_i,H_n]=2(3l)m-2\theta m=2bm$. The shear condition
returns to the original basis since $bU(E)$ on the copy is unchanged.

We next show
\begin{equation}\label{eq:tentlower}
 [Rz_i,Y]\ge h_+ .
\end{equation}

For this purpose write $U_s,n_s$ for the full pair of a
single standard coordinate $s$, $f_s,C_s$ for its two summands,
$K_s=C_s\boxplus n_s$ and $C'_s=f_s\boxplus n_s$.
The last two flags are opposite to $f_s,C_s$ respectively,
and $n_s=K_s\boxplus C'_s$, by translation along the full
line.

For all $n>s$ one has
\[
 [A_n(W),C_s]=[A_n(W),C'_s]=0.
\]
Indeed the individual $C_s$ pairings are nonnegative by the
self shear and their sum is at most
$[A_n(W),U_n]-[A_n(W),T_n]=0$, writing $U_n$ here for
the full $n$-coordinate block. For $C'_s$ use
\[
 C'_s=\left(T_n\boxplus\mathop{\boxplus}_{i\ne s} C_i\right)
           \boxplus U_n^- .
\]
Superadditivity gives the lower bound zero and opposition
the upper bound.
It follows by central subtraction and tail
generation, just as for \eqref{eq:comppos}, that $RC'_s$
pairs nonnegatively with all new vector functions.

For the tail covector test used here, $C'_s$ is supported
on its coordinate and the covector before grading is supported on
disjoint coordinates.
For this independence it suffices that $C'_s$ itself has
zero invariant projection.

Indeed $C'_s=f_s\boxplus n_s$ and every invariant test $p$
is parallel to $U_s,n_s$. Translation along this line gives
\[
 [p,C'_s]=[p,f_s]+[p,n_s]=0
\]
by \eqref{eq:resind}, since $p$ has empty support, $f_s$ has
zero invariant projection by Lemma~\ref{res:sabsDigits}, and
$[p,n_s]=-[p,U_s]=0$.

In the grading,
\[
 Rn_s=RK_s\boxplus RC'_s,\qquad
 RK_s=H^*(\mathbf e_s^*)\boxplus k_s .
\]

For the first identity the pairings with $H_n$ are $-m,-m,0$
respectively, so use \eqref{eq:flatold} and the midpoint
argument after \eqref{eq:grmetric}. For the second,
$K_s$ is opposite to $f_s$ and $g_s$ is parallel to this
pair. Thus $[g_s,K_s]=-[g_s,f_s]=-m$. Splitting off the
other coordinates, which have zero invariant projection,
gives
\[
 [H_n,g_s\boxplus K_s]=[g_s,g_s\boxplus K_s]
 =m+[g_s,K_s]=0=[H_n,g_s]+[H_n,K_s].
\]
Hence $R$ preserves the sum $g_s\boxplus K_s$, giving
$H^*(\mathbf e_s^*)=g'_s\boxplus RK_s$ by the
one-coordinate definition.

Moreover $[H_n,K_s]=-m$ and $[H_n^{(s)},K_s]=0$. Thus
\[
 [D_nH_n^{(s)}\boxplus(-H_n'),D_nK_s]
 \ge [H_n^{(s)},K_s]-[H_n,K_s]=m .
\]
Passing to the limit gives $[k_s,RK_s]\ge m$.
Since $[g'_s,RK_s]\ge-m$ and $g'_s,k_s$ are opposite,
both inequalities are equalities. We can therefore cancel
the old line. Pairing the two decompositions of $Rn_s,RK_s$
with the new vector function, the $k_s$ term vanishes and
the $RC'_s$ term is nonnegative. The covector term gives
\[
 [Rn_s,D^*(\psi,\mathbf e_t)]\ge
 -\one_{s=t}\int\psi\dd\nu .
\]
This estimate transports to every basis by covariance of the
vector functions. Apply it in the basis $E,E+W_i$ to the two
opposites forming $N_i$. They pair with the old coordinates to
$-m$ on the corresponding coordinate and zero elsewhere. The
grading respects their sum and the sum with $u$ since $H_n$
is parallel to the full lines in this basis. Consequently
\[
 [Rz_i,Y]\ge 2(3l-\theta)bm+\int(A-\theta)\psi\dd\nu
 =2b^2m+\int\psi^2\dd\nu=h_+,
\]
as claimed.

\paragraph{The upper bound from the ordinary digits.}
For a list of $N$ consecutive $i$ let $\bar z$ be the
minimizer of average squared distance. Grade by the sum of
the joint initial segments over all blocks in the list including $E$.
The images of $z_i$ are the images of
\[
 y_i=B_E(\Gamma)\boxplus\theta
 \big(U(E+_{\rm dig}W_i)\boxplus U(E,W_i)^-\big).
\]
Here $+_{\rm dig}$ is addition digit by digit.
In fact $d_{\Xi_*}(U(E+W_i),U(E+_{\rm dig}W_i))=0$,
where $\Xi_*$ is the joint sum of initial segments.
Apply the carry calculation of Lemma~\ref{res:sitcarry}
with zero digit array and $t=1$ in each coordinate.
At each digit the two lower initial segments determine
the carry, so adjoining them gives the same partition for
both sum digits. The unused blocks act by independent
translations. The joint full pair survives, and the sums
with its negative commute with grading.

To commute the other sum, note that $u$ and
$U(E+W_i)$ are on independent coordinates in the changed basis,
in which the joint partial sum still separates.
On the digit
side each term is parallel to the initial segment line obtained by
taking full lines on each digit block.

The combined negative
is parallel as well, since it is the sum of the individual
digit opposites in the digit coordinates.
Thus all the $y_i$
lie in one parallel set.

Write $\xi=B_E(\Gamma_+)$, $M=B(\Gamma\wedge\theta)$,
$P_0=B((\theta-\Gamma)_+)$ as functions of a digit block.
Then $M\boxplus P_0=\theta U$, $M\preceq\theta U$ for
digitwise addition and $M(-E)=M(E)$. Write $N_i^0$ for
the opposite in parentheses in the last display. We have
\[
 y_i=\xi\boxplus p_i,\qquad
 p_i=M(E)\boxplus\theta N_i^0=M(W_i)\boxplus\theta N_i^0,
 \qquad p_i\boxplus P_0(W_i)=0.
\]

For the middle equality put $T=E+_{\rm dig}W_i$.
The shear on the independent digit blocks $-E,T$ gives
\[
 M(E)\boxplus\theta U(T)
 =M(-E)\boxplus\theta U(T)=M(W_i)\boxplus\theta U(T),
\]
where negation is digitwise. Translate by the joint negative.
In the basis $W_i,T$ the flag $N_i^0$ is opposite on $W_i$,
so adding $P_0(W_i)$ cancels the resulting sum.
By translation on the full line of $E$ in the basis $E,T$,
\[
 [\xi,p_i]=[\xi,M(E)]-\theta[\xi,U(E)]=0,
\]
since $\Gamma\wedge\theta=\theta$ wherever $\Gamma_+>0$.

The pairing with
$P_0(W_i)$ vanishes by independence.
For the first $N$ pairs use the common digit coordinates
\[
 W_1,\ldots,W_N,\qquad S=E+_{\rm dig}W_1+_{\rm dig}\cdots+_{\rm dig}W_N .
\]
They are independent and uniform by invertibility. For every $i$
the complementary coordinates $(S,(W_k)_{k\ne i})$ determine the
same partition as $(E+_{\rm dig}W_i,(W_k)_{k\ne i})$ by a recoding
independent of $W_i$. Thus $N_i^0$ is still the opposite on $W_i$
in this common basis. For every invariant test $v$, translation
along the full line of $W_i$ gives
\[
 [p_i,v]=[M(W_i),v]-\theta[U(W_i),v]=0 ,
\]
since both flags on the right are ordinary digit flags.
Thus $p_i$ and $P_0(W_i)$ have zero invariant projection.
They are opposite, so their two rays together form a line.
Lemma~\ref{res:absind} applied to these lines on the independent
coordinates $W_i$ gives the product metric. Both signs pair to
zero with $\xi$, so the $p_i$ act by orthogonal commuting
translations on a common parallel set containing $\xi$.
The mean $\bar y$ is
$\xi$ translated by their average, and
\[
 \|\bar y\|^2=h_++\|P_0\|^2/N,\qquad
 d(\bar y,\xi)^2=\|P_0\|^2/N .
\]

Denote the joint grading by $D$ and write
$V(z)=N^{-1}\sum_i d(z_i,\bar z)^2$, with $V(y)$ analogous.
On the common parallel set of the digit list, $D$ is
isometric by \eqref{eq:grmetric}. Its image is closed and
convex, so $D\bar y$ minimizes the objective for the common
images $Dy_i=Dz_i$. Thus
\[
 V(y)+d(D\bar z,D\bar y)^2
 \le N^{-1}\sum_i d(D\bar z,Dz_i)^2\le V(z).
\]
Minimizing along the ray of $\bar z$ gives
$V(z)=N^{-1}\sum_i\|z_i\|^2-\|\bar z\|^2$, and similarly
for $y$. Since $\|z_i\|=\|y_i\|$, this gives
\[
 \|\bar z\|^2+d(D\bar z,D\bar y)^2\le\|\bar y\|^2 .
\]
By Lemma~\ref{res:sabsUpper}, $R\bar z$ is the mean of the
$Rz_i$. The variance inequality at $Y$ and
\eqref{eq:tentlower} give
$[R\bar z,Y]\ge N^{-1}\sum_i[Rz_i,Y]\ge h_+$. Hence
\[
 d(R\bar z,Y)^2+d(D\bar z,D\bar y)^2\le\|P_0\|^2/N.
\]
Write $\bar z_{a,N}$ for the mean starting at index $a$.
Isometry on the common equality class gives
\[
 d(\bar z_{a,N},\bar z_{a',N'})
 \le \|P_0\|(N^{-1/2}+{N'}^{-1/2}).
\]
The limit $\Phi$ has $R\Phi=Y$ and
$d(\Phi,\bar z_{a,N})\le\|P_0\|/\sqrt N$.
It is supported on the $E$ coordinates, since any fixed
permutation on disjoint coordinates misses all sufficiently
late blocks.

For the joint grading $D$ of this list, independent
initial segment terms cancel in comparing $\Phi$ and
$\xi$. Hence
\[
 \begin{aligned}
 d_{\Xi(E)}(\Phi,\xi)&=d(D\Phi,D\xi)\\
 &\le d(\Phi,\bar z_{a,N})+d(D\bar z_{a,N},D\bar y)
       +d(\bar y,\xi)\le 3\|P_0\|/\sqrt N .
 \end{aligned}
\]
Letting $N$ increase gives zero and hence zero invariant
projection by Section~\ref{sec:rescomp}.

\paragraph{Invariance and splitting of the limit.}
To distinguish support from invariance under every permutation
fixing $E$, take a pair $W$ from $L_2,L_3,\ldots$ outside the
support of such a permutation $\sigma$. Write $\Phi_W$ for
the swapped copy and $\Phi_{E+W}$ for that copy moved by the
shear of $W$ by $E$, retaining $E$ as complementary coordinates.
We have
\[
 \Phi\boxplus\Phi_W=\Phi_{E+W}\boxplus\Phi_W .
\]

To see this, work first with the finite means of the $z_i$,
taking their auxiliary coordinates outside $E,W$.
Each mean
satisfies the equality condition of \eqref{eq:shearupper}
with weight $b$ on $E$ and zero elsewhere.

Indeed the
condition for a fixed weight vector is closed and convex
by the addition and scaling argument, so it contains the
minimizer by nearest projection.
Include the extra coordinates
in every change of basis, acting trivially on them.

The weights on the independent copy for the two terms on
the right are $bU(E+W)$ and $bU(W)$, respectively, writing
$E,W$ also for the copy variables.
Use the basis $(E+W,W)$
for both.
The simultaneous addition map commutes with a
linear basis change on both blocks, $H$ is basis independent,
and the weight $bU(E+W)$ is unchanged when its complementary
coordinates are changed from $E$ to $W$.

Thus the two
terms can be added in this basis.
Their joint weight is
\[
 bU(E+W)\boxplus bU(W)=bU(E,W),
\]
the same as for the left side. This puts the two sums in
one equality class, without assuming that the sheared copy
is already fixed over $E+W$.

Now pass to the limit. The map $R$ preserves both sums and
their distance by the isometry criterion. For the swap and
shear $\pi$ used here, $\pi H_n=H_n$ for every sufficiently
large $n$. The induced action on the chain quotients gives
$D_{H_n}(\pi z)=\pi D_{H_n}z$ for these $n$, hence
$R(\pi z)=\pi Rz$.
In the
images the old terms agree by the shear for $G$.
The
two new directions are the first coordinates of $E,W$
on the left and of $E+W,W$ on the right, all with
function $\psi$.

Their sums agree by the common-function
shear of $D^*$.
This proves the identity.
Both moved flags on the right are fixed by $\sigma$.
For
the sheared copy use the coordinates $E+W,E$ and the remaining
coordinates.

The permutation acts only on the complement and
independently of $E+W$, since it fixes $E$ and does not use
$W$.
Apply $\sigma$ to the identity and compare the two left
sides. On enlarging the first block to contain the support
of $\sigma$, independence and the zero invariant projection
of $\Phi_W$ give
\[
 d(\sigma\Phi,\Phi)
 =d(\sigma\Phi\boxplus\Phi_W,\Phi\boxplus\Phi_W)=0 .
\]
Thus $\Phi$ is fixed by the stabilizer of $E$.
By \eqref{eq:tenttest} the objective on this fixed cone for
each $z_i$ differs by a constant from that for
$u\boxplus\theta U(E)^-$.
Put $z=u\boxplus\theta U(E)^-$. For every fixed test $w$,
the variance inequality and \eqref{eq:tenttest} give
\[
 d(\bar z,w)^2\le N^{-1}\sum_i d(z_i,w)^2-V(z_1,\ldots,z_N)
 =d(z,w)^2-\|z\|^2+\|\bar z\|^2 ,
\]
where $V(z_1,\ldots,z_N)$ denotes the minimum variance.
Letting $N\to\infty$ gives $[z,w]\le[\Phi,w]$.
For $w=\Phi$ the reverse bound follows from the old
isometry criterion and \eqref{eq:tentlower},
\[
 [z,\Phi]=[z_i,\Phi]=[Rz_i,Y]\ge h_+=\|\Phi\|^2 .
\]
Thus $d(z,w)^2\ge d(z,\Phi)^2+d(\Phi,w)^2$ on the fixed
cone, proving that $\Phi$ is the desired cut.

Now use a third coordinate $E_2$. In the old equality class compare
images once more to obtain
\[
 \Phi(E_0,E_1)\boxplus b g(E_2)
 =\Phi(E_0,E_2)\boxplus b g(E_1).
\]
Projection onto flags fixed over $(E_0,E_1)$ gives
$\Phi=q(E_0)\boxplus b g(E_1)$, with $q(E_0)$ the projection
of $\Phi$ over $E_0$. Indeed on the left translation by
$b g(E_2)$ preserves the distance from $\Phi$ to every
test $w$ fixed over $(E_0,E_1)$. Since $[b g(E_2),w]=0$,
expanding the translated distance gives
\[
 [\Phi\boxplus b g(E_2),w]=[\Phi,w].
\]

For the projection on the right take
the finite orbit means for $\Phi(E_0,E_2)$ under permutations
preserving $E_0$ and avoiding the $E_1$ block.
They converge
to $q(E_0)$ by the fresh-block argument in \eqref{eq:jointfix}.

Since $b g(E_1)$ has zero invariant projection, addition of
this flag is isometric on the opposite block by \eqref{eq:resind}
and carries each mean to the mean of the translated orbit.
The resulting limit is fixed over $(E_0,E_1)$ and minimizes
distance there, since every such fixed flag is fixed under
each of the groups used.

This proves the projection formula
without presupposing a bound on the projection of $q$.

The resulting family $q$ is equivariant. For an invariant $p$,
\[
 0\ge[\Phi,p]\ge[q(E_0),p]+b[g(E_1),p]=[q(E_0),p]
\]
by \eqref{eq:resind}.
Write $H_i=\Xi(E_i)$, $H=H_0\boxplus H_1$ and
$\xi=B_0\boxplus B_1$, with $B_i$ the respective ordinary
digit flags of $\Gamma_+$. The cone generated by $b g(E_1)$
and $H_1$ has zero invariant projection by the translated
comparison in the proof of Proposition~\ref{res:absaux}.
Hence \eqref{eq:disjointassoc} applies with arbitrary flags
on the $E_0$ block, before we know the digit comparison for $q$.
Putting $A_t=b g(E_1)\boxplus tH_1$, we get
\[
 \Phi\boxplus tH=(q(E_0)\boxplus tH_0)\boxplus A_t,\qquad
 \xi\boxplus tH=(B_0\boxplus tH_0)\boxplus(B_1\boxplus tH_1).
\]
Addition of $A_t$ is isometric on the first block. Thus
\[
 d(q(E_0)\boxplus tH_0,B_0\boxplus tH_0)
 \le d(\Phi\boxplus tH,\xi\boxplus tH)
     +d(A_t,B_1\boxplus tH_1)\longrightarrow0
\]
by the comparison for $\Phi$ and the lift $(b,0)$.
The old pairing with $g(E_0)$ is $bm$ by
isometry for $\Phi$.
The shear with $bU$ follows by applying
the weight $(b,b)$ shear of $\Phi$ with independent shifts
on both coordinates and cancelling the identical second-coordinate sum.

Thus $q$ is in the old equality class.
Its image is
$b g'_0\boxplus D^*(\psi,\mathbf e_0)$ by cancellation
along the second old line, since the first-coordinate flag is
parallel to it by independence and the construction of $k_1$.

This proves all the lift conditions.
Finally one may replace
the companion $E_1=L_0+2L_1$ by $L_1$.
Indeed the two sums
have the same full weight on the pair and the same image,
since the old sum is basis invariant and the new direction
$E_0$ is unchanged.
This proves \eqref{eq:tentlift}.

For an independent uniform $L'$ set
\[
 T_c z(L)=\Pi_L\big(z(L')\boxplus cU(L+L')\big).
\]
\begin{lemma}[Cutoff of a lifted function]
Let\label{res:abscut} $q$ lift $(r,\beta)$ with $0<c\le r$,
$0\le\beta\le r$, $\supp\beta\subseteq\overline I$ and
$\beta|_{I^c}=0$. Then $T_cq$ lifts $(c,c\wedge\beta)$.
\end{lemma}
\begin{proof}
We use the old coordinate lines and \eqref{eq:comppos}, with
$G'_i=g'_i$.

Put $\delta=c\wedge\beta$, $Q=T_cq(L_0)$ and
\[
 Z_i=q(L_i)\boxplus cU(L_0+L_i),\qquad
 Y=cG'_0\boxplus D^*(\delta,\mathbf e_0),\qquad
 h=\|Y\|^2=c^2j\nu(I)+\int\delta^2\dd\nu .
\]
First, let $B_0$ denote the digit flag of \eqref{eq:liftvec}
with parameters $c,\delta$. We claim
\begin{equation}\label{eq:cutvariance}
 \|Q\|^2+d_{\Xi(L_0)}(Q,B_0)^2\le h .
\end{equation}
Use the vector calculation and the upper bound argument of
Section~\ref{sec:rescut}, which need only the one-digit system
and the given ordinary digit vector of $q$.
They apply before
construction of the next interval flag.

In detail, the array $A$ of $q$ and that of $B_0$ satisfy
\[
 A_i=\begin{cases}
 r\one_I&i<j,\\
 \beta&i=j,
 \end{cases}
 \qquad
 (A\wedge c)_i=\begin{cases}
 c\one_I&i<j,\\
 \delta&i=j .
 \end{cases}
\]
Here $\beta$ vanishes off $I$ and $\beta\le r$, so both
arrays are decreasing, including when $j=0$.
Take $N=j+1$, $E=L_0$, $D_i=L_i$ and $t=c$ in the proof of
Lemma~\ref{res:sitcarry}. In place of $Z_P(A,D_i)$ use $q(L_i)$.
Only the comparison with $B(A,L_i)$ is needed there, and this is
part of the lift hypothesis. Thus, writing $X_i=Z_i$ and
$Y_i=B(A,L_i)\boxplus cU(L_0\mathbin{\dot+}L_i)$, we have
\[
 d_{\Xi_*}(X_i,Y_i)=0,\qquad
 \|X_i\|^2=\|Y_i\|^2=\|B(A,L_i)\|^2+c^2N\log P .
\]
The norm identity follows from independence and the norm
comparison for the lift. Write $\tau_s z=z\boxplus s\Xi_*$ for
this paragraph and put $V_X=m^{-1}\sum_i d(\bar X_m,X_i)^2$,
with $V_Y$ defined similarly. Then
\[
 \begin{aligned}
 V_Y+d(\tau_s\bar X_m,\tau_s\bar Y_m)^2
 &\le m^{-1}\sum_i d(\tau_s\bar X_m,\tau_sY_i)^2\\
 &\le m^{-1}\sum_i
 \big(d(\bar X_m,X_i)+d(\tau_sX_i,\tau_sY_i)\big)^2 .
 \end{aligned}
\]
For fixed $m$ the last member tends to $V_X$. Subtract
$V_Y$ and use $V_X-V_Y=\|\bar Y_m\|^2-\|\bar X_m\|^2$ to obtain
\[
 \|\bar X_m\|^2+d_{\Xi_*}(\bar X_m,\bar Y_m)^2
 \le\|\bar Y_m\|^2 .
\]
For the first inequality, translation by $s\Xi_*$ is
isometric on the common parallel set of the digit flags
$Y_i$. This set is closed and convex and is mapped onto
itself, so the translated minimum is $V_Y$, attained at
$\tau_s\bar Y_m$.
By Lemma~\ref{res:sitcopies} the two minimizers before translation
converge to the respective projections $Q,B_0$, the second
projection being given by Lemma~\ref{res:sitvector}.
Contraction gives the uniform estimate
\[
 \big|d_{\Xi_*}(\bar X_m,\bar Y_m)-d_{\Xi_*}(Q,B_0)\big|
 \le d(\bar X_m,Q)+d(\bar Y_m,B_0)\longrightarrow0 .
\]
By independence the extra initial segments act by translation,
so $d_{\Xi_*}(Q,B_0)=d_{\Xi(L_0)}(Q,B_0)$. Since $\|B_0\|^2=h$,
this proves \eqref{eq:cutvariance}.

To prove the reverse norm bound, use the basis $L_i,T=L_0+L_i$.
The flag $Z_i$ belongs to the equality class of
\eqref{eq:shearupper} with weights $r,c$ on these two variables.
Indeed $L_i,T$ are independent, $q\preceq rU$ and the
full partition has the self shear. Computing $H$ in this
basis, write $m_G=j\nu(I)$. The two contributions to
$[H,Z_i]$ are $rm_G$ by the lift identity and $cm_G$ by
\eqref{eq:oldsplit}. On the independent copy one has
\[
 \begin{aligned}
 rU(D_i)\boxplus cU(D_0+D_i)
   &=(r-c)U(D_i)\boxplus cU(D_i,D_0+D_i)\\
   &=(r-c)U(D_i)\boxplus cU(D_i,D_0)\\
   &=rU(D_i)\boxplus cU(D_0).
 \end{aligned}
\]
Here $r\ge c$ and the joint variables agree up to recoding.
In particular all $Z_i$ belong to the equality class in
the \emph{same} basis, with weight vectors
$c\mathbf e_0+r\mathbf e_i$ and zeros on the unused coordinates.

Write $g(T)=G(T\bmod P^j)$ and
$V_i=q(L_i)\boxplus c\widehat G(T)$. By \eqref{eq:oldsplit},
$\widehat G(T)\boxplus C(T)=U(T)$ and $[g(T),C(T)]=0$.
All three flags in this splitting have zero invariant projection,
by the independent sum rule for $C(T)$ and
Lemma~\ref{res:sabsDigits} for $\widehat G(T)$.
Hence \eqref{eq:disjointassoc} in the variables $L_i,T$ gives
\[
 Z_i=V_i\boxplus cC(T).
\]
For every sufficiently large $n$ write $H_n$ in the basis
containing $L_i,T$. Independence and \eqref{eq:oldsplit} give
\[
 [H_n,C(T)]=0,\qquad
 [H_n,V_i]=(r+c)m_G=[H_n,Z_i].
\]
Thus \eqref{eq:flatold} preserves the distance of $V_i,cC(T)$
under each translation by $tH_n$. Their midpoint maps to the
midpoint under the grading, by contraction and equality of
the endpoint distance. Taking the limit in $n$ and doubling,
we obtain $RZ_i=RV_i\boxplus cRC(T)$, without requiring
$C(T)$ itself to belong to the equality class.
Apply the lift formula in the basis $L_i,T$ to $V_i$.
The old shear $G\preceq G$ identifies the sums of old flags
with coefficients $c,c$ in the bases $L_i,T$ and $L_i,L_0$.
Adding $(r-c)G'_i$ in the common old coordinate flat of each
basis gives the identity with coefficients $r,c$. Consequently
\[
 RZ_i=\big((rG'_i\boxplus cG'_0)\boxplus
 (D^*(\beta,\mathbf e_i)\boxplus
 D^*(c,\mathbf e_0+\mathbf e_i))\big)\boxplus cRC(T).
\]
The old terms have thus been expressed in the original basis,
while the new terms retain the reduced directions of $L_i,T$.
Write $u=\mathbf e_i$, $v=\mathbf e_0+\mathbf e_i$ and
$D_w(\gamma)=D^*(\gamma,w)$. Since $u,v$ form a basis of
their plane, their coordinate flags split in a common flat.
With $\delta=\beta\wedge c$ we obtain
\[
 \begin{aligned}
 D_u(\beta)\boxplus D_v(c)
 &=\big(D_u(\delta)\boxplus D_v(\delta)\big)
    \boxplus\big(D_u(\beta-\delta)\boxplus D_v(c-\delta)\big),\\
 D_u(\delta)\boxplus D_v(\delta)
 &=D_u(\delta)\boxplus D_{v-u}(\delta).
 \end{aligned}
\]
The second equality is the equal-function shear. Since
$v-u=\mathbf e_0$ is independent of $u$ and of $v$ separately,
each term in the second parenthesis pairs to zero with
$D_{v-u}(\delta)$. Superadditivity therefore bounds the total
pairing with this test from below by $\int\delta^2\dd\nu$.

Put $A=rG'_i\boxplus cG'_0$, $B=D_u(\beta)\boxplus D_v(c)$,
$W=D_{v-u}(\delta)$. The old lines are orthogonal to the
new directions, so $[A,W]=[B,G'_0]=0$. Moreover
\[
 [RC(T),G'_0]\ge[C(T),g(L_0)]=0,\qquad [RC(T),W]\ge0
\]
by norm preservation and contraction of $R$, independence of
$T,L_0$ and \eqref{eq:comppos}. Applying superadditivity in
each argument gives
\[
 [RZ_i,Y]\ge c[A,G'_0]+[B,W]
 \ge c^2j\nu(I)+\int\delta^2\dd\nu=h.
\]

We now use the equality class with varying weight vectors.
The isometry criterion shows that $R\bar X_m$ is the
minimizer for the $RZ_i$, $1\le i\le m$, where $m$ here
denotes the list length. Thus
\[
 d(R\bar X_m,Y)^2
 \le\frac1m\sum_{i=1}^m
 \big(d(RZ_i,Y)^2-\|RZ_i\|^2\big)+\|R\bar X_m\|^2 .
\]
Indeed the subtracted variance is
$m^{-1}\sum_i\|RZ_i\|^2-\|R\bar X_m\|^2$. Expanding the
squared distances and then letting $m\to\infty$, using
$\bar X_m\to Q$ and contraction of $R$, gives
\[
 [R\bar X_m,Y]\ge m^{-1}\sum_i[RZ_i,Y]\ge h,
 \qquad h\le[RQ,Y]\le\|Q\|\sqrt h\le h,
\]
using $\|RQ\|=\|Q\|$ and \eqref{eq:cutvariance}. In fact
$d(RQ,Y)^2\le h+h-2h=0$, including when $h=0$. Substitution
in \eqref{eq:cutvariance} therefore gives
\[
 RQ=Y,\qquad d_{\Xi(L_0)}(Q,B_0)=0 .
\]

The flag $g(L_0)$ attains equality in \eqref{eq:shearupper}
with weight $\mathbf e_0$ since $G\preceq U$. The same closed
cone contains $Q$ as a limit of the minimizers. Consequently
\[
 [Q,g(L_0)]=[RQ,G'_0]=[Y,G'_0]=cj\nu(I).
\]
Equivariance follows by uniqueness of projection.
The projection on invariant flags is zero by the translated
digit comparison of Section~\ref{sec:rescomp}.

For the bound by $cU$, fix a coordinate $D$ outside the
entire sequence $L_0,L_1,\ldots$. For each $i>0$, independence
of $L_i,L_0+L_i,D$ gives
\[
 Z_i\boxplus cU(D)=q(L_i)\boxplus cU(L_0+L_i,D).
\]
Replacing $L_0$ by $L_0+D$ preserves the joint partition on
the right. Thus one fixed shear preserves every translated
input, independently of the length of the list.
Translation by $cU(D)$ is isometric on the closed convex cone
of flags supported on the original blocks by \eqref{eq:resind}.
Its image is closed and convex, so the translated minimizer is
the minimizer for the translated list by nearest projection.
The shear fixes every member of that list and therefore fixes
its minimizer. Letting the list length tend to infinity as in
Lemma~\ref{res:sitcopies} proves the same assertion for
$Q\boxplus cU(D)$.
This gives $Q\preceq cU$ and completes the reduction.
\end{proof}

\begin{proposition}[Interval flag at the next depth]
Let\label{res:absnext} $q$ be the lift of $(b,\psi)$ constructed in \eqref{eq:tentlift}.
The normalized cutoffs $l^{-1}T_l(\rho q)$ converge as
$\rho\to\infty$ to a lift $X_{j+1}^I$ of $(1,\one_I)$ with
squared error at most $1/\rho$ for $\rho\ge1$.
This lift satisfies \eqref{eq:carry} with the earlier depths,
has mass $(j+1)\nu(I)$ and lies between $G$ and $\widehat G$
in the order $\preceq$.
\end{proposition}
\begin{proof}
Since $\rho b\ge b\ge l>0$, $0\le\rho\psi\le\rho b$ and
$\psi$ vanishes off $I$, Lemma~\ref{res:abscut} applies to
the lift $\rho q$ of $(\rho b,\rho\psi)$ with $c=l$.

The normalized lift $l^{-1}T_l(\rho q)$ has data
$(1,1\wedge(\rho\psi/l))$. Its squared function error is at most
\[
 \frac1{a}\left\{\int_0^\infty(1-2\rho t/l)_+^2\dd t+
 \int_0^\infty(1-\rho t/l)_+^2\dd t\right\}
 =\frac{l}{2a\rho}\le\frac1\rho .
\]
Indeed $\psi(y)=2(y-a)$ for $a\le y\le l$ and
$\psi(y)=b-y$ for $l\le y\le b$. Use $\dd\nu=\dd y/y\le\dd y/a$
there. Write $x_\rho=l^{-1}T_l(\rho q)$ and
$\beta_\rho=1\wedge(\rho\psi/l)$. The first coefficients
of $x_\rho,x_{\rho'}$ agree, so the isometry of
Lemma~\ref{res:sabsUpper} and translation along the old
line give
\[
 d(x_\rho,x_{\rho'})=
 \|\beta_\rho-\beta_{\rho'}\|_{L^2(\nu)}
 \le\rho^{-1/2}+(\rho')^{-1/2}.
\]
Hence the lifts are Cauchy.
Put $x=\lim_\rho x_\rho$. If $B_\rho,B$ denote the ordinary digit
flags for $(1,\beta_\rho),(1,\one_I)$, then
\[
 d_\Xi(x,B)\le d(x,x_\rho)+d_\Xi(x_\rho,B_\rho)+d(B_\rho,B)
 \le d(x,x_\rho)+\rho^{-1/2}\longrightarrow0 .
\]
Likewise $D^*(\beta_\rho,\mathbf e_0)\to D^*(\one_I,\mathbf e_0)$
by Proposition~\ref{res:absaux}. Nonexpansion of $R$ gives the
second lift identity. The shear, equivariance and pairing
identities pass to the limit by continuity, and the invariant
projection remains zero by contraction. Taking the limit in
the distance estimate with $\rho$ fixed gives
\begin{equation}\label{eq:liftdone}
 X_{j+1}^I=\lim_{\rho\to\infty}l^{-1}T_l(\rho q),
 \qquad d(T_l(\rho q),lX_{j+1}^I)^2\le l^2/\rho .
\end{equation}

For data $(1,\one_I)$, \eqref{eq:liftvec} becomes $\one_I$
at every digit. To compute the mass, let $x$ be any lift and
$B$ its ordinary digit flag, and put $U=U(L)$. The flags
$x,B$ and the partial sum $\Xi$ belong to the parallel set
of the full line $U,U^-$. Hence for every $t\ge0$
\[
 |[x,U]-[B,U]|=
 |[x\boxplus t\Xi,U]-[B\boxplus t\Xi,U]|
 \le \|U\|d(x\boxplus t\Xi,B\boxplus t\Xi).
\]
The right side tends to zero by the defining graded comparison.
The ordinary digit pairing is the sum of $j+1$ copies of
$\int\one_I\dd\nu$. For the order, in the same lift system
use $(1,0)\le(1,\one_I)\le(1,1)$ with equal first coefficient.
The two endpoints represent $G$ and $\widehat G$. Hence
\[
 [X_{j+1}^I,U]=(j+1)\nu(I),\qquad
 G\preceq X_{j+1}^I\preceq\widehat G .
\]
The family also lies below $U$ and satisfies the shear with
itself. The additional induction condition follows from
\[
 X_{j+1}^I\preceq\widehat G
 \preceq \widehat{X_{j+1}^I}
 \qquad\text{on }\Z/P^{j+2}\Z.
\]

For the second relation keep the two least digits with weight one.
For $0\le d,e<P$,
\[
 (d+PD)+(e+PE)
 =((d+e)\bmod P)+P\big(D+E+\lfloor(d+e)/P\rfloor\big).
\]
Put $X=X_{j+1}^I$. In the presence of $U(e)$ the term
$U((d+e)\bmod P)$ gives the joint observation $U(d,e)$.
Write $B=D+E$, $B'=B+\lfloor(d+e)/P\rfloor$.
Both $(d,e,B,E)$ and $(d,e,B',E)$ have the uniform product law.
Hence \eqref{eq:disjointassoc} first groups the two low
digits together, with high terms $G(B'),X(E)$.
The arbitrary shift identity for $G\preceq U$ and then
$G\preceq X$ give
\[
 \begin{aligned}
 &G(D+E+\lfloor(d+e)/P\rfloor)\boxplus U(d,e)\\
 &\qquad=G(D+E)\boxplus U(d,e),\\
 &G(D+E)\boxplus X(E)=G(D)\boxplus X(E).
 \end{aligned}
\]
Indeed $E$ is independent of the entire block $(d,e,B)$,
so we may add $X(E)$ to the first equality, regroup on either
side by \eqref{eq:disjointassoc} and apply the second. Thus
$\widehat G\preceq\widehat X$. By transitivity this
gives \eqref{eq:carry} for $j\le k$ and $a=0$.
For $j\le k$ apply this identity to each uniform pair
$(E+iE',E')$. The values
$G_j(\one_I,E+iE')\boxplus G_k(\one_I,E')$
agree for successive $i=0,\ldots,P$, giving $a=1$.
For $j=k+1$, $a=1$, use the two lifts over $X_k^I$ with
data $(1,\one_I)$ and $(1,0)$. The shear by $P L_1$ fixes the
reduced basis, hence
\[
 X_{k+1}^I(L_0+P L_1)\boxplus X_k^I(L_1)
 =X_{k+1}^I(L_0)\boxplus X_k^I(L_1).
\]
Reduction to depth $k+1$ preserves joint uniformity and
commutes with the shear, so this also holds at any larger depth.
\end{proof}

\subsection{Comparison on independent pairs}
To prove nesting we compare two independent copies of the
construction in \eqref{eq:liftdone}. First we vary the tent
parameters independently of the old interval.
Retain $G$ and $I$ in the
definition of $\Lambda$, but take another admissible interval
$I'=(a',b')$ with $l',\theta',\psi'$ in
\eqref{eq:fulltent}. Require $I'\subset S$. The only point
where the two parameter sets meet is
\[
 (\Lambda(3l',A)-\theta')_+=\Lambda(b',\psi'),\qquad
 (\Lambda(3l',B)-\theta')_+=\Lambda(b',0).
\]
Indeed, in \eqref{eq:liftvec} the supports of
$\one_{i<j}\one_I$ and
$\one_{i=0}\one_{I^c}+\one_{i=j}\one_I$ are disjoint,
also for $j=0$. On the first support the positive part gives
$(3l'-\theta')_+=b'$. On the second, Lemma~\ref{res:sabsTent}
gives $\psi'$ and $0$, respectively. Outside both supports
all entries vanish. Thus the proof applies unchanged.

\begin{lemma}[Interpolation of two independent tents]
Let\label{res:sabsTwo} $X_v$ be the two-coordinate inputs of a tent and $Y_v$ those
of another on independent coordinates. Then
\begin{equation}\label{eq:twotents}
 \mathcal I_N((X_v\boxplus Y_v)_v;6)
 =\mathcal I_N(X;6)\boxplus\mathcal I_N(Y;6),
 \qquad N=\{0,2,3\}.
\end{equation}
\end{lemma}
\begin{proof}
Keep the grading $R$ used to define the first lift. By matching
equal fibres on a common finite refinement, send the first
pair to $(L_0,L_1)$ and the second to a pair $M$ outside the
entire sequence chosen in Section~\ref{sec:reslift}. All four
coordinates are jointly uniform, and the inputs and interpolation
are equivariant. We specify the extension of
\eqref{eq:shearupper} to this situation. In the notation there,
take $u$ supported on $(L,M)$, and shear only the $L$ variables.
Thus $D$ is a copy of $L$, independent of $(L,M)$, and
\[
 Z=u(L,M)\boxplus B_\alpha(D)
   =u(L+D,M)\boxplus B_\alpha(D).
\]
Retain the full partition $F=U(L,M)$. Adding the independent
$U(M)$ to the shear for $H$ gives
\[
 H(L+D)\boxplus F=H(D)\boxplus F .
\]

Now $Z$ and $H(D)$ are parallel to the full line of $(L,M)$,
by support on that block or independence. Hence
\begin{align*}
 [H(L),u(L,M)]+[F,Z]
 &\le [H(L+D),Z]+[F,Z]\\
 &\le [H(D)\boxplus F,Z]\\
 &=[H(D),B_\alpha(D)]+[F,Z].
\end{align*}
In the first line $(L+D,M)$ has the law of $(L,M)$ and is
independent of $D$. Hence adding $B_\alpha(D)$ contributes
zero to the pairing with $H(L+D)$ by the independent product
formula. Similarly $[H(D),Z]=[H(D),B_\alpha(D)]$.
Cancellation of $[F,Z]$ gives \eqref{eq:shearupper}.
Its equality class is closed under
sums by the same regrouping, using the independent blocks
$(L+D,M)$ and $D$ at the sheared endpoint.

In particular
every flag supported on $M$ belongs to it with zero weights,
since the shear fixes this flag and its pairing with $H_n$
vanishes by disjoint support.

Let $p$ be supported on $M$. We show that $Rp$ is parallel
and orthogonal to both signs of every old line and every new
function line. Write $D_n=D_{H_n}$ and denote the central
image of $H_n$ by $H_n'$. In the notation of the construction
of $k_i$, for $n>i$ the isometry on the equality class gives
\[
 \begin{aligned}
 [D_np,D_ng_i]&=[p,g_i]=0,\\
 [D_np,D_nH_n^{(i)}\boxplus(-H_n')]
   &=[p,H_n^{(i)}]-[p,H_n]=0 .
 \end{aligned}
\]
The same argument in the chosen basis applies after a finite
change of coordinates. Passing to the limit treats the old lines.

For the new lines first take $W=\langle v\rangle$. By
\eqref{eq:newgram} and the central translation at finite $n$,
\[
 [D_np,J_n(W)]
 =[D_np,D_nA_n(W)]-[p,H_n]\ge [p,A_n(W)]-[p,H_n]=0 ,
\]
using contraction with preservation of norms and \eqref{eq:resind}.
For the covector use
$H^*(\phi)=R(A_d(\ker\phi)\boxplus K_d)$.

Both $A_d(\ker\phi)$ and $K_d$ have zero invariant projection,
the latter by the calculation with $C_d\boxplus U_d^-$
following \eqref{eq:oldgram}. They therefore pair to zero
with any flag on $M$ by \eqref{eq:resind}. Superadditivity
before grading and contraction give the required lower bound.

Opposite unit tests then
give equality, and the same argument after generation gives
the assertion for functions.

Write $L=(L_0,L_1)$, let $D$ copy these two coordinates,
and put $X_v=X_v(L)$ and $Y_v=Y_v(M)$. At a node $v$ we have
\[
 \begin{aligned}
 &(X_v(L+D)\boxplus Y_v(M))\boxplus lU(D)\\
 &\qquad=(X_v(L+D)\boxplus lU(D))\boxplus Y_v(M)\\
 &\qquad=(X_v(L)\boxplus Y_v(M))\boxplus lU(D).
 \end{aligned}
\]
Here $l$ is the first tent parameter. The regroupings use
independence and the zero invariant projections of the
individual inputs. Interpolate this identity as in Proposition~\ref{res:absaux}.
On the left use the full line of $D$ in the basis $(L+D,D)$,
on the right in $(L,D)$. The positive direction $U(D)$ agrees
in both bases. Thus the interpolated sum satisfies
the shear with $3lU(D)$. Put $W_v=X_v\boxplus Y_v$ and
$W=\mathcal I_N((W_v)_v;6)$. For $n\ge2$, the first two
coordinates have weight $l$ each at every node and the
remaining coordinates have weight zero. Thus
\[
 6lm=\sum_{v\in N}[H_n,W_v]\le [H_n,W]\le (3l+3l)m
\]
by \eqref{eq:interporder} and \eqref{eq:shearupper}.
For the second list alone the shear is trivial and both
bounds are zero. By Lemma~\ref{res:sabsInterp} each interpolation
therefore commutes with grading at $H_n$ for every $n\ge2$,
and hence with $R$ by the ultraproduct argument there.
The isometry on the equality class also preserves the sums
in \eqref{eq:twotents}.

In the target remove the common old
terms by translation.
The new directions have the same function at each node.
The remaining inputs are parallel and orthogonal to their
projective lines. To check the step hypothesis of
\eqref{centerinterp}, let $z$ be such an input and $L_i,L_j$
two opposite directions in a reproducing family. Put
\[
 f(a)=[\one_{z_a},L_i]+[\one_{z_a},L_j]\le0.
\]
The sign follows from superadditivity and $L_i\boxplus L_j=0$.
Integration on $[-K,K]$ replaces the indicator by
$K+\max(-K,\min(K,z))$ in each pairing. The constant terms
cancel and the integral tends to $[z,L_i]+[z,L_j]=0$.
Thus $f=0$ almost everywhere, hence everywhere by left continuity.
Apply \eqref{centerinterp} with these additional inputs, first
for simple approximations to the function divided by $y$, one
disjoint piece at a time, then by continuity as in
Section~\ref{split:digitplane}.
It gives the sum of the new interpolant and the interpolant
on the auxiliary coordinates.
Restoring the old translations gives
the required equality in the target.
Injectivity on the
equality class proves \eqref{eq:twotents}.
\end{proof}

\begin{lemma}[Projection on independent pairs]
For\label{res:sabsProj} independent coordinate pairs $E,E'$
and their tent interpolants $u,u'$, use a common cut parameter
$\theta$ in the two tent constructions. Then
\[
 \mathcal C_\theta(u\boxplus u')
 =\mathcal C_\theta(u)\boxplus\mathcal C_\theta(u').
\]
For the cutoff take equivariant families $x,y$ such that
$x,y,T_c x,T_c y$ have zero invariant projection. For jointly
uniform $E,D,E',D'$ put
$Z_x(E,D)=x(D)\boxplus cU(E+D)$. Then
\[
 \Pi_{E,E'}\big(Z_x(E,D)\boxplus Z_y(E',D')\big)
 =T_c x(E)\boxplus T_c y(E').
\]
\end{lemma}
\begin{proof}
We compare the projections by taking limits of means.
For the cut use the two lists $z_i,z'_k$ of moved opposites
above with disjoint auxiliary coordinates.

For $T_c$ use instead the lists $Z_i,Z'_k$ of the
cutoff argument. Each $Z_i$ is fixed over $(E,D_i)$ and
the $D_i$ are disjoint fresh copies, so
Lemma~\ref{res:sitcopies} applies, and similarly for $Z'_k$.
Denote either pair by $v_i,w_k$ and the limits of their
means by $v,w$. Thus $(v,w)$ is respectively
$(\mathcal C_\theta(u),\mathcal C_\theta(u'))$ or
$(T_c x(E),T_c y(E'))$.
The individual terms and the two limits have zero invariant
projection. For the cutoff this follows for the inputs from
the independence of $D,E+D$ and Lemma~\ref{res:absind}, and
for the limits by hypothesis. In the tent construction the
initial segment comparisons with $B_E(\Gamma)$ and
$B_E(\Gamma_+)$ give this property for $u$ and its cut.
For each $z_i$ apply \eqref{eq:tenttest} to invariant tests.

Denote the mean of the first $m$ terms by $\operatorname{bar}_m$.
For fixed $k$,
\[
 \operatorname{bar}_{m,i}(v_i\boxplus w_k)
 =(\operatorname{bar}_{m,i}v_i)\boxplus w_k .
\]
Indeed $\Pi w_k=0$, so addition of $w_k$ is isometric on
the entire cone supported on the union of the first $m$
blocks of the other list, by \eqref{eq:resind} and the flat
triangle argument of Lemma~\ref{lem:orth}. Its image is closed
and convex. Nearest projection onto this image decreases the
distance to every translated term. Thus the mean computed in
the image is also the ambient mean. The same argument using
$\Pi v=0$ gives
\[
 \operatorname{bar}_{n,k}(v\boxplus w_k)
 =v\boxplus(\operatorname{bar}_{n,k}w_k).
\]

For a test $z$ fixed over the joint retained observation,
$[v_i\boxplus w_k,z]$ is independent of $i,k$. For the
cutoff this follows by permutations of the fresh coordinates.
For the tent, put $J=(E,E')$. We claim
\[
 [z_i\boxplus z'_k,z]=[u\boxplus u',z]-\theta[U(J),z].
\]
In fact the cone $\{s u\boxplus t N_i:s,t\ge0\}$ is convex
by translation along the line $U(E),N_i$. Its elements
have zero invariant projection by the same test as
\eqref{eq:tenttest}. Hence \eqref{eq:disjointassoc} gives
\[
 z_i\boxplus z'_k=(u\boxplus u')\boxplus
                 \theta(N_i\boxplus N'_k).
\]
In the joint basis $(J,E+W_i,E'+W'_k)$ the last direction
$N_i\boxplus N'_k$ is the full opposite on $J$ by the
independent product rule. The test $z$ and $u\boxplus u'$
are parallel to this line by Lemma~\ref{res:sabsFull}.
Translation proves the claim. The same pairing is obtained
with the original opposite $U_J^-$, since both full lines
have positive direction $U(J)$.

For a finite list $a_1,\ldots,a_m$ with mean $\bar a$ the
variance inequality gives
\[
 \frac1m\sum_i[a_i,z]\le[\bar a,z].
\]
Indeed, expand the squared distances in the variance inequality
and use $m^{-1}\sum_i d(a_i,\bar a)^2
=m^{-1}\sum_i\|a_i\|^2-\|\bar a\|^2$, obtained by minimizing
along the ray through $\bar a$ (the identity is immediate if
$\bar a=0$). Denote the common pairing by $b_z$. For each
fixed $k$ and then for the second list this gives
\[
 \begin{aligned}
 b_z&=\frac1m\sum_{i=1}^m[v_i\boxplus w_k,z]
 \le[(\operatorname{bar}_{m,i}v_i)\boxplus w_k,z]
 \longrightarrow[v\boxplus w_k,z],\\
 b_z&\le\frac1n\sum_{k=1}^n[v\boxplus w_k,z]
 \le[v\boxplus(\operatorname{bar}_{n,k}w_k),z]
 \longrightarrow[v\boxplus w,z].
 \end{aligned}
\]
There is equality at $z=v\boxplus w$. Indeed the individual
projection equations give $[v_i,v]=\|v\|^2$ and
$[w_k,w]=\|w\|^2$. For the moved opposites use
\eqref{eq:tenttest} with the individual projected flag.
By superadditivity twice and \eqref{eq:resind},
\[
 [v_i\boxplus w_k,v\boxplus w]
 \ge [v_i,v]+[v_i,w]+[w_k,v]+[w_k,w]
 =\|v\|^2+\|w\|^2=\|v\boxplus w\|^2 .
\]
Let $B$ be the input of the joint projection and
$A=v\boxplus w$. We have shown $[B,z]\le[A,z]$ for every
jointly fixed $z$, with $[B,A]=\|A\|^2$. Hence
\[
 d(B,z)^2-d(B,A)^2\ge d(A,z)^2 .
\]
Since $A$ is jointly fixed, it is the required projection.
\end{proof}

\begin{lemma}[Order under the tent and cutoff operations]
If\label{res:sabsOrder} two tents use the same $\theta$ and
$X_v\preceq Y_v$ on the two-coordinate group at each node,
their first components after cutting satisfy the same order.
For $x,y$ as in Lemma~\ref{res:sabsProj},
$x\preceq y$ implies $T_c x\preceq T_c y$.
For a constructed interval flag $X$ one has $T_c(rX)=cX$
for $r\ge c>0$.
\end{lemma}
\begin{proof}
The list of sums on
two independent pairs is unchanged by the shear.
By Lemmas~\ref{res:sabsTwo} and~\ref{res:sabsProj} the same
is true of the sums of the cut outputs.

Here the full
negative on the combined block is unchanged by an internal
shear, as is the cone fixed over the joint variable.
To extract the first component use coordinates $(A,B)=(L_0+6L_1,L_1)$
on one pair and $(A',B')$ on the other. Write the cut outputs
as $q(A)\boxplus r(B)$ and $q'(A')\boxplus r'(B')$.
The shear sends $(A,B)$ to $(A+A',B+B')$. Each of the two
lists of four coordinates is independent. Regroup its four
terms by \eqref{eq:disjointassoc}, writing the equality as
\[
 V_1\boxplus W_1=V_0\boxplus W_0,\qquad
 V_i=q(A+iA')\boxplus q'(A'),\quad
 W_i=r(B+iB')\boxplus r'(B')\quad(i=0,1).
\]
Each $W_i$ has zero invariant projection, so for every test $z$
on $(A,A')$ translation by $W_i$ gives
\[
 d(V_i\boxplus W_i,z\boxplus W_i)=d(V_i,z).
\]
Expanding and using \eqref{eq:resind} and superadditivity gives
\[
 \begin{aligned}
 [V_i,z]+\|W_i\|^2
 &=[V_i\boxplus W_i,z\boxplus W_i]\\
 &\ge [V_i\boxplus W_i,z]+\|W_i\|^2
 \ge [V_i,z]+\|W_i\|^2 .
 \end{aligned}
\]
Thus $[V_1,z]=[V_0,z]$ for $z=V_0,V_1$, giving $V_1=V_0$.
Interchanging the blocks gives $W_1=W_0$. Hence
\[
 \begin{aligned}
 0={}&d\big(q(A+A')\boxplus q'(A'),q(A)\boxplus q'(A')\big)^2\\
 &+d\big(r(B+B')\boxplus r'(B'),r(B)\boxplus r'(B')\big)^2.
 \end{aligned}
\]
The first summand gives $q\preceq q'$.
For $T_c$ use the simultaneous shear
$(E,D)\mapsto(E+E',D+D')$, fixing $E',D'$.
In the four independent coordinates $D,D',E+D,E'+D'$,
\eqref{eq:disjointassoc} gives
\[
 Z_x(E,D)\boxplus Z_y(E',D')
 =(x(D)\boxplus y(D'))\boxplus cU(E+D,E'+D').
\]
The first parenthesis is unchanged by $x\preceq y$,
and the joint full partition is unchanged by recoding.
The shear preserves the cone fixed over $(E,E')$, since
$(E+E',E')$ gives the same partition. Project and use
Lemma~\ref{res:sabsProj} to get the asserted order.

Finally, for $X=X_{j+1}^I$ already constructed, $rX$ lifts
$(r,r\one_I)$ by Proposition~\ref{res:absnext} and homogeneity.
Lemma~\ref{res:abscut} shows that for $r\ge c>0$,
$T_c(rX)$ lifts $(c,c\one_I)$. So does $cX$. Their distance
is zero by the isometry for two lifts with the same first
coefficient in Section~\ref{sec:reslift}. Thus $T_c(rX)=cX$.
\end{proof}

\paragraph{Nesting.}
Let $I'\subset I$ and suppose $G'=X_j^{I'}\preceq G$.
Since $G'\preceq U$, the two-family calculation following
Lemma~\ref{res:sabsShear} gives $\widehat G'\preceq\widehat G$.
Use $l',b',\psi'$ associated to $I'$ in both interpolation
operations.
At each node $t$ use $(L_0+tL_1,L_1)$ and the corresponding
basis on the second pair. Addition of the two pairs becomes
coordinatewise addition in these bases. The two shears for
$l'\widehat G',l'\widehat G$ and $l'G',l'G$ therefore give
the order at $t$ by the independent product formula.

Apply \eqref{eq:tentlift} with $S$ the full period to
$l'\widehat G'$ in the system for $I'$ and $l'\widehat G$
in the system for $I$. This gives lifts $q'$ and $q_2$ of
$(b',\psi')$ over $G'$ and $G$, respectively. By equivariance
we can evaluate both identities on the same independent pair.
The common cutoff parameter then gives $q'\preceq q_2$ by
Lemma~\ref{res:sabsOrder} in the original flag space.
Since
$\psi'\le b'\one_I$, the same-system comparison gives
\[
 q'\preceq q_2\preceq b'X_{j+1}^I .
\]
For $\rho\ge1$ we have $l'\le\rho b'$ and
$0\le\rho\psi'\le\rho b'\one_{I'}$.
Apply Lemma~\ref{res:abscut} to $\rho q'$ over $G'$ and
to $\rho b'X_{j+1}^I$ over $G$. Both cutoffs have zero
invariant projection. By transitivity and Lemma~\ref{res:sabsOrder},
\[
 T_{l'}(\rho q')\preceq T_{l'}(\rho b'X_{j+1}^I)
 =l'X_{j+1}^I .
\]
Put $Q_\rho=(l')^{-1}T_{l'}(\rho q')$. By
\eqref{eq:liftdone}, $d(Q_\rho(E),X_{j+1}^{I'}(E))\le\rho^{-1/2}$
for every uniform $E$. For independent $E,D$ use the shear for
$Q_\rho\preceq X_{j+1}^I$ and contractivity of addition to obtain
\[
 d\big(X_{j+1}^{I'}(E+D)\boxplus X_{j+1}^I(D),
       X_{j+1}^{I'}(E)\boxplus X_{j+1}^I(D)\big)
 \le 2\rho^{-1/2}.
\]
Letting $\rho\to\infty$ proves $X_{j+1}^{I'}\preceq X_{j+1}^I$.
Start with $X_0^I=0$ for all admissible $I$ and perform the
induction simultaneously on all intervals. The same-depth
comparison just proved and $X_j^I\preceq X_{j+1}^I$ from
Proposition~\ref{res:absnext} give, by Lemma~\ref{res:sabsShear},
\[
 I'\subseteq I,\quad j\le k
 \quad\Longrightarrow\quad
 X_j^{I'}\preceq X_j^I\preceq X_k^I .
\]
Thus the hypotheses of Lemma~\ref{res:absinterval} hold at all
depths. In an ambient block of length $N\ge\max(j,k)$ the
pairing is $\min(j,k)\nu(I\cap J)$ by symmetry. The mass
computed at depth $j$ is unchanged in that block, since the
remaining digits are independent and their full partition has
zero invariant projection. Proposition~\ref{res:sabsExtend}
now gives \eqref{eq:gradedres} and \eqref{eq:resgram} for
bounded nonnegative functions. Proposition~\ref{res:sabsMetric}
then gives the residue flags and their metric for all decreasing
arrays.

\section{Projection and realization of rectangles}\label{split:rectangles}
We use the comparison of successive digits in
Section~\ref{split:carry} to compute the effect of projection
on residue functions. We then construct the rectangles in
\eqref{rectsum} and reduce their approximation to the estimate
\eqref{nodeest} for random nodes.

\subsection{Why projection cuts off a function}\label{sec:rescut}\label{part:174}
For the arrays of Section~\ref{split:carry}, projection onto the
flags fixed over $E$ replaces each $A_i$ by $\min(A_i,t)$.
More precisely, let $E,D$ be independent uniform variables
modulo $P^N$ and put $T=E+D$, $t\ge0$, $C=A\wedge t$.
The identity needed in Section~\ref{sec:splitproof} is
\begin{equation}\label{eq:rescut}
 \Pi_E\big(Z_P(A,D)\boxplus tU(T)\big)=Z_P(C,E).
\end{equation}
The projection is onto the closed cone of flags fixed by every
permutation preserving $E$. For $N=0$ both sides vanish.
For $N\ge1$ we may use disjoint full blocks for $E,D$.
Indeed two uniform pairs of the same law are carried to one
another by matching their equal fibers on a common finite
refinement. The permutation also conjugates the stabilizers
of $E$, hence intertwines the projections.

\paragraph{Shears for arrays.}
We first extend \eqref{eq:carry} from initial segments to arrays.

\begin{lemma}[Shear of two residue arrays]
Let\label{res:intshear} $E,D$ be independent uniform residues modulo
$P^N$.
Let $A,H$ be nonnegative decreasing arrays on the $N$ digits,
extended by zero, and fix $a\in\{0,1\}$.
If $A_{i+a}\le H_i$ for every $i$, then for every integer $m$
\[
 Z_P(A,E+mP^aD)\boxplus Z_P(H,D)
       = Z_P(A,E)\boxplus Z_P(H,D).
\]
\end{lemma}
\begin{proof}
Fix $y$. For $0<s\le\max(A_0(y),H_0(y))$ put
\[
 j(s)=\#\{i:A_i(y)\ge s\},\qquad k(s)=\#\{i:H_i(y)\ge s\}.
\]
If $j(s)>a$, then $H_{j(s)-1-a}\ge A_{j(s)-1}\ge s$,
so in all cases $j(s)\le k(s)+a$. Put
\[
 \gamma_{jk}(y)=\int_0^{\max(A_0(y),H_0(y))}
         \one_{(j(s),k(s))=(j,k)}\dd s .
\]
These functions are measurable and vanish for $j>k+a$. Also
\[
 \sum_{k=0}^N\gamma_{jk}=A_{j-1}-A_j\quad(j>0),\qquad
 \sum_{j=0}^N\gamma_{jk}=H_{k-1}-H_k\quad(k>0).
\]
These are the coefficients in \eqref{eq:resflag}, with $G_0=0$.
For $m=1$ use \eqref{eq:carry} on each $(j,k)$ with weight
$\gamma_{jk}$. At both endpoints the two arguments are
independent uniforms. Thus \eqref{eq:disjointassoc} on the
two cones of Proposition~\ref{res:sabsMetric} regroups the
sums to give the claim. Iterate with $E$ replaced successively
by $E+lP^aD$, $l\ge0$. Reduction of $m$ modulo $P^N$ suffices.
\end{proof}

\paragraph{First compute with vector addition.}
Temporarily let $E,D$ take values in $\mathbb F_P^N$ and let $T$
be their vector sum. Use $B(H,L)$ for the one-digit sum evaluated
on the coordinates of $L$. On this group one has
$B(H,\cdot)\preceq B(H',\cdot)$ if $H\le H'$ coordinatewise,
by the one-digit shear and independence. There is no ordering
condition between different digits. Write
\[
 x_L=B(C,L),\quad b_L=B(t-C,L),\quad
 a_L=B((A-C)/r,L),\quad c_L=B(1-(A-C)/r,L)
\]
with $r>0$ larger than the bound for $A$. Then
\[
 a_L\boxplus c_L=U(L),\quad [b_L,a_L]=0,\quad
 [b_L,c_L]=[b_L,U(L)].
\]
The last two equalities follow from $(t-C)(A-C)=0$.
\begin{lemma}[Projection for vector addition]
For\label{res:sitvector} independent uniform $E,D\in\mathbb F_P^N$, $T=E+D$,
$C=A\wedge t$ and the arrays above, every test $v$ fixed over $E$ satisfies
\begin{equation}\label{eq:vectorcut}
 [v,(x_D\boxplus r a_D)\boxplus(x_T\boxplus b_T)]=[v,x_E].
\end{equation}
In particular, the projection of the second argument onto
the fixed cone over $E$ is $x_E$.
\end{lemma}
\begin{proof}
Put $H=U(E,D)$, $K=U(E)\boxplus c_D$.
By the product identity on $E,D$ we have
\[
 a_D\boxplus K=U(E)\boxplus(a_D\boxplus c_D)=H.
\]
Let $H^-$ denote the opposite on this full block. By
Lemma~\ref{res:sabsFull} all flags fixed over $(E,D)$ lie
in the parallel set of $H,H^-$. Translating the last equality
by $H^-$ gives $a_D\boxplus a^-=0$ for $a^-=K\boxplus H^-$.
A flag $w$ fixed over $(E,D)$ lies in the parallel set of
$a_D,a^-$ if
\[
 [w,H]=[w,a_D]+[w,K].
\]
Indeed common translation along $H,H^-$ gives
$[w,a^-]=[w,K]-[w,H]$. The displayed condition says
$[w,a_D]+[w,a^-]=0$, the equality test for the parallel set.

For $w=v,x_E$, the independent product formula gives
$[w,K]=[w,U(E)]=[w,H]$ and $[w,a_D]=0$.
For $w=x_D$ use $[x_D,K]=[x_D,c_D]$ and additivity on
the digit cone. For $b_T$ first regroup on $E,D$ and then
apply the shear for $c$,
\[
 K=(a_E\boxplus c_E)\boxplus c_D
  =a_E\boxplus(c_E\boxplus c_D)
  =a_E\boxplus(c_T\boxplus c_D).
\]
By superadditivity its pairing with $b_T$ is at least
$[b_T,c_T]=[b_T,U(T)]=[b_T,H]$ since $E,D$ are each independent
of $T$. This suffices since $[b_T,a_D]=0$ and the opposite
inequality follows from superadditivity.

Put $W=x_D\boxplus(x_T\boxplus b_T)$. Regrouping on the
independent pair $(D,T)$ and applying the shear for $x$ gives
\[
 W=(x_D\boxplus x_T)\boxplus b_T
  =(x_D\boxplus x_E)\boxplus b_T .
\]
Thus $W$ lies in the parallel set of $a_D,a^-$ by
Lemma~\ref{res:sabsTrans}. Also $x\preceq x\boxplus b$
and $x_{-E}=x_E$ give $W=x_E\boxplus(x_T\boxplus b_T)$
by $D=-E+T$. Regrouping on $(D,T)$ once more gives
\[
 (x_D\boxplus r a_D)\boxplus(x_T\boxplus b_T)
 =W\boxplus r a_D .
\]
Since $T$ is independent of $E$, the left side of
\eqref{eq:vectorcut} therefore equals
\[
 [v,W\boxplus r a_D]=[v,W]+r[v,a_D]=[v,x_E].
\]
For the last equality use the product formula following
\eqref{eq:resind} on $(E,T)$, where the ray of
$x_T\boxplus b_T=tU(T)$ has zero invariant projection.
If $Z$ is the second argument in \eqref{eq:vectorcut}, we obtain
\[
 d(Z,v)^2=\|Z\|^2-\|x_E\|^2+d(x_E,v)^2 .
\]
This proves the projection assertion.
\end{proof}

\paragraph{Upper bound in the cyclic group.}
Return to cyclic addition. Choose independent uniform
$E,D_1,D_2,\ldots$ on disjoint finite blocks and set
\[
 X_i=Z_P(A,D_i)\boxplus tU(E+D_i),\qquad
 Y_i=B(A,D_i)\boxplus tU(E\mathbin{\dot+}D_i).
\]
Here $\dot+$ is addition in digit coordinates without carries.
\begin{lemma}[Removal of carries in the grading]
For\label{res:sitcarry} the independent uniform blocks above and any finite $m$ set
$\Xi_*=\Xi(E)\boxplus\boxplus_{i=1}^m\Xi(D_i)$, writing
$\Xi(L)=\boxplus_{j<N}U(L\bmod P^j)$.
Then
\[
 d_{\Xi_*}(X_i,Y_i)=0\qquad(1\le i\le m).
\]
\end{lemma}
\begin{proof}
At every depth $j$ the invertible shear identifies the partitions
\[
 (E+D_i,D_i)\bmod P^j\quad\text{and}\quad(E,D_i)\bmod P^j .
\]
Write $T_i=E+D_i$. Summing the full partitions at each
depth gives
$\Xi(E)\boxplus\Xi(D_i)=\Xi(T_i)\boxplus\Xi(D_i)$.
Put $X_i'=B(A,D_i)\boxplus tU(T_i)$. On the independent
blocks $D_i,T_i$ and the remaining $D_l$, the product identities
give
\[
 d(X_i\boxplus s\Xi_*,X_i'\boxplus s\Xi_*)
 =d\big(Z_P(A,D_i)\boxplus s\Xi(D_i),
                   B(A,D_i)\boxplus s\Xi(D_i)\big).
\]
The right side tends to zero by the proof of
Proposition~\ref{res:sabsMetric}, which extends
\eqref{eq:gradedres} to sums.
At digit $j$ the carry is a function
of the two lower initial segments.
After adding their full partition
the single observation of the sum digit can equally be taken
without the carry, since the two joint partitions coincide.

Indeed translate by $s\Xi_*$ with $s\ge t$.
The full
weight of the sum digit at $j$ is
$\gamma_j=t+s(N-1-j)\le s(N-j)$.
For every $l<j$ the weights of the sum digit and of the
$D_i$ digit are, respectively,
\[
 t+s(N-1-l),\qquad A_l(y)+s(N-1-l).
\]
Both are at least $s(N-j)\ge\gamma_j$.
Write $Z$
for their joint initial segment of depth $j$ and $u,u'$ for the
sum digit before and after removing the carry.

Separate
from the translated sum
\[
 \gamma_j U(Z)\boxplus\gamma_j U(u)
 =\gamma_j U(Z,u)=\gamma_j U(Z,u')
 =\gamma_j U(Z)\boxplus\gamma_j U(u').
\]
This uses all the weight on the altered digit, so the
remaining functions are unchanged.
Apply this one digit
at a time in order of decreasing $j$, restoring the
lower initial segment after each change.
At each intermediate stage the
hybrid sum digits together with the digits of $D_i$ are still
independent uniform coordinates.

The change is triangular with
diagonal one, and each joint initial segment generates the original
initial segment partition.
Thus at every stage the translated expression splits in
the digit cone of the current coordinates. Its unchanged
part depends only on the unaltered digits, which remain
independent of either choice $u,u'$ separately. This proves
\[
 X_i'\boxplus s\Xi_*=Y_i\boxplus s\Xi_*\qquad(s\ge t).
\]
The triangle inequality now gives the asserted zero distance.
\end{proof}

Write $\bar X_m,\bar Y_m$ for the minimizers of the average
squared distance to the respective lists.
\begin{lemma}[Comparison of the two means]
For\label{res:sitmeans} $X_i,Y_i$ as in Lemma~\ref{res:sitcarry} one has
\begin{equation}\label{eq:meancut}
 \|\bar X_m\|^2\le\|\bar Y_m\|^2.
\end{equation}
\end{lemma}
\begin{proof}
For a nonempty finite list put $F_z(v)=m^{-1}\sum_i d(z_i,v)^2$.
For $a\ge0$,
\[
 F_z(a\bar z)=\frac1m\sum_i\|z_i\|^2+a^2\|\bar z\|^2
             -\frac{2a}m\sum_i[z_i,\bar z].
\]
At the minimum $a=1$ this gives
$F_z(\bar z)=m^{-1}\sum_i\|z_i\|^2-\|\bar z\|^2$.
All $Y_i$ belong to the parallel set of one opposite pair
with positive direction $\Xi_*$.
Group by digit level, using the common
opposite for the full block of digits at each level.
Within
a level the two linear forms involve only that block and the
weight of $\Xi_*$ is constant there.

Indeed each summand is parallel to that level's full line
by Lemma~\ref{res:sabsFull} and to the other full lines by
independence. Apply Lemma~\ref{res:sabsTrans} with their
coefficients $N-1-j$. Translation by $s\Xi_*$ preserves
the minimum, since projection onto the common closed convex
parallel set decreases all distances and translation there
is an isometry onto itself. This also holds for $\Xi_*=0$.

Test the translated objective at $\bar X_m\boxplus s\Xi_*$.
With $\epsilon_i(s)=d(X_i\boxplus s\Xi_*,Y_i\boxplus s\Xi_*)$,
contraction gives
\[
 F_Y(\bar Y_m)\le\frac1m\sum_{i=1}^m
           \big(d(X_i,\bar X_m)+\epsilon_i(s)\big)^2
 \longrightarrow F_X(\bar X_m)
\]
by Lemma~\ref{res:sitcarry}. Finally
\[
 \|X_i\|^2=\sum_{j<N}\int A_j^2\dd\nu+t^2 N\log P=\|Y_i\|^2
\]
by \eqref{eq:digitpair} and independence. Substitution in
the two minimum values proves \eqref{eq:meancut}.
\end{proof}

\begin{lemma}[Projection by independent copies]
Let\label{res:sitcopies} $z_i$ be copies of a flag on $(E,D_i)$ obtained by
permuting disjoint independent blocks $D_i$ of the same law,
also disjoint from the block of $E$, while fixing $E$. Suppose each flag is fixed by permutations
preserving its pair of inputs. If $\bar z_m$ minimizes the mean
squared distance to $z_1,\ldots,z_m$, then $\bar z_m\to\Pi_E z_1$.
\end{lemma}
\begin{proof}
If $m\le n$, symmetry makes all first $n$ distances to
$\bar z_n$ equal. Hence the variance inequality gives
\[
 d(\bar z_m,\bar z_n)^2\le V_n-V_m,\qquad
 V_m=\frac1m\sum_{i\le m}d(z_i,\bar z_m)^2\le\|z_1\|^2.
\]
In particular $V_m$ converges and $(\bar z_m)_m$ is Cauchy.
Put $F_m(w)=m^{-1}\sum_{i\le m}d(z_i,w)^2$.
A finite pattern permutation $\pi$ fixing $E$ fixes
$(E,D_i)$ for all but finitely many $i$ and hence fixes
those $z_i$. Since $\|\bar z_m\|^2=\|z_1\|^2-V_m$, the
variance inequality gives
\[
 d(\pi\bar z_m,\bar z_m)^2
 \le F_m(\pi\bar z_m)-F_m(\bar z_m)=O_\pi(m^{-1}).
\]
Thus the limit $p$ is fixed over $E$. For every $w$ fixed
over $E$, the permutations exchanging copies give
\[
 d(z_1,w)^2=F_m(w)\ge V_m+d(w,\bar z_m)^2.
\]
Taking $w=p$, the difference $F_m(p)-V_m$ tends to zero
by the triangle inequality and the uniform norm bound.
Hence $d(z_1,w)^2\ge d(z_1,p)^2+d(w,p)^2$ on this cone,
which proves $p=\Pi_E z_1$.
\end{proof}
Apply Lemma~\ref{res:sitcopies} to both lists in
Lemma~\ref{res:sitmeans}. Passing to the limit in \eqref{eq:meancut}
and using Lemma~\ref{res:sitvector} gives
\[
 \|\Pi_E X_1\|\le\|B(C,E)\|=\|Z_P(C,E)\|.
\]

\paragraph{Attaining the bound.}
Write $q(L)=Z_P(C,L)$, $D=D_1$ and $X=X_1$. For an independent
uniform $L$ we have
\[
 q(L+E)\boxplus X=q(L-D)\boxplus X=q(L)\boxplus X .
\]
Since $E=(E+D)-D$, the two shears follow successively from
\[
 q\preceq tU,\qquad q\preceq Z_P(A,\cdot)
\]
and invariance under negation. In Lemma~\ref{res:intshear}
we may adjoin the other summand of $X$ by independent
regrouping, since $L-D$ is independent of $(E,D)$.

Here is the second test of \eqref{eq:sheartests} with
both inputs $(E,D)$ retained. Write
$V=q(L)\boxplus X=q(L+E)\boxplus X$. Since $L+E$ is
independent of $(E,D)$, we have
$[q(L+E),V]=\|q(E)\|^2$. Superadditivity and the shear
$q\preceq tU$ give
\[
 \begin{aligned}
 \|q(E)\|^2+[tU(L),V]
 &\le [q(L+E)\boxplus tU(L),V]\\
 &=[q(E)\boxplus tU(L),V]\\
 &=[q(E),X]+[tU(L),V].
 \end{aligned}
\]
For the last equality use $V=q(L)\boxplus X$ on the independent
blocks $L,(E,D)$. Both $q(E)$ and $V$ lie in the parallel
set of the full line on $L$. Cancellation and the projection
inequality on the cone fixed over $E$ give
\[
 \|q(E)\|^2\le[q(E),X]\le[q(E),\Pi_E X].
\]
Hence $d(q(E),\Pi_E X)^2\le\|\Pi_E X\|^2-\|q(E)\|^2\le0$.

\paragraph{Projection after subtraction of a full partition.}
The following pairing inequalities will control the negative part of a digit array.

\begin{lemma}[Pairings with a fixed test and an opposite partition]
Write\label{res:intpositive} $E$ for a tuple of independent uniform cyclic coordinates
and $X=Z(A,E)$ for the sum of their decreasing arrays. A test
$v$ fixed over any finite random variable satisfies
\begin{equation}\label{eq:fixedpos}
 [X,v]\ge0,\qquad [X,U_J^-]\ge-m(A)
\end{equation}
where $m(A)$ sums the function integrals over all coordinates
and $J$ is any full block, possibly moved.

The first inequality holds also for arbitrary nonnegative
arrays on the ordinary digits.
\end{lemma}
\begin{proof}
For an observation $V$ we require $\pi v=v$ whenever
$\pi V=V$. This includes permutations of the other
coordinates depending on the value of $V$. Support on
the coordinates of $V$ alone would not suffice.

For the first inequality refine the observation together with
$E$ to a uniform block $(E,H)$.
This is possible by enumerating
each fiber of $E$ on a common finite coordinate set.
For a fresh copy $D$ of $E$, put $L=E+D$.
Conditional on $(E,H)$, each of $L,D$ is uniform. Thus
\eqref{eq:resind} gives $[v,X(L)]=[v,X(D)]=0$. By
superadditivity and the self shear of $X$,
\[
 0\le[v,X(L)\boxplus X(D)]
   =[v,X(E)\boxplus X(D)]=[v,X(E)] .
\]
For the last equality, $X(D)$ lies on an independent
block, so its addition increases both the squared norm of
$X(E)$ and the squared distance from $X(E)$ to $v$ by
$\|X(D)\|^2$, as in \eqref{eq:sheartests}.

The same proof works for arbitrary nonnegative ordinary digit
arrays by digitwise addition. It also gives $[U(J),v]\ge0$
for any full block $J$ by making its pattern
set a cyclic group. The self shear in this case is just the
bijection $(x,y)\mapsto(x+y,y)$ of the full product.

For the second inequality enlarge $J$ in its own coordinates
to a full block $K$ determining $E$. If $J$ was moved by a
finite permutation, pull the observations back by that
permutation before choosing the enlargement.
Then
\[
 U_J^-=U(K\setminus J)\boxplus U_K^-,
 \qquad [X,U_K^-]=-[X,U(K)]=-m(A).
\]
The first identity cancels the independent factors.
For the second, split $K$ into $E$ and an independent
complement and use the full line on $K$. By superadditivity
and the first inequality,
\[
 [X,U_J^-]\ge[X,U(K\setminus J)]-m(A)\ge-m(A).
\]
\end{proof}

\begin{lemma}[Positive part of a residue array]
Let\label{res:intcut} $E,X,A$ be as in Lemma~\ref{res:intpositive}, with decreasing arrays.
For every full block $K$ determining $E$ we have
\begin{equation}\label{eq:positivecut}
 \Pi_K(X\boxplus eU_K^-)=Z((A-e)_+,E)=:X_+ \qquad(e\ge0).
\end{equation}
\end{lemma}
\begin{proof}
Write $\Xi$ for the joint initial segment grading, $B=B(A)$,
$B_+=B((A-e)_+)$ and $B_-=B((e-A)_+)$, on the ordinary
digits of $E$.
Include also the complementary uniform coordinate
of $K$ with zero input and positive part, and with weight $e$
times its full partition in $B_-$.

Write $D=D_\Xi$. On each cyclic coordinate the proof of
Proposition~\ref{res:sabsMetric} gives zero graded distance
between the array and its ordinary digits. Regrouping on the
independent coordinates and using \eqref{eq:grmetric} gives
$DX=DB$. On the ordinary digit cone, including the complementary
full direction, translation by $s\Xi$ adds the same digit
weights to both arguments and preserves distances. Hence $D$
is isometric there. The same holds on the full line of $K$,
since $\Xi$ lies in its parallel set by
Lemma~\ref{res:sabsFull}.

Thus $D$ preserves midpoints on the digit cone. The scalar
identity $a+(e-a)_+=(a-e)_++e$ gives
\[
 B\boxplus B_-=B_+\boxplus eU(K).
\]
For $v$ fixed over $K$, the two pairings of $v$ with the
opposite full flags sum to zero.

After grading, both pairings can only increase and their
sum is still at most zero by opposition. Hence both remain
unchanged. In particular $Dv$ and $DB_+$ lie in the parallel
set of the graded full line. By Lemma~\ref{res:intpositive}
and the same positivity for the complementary full partition,
$[DB_-,Dv]\ge[B_-,v]\ge0$. Superadditivity followed by
translation on the graded full line gives
\begin{align*}
 [X,v]-e[U(K),v]
 &\le [DB,Dv]+[DB_-,Dv]-e[DU(K),Dv]\\
 &\le [DB_+,Dv]\le\|X_+\|\|v\|.
\end{align*}
Put $Y=X\boxplus eU_K^-$. The left side equals $[Y,v]$ by
translation on the original full line. By \eqref{eq:digitpair},
summing over all digits and coordinates,
\[
 [Y,X_+]=\sum\int (A_i-e)(A_i-e)_+\dd\nu=\|X_+\|^2 .
\]
Consequently
\[
 d(Y,v)^2-d(Y,X_+)^2\ge(\|v\|-\|X_+\|)^2\ge0 .
\]
This proves \eqref{eq:positivecut} for every enlargement
and indexing of $K$.
\end{proof}

\paragraph{Independence of the block in a cutoff.}
To compare cutoffs of different observations we first pass to a common block.

\begin{lemma}[Independence of the ambient block]
For\label{res:intenlarge} a finite coordinate block $I$
and $x$ fixed over its full partition put
\[
 Y_I=x\boxplus eU_I^-,\qquad P_I=\Pi_I Y_I,\qquad e\ge0 .
\]
Then $P_I$ is unchanged on replacing $I$ by
$K=I\sqcup J$. The resulting map $\mathcal C_e:x\mapsto P_I$
is nonexpansive and commutes with pattern permutations.
\end{lemma}
\begin{proof}
For any flag $v$ fixed over $K$,
\begin{align*}
 [Y_K,v]&=[x,v]-e[U(K),v]\\
 &\le [x,v]+e[U_I^-,v]\le [Y_I,v].
\end{align*}
Here the equality uses the full line on $K$.
For the first
inequality use $U_I^-=U(J)\boxplus U_K^-$ and $[U(J),v]\ge0$.
The latter follows by the first argument of \eqref{eq:fixedpos}
with the index set of $J$ made into a cyclic group.

Its full partition has the self shear since the pair of observations
is unchanged up to bijective recoding.
For $v$ fixed over $I$
the two extremes are equal by the full line on $I$ and
$[U(J),v]=0$.

Apply this comparison first to $v=P_K$. Copy the $J$ coordinates of
$P_K$ onto disjoint fresh blocks, leaving $I$ fixed. By
Lemma~\ref{res:sitcopies} the means $p_m$ of these copies
$z_1,\ldots,z_m$ converge to $q=\Pi_I P_K$. The block
exchanges fix $x$ and $U_I^-$ separately, so
$[Y_I,z_i]=[Y_I,P_K]$. The variance inequality gives
\[
 d(Y_I,p_m)^2+\frac1m\sum_i\|z_i\|^2-\|p_m\|^2
 \le \frac1m\sum_i d(Y_I,z_i)^2 .
\]
Expanding yields $[Y_I,P_K]\le[Y_I,p_m]$. Pass to the limit
and use $\|q\|\le\|P_K\|$ and the projection inequality for
$P_I$ to obtain
\[
 \|P_K\|^2\le[Y_I,P_K]\le[Y_I,q]\le[P_I,q]
 \le\|P_I\|\,\|P_K\| .
\]

Hence $\|P_K\|\le\|P_I\|$. Conversely
\[
 [P_K,P_I]\ge[Y_K,P_I]=[Y_I,P_I]=\|P_I\|^2,\qquad
 d(P_K,P_I)^2\le\|P_K\|^2-\|P_I\|^2\le0 .
\]

Denote the common value by $\mathcal C_e x$. Taking a common
enlargement for $x,x'$ gives
\begin{equation}\label{eq:cutcontract}
 d(\mathcal C_e x,\mathcal C_e x')\le d(x,x')
\end{equation}
by contraction of addition and projection.
The operation commutes
with pattern permutations.
Indeed take a block containing the
coordinates of the permutation and the original block.
Permuting the indices
of its full pattern preserves the opposite path and conjugates
the stabilizer to itself.
\end{proof}

Hence the definition works also
with a transported block and its transported opposite.
In particular \eqref{eq:positivecut} computes $\mathcal C_e$
on a residue array even when its coordinates are realized
on a different block from the one used to approximate it.

\subsection{Projection before and after reduction}\label{sec:simproj}\label{part:175}
To make the construction in Section~\ref{sec:layers} equivariant,
we approximate $\Pi_Vy$ and the projections $\Pi_V\bar y$ by
a single rational flag and its reductions. A bar denotes
reduction at the chosen place above $P$.

Use the finite set of split primes of Section~\ref{sec:transfer},
with one place above each prime and
$\sum_P\omega_P=1$, $0\le\omega_P\le(\log P)/\Lambda$.
Write $d=[M:\Q]$.
Take the height constant $\lambda\ge\max(100,d)$.
Let $D\ge\max(100,\lambda)$ and assume
\[
 R,B,J\le D,\quad J\in\N,\quad J\ge1,\quad
 D^{-1}\le\delta\le1,\quad 0<\sigma\le1,\quad D^{140}\le\Lambda .
\]
Let $y$ be a centered rational flag of radius $R$ and height
at most $B$, and let $V$ be an observation determined by finitely
many coordinates of the pattern space.
There is a centered rational flag $u$ such that
\begin{align}
 R(u)&\le R+\delta,\quad
 \operatorname{ht}(u)\le B+400\lambda J(R+1)\log D,\nonumber\\
 d(u,\Pi_V y)&\le\delta+2R/\sqrt J,\label{eq:bothproj}\\
 d(\bar u,\Pi_V\bar y)&\le\delta+2R/\sqrt{J\sigma}
 \quad\text{outside weight }\delta+\sigma.\nonumber
\end{align}
At every good prime the same approximation works for all
targets $z$ in the residue model. Indeed let $i$ be its
equivariant isometric inclusion, with closed convex image $C$,
and let $p_C$ be nearest point projection. For
$w=\Pi_V(iz)$, equivariance makes $p_Cw$ fixed, and
\[
 d(iz,w)\le d(iz,p_Cw)\le d(iz,w).
\]
Uniqueness gives $w=p_Cw\in C$. Minimizing over the fixed
points of $C$ now gives $w=i\Pi_Vz$. Thus
\[
 d(\bar u,i\Pi_V z)
 \le d(\bar u,\Pi_V\bar y)+d(\bar y,iz).
\]
The exceptional set in \eqref{eq:bothproj} is independent of $z$.

\paragraph{Retaining selected residue terms.}
We first prove the version of \eqref{gridshift} needed here.
\begin{lemma}[Degree with residue pairings]
Use\label{res:sitdeg} the unshifted height, and choose its constant
$\lambda\ge\max(96,d)$. At a finite set of unramified places
choose arbitrary centered residue flags $z_v$ of weight
oscillation at most one. For an admissible rational step $A$
put
\[
 F_v(A)=[\one_{\overline A_v},z_v],\qquad
 \chi(A)=\deg_M A+\sum_v\frac{\log p_v}d F_v(A),
\]
where $p_v$ is the rational prime below $v$. For admissible $A,B$,
\[
 \chi(A)+\chi(B)\le\chi(A+B)+\chi(A\cap B)+4.
\]
\end{lemma}
\begin{proof}
Write $S=\bar A_v,T=\bar B_v$, $J=\overline{A+B}_v$,
$K=\overline{A\cap B}_v$. Then $S+T\subset J$ and
$K\subset S\cap T$, and both losses are the same number
$\epsilon_v=r(J)-r(S+T)$ by modularity.

For every step $Z$
of $z_v$,
\begin{align*}
 r(S\cap Z)+r(T\cap Z)
 &\le r((S+T)\cap Z)+r(S\cap T\cap Z)\\
 &\le r(J\cap Z)+r(K\cap Z)+\epsilon_v .
\end{align*}
Integrate between the extreme weights. Modularity cancels
the bottom terms, so the loss for $F_v$ is at most $\epsilon_v$.
For $t=[I\ I]$ the reduced image of $A\oplus B$ is $S+T$,
while the reduction of its image is $J$. Let $e$ denote
restriction of scalars. The first-layer bound preceding
\eqref{placebound} and the global degree calculation in
Section~\ref{sec:mergegrid} give
\[
 \begin{aligned}
 \sum_v\frac{\log p_v}{d}\epsilon_v
 &\le\sum_v\frac{\log p_v}{d}D_v(t,A\oplus B)
 \le d^{-1}D(t,eA\oplus eB)\\
 &\le\deg_M(A+B)+\deg_M(A\cap B)-\deg_M A-\deg_M B+4 .
 \end{aligned}
\]
Adding the degree terms proves the claim.
In particular no simultaneous lifting of the tests
$z_v$ to rational flags is required.
\end{proof}

For grid flags $v_1,v_2$ of radius $r_*$ and common spacing
$0<\delta_0\le r_*$ put $C=v_1\boxplus v_2$. Since the tests
are centered, $\chi(0)=\chi(\mathcal V)=0$ and
\[
 -\int_{\R}\chi(v_a)\,\dd a
 =\operatorname{ht}(v)-\sum_w\frac{\log p_w}d[\bar v_w,z_w]
 \qquad(v=v_1,v_2,C).
\]
Indeed integrating the indicators of the reduced steps
recovers the weights up to a common constant.
In the merge of Lemma~\ref{res:smmerge} let $L=2^q$ be
the least power of two at least $2\lfloor r_*/\delta_0\rfloor$.
Each of the at most $L(q+1)$ comparisons decreases the sum
of $\chi$ by at most four by Lemma~\ref{res:sitdeg}. Since
$4\delta_0 L(q+1)\le96r_*\log(2r_*/\delta_0)$ as in
Section~\ref{sec:mergegrid}, integration yields
\begin{align}
 \operatorname{ht}(C)
 &+\sum_w\frac{\log p_w}d
 \left([\bar v_{1,w},z_w]+[\bar v_{2,w},z_w]
                    -[\bar C_w,z_w]\right)\notag\\
 &\le\operatorname{ht}(v_1)+\operatorname{ht}(v_2)
       +96r_*\log(2r_*/\delta_0).\label{eq:retainres}
\end{align}
At each chosen place write $x=\bar v_{1,w}$,
$y=\bar v_{2,w}$, $B=x\boxplus y$. Take $z_w=B^\circ/(4r_*)$,
of oscillation at most one because both inputs have radius
$\le r_*$. Since $[x,B]+[y,B]=\|B\|^2$ and
$m(B)=m(x)+m(y)$, the retained difference equals
\[
 [x,z_w]+[y,z_w]-[\bar C_w,z_w]
 =\frac{\|B^\circ\|^2-[\bar C_w^\circ,B^\circ]}{4r_*}.
\]

\paragraph{Two rational summands.}
\begin{lemma}[Simultaneous approximation of a sum]
For\label{res:sitsum} parameters $H\ge100$, $H^{-1}\le h\le1$, $\Lambda\ge H^{10}$,
let $x,y$ be centered rational flags with respective radii
$r,r'$ and heights $b,b'$, all at most $H$, and take
$\max\{100,d\}\le\lambda\le H$.
There exists a centered rational flag $u$ with
\[
 \begin{gathered}
 R(u)\le r+r'+h,\qquad
 \operatorname{ht}(u)\le b+b'+10\lambda(r+r'+1)\log H,\\
 d(u,x\boxplus y)\le h,\qquad
 d(\bar u,\bar x\boxplus\bar y)\le h
 \quad\text{outside weight }h .
 \end{gathered}
\]
\end{lemma}
\begin{proof}
Round $x,y$ to spacing $h/40$ by
\eqref{rounding}, giving $v,w$.

Put $r_*=\max(r,r')+h/20$ and $u=(v\boxplus w)^\circ$.
The centered sum $u$ has radius at most
$r+r'+h$ and is within $h$ of $x\boxplus y$.
Indeed each
rounding contributes at most $h/20$, and
$|m(v)+m(w)|\le h/10$ since $m(x)=m(y)=0$.

To see the simultaneous local conclusion, let $A_P,B_P$ denote
the centered versions of $\overline{v\boxplus w}$ and
$\bar v\boxplus\bar w$, respectively, and put
\[
 f_P=\frac{\|B_P\|^2-[A_P,B_P]}{4r_*}.
\]
Equation \eqref{eq:retainres} at spacing $h/40$ gives
\[
 \operatorname{ht}(v\boxplus w)+
 \frac1d\sum_P f_P\log P\le
 b+b'+\lambda r_*\log(80r_*/h)=:B_*.
\]
Only one place is used above each $P$. The two sums have the
same mean before centering. By the two-flag norm formula
and preservation of each individual norm,
\begin{align*}
 \|B_P\|^2-\|A_P\|^2
 &=2\big([\bar v,\bar w]-[v,w]\big)\\
 &=d(v,w)^2-d(\bar v,\bar w)^2\ge0 .
\end{align*}
The last inequality uses contraction under reduction. Thus
\[
 8r_* f_P=d(A_P,B_P)^2+\|B_P\|^2-\|A_P\|^2\ge0.
\]
Now $80r_*/h\le80H^2+4\le H^3$, so
$B_*\le 2H+6H^2\log H\le8H^3$.
By nonnegativity of height and $\omega_P\le(\log P)/\Lambda$,
\[
 \sum_{P:\, f_P\ge h^2/(32r_*)}\omega_P
 \le \frac{32d r_*B_*}{h^2\Lambda}
 \le\frac{512}{H^3}\le h ,
\]
since $d\le H$, $r_*\le2H$, $h\ge H^{-1}$ and $\Lambda\ge H^{10}$.
On the rest the reduction error is at most $h/2$ before
allowing for rounding and centering. The latter contribute at most
$h/5$ together, by contraction. Thus the centered approximant
has error at most $h$ in both comparisons and height
$\le b+b'+10\lambda(r+r'+1)\log H$.
\end{proof}

For the comparison of distances alone the two original means
may be arbitrary. The averaging over offsets in \eqref{rounding}
still gives the same height and distance bounds on $v,w$.
The two sums defining $A_P,B_P$ have the same mean before
centering, so their difference of squared norms is unchanged.
In particular, outside the same exceptional set,
\[
 \begin{aligned}
 0&\le d(v,w)^2-d(\bar v,\bar w)^2
       =\|B_P\|^2-\|A_P\|^2\le h^2/4,\\
 d(x,y)&\le d(v,w)+h/10
 \le d(\bar x,\bar y)+h/2+2h/10 .
 \end{aligned}
\]
Here we have used preservation of each norm and contraction
under reduction. If the sum itself is needed with its mean,
keep $v\boxplus w$ without centering. Its distance from
$x\boxplus y$ is at most $h/10$, and the distance between
its reduction and $\bar v\boxplus\bar w$ equals $d(A_P,B_P)$.

\paragraph{Approximating an ordered average.}
\begin{lemma}[Approximation of successive means]
Under\label{res:sitorder} the hypotheses of \eqref{eq:bothproj},
choose $J$ translates $y_i$ of $y$ by pattern permutations.
For the successive geodesic means put
\[
 S_1=y_1,\qquad S_j=S_{j-1}\boxplus y_j,\qquad
 M_j=S_j/j=(1-1/j)M_{j-1}\boxplus j^{-1}y_j\quad(j\ge2),
\]
with $M_1=y_1$. Let $M_{J,P}$ be the corresponding mean
of the reductions in the same order. There exists a centered
rational flag $u$ satisfying the radius and height bounds
of \eqref{eq:bothproj} and
\[
 d(u,M_J)\le\delta/4,\qquad d(\bar u,M_{J,P})\le\delta/4
 \quad\text{outside weight }\delta/4.
\]
\end{lemma}
\begin{proof}
At each addition in $S_j$ apply Lemma~\ref{res:sitsum} with
\[
 H=D^{14},\qquad h=\delta/(4J).
\]
Let $u_1=y_1$. Each $y_j$ has the same radius and height
as $y$ by invariance under pattern permutations. For $j\ge2$
let $u_j$ approximate $u_{j-1}\boxplus y_j$, and set
$S_{1,P}=\bar y_1$, $S_{j,P}=S_{j-1,P}\boxplus\bar y_j$.
Outside the exceptional set for this addition,
\[
 \begin{aligned}
 d(u_j,S_j)&\le h+d(u_{j-1},S_{j-1}),\\
 d(\bar u_j,S_{j,P})&\le h+d(\bar u_{j-1},S_{j-1,P}).
 \end{aligned}
\]
The first bound holds everywhere. For a common bound $e_j$
on both distances outside weight $w_j$ this gives
\[
 e_j\le e_{j-1}+h,\qquad w_j\le w_{j-1}+h,\qquad
 e_1=w_1=0 .
\]
In particular both errors and the exceptional weight are at most
$(j-1)h$, with the parentheses unchanged.

The running radius
is at most $jR+jh$, and the height at most
\[
 jB+140\lambda j(JR+2)\log D.
\]
Indeed the radii entering each addition sum to at most $JR+1$,
and $10\log H=140\log D$. Since $J,R,B,\lambda\le D$,
\[
 jR+jh\le D^2+1,\qquad
 jB+140\lambda j(JR+2)\log D
 \le D^2+140D^2(D^2+2)\log D<H .
\]
Also $h\ge 1/(4D^2)\ge H^{-1}$ and $\Lambda\ge H^{10}$.
Set $u=u_J/J$. By homogeneity,
\[
 \begin{aligned}
 R(u)&\le R+h,\\
 \operatorname{ht}(u)&\le B+140\lambda(JR+2)\log D
 \le B+400\lambda J(R+1)\log D .
 \end{aligned}
\]
Each distance error is at most $(J-1)h/J\le\delta/4$, and the
exceptional weight is at most $(J-1)h\le\delta/4$.
\end{proof}

\paragraph{Choosing one list of translates.}
\begin{proposition}[Simultaneous approximation of projections]
For\label{res:sitproj} the flag $y$, observation $V$ and parameters specified
at the start of this subsection, a single centered rational
flag $u$ satisfies all the bounds in \eqref{eq:bothproj}.
\end{proposition}
\begin{proof}
For a finite block $I$ containing the coordinates of $V$
let $G_I$ be the group of pattern permutations supported on
$I$ and preserving $V$. These finite groups exhaust the
stabilizer as $I$ increases. Put $C_I=\operatorname{Fix}(G_I)$
and $y_I=\Pi_{C_I}y$. For $I\subseteq I'$,
\[
C_{I'}\subseteq C_I,\qquad
 d(y_I,y_{I'})^2\le d(y,y_{I'})^2-d(y,y_I)^2,\qquad
 d(y,y_{I'})\le d(y,\Pi_Vy).
\]
The increasing squared distances $d(y,y_I)^2$ are bounded.
The projection inequality above therefore makes $(y_I)$
Cauchy. Its limit belongs to $\bigcap_I C_I$ and minimizes
the distance there, hence is $\Pi_Vy$. The same holds for
each $\bar y_P$. Since the prime set is finite, take the union
of the finitely many blocks beyond which the respective errors
are at most $\delta/4$. Use its group for every comparison.

For a uniform translate $Y$ under this group, the unique minimizer
$z$ of $w\mapsto\mathbb E d(w,Y)^2$ is fixed by the group.
On the fixed cone this function is the squared distance to the
original point. Hence $z$ is its projection. Existence, uniqueness
and the variance inequality
\[
 \mathbb E d(w,Y)^2\ge d(w,z)^2+\mathbb E d(z,Y)^2
\]
follow from \cite[Propositions~4.3 and~4.4]{sturm}.
Indeed, writing $F(w)=\mathbb E d(w,Y)^2$, the CAT$(0)$
inequality gives
\[
 F(w_t)\le(1-t)F(z)+tF(w)-t(1-t)d(z,w)^2
\]
at parameter $t$ on the segment from $z$ to $w$.
At $t=1/2$ the same inequality for two members of a minimizing
sequence shows it is Cauchy. Completeness and continuity give
a unique minimizer. Now use $F(z)\le F(w_t)$, divide by
$t>0$ and let $t\downarrow0$.

Draw $J$ permutations independently and uniformly from this
finite group. Use the same list in all models. For any one
orbit put $V_0=\mathbb E d(Y,z)^2\le\mathbb E d(Y,0)^2\le R^2$.
The next translate has law $Y$ independently of the previous
ones.
Conditionally on $M_{j-1}=w$, convexity of squared distance along
the geodesic from $w$ to the next translate gives
\[
 \begin{aligned}
 j^2\mathbb E\big(d(M_j,z)^2\mid M_{j-1}=w\big)
 &\le j(j-1)d(w,z)^2+jV_0-(j-1)\mathbb E d(w,Y)^2\\
 &\le (j-1)^2d(w,z)^2+V_0 .
 \end{aligned}
\]
The last inequality uses the variance inequality. Taking expectations
and summing from $j=2$ to $J$ gives
$J^2\mathbb E d(M_J,z)^2\le JV_0$, since $M_1$ has the law of $Y$.
Apply this bound separately in each model. Write $z_P$
for the finite group projection of $\bar y_P$. Equivariance gives
$\overline{\gamma y}_P=\gamma\bar y_P$ and norm preservation
gives $\|\bar y_P\|=\|y\|\le R$. Consequently
\[
 \mathbb E\left(d(M_J,z)^2+
       \sum_P\omega_P d(M_{J,P},z_P)^2\right)
 \le (1+\sum_P\omega_P)R^2/J=2R^2/J .
\]
Fix one list for which the expression in parentheses is at most
$2R^2/J$. Here $M_{J,P}$ is formed after reduction of each
summand. Commutation of reduction with the means is not assumed.

For $R>0$ the weighted second moment gives
\[
 \sum_{P:\,d(M_{J,P},z_P)>2R/\sqrt{J\sigma}}\omega_P
 \le \frac{J\sigma}{4R^2}\frac{2R^2}{J}=\frac{\sigma}{2}.
\]
For $R=0$ all these distances vanish. Apply Lemma~\ref{res:sitorder}
to this fixed list. Outside weight $\sigma/2+\delta/4$ we have
\[
 \begin{aligned}
 d(u,\Pi_Vy)&\le\delta/4+\sqrt{2}R/\sqrt J+\delta/4,\\
 d(\bar u,\Pi_V\bar y)&\le\delta/4+2R/\sqrt{J\sigma}+\delta/4 .
 \end{aligned}
\]
The first estimate holds unconditionally. These bounds imply
\eqref{eq:bothproj}.
\end{proof}

\paragraph{Projection with no residue conditions.}
When only the rational approximation in \eqref{eq:bothproj}
is needed over $\Q$, the restriction $D^{140}\le\Lambda$
may be dropped.
Indeed choose the group as above for $y$
alone.
Some list then gives
$d(M_J,\Pi_Vy)\le\delta/4+R/\sqrt J$.

Put $h=\delta/4$. For $0\le u<h$ replace each weight $a$ of
$y$ by $h\lfloor(a+u)/h\rfloor$, obtaining $y^{(u)}$. Then
\[
 |h\lfloor(a+u)/h\rfloor-a|\le h,\qquad
 y^{(u)}_{jh}=y_{jh-u}\quad(j\in\Z).
\]
Consequently
\[
 \frac1h\int_0^h\operatorname{ht}(y^{(u)})\dd u
 =-\sum_{j\in\Z}\int_0^h\deg_\Q y_{jh-u}\dd u
 =\operatorname{ht}(y).
\]
Fix $u$ with $\operatorname{ht}(y^{(u)})\le B$.
Use the translates by the chosen permutations of this one
rounded flag.
Before dividing by $J$, the partial sums have
radius at most $J(R+1)$.
Thus \eqref{eq:arithbox}, summed
over the $J-1$ additions and divided by $J$, gives height
at most
\[
 B+96J(R+1)\log(8J(R+1)/\delta)
 \le B+384J(R+1)\log D .
\]
Indeed the common spacing $h$ persists under each addition,
and $8J(R+1)/\delta\le 8D^2(D+1)\le D^4$.

The normalized sum has distance at most $\delta/4$ from
$M_J$ by contraction, and centering preserves this bound
since $M_J$ is centered. Its radius after centering is at
most $R+\delta/2$, using the error in the mean as well.
This gives all the global bounds claimed.

\paragraph{Continuity in the input.}
The shear estimate also controls changes of the residue in a coupling.

\begin{lemma}[Dependence on a uniform residue]
Let\label{res:intcontinuity} $E,E'$ be uniform modulo $P^N$ with arbitrary joint law.
For $x(E)=Z_P(A,E)$ with a decreasing array $0\le A_i\le1$, one has
\[
 d(x(E),x(E'))\le4\sqrt{\operatorname{Ent}(E-E')}.
\]
If $\Pr(E\ne E')\le t\le1/2$, then
$\operatorname{Ent}(E-E')\le3t^{3/4}+tN\log P$.
\end{lemma}
\begin{proof}
Take a fresh uniform residue $L$ independent of $(E,E')$
and set $C=E-L$, $C'=E'-L$. Conditional on $(E,E')$,
each of $C,C'$ is uniform. Also $(L,C)$ and $(L,C')$ are
uniform pairs, by conditioning on $L$. Apply
Lemma~\ref{res:intshear} with $a=0$, $m=1$ and the constant
array $H_i=1$ for $i<N$. Since $A_i\le H_i$,
\[
 x(E)\boxplus U(C)=x(L)\boxplus U(C),\qquad
 x(E')\boxplus U(C')=x(L)\boxplus U(C').
\]
The flags $x(E),x(E')$ have zero invariant projection by
Proposition~\ref{res:sabsMetric}, as does the full flag
$U(C)$ obtained from the constant array. Since $C$ is
independent of $(E,E')$, place $C$ and this pair on disjoint
blocks by matching fibres. The first equality follows from
Lemma~\ref{res:absind} and \eqref{eq:disjointmetric}.
For the inequality insert
$x(L)\boxplus U(C')=x(E')\boxplus U(C')$ and use contraction.
\begin{align*}
 d(x(E),x(E'))
 &=d(x(E)\boxplus U(C),x(E')\boxplus U(C))\\
 &=d(x(L)\boxplus U(C),x(E')\boxplus U(C))\\
 &\le 2d(U(C),U(C'))\le4\sqrt{\operatorname{Ent}(E-E')}.
\end{align*}
Indeed $(C,C')$ refines both observations. For $B=C,C'$ the
distance formula for nested partitions gives
\[
 d(U(C,C'),U(B))^2
 =\operatorname{Ent}(C,C')-\operatorname{Ent}(B)
 \le\operatorname{Ent}(E-E'),
\]
since $C-C'=E-E'$. Apply the triangle inequality through
$U(C,C')$.

For $\alpha=\Pr(E\ne E')\le t\le1/2$,
\[
 \operatorname{Ent}(E-E')\le
 -\alpha\log\alpha-(1-\alpha)\log(1-\alpha)+\alpha N\log P
 \le3t^{3/4}+tN\log P .
\]
Indeed, for $0<\alpha\le1/2$,
\[
 -\alpha\log\alpha\le(4/\mathrm e)\alpha^{3/4},\qquad
 -(1-\alpha)\log(1-\alpha)\le\alpha .
\]
At $\alpha=0$ use continuity.
\end{proof}

\subsection{From rectangles to the residue approximation}\label{sec:layers}\label{part:176}
We prove the approximation of Section~\ref{part:169} by
decomposing each decreasing array into rectangles as in
\eqref{rectsum}. Section~\ref{sec:simproj} allows us to choose
the approximants equivariantly on the same input.

A rectangle has the form
\[
 A(i,y)=\one_{i<j}\one_{(l,u]}(y),\qquad 0\le j\le N .
\]
Temporarily write $T$ for its precision parameter. Assume
$T\ge\max(100,\lambda,N)$,
$0.96b<l<u<1.09b$, and for a sufficiently large fixed exponent $C$,
\[
 T^C\le b,\qquad b^C\le\min(Y_0,\Lambda),\qquad
 (2Y_0)^N b^C\le q\le e^T,\qquad \zeta\le T^{-C}.
\]
We use the following bound from Section~\ref{sec:rectangles}.
For some fixed $a_1$ put
\[
 T_1=100T^2,\qquad S=T_1^{a_1+5},\qquad G_1=(uS)^{50}.
\]

For each uniform box input $X$ there is a centered rational
filtration $y$ of radius at most $S^3$, height $\le B=uT_1^{a_1}$,
and nonnegative errors $f_P$ with
$\sum_P\omega_P f_P\le T_1^{-1}$ in the residue comparison
of Section~\ref{sec:transfer}, at coupling tolerance $S^{-20}$.
For $j=0$ take zero. For $j>0$ the size conditions include
\[
 T_1^{a_1}\le S,\quad (Su/l)^{a_1}\le l,\quad
 (uS)^{a_1}\le\min(Y_0,\Lambda),\quad G_1^{1000}\le\Lambda .
\]
Indeed $u/l<2$, $S$ is a fixed power of $T$ up to a constant
and $b\ge T^C$. For $C$ sufficiently large we have
\[
 (2S)^{a_1}\le0.96b,\qquad
 (1.09bS)^{\max(a_1,50000)}\le b^C,\qquad
 4S^{20}\le b^C.
\]
As $N\ge j\ge1$, we also have
\[
 N\log(2Y_0)\le\log q\le T,\qquad
 d\log q\le S,\qquad \log G_1\le S,\qquad
 4P^NS^{20}\le q .
\]

\paragraph{Making the choice equivariant.}
A pointwise existence result for $y$ does not yet supply an
equivariant function of $X$. Let $V=\tau\widetilde X$ and
$\Pi_V$ denote projection onto the cone fixed by the stabilizer
of $V$. Proposition~\ref{res:sitproj} with size $G_1^2$,
$J=\lceil S^{20}\rceil$, $\delta=\sigma=S^{-9}/2$, gives a rational
$y_1$ with
\begin{align*}
 R(y_1)&\le S^3+\delta,\qquad
 \operatorname{ht}(y_1)\le B+400\lambda J(S^3+1)\log(G_1^2)\le B+S^{30},\\
 \operatorname{dist}(y_1,\Pi_V y)&\le\delta+2S^3/\sqrt J\le S^{-1}.
\end{align*}
Indeed $S^3,B,J,\delta^{-1}\le G_1^2$ and
$(G_1^2)^{140}\le G_1^{1000}\le\Lambda$. The increase in
height is $\ll S^{25}$ since $\lambda,\log G_1\le S$ and
$J\le2S^{20}$. There is one exceptional set
of weight $\le\delta+\sigma=S^{-9}$ outside which for
every compatible $E$ we have
\[
 d(\bar y_{1,P},\Pi_V Z_P(A,E))
 \le f_P+\delta+\frac{2S^3}{\sqrt{J\sigma}}
 \le f_P+\tfrac12 S^{-9}+2\sqrt2\,S^{-5/2}.
\]
The set is chosen before $E$, since projection contracts
the distance from $\bar y_P$ to each target.

The bound in Lemma~\ref{res:intcontinuity} for two uniform
residues disagreeing with probability $\le t\le1/2$ is
\[
 \operatorname{dist}(Z_P(A,E),Z_P(A,E'))
 \le4\Delta(t,N\log P),\qquad
 \Delta(t,H)=\sqrt{3t^{3/4}+tH}
\]
for layers bounded by one.
For a permutation $\gamma$ fixing $V$ put $Z=Z_P(A,E)$.
As $E$ and $\gamma E$ each disagree with $\rho_P(V)$ on
a set of probability at most $S^{-20}$,
\[
 d(Z,\gamma Z)\le4\Delta(2S^{-20},S)\le S^{-4}.
\]
Let $C$ be the closed convex hull of this orbit. Projection
of $\Pi_V Z$ onto $C$ is fixed by the stabilizer, and its
distance to $Z\in C$ is at most $d(Z,\Pi_V Z)$. Uniqueness
of the nearest fixed point gives $\Pi_V Z\in C$. Since the
closed ball about $Z$ of radius $S^{-4}$ is convex,
$d(Z,\Pi_V Z)\le S^{-4}$.

On good primes the extra error is at most
$\tfrac12 S^{-9}+2\sqrt2\,S^{-5/2}+S^{-4}\le S^{-2}$.
On the exceptional set use
$\|\bar y_{1,P}\|+\|Z_P(A,E)\|\le S^3+1+\sqrt{N\log P}
\le S^3+1+S^2$ by \eqref{eq:digitpair}.
The resulting bounds $f'_P$ satisfy
\[
 \sum_P\omega_P f'_P
 \le T_1^{-1}+S^{-2}+(S^3+1+S^2)S^{-9}
 \le e_1:=T_1^{-1}+S^{-1}.
\]
Also $d(y_1,\Pi_V y_1)\le d(y_1,\Pi_V y)\le S^{-1}$.

Put $z=\Pi_V y_1$.
The stabilizer of $X$ fixes $z$.
Choose a prime with $f'_P\le e_1$ by averaging. This prime
need only serve to estimate the invariant projection.
For the single component of \eqref{splitbox}, choose an integral basis element
whose image under $\rho_P\circ\tau$ is a unit modulo $P$.
Such an element exists since $1$ is an integral linear combination
of the basis elements. Condition on all other coordinates.
On the complete periods of length $P^N$ in the chosen coordinate
the reduction is uniform. Use a fresh uniform residue on the
remainder, of probability at most $P^N/q\le S^{-20}/4$.
Its target has invariant projection zero, also in the
ambient reduction.

Indeed nearest projection to the closed
convex space of path flags commutes with permutations and
cannot increase distance to the target, as explained after
\eqref{eq:resind}.
Thus the closest ambient invariant flag
is already in that space.

Write $w=\Pi y_1$. Minimizing
$\|y_1\|^2-2r[w,y_1]+r^2\|w\|^2$ over $r\ge0$ at $r=1$
gives $[w,y_1]=\|w\|^2$. Reduction preserves both norms
and contracts distance. Since $\bar w$ is invariant and the
projection of the target is zero, minimizing along the ray
of $\bar w$ gives $[\bar w,Z_P(A,E)]\le0$.
Hence
\[
 \|w\|^2=[w,y_1]\le[\bar w,\bar y_1]
 \le[\bar w,Z_P(A,E)]+e_1\|w\|\le e_1\|w\|.
\]
Thus $\|w\|\le e_1$, including $w=0$. By contraction,
\[
 \|\Pi z\|\le\|w\|+d(z,y_1)\le e_1+S^{-1},
\]
where $\Pi$ projects onto the full invariant cone.
Removing this component
by \eqref{eq:perpsplit}
leaves a filtration $z_0$ fixed by the stabilizer, at distance at most
$e_1+2/S$ from $y_1$.

Perform the preceding construction for a fixed uniform box
observation $X_0$. For each other uniform observation $X$ on the
same box, choose one pattern permutation $\gamma_X$ with
$X=\gamma_X X_0$ by matching fibers on a common finite refinement.
Use this same $\gamma=\gamma_X$ for every rectangle and every
conjugate, since $\tau\widetilde X=\gamma(\tau\widetilde X_0)$.
Define
\[
 Y(X)=\gamma z_0,\qquad F(X)=\gamma y_1 .
\]
The first definition is independent of $\gamma$, since $z_0$
is fixed by the stabilizer of $X_0$. For the rational
approximant $F(X)$ any one such $\gamma$ suffices. If $E$ is
compatible with $X$, then $\gamma^{-1}E$ is compatible with $X_0$,
since the mismatch probabilities are equal. Equivariance of
reduction and of $Z_P$ gives
\[
 d(\overline{Y(X)}_P,Z_P(A,E))
 =d(\bar z_{0,P},Z_P(A,\gamma^{-1}E)).
\]
Thus the exceptional primes for this rectangle can be chosen
independently of $X$ and of the compatible residue.

Discard the primes with $f'_P>\sqrt{e_1}$, of weight at most
$\sqrt{e_1}$. On every remaining prime contraction under
reduction gives
\[
 d(\bar z_{0,P},Z_P(A,E))
 \le e_1+2/S+\sqrt{e_1}
\]
for each compatible $E$ at $X_0$, hence the same bound
after transport. If the tolerance is increased to $T^{-4}$,
compare with a residue at tolerance $S^{-20}$ obtained from
full periods. The two residues differ with probability at most
$2T^{-4}$. Since $N\log P\le T$, the resulting bound is
\[
 e_1+2/S+\sqrt{e_1}+4\Delta(2T^{-4},T)
 =\frac{1}{10T}+O(T^{-3/2})\le T^{-1}
\]
for large $T$, without enlarging the exceptional set.
This proves the rectangle assertion
in the range used here, with radius $T^C$
and height $bT^C$ after enlarging $C$.

\paragraph{Summing on the same input.}
Return to the grid $y_i=He^{i\eta}$, $0\le i\le K$. For a layer
array $A(j,y)$ decreasing in $j$, constant on these cells, zero
off them and at indices $\ge N$, we have the exact identity
\begin{equation}\label{rectsum}
 A(m,y)=\sum_{i<K,\ j<N}
 (A(j,y_{i+1})-A(j+1,y_{i+1}))\one_{m<j+1}\one_{(y_i,y_{i+1}]}(y).
\end{equation}
Indeed only one cell contributes, and the sum telescopes.
All coefficients lie in $[0,1]$. For the short blocks we have
$e^\eta<1.09$.

Apply the rectangle assertion with $b=y_i$,
$T=T_2=\mathcal T^{c+3}$, increasing $c'$ in the scale choice to
cover all powers below. We can do this before $x$ is chosen.
The rectangle bounds are
\[
 R_0=T_2^C,\qquad B_0=H\mathcal T R_0,\qquad
 e_0=T_2^{-1},\qquad \text{coupling tolerance }T_2^{-4}.
\]
Here $q$ dominates $(2Y_0)^N(H\mathcal T)^C$ by the logarithmic
comparison above. Each summand in \eqref{rectsum} uses the same $T_2$
as precision parameter and the same box observation.

Set $L=KN+1\le2\mathcal T^2$, $S_0=L(R_0+2)$,
$\epsilon_1=\mathcal T^{-c}/10$, and
\[
 B_*=LB_0+\lambda L S_0\log(2S_0/e_0),\qquad
 K_0=\epsilon_1^2/(8S_0L^2).
\]
Scale the rational approximants by the coefficients of
\eqref{rectsum} and round them to spacing $e_0$ as in
\eqref{rounding}. For a coefficient $\alpha\in[0,1]$ and its
rounded term $v_\alpha$, the comparison before reduction is
\[
 d(v_\alpha,\alpha z_0)
 \le d(v_\alpha,\alpha y_1)+\alpha d(y_1,z_0)
 \le 2e_0+e_1+2/S\le3e_0,
\]
where $e_1,S$ are taken at $T=T_2$.
Fix any binary order of addition, using the
same order for the exact and the rounded terms. For a partial
sum $v$ of $l$ rounded terms, induction gives
\[
 R(v)\le l(R_0+2),\qquad
 \operatorname{ht}(v)\le lB_0+(l-1)\lambda S_0\log(2S_0/e_0).
\]
Indeed each addition preserves the grid, adds at most the
sum of the radii and contributes at most
$\lambda S_0\log(2S_0/e_0)$ beyond the two heights by
\eqref{eq:retainres}. The mean is the sum of the rounding
errors in the means. Centering once at the end therefore
contributes at most $2Le_0$ in distance and gives radius
at most $2S_0$.

Reduction need not commute with these additions. Write $v,w$
for the current two inputs, $C=v\boxplus w$, and put
\[
 A_P=\bar C_P,\quad B_P=\bar v_P\boxplus\bar w_P,\qquad
 D_P=\frac{\|B_P\|^2-[A_P,B_P]}{4S_0}.
\]
The means agree, so centering both terms leaves the numerator
unchanged. As in Lemma~\ref{res:sitsum},
$\|A_P\|\le\|B_P\|$ and $d(A_P,B_P)^2\le8S_0D_P$.
Apply \eqref{eq:retainres} with $B_P^\circ/(4S_0)$ at the
chosen place over each $P$. The partial height bounds give
\[
 \sum_P\frac{\log P}{d}D_P
 \le\operatorname{ht}(v)+\operatorname{ht}(w)
       +\lambda S_0\log(2S_0/e_0)-\operatorname{ht}(C)\le B_* .
\]
Write $D_{P,j}$ for this defect at addition $j$.
Each intermediate sum occurs once with each sign, so for
the final uncentered sum $v_*$ and $m\le L$ terms,
\[
 \frac1d\sum_P\log P\sum_j D_{P,j}
 \le mB_0+(m-1)\lambda S_0\log(2S_0/e_0)
       -\operatorname{ht}(v_*)\le B_* .
\]
Using $\omega_P\le\log P/\Lambda$ gives
\[
 \sum_P\omega_P\sum_j D_{P,j}\le dB_*/\Lambda .
\]
Thus the primes with some $D_{P,j}>K_0$ have weight at most
\[
 \frac{dB_*}{K_0\Lambda}
 \le\frac{8d S_0L^3B_*}{\epsilon_1^2\Lambda}\le\epsilon_1 .
\]

For the last inequality use $\Lambda\ge(H\mathcal T)^{c'}$ and
\[
 c'\ge8(c+3)+4C(c+3)+40,\quad
 S_0\le6\mathcal T^2 R_0,\quad B_*\ll_C H\mathcal T^6 R_0
\]
for large $\mathcal T$. More explicitly,
\[
 8dS_0L^3 B_*\epsilon_1^{-3}
 \ll_C dH\mathcal T^{14+3c+2C(c+3)}\le\Lambda .
\]
At each addition, if the two discrepancies between the
reduced grid sums and their prescribed residue sums are
$\delta_1,\delta_2$, the new discrepancy is at most
\[
 \delta_1+\delta_2+\sqrt{8S_0D_P}
\]
by contraction in each variable. Hence on the remaining
primes the addition errors total at most
$(L-1)\sqrt{8S_0K_0}\le\epsilon_1$ for any fixed parentheses.
For a common residue the layer realizations add with their
coefficients by Proposition~\ref{res:sabsMetric}. To see the
errors separately, write $Y$ for the exact sum and $F$ for
the centered rounded sum. By contraction and the bound for
the final centering,
\[
 d(Y,F)\le3Le_0+2Le_0.
\]
Discard the exceptional sets for the rectangles, of total
weight at most $Le_0$, and the set for the additions. Each
rounded term after reduction is within $4e_0$ of its residue
target by contraction and the rectangle estimate. Thus
\[
 d(\bar F_P,Z_P(A,E))\le4Le_0+\epsilon_1+2Le_0,\qquad
 d(\bar Y_P,\bar F_P)\le5Le_0 .
\]
This gives, in particular, the bounds
\[
 30Le_0+\epsilon_1\quad\text{in distance},\qquad
 Le_0+\epsilon_1\quad\text{in exceptional weight}.
\]
All rounding offsets and the order of addition may be chosen
at $X_0$. Transport the rounded summands by $\gamma_X$. At
every addition this transports $v,w,C$ and their reductions,
since permutation commutes with rounding, addition and reduction.
Thus each $D_P$ is unchanged, and the same exceptional set
works for every $X$. This also holds for the exact flags,
whose sum uses the same order as the rational sum.
The stabilizer of the input fixes
each exact flag, and Proposition~\ref{res:sflsplit} gives zero invariant
projection at every addition. On the residue side
Proposition~\ref{res:sabsMetric} identifies their target sum
with $Z_P(A,E)$ for one common residue $E$.
Such an $E$ exists even at tolerance $T_2^{-4}$, since the period
construction of Section~\ref{part:169} gives
$d(2Y_0)^N/q\le T_2^{-4}$ by $q\ge (2Y_0)^N(H\mathcal T)^C$ and $H\ge T_2^C$.
For every other uniform residue compatible at tolerance
$\tau_0=\mathcal T^{-4c-4}$ the probability of disagreement
with this $E$ is at most $2\tau_0$. Applying
Lemma~\ref{res:intcontinuity} once to the whole array contributes at most
\[
 4\Delta(2\tau_0,\mathcal T)=o(\mathcal T^{-c}).
\]
Since $Le_0\le2\mathcal T^{-c-1}$, both final errors are
at most $\mathcal T^{-c}$. The radius and height bounds
are $2S_0$ and $B_*$ respectively. At the scales of
Section~\ref{part:168}, they are at most
$(H\mathcal T)^{c_+}\le G_0$ by the displayed bound on $c'$.
This proves the layer estimate.

\paragraph{A uniform radius bound.}
We prove the conversion from an estimate for one coupling to
a bound for all couplings.
Put $\tau=S^{-20}$, $S\ge100$.
\begin{lemma}[Gaussian comparison for uniform digits]
At\label{res:intgauss} a fixed prime take $L\le S$ residue coordinates, one for
each pair $(i,\sigma)$ in Section~\ref{sec:transfer}. Assume
\[
 n\log P\le S,\qquad
 0\le A_{\ell,n-1}\le\cdots\le A_{\ell,0}\le M_0\le S
 \quad(1\le\ell\le L),
\]
with measurable entries. The tuple is uniform on
$(\Z/P^n\Z)^L$, with arbitrary dependence on the box
observations. For the joint target $Z$, independence of
the $Ln$ digits and \eqref{eq:digitpair} give
\[
 \|Z\|^2
 =\sum_{\ell=1}^L\sum_{i=0}^{n-1}
   \int_1^P A_{\ell,i}(y)^2\,\frac{\dd y}{y}
 \le M_0^2Ln\log P\le S^4 .
\]
More precisely, let $G$ be standard normal and set
$\sigma_0=M_0\sqrt{Ln\log P}$. For every convex
nonnegative function $\varphi$,
\begin{equation}\label{eq:budgettail}
 \int\varphi\,\dd\mu_Z\le\mathbb E\varphi(\sigma_0G)
 \le\mathbb E\varphi(S^2G).
\end{equation}
\end{lemma}
\begin{proof}
Here and below convex functions in this comparison are finite
on the real line.

First pass to the ordinary digit array by
the joint initial segment grading. Write $Z_\ell$ for the flag
on entry $\ell$, $X_\ell$ for its ordinary digit flag,
$\Xi_\ell$ for its partial sum, and $X,\Xi$ for the respective
sums of $X_\ell,\Xi_\ell$ over the entries. For every $\ell$
\[
 d_\Xi(Z_\ell,X_\ell)=d_{\Xi_\ell}(Z_\ell,X_\ell)=0 .
\]
Indeed the sum of the other initial segments is a zero-projection
flag on disjoint coordinates.
By the rectangle identity after
\eqref{eq:resind} it can be separated from the translation
by $t\Xi_\ell$ and cancelled isometrically.

The second equality is the extension of \eqref{eq:gradedres}
to sums of initial segments in Proposition~\ref{res:sabsMetric}.
For a set $I$ of entries write $Z_I,X_I$ for the corresponding
sums. If $j\notin I$, independence gives
\[
 [Z_I,Z_j]=[X_I,X_j]=0
\]
by \eqref{eq:resind}. Thus the midpoint argument following
\eqref{eq:gradedres} gives
\[
 d_\Xi(Z_I,X_I)=0\ \Longrightarrow\
 d_\Xi(Z_{I\cup\{j\}},X_{I\cup\{j\}})=0 .
\]
Induction gives $d_\Xi(Z,X)=0$.

Translation is contractive, so \eqref{eq:grmetric} gives
\[
 d(D_\Xi Z,D_\Xi X)=
 \lim_{t\to\infty}d(Z\boxplus t\Xi,X\boxplus t\Xi)
 =d_\Xi(Z,X)=0 .
\]
Grading preserves each step rank, whence $\mu_Z=\mu_X$.

Write $Y$ for the digit flag of the entrywise complementary
array $M_0-A$. No monotonicity of the latter is required in
digit coordinates. Then
\[
 X\boxplus Y=M_0 U(\text{all digits}),\qquad
 [\one_{X_a},Y]\ge0 .
\]

Write $E$ for the tuple of digits, $D$ for an independent copy,
and $u=\one_{X_a}$. Addition in $E+D$ is coordinatewise modulo $P$.
The shear identity on each digit and independence across digits give
\[
 Y(E+D)\boxplus Y(D)=Y(E)\boxplus Y(D).
\]
Both $E+D$ and $D$ are independent of $E$. As in the proof of
\eqref{eq:sheartests}, superadditivity and the product formula yield
\[
 0=[u,Y(E+D)]+[u,Y(D)]\le [u,Y(E)\boxplus Y(D)]=[u,Y(E)] .
\]
In the joint weight law $(x,y)$ this is
$\mathbb E\one_{x\ge a}y\ge0$. Thus
\[
 \mathbb E(x-a)_+
 \le\mathbb E\one_{x\ge a}(x+y-a)\le\mathbb E(x+y-a)_+ .
\]
Both means vanish. The full partition is uniform on $P^{Ln}$
points, so the observation law gives
\[
 x+y\sim N(0,\sigma_0^2),\qquad \sigma_0^2=M_0^2Ln\log P .
\]
For an independent standard normal $G'$ we have
\[
 x+y+\sqrt{S^4-\sigma_0^2}\,G'\ \sim\ N(0,S^4).
\]
Conditional Jensen therefore gives the second comparison
for $(u-a)_+$. Both comparisons extend by linearity to
\[
 \varphi(u)=b+cu+\sum_j c_j(u-a_j)_+,\qquad c_j\ge0 .
\]
For general $\varphi$ choose one supporting line at each rational
point. The maxima of zero and the first $m$ lines in an enumeration
increase to $\varphi$, since the slopes are locally bounded and
$\varphi$ is continuous. Apply monotone convergence in \eqref{eq:budgettail}.
\end{proof}

For unequal depths $n_\ell$ the same
proof uses the $\sum_\ell n_\ell$ digits present, giving
$\sigma_0^2=M_0^2\sum_\ell n_\ell\log P$.
In particular
this first comparison does not depend on the choice of $S$.

More precisely, apply Proposition~\ref{res:absnormal} to
the ordinary digit flag $X$ above. Its entries are the
bounded nonnegative $A_{\ell,i}$ on independent digits,
and $\mu_Z=\mu_X$ gives $\|X\|=\|Z\|$. Thus
\[
 \mu_Z=\operatorname{Law}(\|Z\|G),\qquad
 \int x^{2r}\dd\mu_Z(x)=
 \frac{(2r)!}{2^r r!}\|Z\|^{2r}\quad(r\ge1).
\]
Thus one may also use
$\|Z\|$ in place of $\sigma_0$ in the first comparison
of \eqref{eq:budgettail}.

Suppose a centered rational flag $y$ of height at most $B$
and numbers $f_P\ge0$ satisfy, for one coupling per prime
with mismatch at most $4\tau$ per entry,
\[
 d(\bar y_P,Z)\le f_P+S^{-2}\quad\text{outside weight }S^{-9},
 \qquad \sum_P\omega_P f_P\le e .
\]
Clip its weights at $\pm S^3/2$ and recenter. This preserves
admissibility and does not increase height, since the step
degrees are nonpositive and the extreme degrees vanish.
The radius is now at most $S^3$. Clipping commutes with
reduction and contracts distances by the joint law.

For $C(u)=\max(-S^3/2,\min(u,S^3/2))$, the squared distance
$d(Z,C(Z))^2=\int (|u|-S^3/2)_+^2\,\dd\mu_Z(u)$ is at most
\[
 S^4\mathbb E[G^2\one_{|G|>S/2}]
 \le S^4 e^{-S^2/16}\mathbb E[G^2e^{G^2/4}]
 =2^{3/2}S^4e^{-S^2/16}
\]
by \eqref{eq:budgettail}, since the squared excess is convex.
Hence $d(Z,C(Z))\le S^{-3}$.
Indeed on each good prime the triangle inequality gives
\[
 d(C(\bar y_P),Z)\le d(\bar y_P,Z)+d(C(Z),Z).
\]
Subtracting the mean of $C(\bar y_P)$ decreases the squared
distance to $Z$ by the square of that mean, since $Z$ is centered.
The original and any compatible tuple disagree in each entry
with probability at most $4\tau+\tau$. Applying the continuity
estimate of Section~\ref{sec:simproj} to the arrays divided by
$M_0$ gives an error at most
\[
 4LM_0\Delta(5\tau,S)\le4S^2\Delta(5\tau,S),\qquad
 \Delta(5\tau,S)^2=3(5\tau)^{3/4}+5\tau S\le16S^{-15}.
\]
For $M_0=0$ the error is zero. On the exceptional set use
$S^3+S^2$. The total increase is bounded by
\[
 S^{-2}+S^{-3}+4S^2\Delta(5\tau,S)+(S^3+S^2)S^{-9}
 \le S^{-1}.
\]
Thus the new bound is $(B,e+S^{-1})$.

\paragraph{Deleting an independent entry.}
Let $V$ be the full box observation of the entries to be retained.
At each prime first choose one compatible tuple of retained
residues using the retained boxes and fresh independent
coordinates. Use separate coordinates for the deleted boxes
and their residues. Thus the latter are independent of $V$
and the retained residues. This choice is only for the
projection estimate. The radius bound above will then give
the estimate for every compatible retained tuple.
Put $m=P^n$.
For a single conjugate, some integral basis element maps to a unit
modulo $m$, since their integral span contains $1$. Condition on the
other coefficients. In that coordinate every complete period of
length $m$ gives the uniform law, and the remaining interval has
probability at most $m/q_\alpha\le\tau/4$ if
$q_\alpha\ge4mS^{20}$.

For all conjugates take complete periods in every coordinate.
The splitting isomorphism modulo $m$ sends the resulting uniform
coefficient tuple to the uniform tuple of conjugate residues.
The discarded probability is at most
$d m/q_\alpha\le S^{-79}$ for $q_\alpha\ge mS^{80}$ and $d\le S$.
In either case use a fresh uniform tuple on the discarded event.

The stabilizer of $V$ moves the retained target $X$ by at most
$\epsilon=4S^2\Delta(2\tau,S)$. For the combined target
$Z=X\boxplus Y$ we have
\[
 d(\Pi_V Z,X)\le 2\epsilon .
\]
Indeed replace $X$ by $X'=\Pi_V X$ with error $\epsilon$.
We claim $\Pi_V(X'\boxplus Y)=X'$.
Work in the residue
lattice generated by the paths.
Projection there agrees
with projection in the ambient lattice by the equivariant
inclusion following \eqref{eq:resind}.

For any $z$ fixed
over $V$, the three flags $X',z,X'\boxplus z$ are supported
on the retained block.
The discarded function $Y$ has zero
invariant projection and is supported on an independent
block.
Thus by \eqref{eq:resind}
\[
 [Y,X'\boxplus z]=0=[Y,X']+[Y,z].
\]
Cycle the three vertices in the equality case of the
midpoint inequality, as in Lemma~\ref{lem:orth}. This gives
$[z,X'\boxplus Y]=[z,X']+[z,Y]=[z,X']$ and hence
\[
 d(X'\boxplus Y,z)^2=\|Y\|^2+d(X',z)^2.
\]
The minimum is attained at $X'$. This proves the claim
without any assertion on the invariant projection of $X'$.
Contraction and $d(X',X)\le\epsilon$ give the stated bound.

Use \eqref{eq:bothproj} with $D=G^2$, $J=\lceil S^{22}\rceil$,
$\delta=\sigma=S^{-9}/4$, where $S^{50}\le G$, $\log G\le S$,
$G^{1000}\le\Lambda$, $\lambda\le S$ and $B\le4G$.
The height increase is at most
$400\lambda J(S^3+1)\log(G^2)\ll S^{27}\le S^{30}$.
If $f_P$ is the original error, contraction gives
\[
 d(\Pi_V\bar y_P,X)
 \le d(\bar y_P,Z)+d(\Pi_V Z,X)\le f_P+2\epsilon .
\]
The local increase outside weight $S^{-9}$ is therefore at most
\[
 2\epsilon+\delta+2S^3/\sqrt{J\sigma}\le S^{-2}.
\]
Applying the radius bound gives $(B+S^{30},e+S^{-1})$.

\paragraph{The remaining operations on bounds.}
Retain $G,\lambda,\Lambda$ as above. For two terms on the
same tuple, each of height at most $4G$ and radius at most
$S^3$, with sum of functions bounded by $S$, apply
Lemma~\ref{res:sitsum} with $H=G^2$, $h=S^{-10}$.
Indeed $4G,S^3,h^{-1}\le G^2$ and $G^{20}\le\Lambda$.
The residue targets
add exactly by \eqref{eq:digitpair}.

The height increase over
the sum of the heights is at most $S^{30}$, the exceptional
weight and extra error at most $S^{-10}$ each.
The radius
bound therefore contributes $S^{-1}$ over the sum of the errors.

Scaling by $v\ge0$ multiplies height and errors by $v$ and
contributes at most $S^{-1}$ more when the resulting functions
are still bounded by $S$.
A zero tail may be removed without additional error whenever
each compatible tuple at the shorter depth extends to a compatible
tuple at the original depth. Indeed the nonzero terms depend only
on the shorter residue by \eqref{eq:resflag}.

If direct extension of a given coupling is
inconvenient, reduce one compatible tuple at the original
depth and apply continuity, with error at most $S^{-1}$.
Conversely extension by zero simply reduces any compatible
input to the shorter depth.

These operations also apply to prime-dependent functions.
Indeed the clipping tail and the change of coupling are
bounded separately at each prime by the same radius, depth
and layer bounds.
The projection in the deletion depends
only on the retained boxes.

In \eqref{spliteq} the two new
functions are computed at that prime, while the operations
on the word flag use only the sides and the common threshold.
Thus in each case the same rational construction works
throughout the prime set.

For \eqref{splitcost}, deleting the smaller boxes retains
the cap and deleting the larger boxes retains the positive
part. Either operation adds $(2S^{30},2/S)$ to the original bound.

For the cap take
\[
 q'_\alpha=\lfloor q_\alpha/S^{20}\rfloor\ge4P^n S^{20}
 \qquad\text{if }q_\alpha\ge8P^n S^{40}
\]
at every prime. For all conjugates the additional condition
$q_\alpha\ge8P^n S^{100}$ suffices for $q'_\alpha\ge P^n S^{80}$.
At threshold zero the positive part simply decreases the box size.

\subsection{Construction of the rectangles}\label{sec:rectangles}\label{part:177}
We construct the rectangle of Section~\ref{sec:layers}
by iterating the same recurrence with three choices of
boundary data. The first separates the digits, and the
other two impose the endpoints $l,u$.
Section~\ref{sec:step} realizes each iteration arithmetically.
The same recurrence gives the fourth power in Section~\ref{sec:profiles}.

For $t>0$, $\lambda\ge t$ put
\[
 g(y)=\left(2\min(1,y/t)-2y/\lambda-1\right)_+ .
\]
Write $h_i^{(r)}(g,e)$ for the result of $r$ steps of
\[
 h_i\longmapsto\frac12\left[
 \left(\frac{h_{i-1}+h_i}{2}-e\right)_+
 +\left(\frac{h_i+h_{i+1}}{2}-e\right)_+\right],
 \quad h_{-1}=h_0+g,\quad i\ge0,
\]
starting at zero. All entries are nonnegative, nonincreasing in
$i$, and vanish for $i\ge r$ by induction. Put $R=T_1$ and
\[
 D=(4j+2)^3,\quad \delta=\frac1{12R^3},\quad
 b_0=\lceil300DR^3\rceil,\quad e=\frac1{2b_0},\quad
 w_i=h_i^{(D)}(1,0).
\]
The update preserves order. Changing every $h_i$ by at
most $\eta$ changes $h_{-1}$ by at most $\eta$ as well,
so each average changes by at most $\eta$. The positive
part is $1$-Lipschitz, hence inserting the subtraction
changes the $r$-th iterate by at most $re$ by induction.
For $g=1,e=0$ only the boundary average can increase
the maximum, by at most $1/4$ after the final averaging.
Since $De\le1/(600R^3)=\delta/50$, homogeneity at $e=0$ gives
\begin{equation}\label{stepbound}
 gw_i-\delta/50\le gw_i-De\le h_i^{(D)}(g,e)
 \le gw_i,\qquad 0\le w_i\le D/4 .
\end{equation}

\paragraph{Separation of successive digits.}
To isolate the first $j$ digits we need a lower bound on the successive differences.

\begin{lemma}[Separation of adjacent digits]
For\label{res:intwalk} $j\ge1$, $D=(4j+2)^3$ and $w_i=h_i^{(D)}(1,0)$,
one has $w_i-w_{i+1}\ge1/2$ for $0\le i<j$.
\end{lemma}
\begin{proof}
Put $d_i^{(r)}=h_i^{(r)}(1,0)-h_{i+1}^{(r)}(1,0)$ for $i\ge-1$.
The boundary condition gives $d_{-1}^{(r)}=1$. At $e=0$ both
averages are nonnegative, so subtraction at successive indices gives
\[
 d_i^{(r+1)}=\tfrac14(d_{i-1}^{(r)}+2d_i^{(r)}+d_{i+1}^{(r)}),
 \quad d_{-1}^{(r)}=1,\qquad d_i^{(0)}=0\quad(i\ge0).
\]
Thus $d_i^{(D)}$ is the probability of hitting zero by time $D$
from $i+1$ for the walk with step probabilities $1/4,1/2,1/4$
at $-1,0,1$. Write $p_D(a)=4^{-D}\binom{2D}{D+a}$ for its
displacement law, by writing a step as the sum of two independent
fair Bernoulli variables minus one. For $v\ge1$, reflecting
the path up to its first visit to zero bijects the paths from $k$
to $v$ visiting zero with all paths from $-k$ to $v$, preserving
their probabilities. Thus the survival probability from $k=i+1$ is
\[
 \sum_{v\ge1}(p_D(v-k)-p_D(v+k))
 \le 2k p_D(0)\le 2j/\sqrt{D+1}<1/2 .
\]
Indeed the difference of the sums is
$\sum_{a=1-k}^{k}p_D(a)$ and the largest coefficient is at
$a=0$. For the central coefficient use $p_0(0)=1$ and
\[
 \frac{p_{D+1}(0)}{p_D(0)}=\frac{2D+1}{2D+2}
 \le\sqrt{\frac{D+1}{D+2}} .
\]
After squaring, the last inequality follows from
$4(D+1)^3-(2D+1)^2(D+2)=3D+2\ge0$. Thus
$p_D(0)\le(D+1)^{-1/2}$ by induction. Since $D+1>16j^2$,
we obtain $d_i^{(D)}=w_i-w_{i+1}\ge1/2$.
\end{proof}

\paragraph{Three choices of boundary data.}
Set $s=R^{24}$ and $m_0=\lceil s^c\rceil$, where $c$ is the
exponent of the iteration estimate. For the first two choices take
\[
 \lambda_H=8Du,\quad \lambda_U=2u,\qquad
 k_\nu=m_0\lceil\lambda_\nu/l\rceil,\quad
 t_\nu=\lambda_\nu/k_\nu\le l\quad(\nu=H,U).
\]

For the third put
\[
 k_L=8m_0\lceil u/l\rceil+1,\quad t_L=2l(1-1/k_L),
 \quad \lambda_L=k_Lt_L .
\]
Then $2l(1/t_L-1/\lambda_L)=1$ and $\lambda_L\ge8u$.
Denote the corresponding outputs by $H,U,L$ and write $[z]=\min(1,z_+)$.
Form
\[
 F_i(y)=\left([4(H_i-w_j)]+[20U_i/\delta]+[20L_i/\delta]-2\right)_+ .
\]
\begin{lemma}[Approximation of a rectangle]
For\label{res:sitstrip} the three boundary data above,
\[
 \one_{i<j}\one_{[l(1+\delta),u(1-\delta)]}(y)
 \le F_i(y)\le\one_{i<j}\one_{(l,u)}(y).
\]
\end{lemma}
\begin{proof}
For $i\ge j$, $H_i\le w_j$. For $y\ge u$ the upper function
vanishes and for $y\le l$ the lower one vanishes. Consequently
$0\le F_i\le\one_{i<j}\one_{(l,u)}$. On
$[l(1+\delta),u(1-\delta)]$ the respective inputs satisfy
\[
 g_H\ge1-1/(4D),\qquad g_U\ge\delta,\qquad g_L\ge\delta .
\]

For the last bound use $y/l-1$ before $t_L$ and $1-2y/\lambda_L$
afterwards. For $i<j$, Lemma~\ref{res:intwalk} and \eqref{stepbound} give
\[
 H_i-w_j\ge\tfrac12-\tfrac1{16}-\delta/50>\tfrac14,
 \qquad \min(U_i,L_i)\ge\delta(1/2-1/50).
\]
Hence $F_i=1$ there for $i<j$.
\end{proof}
By Lemma~\ref{res:sitstrip} the error is supported on two strips
of total logarithmic
length at most $\log(1+\delta)-\log(1-\delta)\le3\delta$, even
if they overlap. For the rectangle $A$ this gives
\begin{equation}\label{strips}
 \sum_{i<j}\int_0^\infty|F_i(y)-A(i,y)|^2\frac{\dd y}{y}\le3j\delta .
\end{equation}

\paragraph{Heights and errors.}
Take
\[
 a_1=3000(c+1)^2+60000,\qquad n'=2b_0+5,\quad a=\lceil s\rceil,
 \quad q_0=\max(q,8(2Y_0)^{n'})a^{20},\quad q_1=q_0a^{40}.
\]
Use the iteration at scale $s$ and height limit
$G'=(us^{c+20})^3$. Since $j\le R$,
\[
 D\le R^5,\qquad n'\le600DR^3+7\le R^{10},\qquad
 \log q_1\le\log q+\log 8+n'\log(2Y_0)+60\log a\le R^{12}.
\]
Also $\log u\le T+\log(1.09)$, whence
$\log G'=3\log u+3(c+20)\log s\le R^2$
for large $R$ and $s^{50}\le G'$.
For each of the three choices,
\[
 s^c\le k\le40(u/l)s^{c+1},\qquad
 t\ge l/(4s^c),\qquad \lambda\le us^{c+2}.
\]
Indeed $m_0\le2s^c$ and $\lceil x\rceil\le2x$ for
$x\ge1$. For the third choice use
$\lambda_L=16lm_0\lceil u/l\rceil$.
Write $v_0=u/l$. To include the longer intervals used in
Section~\ref{sec:kernel} we keep the ratio in the estimate.
Since $ks\le v_0s^{c+3}$,
\[
 4s^c(ks)^c\le4v_0^cs^{c+c(c+3)}
 \le(Sv_0)^{a_1}\le l,\qquad
 \lambda^c\le(uS)^{a_1},\qquad G'\le G_1 .
\]
Thus $(ks)^c\le t$, $\lambda^c\le Y_0$ and $(G')^{1000}\le\Lambda$
by the size hypotheses of Section~\ref{sec:layers}, enlarging $C$
there. Apply \eqref{eq:iterwindow}--\eqref{eq:itercost} of
Section~\ref{sec:step}. The support and size conditions
are verified there, and the final estimate of that section
bounds the height by $D\lambda R^{12}(R^2)^c$.
Thus we have common bounds at depth $n'$ and side $q_1$
for all three choices
\[
 B'=D(us^{c+2})R^{12}(R^2)^c,\qquad e'=10D/s .
\]

By Section~\ref{sec:layers}, at scale $s$ either truncation $z\mapsto(z-\theta)_+$
or $z\mapsto\min(z,\theta)$ adds at most $(2s^{30},2/s)$.
For the first, decrease the box size by a factor
at least $s^{20}$.

Scaling by $v$ sends $(B,e)$ to $(vB,ve+1/s)$.
Put $q_*=q_0a^{20}$. Then
\[
 q_1\ge q_*s^{20},\qquad q_*\ge q_0s^{20},\qquad
 q_0\ge\max(q,8P^{n'})s^{20}.
\]
Take the positive part after subtracting $w_j$ from $H$,
passing from $q_1$ to $q_*$. Multiply by four and truncate
at one on $q_*$. For $U,L$ multiply by $20/\delta$ and
truncate at one on $q_1$, then decrease to $q_*$ by taking
the positive part at threshold zero. In both uses of the cap
the starting side is at least $8P^{n'}s^{40}$. Only one
conjugate is used. The entropy on any single box is at most
$d\log q_1\le s$, as required for \eqref{splitcost}.
The three resulting bounds
on $q_*$ are respectively
\[
 \begin{aligned}
 &(4B'+10s^{30},\ 4e'+11/s),\\
 &((20/\delta)B'+4s^{30},\ (20/\delta)e'+5/s)
       \quad\text{twice}.
 \end{aligned}
\]
Add on $q_*$, subtract two and take the positive part on $q_0$.
Restrict to depth $j$ using the support property, then decrease
to side $q$, where $q\ge4P^j s^{20}$ by the original size bound.
At these steps all untruncated functions are bounded by
$20D/(4\delta)\le s$.

The three summands contribute $18s^{30}$ and $21/s$ in
addition to the multiples of $B',e'$. The two additions and
two positive parts contribute at most $6s^{30}$ and $6/s$.
To remove the zero tail at side $q_0$, take a compatible
uniform residue at depth $n'$ by complete periods in one
basis coordinate as in Section~\ref{sec:layers}. The remainder has
probability at most $P^{n'}/q_0\le s^{-20}/8$. Its reduction
to depth $j$ differs from any prescribed compatible uniform
residue there with probability at most $2s^{-20}$.
Since $F_i=0$ for $i\ge j$, the target depends only on the
first $j$ digits. Lemma~\ref{res:intcontinuity} therefore gives
an additional error at most
$4\Delta(2s^{-20},j\log P)\le1/s$.
All intermediate heights lie below $G'$ and the errors below
one, since
\[
 B'\le uR^{26c+65},\quad
 4+40/\delta\le 500R^3,\quad e'\le10R^{-19},\quad
 G'=u^3R^{72c+1440}.
\]
Using \eqref{strips} and the digit norm formula for the
replacement by $A$, then extending by zero to depth $N$, gives
\begin{align*}
 B_{\rm tot}&\le (4+40/\delta)B'+40s^{30}\le uR^{a_1},\\
 e_{\rm tot}&\le (4+40/\delta)e'+40/s+\sqrt{3j\delta}\le R^{-1}.
\end{align*}
Indeed $j\le R$ gives $\sqrt{3j\delta}\le1/(2R)$, while
\[
 (4+40/\delta)e'+40/s\le 5000R^{-16}+40R^{-24}\le 1/(2R).
\]
Finally $s\le S$ implies $s^3\le S^3$ and $S^{-20}\le s^{-20}$,
so the very same flag and errors apply at scale $S$. This proves the
rectangle assertion.

\subsection{Arithmetic realization of a step}\label{sec:step}\label{part:178}
We realize the recurrence of Section~\ref{sec:rectangles}
over the ground field. We first compare two lifts of one
residue class, then bound the height accumulated over $D$ steps.

Put $Y=Y_0$, $n=n'$ and retain $s,G',q_1$ from
Section~\ref{sec:rectangles}. Denote the field constant of
Section~\ref{sec:layers} by $\kappa$ and put $\lambda=kt$.
In applications of the projection and addition estimates of
Section~\ref{sec:simproj}, their fixed constant is bounded by
$\kappa$, independently of the dilation $kt$.
Set
\[
 Q=Y\max(q_1,(2Y)^{n+6})\lceil s^{20}\rceil,\qquad
 \sigma=(2d\log Q+2)^{1/2}.
\]
For the rectangles, $\log(2Y)\le R$, $d\le R$,
$\log q_1\le R^{12}$ and $n\le R^{10}$. Hence
\[
 \begin{aligned}
 d\log Q&\le R\big(R+\max\{R^{12},(R^{10}+6)R\}
                         +20\log s+\log2\big)\\
         &\ll R^{13}=o(s),\qquad s=R^{24}.
 \end{aligned}
\]
Thus $q_1s^{20}\le Q$, $d\log Q\le s/2$ and $\sigma\le s$.

\paragraph{Parameters for reuse of the iteration.}
Here is a sufficient range, including the two applications
in Sections~\ref{sec:kernel}--\ref{split:resdegrees}. Take the data of
Lemma~\ref{thinprimes}, with $\kappa$ enlarged to dominate
the field constants, $c\ge300d+45$, $s$ sufficiently large,
$\kappa^{10}\le s$, and
\begin{equation}\label{eq:iterwindow}
 \begin{gathered}
 b_0,D\in\Z_{\ge1},\qquad e=1/(2b_0),\qquad n=2b_0+5,\qquad
 1\le D\le s/10,\\
 k\in\N,\quad k\ge s^c,\quad t\ge(ks)^c,\quad
 \lambda=kt,\quad Y\ge\lambda^c,\quad\zeta\le s^{-300},\\
 4(2Y)^n s^{20}\le q_1,\qquad d\log Q\le s/2,\qquad
 \max(s^{50},\lambda)\le G'\le \exp(s),\qquad
 (G')^{1000}\le\Lambda .
 \end{gathered}
\end{equation}
For the iterates in Section~\ref{sec:rectangles} assume
\[
 0\le h_i^{(j)}(g,e)\le s-1,\qquad
 h_i^{(j)}(g,e)=0\ \ (i\ge b_0),\qquad 0\le j\le D .
\]
Define
\[
 \rho=40\sigma(1+\log(\sigma(G')^2))+4,\qquad
 C_*=s^{30}+4\kappa\lambda\rho^2\log(2Y^2).
\]
Provided $D(C_*+s^{30})+3s^{30}\le G'$, a bound
on side $q_1$ for $h^{(D)}(g,e)$ is
\begin{equation}\label{eq:itercost}
 \left(D(C_*+s^{30})+3s^{30},\ (4D+3)/s\right).
\end{equation}

In particular the number of steps may exceed $b_0$ if
one has a separate support bound.

If $b_0=1$, then $e=1/2$ and the first update from zero
has only one possibly nonzero term, $(g/2-e)_+/2=0$.
All iterates vanish, so the zero filtration gives
\eqref{eq:itercost}.
In the proof below we may therefore
assume $b_0\ge2$, hence $e\le1/4$.

Note that $n\log P\le s$,
$\sigma^2\le s+2$ and $\rho\le200s^2$ for large $s$.
The box $Q$ allows the final decrease to $q_1$ since
$Q/q_1\ge s^{20}$.
For the rectangles above, $s=R^{24}$, $D\le R^5<b_0$ and
$4(2Y)^{n'}s^{20}\le q_0\le q_1$. At each step $r\le D$,
\[
 0\le h_i^{(r)}(g,e)\le r/4\le s-1,\qquad
 h_i^{(r)}(g,e)=0\quad(i\ge b_0),
\]
since the maximum can increase by at most $g/4\le1/4$ and
the support extends by at most one digit. Together with the
bounds for $k,t,\lambda,G'$ this verifies the support and
size requirements of \eqref{eq:iterwindow} apart from $\zeta$.

For the bound on $\zeta$ take the fixed rectangle exponent
$C\ge21600$ in addition to the preceding requirements.
Indeed $T\ge100$ gives $s=(100T^2)^{24}\le T^{72}$, so
$\zeta\le T^{-C}\le s^{-300}$.

\paragraph{Two observations.}
With the data of Lemma~\ref{thinprimes}, let $U,U'$ be uniform
lifts in the conjugated integral box of side $Q$, sampled independently
conditional on a common uniform class modulo $\mathfrak a$.
Each class has $Q^d/Y$ representatives since $Y\mid Q$ and
$Y\OO_M\subseteq\mathfrak a$. Realize the admissible pairs
$(U,U')$ as the values of one full uniform coordinate $I_0$,
with $Q^{2d}/Y$ possible values. A prescribed realization of
the same law is obtained by matching the fibers on a common
finite refinement. Put
\[
 V=(U,U'-U),\qquad W=m_*(U'-U)/A\in\OO_M.
\]
Interchanging the two draws acts by $(V_0,V_1)\mapsto(V_0+V_1,-V_1)$.

For two layers $(a,b)$ on $V$ use the bound of
Section~\ref{sec:transfer} at this fixed input. In particular the
approximation must work for every compatible pair of uniform residues.
For $0\le b\le a\le s$, height $\le G'$ and error $\le1$,
the two operations are
\begin{align*}
 (a,b)&\longmapsto ((a+b)/2,(a+b)/2)
     &&\text{with increments }(s^{30},2/s),\\
 (a,b)&\longmapsto a\quad\text{on a single box of side }Q
     &&\text{with increments }(s^{30},1/s).
\end{align*}
Here is the coupling.
Put $m=P^n$ and select a basis
coordinate with unit coefficient modulo $P$ in the chosen
reduction.
In the first draw use complete periods of length
$m$ on this axis, resampling a uniform residue on the
remainder.

In the second draw condition on the first and
on the other coordinates of the second.
Split the chosen
axis into its classes modulo $Y$.
The common-class condition
retains whole such progressions, because $Y\OO_M\subset
\mathfrak a$.

In each retained progression keep complete periods of
length $m$ in the progression index. If $u$ is the chosen
basis coefficient after reduction, the difference advances
by $Yu$ modulo $m$. Since $P>Y$ by Lemma~\ref{thinprimes}
and $P\nmid u$, multiplication by $Yu$ permutes
$\Z/m\Z$. Each full period therefore gives the uniform
conditional law of the difference.

On the remainder resample uniformly, with fresh randomness
independent of the first resampling. The two failure probabilities
are at most $m/Q$ and $Ym/Q\le s^{-20}$, respectively.
In particular the conditional law of the second residue given
the first draw and its resampling is uniform. This makes the
second residue independent of the pair consisting of the first
box and its residue, even though the original lifts are dependent.
In fact, for every residue $z$ and every event $C$
determined by $(U,E_0)$ we have
\[
 \Pr(C,\ E_1=z)=m^{-1}\Pr(C).
\]
Thus in the deletion argument above one may retain $U$
and discard $E_1$. Only the independence in this identity
is required, even though $U'-U$ need not be independent
of $U$. The first marginal is the full box of side $Q$,
which gives the second operation.

For the first operation let $\iota$ exchange the two draws,
acting also on the common refinement. Transport the flag $y$
and the chosen residues $E$ by $\iota$. Put $F=E_0$,
$F'=E_0+E_1$ and $T(E)=(F',-E_1)$. This invertible change
preserves uniformity. Since $\iota V=T(V)$, for $j=0,1$,
\[
 \Pr((\iota E)_j\ne T(E)_j)
 \le \Pr((\iota E)_j\ne \rho_P(\iota V)_j)
     +\Pr(E\ne \rho_P V)\le3s^{-20}.
\]
Transport preserves the original error $f_P$ at each prime.
Replacing $\iota E$ by $T(E)$ adds at most
$8s\Delta(3s^{-20},s)$ by continuity.
Use the shear for $b\le a$ to write the two targets in
coordinates $F,F'$ as
\[
 Z_P(a,F)\boxplus Z_P(b,F'),\qquad
 Z_P(b,F)\boxplus Z_P(a,F').
\]
Indeed the second entry in the original pair is $F'-F$,
and in the interchanged pair it is $F-F'$.
By \eqref{eq:digitpair} on $F,F'$ their midpoint has
function $(a+b)/2$ on each coordinate, hence also on
$E_0,E_1$ by the common shear. In particular the two
uses of the shear require $b\le a$ and equality of the
two averaged layers, respectively. No monotonicity of
$a-b$ in the digit index is needed.

Apply Lemma~\ref{res:sitsum} to $y,\iota y$ with $H=(G')^2$,
$h=s^{-10}$ and field constant $\kappa$. Indeed
\[
 \max\{s^3,B,\kappa\}\le H,\quad H^{-1}\le h\le1,\quad
 H^{10}=(G')^{20}\le\Lambda .
\]
After division by two the height is
at most
\[
 B+5\kappa(2s^3+1)\log H\le B+s^{30}
\]
if the initial height is at most $B\le G'$. Off weight $h$,
the extra distance over the original error at $P$ is at most
$h/2+4s\Delta(3s^{-20},s)$, by contraction of the midpoint.
This is $\le s^{-2}$ for large $s$. Apply the radius bound
following \eqref{eq:budgettail}, obtaining the stated $2/s$
allowance including the exceptional primes.

\paragraph{The local input.}
For a decreasing sequence of nonnegative layers $h_i(y)$, write
\[
 a_i=\left((h_{i-1}+h_i)/2-e\right)_+,\qquad
 b_i=\left((h_i+h_{i+1})/2-e\right)_+,\qquad h_{-1}=h_0+g .
\]
Use $h_i=0$ for $i\ge b_0$, $h_i\le s-1$,
$h_i-h_{i+1}\le g$, and Lipschitz constant at most $s$ in $\log y$.
We prove the following local assertion in Sections~\ref{sec:node}
and~\ref{split:random}. The exponent $300d$ in that assertion
allows us to take $c=300d+45$ in the iteration.

There is a common finite random choice of $k$ distinct nonzero
nodes $x_v\in\OO_M$ of house $\le Y^2$ and two partition
filtrations $\pi_v,\pi'_v$ of norm $\le\sigma$ at each node.
For each $P$ choose compatible residues $E=E(P)$ for $V$.
Here we use the extra factor $Y$ in $Q$ to obtain a more
accurate coupling than is needed for averaging. Condition
on both vectors modulo $Y$. As the common class condition
is determined by these residues, the two quotient vectors
are independent uniforms on boxes of side $Q/Y$.
In each select the same axis with unit coefficient and
condition also on all the other axes. The increment along
either selected axis is a unit modulo $P^n$, since $P>Y$.
Complete periods give the product uniform law. On failure
replace both residues by a fresh uniform pair. Thus
\[
 \Pr(E\ne\rho_P V)\le2P^nY/Q\le 2Y^{-5}\le s^{-20}.
\]
Here we take the difference of the two residues for the second
entry. This stronger accuracy is used in \eqref{eq:threeobs}.
Use the same pair for every candidate node at $P$. The pairs
for different primes need no independence. Put
\[
 Z=Z_P((h,h),E),\qquad Z'=Z_P((a,b),E),\qquad
 Z_v=t\big((Z\boxplus\bar\pi_v)\boxplus\bar\pi'_v\big).
\]
On the event $\mathcal G_P$ that the reduced nodes are distinct
and nonzero, let
\[
 J_P=\lambda^{-1}\mathcal I_P((Z_v)_v)(0).
\]
Here the residue interpolation of Section~\ref{sec:transfer} is
used at $k$ nodes. The input bounds are
\begin{equation}\label{nodeest}
 \Pr(\mathcal G_P^c)\le s^{-8},\qquad
 \mathbb E\big[\one_{\mathcal G_P}\operatorname{dist}(J_P,Z')\big]\le s^{-8}.
\end{equation}
In the second expression the integrand is set to zero on failure.

The reason for using the nearby prime ideals can be seen in the
formulas for the nodes. The two lists and their observations are
\[
 (m_*z,U+zW),\qquad (A+m_*z,U'+zW).
\]
Here $z$ ranges over positive coefficient vectors of side
$H_0=\lfloor Y^{1/d}s^{-200}\rfloor$ in the conjugated basis.
By Lemma~\ref{thinprimes},
\[
 0<\|m_*z\|_\infty\ll_M H_0=o(Y^{1/d}),\qquad
 \min_{\tau:M\to\C}|\tau(A)|\gg_M Y^{1/d}.
\]
Thus both lists have nonzero entries of house $\le Y^2$
for large $s$. The flag $\pi_v$ records the observation in
the corresponding list. Since each observation is a function
of $I_0$, its flag has squared norm at most
$\log(Q^{2d}/Y)<\sigma^2$. The flag $\pi'_v$ at each node is
a permutation of the opposite of the full block
with weight $\theta=1/2+e\le1$, hence has norm at most $\sigma$.

Pair the first list at $z$ with the second at $z+u_P$ wherever
both occur. Their node difference and observation difference are
\[
 A+m_*u_P,\qquad (A+m_*u_P)(U'-U)/A .
\]
The first has valuation exactly one at $\PP_P$, and $A$ is a unit
there.
Thus the paired nodes agree modulo $P$ and separate at
the next digit.
In the fixed basis every coordinate of $u_P$ is
$O_M(\zeta Y^{1/d})$ by equivalence of norms. With
$\mathcal Z=\{1,\ldots,H_0\}^d$ in these coordinates,
\[
 \frac{\#\{z\in\mathcal Z:z+u_P\notin\mathcal Z\}}{H_0^d}
 \le \frac{\sum_j |(u_P)_j|}{H_0}
 \ll_M\zeta s^{200}\le s^{-100}.
\]
Here $Y^{1/d}s^{-200}\to\infty$ by \eqref{eq:iterwindow}.

The random choice in \eqref{nodeest} samples from these lists.
The pairing describes the candidate nodes, while the selected
nodes must still have distinct reductions on $\mathcal G_P$.

\paragraph{Lifting the local estimate.}
Suppose the bound
for $(h,h)$ is $(B_*,e_*)$ with filtration $y$ and errors $f_P$.
Set
\[
 \rho=40\sigma(1+\log(\sigma(G')^2))+4,\qquad
 K=s^3+\rho+5+s^2 .
\]
For each outcome of the common draw put $c_P=\operatorname{dist}(J_P,Z')$
on $\mathcal G_P$ and $c_P=K$ otherwise. The primes and their
weights are fixed before the draw. By \eqref{nodeest},
\[
 \begin{aligned}
 \mathbb E\sum_P\omega_P c_P
 &=\sum_P\omega_P\left(
   \mathbb E[\one_{\mathcal G_P}\operatorname{dist}(J_P,Z')]
   +K\Pr(\mathcal G_P^c)\right)\\
 &\le(1+K)s^{-8}\le s^{-1},
 \end{aligned}
\]
since $\sum_P\omega_P=1$ and $\rho\le200s^2$. Fix one outcome
with $\sum_P\omega_P c_P\le s^{-1}$ before lifting. Its nodes
are distinct and nonzero over $M$ by the common replacement
at the end of Section~\ref{split:random}. A collision after
reduction at a particular prime is included in $c_P$ there.
We give the rounding details.
Set $\epsilon_0=(G')^{-2}$.
In each of $\pi_v,\pi'_v$ clip at
$A=20\sigma(1+\log(\sigma/\epsilon_0))$ and round with
mesh $\epsilon_0/4$ as in \eqref{eq:gaussianround}.

After centering the radius is at most $A+1$, the height
at most $\kappa(\sigma+1)$, and the distance at most
$\epsilon_0$ also after reduction.
Indeed the same Gaussian
law holds on both sides, and for $X$ of variance at most
$\sigma^2$ the norm of the discarded tail is bounded by
$2\sigma\exp(-A^2/(8\sigma^2))$ by Cauchy--Schwarz,
the fourth moment and the normal tail bound.

Apply the
two-summand construction following \eqref{eq:retainres}
twice, with $H=(G')^2$ and $h=\epsilon_0$.
Each summand added to $y$ has radius at most $A+1$.
Since $2(A+1)+2\epsilon_0\le\rho-1$, the sum of the two
input radii at either addition is at most $s^3+\rho$.
Each height increment beyond the two input heights is at most
$20\kappa(s^3+\rho+1)\log G'$. As $B_*\le G'$, $\rho\le200s^2$
and $\log G'\le s$, the intermediate heights are at most
$G'+O(s^5)<H$. Also $H^{10}\le\Lambda$.
This gives centered word flags $y_v$
of radius $s^3+\rho$ and height at most
\[
 B_1=B_*+2\kappa(\sigma+1)+40\kappa(s^3+\rho+1)\log G' .
\]
Their steps are between those of $y$ shifted by $\pm(\rho-1)$.
Outside weight $2k/(G')^2$ their reductions approximate
$(\bar y_P\boxplus\bar\pi_v)\boxplus\bar\pi'_v$ to $4/(G')^2$.
For the step inclusions just used, grid rounding and centering
each move levels by at most the uniform weight error.

Addition
of a flag of radius $r$ places every step between the original
steps shifted by $\pm r$, by the convolution formula.
Thus
the two additions contribute at most $2(A+1)+2\epsilon_0\le\rho-1$.

Round each $ty_v$ to integral jumps, sampling at $j-u$ on
$(j-1,j]$ with $0\le u<1$.
Choose $u$ separately for each
flag to avoid increasing its height, using integration over
$u$.
Every weight moves by at most one and the mean of
each rounded flag has absolute value at most one.

The common flag $y$ can be taken with word steps throughout
the iteration. Initially it is zero. Rounding, clipping
and centering select or translate existing steps. The
two-summand construction takes finite sums of intersections,
and an integral evaluation takes the image of a finite
intersection of inverse images under the Taylor maps.
All these operations preserve word steps, as does the
permutation interchanging the two lifts.

Write $z_v$ for the rounded flag. The level displacement
from $ty$ is at most $t(\rho-1)+1$. Thus for every $a$,
\[
 (ty)_{a+b}\subseteq (z_v)_a\subseteq (ty)_{a-b},
 \qquad b=\lceil t(\rho-1)\rceil+1\le2t\rho .
\]
Apply \eqref{eq:bandheight} with common filtration $ty$,
radius $ts^3$ and $H=Y^2$.
The evaluation has mean the sum of the input means.
Center
it and divide by $\lambda$.

Its radius is at most
$s^3+\rho+5$ since before centering it is bounded by the sum
of the rounded radii.
For the height, $kb\le2\lambda\rho$. The integer $m$ in
\eqref{eq:bandheight} is $1+\lceil ts^3/b\rceil$, so
\[
 (m+2)kb\le k(ts^3+4b)\le\lambda(s^3+8\rho).
\]
Enlarging the fixed
field constant $\kappa$ to include $C'_M$ gives the bound
\begin{align*}
 &B_1+4\kappa\lambda\rho^2\log(2Y^2)
       +\kappa(s^3+8\rho)\log(48\lambda\rho)\\
 &\hspace{12mm}\le B_*+C_*,\qquad
 C_*=s^{30}+4\kappa\lambda\rho^2\log(2Y^2).
\end{align*}

For the reduction error use \eqref{eq:allpoints} with
$H_*=Y^2$. At the chosen place above each successful $P$
take weight $\omega_P/d$ and elsewhere zero. This is at most
$(\log P)/(d\Lambda)$. Multiplying the resulting inequality
by $d$ restores the weights $\omega_P$.
The point $(0,1)$ is admissible since no reduced node is zero.
We may take $R_v=\lfloor t(s^3+\rho)+1\rfloor$ for each
rounded flag. There are $2R_v$ coefficient conditions per node,
whereas the parameter of \eqref{eq:evdefect} is
\[
 n_0=\sum_v R_v\le\lambda(s^3+\rho+1)\le(G')^3 .
\]
Also
the sum of the rounded heights is at most
$\lambda B_1\le(G')^3$. Since $Y\le Q$, we have
$\log(2n_0Y^2)\le\log 2+3\log G'+2\log Q\le5s$.

Let $E_P$ be the evaluation error before centering and
division, set equal to zero on failure. Then
\[
 \begin{aligned}
 \sum_P\omega_P E_P^2
 &\ll_M \frac{(G')^6}{\Lambda}
           \big((G')^3+5s(G')^6\big)\\
 &\ll_M \frac{(G')^{15}}\Lambda
 \le (G')^{-985}\le s^{-49250}.
 \end{aligned}
\]
For sufficiently large $s$ the sum is at most $s^{-30}$,
so $\sum_{E_P>s^{-10}}\omega_P\le s^{20}s^{-30}=s^{-10}$.
The input roundings contribute at most $k$ by the interpolation
distance bound and centering contributes at most another $k$.

By nonexpansion
of each addition and the sum bound for interpolation, the distance
to $Z'$ at a successful prime is at most
\[
c_P+\frac{\sum_{v=1}^k t(f_P+4/(G')^2)+2k+s^{-10}}{\lambda}
 \le c_P+f_P+s^{-2}.
\]
Indeed $kt/\lambda=1$ and
$4/(G')^2+2/t+s^{-10}/\lambda\le s^{-2}$.
On failure the
radius and the target norm bound $s^2$ give the same conclusion
by the definition of $K$.
The excluded weights satisfy
\[
 2k/(G')^2+s^{-10}\le2/G'+s^{-10}\le s^{-9},
\]
since $k\le\lambda\le G'$ and $G'\ge s^{50}$. The primes
with a collision have already been included in $c_P$.
Apply the argument following \eqref{eq:budgettail}
at $S=s$ to the error function $P\mapsto f_P+c_P$.

Its average is at most $e_*+1/s$.
The term $s^{-2}$
in the pointwise bound is included in the next $1/s$ for
clipping at radius $s^3/2$, recentering and allowing every
compatible coupling.
We have proved
\[
 (h,h)\longmapsto(a,b)\qquad
 (B_*,e_*)\longmapsto(B_*+C_*,e_*+2/s).
\]

\paragraph{Iteration.}
For the iterates in Section~\ref{sec:rectangles}, the support and
size conditions hold since $D<b_0$, $D/4\le s-1$.
On its positive interval $|yg'(y)|\le2$ on either side
of $t$. Continuity and vanishing elsewhere give
$\operatorname{Lip}_{\log y}(g)\le2$. Since $g$ enters only
through $h_{-1}=h_0+g$, each update increases the maximum
Lipschitz constant by at most $2/4$.

Write $d_i=h_i-h_{i+1}$, $d_{-1}=g$, and let $d_i'$ be
the new differences. For $p_i=(h_{i-1}+h_i)/2-e$,
\[
 p_i-p_{i+1}=(d_{i-1}+d_i)/2,\qquad
 d_i'=\tfrac12\big((p_i)_+-(p_{i+2})_+\big).
\]
Monotonicity and nonexpansion of the positive part give
\[
 0\le d_i\le g\ \ (i\ge-1)
 \quad\Longrightarrow\quad
 0\le d_i'\le\tfrac14(d_{i-1}+2d_i+d_{i+1})\le g\quad(i\ge0).
\]

Now $a_i\ge b_i=a_{i+1}$ and $(a_i+b_i)/2$ is exactly the
next iterate at $i$. This average vanishes for $i\ge b_0$,
so both nonnegative summands vanish there. Also $a_i,b_i\le s$
by $h_i\le s-1$ and $g\le1$. If $L_r$ is the maximum
logarithmic Lipschitz constant before the update, then
\[
 \operatorname{Lip}_{\log y}(a_0)\le L_r+1,\qquad
 \operatorname{Lip}_{\log y}(b_i)\le L_r,\qquad
 L_{r+1}\le L_r+1/2.
\]
Thus $L_r\le r/2\le s$ throughout.
Starting at zero, use the fixed pair of boxes at every
round. After interpolation and averaging the estimates hold
for every compatible pair by the radius bound. Thus the next
round may use the special coupling of Section~\ref{par:twolifts}
without changing the previous rational filtration.
More precisely, starting with zero height and error, the
bounds after $r$ completed rounds are
\[
 B_r=r(C_*+s^{30}),\qquad e_r=4r/s .
\]
For $0\le r<D$ the interpolation output satisfies
\[
 B_r+C_*=B_{r+1}-s^{30}\le G',\qquad
 e_r+2/s=(4r+2)/s\le4D/s\le2/5 .
\]
Thus averaging is admissible and gives exactly the bounds
$B_{r+1},e_{r+1}$. At $r=D$ extract the first of the two
equal layers on side $Q$. This gives
\[
 B_D+s^{30}\le G'-2s^{30},\qquad
 e_D+1/s\le2/5+1/s\le1.
\]
Here $Q\ge q_1s^{20}$, $q_1\ge4P^n s^{20}$ and
$d\log q_1\le d\log Q\le s/2$. Apply \eqref{splitcost}
at threshold zero and delete the larger box as in
Section~\ref{sec:layers}. Each operation adds $(s^{30},1/s)$.
The positive part on side $q_1$ is the original layer, so the resulting
bounds are $B_D+3s^{30}$ and $(4D+3)/s$.
This proves
\eqref{eq:itercost}.
For the rectangles specifically,
\[
 D(C_*+s^{30})+3s^{30}\le D\lambda R^{12}(R^2)^c,\qquad
 (4D+3)/s\le10D/s .
\]
Indeed $\sigma^2\le s+2$, $\log G'\le R^2$ and $s=R^{24}$
give $\rho^2\ll R^{28}$. Since $\log(2Y^2)\le3R$ and
$\kappa\le R$,
\[
 D(C_*+s^{30})+3s^{30}\ll D(s^{30}+\lambda R^{30})
  \ll D\lambda R^{30}=o(D\lambda R^{12+2c})
\]
by $\lambda\ge s^c$ and $c\ge45$. Moreover $D\le R^5$,
$\lambda\le us^{c+2}$ and $u\ge1$ imply
\[
 \frac{D\lambda R^{12+2c}}{G'}
 \le \frac{R^{17+2c}s^{c+2}}{u^2s^{3c+60}}
 \le R^{-46c-1375}.
\]
Hence the height hypothesis holds before the induction,
and $10D/s\le10R^{-19}<1$.

\part{Interpolation and polynomial tests}\label{pt:interpolation}
\section{Random nodes and the variational formula}\label{split:variational}
We bound the expected difference of squared scores at random nodes and prove
the variational formula \eqref{variational} for the interpolant.
Section~\ref{split:random} combines these results to prove \eqref{nodeest}.

\subsection{An estimate for random points on the line}\label{sec:poly}\label{part:179}
The estimate \eqref{nodeest} of Section~\ref{sec:step}
requires a bound for the mean excess of the squared optimal
score over the squared positive part of the Frobenius score.
We work over $\mathbb F_p$, $p=P$, with finite nodes.

For nonnegative weights $\omega_v$ on a set $N\subseteq\mathbb F_p$
put $q=p^r$, $A_v=2\lfloor q\omega_v/2\rfloor$.
Represent a rational map $F=g/f$ by coprime
$f,g\in\mathbb F_p[X]$ up to a common nonzero scalar,
including $(f,g)=(0,1)$ for the constant infinity.
Put $\deg0=-\infty$, $D=\max(\deg f,\deg g)$ and
\begin{align}
 R_A(F)&=\sum_{v\in N}(2m_v-A_v)-2D,\qquad
 m_v=\min(A_v,\ord_v(g-vf)),\label{score}\\
 \Delta(N,\omega)&=\lim_{r\to\infty} q^{-1}\max_F R_A(F),
 \qquad
 L(N,\omega)=\left(\sum_{v\in N}(2\min(1,\omega_v)-\omega_v)-2\right)_+ .
 \notag
\end{align}
Here $\ord_v 0=\infty$. The scores are integers bounded above by
$\sum_v A_v$. To see that their maximum is nonnegative, put
$h=\tfrac12\sum_v A_v\in\Z$. The linear system
\[
 (X-v)^{A_v}\mid g-vf\quad(v\in N),\qquad
 \max(\deg f,\deg g)\le h
\]
has $2h+2$ unknowns and at most $2h$ equations. For a nonzero
solution, cancelling a common factor of degree $b$ decreases
$\sum_v m_v$ by at most $b$ and $D$ by $b$. Hence the reduced
pair satisfies $R_A(F)\ge\sum_v A_v-2h=0$.

For fixed $F$, each summand $2\min(A_v,b)-A_v$ is
$1$-Lipschitz in $A_v$, including $b=\infty$.
Consequently for any two arrays on the same set,
\[
 \left|\max_F R_A(F)-\max_F R_{A'}(F)\right|
 \le \sum_{v\in N}|A_v-A'_v| .
\]
This also compares arrays on different sets after extension by zero.
Write $A^{(r)}$ for the weights at stage $r$ and $M_r$
for the normalized maximum. Since $v^p=v$,
\[
 R_{pA^{(r)}}(F^p)=pR_{A^{(r)}}(F),\qquad
 0\le A_v^{(r+1)}-pA_v^{(r)}<2p .
\]
Thus $M_{r+1}\ge M_r-2|N|p^{-r}$. Subtracting
$\sum_{j\ge r}2|N|p^{-j}$ from $M_r$ gives a bounded
nondecreasing sequence, so $M_r$ converges. For $F=X^q$
the order at every $v$ is $q$. Dividing its score by $q$
and using nonnegativity of $M_r$ gives
\[
 0\le L(N,\omega)\le\Delta(N,\omega)\le\sum_v\omega_v.
\]

\begin{lemma}[Mean square estimate for independent nodes]
Let\label{randompoints} $x_1,\ldots,x_k$ be independent finite nodes. Assume
\[
 \max_{i,v}\Pr(x_i=v)\le\rho_0,\qquad
 0\le w_i\le a,\qquad \Omega=\sum_iw_i\le2p,
\]
with fixed weights. Put $N=\{x_1,\ldots,x_k\}$ and
$\omega_v=\sum_{i:x_i=v}w_i$. Then
\[
 \mathbb E(\Delta^2-L^2)
 \le a^2+(k/p)^2+\rho_0(k^2+2)\Omega^2 .
\]
\end{lemma}
\begin{proof}
For $F\ne F'$ and the same $A$,
\[
 gf'-g'f\ne0,\qquad
 \ord_v(gf'-g'f)\ge\min(m_v,m'_v).
\]
Indeed $gf'-g'f=(g-vf)f'-(g'-vf')f$ has degree at most
$D+D'$. Since $m_v+m'_v-A_v\le\min(m_v,m'_v)$, summing gives
\[
 \sum_v(m_v+m'_v-A_v)\le D+D',
 \qquad R_A(F)+R_A(F')\le0.
\]
Thus a map of positive score is the unique maximizer.
The same proof works over $\overline{\mathbb F}_p$.
A positive maximizer there is fixed by coefficient Frobenius,
which preserves all orders at the rational nodes. Normalize
one nonzero coefficient of the coprime pair to one. Uniqueness
then puts both polynomials in $\mathbb F_p[X]$. Since the
maximum over $\mathbb F_p$ is already nonnegative, scalar
extension never changes it. Finally $m_v>0$ implies $F(v)=v$,
since coprimality excludes poles at such $v$. Thus
\[
 R_A(F)\le 2\sum_{F(v)=v} A_v-\sum_v A_v .
\]

Fix the configuration. It suffices to handle
$\Delta>\max(a,k/p,L)$. In particular $a>0$ and $k\ge1$.
Fix $r$ sufficiently large that the maximizer $F=F_r$ satisfies
\[
 q^{-1}R_A(F)>\max\{a+2/q,k/p\}.
\]
The map may depend on $r$.
Let $A^{(-i)}$ denote the recomputed weights after deleting
$x_i$ with its weight $w_i$, assigning zero at any lost node.
Only $A_{x_i}$ can change, even when several samples coincide.
With $u=\omega_{x_i}-w_i$ the decrease is
\[
 2\lfloor q(u+w_i)/2\rfloor-2\lfloor qu/2\rfloor<qw_i+2.
\]
Since $q^{-1}\max_F R_A(F)\to\Delta>a$, the Lipschitz bound
gives, for the maximizing map $F$ and uniformly in $i$,
\[
 R_{A^{(-i)}}(F)\ge R_A(F)-\sum_v|A_v-A_v^{(-i)}|
 \ge R_A(F)-qa-2>0
\]
for all sufficiently large $r$. Uniqueness therefore gives
the same maximizer after every single deletion.

We bound its number of fixed points on $\mathbb F_p$.
A constant
has at most one.
Otherwise write $F=F_0^{p^j}$ with $F_0=g_0/f_0$ separable
of degree $D_0$. Indeed, vanishing derivative gives
$g'f=gf'$, hence $f\mid f'$ and $g\mid g'$ by coprimality.
Both derivatives then vanish, so the polynomials are
$p$th powers. Repeat until the derivative is nonzero.
Since $R_A(F)\le\sum_v A_v-2p^jD_0$ and $D_0\ge1$,
\[
 2p^jD_0<\sum_v A_v\le q\Omega\le2pq,\qquad j\le r .
\]
The finite rational fixed points are the same for $F,F_0$.
At such a point $v$ the order before truncation is $p^j e_v$,
where $e_v=\ord_v(g_0-vf_0)$.

Indeed $(g_0-vf_0)^{p^j}=g_0^{p^j}-vf_0^{p^j}$. Put
\[
 W=g_0'f_0-g_0f_0'=(g_0-vf_0)'f_0-(g_0-vf_0)f_0' .
\]
The term of degree $2D_0-1$ cancels, and $W\ne0$ by
separability. Hence
\[
 \sum_{v\in N:\,F(v)=v}(e_v-1)
 \le\sum_{v\in N:\,F(v)=v}\ord_v W\le2D_0-2 .
\]
The inequality also allows $p\mid e_v$. Since $m_v\le A_v$,
\[
 R_A(F)\le\sum_v m_v-2p^jD_0
 \le p^j(k+2D_0-2)-2p^jD_0\le k p^j.
\]
Thus $qk/p<R_A(F)\le kp^j$ implies $p^{r-1}<p^j$ and hence $j=r$.
If $F_0=X$, then $F=X^q$, whereas
\[
 q^{-1}R_A(X^q)\longrightarrow
 \sum_v(2\min(1,\omega_v)-\omega_v)-2\le L<\Delta.
\]
This excludes $F_0=X$ for all sufficiently large $r$.
For this nonconstant maximizer $qa<R_A(F)\le kq$, so
$a<k$. Thus $2D_0<\Omega\le ka$ and $g_0-Xf_0\ne0$, so the
fixed set has cardinality at most $D_0+1\le k^2/2+1$.

For each $i,r$ let $B_{i,r}$ be the set of finite rational
fixed points of the positive maximizer after deleting $i$.
Take $B_{i,r}=\varnothing$ if there is no positive maximizer
or its fixed set has size greater than $k^2/2+1$.
Put $I_{i,r}=\one_{x_i\in B_{i,r}}$.
The reduced data, including the merged weights, depend only
on $(x_j)_{j\ne i}$, since the weights were fixed before sampling.
By independence, even if the other nodes coincide,
\[
 \mathbb E(I_{i,r}\mid (x_j)_{j\ne i})\le\rho_0(k^2/2+1).
\]

Thus $\mathbb E I_{i,r}\le\rho_0(k^2/2+1)$.
On $E=\{\Delta>\max(a,k/p,L)\}$ the fixed point bound
and the score inequality give, for all sufficiently large $r$,
\[
 q\Omega-2k\le\sum_v A_v
 <2\sum_{F(v)=v} A_v\le 2q\sum_i w_i I_{i,r}.
\]
If $\Omega=0$ the assertion is immediate. Otherwise the
finiteness of the sample space of nodes gives a common threshold
in $r$. Multiply by $\one_E$, discard this indicator on the
nonnegative right side, divide by $q$ and take expectations.
Letting $r\to\infty$ gives
\[
 \Omega\Pr(E)\le2\limsup_{r\to\infty}\sum_iw_i\mathbb E I_{i,r}
 \le\rho_0(k^2+2)\Omega .
\]
The claim follows from
$\Delta^2-L^2\le a^2+(k/p)^2+\Omega^2\one_E$.
\end{proof}

\begin{corollary}[Integrated error at random nodes]
For\label{res:sitgap} the independent nodes with atom bound $\rho_0$ of
Lemma~\ref{randompoints}, take $n$ measurable functions $0\le d_i(y)\le t$
on $1<y<p$, $0\le i<n$. Give each of $k$ nodes the same
weight $d_i(y)/y$. On distinct nodes write
\begin{equation}\label{gapint}
 \mathcal R(N)=\frac12\sum_{i<n}\int_1^p
 y^2\left(\Delta(N,d_i(y)/y)^2-L(N,d_i(y)/y)^2\right)\frac{\dd y}{y}.
\end{equation}
The normalized maxima are measurable, since the truncated
weights are measurable and the polynomial pairs countable.
If $\lambda=kt\le2p$, on any event $\mathcal G$ requiring
distinctness, with the integrand set to zero off $\mathcal G$, we obtain
\begin{equation}\label{gapest}
 \mathbb E[\one_{\mathcal G}\mathcal R(N)]
 \le\tfrac12 n\log p\big(t^2+k^2+\rho_0(k^2+2)\lambda^2\big).
\end{equation}
\end{corollary}
\begin{proof}
On the whole sample space assign the weight
$\omega_v=\#\{j:x_j=v\}d_i(y)/y$ at $v$. This agrees
with \eqref{gapint} on $\mathcal G$. By nonnegativity and
Lemma~\ref{randompoints} with $a=t/y$ and
$\Omega=kd_i(y)/y\le\lambda/y\le2p$,
\[
 y^2\mathbb E\big[\one_{\mathcal G}(\Delta^2-L^2)\big]
 \le t^2+(ky/p)^2+\rho_0(k^2+2)\lambda^2 .
\]
Now $y/p\le1$. Sum over $i$ and integrate with respect
to $\dd y/(2y)$. No conditioning on distinctness is used.
\end{proof}

\subsection{Averaging the interpolation error}\label{sec:node}\label{part:180}
We introduce the random data and prove the variational formula
\eqref{variational}. In Section~\ref{split:random} we compare
the interpolant with two explicit tests and use
Lemma~\ref{randompoints} of Section~\ref{sec:poly} to bound
$\mathbb E(\Delta^2-L^2)$ in the proof of \eqref{nodeest}.

Fix $p=P$, $n=n'$ in the range \eqref{eq:iterwindow}.
We work with the $k$ independent draws with replacement,
before the correction of repeated integral nodes at the
end of Section~\ref{split:random}. In particular
\[
 k\ge3,\qquad 1\le t,\qquad
 \lambda=kt\le Y^{1/c}<p,\qquad n\log p\le s .
\]

For each draw choose one of the two lists with equal probability.
Choose a coefficient vector uniformly in its box and, independently,
a uniform permutation in the finite group specified below.
The groups for the different primes can be taken to be the
same, so this distribution is defined before reduction.

Write $E_1^{(0)}$ for the second residue of the compatible
pair for $(U,U'-U)$. Normalize by
\[
 u=(A+m_*u_P)/p,\qquad x\mapsto x/u,\qquad
 E_1=(u/A)E_1^{(0)}.
\]
All fractions are local at $\PP_P$, with $u,A$ units since
$\ord_{\PP_P}(A+m_*u_P)=\ord_{\PP_P}(p)=1$ and
$P\nmid N_{M/\Q}A$. Multiplication by $u/A$ permutes the
residues modulo $p^n$, preserving the uniform product law
of the pair. With $W=m_*(U'-U)/A$, the observations
$U+zW$ and $U'+zW$ both equal $U+(x/A)(U'-U)$ for their
respective nodes $x=m_*z,A+m_*z$. Thus on a successful
coupling both reduce to
\[
 E_0+(x/A)E_1^{(0)}=E_0+(x/u)E_1\pmod {p^n}.
\]
The matched entries at $z,z+u_P$ have normalized difference
$(A+m_*u_P)/u=p$. To check the effect on jets, if
$f(X)=\sum_i a_i(X-\bar x)^i$, then
\[
 f(\bar u T)=\sum_i \bar u^i a_i(T-\bar x/\bar u)^i .
\]
The nonzero scalar factors preserve the coefficient subspaces,
and evaluation at zero is unchanged.
Moreover for every decreasing array $c$,
\[
 Z_P(c,E_1)=Z_P(c,E_1^{(0)})
\]
by the unit invariance of each term of \eqref{eq:resflag}.
In particular $Z,Z'$ in \eqref{nodeest} are unchanged.
Compatibility with $V$ is always asserted for the original pair.

Let $v$ be the normalized slope modulo $p$. Each class has probability at most
\[
 \rho_0=1/H_0,\qquad H_0=\lfloor Y^{1/d}s^{-200}\rfloor .
\]
Indeed, choose a basis element $b_j$ with nonzero reduction,
which exists since the basis spans $1$ over $\Z$.
For $s$ large, $P\nmid m_*$, and
$\overline{m_* b_j/u}\ne0$. Conditional on the list
and all other coefficients, the normalized class is affine
in $z_j$ with this nonzero slope. Since $1\le z_j\le H_0<p$,
the conditional mass of any class is at most $1/H_0$.
Averaging over the other choices preserves this bound.
For later use, $Y^{1/d}\ge(kt)^{300}$ and $k,t\ge s^{300d}$
give
\[
 k^4s^{800}\le(kt)^{300}s^{-200}\le Y^{1/d}s^{-200}\le2H_0,
 \qquad
 2H_0^d+k+1\le2Ys^{-200d}+2Y^{1/300}<p .
\]
At most $2H_0^d$ classes occur, so $k$ nonzero classes
outside both lists exist. Let $N$ be the set of sampled
classes $v_j$ and $\mathcal G$ the event that these classes
are distinct and nonzero. Independence gives
\[
 \Pr(\mathcal G^c)\le
 \sum_j\Pr(v_j=0)+\sum_{i<j}\Pr(v_i=v_j)
 \le\left(k+\binom{k}{2}\right)\rho_0\le k(k+1)\rho_0 .
\]

\paragraph{The comparison functions.}
For each $y\in(1,p)$ write $\alpha=\min(1,y/t)$, $\beta=y/\lambda$,
$\theta=1/2+e$. In the following formulas $h_i,a_i,b_i$ are
evaluated at $y$. Put
\begin{align*}
 T_0&=\min(1/2,1-\alpha+\beta,h_0+1-\theta),\\
 T_{i+1}&=\max(0,\min(T_i,h_{i+1}+1-\theta,T_i+h_i+h_{i+1}-2e)),\\
 r_i&=\begin{cases}T_i&\alpha-\beta<T_i,\\
                     \min(T_i,\beta)&\alpha-\beta\ge T_i,\end{cases}\\
 q_i&=r_i+\sum_{i<j<n}(T_j+r_j),\qquad p_i=q_i+T_i-r_i,\\
 A_i&=p_i+a_i+r_i,\qquad C_i=q_i+b_i-r_i .
\end{align*}
For \eqref{gapint} take $d_i=t(A_i-C_i)$. Indeed
$g=(2\alpha-2\beta-1)_+$, $\theta\le1$ and
\[
 0\le r_i\le T_i\le T_0\le\min(1/2,1-\alpha+\beta)
 =\tfrac12(1-g).
\]
By monotonicity and the Lipschitz bound for the positive part,
\[
 0\le a_i-b_i\le\tfrac12(h_{i-1}-h_{i+1})\le g,
 \qquad 0\le A_i-C_i=T_i+r_i+a_i-b_i\le1 .
\]
Thus the $d_i$ are measurable, fixed before the draws and
bounded by $t$, as required by Corollary~\ref{res:sitgap}.
Use the notation
\[
 \|a\|_p^2=\sum_{i<n}\int_1^p a_i(y)^2\frac{\dd y}{y},
 \qquad B=\|a\|_p^2+\|b\|_p^2 .
\]
Then $\|p_\bullet\|_p^2+\|q_\bullet\|_p^2\le32s^3$ since
$p_i,q_i\le n+1$, $n\log p\le s$ and $n\le s$.

\paragraph{Local variational inequalities used.}
We specify the inputs for the calculation. For data $z_v$ at
distinct nodes, let $W$ be the interpolating filtration before
evaluation. Write $\ell_v(z,\xi)$ for the local pairing
defined by \eqref{eq:longjets}, and $D(\xi)$ for the integral
of the relaxed degree of its steps. For $D(\xi)<\infty$ we prove
\begin{equation}\label{variational}
 \Phi(\xi):=\sum_v\ell_v(z_v,\xi)-D(\xi)\le[\xi,W],
 \qquad \Phi(W)=\|W\|^2 .
\end{equation}
The bracket is the metric pairing of Section~\ref{sec:geometry}.
In particular $2\Phi(\xi)-\|\xi\|^2\le\|W\|^2-
\operatorname{dist}(\xi,W)^2$. Evaluation at zero gives
$\mathcal I_p((z_v)_v)(0)$ by construction.
The local pairing is $\|z\|$-Lipschitz in $\xi$, and deleting
one node changes $W$ by at most the norm of its datum. In particular $\|W\|\le\sum_v\|z_v\|$.

\paragraph{Counting the conditions on a test step.}
We derive \eqref{variational} for every test of finite degree.
First let $z_v$ have integral jumps and integral radii $R_v$.
Write $R=\sum_v R_v$ and use homogeneous polynomials in two
variables over the infinite coefficient field $K$. In degree $e-1$
let $V_e$ consist of sections whose first $2R_v$ Taylor coefficients
at each $v$ lie in
\[
 A_v=\bigoplus_{0\le i<2R_v}(z_v)_{R_v-i}.
\]
Put $V_0=0$. A local parameter and a trivialization are understood
also at infinity. Multiplication by a local unit preserves this
condition in both directions by triangularity.

A saturated step $\mathfrak b$ consists of spaces $b_e$ in
degree $e-1$, with $b_0=0$, satisfying
\[
 b_e=\{F:LF\in b_{e+1}\}
 \quad(e\ge0,\quad L\text{ a nonzero linear form}).
\]
Thus multiplication by $L$ carries $b_e$ into $b_{e+1}$,
and division is allowed whenever the quotient is polynomial.
For a point $s$ write $\mathfrak b(s)$ for the increasing join
of the evaluation images and $J_s^j\mathfrak b$ for that of
the first $j$ Taylor coefficients in a common trivialization.
With $r$ the additive rank, set
\[
 r_b=\sup_{e\ge0}\big(r(b_{e+1})-r(b_e)\big),\qquad
D_b=\sup_{e\ge0}\big(e r_b-r(b_e)\big)\in[0,\infty].
\]
\begin{lemma}[Rank loss from simultaneous jet conditions]
For\label{res:sitloss} every saturated step $\mathfrak b$ one has
$r(J_s^j\mathfrak b)=jr_b$ at every $s$, even if $D_b=\infty$.
For integral data as above and $D_b<\infty$, the local
conditions $A_v$ and sections $V_E$ satisfy
\begin{align}
 \ell_v(z_v,\one_{\mathfrak b})
   &=r(J_v^{2R_v}\mathfrak b\cap A_v)-R_vr_b,\notag\\
 \sum_v\ell_v(z_v,\one_{\mathfrak b})-D_b
   &=\lim_{E\to\infty}\big(r(b_E\cap V_E)-(E-R)r_b\big).
   \label{eq:jetdeficit}
\end{align}
\end{lemma}
\begin{proof}
Let $L_s$ be a nonzero linear form vanishing at $s$. Saturation gives
\[
 \ker(\operatorname{ev}_s|_{b_{e+1}})=L_s b_e,\qquad
 \ker(\text{first $j$ coefficients at }s\text{ on }b_e)
 = L_s^j b_{e-j}\quad(e\ge j).
\]
Taking ranks and using the increasing evaluation images gives
\[
 r(b_{e+1})-r(b_e)\uparrow r(\mathfrak b(s))=r_b,\qquad
 er_b-r(b_e)\uparrow D_b.
\]

Use a linear form $M$ nonvanishing at $s$ to trivialize
degree $e-1$ by $M^{e-1}$. Multiplication by $M$ preserves the
local coefficients, so the finite jet images increase. Hence
\[
 r(J_s^j\mathfrak b)
 =\lim_{e\to\infty}\big(r(b_e)-r(b_{e-j})\big)
 =\lim_{e\to\infty}\sum_{i=1}^j
       \big(r(b_{e-i+1})-r(b_{e-i})\big)=jr_b .
\]

For simultaneous jets take $M$ nonvanishing at every node,
possible since $K$ is infinite. Distinct nodes give pairwise
coprime $L_v$. Thus for $e\ge 2R$ the kernel on $b_e$ is
$\big(\prod_v L_v^{2R_v}\big)b_{e-2R}$ by successive division.
Writing $r_e=r(b_e)$, we have
\[
 \lim_{e\to\infty}(r_e-r_{e-2R})
 =\lim_{e\to\infty}\sum_{i=1}^{2R}(r_{e-i+1}-r_{e-i})
 =2Rr_b=\sum_v r(J_v^{2R_v}\mathfrak b).
\]
Let $I_e$ be the simultaneous jet image of $b_e$,
$J=\bigoplus_v J_v^{2R_v}\mathfrak b$ and
$A=\bigoplus_v A_v$. Since $I_e\subset J$, modularity gives
\[
 0\le r(J\cap A)-r(I_e\cap A)\le r(J)-r(I_e)\to0 .
\]
The preimage of $A$ in $b_e$ is $b_e\cap V_e$. Its map
onto $I_e\cap A$ has the same kernel as the map from $b_e$
onto $I_e$, whence
\[
 r(b_e)-r(b_e\cap V_e)=r(I_e)-r(I_e\cap A).
\]
Passing to the limit gives
\[
 \lim_{e\to\infty}\big(r(b_e)-r(b_e\cap V_e)\big)
 =\sum_v\big(2R_vr_b-r(J_v^{2R_v}\mathfrak b\cap A_v)\big).
\]
For now put
\[
 c_v=r(J_v^{2R_v}\mathfrak b\cap A_v)-R_vr_b .
\]
Since $\sum_vR_v=R$, the loss just computed is $Rr_b-\sum_v c_v$.
Subtracting it from $r(b_E)-(E-R)r_b\to Rr_b-D_b$ gives
\[
 \lim_{E\to\infty}\big(r(b_E\cap V_E)-(E-R)r_b\big)
 =\sum_v c_v-D_b .
\]
The identification $c_v=\ell_v(z_v,\one_{\mathfrak b})$
in \eqref{eq:longjets} below completes \eqref{eq:jetdeficit}.
Its proof uses only the single-point rank $jr_b$ proved above.
\end{proof}

\paragraph{Ranks at a general point.}
We detail the space in which the tests take their values.
Saturation below is with respect to products of linear forms.
\begin{lemma}[Intersection rank at a general point]
For\label{res:sitgeneric} two saturated steps $b,c$ put $(b\cap c)_e=b_e\cap c_e$.
No finiteness of the deficit is needed for the identities
\[
 \lim_{s\ {\rm cofinite}}r(b(s)\cap c(s))=r_{b\cap c},
 \qquad
 r(b(s)\cap c(s))\ge r_{b\cap c}.
\]
\end{lemma}
\begin{proof}
Inverse images under multiplication by a linear form commute
with intersection, so $b\cap c$ is saturated. Its evaluation
has rank $r_{b\cap c}$ by the case $j=1$ of
Lemma~\ref{res:sitloss}. The inclusion
$(b\cap c)(s)\subset b(s)\cap c(s)$ gives the lower bound.
A form of degree $e-1$ vanishing at $e$ distinct points
is zero. Applying this injectivity to $b_e+c_e$ gives
\[
 r(b_e)+r(c_e)-r((b\cap c)_e)
 \le\sum_{i=1}^e r\big(b(s_i)+c(s_i)\big)
 \le e(r_b+r_c-r_{b\cap c}).
\]
If infinitely many points had intersection rank at least
$r_{b\cap c}+\epsilon$, choosing all $s_i$ among them would give
\[
 \frac{r(b_e)+r(c_e)-r((b\cap c)_e)}e
 \le r_b+r_c-r_{b\cap c}-\epsilon .
\]
For $u=b,c,b\cap c$ the successive increments
$r(u_{i+1})-r(u_i)$ are the ranks of the increasing
evaluation images by saturation. Their means therefore give
$r(u_e)/e\to r_u$ even if $D_u=\infty$. Taking limits
would give $0\le-\epsilon$.
\end{proof}

For the saturated sum $w=b\vee c$ put
\[
 U_{e,H}=\{F:\deg F=e-1,\ HF\in b_{e+h}+c_{e+h}\},
 \qquad w_e=\bigvee_H U_{e,H},
\]
where $H$ ranges over nonzero products of linear forms of
degree $h$, including $1$. Here forms of a prescribed degree
include zero and $w_0=0$. We prove $r_w=r_b+r_c-r_{b\cap c}$.
Fix $e\ge1$ and $H$, and write $U=U_{e,H}$.
At each $s$ with $H(s)\ne0$ we have
$\operatorname{ev}_s U\subset b(s)+c(s)$ by division by
$H(s)$. Choose $e$ distinct such points. Injectivity of
evaluation at these points and the preceding lemma give
\[
 r(U)\le\sum_{i=1}^e r(b(s_i)+c(s_i))
       \le e(r_b+r_c-r_{b\cap c}).
\]
The spaces are directed by divisibility of $H$, so the bound
persists in their join. For a scalar map $A$ and $S\subset S'$,
\[
 r(A^{-1}S')-r(A^{-1}S)
 =r(S'\cap\operatorname{im} A)-r(S\cap\operatorname{im} A)
 \le r(S')-r(S).
\]
Thus inverse images commute with directed joins in rank.
For each nonzero linear form $L$,
\[
 L U_{e,H}\subset U_{e+1,H},\qquad
 L^{-1}(U_{e+1,H})=U_{e,HL}.
\]
The products $HL$ are cofinal under divisibility, so
$L^{-1}(w_{e+1})=w_e$. Every saturated upper bound of $b,c$
contains each $U_{e,H}$ by division, proving minimality.
Since $r(w_e)/e\to r_w$, the bound on $r(U)$ gives
$r_w\le r_b+r_c-r_{b\cap c}$.

Write $u=b\cap c$, $w=b\vee c$ for the meet and saturated sum.
The degreewise inclusions give
\[
 r(b_e)+r(c_e)=r(u_e)+r(b_e+c_e)\le r(u_e)+r(w_e).
\]
Divide by $e$ and let $e\to\infty$ to get the reverse bound
$r_w\ge r_b+r_c-r_u$. The rank increment argument in
Lemma~\ref{res:sitloss} uses only saturation for this limit.
Subtracting from $e(r_b+r_c)=e(r_u+r_w)$ and taking limits
gives $D_u+D_w\le D_b+D_c$. Thus steps of finite deficit are
closed under both operations.

In fact for such steps and any finite set $T$ of $h$ points,
\[
 D_u+D_w+\sum_{s\in T}\big(r(b(s)\cap c(s))-r_u\big)
 \le D_b+D_c .
\]
Indeed the kernel of evaluation on $T$ in $b_{e+h}+c_{e+h}$
is contained in $(\prod_{s\in T}L_s)w_e$ by saturation. Hence
\[
 r(b_{e+h})+r(c_{e+h})-r(u_{e+h})
 \le r(w_e)+\sum_{s\in T}r(b(s)+c(s)).
\]
Subtract $(e+h)r_w$ and pass to the limit.

Use the step distance $\delta(b,c)=r_b+r_c-2r_{b\cap c}$,
identifying distance zero.
By Lemma~\ref{res:sitgeneric}, this distance equals the cofinite
limit of the fibre distances and bounds each of them.
The preceding
identities give the modular rank formula and contraction of meet
and join.

For example, put $m=b\cap c$. Modularity gives
\[
 r_{b\cap u}-r_{m\cap u}
 =r_{(b\cap u)\vee m}-r_m\le r_b-r_m .
\]
Adding the inequality with $b,c$ exchanged gives contraction
of meet. The order-dual calculation gives contraction of join.
Consequently these operations pass to the completion.
Increasing or decreasing
sequences converge there by convergence of their ranks.

For finite graded flags the pairing is the cofinite limit of
fibre pairings. Indeed write the two weights as constants plus
positive linear combinations of upper step indicators. The
constant terms are unchanged in the pairing, and each mixed
term has a nonnegative coefficient multiplying an intersection
rank. By Lemma~\ref{res:sitgeneric} these ranks can only
increase at a given fibre and converge to the original ranks
in the cofinite limit. Thus
\[
 [x(s),y(s)]\ge[x,y],\qquad
 \|x(s)\|=\|x\|,\qquad d(x(s),y(s))\le d(x,y).
\]
In particular,
for graded flags $x,y$ and finite approximants $x',y'$,
\[
 |[x(s),y(s)]-[x'(s),y'(s)]|
 \le d(x,x')\|y\|+\|x'\|d(y,y').
\]
The bound is uniform in $s$, so the cofinite limit formula
persists under completion.

\begin{lemma}[Evaluation after saturation]
Let\label{res:sitfiber} $B[e]$ be the saturation of the graded space generated
by $V_e$ for $e\ge1$. Then
\begin{equation}\label{eq:satfibre}
 B[e](s)=\operatorname{ev}_s V_e,\qquad
 r_{B[e]}=r(V_e)-r(V_{e-1})\qquad(s\text{ outside the nodes}).
\end{equation}
\end{lemma}
\begin{proof}
Let $U_j$ be the span of products of $V_e$ by forms
of degree $j\ge0$. Take linear forms $L,M$ with $L$ vanishing
simply at $s$ and $M(s)=1$ in our trivialization. Then
\[
 U_{j+1}=L U_j+M^{j+1}V_e,\qquad
 U_{j+1}\cap\ker\operatorname{ev}_s=L U_j .
\]

For the second equality use modularity, since $LU_j$ lies
in the kernel. On $V_e$ the kernel is $LV_{e-1}$ because
$L$ is a local unit at each node. For $e=1$ both spaces
in this kernel identity are zero. Hence
\[
 M^{j+1}V_e\cap\ker\operatorname{ev}_s
 =LM^{j+1}V_{e-1}\subset LU_j
\]
by $MV_{e-1}\subset V_e$. In particular
$r(U_{j+1})-r(U_j)=r(\operatorname{ev}_s V_e)$.

To allow a denominator $H$, consider the forms $F$ of degree
$n-1$ with $HF$ in the graded space before saturation.
We may
take $n\ge e$ by multiplying $F$ by a power of $M$.
Write
$H=L^aH_0$ with $H_0(s)\ne0$.

For $1\le k\le a$, if $L^kH_0F\in U_{m+k}$ with
$m=n-e+\deg H_0\ge0$, then
\[
 L^kH_0F\in U_{m+k}\cap\ker\operatorname{ev}_s=L U_{m+k-1}.
\]
Cancel $L$ and descend to $H_0F\in U_m$. Since
$\operatorname{ev}_s U_m=\operatorname{ev}_s V_e$, division
by $H_0(s)$ gives the required inclusion for this denominator.
This calculation uses only images and inverse
images of coefficient spaces under scalar matrices.

It passes
to the directed join since the increase in image rank is
bounded by the increase in the rank of the source.
The reverse
inclusion follows from the generators.
The kernel on $V_e$
is $L V_{e-1}$, giving the rank in \eqref{eq:satfibre}.
\end{proof}

\paragraph{The jet expression for the local functional.}
\begin{lemma}[Local functional from jets]
For\label{res:sitjet} bounded local data $z$, write $J_n b$ for the limiting $n$-jet at $v$ in a fixed local
coordinate. For a finite graded flag $\xi$ use these images step
by step to form $J_n\xi$. On the $n$ coefficient spaces use
\[
 T_n(z)=\bigoplus_{i=0}^{n-1}(z+i),
\]
where $+i$ translates all weights by $i$. Use additive rank
on the direct sum. At level zero one has
\begin{equation}\label{eq:longjets}
 \ell_v(z,\xi)=
 \lim_{n\to\infty}\frac{[T_n(z),J_n\xi]-[T_n(0),J_n\xi]}n .
\end{equation}
This formula defines the left side for real data and agrees
with the integral count above.
\end{lemma}
\begin{proof}
First take $\xi=\one_b$ for a saturated step $b$.
We use only $r(J_n b)=n r_b$, valid also when $D_b=\infty$.
Use $T=L/M$ with $L(v)=0$, $M(v)\ne0$ and $L,M$ independent. Truncation
$J_n b\to J_j b$ is onto in rank for $0\le j<n$, since it maps
each finite-degree image onto the corresponding shorter image.
Multiplication of sections by $L^j$ gives
$T^jJ_{n-j}b$ in the kernel in the trivialization by $M$.
A change of local parameter multiplies $T^j$ by a unit,
and units preserve these jet spaces since they are stable
under truncated polynomials in $T$ by multiplication of
sections and passage to the join.
By the single-point rank formula in the first assertion of
Lemma~\ref{res:sitloss}, the kernel has rank
$nr_b-jr_b=(n-j)r_b$, equal to that of $T^jJ_{n-j}b$. Thus
\[
 \ker(J_n b\longrightarrow J_j b)=T^j J_{n-j}b
 \qquad\text{in rank}.
\]
Thus after imposing zero initial coefficients any following
block carries the jet of its own length. For $j=n$ the
truncation is the identity. We take $J_0 b=0$.

In this local calculation let $R\ge1$ be an integral bound
for the weights of $z$ in absolute value, and take $n\ge2R$.
Write $A_v=\bigoplus_{i<2R}z_{R-i}$ for this radius.
If the weights of $z$ are integral, the numerator is
\[
 \sum_{a\in\Z}
 \big\{r(J_n b\cap T_n(z)_a)-r(J_n b\cap T_n(0)_a)\big\}.
\]
For $R\le a\le n-R$ both intersections require the first
$a-R$ coefficients to vanish and leave the positions from
$a+R$ on free of further conditions.
After removing the initial zeros the remaining jet has length
$n-a+R$. Truncate it to length $2R$. At the original position
$i=a-R+j$ the condition for the first intersection is
$z_{a-i}=z_{R-j}$, and for the second it is vanishing if
$j<R$, with no condition for $j\ge R$.
The truncation is onto $J_{2R}b$ in rank and both intersections
are inverse images of these conditions. Hence their common
kernel has rank $(n-a-R)r_b$ and their images have ranks
$r(J_{2R}b\cap A_v)$ and $Rr_b$, respectively. Thus the difference is
\[
 \big((n-a-R)r_b+r(J_{2R}b\cap A_v)\big)
 -\big((n-a-R)r_b+Rr_b\big)
 =r(J_{2R}b\cap A_v)-Rr_b .
\]

For each integer $a$ the two
intersection ranks lie between $f(a+R)$ and $f(a-R)$, where
\[
 f(k)=r(J_n b\cap T_n(0)_k)
     =\big(n-\min(n,\max(0,k))\big)r_b .
\]
Their difference thus has absolute value at most $2Rr_b$
and vanishes for $a\le-R$ or $a\ge n+R$. At most $4R+2$
terms outside the interior range remain. Writing $N_n(z,b)$
for the numerator and $c_R=r(J_{2R}b\cap A_v)-Rr_b$, we have
\[
 |N_n(z,b)-(n-2R+1)c_R|\le(4R+2)2Rr_b,\qquad
 |c_R|\le Rr_b .
\]
Hence $N_n(z,b)/n=c_R+O(R^2 r_b/n)$. In particular $c_R$
is independent of the chosen integral bound, also for the
zero datum where the radius may be taken to be zero.

For bounded real weights put $R=\lceil\|z\|_\infty\rceil+1$.
At $a=j+u$, $j\in\Z$, $0<u\le1$, a weight $x$ of $z$
contributes at coefficient $i$ precisely when
$\lfloor x-u\rfloor+i\ge j$. Applying the floor to all weights,
we therefore obtain
\[
 N_n(z,b)=\int_0^1
 \big(N_n(\lfloor z-u\rfloor,b)-N_n(\lfloor-u\rfloor,b)\big)\dd u .
\]
The second term is for the constant weight $-1$. This
subtraction shifts the reference flag as well as the datum.
The two integral calculations have the same bound $R$, hence
the normalized error is $O(R^2r_b/n)$ uniformly in $u$.
The formula
for general finite $\xi$ follows by taking the bottom weight
times the full-space expression and the successive positive
weight differences times the step expressions.
\end{proof}

\begin{lemma}[Variation in the datum and the test]
For\label{res:sitmixed} bounded data $z,z'$ and finite graded tests $\xi,\eta$ put
$\Delta(\xi)=\ell_v(z',\xi)-\ell_v(z,\xi)$. Then
\begin{equation}\label{eq:jetmixed}
 |\Delta(\xi)-\Delta(\eta)|\le d(z,z')d(\xi,\eta).
\end{equation}
\end{lemma}
\begin{proof}
The jet ranks give
\[
 \|J_n\xi\|^2=n\|\xi\|^2,\qquad
 [J_n\xi,J_n\eta]\ge n[\xi,\eta],\qquad
 d(T_n(z),T_n(z'))^2=n d(z,z')^2 .
\]

Indeed write $b_i,c_j$ for the steps above the bottom weights and
$\alpha_i,\beta_j$ for the corresponding positive weight jumps.
Since $r(J_n b)=nr_b$, the terms involving bottom weights cancel, giving
\[
 [J_n\xi,J_n\eta]-n[\xi,\eta]
 =\sum_{i,j}\alpha_i\beta_j
 \big(r(J_n b_i\cap J_n c_j)-n r_{b_i\cap c_j}\big)\ge0
\]
by $J_n(b_i\cap c_j)\subset J_n b_i\cap J_n c_j$.
Indeed $b_i\cap c_j$ is saturated, so the first assertion of
Lemma~\ref{res:sitloss} gives
$r(J_n(b_i\cap c_j))=n r_{b_i\cap c_j}$ without any
assumption on the deficits.
For $\eta=\xi$ all the steps are nested and the jet of each
meet is the smaller jet space, giving equality.
Thus $d(J_n\xi,J_n\eta)\le\sqrt n\,d(\xi,\eta)$.
In $T_n$ the common translation on each component preserves
distance and the squared distances add.
Write $L_n$ for the quotient in \eqref{eq:longjets}.
The terms involving $T_n(0)$ cancel. By \eqref{eq:rankquad},
\[
 \begin{aligned}
 &n\left|(L_n(z',\xi)-L_n(z,\xi))-
           (L_n(z',\eta)-L_n(z,\eta))\right|\\
 &\quad\le d(T_n(z'),T_n(z))\,d(J_n\xi,J_n\eta)
 \le n\,d(z,z')d(\xi,\eta).
 \end{aligned}
\]
Divide by $n$ and apply Lemma~\ref{res:sitjet}.
\end{proof}
Before passing to the limit the same proof, with one comparison
test or one comparison datum equal to zero, gives
\[
 \begin{aligned}
 |L_n(z,\xi)-L_n(z',\xi)|&\le d(z,z')\|\xi\|,\\
 |L_n(z,\xi)-L_n(z,\eta)|&\le\|z\|d(\xi,\eta).
 \end{aligned}
\]
For bounded approximants $z_k\to z$ and finite tests
$\xi_k\to\xi$ the two estimates give
\[
 \sup_{n\ge1}|L_n(z,\xi)-L_n(z_k,\xi_k)|
 \le d(z,z_k)\|\xi\|+\|z_k\|d(\xi,\xi_k)\to0,
\]
where each $L_n$ is extended by continuity. For a fixed
approximating pair the limit as $n\to\infty$ exists by
Lemma~\ref{res:sitjet}. Thus $L_n(z,\xi)$ is Cauchy, by
first fixing $k$ to control the uniform error and then taking
both jet lengths large. Passing to the limit gives
\eqref{eq:jetmixed} on the completions.

For a constant graded flag $\bar y$ one has
$J_n\bar y=y^{\oplus n}$, since all its coefficient spaces
are independent copies of the same step. Consequently
\[
 L_n(z,\bar y)=\frac1n\sum_{i=0}^{n-1}
 \big([z+i,y]-[0+i,y]\big)=[z,y]=\ell_v(z,\bar y),
\]
as the two contributions $i\,m(y)$ cancel.
For arbitrary $y$, apply \eqref{eq:superpair} to
$T_n(z\boxplus y)=T_n(z)\boxplus J_n\bar y$ to obtain
\begin{equation}\label{eq:jetincrement}
 \ell_v(z\boxplus y,\xi)\ge\ell_v(z,\xi)+[\bar y,\xi].
\end{equation}
Indeed $[J_n\bar y,J_n\xi]\ge n[\bar y,\xi]$.
To prove concavity, let $z_t$ be the point at parameter
$t\in[0,1]$ on the segment from $z$ to $z'$. On each
coefficient space translation by $i$ preserves that segment,
so $T_n(z_t)$ lies at the same parameter between $T_n(z)$ and
$T_n(z')$. Pairing against $J_n\xi$ and subtracting the common
reference term yields
\[
 L_n(z_t,\xi)\ge(1-t)L_n(z,\xi)+tL_n(z',\xi).
\]
Pass to the limit to obtain the same inequality for $\ell_v$.

A useful stronger form for a nearly maximizing test $\zeta$ is
\begin{equation}\label{eq:jetresidual}
 [\zeta,\xi]-\Delta(\xi)\le
 \|\xi\|\sqrt{d(z,z')^2+\|\zeta\|^2-2\Delta(\zeta)} .
\end{equation}
In fact for $t>0$ use homogeneity in the test and
Lemma~\ref{res:sitmixed}, extended by continuity, to obtain
\[
 2\Delta(\zeta)-2t\Delta(\xi)
 \le d(z,z')^2+\|\zeta\|^2-2t[\zeta,\xi]+t^2\|\xi\|^2 .
\]
Put $A=d(z,z')^2+\|\zeta\|^2-2\Delta(\zeta)$.
Since $\Delta(0)=0$, \eqref{eq:jetmixed} gives
$A\ge(d(z,z')-\|\zeta\|)^2$. Hence
\[
 [\zeta,\xi]-\Delta(\xi)
 \le\inf_{t>0}\left(\frac A{2t}+\frac t2\|\xi\|^2\right)
 =\sqrt A\,\|\xi\|.
\]
For $A=0$ take $t\downarrow0$, and for $\xi=0$ take $t\to\infty$.

\paragraph{Equality on the steps of the interpolant.}
Return to the total radius $R=\sum_v R_v$. For integral data
define $W_{R+1-e}=B[e]$ for $e\ge1$ and take the higher
integral steps to be zero. These steps are nested by
multiplication by linear forms. If $e>2R$, the multiples of
$\prod_v L_v^{2R_v}$ already give the full fibre away from the
nodes, so $B[e]$ is the full step in the rank metric.
At an off-node point $s$,
Lemma~\ref{res:sitfiber} identifies its fibre. Since division by
$L_s$ preserves the conditions at every node, we have
\[
 r(b_e\cap V_e)-r(b_{e-1}\cap V_{e-1})
 \le r\big(\mathfrak b(s)\cap W_{R+1-e}(s)\big).
\]
Indeed the kernel of evaluation on $b_e\cap V_e$ is
$L_s(b_{e-1}\cap V_{e-1})$, by saturation and the unit
condition. For $E\ge2R$, write $B[i]$ for the step of index
$R+1-i$. Since $W(s)$ has integral weights in $[-R,R]$,
\[
 \sum_{i=1}^E r\big(\mathfrak b(s)\cap B[i](s)\big)
 -(E-R)r_b=[\one_{\mathfrak b(s)},W(s)].
\]
In fact a weight $h$ occurs in exactly $E-R+h$ of the steps
in this sum. Summing the preceding rank inequality and subtracting
$(E-R)r_b$, first let $E\to\infty$ with $s$ fixed.
Lemma~\ref{res:sitloss} gives the limit on the left, while
the right side is independent of $E$ once $E\ge2R$.
Taking the cofinite limit in $s$ by Lemma~\ref{res:sitgeneric}
therefore gives
\[
 \sum_v\ell_v(z_v,\one_{\mathfrak b})-D_b
 \le[\one_{\mathfrak b},W].
\]

To justify using $B[e]$ itself as a test, fix $e\ge1$ and set
$\mathfrak b=B[e]$. Write $r_b=r(V_e)-r(V_{e-1})$ and
let $U_j$ be the span of products of $V_e$ by forms of degree $j$.
The kernel calculation in Lemma~\ref{res:sitfiber} gives
\[
 U_j\subset b_{e+j}\cap V_{e+j},\qquad
 r(U_j)=r(V_e)+jr_b .
\]
Consequently the nondecreasing deficits satisfy
\[
 (e+j)r_b-r(b_{e+j})\le e r_b-r(V_e),\qquad
 D_b\le e r_b-r(V_e)<\infty .
\]
For $E\ge\max(e,2R)$, nesting and \eqref{eq:satfibre} give
\[
 \sum_{i=1}^E r(\mathfrak b(s)\cap B[i](s))
 =\sum_{i=1}^e\big(r(V_i)-r(V_{i-1})\big)+(E-e)r_b
 =r(V_e)+(E-e)r_b .
\]
For the reverse inequality use $U_j\subset b_{e+j}\cap V_{e+j}$
with $E=e+j$ in \eqref{eq:jetdeficit}. We obtain
\[
 \begin{aligned}
 r(V_e)-(e-R)r_b
 &\le\lim_{j\to\infty}
   \big(r(b_{e+j}\cap V_{e+j})-(e+j-R)r_b\big)\\
 &\le [\one_{\mathfrak b},W]\le r(V_e)-(e-R)r_b .
 \end{aligned}
\]
The zero step is immediate.

Integrate over the steps $\mathfrak b=\xi_a$ of a finite
filtration. On the left subtract $\one_{a<0}\sum_v m(z_v)$
inside the integral, and on the right subtract $\one_{a<0}m(W)$.
For the full step $D_b=0$ and $r_b=1$. The simultaneous Taylor
count gives
\[
 r(V_E)=E-\sum_v(R_v-m(z_v))\qquad(E\ge2R).
\]
Indeed the unrestricted simultaneous jet map is onto by
polynomial interpolation with multiplicities, and
$r(A_v)=R_v+m(z_v)$. Its total loss of rank is
$\sum_v(2R_v-r(A_v))$. Summing the ranks of the first $E$
steps of $W$ gives $m(W)=r(V_E)-(E-R)=\sum_v m(z_v)$.
Thus the subtractions agree and the two integrands vanish
on both tails. We have proved
\[
 \sum_v\ell_v(z_v,\xi)-\int_\R D_{\xi_a}\dd a\le[\xi,W]
\]
for finite graded tests with steps of finite deficit, with
equality for $\xi=W$. The degree here is computed before
relaxation.

\paragraph{Changing the Frobenius level.}
Take the perfect coefficient field of characteristic $p$ and
$q=p^f$. Pull back by $X\mapsto X^q$, acting trivially on vector
coefficients. Choose a target chart with infinity away from
the nodes. On the source take the $q$th roots of its coordinate
forms after pullback, possible since the field is perfect.
Thus the target coordinate pulls back to $X^q$.
The degree $<e$ space is
\[
 (F_q b)_e=\bigoplus_{0\le i<q} X^i
 b_{\max(0,\lceil(e-i)/q\rceil)}(X^q).
\]
In homogeneous coordinates this is the graded space generated
by all pulled back forms. Indeed in the affine chart any
monomial multiplier is $X^i(X^q)^j$ with $0\le i<q$,
and the second factor is absorbed by $b$ with the displayed
degree bound. This description is independent of the chart
and gives $F_{q'}F_q=F_{q'q}$.
Write $n_i(e)=\max(0,\lceil(e-i)/q\rceil)$.
For saturation suppose $(X-a)H\in(F_qb)_e$, $\deg H<e-1$.
Write $H=\sum_{i<q}X^i H_i(X^q)$ and put $Z=X^q$.
Multiplication by $(X-a)^{q-1}$ gives
\[
 (Z-a^q)H_i(Z)\in b_{n_i(e+q-1)},\qquad
 n_i(e+q-1)=n_i(e-1)+1\quad(e\ge1).
\]
Division in $b$ gives $H_i\in b_{n_i(e-1)}$, as required.
For division at infinity the degree bound on $H_i$ drops
by one exactly when $n_i(e)>n_i(e-1)$. In that component
use saturation of $b$ at infinity.

For $e=qn$ all summands have the same degree bound $n$. Thus
\[
 r((F_qb)_{qn})=q r(b_n),\qquad
 r_{F_qb}=r_b,\qquad
 qn r_b-r((F_qb)_{qn})=q\big(nr_b-r(b_n)\big).
\]
Indeed the first equality gives the second by division by $qn$
and passage to the limit, since the rank increments increase
to the rank of the step. The deficits are nondecreasing, so
the last equality gives $D_{F_q b}=qD_b$ by cofinality.
The summands have disjoint monomial indices modulo $q$, so
$F_q(b\cap c)=F_q b\cap F_q c$. Hence the step distance is preserved.
At $a=v^{1/q}$ put $T=X-a$. In forming the limiting jet take
the cofinal degree bounds $e=qm$. All $q$ components then use
$b_m$. The triangular change from $X^i$ to $T^i$ preserves
their direct sum, and $X^q-v=T^q$. The coefficient of
$T^{i+qj}$ in $T^i B((a+T)^q)$ equals the coefficient of
order $j$ of $B$ at $v$. Passing to the increasing join gives
\[
 J_{qn}(F_q b)=\bigoplus_{i=0}^{q-1} T^i (J_n b)(T^q).
\]
For a finite flag $\xi$ write
\[
 B_n(z,\xi)=[T_n(z),J_n\xi]-[T_n(0),J_n\xi],
\]
with the point of evaluation understood. On copy $i$ the weights
are $q(z+j)+i$ and $qj+i$, respectively. The scalar $i$ contributes
the same multiple of the mean in both terms. Additivity of rank gives
\[
 B_{qn}(qz,F_q\xi)=\sum_{i=0}^{q-1}q B_n(z,\xi)=q^2 B_n(z,\xi).
\]
Divide by $qn$ and let $n\to\infty$ to obtain
$\ell_{v^{1/q}}(qz,F_q\xi)=q\ell_v(z,\xi)$.
The constant coefficient in the same decomposition gives
$(F_q b)(v^{1/q})=b(v)$, since only the term $i=0$ in the
$T$-basis contributes.
Changing the affine chart does not affect this computation.
The change of parameter and multiplication by a local unit
on jets are invertible triangular operations preserving all
the steps of $T_n(z)$, since the allowed spaces increase with
the index.

Now identify a step $b$ at level $f$ with $F_{p^h}b$ at level
$f+h$, and denote its image by $G_f b$.
Complete this increasing
union of finite-deficit step lattices in $\delta$.
Meets are
preserved by pullback, and joins are preserved by inclusion
and equality of ranks.

Use filtrations on the resulting lattice.
Finite flags from the union are dense.
Indeed approximate a
finite nested list of steps individually at one common level
and replace each by the join of its approximants and the
approximants of all smaller steps.

The error is at most the sum
of the individual errors.
For fixed weights convergence of the
steps implies convergence of the flags by the joint rank formula.
General flags are then reached by clipping and rounding.
For a representative $G_f\xi$ set
\[
 \ell_v(z,G_f\xi)=q^{-1}\ell_{v^{1/q}}(qz,\xi).
\]
Compatibility follows from the scaling of $\ell$ above.
In \eqref{eq:jetmixed} the factor $q$ in the datum distance
cancels the normalization $q^{-1}$. In \eqref{eq:jetincrement}
use $qz,qy$ and the constant test $\overline{qy}$.
For \eqref{eq:jetresidual} apply the finite-level bound to
$qz,qz'$ with tests $q\zeta,\xi$. If $\Delta$ denotes the
normalized local difference, the radicand becomes
\[
 q^2\big(d(z,z')^2+\|\zeta\|^2-2\Delta(\zeta)\big).
\]
Division by $q$ gives the desired bound. The estimates pass to
the completion by continuity, with evaluation at $v^{1/q}$
extending by contraction.

For integral data at level zero the interpolation at the inverse
images of the nodes with weights $qz$ gives the flag $qW$ in the
union. In fact the proof of \eqref{eq:frobinterp} applies to any
finite number of nodes, using the same decomposition into $q$
summands at every node. Thus by Lemma~\ref{res:sitfiber}
the fibres agree off the nodes. For two finite flags at a
common level, Lemma~\ref{res:sitgeneric} applied to each pair
of steps gives
\[
 d(\xi,\eta)^2=\lim_{s\ \mathrm{cofinite}}d(\xi(s),\eta(s))^2
\]
by the joint rank formula, since inverse Frobenius permutes
the points. This proves equality of the flags.

\paragraph{Relaxing the degree one step at a time.}
Put
\[
 D(x)=\sup_{\epsilon>0}\inf\{p^{-f}D_b:
            \delta(G_fb,x)<\epsilon,\ D_b<\infty\},
 \qquad D(\xi)=\int_\R D(\xi_a)\dd a .
\]
The relaxed degree is nonnegative and zero at the two extremes.
If $c<D(x)$, choose $\epsilon>0$ with the displayed infimum
greater than $c$. For $\delta(x,y)<\epsilon/2$ the ball of
radius $\epsilon/2$ about $y$ lies in that of radius $\epsilon$
about $x$. Thus $D(y)>c$, proving lower semicontinuity.
For $\xi_j\to\xi$, take a subsequence realizing the lower
limit and then one with step convergence almost everywhere,
as in Section~\ref{sec:filadd}. Fatou's lemma gives
\[
 D(\xi)\le\int_\R\liminf_j D((\xi_j)_a)\dd a\le\liminf_j D(\xi_j).
\]

For integral data the finite inequality at level $f$, divided
by $p^f$, is
\[
 L_z(\one_{G_f b})-p^{-f}D_b
 \le [\one_{G_f b},W],\qquad L_z(\xi)=\sum_v\ell_v(z_v,\xi).
\]
For $D(x)<\infty$ choose $f_j,b_j$ with
\[
 \delta(G_{f_j}b_j,x)<1/j,\qquad
 p^{-f_j}D_{b_j}\le D(x)+1/j .
\]
Each ball has infimum at most $D(x)$, so the choices can be
made separately. The indicator flags converge in distance since
their squared distance is the step distance. Subtracting
$D(x)+1/j$ instead of $p^{-f_j}D_{b_j}$ and passing to the limit gives
\[
 L_z(\one_x)-D(x)\le[\one_x,W].
\]
At a step $x=G_0B[e]$ of $W$ the finite equality gives
\[
 L_z(\one_x)-[\one_x,W]=D_{B[e]}\ge D(x).
\]
The preceding inequality gives the reverse bound. Thus
relaxation preserves the degree at these steps.

Let $\xi^H$ be $\xi$ with weights clipped to $[-H,H]$.
For $F=L_z$ or $F(\cdot)=[\cdot,W]$, one has
\[
 F(\xi^H)=\int_{-H}^H
 \big(F(\one_{\xi_a})-\one_{a<0}F(\one_{\rm full})\big)\dd a .
\]
The two full-step terms agree by the mean formula above.
This follows first for finite flags by summing
successive differences, then for a bounded flag by subdividing
the interval and taking endpoint steps.
The step approximations
converge except at rank discontinuities and the integrands are
bounded by $\sum_v\|z_v\|$ and $\|W\|$, respectively, before
subtraction.

Since $D$ vanishes at both extreme steps, integration gives
\[
 L_z(\xi^H)-\int_{-H}^H D(\xi_a)\dd a\le[\xi^H,W].
\]
Send $H$ to infinity using convergence of the clipped flags
and monotone convergence of the degree integrals.
For $\xi=W$ the step inequalities are equalities and the
finitely many steps have finite degree. This proves
\eqref{variational} without any joint choice of approximating
representatives for nested steps.

For data with $qz_v$ integral at level $f$, the preceding
argument starts at that level.
Write $V_f$ for the integral interpolant there. At every common
level $g\ge f$ the integral data are $p^g z_v$ at $v^{1/p^g}$,
and their interpolant represents $p^{g-f}G_f V_f$ by the
preceding compatibility. Dividing the step inequality at
level $g$ by $p^g$ gives
\[
 L_z(\one_{G_g b})-p^{-g}D_b
\le [\one_{G_g b},q^{-1}G_f V_f].
\]
Any earlier representative moves to level $g$ without changing
its normalized deficit. The same relaxation and integration
therefore apply to all tests.

Put $W_f=q^{-1}G_f V_f$ and denote the unrelaxed degree
at level $f$ by $D^{(f)}$. Write $L^{(f)}_{qz}$ for the
sum of the local terms at the points $v^{1/q}$. The definition
of the relaxed degree on each step and homogeneity in the
test give
\[
 D(W_f)\le q^{-2}D^{(f)}(V_f),\qquad
 L_z(W_f)=q^{-2}L^{(f)}_{qz}(V_f).
\]
Consequently the integral equality and the upper inequality
just proved imply
\[
 \|W_f\|^2=q^{-2}\big(L^{(f)}_{qz}(V_f)-D^{(f)}(V_f)\big)
 \le L_z(W_f)-D(W_f)\le\|W_f\|^2 .
\]
For general inputs use the clipped and rounded weights $D_fz_v$
of Section~\ref{sec:transfer}.

To see why the limit preserves
optimality, sum \eqref{eq:jetmixed} over the nodes to get
\[
 |(L_z-L_{z'})(\xi)-(L_z-L_{z'})(\eta)|
 \le\sum_v\operatorname{dist}(z_v,z'_v)
             \operatorname{dist}(\xi,\eta).
\]
For two solutions $W,W'$ at possibly different levels,
the two equalities and the tests against one another give
\[
 \begin{aligned}
 \|W\|^2-[W,W']&\le (L_z-L_{z'})(W),\\
 \|W'\|^2-[W,W']&\le (L_{z'}-L_z)(W').
 \end{aligned}
\]
Adding and using the distance formula gives
\[
 \operatorname{dist}(W,W')^2
 \le (L_z-L_{z'})(W)-(L_z-L_{z'})(W').
\]
Hence $d(W,W')\le\sum_v d(z_v,z'_v)$, including the case
$d(W,W')=0$. For the data $D_fz$ write $V_f$ for the
integral interpolant of $p^fD_fz$ at level $f$ and set
$W_f=p^{-f}G_fV_f$. These normalized solutions are Cauchy.
Write $W$ for their limit. For fixed $\xi$ of finite degree
the upper inequality passes to the limit by continuity.
Moreover
\[
 |L_{D_fz}(W_f)-L_z(W)|
 \le \|W_f\|\sum_v d(D_fz_v,z_v)
       +d(W_f,W)\sum_v\|z_v\|\longrightarrow0 .
\]
Lower semicontinuity now gives
\[
 D(W)\le\liminf_f D(W_f)
 =\lim_f\big(L_{D_f z}(W_f)-\|W_f\|^2\big)
 =L_z(W)-\|W\|^2 .
\]
In particular $D(W)<\infty$. Taking $\xi=W$ in the limiting
upper inequality gives $D(W)\ge L_z(W)-\|W\|^2$, hence equality.
At every $s$ contraction gives $W(s)=\lim_f W_f(s)$.
Off the nodes this is precisely the interpolation of
Section~\ref{sec:transfer}, by \eqref{eq:satfibre}.
At a node we use the fibres of the saturated steps in $V_f$
before taking this limit. The two-solution estimate applies
also to the limiting data and gives uniqueness. Inserting a
zero datum leaves $L_z$ unchanged by \eqref{eq:longjets},
so replacing $z_v$ by zero and deleting its node changes
the interpolant by at most $\|z_v\|$.

\paragraph{Change of variable by a rational map.}
We record how the local functional changes at a ramification point.

\begin{proposition}[Pullback of polynomial tests]
Let\label{res:intpull} $f$ be a nonconstant map of degree $d$ on the projective
line over $\mathbb F_p$. Write $e_s$ for its local multiplicity
at $s$, including the inseparable factor. On the completed
space of polynomial tests there is an isometry $f^*$ with
\begin{align}
 (f^*\xi)(s)&=\xi(f(s)),&
 D(f^*\xi)&\le dD(\xi),\label{eq:substd}\\
 \ell_s(e_s z,f^*\xi)&=e_s\ell_{f(s)}(z,\xi),&
 f^*\underline z&=\underline z .\label{eq:substjet}
\end{align}
\end{proposition}
\begin{proof}
Write $f=[F:G]$ with coprime forms of degree $d$ over $K$.
The ring $K[X,Y]$ is free over $K[F,G]$ on homogeneous lifts
$H_i$ of a graded basis modulo $(F,G)$. Reduction modulo
the ideal and induction on degree give spanning.

Coprimality gives
$\ker((A,B)\mapsto AF+BG)=K[X,Y](G,-F)$.
Hence the degrees $h_i=\deg H_i$ satisfy
\[
 \sum_i t^{h_i}=(1-t^d)^2/(1-t)^2 .
\]
Take a free module over the polynomial ring $K[U,V]$ with
both variables of degree $d$, mapping $U,V$ to $F,G$.
With one generator of degree $h_i$ for each $H_i$ its Hilbert series is
\[
 \frac{\sum_i t^{h_i}}{(1-t^d)^2}=\frac1{(1-t)^2}.
\]
Thus the surjection onto $K[X,Y]$ is injective in each degree.
The generator $1$ in degree zero in particular identifies
$K[U,V]$ with $K[F,G]$ under substitution.

For a saturated step $b$, in degree $m$ use the direct sum
of $H_i b_{j+1}(F,G)$ over $h_i+dj=m$, $j\ge0$.
Indeed for a form $A$ of degree $l$ write
\[
 AH_i=\sum_k H_k P_{ki}(F,G),\qquad
 d\deg P_{ki}=l+h_i-h_k\quad(P_{ki}\ne0).
\]
Since $P_{ki}b_{j+1}\subset b_{j+1+\deg P_{ki}}$ for each
nonzero term, the direct sum is closed under multiplication
by forms. It is precisely the graded module generated by the
substituted sections, independently of the chosen lifts.
We check saturation.

Let $A$ be a nonzero linear form vanishing at $s\in\mathbb P^1(K)$.
Choose a nonzero linear form $B$ vanishing at $f(s)$. Then
\[
 0\ne B(F,G)=A C,\qquad \deg C=d-1 ,
\]
by injectivity of substitution and vanishing at $s$.
If $A$ times a section belongs to the displayed graded module,
multiplication by $C$ puts $B(F,G)$ times that section in the
same module. In the free decomposition this amounts to
multiplication by $B$ on each component. Saturation of $b$
permits division by this linear form, proving saturation
of the pullback.
The rank in degree $m$ is therefore computed in the original
direct sum and equals $\sum_{h_i+dj=m}r(b_{j+1})$ for $j\ge0$.

The polynomial $(1+t+\cdots+t^{d-1})^2$ has total coefficient
$d$ in each residue class modulo $d$. For $m\ge 2d-2$ there
are therefore $d$ summands and $\sum(j+1)=m+1$ by the full
space count. In particular $r_{f^*b}=r_b$ and
\[
 (m+1)r_b-r((f^*b)_{m+1})
 =\sum_{h_i+dj=m}\big((j+1)r_b-r(b_{j+1})\big)
 \longrightarrow dD_b .
\]
The direct sum commutes with intersections. Thus both step
ranks and joint ranks are preserved, giving an isometry on
finite flags by the joint rank formula. For a constant step
the direct sum uses all the scalar forms in each degree
with coefficients in that step, so the step is unchanged.

Let $u$ be a parameter at $f(s)$ and $t$ one at $s$.
In jets of length $e_s n$ use the basis
$t^i(u\circ f)^j$ for $0\le i<e_s$, $0\le j<n$.
Its leading orders $i+e_sj$ are distinct and exhaustive.
In this basis the new jet of $b$ consists of $e_s$ copies
of the old jet of length $n$.

Indeed choose linear forms $L,M$ nonzero at $f(s),s$ respectively.
For a target form $P$ of degree $m$ the local expression is
\[
 \frac{P(F,G)}{M^{dm}}
 =\left(\frac{L(F,G)}{M^d}\right)^m
   \left(\frac{P}{L^m}\circ f\right).
\]
The first factor is a unit. By Lemma~\ref{res:sitjet}
the limiting jet is stable under all truncated scalar series.
Remove this unit and multiply by $t^i$, first on each
finite-degree image and then on their increasing join.
The resulting subspaces are independent in the displayed basis.
Each has rank $nr_b$, and the entire jet has rank $e_s n r_b$
by Lemma~\ref{res:sitloss}. Consequently, in rank,
\[
 J_{e_s n,s}(f^*b)=
 \bigoplus_{i=0}^{e_s-1} t^i (J_{n,f(s)}b)(u\circ f).
\]
In order of increasing leading
degree, the basis change and its inverse are triangular. Each
new coefficient of order $a$ uses only old coefficients of
orders $\le a$. The allowed spaces of a step of the split
Taylor flag increase with the order, so the change preserves
every such step.

Put $e=e_s$. On copy $i$ the two Taylor weights are
$e(z+j)+i$ and $ej+i$. As in the Frobenius calculation, the
shift cancels in the difference and
\[
 B_{en}(ez,f^*\xi)=e^2B_n(z,\xi),\qquad
 \frac{B_{en}(ez,f^*\xi)}{en}=e\,\frac{B_n(z,\xi)}n ,
\]
at $s$ on the left and $f(s)$ on the right.
This gives \eqref{eq:substjet} at level zero by \eqref{eq:longjets}.
For $n=1$ only copy $i=0$ contributes to the constant coefficient,
giving the evaluation identity.

The construction commutes with Frobenius base change since
$F,G$ can be chosen over $\mathbb F_p$.
More explicitly each
composition is generated as a graded module by substituting
the composite map in the original forms. Moreover
$f(s^{1/q})=f(s)^{1/q}$ and $e_{s^{1/q}}=e_s$ by conjugation
over $\mathbb F_p$. Thus the local calculation at $s^{1/q}$
with datum $qz$, divided by $q$, gives \eqref{eq:substjet}
at every level.

At a common level the step isometry preserves order and
both extreme steps. It extends to the step completion and
acts on flags step by step, since it preserves monotone limits
in rank. This action agrees with the extension of the flag
isometry by density. Evaluation is contractive, and
\eqref{eq:jetmixed} gives continuity of the local terms.
Thus the evaluation and jet identities hold on the completion.
For a step $x$ of finite degree choose $G_{f_j}b_j\to x$ with
$p^{-f_j}D_{b_j}\to D(x)$. Then
\[
 D(f^*x)\le\liminf_j p^{-f_j}D_{f^*b_j}\le dD(x).
\]
Integration over the levels gives \eqref{eq:substd}.
\end{proof}

\paragraph{A jet inequality away from the nodes.}
Hasse derivatives transfer the node conditions to a jet at a new point.

\begin{lemma}[Local pairing away from the interpolation nodes]
Let\label{res:intoff} $W$ interpolate data at a set $N$ of $k\ge2$ distinct nodes.
For every test $\eta$, $s\notin N$ and $c>0$ with $c\ge k-2$,
one has
\begin{equation}\label{eq:offjet}
 \ell_s(c^{-1}W(s),\eta)\ge c^{-1}[W,\eta].
\end{equation}
\end{lemma}
\begin{proof}
Take integral data and choose a chart with one node at infinity.
For $F\in V_e$ and $i\ge0$ the Hasse derivative satisfies
\[
 \prod_{v\in N\setminus\{\infty\}}(X-v)^i
             \partial^{[i]}F\ \in V_{e+(k-2)i}.
\]
At a finite node a term of order $a$ contributes only to
orders $\ge a$ after multiplication. At infinity the term
$X^{e-1-a}$ contributes only to degrees
\[
 \le e-1-a-i+(k-1)i=e+(k-2)i-1-a.
\]
Thus at every node the coefficient of order $b$ is a scalar
linear combination of the old coefficients of orders $a\le b$.
Their allowed spaces are nested in this order.
Since the multiplier is a unit at $s$, evaluation gives,
for $a=R+1-e$,
\[
 \partial^{[i]}F(s)\in W_{a-(k-2)i}(s)\subseteq W_{a-ci}(s).
\]
Take $T=X-s$ and let $E_n$ be the image of $V_e$ in the
length $n$ jet. Put
\[
 U_j=\sum_{h=j}^{n-1}T^h E_n\quad(0\le j\le n).
\]
Then $U_0\subset J_nB[e]$. On $U_j$ for $j<n$, the coefficient
of $T^j$ has image $\operatorname{ev}_s V_e$ and its kernel
contains $U_{j+1}$. By Lemma~\ref{res:sitfiber},
\[
 r(U_j)-r(U_{j+1})\ge r_{B[e]},\qquad
 nr_{B[e]}\le r(U_0)\le r(J_n B[e])=nr_{B[e]} .
\]
Thus the coefficient restrictions hold on $J_n B[e]$ in
rank, since the shifts only weaken them.

By the kernel identity in
Lemma~\ref{res:sitjet}, for $0\le j<n$ we have in rank
\[
 J_n B[e]\cap T^j J_n\mathbf 1=T^j J_{n-j}B[e],
\]
where $\mathbf 1$ denotes the full step. For $j\le i<n$ the
coefficient of $T^i$ on the right belongs to
$W_{a-c(i-j)}(s)$, and hence has weight at least
\[
 c^{-1}(a-c(i-j))+i=a/c+j
 \quad\text{in }T_n(c^{-1}W(s)).
\]
These intersections generate the steps of
$J_n(c^{-1}W)\boxplus T_n(0)$ at the indicated weights. This
gives stepwise inclusion in $T_n(c^{-1}W(s))$.
Write $m(W)$ for the total weight of $W$. Both total weights are
$n c^{-1}m(W)+n(n-1)/2$, since evaluation preserves step ranks.
The difference of the total weights is the integral of the
nonnegative differences of step ranks. It vanishes, so the
two filtrations agree in the rank metric. Hence for every
finite test $\eta$ and $n\ge1$, by \eqref{eq:superpair},
\[
 \frac{B_n(c^{-1}W(s),\eta)}n
 \ge \frac{[J_nW,J_n\eta]}{nc}
 \ge \frac{[W,\eta]}c .
\]
Indeed $J_n(b\cap b')\subset J_nb\cap J_nb'$ for each pair
of steps, with rank $n r_{b\cap b'}$ on the left. In the
joint rank formula the marginal ranks scale by $n$ and
each intersection rank has a nonnegative coefficient.
Now apply \eqref{eq:longjets}.

More generally take data integral after multiplication by
$q=p^g$ and a test $\eta=G_g\theta$ at the same level.
Let $V$ interpolate the multiplied data at the inverse
Frobenius images of the nodes. Then $G_gV=qW$ and
$V(s^{1/q})=qW(s)$. Thus
\[
 \ell_s(c^{-1}W(s),\eta)
 =q^{-1}\ell_{s^{1/q}}(c^{-1}V(s^{1/q}),\theta)
 \ge \frac{[V,\theta]}{qc}
 =\frac{[W,\eta]}c .
\]
For fixed such data one may increase $g$ arbitrarily, so
density gives the result for every test. Finally use the
rounded data $D_f z_v$ and let $f\to\infty$, using the
Lipschitz estimate for interpolation, contraction of
evaluation and \eqref{eq:jetmixed}.
\end{proof}

\section{The mean error of interpolation}\label{split:random}
We apply the variational formula of Section~\ref{split:variational}
to the random data. Comparing the two test filtrations gives
\eqref{comparephi}. We then remove one draw at a time to prove the
mean squared error bound in Lemma~\ref{res:juncmean}.

Let $z$ be the random datum $Z_v$ of Section~\ref{sec:step}
in the coordinates normalized in Section~\ref{sec:node}.
Write $Z_v(A,C)$ for the pair of
layers on $(E_0+\widetilde v E_1,E_1)$, using the normalized second
residue and the least nonnegative lift. The comparison uses a fixed auxiliary
filtration $\xi_0$ for $(p_\bullet,q_\bullet)$. Set
\[
 \Psi_v(\xi)=\ell_v(tZ_v(A,C),\xi)-t[\xi_0,\xi],
 \quad L_0=8ts^2,\quad L_1=13ts^2,\quad
 \delta=s^{-30},\quad \epsilon=20s^2/k .
\]

Let $\eta_0\le s^{-70}$ be the coupling error in
\eqref{eq:threeobs}. Write
$\zeta_0=d\kappa s^{-300}Y^{1/d}/H_0$ for the boundary loss.
The parameters satisfy
$\zeta_0\le\delta$, $2\eta_0+\epsilon\le\delta^2$.
Here are the three estimates needed for the local calculation.

\begin{enumerate}
\item We have $\|z\|\le L_0$,
$\operatorname{Lip}(\Psi_v)\le L_1$, and, for any fixed
$\|\xi\|\le kL_0$ and subset $I$ of allowed nonzero classes,
\begin{equation}\label{onedraw}
 \mathbb E\one_{v\in I}\big(\ell_v(z,\xi)-\Psi_v(\xi)\big)
 \le E_0'=10^4 t\lambda s^4(\delta+\zeta_0).
\end{equation}
\item For $k$ distinct allowed nodes and a test $\xi$ of finite degree,
\begin{equation}\label{comparephi}
 2\big(\sum_{v\in N}\Psi_v(\xi)-D(\xi)\big)
 \le\|\xi\|^2+\lambda^2 B+\mathcal R(N)+320\lambda^2 s^3\epsilon .
\end{equation}
\item On $\mathcal G$ we have
\begin{equation}\label{evalgap}
 \operatorname{dist}(J_P,Z')^2
 \le 2\lambda^{-2}(\|W\|^2-\lambda^2 B)+1440s^4(\eta_0+\epsilon).
\end{equation}
\end{enumerate}

\paragraph{The function identities.}
Here we verify the cancellations in the last two inequalities.
Use $(f,g)_p=\sum_{i<n}\int_1^p f_i g_i\dd y/y$ for arrays,
$m(f)=(f,1)_p$. Denote $p_\bullet,q_\bullet$ by $P_*,Q_*$,
and put $D_i=A_i-C_i$, $u_i=p_i-q_i=T_i-r_i$,
$v_i=a_i-b_i$. Recall $g=(2\alpha-2\beta-1)_+$.
By monotonicity and the bound on the successive differences
of the $h_i$,
\[
 0\le v_i\le (h_{i-1}-h_{i+1})/2\le g,\qquad
 0\le r_i\le T_i\le T_0\le(1-g)/2.
\]
For $l\ge0$ we have
$T_{b_0+l}\le(1/2-2el)_+$, since $h_i=0$ for $i\ge b_0$.
Thus $T_{n-1}=0$ by \eqref{eq:iterwindow}. All arrays are
extended by zero from $n$ onwards. Subtracting successive
sums in the definition of $q_i$ gives
\[
 b_i=a_{i+1},\qquad q_i-p_{i+1}=r_i+r_{i+1},\qquad
 C_i=A_{i+1},\qquad D_i=T_i+r_i+v_i .
\]
Indeed $C_i=q_i-r_i+b_i=p_{i+1}+r_{i+1}+a_{i+1}$,
also for $i=n-1$. Thus all three pairs $(a,b),(P_*,Q_*),(A,C)$
interlace, in the sense that $f_i\ge g_{1,i}\ge f_{i+1}$
for the respective pair $(f,g_1)$. In particular
$0\le D_i\le2T_i+g\le1$.

\begin{lemma}[Pointwise identity for the gap]
For\label{res:sitpoint} the interlacing arrays above and every $i$ one has
\begin{equation}\label{eq:pointgap}
 (2\min(D_i,y/t)-D_i-2\beta)_+=u_i+v_i .
\end{equation}
\end{lemma}
\begin{proof}
Since $D_i\le1$, we may replace $\min(D_i,y/t)$ by
$\min(D_i,\alpha)$. If $u_i>0$, the definition of $r_i$
forces $T_i\le\alpha-\beta$ and $r_i=\beta<T_i$. Thus
\[
 D_i=T_i+\beta+v_i\le
 \begin{cases}
 (\alpha-\beta)+\beta,&g=0,\\
 (1-\alpha+\beta)+\beta+2\alpha-2\beta-1,&g>0
 \end{cases}
 =\alpha .
\]

Hence the left hand side is $D_i-2\beta=u_i+v_i$.
Suppose $u_i=0$ and $v_i>0$.
Then $g>0$, $a_i>0$ and $h_i>e-g/2$, since
$h_{i-1}\le h_i+g$. For $0\le j\le i$ monotonicity gives
$h_j+1-\theta>(1-g)/2$, while for $1\le j\le i$,
\[
 h_{j-1}+h_j\ge h_{i-1}+h_i>2e .
\]
Consequently $T_0=(1-g)/2$. If $1\le j\le i$ and
$T_{j-1}=T_0$, then
\[
 \min(T_{j-1},h_j+1-\theta,T_{j-1}+h_{j-1}+h_j-2e)=T_0 .
\]
This proves $T_i=T_0$ also when $i=0$.
Now $T_i=1-\alpha+\beta<\alpha-\beta$, so
$T_i=r_i=\min(T_i,\beta)$. Hence $1-\alpha+\beta\le\beta$,
forcing $\alpha=1$ and $T_i=\beta$.
In this endpoint case
$D_i=2\beta+v_i\le1$ and \eqref{eq:pointgap} holds directly.

In all other cases with $u_i=0$ we have $v_i=0$ and
$D_i=2T_i$.
If $T_i\le\beta$, then $2\min(D_i,y/t)-D_i\le D_i\le2\beta$.
Otherwise $r_i=T_i>\beta$ forces $T_i>\alpha-\beta$.
As $\beta<T_i\le1/2$ we have $\alpha<T_i+\beta<1$,
whence $2\min(D_i,y/t)-D_i\le2\alpha-2T_i<2\beta$.
This proves \eqref{eq:pointgap}.
\end{proof}
For $|N|=k$, multiplying the definition of $L$ by $y$
and using $d_i=tD_i$ gives
\[
 yL(N,d_i/y)
 =\big(k(2\min(y,tD_i)-tD_i)-2y\big)_+
 =\lambda\big(2\min(D_i,y/t)-D_i-2\beta\big)_+ .
\]
Thus Lemma~\ref{res:sitpoint} gives
\[
 yL(N,d_i/y)=\lambda(u_i+v_i),\qquad
 \lambda(A_i+C_i)=\lambda(p_i+q_i+a_i+b_i).
\]

\paragraph{The two test filtrations.}
We construct two tests with a common set of auxiliary nodes.
Fix a bounded measurable nonnegative interlacing pair
$(f,g_1)$ with $0\le f-g_1\le1$ and a finite family of
bounded measurable triples $(F,H,w)$ satisfying the hypotheses
below. By Section~\ref{sec:node} we may fix $k\ge3$ distinct
nonzero classes outside both lists before sampling. Use this
same set $N'$ for both tests, and take $\delta'=1/k$. We construct one
finite-degree test $\xi(f,g_1)$ for this whole family, valid
for every choice of admissible directions and bases.

Its evaluation at every
finite rational direction $v$ is within
$\sqrt2\|f-g_1\|_p/k+\delta'\le\epsilon$ of $Z_v(f,g_1)$.
Its constant-flag pairing is nonnegative on flags fixed over
a finite observation and at least $-m(f)-m(g_1)-\delta'$ on
opposites of full blocks.

We use the following lower bound
for its variational functional.
Let $Z_{L,L'}(F,H)$ denote
the two initial flags in a basis $(L,L')$ of the two residue
coordinates whose first direction modulo $p$ is $v$.
The basis
may vary with the node.

Write $\Phi_z$ for \eqref{variational}
with the displayed data.
For each such triple and $k$ distinct finite rational nodes outside
the auxiliary set, put $z_v=tZ_{L,L'}(F,H)$. Then
\begin{align}
 \lambda^{-1}\Phi_z(\xi(f,g_1))\ \ge\
 &(F+H,g_1)_p+(H+w,f-g_1)_p\notag\\
 &-(\beta,f-g_1)_p-\epsilon .
 \label{eq:variatlower}
\end{align}
Here a scalar function such as $\beta$ is repeated at each digit.
The nonnegative arrays $F,H$ are decreasing, $0\le w\le\alpha$,
$H+w\le F$ where $f>g_1$, and either $(F,H)$ interlaces or
$w\le1\le F_{n-1}$. The loss in the lower bound with
increment $tw$ is at most
\[
\frac{4n}{k}(w,f-g_1)_p+\delta'/t
 \le(4n^2\log p+1)/k\le\epsilon ,
\]
since $w,f-g_1\le1$, $n\log p\le s$, $n\le s$ and
$t\ge1$. The degree contribution is at most
$(y,f-g_1)_p/\lambda=(\beta,f-g_1)_p$.

\subsection{Construction of the simultaneous test}\label{par:test}
To prove \eqref{eq:variatlower} we first interpolate on a single
measurable subset of $(1,p)$. In this calculation we
use $f,g_1$ for the target test, $a,c$ for the input functions
including their scale $t$, and $\rho_i$ for the desired
increment, also including its scale.

Thus $\rho_i\le y$ and
$c_i+\rho_i\le a_i$ where $f_i>g_{1,i}$.
The two alternatives
are interlacing of $a,c$, or a common upper bound on $\rho_i$
which is a lower bound on $a_{n-1}$.

Let $N'$ be the $k$ auxiliary directions, $h=1/k$ in this
paragraph, and $U\subset(1,p)$ measurable. Set
\[
 b=y\one_U,\qquad b^{(j)}_i=b\one_{i<j},\qquad
 K_U=\int b^2\,\frac{\dd y}y,\qquad M_U=\int b\,\frac{\dd y}y .
\]
At $0\le j<n$ let
\[
 P_v=Z_v(b^{(j+1)},b^{(j)}),\qquad
 \xi_{jU}=k^{-1}W((P_v)_{v\in N'}).
\]

By Lemma~\ref{res:intinitial}, in any finite direction $v$ the two
functions of $\xi_{jU}(v)$ are $b,b$ below $j$,
$(1-h)b,hb$ at $j$, and zero above it. In particular
\[
 \|\xi_{jU}\|^2=(2j+1-2h+2h^2)K_U,\qquad
 D(\xi_{jU})\le (1-2h)K_U .
\]

For the degree, equality in \eqref{variational} at $k\xi_{jU}$
and homogeneity in the test give
\[
 \begin{aligned}
 D(\xi_{jU})&=\sum_{v\in N'}\ell_v(P_v,\xi_{jU})
                -k\|\xi_{jU}\|^2\\
 &\le k\big((2j+1-h)-(2j+1-2h+2h^2)\big)K_U
 =(1-2h)K_U ,
 \end{aligned}
\]
where the local upper bound \eqref{eq:localceiling} gives
\[
 \ell_v(P_v,\xi_{jU})\le[P_v,\xi_{jU}(v)]
 =\big(2j+(1-h)\big)K_U
\]
by \eqref{eq:digitpair}. For a constant flag $\underline x$
one has $D(\underline x)=0$ and
$\ell_w(P_w,\underline x)=[P_w,x]$. Taking $\underline x$
as test in \eqref{variational} for $k\xi_{jU}$ gives
\begin{equation}\label{eq:constanttest}
 [\underline x,\xi_{jU}]\ge k^{-1}\sum_{w\in N'}[x,P_w].
\end{equation}

Let $v\notin N'$, $x=Z_{L,L'}(a,c)$ with first direction $v$,
and abbreviate
\[
 G_U=\int\left(\sum_{i<j}(a_i+c_i)+c_j\right)b\,\frac{\dd y}y .
\]
For any nonnegative decreasing pair one has
\[
 [x,P_w]\ge
 \int\left(\sum_{i<j}(a_i+c_i)+\min(a_j,c_j)\right)b\,\frac{\dd y}y .
\]

To see this, slice the two arrays at common heights $u$.
At each $y$ the sets of indices where $a_i(y),c_i(y)$ exceed
$u$ are initial segments of lengths $d,e$.
Partition $0\le u<\max(a_0(y),c_0(y))$ at all entries of
both arrays. For $d+e>0$ let $\gamma_{de}(y)$ be the total
length with counts $d,e$, and put $\gamma_{00}=0$.

In fact for $0\le d,e\le n$, $d+e>0$,
\[
 \gamma_{de}=\big(\min(a_{d-1},c_{e-1})-\max(a_d,c_e)\big)_+,
 \qquad a_{-1}=c_{-1}=+\infty,\quad a_n=c_n=0.
\]
Thus the functions are measurable and
\[
 a_i=\sum_{e=0}^n\sum_{d>i}\gamma_{de},\qquad
 c_i=\sum_{d=0}^n\sum_{e>i}\gamma_{de} .
\]
By \eqref{eq:digitpair}, $x$ is the flat sum of the pairs
with common function $\gamma_{de}$ through lengths $d,e$.

In each pair call the longer coordinate $M$ and the shorter
$M'$.
We may change $M'$ by a unit multiple and a multiple
of $M$ by \eqref{eq:carry}.
Also $P_w$ is unchanged by
any basis change preserving the first direction modulo $p$.

Indeed the second vector can be sheared by the first since
$j\le j+1$, and the first by $p$ times the second since
$j+1\le j+1$ in the second case of \eqref{eq:carry}.
To see that these operations suffice, write the new vectors
as $aL+bL',cL+dL'$ in a basis with first direction $w$.
Here $p\mid b$ and $a,d$ are units. Subtracting $c/a$ times
the first vector from the second leaves $(d-cb/a)L'$ with
unit coefficient. Unit scaling and a shear by a multiple of
$p$ now restore the original basis. Arbitrary multiples follow
from repeated addition.

Let $d_+\ge d_-$ be the two lengths. If $M$ has direction
$w$, express $P_w$ in the basis $(M,M')$. Otherwise a vector
in direction $w$ has unit coefficient at $M'$, so we can take
it as the shorter coordinate and use it first for $P_w$.
By \eqref{eq:digitpair} the coefficient of $\gamma_{de}b$
in the pairing integral is respectively
\[
 \min(d_+,j+1)+\min(d_-,j)
 \quad\text{or}\quad
 \min(d_+,j)+\min(d_-,j+1).
\]
Subtract $\min(d,j)+\min(e,j)$ from both expressions.
The remainders are $\one_{d_+>j}$ and $\one_{d_->j}$,
respectively. The smaller contributes
\[
 \sum_{d>j,\ e>j}\gamma_{de}=\min(a_j,c_j)
\]
by intersection of the two height intervals. The other terms
sum to $\sum_{i<j}(a_i+c_i)$. Superadditivity of the pairing
over the flat sum proves the inequality.
The same height decomposition shows
that any interlacing pair is unchanged under the indicated
stabilizer, since the lengths at each height differ by at
most one with the longer first.

Suppose $\varnothing\ne U\subset[l,H]$ with
$H=(1+\nu)l$, $l>0$, $\nu>0$, and put $r=\inf_U\rho_j$.
Then $0\le r\le H$ since $\rho_j\le y$. We use this cell
only when $a_j-c_j\ge r$ throughout $U$. We claim
\begin{equation}\label{eq:singlecell}
 \ell_v(x,\xi_{jU})\ge
 G_U+rM_U\{1-(2n+2)h-(2n+3)\nu\}.
\end{equation}

For interlacing inputs put $\sigma=r/H\le1$.
Set $a'=a-\sigma b^{(j+1)}$ and $c'=c-\sigma b^{(j)}$.
On $U$ the boundary inequalities are
\[
 a'_j=a_j-\sigma y\ge c_j\ge a_{j+1},\qquad
 c'_{j-1}=c_{j-1}-\sigma y\ge a_j-\sigma y\ge c_j .
\]
Use $a_n=0$ and omit the second inequality for $j=0$.
Thus each residual array is nonnegative and decreasing,
and $\min(a'_j,c'_j)=c_j$.

In the common coordinate flat we therefore have
\[
 x=Z_{L,L'}(a',c')\boxplus\sigma P_v .
\]
By \eqref{eq:jetincrement}, the residual contributes at
least its constant pairing. Applying \eqref{eq:constanttest}
and the preceding lower bound, we obtain
\[
 [\underline{Z_{L,L'}(a',c')},\xi_{jU}]
 \ge G_U-2j\sigma K_U ,
\]
since only the $2j$ entries below $j$ are subtracted in
$G_U$. For $\sigma>0$ apply Lemma~\ref{res:intoff} to
$W=k\xi_{jU}$ with $\eta=\xi_{jU}$ and $c=k/\sigma\ge k-2$.
As $v\notin N'$ this gives
\[
 \ell_v(\sigma\xi_{jU}(v),\xi_{jU})\ge\sigma\|\xi_{jU}\|^2 .
\]
For $\sigma=0$ the same inequality holds with equality.
Only the two entries at $j$ change in replacing
$\sigma\xi_{jU}(v)$ by $\sigma P_v$. The resulting loss is
at most
\[
 \sqrt2\,\sigma h\sqrt{K_U}\,\|\xi_{jU}\|
 \le 2\sigma h(n+h)K_U
\]
by Lipschitz continuity. Adding the residual bound gives
\[
 G_U+\sigma K_U(1-2h+2h^2-2h(n+h))
 =G_U+\sigma K_U(1-(2n+2)h).
\]
Put $B=1-(2n+2)h$. Since $rlM_U/H\le\sigma K_U\le rM_U$
and $B_+\le1$,
\[
 B\sigma K_U\ge rM_U\bigl(B-(1-l/H)B_+\bigr)
 \ge rM_U(B-\nu).
\]
This gives \eqref{eq:singlecell} for either sign of $B$.

In the second case subtract $r\one_U$ from the first $n$
entries of $a$. Since $a_{n-1}\ge r$ on $U$, the result is
nonnegative and decreasing. The minimum at $j$ is still
$c_j$, since $a_j-r\ge c_j$ there. Thus the residual
constant pairing is at least $G_U-jrM_U$.
Here the input removed is supported on one
coordinate through all $n$ levels. For this input we prove below that
\[
 \ell_v\big(Z_P(r\one_{i<n}\one_U,L),\xi_{jU}\big)
 \ge rM_U\{j+1-3h-(2j+1)(1-l/H)\}.
\]
Since $1-l/H\le\nu$, addition gives \eqref{eq:singlecell}.
In both decompositions the residual enters as a constant
by \eqref{eq:jetincrement}.

\paragraph{Removing the second coordinate.}
Write $X=\xi_{jU}$, $\sigma=r/H\in[0,1]$, and let $Y$
denote the flag of the second array of $\sigma X(v)$ on $L'$.
Put $x=Z_P(r\one_{i<n}\one_U,L)$. For each $q\ge1$ choose
$q$ fresh coordinates $Z_i$ uniform modulo $p^n$, mutually
independent and independent of $(L,L')$. Use their whole
block $Z=(Z_i)_i$ and put
\[
 B=\underline{H U(Z)},\qquad X_q=X\boxplus B.
\]
Write $b_+=H U(Z)$ and let $b_-$ be its opposite on this
block. By \eqref{eq:resind} and \eqref{eq:interporder}, at
every point $s$ we have
\[
 [X(s),b_\pm]\ge k^{-1}\sum_{w\in N'}[P_w,b_\pm]=0 .
\]
Since $b_+\boxplus b_-=0$, superadditivity forces both
pairings to vanish. Thus the inputs and the output lie in
the parallel set of this line. On each band of the splitting
the shift occurs once per input. The proof of
Lemma~\ref{res:sabsShift}, with $k$ nodes in place of $P+1$,
therefore gives
\[
 k^{-1}\mathcal I_{N'}((P_w\boxplus b_+)_{w\in N'};s)
 =X(s)\boxplus b_+ .
\]
By the cofinite pairing formula $[X,B]=[X,\underline{b_-}]=0$.
Evaluation preserves the distance of $X$ from either constant
flag, hence also the midpoint by contraction and uniqueness.
Consequently $X_q(s)=X(s)\boxplus b_+$ and the cofinite
distance formula gives
\[
 X_q=k^{-1}W((P_w\boxplus b_+)_{w\in N'}),\qquad
 [X,X_q]=\|X\|^2 .
\]
For $\sigma>0$ apply \eqref{eq:offjet} with interpolant
$kX$, test $X_q$ and parameter $k/\sigma\ge k\ge3$,
using $v\notin N'$.
For $\sigma=0$ the first inequality below is immediate.
Thus
\[
 \sigma\|X\|^2\le\ell_v(\sigma X(v),X_q)
                  \le\ell_v(x\boxplus Y,X_q).
\]

For the second inequality the first array $a$ of $\sigma X(v)$
satisfies
\[
 0\le a_i=\sigma b\big(\one_{i<j}+(1-h)\one_{i=j}\big)
 \le R_i=r\one_{i<n}\one_U
\]
since $b\le H\one_U$. Write $a(L),R(L)$ for the corresponding
flags and take a
uniform $A$ independent of $T=(L,L',Z)$. Adjoin successively
$R(L-A)$ and $R(A)$ to $a(L)\boxplus Y$ by
\eqref{eq:jetincrement}. For $D=L-A,A$ the pair $(D,T)$
has product law, by conditioning on $T$. Thus
\[
 [\underline{R(D)},X_q]\ge
 k^{-1}\sum_{w\in N'}[R(D),P_w\boxplus b_+]=0
\]
by \eqref{variational} with a constant test, and \eqref{eq:resind}.
By Lemma~\ref{res:intshear} with $a\le R\le a+R$,
\[
 \begin{aligned}
 a(L)\boxplus R(L-A)&=a(A)\boxplus R(L-A),\\
 R(L-A)\boxplus(a+R)(A)&=R(L)\boxplus(a+R)(A).
 \end{aligned}
\]
In the first addition $L,L-A,L'$ are independent. After
the first shear the independent coordinates are $A,L-A,L'$.
We may therefore regroup by \eqref{eq:disjointassoc} and
combine $a(A),R(A)$ in their common flat by \eqref{eq:digitpair}.
After the second shear the result is
\[
 C\boxplus B',\qquad C=(a+R)(A),\qquad B'=Y\boxplus R(L).
\]
Thus $\ell_v(\sigma X(v),X_q)\le\ell_v(C\boxplus B',X_q)$.

We claim $\Pi_T(C\boxplus B')=B'$. Indeed $C$ is independent
of $T$ and has zero invariant projection by
Proposition~\ref{res:sabsMetric}. For every $v'$ fixed over $T$,
\eqref{eq:resind} gives
\[
 [C,B'\boxplus v']=[C,B']+[C,v']=0 .
\]
The cyclic equality in the proof of Lemma~\ref{lem:orth}
therefore yields $[C\boxplus B',v']=[B',v']$. Hence
\[
 d(C\boxplus B',v')^2=\|C\|^2+d(B',v')^2 ,
\]
which is minimized at $B'$.
The local
functional is continuous and concave in the datum, and invariant
under permutations preserving $T$ by equivariance of the jets.

Here fixedness of all evaluations implies fixedness of the
graded test by the cofinite distance formula.
The upper level
set through the datum contains the closed convex hull of its
orbit, hence the projection.

To see the last assertion, project
the closest fixed point onto this hull.
Its image is fixed by
uniqueness and can only be closer to the datum. Thus the
projection itself belongs to the hull, and
$\ell_v(C\boxplus B',X_q)\le\ell_v(x\boxplus Y,X_q)$.

For each $i$ let $L'\mapsto L'+Z_i$, fixing $L,Z$. In the
basis $(M,M')$ used for $P_w$ the change is
\[
 (M,M')\longmapsto(M+\alpha Z_i,M'+\beta Z_i)
 \qquad(\alpha,\beta\in\Z/p^n\Z).
\]
Each of the two successive changes preserves the joint uniform
law of $(M,M',Z)$. Since $b\le H$, apply
Lemma~\ref{res:intshear} to each coordinate with second
array identically $H$ on $Z_i$. All unused coordinates
separate by \eqref{eq:disjointassoc}. Hence the shear fixes
every $P_w\boxplus b_+$ and thus $X_q$.

The change of variables
\[
 (L,L',Z_1,\ldots,Z_q)\longmapsto
 (L,L',L'+Z_1,\ldots,L'+Z_q)
\]
is invertible. Thus the translates $Y_i$ of $Y$ are on
independent coordinates, also independent of $L$. Each shear
fixes $x$ and $X_q$, hence preserves the local functional at
$x\boxplus Y$. For $\bar Y=q^{-1}\boxplus_i Y_i$ we have
$\|\bar Y\|^2=q^{-2}\sum_i\|Y_i\|^2$. Concavity on this flat gives
\[
 \ell_v(x\boxplus Y,X_q)\le\ell_v(x\boxplus\bar Y,X_q),
 \qquad d(x\boxplus\bar Y,x)=\|Y\|/\sqrt q .
\]
For $\Delta(\eta)=\ell_v(x\boxplus\bar Y,\eta)-\ell_v(x,\eta)$,
\eqref{eq:jetmixed} gives
\[
 \Delta(X_q)\le\Delta(B)+\frac{\|Y\|}{\sqrt q}d(X_q,B),
 \qquad d(X_q,B)=\|X\|.
\]
Here the last identity is the two-flag distance formula.
Since $L$ is independent of $(L',Z)$,
$\Delta(B)=H[\bar Y,U(Z)]$. Hence
\begin{align*}
 \ell_v(x\boxplus\bar Y,X_q)-\ell_v(x,X_q)
 &\le H[\bar Y,U(Z)]+\|Y\|d(X_q,B)/\sqrt q\\
 &\le H[Y,U(L')]+\|Y\|\|X\|/\sqrt q .
\end{align*}
Indeed $L'$ is independent of each $L'+Z_i$, so
$[\bar Y,U(L')]\ge q^{-1}\sum_i[Y_i,U(L')]=0$.
The partition $(L',Z)$ is also given by the independent
coordinates $L',(L'+Z_i)_i$. Thus
\begin{align*}
 [\bar Y,U(Z)]&\le[\bar Y,U(L',Z)]-[\bar Y,U(L')]\\
 &\le q^{-1}\sum_i[Y_i,U(L'+Z_i)]=[Y,U(L')].
\end{align*}
The first inequality uses $U(L',Z)=U(L')\boxplus U(Z)$.

Let $B^-=\underline{b_-}$. By the parallel set identity
$X_q\boxplus B^-=X$. Applying \eqref{eq:phiplus} with empty
data in both directions gives
\[
 D(X_q)\le D(X)+D(B)=D(X),\qquad
 D(X)\le D(X_q)+D(B^-)=D(X_q).
\]
For the singleton datum $x$ we have $\ell_v(x,B^-)=0$
by independence. Thus the same inequality gives
\[
 \ell_v(x,X)-D(X)\ge\ell_v(x,X_q)-D(X_q).
\]
Finally $Y$ has $j$ entries $\sigma b$ and one entry
$\sigma hb$, so $H[Y,U(L')]=H\sigma(j+h)M_U=r(j+h)M_U$.
Thus for every $q\ge1$,
\[
 \sigma\|X\|^2\le\ell_v(x,X)+r(j+h)M_U+
 \frac{\|Y\|\|X\|}{\sqrt q}.
\]
Only the last term depends on $q$. Letting $q\to\infty$ yields
\[
 \ell_v(x,X)\ge
 \sigma(2j+1-2h+2h^2)K_U-r(j+h)M_U .
\]
Since $lM_U\le K_U\le HM_U$, we get
\begin{align*}
 \ell_v(x,X)&\ge rM_U\big((2j+1)l/H-2h-j-h\big)\\
 &=rM_U\big(j+1-3h-(2j+1)(1-l/H)\big),
\end{align*}
as required.

\paragraph{Assembly over the function variable.}
Partition $(1,p)$ into finitely many measurable $U$ of the
above relative width, on which the oscillations of
$(f_j-g_{1,j})/y$ and all the finitely many $\rho_j$ are at
most $\nu$. This is obtained by intersecting inverse images
of intervals of length $\nu$ with a geometric partition.
Using nonempty cells, put
\[
 d_{jU}=\inf_U (f_j-g_{1,j})/y,\quad
 d_j(y)=\sum_U d_{jU}y\one_U,\quad
 \phi_i=g_{1,i}-\sum_{j>i}d_j.
\]
For $j>0$, interlacing gives
$0\le d_j\le f_j-g_{1,j}\le g_{1,j-1}-g_{1,j}$. Hence
\[
 \phi_{n-1}=g_{1,n-1}\ge0,\qquad
 \phi_i-\phi_{i+1}=g_{1,i}-g_{1,i+1}-d_{i+1}\ge0 .
\]
Take
\[
 \xi=\left(\mathop{\boxplus}_{j,U} d_{jU}\xi_{jU}\right)
       \boxplus\underline{Z_0(\phi,\phi)}.
\]
Use any fixed order and successive binary sums. Finiteness of
degree and the lower bound by the sum of the functionals follow
from \eqref{eq:phiplus}. We justify addition after evaluation.

For two distinct elementary tests we have
\[
 [\xi_{jU},\xi_{j'U'}]\ge k^{-2}\sum_{v,w\in N'}[P_v,P'_w].
\]
Indeed evaluate both at a general point, apply
\eqref{eq:interporder} twice, first holding the other value
fixed and then holding each $P_v$ fixed, and take the
cofinite limit.
The general-point pairing formula extends
to the completed space since the evaluation errors are
uniformly bounded by the distances before evaluation.

For $j<j'$ the two-coordinate bound on $[P'_w,P_v]$ gives
$(2j+1)\int bb'\dd y/y$, since both entries of $P'_w$
are $b'$ through index $j$. At every finite rational $s$
the evaluated pairing equals this bound, since
\[
 [\xi_{jU}(s),\xi_{j'U'}(s)]
 =\int\big(2j+(1-h)+h\big)bb'\,\frac{\dd y}y .
\]
For $j'<j$ use symmetry. For $j=j'$ the cells are disjoint,
so the lower bound and the evaluated pairing both vanish.
For the constant test use
\eqref{eq:constanttest} and the same two-coordinate bound
with both entries equal to $\phi_i$.
It gives exactly the
required lower bound $\int b(2\sum_{i<j}\phi_i+\phi_j)\dd y/y$.

Evaluation therefore preserves all these pairings, since
it increases them weakly.
For a partial sum $A$ of terms $A_i$ and the next term $B$,
assume $A(s)=\boxplus_i A_i(s)$ in the common flat. Then
\[
 \sum_i[A_i,B]\le[A,B]\le[A(s),B(s)]
 =\sum_i[A_i(s),B(s)]=\sum_i[A_i,B].
\]
Thus the norms and distance of the two endpoints $A,B$
are preserved.
A contraction preserving the endpoint distance
maps their midpoint to the midpoint by uniqueness, so positive
homogeneity gives the required addition rule.

The constant pair $(\phi,\phi)$ is independent of the chosen
basis, since Lemma~\ref{res:intshear} allows either shear and
units preserve both arrays. Below $j$ the cells for index $j$
contribute $d_j$ to each coordinate, and at $j$ they contribute
$((1-h)d_j,hd_j)$. Thus the pair
at $i$ is
\[
 (\phi_i,\phi_i)+\sum_{j>i}(d_j,d_j)+((1-h)d_i,hd_i)
 =(g_{1,i}+(1-h)d_i,\ g_{1,i}+hd_i).
\]
Subtracting $(f,g_1)$ gives
$(d-(f-g_1),0)+h(-d,d)$. Since
$0\le f_i-g_{1,i}-d_i\le\nu y\le\nu p$, the distance is at most
$\sqrt2h\|f-g_1\|_p+\nu p\sqrt{n\log p}$.
Testing with empty data gives $D(\xi)\le\sum_{j,U}d_{jU}K_U
\le (y,f-g_1)_p$. For constant pairings use superadditivity,
\eqref{eq:constanttest} and \eqref{eq:fixedpos}. In particular the
mass charged by an opposite is bounded by
\[
 2m(\phi)+\sum_{j,U}(2j+1)d_{jU}M_U
 =2m(g_1)+m(d)\le m(f)+m(g_1).
\]

Put $C=\underline{Z_0(\phi,\phi)}$ and, for each input $x$ at $v$, set
\[
 L_v(x)=\ell_v(x,C)+
          \sum_{j,U}d_{jU}\ell_v(x,\xi_{jU}).
\]
Apply \eqref{eq:phiplus} with the entire list of data $(x_v)_{v\in N}$.
Since $D(C)=0$, we obtain
\[
 \Phi_x(\xi)\ge\sum_{v\in N}L_v(x_v)-
       \sum_{j,U}d_{jU}D(\xi_{jU})
 \ge\sum_{v\in N}L_v(x_v)-(y,f-g_1)_p .
\]
Indeed the subtracted sum is at most
$\sum_{j,U}d_{jU}K_U=(y,d)_p$. This applies also to a
singleton $N$.

For $d_{jU}>0$ the hypothesis of \eqref{eq:singlecell}
holds throughout $U$. At a fixed node the constant term and
the common initial segments contribute
\[
 \left(a+c,\left(\phi_i+\sum_{j>i}d_j\right)_i\right)_p
 =(a+c,g_1)_p .
\]
The last entries contribute $(c,d)_p$ before the increments.
Locally write $A=f-g_1$, and let $\rho^-_j$ equal $\inf_U\rho_j$ on $U$.
Choose $M\ge1$ bounding $c_i$ and $\rho_i$ throughout the
finite family. Then
\[
 0\le A-d\le\nu p,\qquad 0\le\rho-\rho^-\le\nu,\qquad
 0\le \rho A-\rho^-d\le\nu(1+Mp)
\]
entrywise. Summing \eqref{eq:singlecell} therefore gives
\begin{align*}
 L_v(x_v)&\ge(a+c,g_1)_p+(c,d)_p\\
 &\quad+
 \big(1-(2n+2)h-(2n+3)\nu\big)(\rho^-,d)_p\\
 &\ge(a+c,g_1)_p+(c+\rho,A)_p-4nh(\rho,A)_p\\
 &\quad
       -\nu n\log p\big(1+2Mp+(2n+3)M\big).
\end{align*}
Here we used $0\le d\le A\le1$ and bounded the two negative
terms using $(\rho^-,d)_p\le(\rho,A)_p$. Before sampling, choose
$\nu>0$ so that
\[
 \nu\max\{p\sqrt{n\log p},\,
 n\log p\big(1+2Mp+(2n+3)M\big)\}\le\delta'.
\]
This controls the errors in the evaluation and in the lower
bound at each node, independently of its direction and basis.

For $a=tF,c=tH,\rho=tw$, the loss per node after division
by $t$ is at most
\[
 4nh(w,f-g_1)_p+\delta'/t
 \le(4n^2\log p+1)/k\le\epsilon
\]
by $0\le w,f-g_1\le1$, $h=\delta'=1/k$ and $t\ge1$.
The normalized degree bound is
\[
 \frac{(y,f-g_1)_p}{t|N|}=\left(\frac y{t|N|},f-g_1\right)_p .
\]
This proves \eqref{eq:variatlower} for $|N|=k$ and its
one-node version with $y/t$ in place of $\beta$.

\paragraph{The two choices of test.}
Take $\xi_0=\xi(P_*,Q_*)$, $\xi_1=\xi(a,b)$.
Fix the auxiliary set $N'$ outside the images of both
complete lists as in Section~\ref{sec:node}.
For $\xi_0$ use $(F,H)=(A,C)$ and $w_i=D_i\one_{u_i>0}$.
In the same partition include the one-node data of
\eqref{eq:singlelo},
\[
 F_i=h_i+1+q_i,\qquad H_i=h_i+p_i,\qquad
 w_i=\alpha\one_{u_i>0}.
\]
The hypotheses for this second triple are verified in
Section~\ref{par:twolifts} directly from the arrays.
For the first triple we verified $w_i\le\alpha$ above.
Since $w_i u_i=D_i u_i$ and $(r_i-\beta)u_i=0$, we have
\[
 (C_i+w_i-\beta)u_i=(p_i+a_i)u_i,\qquad
 A_i+C_i=p_i+q_i+a_i+b_i .
\]
As $C_i+w_i-\beta=p_i+a_i$ on $\{u_i>0\}$,
the integrand on the left below is
$(p_i+q_i+a_i+b_i)q_i+(p_i+a_i)(p_i-q_i)$.
Consequently
\[
 (A+C,Q_*)_p+(C+w-\beta,P_*-Q_*)_p
 =(P_*+a,P_*)_p+(Q_*+b,Q_*)_p=:K .
\]

For $\xi_1$ use $F=h+1,H=h,w=\alpha$.
For both constructions take a common refinement of the cells
for these three triples with the smaller of the two admissible
values of $\nu$. The estimates for $\xi_0$ at one node and at
$k$ nodes thus use exactly the same test, independently of
the sampled lifts of the directions.
The identity for $\xi_1$ is
\[
 (2h+1,b)_p+(h+\alpha-\beta,a-b)_p
 = B+\theta(m(a)+m(b)).
\]
Indeed $g=(2\alpha-2\beta-1)_+$ and $0\le a_i-b_i\le g$,
so $(\alpha-\beta)(a_i-b_i)=(1+g)(a_i-b_i)/2$ even when
$g=0$. With $\theta=1/2+e$, subtracting
$\theta(a_i+b_i)$ from the left integrand leaves
$(h_i-e)(a_i+b_i)+g(a_i-b_i)/2$.
Since $b_i=a_{i+1}$ and $a_n=0$, the remaining identity follows from
\[
 \sum_i h_i(a_i+b_i)+\tfrac g2\sum_i(a_i-b_i)
 = (h_0+g/2)a_0+\sum_{i\ge1}(h_{i-1}+h_i)a_i
 = \sum_i\big(a_i^2+b_i^2+e(a_i+b_i)\big).
\]
Each positive part was multiplied by its own argument.

\subsection{The norm comparison after separation into digits}
We bound the squared norm of the interpolant in terms of the
polynomial score of Section~\ref{sec:poly}. The resulting estimate
\eqref{eq:gradednorm} enters the proof of \eqref{comparephi}.

\begin{lemma}[Norm bound for interpolation of a pair of arrays]
Let\label{res:intdigits} $N\subset\mathbb F_p$, $|N|=k\ge3$. Use the same
decreasing arrays $a,c$ with $a_i\ge c_i\ge0$ at each node,
and let $W_{a,c}$ interpolate $(Z_v(a,c))_{v\in N}$. Then
\begin{equation}\label{eq:gradednorm}
 \|W_{a,c}\|^2\le
 \frac12\sum_{i<n}\int_1^p
 \left\{k^2(a_i+c_i)^2+
 y^2\Delta\big(N,(a_i-c_i)/y\big)^2\right\}\frac{\dd y}y .
\end{equation}
In this formula a scalar weight means the constant list.
\end{lemma}
\begin{proof}
Let $\Xi$ be the sum of the two initial segment gradings
of Section~\ref{sec:resflag}. In $X_v=Z_v(a,c)$ replace the
digits of $(E_0+\widetilde v E_1,E_1)$ by
\[
 (e_i+ve'_i,e'_i)\qquad(0\le i<n),
\]
where $e_i,e_i'$ are the digits of $E_0,E_1$. Call the
resulting datum $B_v$.

In \eqref{eq:matrixprefix} take
\[
 M_v=\begin{pmatrix}1&\widetilde v\\0&1\end{pmatrix},
 \qquad
 \Xi=\mathop{\boxplus}_{j<n}U((E_0,E_1)\bmod p^j).
\]
Since $M_v$ is invertible modulo every $p^j$, each joint
initial segment is unchanged as a partition. Thus the same
$\Xi$ gives $d_\Xi(X_v,B_v)=0$ simultaneously for all $v$.

Choose the opposite to $\Xi$ from the independent digit blocks,
so all $B_v$ belong to its parallel set.

Here are the two properties of passage to the associated graded
space used in this argument. Write $D_\Xi$ for that operation.
It preserves norms, and
$d(D_\Xi x,D_\Xi y)=d_\Xi(x,y)$. The comparison for interpolation
and the equality on the parallel set read
\begin{align*}
 \|W((X_v)_v)\|&\le\|W((D_\Xi X_v)_v)\|,\\
 W((D_\Xi B_v)_v)(s)&=D_\Xi(W((B_v)_v)(s)).
\end{align*}
For the first comparison take $s=\infty\notin N$ in
\eqref{eq:gradeconv}. Evaluation preserves the norm at
every point. For the second write $\Xi^-$ for the chosen
opposite and $U=W((B_v)_v)(s)$.
By \eqref{eq:interporder} both differences
\[
 [U,\Xi]-\sum_v[B_v,\Xi],\qquad
 [U,\Xi^-]-\sum_v[B_v,\Xi^-]
\]
are nonnegative. Their sum equals $[U,\Xi]+[U,\Xi^-]$
by parallelism of each $B_v$. This is at most
$[U,\Xi\boxplus\Xi^-]=0$. Hence both differences vanish,
and the equality case of \eqref{eq:interporder} applies.
Consequently
\[
 \|W_{a,c}\|\le\|W((D_\Xi B_v)_v)\|=\|W((B_v)_v)\|.
\]

In particular this comparison uses the parallel set condition
only on the separated data.

In digit $i$ the two functions of $B_v$ amount to a plane
term $c_i$ and a line term $a_i-c_i$ in direction $v$.
Apply the equal-function formula \eqref{eq:dirweight}, derived
in Section~\ref{split:digitplane}, to the latter, and restore
$kc_i$ on both coordinates by translation. For
$S_i=k(a_i+c_i)$ and $b_i=y\Delta(N,(a_i-c_i)/y)$
the two resulting weights are
\[
 \frac{S_i+b_i}{2},\quad\frac{S_i-b_i}{2},\qquad
 \left(\frac{S_i+b_i}{2}\right)^2+
 \left(\frac{S_i-b_i}{2}\right)^2=\frac{S_i^2+b_i^2}2 .
\]
At each step all other digits lie on an independent block.
The interpolation on that block contributes its squared norm
unchanged.
Indeed each remaining input pairs to zero with the vector
and covector flags of the digit plane. For vector flags use
\eqref{eq:resind}. For covectors write the opposite as the
sum of a multiple of the full opposite and a complementary
vector flag, as in the proof of Lemma~\ref{res:intextra}
below. Superadditivity gives a nonnegative pairing, and
opposition gives the reverse inequality.

This is exactly the
compatibility used in the proof of \eqref{eq:dirweight}.
The independent output remains supported on its block by
equivariance, so the same pairing calculation applies after
evaluation.
Induction on the number of digits proves \eqref{eq:gradednorm}.
Here \eqref{eq:dirweight} applies to each plane separately.
\end{proof}

\paragraph{An independent input at each node.}
The same argument gives a bound needed when only part of
a list is changing. The other entries may have a nonconstant interpolant.
\begin{lemma}[Varying arrays with independent additional data]
At\label{res:intextra} each node $v\in N$ of Lemma~\ref{res:intdigits} use
two decreasing arrays $a_v\ge c_v\ge0$ on the moving pair,
with plane datum $X_v$ as above. Let $Z$ be a single observation
on finitely many coordinates, independent of the moving pair.
At each node allow a further flag $Y_v$ fixed over $Z$.

Put
\[
 m_i=\sum_{v\in N}(a_{v,i}+c_{v,i}),\qquad
 \omega_{v,i}(y)=\frac{a_{v,i}(y)-c_{v,i}(y)}{y}.
\]
With $\omega_i=(\omega_{v,i})_{v\in N}$ we have
\begin{equation}\label{eq:gradedextra}
 \|W((X_v\boxplus Y_v)_v)\|^2
 \le\|W(Y)\|^2+\frac12\sum_{i<n}\int_1^p
       \big(m_i^2+y^2\Delta(N,\omega_i)^2\big)\frac{\dd y}y .
\end{equation}
\end{lemma}
\begin{proof}
The case $n=0$ is immediate. Otherwise, in a finite uniform
refinement of $(E_0,E_1,Z)$ the number of points over $(e,z)$
is independent of $e$ for fixed $z$. Enumerating the fibres
in the same order of $z$ over every $e$ therefore realizes
$Z$ on a block disjoint from the moving pair. This recoding
works for the whole list.
Write $U_i$ for the full partition of the two ordinary
digits at level $i$, and take its opposite $U_i^-$ on that
block. The two sums
\[
 \Xi=\mathop{\boxplus}_{i<n}(n-1-i)U_i,\qquad
 \Xi^-=\mathop{\boxplus}_{i<n}(n-1-i)U_i^-
\]
are opposite by the product law. Each single-block datum
is parallel to this line by \eqref{eq:fullparallel} on its
own block and \eqref{eq:resind} on the others. The same
holds for $Y_v$ since the full paths of both signs have
zero invariant projection. The parallel set is convex
and closed under dilation. It therefore contains $B_v$,
the separated datum, and $B_v\boxplus Y_v$.

In passing to the grading we have
\[
 D_\Xi X_v=D_\Xi B_v,\qquad
 [X_v,Y_v]=[B_v,Y_v]=0.
\]
The second assertion follows from \eqref{eq:resind} since
both plane data have zero invariant projection. The distance
between $B_v$ and $Y_v$ is preserved by \eqref{eq:grmetric}
on the parallel set. Since $\|X_v\|=\|B_v\|$, we obtain
\[
 \begin{aligned}
 d(D_\Xi X_v,D_\Xi Y_v)^2
 &=d(B_v,Y_v)^2=\|B_v\|^2+\|Y_v\|^2\\
 &=\|X_v\|^2+\|Y_v\|^2=d(X_v,Y_v)^2 .
 \end{aligned}
\]
A contraction preserving endpoint distance preserves the
midpoint by the triangle inequality and uniqueness of the
geodesic. Doubling the midpoint gives
\[
 D_\Xi(X_v\boxplus Y_v)=D_\Xi(B_v\boxplus Y_v).
\]
Use \eqref{eq:gradeconv} on the original data and
\eqref{eq:interporder} with both signs on the separated
data as above. This bounds the left side of
\eqref{eq:gradedextra} by $\|W((B_v\boxplus Y_v)_v)\|^2$.

To compute this last norm fix a digit $i$ and first suppose
that all $a_{v,i}/y,c_{v,i}/y$ are simple. On a common piece
$I$ use the plane sum $V$ and the centered family $L_t$
of Section~\ref{split:digitplane} for $\gamma=y\one_I$.
The two contributions at node $v$ on this piece are
\[
 \frac{a_{v,i}+c_{v,i}}{2y}V,\qquad
 \omega_{v,i}L_v .
\]
The coefficients here are constant on $I$. Every flag on
the independent block pairs to zero with both signs of the
plane and centered lines.

Indeed for a basis vector $d$
and its dual $\phi$, take $b\ge\|\gamma\|_\infty$. In the
notation of Section~\ref{sec:onespec},
\[
 H_\gamma(\phi)=bH_1(\phi)\boxplus F_{b-\gamma}(d).
\]
This follows by cancellation on the coordinate line.
The right side has nonnegative pairing with such a flag
by \eqref{eq:resind} and the expression of $H_1$ in terms
of full paths.
The opposite $F_\gamma(d)$ has pairing zero,
so equality holds.

Superadditivity and opposition now give
the assertion for the two lines.
The same conclusion holds
for the remaining disjoint pieces by the digit plane
calculation, and for their interpolant by \eqref{eq:interporder}
with both signs.

We check the step hypothesis of \eqref{centerinterp}.
Let $z$ denote the remaining datum at any one node and
$L,L'$ two distinct centered directions on $I$. Then
\[
 h(a)=[\one_{z_a},L]+[\one_{z_a},L']\le0,\qquad
 \int_{\R} h(a)\dd a=[z,L]+[z,L']=0 .
\]
The sign follows from $L\boxplus L'=0$.
For example, let $(Z,T)$ have the joint weight law of
$z,L$. Then
\[
 [\one_{z_a},L]-\one_{a<0}m(L)
 =\mathbb E\big((\one_{Z\ge a}-\one_{a<0})T\big).
\]
The integral of the absolute value of the integrand on
the right over the product space is
$\mathbb E|ZT|\le\|z\|\|L\|$. Thus Fubini gives $[z,L]$
after integration in $a$. Repeat for $L'$ and use
$m(L)+m(L')=0$.

Since
$\|\one_{z_a}-\one_{z_b}\|^2=|r(z_a)-r(z_b)|$,
left continuity forces $h(a)=0$ at every level.
The
same calculation applies to $V$ and its opposite.
Thus we may use \eqref{centerinterp} on the centered
terms. Write $W_0$ for the interpolant of the remaining
data, $r=m_i/(2y)$ and $d=\Delta(N,\omega_i)$ on $I$.
Restoring the plane translations gives
\[
 (rV\boxplus dL_{\sigma(s)})\boxplus W_0(s)
\]
with the directional term omitted for $d=0$.
The coefficients are constant on $I$. The two opposite
pairings with $W_0(s)$ vanish for each line, and
$[V,L_t]=0$. Thus, since
$\|V\|^2=2\int_I y^2\dd y/y$ and
$\|L_t\|^2=\|V\|^2/4$, the increment of squared norm is
$r^2\|V\|^2+d^2\|V\|^2/4$, namely
\[
 \frac12\int_I(m_i^2+y^2\Delta(N,\omega_i)^2)\frac{\dd y}y .
\]
The remaining norm after all pieces and digits is $\|W(Y)\|$.
Round the quotients down on a common mesh tending to zero.
The input errors tend to zero in norm, and \eqref{score} gives
\[
 |R_A(F)-R_{A'}(F)|\le\sum_v|A_v-A'_v|,\qquad
 |\Delta(N,\omega)-\Delta(N,\omega')|
 \le\sum_v|\omega_v-\omega'_v| .
\]
For the first inequality each summand
$2\min(A_v,e_v)-A_v=e_v-|A_v-e_v|$ is $1$-Lipschitz
for finite contact order $e_v$. At infinite order the
summand is $A_v$. Taking maxima, dividing by the scale
and passing to the limit gives
the second. The quotients are bounded, and rounding on a
common mesh preserves their order. Hence the right side
converges by dominated convergence and the left side by
contraction. This proves \eqref{eq:gradedextra}.
\end{proof}

\phantomsection
\paragraph{Exact evaluation of an initial segment with one extra digit.}\label{par:extra}
We verify the formula for $\xi_{jU}(s)$ used above.
\begin{lemma}[A single additional digit]
Let\label{res:intinitial} $N'$ consist of $k\ge3$ distinct finite directions and
fix $0\le j<n$. For a finite rational direction $s$ and
a function $b$ let $X(b)$ be the evaluation at $s$ of
the interpolant with unscaled inputs $P_v(b)$ as in the test
construction.

Define $T(b)$ in direction $s$ by the pair of arrays
\[
 T_i(b)=
 \begin{cases}
 (kb,kb)&i<j,\\
 ((k-1)b,b)&i=j,\\
 (0,0)&i>j .
 \end{cases}
\]
Put
\[
 C=2jk^2+(k-1)^2+1,\qquad
 \|T(b)\|^2=C\int b^2\,\frac{\dd y}y .
\]
Then $X(b)=T(b)$ for $b=y\one_U$ and measurable $U\subset(1,p)$.
\end{lemma}
\begin{proof}
For $b=y\one_U$, Lemma~\ref{res:intdigits} gives
$\|X(b)\|^2\le\|T(b)\|^2$.
Indeed on $U$ the weights
for the last digit are all one.
At order $q=p^r$ all targets
$A_v$ equal $2\lfloor q/2\rfloor$.
The map $X\mapsto X^q$
has score $k(2\lfloor q/2\rfloor)-2q$, positive for large
$q$.

Two distinct maps cannot both have positive score, by the
determinant argument of Section~\ref{sec:poly}.
Thus
$\Delta=k-2$ and $(k^2+(k-2)^2)/2=(k-1)^2+1$.

It remains to show $[X(b),T(b)]\ge\|T(b)\|^2$.
For $0\le b_0\le b$ we have
\begin{equation}\label{eq:piecepair}
 [X(b),X(b_0)]\ge\|X(b_0)\|^2+
 \sum_{v,w\in N'}[P_v(b-b_0),P_w(b_0)]\ge\|X(b_0)\|^2 .
\end{equation}
Write $W_0$ for the interpolant of $(P_v(b_0))_v$ before
evaluation and $C_v=P_v(b-b_0)$. In the common coordinate
flat at $v$ we have $P_v(b)=P_v(b_0)\boxplus C_v$.
Evaluation preserves norms and contracts distances, so
\eqref{variational} and \eqref{eq:jetincrement} give
\[
 \begin{aligned}
 [X(b),X(b_0)]
 &\ge\sum_{v\in N'}\ell_v(P_v(b),W_0)-D(W_0)\\
 &\ge\|W_0\|^2+\sum_{v\in N'}[\overline{C_v},W_0].
 \end{aligned}
\]
The constant test $\overline{C_v}$ has degree zero, whence
$[\overline{C_v},W_0]\ge\sum_{w\in N'}[C_v,P_w(b_0)]$.
Each term is nonnegative by \eqref{eq:fixedpos}, since
$P_w(b_0)$ is fixed over the residue pair.

Suppose first $U$ is open. Use the intervals
$I_l=(l(1-\eta/4),l(1+\eta/2))$ with $0<\eta\le1/5$,
taking consecutive endpoints in geometric progression of ratio
$R=(1+\eta/2)/(1-\eta/4)$ starting at $1$. Keep the intervals
contained in $U$, with lower endpoint $a_l$, and put
$b_l=a_l\one_{I_l}$. We claim
\[
 d(X(b_l),T(b_l))\le a_l\eta\sqrt{2\log R}.
\]
For this calculation denote the grading of \eqref{eq:auxcompare}
by $\mathcal R$, to distinguish it from the ratio $R$.
Use the jointly nested family defining the arrays in
Proposition~\ref{res:sabsExtend}. For $I=I_l$ put $G=X_j^I$.
By Proposition~\ref{res:absnext}, $a_lX_{j+1}^I$ lifts
$(a_l,b_l)$ in the auxiliary system for this $G$.
The second coordinate is $a_lG$, the lift of
$(a_l,0)$.

Thus the inputs are precisely the $V_v$ of
\eqref{eq:auxcompare}.
Their evaluation and $T(b_l)$ belong
to the old isometry class for the same weighted observation
$ka_l U(L_0,L_1)$.
For the latter assertion split its two
coordinates in the basis at $s$ as
\[
 a_l((k-1)X_{j+1}^I\boxplus G),\qquad
 a_l(X_{j+1}^I\boxplus(k-1)G).
\]
For each of the two coordinates the coefficients of the
lifts sum to $ka_l$, so the shear and the pairing with the
old sum attain equality in \eqref{eq:shearupper}.
By Lemma~\ref{res:sabsUpper} the grading $\mathcal R$
is isometric on this class. Its commutation with interpolation
here follows from the equality in \eqref{eq:interporder}
in the proof of Proposition~\ref{res:absaux}, also when
$s\in N'$. Both images have the same old term
$ka_l\mathcal R H_2$. In the auxiliary plane the candidate
value therefore has weights $(k-1)b_l,b_l$.
Apply \eqref{eq:dirweight} there to the actual evaluation
with the measure $\nu^*=\nu$ of that same system.
On $I$ the common contact is $\omega=a_l/y$
with $1/R<\omega\le1$.

The map $X^q$ has limiting normalized
score $k\omega-2>0$ since $2R<3\le k$.
Hence the extra
direction is $s$ even at a finite node, and the weights are
$ka_l-y,y$.
Off $I$ both plane terms vanish.
The auxiliary
measure was identified with $\dd y/y$, so the isometry gives
\[
 d(X(b_l),T(b_l))^2=2\int_I(y-a_l)^2\,\frac{\dd y}y
 \le 2a_l^2(R-1)^2\log R .
\]
Here $R-1\le\eta$.

Since $\log R\asymp\eta$ and $a_l\le p$, the errors
$e_l=d(X(b_l),T(b_l))$ satisfy
\[
 \sum_l e_l\le\frac{\log p}{\log R}\,p\eta\sqrt{2\log R}
 =O_p(\sqrt\eta).
\]
Use $\|X(b_l)\|^2\ge\|T(b_l)\|^2-2\|T(b_l)\|e_l$
and \eqref{eq:rankquad} to deduce from \eqref{eq:piecepair}
\[
 [X(b),T(b_l)]\ge
 \|T(b_l)\|^2-(2\|T(b_l)\|+\|X(b)\|)e_l .
\]
Sum using superadditivity and the flat function law for $T$.
Along a sequence $\eta\downarrow0$, $\sum_l b_l\to b$
almost everywhere, excluding the countable set of endpoints,
and in $L^2(\dd y/y)$ by domination. The squared norms of
$T(b_l)$ add exactly. The limit gives the desired pairing.

For measurable $U$, take relatively open $U'$ with $U\subseteq U'\subseteq(1,p)$ and
$\nu(U'\setminus U)\to0$, $\dd\nu=\dd y/y$. Set $b'=y\one_{U'}$.
By contraction, replacing one node at a time,
\[
 d(X(b'),X(b))\le k\sqrt{2j+1}\,\|b'-b\|_{L^2(\nu)}
 \le kp\sqrt{(2j+1)\nu(U'\setminus U)}.
\]
Thus the pairing inequality passes to the limit. Finally
\[
 d(X(b),T(b))^2
 \le\|X(b)\|^2-\|T(b)\|^2\le0 .
\]
Division by $k$ proves the elemental evaluation formula.
\end{proof}

\paragraph{Proof of \eqref{comparephi}.}
\begin{lemma}[Comparison at distinct nodes]
For\label{res:sitphi} $k$ distinct allowed nodes $N$ and a test $\xi$ of
finite degree, the functions $\Psi_v$ satisfy \eqref{comparephi}.
\end{lemma}
\begin{proof}
Let $W_*$ interpolate $tZ_v(A,C)$ on $N$ and put
$M_0=\|P_*\|_p^2+\|Q_*\|_p^2$. Apply \eqref{eq:gradednorm}
to $tA,tC$. The sum scales by $kt=\lambda$, while the gap
uses $t(A_i-C_i)=d_i$ separately at each node. This gives
\begin{align*}
 \|W_*\|^2&\le\frac12\sum_i\int_1^p
   \big(\lambda^2(A_i+C_i)^2+y^2\Delta(N,d_i/y)^2\big)\frac{\dd y}y\\
 &=\lambda^2\big(\|P_*+a\|_p^2+\|Q_*+b\|_p^2\big)+\mathcal R(N).
\end{align*}
For the second line put $x_i=p_i+a_i$, $y_i=q_i+b_i$.
Then $A_i+C_i=x_i+y_i$ and Lemma~\ref{res:sitpoint}
gives $yL(N,d_i/y)=\lambda(x_i-y_i)$. Thus the part with
$L^2$ in place of $\Delta^2$ contributes
$\lambda^2(x_i^2+y_i^2)$ before integration, and the remainder
is precisely \eqref{gapint}.
The auxiliary nodes are disjoint from $N$. Apply
\eqref{eq:variatlower} with $(F,H)=(A,C)$ and
$w_i=D_i\one_{u_i>0}$. By \eqref{variational} and the
identity for $K$ in Section~\ref{par:test},
\[
 [W_*,\xi_0]\ge\lambda(K-\epsilon),\qquad
 \|\xi_0\|=\|\xi_0(0)\|\le\sqrt{M_0}+\epsilon .
\]
Here evaluation preserves the marginal ranks, and the two
independent residue coordinates give
$\|Z_0(P_*,Q_*)\|^2=M_0$. Since
$2K=2M_0+2(a,P_*)_p+2(b,Q_*)_p$, we obtain
\begin{align*}
 d(W_*,\lambda\xi_0)^2
 &\le\lambda^2\big(B+2K-M_0+(\sqrt{M_0}+\epsilon)^2
                   -2K+2\epsilon\big)+\mathcal R(N)\\
 &\le\lambda^2 B+\mathcal R(N)+320\lambda^2 s^3\epsilon .
\end{align*}

Indeed $M_0\le32s^3$ by $p_i,q_i\le n+1$ and
$n\log p\le s$, $n\le s$. Thus
$(2\sqrt{M_0}+\epsilon+2)\epsilon\le320s^3\epsilon$.
Finally, since $kt=\lambda$, we have
\[
 \begin{aligned}
 \sum_{v\in N}\Psi_v(\xi)-D(\xi)
 &=\Phi_{tZ(A,C)}(\xi)-[\lambda\xi_0,\xi]\\
 &\le[W_*,\xi]-[\lambda\xi_0,\xi]\\
 &\le d(W_*,\lambda\xi_0)\|\xi\|
 \le\tfrac12\big(d(W_*,\lambda\xi_0)^2+\|\xi\|^2\big)
 \end{aligned}
\]
by \eqref{eq:rankquad}. This proves \eqref{comparephi}.
\end{proof}

\paragraph{Proof of \eqref{evalgap}.}
\begin{lemma}[Evaluation error from the squared norm]
On\label{res:siteval} $\mathcal G$, the interpolant $W$ of the sampled data
satisfies \eqref{evalgap} for $J_P=\lambda^{-1}W(0)$.
\end{lemma}
\begin{proof}
On $\mathcal G$ the sampled classes are distinct, so each
$v\in N$ determines its draw and its full slope. These classes
avoid the auxiliary set used to construct $\xi_1$.
The second partition in the datum is the opposite of the
full auxiliary block moved by the sampled permutation, with
weight $\theta$. The construction of \eqref{eq:threeobs}
below gives, at each node, an approximant
\[
 \tilde z_v=t\big((Z_{L,L'}(h+1,h)\boxplus y_v)
                      \boxplus\theta U_{J_v}^-\big),\qquad
 d(z_v,\tilde z_v)\le t\eta_0.
\]
Here $L=E_0+s_vE_1$, $L'=E_1$ for the full normalized slope
$s_v$ reducing to $v$. The complementary observation in
\eqref{eq:threeobs} gives $y_v=U(Z_{\rm top})$ in the
notation below. It is independent of $(L,L')$. Thus the
observed full partition splits as $U(L)\boxplus y_v$,
and $U(L)$ supplies the extra unit on each layer of $h$.
Interlacing is required for the test $(a,b)$, while the input
$(h+1,h)$ satisfies the alternative $1\le F_{n-1}$.

Put $m=m(a)+m(b)$ and $z_v^0=tZ_{L,L'}(h+1,h)$.
For $\xi_1=\xi(a,b)$ the identity following the construction
of the two tests and \eqref{eq:variatlower} give
\[
 \lambda^{-1}\Phi_{z^0}(\xi_1)
 \ge (2h+1,b)_p+(h+\alpha-\beta,a-b)_p-\epsilon
 =B+\theta m-\epsilon .
\]
Apply \eqref{eq:jetincrement} first to $t y_v$ and then to
$t\theta U_{J_v}^-$. Since the two constant tests satisfy
$[\bar y_v,\xi_1]\ge0$ and
$[\overline{U_{J_v}^-},\xi_1]\ge-m-\delta'$, we have
\[
 \ell_v(\tilde z_v,\xi_1)
 \ge \ell_v(z_v^0,\xi_1)-t\theta(m+\delta').
\]
The term $kt\theta m=\lambda\theta m$ cancels, giving
\[
 \Phi_{\tilde z}(\xi_1)\ge\Phi_{z^0}(\xi_1)-kt\theta(m+\delta')
 \ge\lambda(B-\epsilon-\theta\delta').
\]

The local pairing is $\|\xi_1\|$-Lipschitz in the datum.
Since $\sum_v d(z_v,\tilde z_v)\le kt\eta_0$, replacing
the approximants gives
\[
 \Phi_z(\xi_1)\ge\lambda
 (B-\epsilon-\theta\delta'-\eta_0\|\xi_1\|),\qquad
 \|\xi_1\|\le\sqrt B+\epsilon .
\]

By \eqref{variational},
\[
 d(W,\lambda\xi_1)^2\le\|W\|^2-\lambda^2 B
 +\lambda^2(2\sqrt B\,\epsilon+\epsilon^2+2\epsilon+
        2\theta\delta'+2\eta_0(\sqrt B+\epsilon)).
\]
Evaluation at zero is nonexpanding and
$d(\xi_1(0),Z')\le\epsilon$. Therefore
\[
 d(J_P,Z')^2\le2\lambda^{-2}d(W,\lambda\xi_1)^2+2\epsilon^2 .
\]
Since $\delta'\le\epsilon\le1$, $\theta\le1$, $\sqrt B\le6s^2$
and $s\ge1$, the error above $2\lambda^{-2}(\|W\|^2-\lambda^2B)$
is at most
\[
 (4\sqrt B+4\epsilon+4)\epsilon+4\theta\delta'
 +4\eta_0(\sqrt B+\epsilon)
 \le36s^2\epsilon+28s^2\eta_0 .
\]
This proves \eqref{evalgap}.
\end{proof}

\subsection{The two lifts of one direction}\label{par:twolifts}
We prove the estimate \eqref{onedraw} for a single draw.
To distinguish the auxiliary coordinates from the subset $I$
in that estimate, write $I_0$ for the auxiliary block,
$U_0$ for its full flag and $U_0^-$ for the chosen opposite.
Write $\Pi$ for projection to the fixed cone of the stabilizer
of that block.

Use a tolerance $\tau$ with
$\chi=\tau+2\eta_0$, $\chi+\epsilon\le\delta^2$.
The projection estimates proved below concern the two residue coordinates and
functions bounded by $s+n+2$.
The finite subgroup of the
stabilizer is chosen to approximate projection to tolerance
$\tau$ also on the finitely many flags specified below.

Fix a paired choice of slopes $l,l+p$, with common class $v$.
Here $l$ represents the actual slope to the working precision.
We construct jointly independent
uniform $F,G$ modulo $p^{n+1}$ and $R,R'$ uniform on a common
finite set, independent also of one another, with
\[
 F\bmod p^n=E_0+lE_1,\qquad G\bmod p^n=E_1.
\]
The two observation flags and $U_0$ are respectively within
$\eta_0$ of
\begin{equation}\label{eq:threeobs}
 U(F,R),\qquad U(F+pG,R'),\qquad U(F,E_1,R,R').
\end{equation}
In the two cases write $L$ for the first entry $F$ or $F+pG$,
$Z_{\rm top}$ for its digit of index $n$ together with the
corresponding $R$ or $R'$, and $Z_L(f,c)$ for the double
function on $(L\bmod p^n,E_1)$.

Write $F=F_*+p^n a$ with $0\le F_*<p^n$ and $0\le a<p$.
Conditionally on $(F_*,G,R,R')$, the top digit of $L$ is
\[
 a \quad\text{or}\quad
 a+\left\lfloor(F_*+pG)/p^n\right\rfloor\bmod p .
\]
Both have the uniform law modulo $p$, independently of the
conditioning tuple. Moreover
$(E_0,E_1)=(F_*-lG,G)\bmod p^n$ is independent of $(R,R')$.
Hence the top digit together with the corresponding $R$ or $R'$
is independent of $(E_0,E_1)$ in each comparison.
For $i<n$ set
\[
 f_i=h_i+1,\quad c_i=h_i,\qquad f'_i=f_i+q_i,\quad c'_i=c_i+p_i .
\]
Before addition of the opposite, the ideal input and its
modification are
\[
 X=Z_L(f,c)\boxplus U(Z_{\rm top}),\qquad
 X'=Z_L(f',c')\boxplus U(Z_{\rm top}).
\]
Write $R_L=R$ or $R'$ according to the draw, and let $U_L$
denote the actual observation of $B_1$ or $B_2$ below. In both
cases we have
\[
 \begin{aligned}
 X &= Z_L(h,h)\boxplus U(L,R_L),\\
 X'&= Z_L(h+Q_*,h+P_*)\boxplus U(L,R_L).
 \end{aligned}
\]
Indeed
\[
 U(L,R_L)=U(L\bmod p^n)\boxplus U(Z_{\rm top}),
\]
where $Z_{\rm top}$ is independent of both residue coordinates.
Regroup by \eqref{eq:disjointassoc} and add the $n$ unit
layers in the first entry by \eqref{eq:digitpair}.

The common shear gives $Z_L(h,h)=Z$ in the first line,
with $Z$ as in \eqref{nodeest}. In the second line the
interlacing of $P_*,Q_*$ makes each residual array decreasing.

For either residual flag $T$ the construction below gives
$d(T,\Pi T)\le\tau$. Since $\Pi T\boxplus U_L$ is fixed
over $I_0$, comparison with this particular competitor gives
\[
 d(T\boxplus U(L,R_L),\Pi(T\boxplus U(L,R_L)))
 \le d(T,\Pi T)+d(U(L,R_L),U_L)\le\tau+\eta_0\le\chi.
\]
This estimate uses no bound on how the top digit of $L$ alone
moves under the stabilizer. Cancel the independent common
summand $U(Z_{\rm top})$ by \eqref{eq:disjointmetric}.
By \eqref{eq:digitpair} on the two independent entries,
\[
 d(X,X')^2
 =\|f'-f\|_p^2+\|c'-c\|_p^2
 =\|Q_*\|_p^2+\|P_*\|_p^2=M_0 .
\]

\paragraph{Construction of the coupling.}

Write $N'=Q/Y$.
The full block records a uniform pair
$(U,U')$ on $Q^{2d}/Y$ points.
To couple it with uniform
residues modulo $p^n$, condition on both coefficient vectors
modulo $Y$.
Indeed the condition $U'-U\in\mathfrak a$ depends only on
these vectors modulo $Y$ since $Y\OO_M\subseteq\mathfrak a$.
Every admissible pair of such vectors has $(N')^{2d}$
lifts. The remaining quotients are therefore independent
uniform integers in $[0,N')$.

In each vector choose a coordinate whose
basis element is a unit at $\PP_P$.
Such a coordinate exists since the basis spans $1$ over
$\Z$. Restrict each selected quotient to
$[0,p^n\lfloor N'/p^n\rfloor)$. Given all other quotients,
each reduction on this event is an affine function of its
selected quotient with unit linear coefficient modulo
$p^n$, since $p>Y$ and $p$ splits completely.
Thus the conditional joint mass at any residue pair is $p^{-2n}$.

On failure replace
them by fresh uniform residues.
Writing $D,D'$ for the resulting residues, set
\[
 (E_0,E_1)=(D,(u/A)(D'-D)).
\]
This change has determinant $u/A$, a unit. The conditional
distribution of $(D,D')$ is uniform on the product both on
success and after replacement on failure. Each restriction
loses fewer than $p^n$ values out of $N'$, so the discrepancy
probability is at most
\[
 \tau_0=2p^n/N'.
\]
Let $E^{\rm old}$ denote the normalized pair before replacement
and $E=(E_0,E_1)$. For a permutation $\gamma$ fixing the full
block, $\gamma E^{\rm old}=E^{\rm old}$. Thus
\[
 \Pr(\gamma E\ne E)
 \le \Pr(\gamma E\ne\gamma E^{\rm old})+\Pr(E\ne E^{\rm old})
 \le2\tau_0.
\]
After any invertible linear change of $E$ the two coordinates
remain uniform and each discrepancy probability is at most
$2\tau_0$. For each coordinate apply
Lemma~\ref{res:intcontinuity} after dividing its function by
$s+n+2$. By contraction of addition the distances add as
upper bounds. Thus Section~\ref{sec:simproj} bounds the
distance of the two-function flag from its projection by
\[
 \tau=8(s+n+2)\Delta(4\tau_0,n\log p).
\]
Indeed the bound holds for each translate, hence on the closed
convex hull of the orbit, which contains the projection.

To make the finite group choice precise, first take the common
enlargement constructed below. Exhaust the stabilizer of $I_0$
by the finite groups $\Gamma_m$ of permutations fixing the block
variable on finite sets $m$ of coordinates containing $I_0$,
ordered by inclusion.
Write $C_m$ for their fixed cones and $P_m$ for the projections.
For any $y$ and $j\ge m$, $P_jy\in C_m$, so
\[
 d(P_my,P_jy)^2\le d(y,P_jy)^2-d(y,P_my)^2,\qquad
 d(y,P_my)\le d(y,\Pi y).
\]
Put $a_m=d(y,P_my)^2$ and $a=\sup_m a_m\le d(y,\Pi y)^2$.
For $i,j\ge m$ choose $k$ containing both finite sets. Then
\[
 d(P_i y,P_j y)\le\sqrt{a_k-a_i}+\sqrt{a_k-a_j}
 \le2\sqrt{a-a_m}.
\]
Thus the projections converge. Their limit belongs to
every closed $C_m$ and is within $d(y,\Pi y)$ of $y$,
so it equals $\Pi y$.
For the $X_0$ of \eqref{eq:midfull} put
\[
 y_{p,v}=\Pi X_0\boxplus eU_0^-.
\]
For each prime and each direction the point $y_{p,v}$ depends
only on the common residue pair, $v$ and the fixed block, as
shown after \eqref{eq:midfull}. Let $\tau_p>0$ denote the
value of $\tau$ at $p$. By finiteness, a single enlargement $m$
satisfies
\[
 \max_{p\in\mathcal P}\ \max_{v\in\mathbb F_p}
 \frac{d(P_my_{p,v},\Pi y_{p,v})}{\tau_p}\le1 .
\]
Use this $m$ for the common uniform sample space
\[
 \left(\{1,2\}\times\{1,\ldots,H_0\}^{d}\times\Gamma_m\right)^k .
\]
The conditional choices in the residue couplings are made on
the pattern space. They are fixed when averaging over this
sample space. In particular $m$ is independent of the test
$\xi$ in \eqref{onedraw}.

For a pair indexed by $z,z+u_P$ write
\[
 B_1=U+zW,\quad B_2=U'+(z+u_P)W,\quad
 Q'=p^{n+1}\lfloor Q/p^{n+1}\rfloor .
\]
The map $(U,U')\mapsto(B_1,B_2)$ is injective, since
$B_2-B_1=(A+m_*u_P)(U'-U)/A$ with nonzero multiplier.
Keep only pairs for which both new vectors belong to the box
of side $Q'$. The discarded proportion is at most
\[
 b_*=2d(8\kappa^7s^{-200}+p^{n+1}/Q).
\]
In fact the two marginal vectors $U,U'$ are uniform.
The coefficients of the perturbations are bounded by
$4\kappa^7Qs^{-200}$ using
$\|z\|_\infty,\|z+u_P\|_\infty\le3\kappa^2 H_0$,
$\|U'-U\|_\infty\le\kappa Q$, $m_*\le\kappa$,
$\|1/A\|_\infty\le\kappa Y^{-1/d}$ and the basis bound
for coefficients.

Put $m=\lfloor4\kappa^7Qs^{-200}\rfloor$. A coordinate in
$[m,Q'-m)$ remains in the smaller box after any such integral
perturbation. At most $2m+Q-Q'$ values are lost per coordinate,
with $Q-Q'<p^{n+1}$. Summing the marginal probabilities over
the $2d$ coordinates gives the claimed bound without conditioning
on the perturbations.
At a boundary point of the first list use the pair
$(z,z+u_P)$, and at one of the second use $(z-u_P,z)$.
In either case the missing vector is taken in the full
lattice. Indeed $\|u_P\|_\infty\le s^{-300}Y^{1/d}=o(H_0)$,
so the same perturbation estimate holds. This introduces
no additional draw in either list.

On the smaller box, index each point by its residue modulo
$\PP_P^{n+1}$ and its index in that fiber. All fibers have
size $r=(Q')^d/p^{n+1}$ by the same unit coordinate argument.
On retained pairs use the index
\[
 (F_0,G_0,R_0,R'_0)=
 \big(B_1\bmod\PP_P^{n+1},\ (B_2-B_1)/p\bmod\PP_P^n,\
             \mathrm{index}(B_1),\mathrm{index}(B_2)\big),
\]
with division in the local ring. Indeed, given these four
entries, the residues of $B_1,B_2$ are $F_0,F_0+pG_0$ modulo
$\PP_P^{n+1}$. Their two indices then recover the vectors.
The target has size
\[
 M=p^{2n+1}r^2=\frac{(Q')^{2d}}p,\qquad
 \frac{M}{Q^{2d}/Y}=\frac Yp\left(\frac{Q'}Q\right)^{2d}\le1
\]
by Lemma~\ref{thinprimes}.
Where the residue coupling succeeds, the identities
\[
 B_1=U+\frac{m_*z}{A}(U'-U),\qquad
 B_2-B_1=p\frac{u}{A}(U'-U)
\]
give $G_0=E_1$ and $F_0\bmod p^n=E_0+lE_1$,
since $l\equiv m_*z/u\bmod p^n$.

Let $\mathcal S$ denote simultaneous success of the residue
coupling and both box restrictions. For each index $i$ put
$a_i=\Pr(\mathcal S\text{ and index }i)$. Injectivity on
the retained pairs and uniformity of $(U,U')$ give
$0\le a_i\le Y/Q^{2d}\le 1/M$.
In the fiber $I_c$ of $c=(E_0+lE_1,E_1)$ there are $pr^2$
indices. The linear change to $c$ is invertible, so
\[
 \sum_{i\in I_c}(M^{-1}-a_i)
 =p^{-2n}-\sum_{i\in I_c}a_i
 =:b_c .
\]
Here $b_c$ is the joint probability of failure and the given
value of $c$. Indeed on $\mathcal S$ the index belongs to
$I_c$, and $c$ has mass $p^{-2n}$ without conditioning.
Given failure and $c$ with $b_c>0$, choose $i\in I_c$
with probability $(M^{-1}-a_i)/b_c$.
Indeed, for $b_c>0$ the new mass at each $i\in I_c$ is
\[
 a_i+b_c\frac{M^{-1}-a_i}{b_c}
 =M^{-1}=p^{-(n+1)}p^{-n}r^{-1}r^{-1}.
\]
For $b_c=0$ each nonnegative deficit is already zero.
Thus $F,E_1,R,R'$ are jointly independent and uniform on
their respective sets. For each pair one may use a fresh
uniform coordinate of size a common denominator of the
conditional probabilities over all the fibres.

Adjoin a fresh independent uniform digit $a'\bmod p$ and
put $G=E_1+p^na'$ using least nonnegative representatives.
Then for every possible $(f,g,r_1,r_2)$,
\[
 \Pr((F,G,R,R')=(f,g,r_1,r_2))
 =\frac1{pM}=p^{-2(n+1)}r^{-2}.
\]
On simultaneous success the residue and the index in its fiber give
\[
 B_1\longleftrightarrow(F,R),\qquad
 B_2\longleftrightarrow(F+pG,R'),\qquad
 (U,U')\longleftrightarrow(F,E_1,R,R').
\]
Indeed $pG=pE_1\bmod p^{n+1}$, and the last correspondence uses
injectivity of the map to $(B_1,B_2)$. Each correspondence is a
bijection between the values attained on success.

Use the same $(E_0,E_1)$ for all pairs at this prime.
Separate fresh coordinates realize all the conditional choices
for the finitely many primes and pairs on a common enlargement.
Only the original observations enter the sampling law.

For observations $D_1,D_2$ taking at most $D$ values each,
let $J$ indicate an exceptional event of probability $b\le1/2$
outside which they determine each other. Writing $H$ for
entropy, the chain rule gives
\[
 H(D_1\mid D_2)\le H(J)+H(D_1\mid D_2,J)
 \le H(J)+b\log D\le3b^{3/4}+b\log D .
\]
The reverse conditional entropy has the same bound. Each
conditional entropy is the squared distance from the
corresponding coarser flag to the joint flag. The triangle
inequality therefore gives a distance at most
$2\Delta(b,\log D)$ between the two flags. For each of the
three comparisons take $D=Q^{2d}/Y$, since the observations
are functions of the original block and the comparison
variables are functions of the $M$ indices. With
$b\le\tau_0+b_*$ we can therefore take
\[
 \eta_0=2\Delta(4\tau_0+2b_*,2d\log Q+2).
\]

In particular $Q\ge(2Y)^{n+6}$, $p\le2Y$ and
$Y\ge(kt)^{300d}$ give
$\tau_0\le2Y^{-5}$, $p^{n+1}/Q\le Y^{-5}$.
Using $d\le\kappa$, $\kappa^{10}\le s$ and $k,t\ge s^{300d}$ gives
$4\tau_0+2b_*\le s^{-190}$. Since $2d\log Q\le s$ and
$n\log p\le s$, both uses of $\Delta$ satisfy
\[
 \Delta(r,H)^2\le3s^{-285/2}+(s+2)s^{-190}\le4s^{-285/2}
 \qquad(0\le r\le s^{-190},\ 0\le H\le s+2).
\]
Thus $\eta_0\le4s^{-285/4}\le s^{-70}$,
$\tau\le48s^{1-285/4}\le s^{-69}$ and
$\tau+2\eta_0+20s^2/k\le s^{-60}=\delta^2$.
This proves the coupling bounds used above, including the
single-observation version on the boundary.

\paragraph{Error in changing the two functions.}
For a fixed permutation $\gamma$ in the finite group put
\[
 z_*=t(X\boxplus\theta\gamma U_0^-),\qquad
 z_{**}=t(X'\boxplus\theta\gamma U_0^-),\qquad
 H(z,\xi)=\ell_v(z,\xi)-D(\xi).
\]
Then $d(z,z_*)\le t\eta_0$. Define
\[
 J(f,c)=(f,Q_*)_p+(c,P_*)_p,\qquad m_*=m(P_*)+m(Q_*),
\]
using $m_*$ locally for a mass. We claim
\begin{align}
 t^{-1}H(z_{**},\xi_0)&\ge J(f,c)+M_0-\theta m_*-\epsilon-\theta\delta',
 \label{eq:singlelo}\\
 t^{-1}H(z_*,\xi_0)&\le J(f,c)-\theta m_*+50s^2(\chi+\epsilon).
 \label{eq:singlehi}
\end{align}
For \eqref{eq:singlelo} include the single-node tests in the
choice of $\xi_0$ in the simultaneous construction. With one node divide
by $t$ and replace $\beta$ in \eqref{eq:variatlower} by $y/t$.
Use $w_i=\alpha\one_{u_i>0}$. If $u_i>0$, the definition of
$r_i$ forces $\beta<T_i\le\alpha-\beta$ and $r_i=\beta$.
Since $T_i\le1-\alpha+\beta$, this excludes $\alpha=1$.
We have $f'_{n-1}\ge1$ and
\[
 u_i>0\ \Longrightarrow\
 r_i=\beta,\quad 0<u_i\le1-\alpha,\quad
 \alpha=y/t,\quad f'_i-c'_i=1-u_i\ge\alpha .
\]
Thus $(w-y/t,P_*-Q_*)_p=0$. The main terms in the
one-node bound reduce to
\[
 \begin{aligned}
 &(f'+c',Q_*)_p+(c'+w-y/t,P_*-Q_*)_p\\
 &\qquad=(f',Q_*)_p+(c',P_*)_p
 =J(f,c)+\|Q_*\|_p^2+\|P_*\|_p^2=J(f,c)+M_0 .
 \end{aligned}
\]
Apply \eqref{eq:jetincrement} twice, first with $tU(Z_{\rm top})$,
then with $t\theta\gamma U_0^-$. After division by $t$ the
positive auxiliary term contributes at least zero and the
opposite contributes at least $-\theta(m_*+\delta')$.

For \eqref{eq:singlehi} take a finite direction $v'\ne v$ and put
$Y'=\xi_0(v')$, $Y_*=Z_{v'}(P_*,Q_*)$. The two-node inequality \eqref{eq:twotest}
with zero second input gives
$H(z_*,\xi_0)\le[z_*,Y']$. We have
\[
 d(Y',Y_*)\le\epsilon,\quad \|Y_*\|\le6s^2,\quad
 [X,Y_*]=J(f,c),\qquad [U_0,Y_*]\ge m_*-6\eta_0s^2.
\]

For the first equality take $M$ to be the linear form
of slope $v'$ in $Y_*$.
In the basis $L,E_1$ it has the
form $L+dE_1$ with $d$ a unit, since $v'\ne v$.
As $c\le f$,
we may rescale $E_1$ by $d$ and add $L$ in the second
coordinate of $X$.

Likewise $Q_*\le P_*$ permits changing
the complement of $M$ in $Y_*$ to $L$.
Thus in the common
basis $L,M$ the functions are $(f,c)$ and $(Q_*,P_*)$.
The extra observation in $X$ is independent of this pair.

In the second use the last flag in \eqref{eq:threeobs},
which contains both residue coordinates.
For any $Y$,
\[
 [X\boxplus\theta\gamma U_0^-,Y]
 \le [X,Y]-\theta[U_0,Y]+2\chi\|Y\|.
\]

Indeed $V=\Pi X$ is fixed by $\gamma$. By Lemma~\ref{res:sabsFull}
it belongs to the parallel set of $U_0,\gamma U_0^-$, so
\[
 [V,Y]=[(V\boxplus\theta\gamma U_0^-)\boxplus\theta U_0,Y]
 \ge [V\boxplus\theta\gamma U_0^-,Y]+\theta[U_0,Y].
\]
Replacing $V$ by $X$ in the two pairings changes each by at most
$\chi\|Y\|$. Apply the resulting inequality with $Y=Y'$,
using $\|X\|\le6s^2+s$ and $\|U_0\|\le s$. The error is bounded by
$(6s^2+2s)\epsilon+6\eta_0s^2+2\chi(6s^2+\epsilon)$, as wanted.

Write $\Delta(\xi)=\ell_v(z_{**},\xi)-\ell_v(z_*,\xi)$.
The comparison \eqref{eq:jetresidual} with $\zeta=t\xi_0$ gives
\begin{align*}
 [\zeta,\xi]-\Delta(\xi)
 &\le\|\xi\|\sqrt{d(z_*,z_{**})^2+\|\zeta\|^2-2\Delta(\zeta)}\\
 &\le t\|\xi\|\sqrt{200s^2(\chi+\epsilon)} .
\end{align*}
Indeed $d(z_*,z_{**})^2\le t^2M_0$ and
$\|\zeta\|\le t(\sqrt{M_0}+\epsilon)$. By homogeneity in the test
and cancellation of the degree terms in
\eqref{eq:singlelo}--\eqref{eq:singlehi},
\[
 t^{-2}\Delta(\zeta)\ge
 M_0-\epsilon-\theta\delta'-50s^2(\chi+\epsilon).
\]
The radicand divided by $t^2$ is therefore at most
\[
 2\sqrt{M_0}\epsilon+\epsilon^2+2\epsilon+2\theta\delta'
 +100s^2(\chi+\epsilon)\le200s^2(\chi+\epsilon),
\]
since $\sqrt{M_0}\le6s^2$, $\delta'\le\epsilon\le1$ and $\theta\le1$.
Equivalently, for each $\gamma$,
\[
 \ell_v(z_*,\xi)\le
 \ell_v(z_{**},\xi)-t[\xi_0,\xi]
 +t\|\xi\|\sqrt{200s^2(\chi+\epsilon)} .
\]
This produces the term $-t[\xi_0,\xi]$ in $\Psi_v$.

\paragraph{Midpoint and cutoff.}
Extend $f',c'$ by $f'_n=1,c'_n=0$. The two modified flags
are now the functions $(f',c')$ on $(F,G)$ and $(F+pG,G)$ with
independent terms $U(R),U(R')$, respectively. For $0\le i<n$
put
\[
 m_i=(f'_{i+1}+c'_i)/2,\quad
 f''_0=f'_0,\quad f''_{i+1}=\min(f'_{i+1},m_i),\quad
 c''_i=\max(c'_i,m_i),\quad c''_n=0 .
\]
We verify the midpoint assertion before adding the
independent terms.
Since $T_{n-1}=0$ and $h_{n-1}=0$,
$f'_{n-1}=1$ and $c'_{n-1}=0$.
Both extended functions
are decreasing.
The extension in $F$ simply adds its last
digit with function one.

Indeed subtract one from the first
$n$ entries of $f'$ and add the full partition of $F$,
using \eqref{eq:digitpair} and the independent final digit.
This also works with $F+pG$ in place of $F$.
For $i<n$,
\[
 f'_i-c'_i=1-u_i\ge\tfrac12,\qquad
 f''_i\ge (f'_i+c'_i)/2\ge c''_i\ge f''_{i+1}.
\]

Indeed for $i>0$ we have $m_{i-1}\ge(f'_i+c'_i)/2$,
and for $i=0$ use $f''_0=f'_0$. In the other direction
\[
 (f'_i+c'_i)/2\ge\max(c'_i,m_i)=c''_i
 \ge m_i\ge\min(f'_{i+1},m_i)=f''_{i+1}.
\]
Since $f''_n=1/2\ge c''_n=0$, both sequences decrease.
Lemma~\ref{res:intshear} with $a=1$ gives invariance
under $F\mapsto F+pG$.

The changes are
\[
 f'_{i+1}-f''_{i+1}=c''_i-c'_i=\tfrac12(f'_{i+1}-c'_i)_+ .
\]
All other entries are unchanged. By the function metric the
squared distance to either endpoint is
\[
 \tfrac12\sum_{i<n}\int_1^p (f'_{i+1}-c'_i)_+^2\,\frac{\dd y}{y}
 =:\tfrac12 D_* .
\]

For the reverse bound put $R_0=G\bmod p^n$, let $T$ be
the last digit of $G$, and set
\[
 V=T+pR_0\pmod {p^{n+1}},\qquad
 L=F+pG,\qquad L'=F+V=L+T .
\]
Use the least nonnegative representative of $T$ in these sums.
Write $A(M)$ for the flag with function $f'$ on $M$, and
$C(R_0)$ for the one with function $c'$ on $R_0$.
Take $J=\rho U(T)$ with $\rho>\sup f'_0$. Addition of $J$
to both endpoints preserves distance by independence of $T$
from $(F,R_0)$. Moreover
\[
 A(L)\boxplus J=A(L')\boxplus J .
\]
Indeed the shear on two full cyclic variables gives
$A\preceq \rho U$.
This also permits an arbitrary shift
depending on $T$.
To see this, adjoin a fresh uniform cyclic
variable $D$ independent of $L,T$.
Compare $A(L)$ and
$A(L+T)$ after adding $\rho U(D,T)$ to each.

More precisely, $(L,D,T)$ and $(L+T,D-T,T)$ both have
the product law, since for fixed $T$ the first two coordinates
undergo translations. Hence \eqref{eq:disjointassoc} and
Lemma~\ref{res:intshear} with $a=0$ give
\[
 \begin{aligned}
 A(L)\boxplus\rho U(D,T)
 &=A(L+D)\boxplus\rho U(D,T)\\
 &=A((L+T)+(D-T))\boxplus\rho U(D-T,T)\\
 &=A(L+T)\boxplus\rho U(D,T).
 \end{aligned}
\]
Here $(D-T,T)$ is a bijective recoding of $(D,T)$.

Cancel $\rho U(D)$ by the independent product formula.
Since $R_0$ is independent of $(L,T)$ and of $(L',T)$,
the new endpoints are therefore
\[
 A(F)\boxplus(J\boxplus C(R_0)),\qquad
 A(F+V)\boxplus(J\boxplus C(R_0)).
\]

Write $\Xi(M)=\boxplus_{j<h}U(M\bmod p^j)$ for a residue
of length $h$. Use $\Xi=\Xi(F)\boxplus\Xi(V)$.
Since $V\bmod p^j$ records $T$ and $R_0\bmod p^{j-1}$ for
$1\le j\le n$,
\[
 \Xi(V)=nU(T)\boxplus\Xi(R_0).
\]
Put $b=(\rho,c'_0,\ldots,c'_{n-1})$, a decreasing array since
$\rho>\sup f'_0\ge\sup c'_0$. The separated digits of
$Z_p(b,V)$ are $J$ followed by the separated digits of
$C(R_0)$. Thus \eqref{eq:gradedres} and independence give
\[
 d_{\Xi(V)}(J\boxplus C(R_0),Z_p(b,V))=0.
\]
Both $F$ and $F+V$ are individually independent of $V$, and
$\Xi(F+V)\boxplus\Xi(V)=\Xi$ by the bijection on every
joint initial segment. The replacement therefore has zero
$d_\Xi$ distance at both endpoints.

Apply \eqref{eq:matrixprefix} at length $n+1$ with the identity
and $\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$.
At each digit the two bases are $(u,v)$ and $(u+v,v)$ over
$\mathbb F_p$. The separated flags belong to the parallel set
of $\Xi$ with the opposite from the individual digit blocks.
Their ordinary distance thus equals their $d_\Xi$ distance,
a lower bound for the original distance by \eqref{eq:grmetric}.

Here is the calculation on one digit pair $u,v$. Put $w=u+v$
and denote the one-digit flag of function $b$ on $v$ by
$D_v(b)$, and similarly for $u,w$. For the two functions
$a,b$ at this digit put
\[
 m=\min(a,b),\qquad r=(a-b)_+,\quad r'=(b-a)_+,\qquad
 H=(D_u(m)\boxplus D_v(m))\boxplus D_v(r').
\]
The first parenthesis is unchanged on replacing $u$ by $w$.
The two flags are therefore $H\boxplus D_u(r)$ and
$H\boxplus D_w(r)$, by regrouping in their respective bases.
The common-function shear gives
$D_u(r)\boxplus D_w(r)=D_u(r)\boxplus D_v(r)$.
Compute $H$ in the bases $(u,v)$ and $(w,v)$ respectively.
Independence of the two coordinates in each basis gives
\[
 [H,D_u(r)]=[H,D_w(r)]=\int_1^p mr\,\frac{\dd y}y,
 \qquad
 [H,D_v(r)]=\int_1^p(m+r')r\,\frac{\dd y}y .
\]
Since $rr'=0$, these three pairings agree. Thus in the
common flat for $H,D_u(r),D_v(r)$ we obtain
\[
 \begin{aligned}
 [H,D_u(r)\boxplus D_w(r)]
 &=[H,D_u(r)\boxplus D_v(r)]\\
 &=[H,D_u(r)]+[H,D_w(r)] .
 \end{aligned}
\]

By \eqref{eq:flatold} we may drop $H$ from the distance.
Independence of $u,w$ gives squared distance
$2\int_1^p r^2\dd y/y$. At the first digit $b=\rho$
and this vanishes. At each subsequent digit the pair is
$a=f'_{i+1}$, $b=c'_i$. The squared distances on the
independent blocks add to $2D_*$.

The two distances through the intermediate flag
sum to $\sqrt{2D_*}$, which is also the lower bound on the
endpoint distance.
Equality and uniqueness of geodesics
identify the midpoint, including the case $D_*=0$.

Write $Y_1,Y_2$ for the endpoints before adding $U(R),U(R')$.
The cone of $aU(R)\boxplus bU(R')$, $a,b\ge0$, has zero
invariant projection by independence. Thus
\eqref{eq:disjointassoc} gives
\[
 \tfrac12\big((Y_1\boxplus U(R))\boxplus(Y_2\boxplus U(R'))\big)
 =\tfrac12(Y_1\boxplus Y_2)\boxplus\tfrac12U(R,R').
\]
Since $f''_n=1/2$ and $c''_{n-1}=1/2$, set
$\widehat f_i=f''_i-1/2,\ \widehat c_i=c''_i-1/2$ for $i<n$.
The interlacing and the shear rule give the full midpoint
\begin{equation}\label{eq:midfull}
 X_0\boxplus\tfrac12 U(F,E_1,R,R'),\qquad
 X_0=Z_v(\widehat f,\widehat c)
\end{equation}
by \eqref{eq:digitpair} and independent addition.
More explicitly, the two remaining arrays are decreasing,
nonnegative and bounded by $s+n+2$, with
$\widehat f_{i+1}\le\widehat c_i$ after extension by zero.
As $l-\widetilde v\in p\mathbb Z$,
Lemma~\ref{res:intshear} with $a=1$ changes
$F\bmod p^n=E_0+lE_1$ to $E_0+\widetilde v E_1$.
Thus $X_0$ depends only on the common residues and $v$ at this
prime, and $d(X_0,\Pi X_0)\le\tau$.

We verify the effect of removing a further $e$.
Write $D=h_i+h_{i+1}-2e$, setting $h_n=q_n=T_n=0$.
Since $p_i=q_{i+1}+T_{i+1}+T_i$, substitution gives
\begin{align*}
 f'_{i+1}-\theta&=q_{i+1}+h_{i+1}+1-\theta,\\
 c'_i-\theta&=q_{i+1}+T_{i+1}+T_i+h_i-\theta,\\
 m_i-\theta&=q_{i+1}+(T_i+T_{i+1}+D)/2 .
\end{align*}
In fact
\[
 f'_{i+1}-c'_i=1+h_{i+1}-h_i-T_i-T_{i+1}
 \ge1-g-2T_i\ge0,
\]
so $f''_{i+1}=c''_i=m_i$ in every case.
If $D\ge0$, then $h_{i+1}\ge e-g/2$, whence
$h_{i+1}+1-\theta\ge(1-g)/2\ge T_i$.
Thus $T_{i+1}=T_i$ and $m_i-\theta=q_{i+1}+T_{i+1}+D/2$.
If $D<0$, then $h_i<e+g/2$, so $T_i+h_i<\theta$ and
\[
 T_i+D<h_{i+1}+1-\theta,\qquad T_{i+1}=(T_i+D)_+ .
\]
For $T_i+D\ge0$ this gives $m_i-\theta=q_{i+1}+T_{i+1}$.
Otherwise $T_{i+1}=0$. The recurrence then forces
$T_j=r_j=0$ for $j\ge i+1$. Hence $q_{i+1}=0$ and
$m_i-\theta=(T_i+D)/2<0$. In all cases $b_i=D_+/2$, giving
\[
 (f''_{i+1}-\theta)_+=(c''_i-\theta)_+
 =q_{i+1}+T_{i+1}+b_i=C_i=A_{i+1}.
\]
At zero, $h_{-1}=h_0+g$ gives
\[
 a_0=(h_0+1-\theta-(1-g)/2)_+,\qquad
 T_0=\min((1-g)/2,h_0+1-\theta).
\]
Thus $(f''_0-\theta)_+=q_0+T_0+a_0=A_0$.
Consequently Lemma~\ref{res:intcut} gives
$\mathcal C_e X_0=Z_v(A,C)$.

For clarity, the averaging with the opposite is performed in
the following order. Put
\[
 B_b(x)=\mathbb E_\gamma
 \ell_v\big(t(x\boxplus b\gamma U_0^-),\xi\big),\qquad
 L_*=t\|\xi\|.
\]
By Lemma~\ref{res:sabsFull}, a fixed $x$ lies in the parallel set
of the full line. Applying $\gamma$ gives the same assertion for
the line with opposite $\gamma U_0^-$, since $\gamma x=x$ and
$\gamma U_0=U_0$. Translation there is affine and isometric.
Hence $B_b$ is concave on the fixed cone and is
$L_*$-Lipschitz everywhere by contraction and \eqref{eq:jetmixed}.
Denote the two modified flags before adjoining the opposites
by $X'_1,X'_2$ and their midpoint in \eqref{eq:midfull} by $M$.
Let $M'$ be the midpoint of $\Pi X'_1,\Pi X'_2$. Then
\[
 d(M,M')\le\tfrac12\sum_{j=1}^2d(X'_j,\Pi X'_j)\le\chi .
\]
We use concavity only after projection. Thus
\[
 \tfrac12\sum_{j=1}^2 B_\theta(X'_j)
 \le B_\theta(M')+\chi L_*
 \le B_\theta(M)+2\chi L_* .
\]

Replacing $U(F,E_1,R,R')$ by $U_0$ contributes at most
$\eta_0 L_*/2$. Put $V=\Pi X_0$. For every $\gamma\in\Gamma_m$
the full line through $U_0,\gamma U_0^-$ acts by translation
on $V$. Hence
\[
 (V\boxplus\tfrac12 U_0)\boxplus\theta\gamma U_0^-
   = V\boxplus e\gamma U_0^- .
\]
Replacing $X_0$ by $V$ on the left and returning to $X_0$
on the right contributes at most $2\tau L_*$.
Finally
\[
B_e(X_0)\le\ell_v(t\mathcal C_e X_0,\xi)+3\tau L_* .
\]
Replacing $X_0$ by $\Pi X_0$ changes $B_e$ by at most $\tau L_*$. Put $f(x)=\ell_v(tx,\xi)$ and $y=y_{p,v}$.
The barycentre of $\gamma y$ for uniform $\gamma\in\Gamma_m$
is $P_my$. Indeed uniqueness makes the minimizer fixed, and on
$C_m$ the mean squared distance equals $d(\,\cdot\,,y)^2$.
The closed convex hypograph of $f$ contains the barycentre of
$(\gamma y,f(\gamma y))$, since projection onto it decreases the
squared distance to every point of the hypograph. Minimizing in
the two factors separately therefore gives
\[
 B_e(\Pi X_0)=\mathbb E_\gamma f(\gamma y)
 \le f(P_my)\le f(\Pi y)+\tau L_*,
 \qquad \Pi y=\mathcal C_e(\Pi X_0).
\]
Compute $\mathcal C_e(\Pi X_0)$ over $I_0$ and
$\mathcal C_e X_0$ over a finite block containing $I_0$ and
the coordinates used for the residue pair. By
Lemma~\ref{res:intenlarge} the first computation is unchanged
on this larger block. Thus \eqref{eq:cutcontract} gives
\[
 d(\Pi y,\mathcal C_e X_0)
 \le d(\Pi X_0,X_0)\le\tau .
\]
Together with the initial replacement and the finite-group
approximation this contributes at most $3\tau L_*$ in all.

The initial perturbation, midpoint comparison, change of full
partition, two translations and cutoff together contribute,
in units of $L_*$, at most
\[
\eta_0+2\chi+\tfrac12\eta_0+2\tau+3\tau
 =7\tau+\tfrac{11}2\eta_0 .
\]
Adding the error from \eqref{eq:jetresidual} therefore bounds
the mean excess over $\Psi_v(\xi)$ on the pair by
\[
L_*\big(\sqrt{200s^2(\chi+\epsilon)}+7\tau+6\eta_0\big)
 \le100s^2\delta L_* ,
\]
since $\chi+\epsilon\le\delta^2\le1$ and $\chi=\tau+2\eta_0$.
In the coefficient box of side
$H_0$ let $r_i$ be the coordinates of $u_P$. The proportion of
unpaired entries in each list is
\[
 1-\prod_{i=1}^d(1-|r_i|/H_0)_+
 \le \sum_{i=1}^d |r_i|/H_0
 \le d\kappa s^{-300}Y^{1/d}/H_0=\zeta_0 .
\]
For a matched pair the two entries have equal probability,
the same class $v$ and hence the same indicator in \eqref{onedraw}.
The permutation remains uniform conditionally on either entry.
The bound for the pair uses a common summation index $\gamma$
for the two averages and requires no dependence between draws.
For an unpaired entry use
$\|z\|\le t(6s^2+2s)$ and
$\operatorname{Lip}(\Psi_v)\le t(12s^2+\epsilon)$
by the function norm bounds and \eqref{eq:jetmixed}.
Both functionals vanish at zero, so the total excess is at most
$(100\delta+21\zeta_0)s^2t\|\xi\|$.
Now $\|\xi\|\le8\lambda s^2$ gives \eqref{onedraw}.

\subsection{Removing one draw}
To pass from the single draw in \eqref{onedraw} to the mean
error in \eqref{nodeest}, we condition on all the other draws.
\begin{lemma}[Comparison after omitting one draw]
For\label{res:sitomit} each $1\le j\le k$, let $W$ be the interpolant of the full sample
on $\mathcal G$, extended by zero elsewhere. Then
\[
 \mathbb E\one_{\mathcal G}(\ell_{v_j}(z_j,W)-\Psi_{v_j}(W))
 \le E_0'+L_0^2+L_0L_1 .
\]
\end{lemma}
\begin{proof}
Condition on all draws except $j$. If the others include
a repeated class or zero, put $I=\varnothing$ and $W_{-j}=0$.
Otherwise let $I$ consist of the unused allowed nonzero classes
and let $W_{-j}$ interpolate the remaining data. Then
\[
 \mathcal G=\{v_j\in I\},\qquad
 \|W_{-j}\|\le(k-1)L_0,\qquad
 d(W,W_{-j})\le L_0\quad\text{on }\mathcal G .
\]
For the last bound let $\Phi_-$ denote the functional with
the $j$th summand omitted. On $\mathcal G$, apply
\eqref{variational} to $W_{-j}$ for the full data and to
$W$ for the omitted data. Both interpolants have finite
degree. Since $\Phi-\Phi_-=\ell_{v_j}(z_j,\cdot)$,
\[
 \begin{aligned}
 d(W,W_{-j})^2
 &\le \Phi(W)-\Phi(W_{-j})+\Phi_-(W_{-j})-\Phi_-(W)\\
 &=\ell_{v_j}(z_j,W)-\ell_{v_j}(z_j,W_{-j})\\
 &\le L_0\,d(W,W_{-j})
 \end{aligned}
\]
by \eqref{eq:jetmixed} with zero comparison datum and
passage to the limit. This proves the bound also when
the distance vanishes. The set $I$ and $W_{-j}$ are fixed under
the conditioning. Write $\mathbb E_j$ for expectation in the
remaining draw, including its independent permutation, and put
$R_j(\xi)=\ell_{v_j}(z_j,\xi)-\Psi_{v_j}(\xi)$. By \eqref{eq:jetmixed},
\[
 |R_j(W)-R_j(W_{-j})|\le
 (\|z_j\|+L_1)d(W,W_{-j})\le(L_0+L_1)L_0
 \quad\text{on }\mathcal G .
\]
Independence preserves the original probabilities of the classes
under this conditioning. Thus, summing only over classes of positive
probability, \eqref{onedraw} gives
\[
 \sum_{v\in I}\Pr(v_j=v)\,
 \mathbb E_j[R_j(W_{-j})\mid v_j=v]\le E_0'.
\]
In particular no division by $\Pr(v_j\in I)$ occurs. Consequently
\[
 \begin{aligned}
 \mathbb E_j[\one_{\mathcal G}R_j(W)]
 &\le \mathbb E_j[\one_{v_j\in I}R_j(W_{-j})]
       +(L_0+L_1)L_0\mathbb E_j[\one_{v_j\in I}]\\
 &\le E_0'+(L_0+L_1)L_0 .
 \end{aligned}
\]
Taking expectations gives the assertion.
\end{proof}
Put $X=\delta+\zeta_0+k^{-1}+t^{-1}+k^3\rho_0$.

\begingroup
\edef\insertnumber{\thetheorem a}
\renewcommand{\thetheorem}{\insertnumber}
\renewcommand{\theHtheorem}{juncmean}
\begin{lemma}[Mean squared error of the interpolation]
For\label{res:juncmean} the independent draws of Section~\ref{sec:step}, before
the replacement of repeated or zero integral nodes, one has
\[
 \mathbb E\big[\one_{\mathcal G}\operatorname{dist}(J_P,Z')^2\big]
 \le 10^6s^4 X .
\]
Here $J_P=\lambda^{-1}W(0)$ on $\mathcal G$ and the integrand
is zero on its complement.
\end{lemma}
\addtocounter{theorem}{-1}
\endgroup
\begin{proof}
On $\mathcal G$ write
\[
 L_z(\xi)=\sum_j\ell_{v_j}(z_j,\xi),\qquad
 R_j(\xi)=\ell_{v_j}(z_j,\xi)-\Psi_{v_j}(\xi).
\]
The equality case of \eqref{variational} and \eqref{eq:jetmixed}
with zero comparison datum and zero comparison test give
\[
 0\le D(W)=L_z(W)-\|W\|^2
 \le kL_0\|W\|-\|W\|^2<\infty .
\]
Here the finite-degree conclusion for actual data comes
first from lower semicontinuity applied to interpolants for
bounded approximations. The upper variational bound at $W$
then gives equality. Thus on each successful outcome
Lemma~\ref{res:sitphi} applies to $W$. Its assertion is
simultaneous in the test, whereas \eqref{onedraw} will
be used only after conditioning. Substitution gives
\begin{align*}
 2\|W\|^2
 &=2\left(\sum_{j=1}^k\Psi_{v_j}(W)-D(W)\right)
      +2\sum_{j=1}^k R_j(W)\\
 &\le\|W\|^2+\lambda^2 B+\mathcal R(N)
      +320\lambda^2s^3\epsilon+2\sum_{j=1}^kR_j(W).
\end{align*}
Subtract $\|W\|^2+\lambda^2 B$, multiply by $\one_{\mathcal G}$
and take expectations. For the terms $R_j(W)$ use
Lemma~\ref{res:sitomit}, which applies \eqref{onedraw} only
to the test determined by the other $k-1$ draws. Hence
\[
 \begin{aligned}
 \mathbb E\big[\one_{\mathcal G}(\|W\|^2-\lambda^2 B)\big]
 &\le 2k(E_0'+L_0^2+L_0L_1)+320\lambda^2 s^3\epsilon\\
 &\quad+\mathbb E[\one_{\mathcal G}\mathcal R(N)] .
 \end{aligned}
\]
The functions $d_i=t(A_i-C_i)$ in \eqref{gapint} are fixed
before sampling. For $1<y<p$ the $k$ weights $d_i(y)/y$
satisfy
\[
 0\le d_i(y)/y\le t/y,\qquad
 \Omega=kd_i(y)/y\le\lambda/y\le2p .
\]
After merging repeated nodes, $\Delta^2-L^2\ge0$ on every
configuration. We may therefore omit $\one_{\mathcal G}$ for
an upper bound. Corollary~\ref{res:sitgap} gives
$\tfrac12 n\log p\,(t^2+k^2+(k^2+2)\lambda^2\rho_0)$.
Using $n\log p\le s$, we obtain
\begin{align*}
 \frac{\mathbb E[\one_{\mathcal G}\mathcal R(N)]}{\lambda^2s^4}
 &\le\frac{k^{-2}+t^{-2}+(k^2+2)\rho_0}{2s^3},\\
 \frac{2k(E_0'+L_0^2+L_0L_1)}{\lambda^2s^4}
 &=2\cdot10^4(\delta+\zeta_0)+336/k .
\end{align*}
Since $s,k,t\ge1$, the first quotient is at most
$(k^{-1}+t^{-1}+3k^3\rho_0)/2$. The deterministic term
contributes $320\epsilon/s\le320\delta$. Together these bounds give
\[
 \mathbb E\big[\one_{\mathcal G}(\|W\|^2-\lambda^2 B)\big]
 \le10^5\lambda^2s^4 X .
\]
By Lemma~\ref{res:siteval} the asserted second moment is at most
$2\cdot10^5s^4 X+1440s^4(\eta_0+\epsilon)$.
Use $\eta_0+\epsilon\le\delta^2\le X$.
\end{proof}

Finally if the original integral nodes repeat or include zero,
substitute $k$ different entries from the first list, retaining
their corresponding observations and using the identity permutation
for the opposite.

Such entries exist since $H_0\ge k$ and
$m_*z$ is injective and nonzero on that box.
Let $D$ be the event that this replacement is made. For
every $P$ the original success event $\mathcal G$ and the
corrected event $\mathcal G_P$ satisfy
\[
 D\subseteq\mathcal G^c,\qquad
 \mathcal G\subseteq\mathcal G_P,\qquad
 \mathcal G_P\setminus\mathcal G\subseteq D .
\]
Indeed equality or vanishing of integral nodes persists under
every reduction. The replacement is common to all primes.

On $\mathcal G_P$ the corrected inputs still have norms
at most $L_0$, since the bound uses only the norms of the
observation flags and is invariant under permutation.
Interpolation from zero gives
\[
\|J_P^{\rm corr}\|\le kL_0/\lambda=8s^2,\qquad
 \|Z'\|=\sqrt B\le6s^2 .
\]
On $\mathcal G$ the corrected output $J_P^{\rm corr}$ agrees
with $J_P$. On the additional
successful samples the two norm bounds give distance at most
$20s^2$. Hence
\begin{align*}
 \mathbb E[\one_{\mathcal G_P}d(J_P^{\rm corr},Z')]
 &\le \Pr(\mathcal G)^{1/2}
 \big(\mathbb E[\one_{\mathcal G}d(J_P,Z')^2]\big)^{1/2}
 +20s^2\Pr(D).
\end{align*}
By Lemma~\ref{res:juncmean} and $\Pr(D)\le k(k+1)\rho_0$,
this is bounded by
\[
 (10^6s^4 X)^{1/2}+20s^2 k(k+1)\rho_0\le s^{-8}.
\]
Indeed $k^3\rho_0\le2s^{-800}/k$ by the bound on $H_0$,
so $X\le 3s^{-30}$ for large $s$ and each term is at most
$s^{-8}/2$. The failure probability can only decrease. This
proves both bounds in \eqref{nodeest}.

\section{Diagonal actions and polynomial tests}\label{split:diagonal}
We return to the finite modules underlying the residue flags of
Section~\ref{sec:resflag}. The diagonal action on these flags yields
the polynomial tests for the triangular comparison in
Section~\ref{sec:trianglecontact}.

\subsection{Subgroups of a free module modulo a prime power}\label{sec:polytest}\label{part:181}
The diagonal action in Section~\ref{part:182} uses a flag
$Z(N)$ for each finite submodule $N$. We show that the
pairing of two such flags is proportional to the length of
the intersection, independently of the Smith bases.

Fix an auxiliary prime $p\ge7$ as in Section~\ref{sec:resflag} and $n\ge1$. Put
\[
 R=\mathbb Z/p^n\mathbb Z,\qquad M=R^{(\N)},\qquad
 E(a)=\sum_i a_iE_i,
\]
where the $E_i$ are independent uniform variables in $R$
on disjoint coordinates. For a finite submodule $N\subset M$ set
\[
 \mathcal E_N=(E(a))_{a\in N},\qquad l(N)=\log_p|N|.
\]
Diagonalizing $N$ and reducing each coordinate shows that
$\mathcal E_N$ is uniform on a group of order $p^{l(N)}$.
Fix a bounded nonnegative measurable function $\gamma$ and put
$\kappa=\int\gamma^2\dd\nu$, $\dd\nu=\dd y/y$ on $(1,p)$.

For a Smith basis $a_i$ on a finite block containing $N$, put
\[
 N=\sum_i R p^{n-j_i}a_i,\qquad
 Z(N)=\mathop{\boxplus}_i G_{j_i}(\gamma,E(a_i)).
\]
One may obtain the basis by selecting an entry of least valuation,
moving it to the corner, eliminating the other entries with either index in common and repeating.
The basis change permutes the uniform block. Thus the
$E(a_i)$ are independent uniform variables in $R$, and
$\mathcal E_N$ and $(E(a_i)\bmod p^{j_i})_i$ determine
one another by evaluation on the displayed generators.
The flag is fixed over this observation. By
\eqref{eq:resgram}, \eqref{eq:disjointmetric} and
\eqref{eq:disjointassoc}, the sum is independent of parentheses
and has squared norm $\kappa\sum_i j_i=\kappa l(N)$,
with $G_0=0$. We prove independence of the basis and the identities
\begin{align}
 [Z(N),Z(L)]&=\kappa l(N\cap L),\label{eq:cyclicgram}\\
 Z(N)\boxplus Z(L)&=Z(N+L)\boxplus Z(N\cap L).
 \label{eq:cyclicsum}
\end{align}

\paragraph{The lower estimate for inclusions.}
\begin{lemma}[Pairing for nested submodules]
For\label{res:sitnested} finite submodules $N\subset L$ and arbitrary Smith bases,
$[Z(N),Z(L)]\ge\kappa l(N)$. In particular $Z(N)$ is
independent of the basis.
\end{lemma}
\begin{proof}
In \eqref{eq:carry} we can use any coefficient $c$ with
$p^{(i-j)_+}\mid c$ to shear a length $i$ argument by a
length $j$ argument.
Repetition gives all multiples. For clarity, induct on
$a\ge0$ to prove the shear with coefficient $p^a$ whenever
$i\le j+a$. The cases $a=0,1$ are \eqref{eq:carry}.
For $a=h+1$ introduce a third independent coordinate
of length $k=\min(j+1,n)$. Then
\[
 i\le k+h,\qquad k\le j+1.
\]
On independent uniform variables $(X,Y,D)$ in $R$, with
flag lengths $(i,j,k)$, use the operations
\[
 S\colon X\mapsto X+p^hD,\qquad T\colon D\mapsto D+pY.
\]
The induction hypothesis and \eqref{eq:carry} preserve the
sum of the three flags under $S,T$, respectively, by
\eqref{eq:disjointassoc}. Each operation preserves the joint
law, so the same holds for the inverses. Applying
$T,S,T^{-1},S^{-1}$ in that order restores $D$ and sends
$X$ to $X+p^{h+1}Y$. Cancel the independent third term
by \eqref{eq:disjointmetric}.

Suppose $p^{n-i}a\in L$, with $a$ primitive. In a Smith basis
$b_k$ of $L$ of lengths $j_k$ write $a=\sum c_k b_k$,
enlarging the block if needed. Then $p^{(i-j_k)_+}\mid c_k$.
Take a fresh uniform $D$ and abbreviate $x=G_i(\gamma,\cdot)$,
$A=E(a)$, $Y=Z(L)$. The successive shears give
\[
 V=x(D)\boxplus Y=x(D+A)\boxplus Y .
\]
Here the regrouping at each step is across independent
coordinates in the current basis. Thus $[x(D+A),V]=\|x(D)\|^2$.

Choose $\lambda\ge\|\gamma\|_\infty$. Apply \eqref{eq:carry}
to $x(A+D)$ with the other term $G_n(\gamma,D)$.
Add $G_n(\lambda-\gamma,D)$ on both sides, regrouping
by \eqref{eq:disjointassoc} since each of $A+D,A$ is
independent of $D$. By \eqref{eq:digitpair} this gives
\[
 x(A+D)\boxplus\lambda U(D)=x(A)\boxplus\lambda U(D).
\]
The full line of $D$ acts by translations on the parallel
set containing $x(D)$ by Lemma~\ref{res:sabsFull} and
$x(A),Y$ by independence, hence also $V$. Since
$[x(A),V]=[x(A),Y]$ by \eqref{eq:disjointmetric}, we get
\[
 i\kappa+[\lambda U(D),V]
 \le [x(D+A)\boxplus\lambda U(D),V]
 =[x(A),Y]+[\lambda U(D),V].
\]
By superadditivity, summing over the Smith basis for $N\subset L$ gives
$[Z(N),Z(L)]\ge\kappa l(N)$. At equality of the modules this
forces distance zero between any two choices. In particular
the construction is equivariant for all invertible linear
changes on finite blocks.
\end{proof}

\paragraph{Discarding digits.}
We now prove the converse inequality for an inclusion.

\begin{lemma}[Projection to a submodule]
Let\label{res:intdiscard} $N\subset L$ be finite submodules of $M$.
The projection of $Z(L)$ over $\mathcal E_N$ is $Z(N)$, and
\begin{equation}\label{eq:dropcyclic}
 [z,Z(L)]\le[z,Z(N)]\qquad(z\ \text{fixed over }\mathcal E_N).
\end{equation}
\end{lemma}
\begin{proof}
A composition series reduces \eqref{eq:dropcyclic} to
$[L:N]=p$. In a Smith basis $b_k$ put
$u_k=p^{n-j_k}b_k$ and write $N=\ker(\lambda:L\to\mathbb F_p)$.
Choose $j_*$ minimal among the lengths with $\lambda(u_*)\ne0$.
For $k\ne *$ with $\lambda(u_k)\ne0$ choose
$c_k\in R$ lifting $\lambda(u_k)/\lambda(u_*)$. Then
\[
 b'_k=b_k-c_kp^{j_k-j_*}b_*,
 \qquad p^{n-j_k}b'_k=u_k-c_ku_*\in N .
\]
Leave the remaining basis vectors unchanged.
By Lemma~\ref{res:sitnested} we may use this new Smith basis
for $L$. In this basis $\lambda$ vanishes on all generators
except $u_*$. Its kernel is generated by the others and $pu_*$,
so just one length decreases from $j+1$ to $j$, possibly zero.

Write $A$ for the first $j$ digits there, and let $D_i$ be
independent copies of the next digit.
Put
$x_i=G_{j+1}(\gamma,(A,D_i))$, $x=G_j(\gamma,A)$.
The means of the first $m$ copies converge to $x$.
Indeed their limit $b$ is the projection over $A$ by
Lemma~\ref{res:sitcopies}.

To bound its norm use \eqref{eq:gradedres} at length $j+1$.
All the gradings have the same $\Xi$, since the last digit
has coefficient zero.
Their ordinary vectors are
$B_j(\gamma,A)\boxplus D(\gamma,D_i)$, of mean squared norm
\[
 \left\|B_j(\gamma,A)\boxplus
       \mathop{\boxplus}_{i=1}^m m^{-1}D(\gamma,D_i)\right\|^2
 =\kappa(j+1/m).
\]
These ordinary vectors $y_i$ lie in a common flat cone.
For $u=(u_1,\ldots,u_m)$ with mean $\bar u$, write
$F_u(v)=m^{-1}\sum_i d(u_i,v)^2$. Minimizing on the ray
through $\bar u$ gives
$\min F_u=m^{-1}\sum_i\|u_i\|^2-\|\bar u\|^2$.
As in Lemma~\ref{res:sitmeans}, the $y_i$ lie in the
parallel set of the common line through $\Xi$, by the
ordinary digit decomposition. Translation there preserves
the minimum by projection onto this closed convex set,
also trivially when $\Xi=0$. Testing the translated objective
at $\bar x_m\boxplus t\Xi$ for the mean $\bar x_m$ of the
$x_i$, we obtain
\[
 \min F_y\le\frac1m\sum_i
 \bigl(d(x_i,\bar x_m)+d(x_i\boxplus t\Xi,y_i\boxplus t\Xi)\bigr)^2
 \longrightarrow \min F_{(x_i)}
\]
by contraction and \eqref{eq:gradedres}. As
$\|x_i\|^2=\|y_i\|^2=(j+1)\kappa$, this gives
$\|\bar x_m\|^2\le\kappa(j+1/m)$ and hence $\|b\|^2\le j\kappa$. Since
$[x,b]\ge[x,x_1]=j\kappa$ by the variance inequality and
\eqref{eq:resgram}, we have $b=x$.

The remaining summands form a term $w$ on independent
coordinates, with zero invariant projection by
Lemma~\ref{res:absind}. Let $\mathcal C_m$ be the cone of
all flags fixed over $(A,D_1,\ldots,D_m)$. As an intersection
of fixed sets of isometries it is closed and convex.
Projection onto $\mathcal C_m$ shows that $\bar x_m\in\mathcal C_m$.
By the one-sided translation argument in the proof of
Lemma~\ref{res:absind}, $u\mapsto u\boxplus w$ is isometric
on $\mathcal C_m$. Its image is closed by completeness and
convex by uniqueness of geodesics. Projection onto this
image therefore shows that $\bar x_m\boxplus w$ is the
mean of the $x_i\boxplus w$.
The variance inequality gives
\[
 [z,\bar x_m\boxplus w]\ge m^{-1}\sum_i[z,x_i\boxplus w]
 =[z,Z(L)]
\]
since the permutations interchanging the fresh digits fix
$\mathcal E_N$. Letting $m\to\infty$ gives \eqref{eq:dropcyclic},
which iterates because $\mathcal E_N$ is determined by
$\mathcal E_K$ whenever $N\subset K$.
Taking $z=Z(N)$ and using the inclusion estimate yields
$[Z(N),Z(L)]=\|Z(N)\|^2$. Thus for every $z$ fixed over
$\mathcal E_N$,
\[
 d(z,Z(L))^2\ge d(z,Z(N))^2+d(Z(N),Z(L))^2 ,
\]
as required.
\end{proof}

\paragraph{Two subgroups.}
\begin{proposition}[Pairing and sum for two submodules]
Any\label{res:sitpair} finite $N,L\subset M$ satisfy \eqref{eq:cyclicgram}
and \eqref{eq:cyclicsum}.
\end{proposition}
\begin{proof}
Set $I=N\cap L$, $J=N+L$.
The two observations are independent
over $\mathcal E_I$.
Indeed the joint observation determines $\mathcal E_J$ by
additivity and is determined by it. The maps of the ranges
to the range of $\mathcal E_I$ are surjective homomorphisms.
Thus the fiber product has cardinality
$p^{l(N)+l(L)-l(I)}=p^{l(J)}$, so every compatible pair
occurs with equal probability.
Trivialize both constant-size fibers,
so the observations are a shared variable and two independent
private variables.

Copy the private variable of $L$ into
fresh coordinates.
The means of the copies of $Z(L)$ converge to
its projection over $\mathcal E_I$ by Lemma~\ref{res:sitcopies},
and the pairings with $Z(N)$ are constant.

Thus the variance inequality for these means and Lemma~\ref{res:intdiscard} give
$[Z(N),Z(L)]\le[Z(N),Z(I)]=\kappa l(I)$.
Write $v=Z(N)\boxplus Z(L)$, $w=Z(J)\boxplus Z(I)$.
By superadditivity in both arguments, Lemma~\ref{res:sitnested}
and the norm identity,
\[
 \|v\|^2\le\kappa(l(J)+3l(I))=\|w\|^2,\qquad
 [v,w]\ge\kappa(l(N)+l(L)+2l(I))=\|w\|^2 .
\]
Thus $d(v,w)^2\le0$, and equality of the squared norms
forces equality in the bound on $[Z(N),Z(L)]$.
\end{proof}

\paragraph{Opposite flags.}
For a coordinate block $B$ put $T_B=Z(M_B)$ where $M_B$
is the span of that block. For
$\lambda\ge\|\gamma\|_\infty$ define
\[
 T_B^-=\left(\mathop{\boxplus}_{i\in B}
 G_n(\lambda-\gamma,E_i)\right)\boxplus\lambda U_B^- ,
\]
using the full opposite for the independent block.
Indeed $T_B\boxplus T_B^-=0$ by \eqref{eq:digitpair} and
translation in the full parallel set.
Every $Z(N)$ with
$N\subset M_B$ belongs to the parallel set of this pair.

Indeed $[Z(N),T_B]=\kappa l(N)$ by \eqref{eq:cyclicgram}.
An internal change to a Smith basis preserves the full
partition and its opposite, and preserves the complementary
sum by Lemma~\ref{res:sitnested} applied to $\lambda-\gamma$.
Translation along the full line and \eqref{eq:resgram} give
\[
 [Z(N),T_B^-]=\sum_i j_i\left(
 \int\gamma(\lambda-\gamma)\dd\nu-\lambda\int\gamma\dd\nu\right)
 =-\kappa l(N),
\]
as required by the parallel set criterion.
For a submodule $C$ containing all but finitely many coordinate vectors put
\[
 Z^\circ(C)=Z(C\cap M_B)\boxplus T_B^-
\]
once $B$ contains all exceptions. For an extra disjoint block
$D$ the positive term acquires $T_D$. Regroup it with
the complementary sum on $D$ by \eqref{eq:disjointassoc},
before translating by the full opposite. Their sum
$\lambda U_D$ cancels the additional translation
$\lambda U_D^-$, since the full partition on the union is
the product of the two full partitions. Hence the expression
is independent of $B$. In particular
\[
 [Z(N),Z^\circ(C)]=-\kappa l(N/(N\cap C)),\qquad
 \|Z^\circ(C)\|^2=\kappa l(M/C),
\]
where $l$ on a finite quotient denotes the logarithm of its
order to base $p$. Translating both terms by $T_B^-$ in a
common block and using \eqref{eq:cyclicgram}--\eqref{eq:cyclicsum}
gives
\[
 \begin{aligned}
 [Z^\circ(C),Z^\circ(C')]&=\kappa l(M/(C+C')),\\
 Z^\circ(C)\boxplus Z^\circ(C')&=
 Z^\circ(C+C')\boxplus Z^\circ(C\cap C').
 \end{aligned}
\]
Indeed the length in the first line equals
$l(M_B)-l(C\cap M_B)-l(C'\cap M_B)+l(C\cap C'\cap M_B)$.

\paragraph{Moving the shorter summand between nodes.}
Take two basis vectors $a,b$, put $m=n-1$, and abbreviate
\[
 X_c=Z(Rc),\quad Y_c=Z(pRc),\quad
 V=X_a\boxplus X_b,\qquad
 A_s=X_{a+\widetilde s b}\boxplus Y_b
 \quad(s\in\mathbb F_p),\qquad A_\infty=X_b\boxplus Y_a.
\]
\begin{lemma}[Transfer of a shorter cyclic summand]
The\label{res:inttriple} lift $\widetilde s$ is arbitrary by \eqref{eq:cyclicsum}
or the shear. Denote polynomial interpolation at $0,1,\infty$
in that order by $W$. For $\gamma=y\one_U$ on a measurable
subset of $(1,p)$ we have
\begin{align}
 W(X_a,A_1,X_b)&=W(A_0,X_{a+b},X_b)=:\mathcal W,
 \label{eq:mixedtriple}\\
 \mathcal W(s)&=V\boxplus A_s
 \qquad(s\in\mathbb P^1(\mathbb F_p)).
 \label{eq:mixedvalue}
\end{align}
In particular \eqref{eq:mixedtriple} holds before evaluation.
\end{lemma}
\begin{proof}
Write $W_1,W_2$ for the two tests. By \eqref{eq:cyclicsum}
we have $A_s=Z(R(a+\widetilde s b)+pRb)$ since the two
summands intersect trivially. Changing the lift adds a
multiple of $pb$ to the first generator, leaving this
submodule unchanged.

In either triple the
two pure terms have sum $V$. By \eqref{eq:twotest} for those
nodes and \eqref{eq:localceiling} at the remaining node $v$,
\[
 \|W_i\|^2\le[V,W_i(v)]+[A_v,W_i(v)]
 \le[V\boxplus A_v,W_i(v)].
\]
Evaluation preserves norms. Cauchy--Schwarz therefore gives
$\|W_i\|^2\le\|V\boxplus A_v\|\,\|W_i\|$.
In a basis beginning with the direction at $v$, the first
$m$ digit pairs have weights $(2,2)$ and the last pair
has weights $(2,1)$, independently of $v$. Hence
\[
 \|W_i\|^2\le\|V\boxplus A_s\|^2
 =\bigl(m(2^2+2^2)+2^2+1\bigr)\kappa=C\kappa,\qquad C=8m+5 .
\]

Temporarily take function $h=l\one_I$, with
$I=(l,lR)\subset(1,p)$, $1<R\le 11/10$.
The interval construction applies because
$4(R-1)/(2+R)\le1/5$.
Here $l$ is the lower endpoint,
and the center used to construct the interval flag is
$l(2+R)/3$.

Use the old grading $\mathcal R$ of \eqref{eq:auxcompare}
at depth $m$. Put $L=(E(a),E(b))$ and write
\[
 g(F)=X_m^I(F\bmod p^m),\quad H_2=g(L_0)\boxplus g(L_1),
 \quad m_G=m\nu(I).
\]
Here $g=0$ for $m=0$. The sum $H_2$ is invariant under
basis changes by Lemma~\ref{res:sitnested}. The long and
short terms $lX_{m+1}^I$ and $lg$ are lifts of $(l,h)$
and $(l,0)$ by Proposition~\ref{res:absnext} and the
definition of a lift in Section~\ref{sec:reslift}.

In the first triple use the basis $a,b$, in the second
$a+b,b$. For each triple write $z_v$ for its inputs with
function $h$. With an independent copy $D$ in this basis,
their shears in \eqref{eq:shearupper} have weights
$(l,0),(0,l)$ at the two pure nodes and $(l,l)$ at the
mixed node. Indeed in the basis of the mixed term the
retained flag is $lU(D_0,D_1)$, unchanged under a basis
change. Their pairings with $H_2$ are $lm_G,lm_G,2lm_G$,
respectively, by \eqref{eq:resgram}.

For any evaluation point $t$ of the coefficient field put
$Q=W_i(h)(t)$. Interpolate the shear identities as in
\eqref{eq:auxcompare}. The two independent full lines of
$D$ act by translations on the data for $L$ and separately
on those for $L+D$, so the shifts at the three nodes add.
By equivariance and \eqref{eq:interporder} and \eqref{eq:shearupper}
we obtain
\[
 \begin{aligned}
 Q(L+D)\boxplus 2lU(D_0,D_1)&=Q(L)\boxplus 2lU(D_0,D_1),\\
 4lm_G=\sum_v[H_2,z_v]&\le[H_2,Q]\le4lm_G .
 \end{aligned}
\]
The same equalities hold for every longer old sum, extending
the weights by zeros. Thus grading commutes with interpolation
by Lemma~\ref{res:sabsInterp}, also at a node. Since the total
shift uses the full partition, both outputs belong to the
same isometry class of Lemma~\ref{res:sabsUpper} in the
original basis.

In the grading the old parts of the pure terms together
give $l\mathcal R H_2$, and the mixed term contributes
another $l\mathcal R H_2$. The old lines act by translations
on the new directions as in \eqref{eq:auxcompare}. Thus
$\mathcal R Q$ is $2l\mathcal R H_2$ plus the interpolant
at $t$ of the same three auxiliary lines in directions
$a,a+b,b$, each with function $h$ and measure $\nu^*=\nu$
by Proposition~\ref{res:absaux}. Hence the two evaluations
coincide. The cofinite distance formula now gives
$W_1(h)=W_2(h)$ before evaluation.

For $s\in\mathbb P^1(\mathbb F_p)$ choose $\varphi\in{\rm PGL}_2(\mathbb F_p)$ with pole outside $\{0,1,\infty,s\}$, possible since $p\ge7$.
Use the corresponding basis of the auxiliary plane, in which direction $v$ has coordinate $\varphi(v)$. By Proposition~\ref{res:intpull} applied to $\varphi$ and its inverse, pullback preserves degree.
Since every local multiplicity is one, \eqref{eq:substjet} and uniqueness in \eqref{variational} identify the value at $s$ with that at $\varphi(s)$ for the transformed data.
The proof of Proposition~\ref{res:skerplane} applies to these three finite nodes by the same reproduction identity and $\nu^*=\nu$. For $y\in I$ and $q=p^r$, put $A=2\lfloor ql/(2y)\rfloor\le q$.
The map $X\mapsto X^q$ has score $3A-2q$, positive for large $r$ since $3l/y>2$. The determinant bound gives uniqueness. As $\varphi(s)^q=\varphi(s)$, \eqref{eq:dirweight} gives weights $3l-y,y$, the first in the original direction $s$.
In the basis at $s$, the two coordinates of
$T_s(h)=V(h)\boxplus A_s(h)$ are
\[
 2lX_{m+1}^I,\qquad lX_{m+1}^I\boxplus lg.
\]
Both have total lift coefficient $2l$. Hence $T_s(h)$
attains the same shear equality, with old part
$2l\mathcal R H_2$ and new weights $2l,l$ on $I$.
Consequently
\[
 d(W_i(h)(s),T_s(h))^2=2\int_I(y-l)^2\dd\nu
 \le 2l^2(R-1)^2\log R .
\]

Take $U$ first a finite union of intervals.
Subdivide each component in the variable $\log y$ at
spacing $\log(1+\epsilon)$, retaining any shorter final
interval. This gives $M=O_{p,U}(\epsilon^{-1})$ intervals
of ratio $R\le 1+\epsilon$, up to endpoints. On each
$I=(l,lR)$ take $h=l\one_I$.
For either triple denote the inputs at $v$ for a function
$f$ by $z_v(f)$. Put $C_v=z_v(\gamma-h)$ and
$W_0=W_i(h)=W_1(h)$. Since $h\le\gamma$ almost everywhere,
\eqref{eq:digitpair} gives $z_v(\gamma)=z_v(h)\boxplus C_v$.
As in \eqref{eq:piecepair}, apply \eqref{variational}
and \eqref{eq:jetincrement} before evaluation, then test
against the constant flags $\overline{C_v}$ of degree zero.
This gives
\[
 \begin{aligned}
 [W_i(\gamma),W_0]&\ge\|W_0\|^2+\sum_v[\overline{C_v},W_0]\\
 &\ge\|W_0\|^2+\sum_{v,w}[C_v,z_w(h)]\ge\|W_0\|^2 .
 \end{aligned}
\]
For the last inequality each $C_v$ is a sum of decreasing
arrays on independent variables in its own basis, and
$z_w(h)$ is fixed over the full residue pair. Thus
\eqref{eq:fixedpos} applies even for different bases.
For $\xi$ equal to either test or their midpoint,
superadditivity and contraction under evaluation give
\[
 [\xi(s),W_1(h)(s)]\ge[\xi,W_1(h)]\ge\|W_1(h)\|^2 .
\]
Put $\delta=\sqrt{2}l\epsilon\sqrt{\log R}$.
The reverse triangle inequality gives
\[
 \|W_1(h)\|^2\ge\|T_s(h)\|^2-2\delta\|T_s(h)\|.
\]
Changing the second argument of the pairing by distance
at most $\delta$ changes its value by at most
$\delta\|\xi\|$. Hence
\[
 [\xi(s),T_s(h)]\ge\|T_s(h)\|^2-
 (2\|T_s(h)\|+\|\xi\|)\sqrt{2}l\epsilon\sqrt{\log R}.
\]
Since $\sum_I l^2\log R\le\kappa$, we have
\[
 \sum_I\delta\le\epsilon\sqrt{2M\kappa},\qquad
 2\|T_s(h)\|+\|\xi\|\le3\sqrt{C\kappa}.
\]
Thus the sum of the errors tends to zero for fixed $m,p,U$.

The $T_s(h)$ add in a common flat, their sum tends to
$T_s(\gamma)$ and their squared norms sum to $C\kappa$ in
the limit. Superadditivity and the upper bound give
\[
 C\kappa\le[\xi(s),T_s(\gamma)]
 \le\|\xi\|\sqrt{C\kappa}\le C\kappa .
\]
Thus $\xi(s)=T_s(\gamma)$ for all three choices.
For the midpoint $\xi$ the CAT$(0)$ inequality gives
\[
 \tfrac14 d(W_1,W_2)^2
 \le\tfrac12(\|W_1\|^2+\|W_2\|^2)-\|\xi\|^2\le0 .
\]
Finally choose finite unions of intervals $U_r$ with
$\nu(U_r\triangle U)\to0$. Since
$\|y(\one_{U_r}-\one_U)\|_{L^2(\nu)}^2\le
p^2\nu(U_r\triangle U)$, \eqref{eq:digitpair} and the
Lipschitz bound for interpolation give both identities in the limit.
\end{proof}

\subsection{Diagonal operators and the addition relation}\label{part:182}
Starting from the interpolation identity \eqref{eq:mixedtriple}
of Section~\ref{sec:polytest}, we derive the addition law
\eqref{eq:twistadd} and compute the action of a diagonal
torus on each initial segment in \eqref{eq:linetorus}.

Throughout this construction let $K=\overline{\mathbb F}_p$
and $\gamma=y\one_U$ for a measurable $U\subset(1,p)$.
For opposite flags
$H,H^-$ write $x$ for the weight in their common grading,
positive in the convention of $H$.

We use the projections for
$x\ge u$ along $x<u$, that is, onto $H_u$ along
$\bigvee_{b>-u}H^-_b$.
For nested half-lines these projections
commute since the images are nested and the kernels are
nested in the reverse order.

Differences therefore give interval projections.
All operations with scalar operators in this argument can be
made on their graphs in the two-fold lattice.
A projection is
given by writing a vector as a sum of its image and kernel
components.

Sums, compositions and actions on subspaces are
then scalar matrix operations on intersections and images.
For a countable interval partition set the multiplier equal to
zero outside a finite subcollection. If two operators agree
on a space of rank $1-\delta$, the rank of their difference
is at most $\delta$. Their graphs both have rank one and
intersect in rank at least $1-\delta$, so the rank distance
is at most $2\delta$. As the omitted rank tends to zero
the graphs are Cauchy. Continuity of projection and
intersection with the vertical space gives full domain and
zero vertical kernel in the limit.

Write $T_m$ for the diagonal operator with multiplier $m$
and $\mu_H$ for the weight distribution. If $m_i$ eventually
equals $m$ at each weight, dominated convergence gives
\[
 \operatorname{rank}(T_{m_i}-T_m)
 \le\mu_H\{x:m_i(x)\ne m(x)\}\longrightarrow0 .
\]

Two gradings commute when each
of the steps defining one is split by all projections of the
other, since the projections then preserve images and kernels.
Splitting for a flag in a parallel set follows by integrating
the defect of additivity of rank along complementary steps,
as in the proof of \eqref{centerinterp}, using the strict
cut on the opposite side at an atom.

Let $q=p^D$. Write $T_H(t)$, $t\in K^\times$, for the operator
\[
             x\longmapsto (t^{1/q})^{\lfloor qx\rfloor}
\]
in this grading.
Dependence on $D$ is understood.
Write
$u\sim_c v$ if $u_b\subset v_{b-c/q}$ and $v_b\subset u_{b-c/q}$
for all $b$.
We use $\sim$ for a uniform finite $c$, including
uniformity in scalar parameters explicitly allowed to vary.

This implies $d(u,v)\le c/q$ by the two-flag formula.
The
constants add under composition of comparisons and under
$\boxplus$, by the intersection formula for its steps.
An invertible operator, even one depending on the parameters,
preserves the comparison.

Interpolation preserves it with
the sum of the constants by inclusion of the Taylor conditions
and translation by scalar weights.
For real data use the same rounding at all nodes. At level
$Q=p^f$ two weights ordered up to $c/q$ retain the order
up to $\lceil Qc/q\rceil/Q\le c/q+1/Q$ after rounding down.
Apply the integral comparison at the inverse Frobenius images
of the nodes and evaluation point, then let $f\to\infty$
with $q$ fixed.

For unbounded data first clip by a
common increasing $1$-Lipschitz function.
Step inclusions are
closed under convergence of flags, first at common continuity
points by rank convergence and then everywhere by left
continuity.

\paragraph{Reproduction with opposite endpoints.}
Put $B(s)=W(H,z,H^-)(s)$ and suppose $B(1)=z$. We claim
\begin{align}
 B(t)&\sim_3 T_H(t)^{-1}z\quad(t\in K^\times),\label{eq:torusvalue}\\
 f(x)z_b&\subset z_{b-1/q}\quad
 \text{for any scalar function of }\lfloor p^k qx\rfloor
 \bmod p^k,\ k\ge0. \label{eq:shortperiod}
\end{align}
We need no continuity of the weight distribution here.
In \eqref{eq:bintransfer} set $L_0=H$, $L_\infty=H^-$,
$L_1=z$.
The proof uses only opposition at the endpoints
and reproduction at $1$.
For use with atoms first translate
$H,H^-$ by opposite scalar constants $\delta,-\delta$.
Take $\delta\downarrow0$ avoiding the countable set
\[
 \bigcup_{m\ge0}\ \bigcup_{\mu_H\{x\}>0}
                 (p^{-m}\Z-x).
\]
The two translations cancel in $B$. In the proof of
\eqref{eq:bintransfer} absence of atoms is used only to round
the opposite endpoint and to make the finitely many bottom
strips tend to zero in rank. Their boundaries are mesh points,
so the proof applies to these translated gradings.

For each fixed mesh $Q=p^kq$ the set
\[
 E_\delta=\{x:\lfloor Q(x+\delta)\rfloor\ne\lfloor Qx\rfloor\}
\]
decreases to the empty set as $\delta\downarrow0$, even at
mesh points. The change in each multiplier has rank at most
$\mu_H(E_\delta)\to0$. The image of $z_b$ modulo the target
submodule thus has rank zero, giving the original inclusion.
In particular, writing $\pi_i$ for the projections onto
$\lfloor qx\rfloor=i$,
\[
 \sum_i\binom{-i-1}{a}\pi_i z_b\ \subset z_{b-a/q}
\]
where the sum is applied as a single operator to $z_b$.
At the finer scale $Q=p^kq$, $0\le a<p^k$, the losses are
$a/Q<1/q$. The identity $(1+T)^{p^k}=1+T^{p^k}$ in $K[[T]]$
gives periodicity modulo $p^k$ even for negative exponents.
On representatives $-i-1=0,\ldots,p^k-1$ the evaluation matrix
of these binomial functions is triangular with diagonal one.
Thus each periodic multiplier is a linear combination of
operators carrying $z_b$ into the same step $z_{b-1/q}$.
This proves \eqref{eq:shortperiod}. It persists under pointwise
eventually constant limits by the rank estimate above.

To prove \eqref{eq:torusvalue}, round $qH,qz$ down to
integral flags $A,C$, and use the negative of $A$ on the
grading at infinity. For $t\ne1$ the output at $u=t^{1/q}$
is exactly $T_H(t)^{-1} C$. Fix $b\in\Z$ and clip all
three flags at $\pm R$ for an integer $R>|b|$. For
$w\in C_b\cap\bigoplus_{|i|\le R}\operatorname{im}\pi_i$ use
\[
 F_w(X)=(X-1)^{R-b}\sum_{|i|\le R}X^{R-i}\pi_i w,
 \qquad \deg F_w\le3R-b .
\]
In degree $3R-b$ the $i$th summand has orders at least
$R-i$ at zero and $(3R-b)-(2R-b-i)=R+i$ at infinity,
as required for weights $i,-i$.

At $1$ the coefficient of order $R-b+a$
for $a\ge0$ is
\[
 \sum_i\binom{R-i}{a}\pi_i w
 =\sum_{d=0}^a\binom{R+1}{a-d}
             \sum_i\binom{-i-1}{d}\pi_i w\in C_{b-a}
\]
by the binomial inclusion. For $b-a<-R$ the clipped
condition is automatic. Finally
\[
 F_w(u)=u^R(u-1)^{R-b}T_H(t)^{-1}w .
\]
The scalar is nonzero and the loss of rank in the domain
is bounded by the total rank of the grades $|i|>R$, which
tends to zero.

Let $Y_R$ denote the clipped output and $Y$ the integral
output without clipping at $u$. For $S=T_H(t)^{-1}C_b$
the section just constructed gives
\[
 r(S)-r(S\cap(Y_R)_b)\le\mu_H\{x:|\lfloor qx\rfloor|>R\}.
\]
By contraction $Y_R\to Y$. For every continuity point $b'<b$
the same estimate holds with $(Y_R)_{b'}$, so $S\subset Y_{b'}$
and hence $S\subset Y_b$. This proves containment at all
integral levels. The two flags have integral weights and the
same mean $m(C)$, since the endpoint means cancel. The
nonnegative rank differences thus sum to zero, giving equality.

To track rounding let $\preccurlyeq$ denote inclusion
at every step, and use scalar translation for $+1$.
At the three inputs $qH,qz,qH^-$ the shifts relative to
$A,C,-A$ lie respectively in $[0,1],[0,1],[-1,0]$.
By \eqref{eq:frobinterp} and monotonicity, writing
$Z=T_H(t)^{-1}C$,
\[
 Z-1\preccurlyeq q B(t)\preccurlyeq Z+2,\qquad
 Z\preccurlyeq qT_H(t)^{-1}z\preccurlyeq Z+1.
\]
Thus the loss is at most $2/q$, which suffices for
\eqref{eq:torusvalue}.
At $t=1$ the assertion is the assumed reproduction.

\paragraph{Period comparisons.}
Call the bound \eqref{eq:shortperiod} with loss $c/q$
the period bound for $H$ on $z$.
It holds with zero loss
on flags split by the grading.
For a unit multiplier of
this type we may use the inverse too.
In particular put $q'=p^{D'}$ with $D'\ge D$.
The ratio of the multipliers at $D'$ and $D$ is
\[
 (t^{1/q'})^{\lfloor q'x\rfloor-p^{D'-D}\lfloor qx\rfloor}.
\]
The exponent is the least nonnegative residue of
$\lfloor q'x\rfloor$ modulo $p^{D'-D}$, also for $x<0$.
Applying the period bound to the ratio and its inverse
gives $T_{H,D'}(t)z\sim_c T_{H,D}(t)z$, displaying the levels.

We record two useful rules.
For commuting gradings $x,x'$ with period bounds $c,c'$
on the same flag, any finite-valued function of the two
periodic indices gives loss at most $(c+c')/q$.
Indeed
expand in products of the two indicator families and sum
the resulting maps into the same target step.
Consequently
$H\boxplus H'$ with weight $x+x'$ has this bound, and
\[
 T_{H\boxplus H'}(t)z\sim_{c+c'}T_H(t)T_{H'}(t)z .
\]

For the ratio put $u=\{qx\}$, $v=\{qx'\}$. Its exponent
in base $t^{1/q}$ is $\one_{u+v\ge1}$. For fixed $l$,
the ceiling $\lceil p^l u\rceil$ is the eventual value of
\[
 \left\lceil p^{l-j}\lfloor p^j u\rfloor\right\rceil
 \qquad(j\to\infty).
\]
Each approximant uses only the periodic index at level
$D+j$. The analogous formula holds for $v$. Take the rank
limit first in $j$, then in $l$, using
\[
 \one_{\lceil p^l u\rceil+\lceil p^l v\rceil\ge p^l}
 \longrightarrow\one_{u+v\ge1}.
\]
This includes the equality case even for a joint atom.
To check the period bound itself, let $m,m'\in\Z$ and
$w=mx+m'x'$. The relevant index is
\[
 \lfloor p^kqw\rfloor\bmod p^k
 =\lfloor p^k(mu+m'v)\rfloor\bmod p^k.
\]
Approximate $u$ by $p^{-l}\lceil p^l u\rceil$ for $m\ge0$
and by $p^{-l}\lfloor p^l u\rfloor$ for $m<0$.
Do the same for $v$ with $m'$. The resulting linear combination
approaches $mu+m'v$ from above, so its floor after multiplication
by $p^k$ is eventually exact, including at an integer. For
fixed $l$ the lower approximants already use periodic indices,
and the upper ones are obtained by the preceding limit in $j$.
The same two rank limits therefore give loss $(c+c')/q$.
Taking the multiplier $(t^{1/q})^{\lfloor mu+m'v\rfloor}$
and its inverse also compares the corresponding torus with
$T_H(t)^m T_{H'}(t)^{m'}$.

Also a period bound on two flags passes to their sum with
the sum of losses, since a linear map taking each of two
steps into its enlarged step does the same on intersections.

\paragraph{Cancelling a fresh coordinate.}
For any block $B$ we use its full grading $T_B,T_B^-$.
The coordinate gradings commute and add to the block grading.
Indeed the signed directions on different coordinates are
in each other's parallel sets by the mixed pairing formulas.

The two positive directions and the two negative directions
add by the block definitions.
The same formulas show that a
subgroup split across two blocks gives a flag split by both
block gradings.
A basis change internal to a block preserves
its grading.

All identities may be tested on the closed
lattice generated by the steps of $Z(N),Z^\circ(C)$ in
finite powers, with scalar operations.
In particular the
basis changes act there by rank-preserving automorphisms.

For a given finite list realize the basis change on a block
containing its support by permutation of uniform values.
This transports the generators as prescribed, including the
opposites since the combined full opposite is unchanged.

Thus the actions agree on the generated lattice independently
of the choice of realization and satisfy the group law there.

\begin{lemma}[Cancellation on disjoint coordinates]
Suppose\label{res:sitcancel} $z=Z(N)$ on a fresh finite block and $x,y$ are
constructed on the other coordinates. Then
\begin{equation}\label{eq:cancelprefix}
 x\boxplus z\sim_c y\boxplus z\quad\Longrightarrow\quad
 x\sim_c y .
\end{equation}
\end{lemma}
\begin{proof}
For a step $S$ on those other coordinates,
\[
 [x\boxplus z,\one_S]=[x,\one_S].
\]
All of $x,\one_S,x\boxplus\one_S$ pair to zero with $z$
by \eqref{eq:resind}, since $z$ has zero invariant projection.
Here full opposites on the other coordinates are taken on
their own blocks.
Taking steps, graphs and rank limits preserves
support there.

Indeed, in the product metric of \eqref{eq:disjointmetric},
\[
 d(x\boxplus z,\one_S)^2=d(x,\one_S)^2+\|z\|^2,\qquad
 \|x\boxplus z\|^2=\|x\|^2+\|z\|^2 .
\]
Polarization proves the identity. For $T\subset S$, the rank
of the step of $x$ at $a$ on $S/T$ is
\[
 r\big(((x_a\cap S)+T)/T\big)=r(x_a\cap S)-r(x_a\cap T).
\]
Thus its integrated weight is $[x,\one_S]-[x,\one_T]$.
Hence the assumed
inclusion in one direction gives
\[
 [x,\one_S]-[x,\one_T]\le
 [y,\one_S]-[y,\one_T]+(c/q)(r(S)-r(T)).
\]

Take $S=x_b$, $T=S\cap y_{b-c/q}$. The induced filtration
of $x$ on $S/T$ has full step at $b$, whereas that of $y$
has zero step at $b-c/q$. If $r(S)>r(T)$ the two means
would therefore satisfy
\[
 b\le\frac{[x,\one_S]-[x,\one_T]}{r(S)-r(T)}
 \le\frac{[y,\one_S]-[y,\one_T]}{r(S)-r(T)}+c/q<b .
\]
The strict inequality follows because a nonzero quotient
with zero step at $b-c/q$ has weight strictly below this
threshold almost everywhere. Thus $T=S$.
Interchanging the flags proves \eqref{eq:cancelprefix}.
\end{proof}

This also cancels $z$ from a period bound for a grading
on the other coordinates.
Indeed every unit multiplier fixes
$z$, and we can test the bound with the multiplier and its
inverse.
For a finite-valued multiplier $f$ choose
$\lambda\in K^\times\setminus\operatorname{im}f$.
Then $f=(f-\lambda)+\lambda$ is a sum of two units.
Both terms send the original step into the same enlarged step,
so no further loss occurs.

We shall also use cancellation with a full block $T_B$
when both terms are split by its grading. In that case simply
add $T_B^-$ to both sides. This works for the period bound
of any commuting grading as well, since the multipliers
preserve both flags of the full block.

\paragraph{Projection of a period bound.}
We use cancellation to pass from a submodule to its coordinate image.

\begin{lemma}[Period bounds under coordinate projection]
Let\label{res:intproject} $J$ be a set of coordinates and $\operatorname{pr}_J$ the
corresponding projection. For $w_i\in\Z$, a period bound
for $Z(N)$ with grading of weight $\sum_i w_ix_i$ gives
one for $Z(\operatorname{pr}_J N)$ with weight
$\sum_{i\in J}w_ix_i$.
\end{lemma}
\begin{proof}
Indeed let $B$ be the discarded block in a finite presentation,
$L=\operatorname{pr}N$, $I=N\cap M_B$. Then
\begin{equation}\label{eq:projectperiod}
 Z(N)\boxplus T_B=(Z(L)\boxplus Z(I))\boxplus T_B
\end{equation}
by Proposition~\ref{res:sitpair}. Indeed $N+M_B=L+M_B$
and $Z(L+M_B)=Z(L)\boxplus T_B$ by independence.
The rearrangement of $Z(I)$ and $T_B$ takes place in the
parallel set of the block grading.

Discard a single coordinate $a$ at a time, so $B=\{a\}$
and $I$ is an initial segment. The left side of
\eqref{eq:projectperiod} inherits the period bound because
$T_B$ splits for the weighted grading. On the right,
$Z(L)\boxplus Z(I)$ splits for the grading on $a$.
Both the weighted multipliers and their inverses fix
$T_B,T_B^-$, so translating the right side by $T_B^-$
gives the period bound for $Z(L)\boxplus Z(I)$.
Now $-w_ax_a$ has loss zero on this sum. Add it to the
weight, cancel $Z(I)$ by Lemma~\ref{res:sitcancel} and iterate.
\end{proof}

\paragraph{The first addition relation.}
Write $T_a(t)$ for the torus of $X_a$ with opposite $T_{\{a\}}^-$
in the chosen basis. Write $g_{ab}$ for $a\mapsto a+b$ and
let
\[
 A_{i,s}^{ab}=Z(Rp^i(a+\widetilde s b)+Rp^{i+1}b),
 \qquad 0\le i<n.
\]
For fixed $i$ the lift of $s\in\mathbb F_p$ does not matter.
\begin{lemma}[Addition at each cyclic length]
For\label{res:sitadd} $0\le i<n$ and $\sigma,\tau\in K^\times$ with $\sigma+\tau=1$,
\begin{equation}\label{eq:twistadd}
 g_{ab} T_a(\sigma)^{-1}A_{i,-1}^{ab}
 \ \sim\ T_a(\tau)^{-1}A_{i,1}^{ab}.
\end{equation}
Also $A_{i,s}^{ab}$ has a period bound for $X_a$.
\end{lemma}
\begin{proof}
First take $i=0$, so that $A_{0,s}^{ab}=A_s$.
In the triple defining $\mathcal W$ subtract the common
translation $V$ from the last datum $X_b$.
It becomes
$T_{\{a\}}^-$.
This translates the output by the same amount,
since all data are in the parallel set for $V,V^-$.

Thus $B(s)=W(X_a,A_1,T_{\{a\}}^-)(s)$ satisfies $B(1)=A_1$
by Lemma~\ref{res:inttriple}.
The period assertion follows from
\eqref{eq:shortperiod} and scaling $b$ by a unit, with $s=0$
given by splitting.
Let $g$ send $(a,b)$ to $(a+b,-b)$.

Here $gX_a=X_{a+b}$, $gA_1=A_0$ and $gX_b=X_b$, so $g$
takes the first triple in \eqref{eq:mixedtriple} to the
second with $0,1$ exchanged. Since $t\mapsto1-t$ fixes
infinity, equivariance and that identity give
$g\mathcal W(t)=\mathcal W(1-t)$. The change fixes both
$V,V^-$, hence $gB(t)=B(1-t)$.
Write $g=g_{ab}\varepsilon_b$, where $\varepsilon_b$ changes
the sign of $b$. The map $\varepsilon_b$ commutes with $T_a(\sigma)$ and sends
$A_1$ to $A_{-1}$. Thus \eqref{eq:torusvalue} gives
\[
 g_{ab}T_a(\sigma)^{-1}A_{-1}
 =gT_a(\sigma)^{-1}A_1
 \sim_3 gB(\sigma)=B(\tau)\sim_3 T_a(\tau)^{-1}A_1 .
\]
This proves \eqref{eq:twistadd} at length $n$ with loss $6/q$.

For general $i$ take two new coordinates $c,d$ and send
\[
 c\mapsto c+p^i a,\qquad d\mapsto d+p^i b
\]
by a basis change $h$ fixing $a,b$. This commutes with
$g_{ab}g_{cd}$ and preserves the grading $X_a\boxplus X_c$.
Indeed both compositions send $c$ to $c+d+p^i(a+b)$
and agree on $a,b,d$, while $h$ acts internally on
$\{a,c\}$ and on $\{b,d\}$. The image $N_s$ of the
module defining $A_{0,s}^{cd}$ projects onto the module
defining $A_{i,s}^{ab}$. On $A_{0,s}^{cd}$ the period losses
for $X_c,X_a$ are at most $1/q,0$, respectively. Their sum
has loss at most $1/q$, unchanged under $h$. The projection
rule gives this same bound for $X_a$ on $A_{i,s}^{ab}$.

Use \eqref{eq:twistadd} at $i=0$ on $c,d$, replacing the
shear by $g_{ab}g_{cd}$ and the torus by that of
$X_a\boxplus X_c$. The change of torus adds at most $1/q$
on each side by the period addition rule, since $T_a$ fixes
the flags on $c,d$. Apply $h$ and add $T_{\{c,d\}}$.
The shear preserves this term and the torus fixes it. In
\eqref{eq:projectperiod} the intersection is now
\[
 N_s\cap(Rc+Rd)=p^{n-i}(Rc+Rd),
\]
Indeed the elements of $N_s$ have the form
\[
 x(c+p^i a)+y(d+p^i b),\qquad y-\widetilde s x\in pR.
\]
The projection to $Ra+Rb$ vanishes precisely when
$x,y\in p^{n-i}R$, which implies the congruence for every $s$
since $n-i\ge1$. The intersection is invariant under $g_{cd}$.
On $A_{i,\pm1}^{ab}$ we may replace the combined torus
by $T_a$ up to $\sim$ by the period bound just proved.

Put $I=p^{n-i}(Rc+Rd)$. The combined torus fixes $Z(I)$
exactly. Thus after \eqref{eq:projectperiod} and the two
replacements of the combined torus, the comparison is
\[
 \begin{aligned}
 &(g_{ab}T_a(\sigma)^{-1}A_{i,-1}^{ab}\boxplus Z(I))
                       \boxplus T_{\{c,d\}}\\
 &\qquad\sim_{10}
 (T_a(\tau)^{-1}A_{i,1}^{ab}\boxplus Z(I))
                       \boxplus T_{\{c,d\}} .
 \end{aligned}
\]
The constant is $6+2+2$, independent of $i,\sigma,\tau$.
Cancel $T_{\{c,d\}}$ in its parallel set and then $Z(I)$
by \eqref{eq:cancelprefix}. This proves \eqref{eq:twistadd}.
\end{proof}

For $u$ off coordinate $a$ put
\[
 U_a(t,u)=T_a(t)^{-1}g_a(u)T_a(t),\qquad
 g_a(u):a\mapsto a+u,\qquad U_a(0,u)=1 ,
\]
with all other basis elements fixed by $g_a(u)$. For fixed
$t$ this is additive in $u$. It fixes every subgroup flag
off $a$. Writing $U(t)=U_a(t,b)$, we obtain for $s+t\ne0$
\begin{equation}\label{eq:stairtwist}
 U(t)^{-1}U(s+t)U(s)^{-1} A_{i,0}^{ab}\sim A_{i,0}^{ab}.
\end{equation}
For nonzero $s,t$ put $r=s+t$, $\sigma=s/r$, $\tau=t/r$.
Since $T_a$ is multiplicative and fixes $A=A_{i,0}^{ab}$,
\[
 U(r)U(s)^{-1}A
 =T_a(r)^{-1}g_{ab}T_a(\sigma)^{-1}A_{i,-1}^{ab}
 \sim T_a(r)^{-1}T_a(\tau)^{-1}A_{i,1}^{ab}=U(t)A
\]
by Lemma~\ref{res:sitadd}. Apply $U(t)^{-1}$.
When either parameter vanishes it is exact.

\paragraph{Arbitrary subgroups.}
The projection argument extends the period estimate from lines to all finite submodules.

\begin{proposition}[Period bounds for finite submodules]
On\label{res:intperiod} a finite block let $H(w)$ be the grading of weight
$\sum_l w_l x_l$ on the commuting coordinate gradings,
with $w_l\in\Z$. Then
\begin{equation}\label{eq:allperiod}
 \text{every } Z(N)\text{ has a period bound for every }H(w).
\end{equation}
Here $N$ is finite.
The constant may depend on $w,N,n,p$.
\end{proposition}
\begin{proof}
Call a pair $(N,w)$ admissible if this bound holds.
Admissibility is unchanged by extending the weights outside
the support, or adding a common integer to them on the whole
block, by splitting and the period addition rule.

Let $f$ preserve weights, so $f_{ba}=0$ whenever the source
weight at $a$ differs from the target weight at $b$. On the
direct sum with a fresh target block the shear
\[
 (u,v)\longmapsto (u,v+fu)
\]
is invertible and acts separately within each equal-weight
block. Thus it preserves the grading and takes $N\oplus0$
to the graph of $f|_N$. Lemma~\ref{res:intproject} gives
admissibility of $fN$, without any injectivity assumption.

Consequently one can sum any two admissible subgroups with
the same weights, by first taking them on separate copies
and applying addition.
One can also intersect with a coordinate
subspace.
To discard axis $a$ by intersection use
\[
 Z(N)\boxplus T_{\{a\}}^-=
 \big(Z(N\cap M_{\ne a})\boxplus Z(\operatorname{pr}_a N)\big)
      \boxplus T_{\{a\}}^- .
\]
Indeed put $J=M_{\ne a}$ on the finite block. In
\eqref{eq:cyclicsum} use $N+J=J\oplus\operatorname{pr}_aN$
and translate by the full negative on the block. The term
$Z(J)$ then leaves $T_{\{a\}}^-$ on both sides, by regrouping
along the full line. The left side inherits the period bound.
On the right the two inner summands split for the grading at
$a$. Cancel $T_{\{a\}}^-$ by adding $T_{\{a\}}$, subtract
$w_ax_a$ from the weight and cancel $Z(\operatorname{pr}_aN)$
by Lemma~\ref{res:sitcancel}.

Identify $e_l$ with $X^l\in R[X]$ of weight $l$.
Admissibility is preserved under the operation
\[
                G\longmapsto (X-1)G+pG .
\]
Indeed on two copies take $L=\{(-u+pv,u):u,v\in G\}$.
It is admissible with weights $(l,l)$ by images and sums.
It is also admissible with weights $(0,1)$ on the two
copies.
For each generator $y$ of $G$ the pair of generators
$(-y,y),(py,0)$ is the weight-preserving image of the
module for $A_{0,-1}^{ab}$, where $a$ goes to $(0,y)$
and $b$ to $(y,0)$.

Use the first addition relation's
period bound and sum over $y$.
Adding the two weight systems
gives $(l,l+1)$, so $(u',v')\mapsto u'+Xv'$ proves the claim.

Put $m=p^{n-1}$ and start with the split module
$G_0=\sum_{l=0}^m RX^l$. After $n$ applications we obtain
the admissible module
\[
 G=\sum_{i=0}^n p^{n-i}(X-1)^iG_0\subseteq(X-1,p)^n .
\]
To see that $X^m-1\in G$, expand it in powers of $X-1$.
For $1\le d\le m$ we have
\[
 \binom md=\frac md\binom{m-1}{d-1},\qquad
 v_p\binom md\ge n-1-v_p(d)\ge n-d .
\]
For $d<n$ use $p^{n-d}(X-1)^d$, and for $d\ge n$ use
$(X-1)^n$ with multiplier of degree $d-n\le m$. Thus the
resulting module $G$ contains each term of $X^m-1$.
Since $p^n=0$, evaluation at $1$ gives
\[
 R(X^m-1)\subseteq G\cap(R\cdot1+RX^m)
 \subseteq\{a+bX^m:a+b=0\}=R(X^m-1).
\]

For a vector $v$ with $v_a=1$ send $X^m$ to the basis vector
$a$ and $1$ to $a-v$, whose $a$-coordinate is zero. This
preserves weights for target weight $m$ at $a$ and zero
elsewhere, so $Rv$ is admissible for $mx_a$.
For $D\ge h$ the identity
\[
 \lfloor p^k p^D x\rfloor
 =\lfloor p^k p^{D-h}(p^h x)\rfloor
\]
turns a bound for $p^h x$ at level $D-h$ into one for
$x$ at level $D$ with constant multiplied by $p^h$.

We require the estimates only for all sufficiently large $D$.
Thus the line generated by the vector of all ones has the
bound at each coordinate, hence for every integral weight.
Apply a diagonal linear map to get any cyclic submodule
and take sums.
This proves \eqref{eq:allperiod}.
\end{proof}

\paragraph{Words with a common source coordinate.}
Distinguish a coordinate $e$ and write $M'$ for the span
of the others. For a list $w=((t_j,u_j))$ with $t_j\in K$,
$u_j\in M'$, set
\[
 P_D(w)=\Big(\prod_j U_e(t_j,u_j)\Big)X_e
\]
with the leftmost factor acting last. Delete zero parameters.
For different basis vectors $b_j$ off $e$,
\begin{equation}\label{eq:freeword}
 P_D((t_j,b_j)_j)\sim
 \Big(\prod_j T_{b_j}(t_j)\Big)X_{e+\sum_j b_j}.
\end{equation}
To prepend $(t,b)$, commute $U_e(t,b)$ past all the other
target tori since $g_e(b)$ fixes their gradings.
Put $v=e+\sum_j b_j$ and denote the torus for
$X_e\boxplus X_b$ by $T_{eb}$. On $X_v$ and $X_{v+b}$
Proposition~\ref{res:intperiod} allows the period addition
rule. Since $T_b(t)$ fixes $X_v$ and $g_e(b)$ commutes
with $T_{eb}(t)$, we obtain
\[
 \begin{aligned}
 U_e(t,b)X_v
 &\sim T_e(t)^{-1}g_e(b)T_{eb}(t)X_v\\
 &=T_e(t)^{-1}T_{eb}(t)X_{v+b}
 \sim T_b(t)X_{v+b}.
 \end{aligned}
\]
This proves the formula by induction.
In particular
these words are unchanged up to $\sim$ by reordering and
have a period bound for $X_e$.

For the bound use commutation
on the right of \eqref{eq:freeword}, and enlarge its constant
by twice the comparison constant to return to the left.

Here are the details allowing dependent targets. Take an
auxiliary block $B$ off $e$ and grade by $T_B$ using
$T_B^-$ to identify the quotients with their bands, as in
\eqref{eq:grmetric}. Denote this operation by $D_B$, identifying
unchanged flags with their diagonal images in the limit.
Let $\pi$ delete $B$. Then
\begin{equation}\label{eq:wordprojection}
 D_B P_D((t_j,u_j)_j)=P_D((t_j,\pi u_j)_j).
\end{equation}
In this formula $D$ and all parameters are fixed while the
grading limit is taken.

For $v\in M'$ write $T[v]$ for the
torus of $X_{e+v}$ with opposite $T_{\{e\}}^-$, which is indeed
opposite by the mixed pairing since $e+v$ projects to $e$.
The shear $g_e(v)$ fixes this particular negative flag.
Indeed, on a finite block $I$ containing $e$ and the targets,
\[
 T_{\{e\}}^-=T_I^-\boxplus T_{I\setminus\{e\}} .
\]
The first summand is invariant under all invertible changes
within $I$, and the second is fixed because all target
coordinates are fixed. The identity
\[
 g_e(v)U_e(t,u)=T[v](t)^{-1}T[v+u](t)g_e(v+u)
\]
follows by conjugation. With $v_0=0$ and
$v_j=u_1+\cdots+u_j$, iteration gives
\[
 P_D(w)=\left(\prod_{j=1}^{|w|}
 T[v_{j-1}](t_j)^{-1}T[v_j](t_j)\right)X_{e+v_{|w|}} .
\]
Here we have removed zero parameters before forming the partial
sums. The factors remain in the original order.

Since the $e$ coordinate of $e+v$ is one,
$R(e+v)\cap M_B=0$. By \eqref{eq:cyclicgram} we have
$[X_{e+v},T_B]=0$. Also $[T_{\{e\}}^-,T_B]=0$ by the
disjoint coordinate formula, and the opposite stays fixed
under grading.

In particular $T_B$ is parallel to the pair
$X_{e+v},T_{\{e\}}^-$. By the splitting argument of
Lemma~\ref{res:flshift}, every cut of $T_B$ splits under
the projections of this pair. This is the direction of
splitting required to descend the operators.
For a
finite chain $0=C_0\subset\cdots\subset C_l=1$ of cuts of
$T_B$, write $D_C$ for its graded map.
If $g$ is a band
multiplier of $T[v]$ with nonzero values, then $gC_i=C_i$
for every $i$.
Write $g_i$ for its action on $C_i/C_{i-1}$.

For every step $A$,
\[
 (D_C(gA))_i
 =\frac{(gA\cap C_i)+C_{i-1}}{C_{i-1}}
 =g_i\left(\frac{(A\cap C_i)+C_{i-1}}{C_{i-1}}\right).
\]
For a single cut the two complementary projections preserve
$C_{i-1}$ and $C_i$, so the induced projections are precisely
the complementary projections for the graded pair on this
quotient.
This proves the formula for finite sums of band
projections and for their products, in the given order.

We justify passage from these finite quotients to the grading
in \eqref{eq:grmetric}. For complementary pairs $(A,L),(A',L')$
write $P_{A,L}$ for projection onto $A$ along $L$. Then
\[
 \operatorname{rank}(P_{A,L}-P_{A',L'})
 \le 1-r(A\cap A')-r(L\cap L').
\]
Indeed the two projections agree on the direct sum of the
two intersections. This estimate also holds on a band with
$1$ replaced by its rank, and hence after summing over the bands.

In \eqref{eq:projectperiod} the intersection with $M_B$ is
zero for the line through $e+v$. Thus
\[
 X_{e+v}\boxplus T_B=X_{e+\pi v}\boxplus T_B .
\]
For $s\ge1$ add $(s-1)T_B$ to both sides. On each side
the two-flag formula combines the translations into $sT_B$,
so \eqref{eq:grmetric} gives equality of the graded flags.
The projected line and the common opposite $T_{\{e\}}^-$
split under the block grading, so their graded images are
their diagonal copies.
At each continuity cut the graded image and kernel of the
half-line projection therefore converge in rank along the
chains to the corresponding image and kernel for $T[\pi v]$.
For a cut $x\ge a$ carrying an atom take continuity cuts
$a_j\uparrow a$ with $a_j<a$. The image decreases to the
prescribed image and the kernel increases to the strict
complement $x<a$. Their rank errors are unchanged by grading,
by telescoping on the chain. The projection estimate above
thus applies also at $a$.

Taking differences gives the same conclusion for interval
projections. In a countable partition we may set the multiplier
to one on a tail of rank $\epsilon$. The resulting change has
rank at most $\epsilon$ both before grading and in the sum
of the quotients. This proves the assertion for $T[v](t)$
and its inverse at fixed $D$. For finite products use
\[
 \operatorname{rank}(AB-A'B')
 \le\operatorname{rank}(A-A')+\operatorname{rank}(B-B').
\]
In particular each factor $T[v](t)^{-1}T[v+u](t)$ induces
$T[\pi v](t)^{-1}T[\pi v+\pi u](t)$, in the same order.
The last line $X_{e+\sum u_j}$ induces $X_{e+\sum\pi u_j}$.
To see that the resulting operator comparison suffices, for
invertible $g,g'$ and a step $A$ use
\[
 r(gA)+r(g'A)-2r(gA\cap g'A)
 \le 2\operatorname{rank}(g-g').
\]
Indeed the images agree on $A\cap\ker(g-g')$. Thus the
products have the same action in the limit on every continuity
cut of the last flag, hence on all cuts by left continuity.
This gives \eqref{eq:wordprojection}. The same argument
applies to the periodic operators for $X_e$.

Step inclusions pass to the quotients, and the diagonal
copy reflects inclusions by rank additivity on split steps.
For a periodic scalar multiplier $f$ of $X_e$ we may first
assume $f$ is invertible. The same grading calculation
transports $fA_b\subset A_{b-c/q}$ to the projected flag
with the same shift. For arbitrary $f$ choose $\lambda\in
K^\times$ outside its finite range. Both $f-\lambda$ and
$\lambda$ are invertible and the two images lie in the
same target step, proving the inclusion for $f$.

Choose distinct fresh basis vectors $b_j$ spanning $M_B$
outside all the supports of the $u_j$. The shear
$b_j\mapsto b_j+u_j$ fixing the other coordinates has inverse
$b_j\mapsto b_j-u_j$. It preserves the source grading.
Apply \eqref{eq:freeword} to the $b_j$, conjugate the
comparison by this shear and then apply \eqref{eq:wordprojection}.
Use the same $b_j$ for each occurrence in the two orderings.
Since $\pi(b_j+u_j)=u_j$, no independence of the projected
targets is required.

Thus reordering up to $\sim$
and the source period bound hold for all lists.
Constants
are uniform for fixed target vectors and bounded list length
as the parameters vary, since zero parameters give only
finitely many sublists.

\paragraph{The coefficient ring.}
Let $A=\mathbb Z[K^\times]$ with generators denoted by
$\langle t\rangle$, and put $\langle0\rangle=0$.
Let $I$ be the kernel of evaluation into $K$.
As an additive group $I$ is generated by
\[
 d(s,t)=\langle s+t\rangle-\langle s\rangle-\langle t\rangle,
 \qquad s+t\ne0 .
\]
Indeed allowing $s+t=0$ makes the quotient additively
isomorphic to $K$ by the inverse $t\mapsto\langle t\rangle$.
For $s\ne0$ and $u\ne0,s$,
\[
 d(s,-s)=d(-s,u)+d(s,u-s).
\]
Both differences on the right have nonzero sums, and
$d(0,0)=0$. Distributing products shows that $I^n$ is
additively generated by products of $n$ allowed differences.

Write $S=A/I^n$.
This ring has
maximal ideal $pS$ and residue field $K$.
To see this, the
automorphism $F:\langle t\rangle\mapsto\langle t^p\rangle$
preserves $I$ in both directions and $F(x)\equiv x^p\bmod pA$.

For $x\in I$ take $y=F^{-1}x\in I$. Then
$x\in y^p+pA\subset I^2+pA$. Thus the image of $I$ in
$S/pS$ equals its square and has zero $n$th power. It is
zero, so $IS=pS$ since $p\in I$.
Every element nonzero modulo $I$ has an inverse by a finite
geometric series, and $p^n=0$ in $S$.

Here is the identification of the coefficients at finite depth.
For $k=\mathbb F_{p^d}\subset K$ put $A_k=\Z[k^\times]$,
$I_k=\ker(A_k\to k)$ and $S_k=A_k/I_k^n$. The same argument
gives $I_k S_k=pS_k$. Successive reduction modulo $p$ then gives
\[
 S_k=\left\{\sum_{j=0}^{n-1}p^j\langle t_j\rangle:
                    t_j\in k\right\}.
\]

To see uniqueness, present $k=\mathbb F_p[X]/(\bar P)$
with $\bar P$ monic irreducible.
Lift $\bar P$ to a monic
$P$ of degree $d$ over $R=\Z/p^n\Z$ and set $B=R[X]/(P)$.
Every $t\in k$ lifts uniquely to a root $[t]$ of
$Z^{p^d}-Z$ in $B$.

Indeed at depth $j<n$ the correction
$p^j u$ changes this polynomial by $-p^j u\bmod p^{j+1}$,
and $B$ is free over $R$.
Uniqueness gives $[tu]=[t][u]$.
The homomorphism $\langle t\rangle\mapsto[t]$ sends $I_k$
into $pB$, hence factors through $S_k$.
It is onto by
successive reduction, and
\[
             |k|^n=|B|\le |S_k|\le |k|^n .
\]
Thus the symbols are exactly the Teichm\"uller representatives
in this unramified ring of length $n$. The digit formula
gives injectivity under every finite field extension.
Indeed the same tuple of digits represents the image and
can represent zero only if all its entries vanish. Every
relation in $I^n$ involves finitely many field elements,
which lie in one finite subfield of $K$. Consequently
\[
 S=\bigcup_{d\ge1}S_{\mathbb F_{p^d}},\qquad
 S_{\mathbb F_p}\simeq R,\qquad
 p^jS=\left\{\sum_{i=j}^{n-1}p^i\langle t_i\rangle:t_i\in K\right\}.
\]
In particular $R\to S$ is injective, and equality modulo
$p^j$ means agreement of the first $j$ digits.

We construct flags $P(w)$ for $w\in S\otimes_R M'$.
First for coefficients in $A$ take a presentation
$w=\sum\langle t_j\rangle u_j$ with integral vectors reduced
modulo $p^n$ and write $P_D(w)$ for the corresponding word.

At this stage $P_D$ is understood up to $\sim$.
Reordering
and combining equal letters is valid by the preceding paragraph
and exact additivity at a fixed parameter.
Thus a product
representing $v$ applied to $P_D(w)$ yields $P_D(v+w)$
up to $\sim$.

All these products fix $Z(N)$ for $N\subset M'$.
An integral invertible change among the targets acts on the
coefficient vectors by conjugation.

For a target coordinate $a$ we have
\begin{equation}\label{eq:coordmult}
 T_a(t)P_D(w)\sim P_D(w+( \langle t\rangle-1)w_a a),
 \qquad t\ne0 ,
\end{equation}
where $w_a$ denotes its coefficient.
Order the letters on $a$
first, splitting vectors by exact additivity.
The remainder
$y$ is split on $a$, since each remaining factor commutes with
that grading.
Write $F$ for the product of the letters on $a$.

Both $y$ and $Fy$ have the source period bound.
Moreover
$F$ commutes with the grading $X_e\boxplus X_a$ since its
shears are internal and its diagonal factors commute with the
block projections.
The block bound holds on $y$ by the period addition rule.
It passes through $F$ to $Fy$, since the block multipliers
commute with $F$. Subtracting the source grading now gives
the period bound at $a$ on $Fy$.

With $T_{ea}$ the block torus, we obtain
\[
 \begin{aligned}
 T_a(t)Fy&\sim T_e(t)^{-1}T_{ea}(t)Fy
 =T_e(t)^{-1}FT_{ea}(t)y\\
 &\sim T_e(t)^{-1}FT_e(t)y .
 \end{aligned}
\]
Here $T_a(t)y=y$. Conjugating each letter of $F$ in this
way replaces its parameter $s$ by $st$.

This proves \eqref{eq:coordmult}.
Consequently
$U_a(t,b)$ for distinct target coordinates acts on $P_D(w)$
up to $\sim$ by $w_b\mapsto w_b+\langle t\rangle w_a$.

We now verify the relations in $I^n$. For a finite
$N\subset M'$ say that $w$ vanishes modulo $N$ in the flag
calculation if
\[
              P_D(w)\boxplus Z(N)\sim X_e\boxplus Z(N).
\]
Write $U(v)$ for a word realizing $v$. It fixes $Z(N)$.
Applying $U(v)$ to the comparison for $w$ therefore gives
\[
 P_D(v+w)\boxplus Z(N)\sim P_D(v)\boxplus Z(N).
\]
This proves closure under addition when $v$ also vanishes,
and taking $v=-w$ proves closure under negation.
Choose
distinct target coordinates $a_0,\ldots,a_n$ and put
$N=\sum_{i=0}^n Rp^i a_i$.
Then $a_0$ vanishes modulo $N$
by \eqref{eq:cyclicsum}, since $P_D(a_0)=X_{e+a_0}$ for
the presentation with parameter one.

Suppose $\chi a_i$
vanishes modulo $N$.
The operator on the left of
\eqref{eq:stairtwist} for $a_i,a_{i+1}$ fixes $X_e$ and
preserves $Z(N)$ up to $\sim$, by splitting off the other
coordinates.
Indeed $Z(N)$ is the sum of $A_{i,0}^{a_i a_{i+1}}$
and the remaining independent coordinate flags, fixed by
all three factors. On the point flag \eqref{eq:coordmult}
shows that the three successive increments at $a_{i+1}$ are
\[
 -\chi\langle s\rangle,\qquad
 \chi\langle s+t\rangle,\qquad -\chi\langle t\rangle .
\]
Thus the result is $P_D(\chi a_i+\chi d(s,t)a_{i+1})$
up to $\sim$.

Subtract the original relation to get
vanishing of $\chi d(s,t)a_{i+1}$.
After $n$ steps we have
vanishing of the product times $a_n$.
Use its presentation
on $a_n$ alone.
As $p^n a_n=0$, the support of $N$ is disjoint from the
source and $a_n$. Equation~\eqref{eq:cancelprefix} therefore
gives $P_D((\prod_{i=0}^{n-1}d(s_i,t_i))a_n)\sim X_e$. By permutation
of targets and additive closure with $N=0$, the same holds
for every vector of relations in $I^n$. Translating by an
arbitrary word proves independence of the presentation
modulo $I^n$ up to $\sim$.

Finally for a fixed presentation and $D'\ge D$ one has
$P_{D'}(w)\sim P_D(w)$, with the loss measured at $D$.
Induct from the right.
If $U_D=T_D^{-1}gT_D$ is the next
letter with $T_D$ the source torus at its parameter, then
$U_{D'}=L^{-1}U_D L$, $L=T_D^{-1}T_{D'}$.

The multiplier $L$ and its inverse are periodic at level $D$.
If $y_D$ denotes the shorter word, the induction hypothesis
and the two source period bounds give
\[
 L^{-1}U_D L y_{D'}\sim L^{-1}U_D L y_D
 \sim L^{-1}U_D y_D\sim U_D y_D .
\]
All three comparisons use level $D$, independently of $D'$.
If $c$ bounds the sum of the losses, then
$d(P_{D'}(w),P_D(w))\le cp^{-D}$. Completeness and closedness
of the step inclusions as $D'\to\infty$ give
\[
 P(w)=\lim_D P_D(w),\qquad P_D(w)\sim_c P(w).
\]
For fixed integral vectors in a word of bounded length, $c$
is independent of the scalar parameters, by the uniform source
bounds on the finitely many shorter words. Different fixed
presentations of the same vector over $S$ have the same limit
by the preceding comparison modulo $I^n$. Thus in
\eqref{eq:coordmult} one can use the presentation with the
parameters on $a$ multiplied by $t$ to approximate the new
limit, uniformly in $t\ne0$. Integral target changes act
exactly on the limits, and the diagonal transformations
and conjugated elementary shears act with loss $O(1/q)$.

\paragraph{Recovering the individual initial segments.}
A vector over $S$ is primitive if it has a unit coordinate.
For such a vector $v$ on the targets and $0\le j\le n$
we construct $L_j(v)$ satisfying
\begin{equation}\label{eq:recoverline}
 (L_j(v)\boxplus Z(Rp^j e))\boxplus X_e
       =P(p^{n-j}v)\boxplus X_e .
\end{equation}
For an integral primitive vector $a$ take
$L_j(a)=Z(Rp^{n-j}a)$. Indeed the projection off $e$ of
the line through $e+p^{n-j}a$ is $Rp^{n-j}a$, and its
intersection with $Re$ is $Rp^je$. Apply
\eqref{eq:projectperiod}.

Work in any target block of size at least two.
A primitive
$v$ can be obtained from a basis vector by elementary shears
over $S$.
Move a unit entry to the first position by a signed
interchange, clear the other entries, and rescale the first
by a unit with inverse scaling on the second.

The matrix
$\left(\begin{smallmatrix}0&u\\-u^{-1}&0\end{smallmatrix}\right)$
is the product of upper, lower, upper shears of parameters
$u,-u^{-1},u$.
This gives both required operations.
Each shear is a finite product of shears with parameters
$\pm\langle t\rangle$ by the additive presentation of $S$.

Realize these by $U_a(t,b)^{\pm1}$ at level $D$.
Denote
the resulting product by $F_D$.
Apply it to the integral
identity for the starting vector.
It fixes $X_e$ and all
initial segments on $e$ and acts on the point flag as just proved.

Write $Y_D$ for the transported initial segment and
$Z_j=Z(Rp^j e)$. We have
\[
 (Y_D\boxplus Z_j)\boxplus X_e
 \sim_c P(p^{n-j}v)\boxplus X_e .
\]
For $D,D'\ge D_0$ the left sides therefore agree with
loss $\le 2cp^{-D_0}$. Each $Y_D$ is supported off $e$,
so it pairs to zero with both full directions at $e$
by \eqref{eq:resind}. The term $Z_j$ splits for this same
grading. Add $T_{\{e\}}^-$ on both sides and use
\eqref{eq:cancelprefix} for $Z_j$ to obtain
$d(Y_D,Y_{D'})\le 2cp^{-D_0}$.

This proves convergence, independence
of the product and the exact identity.
The limit is supported
on the target block, since all operations on the starting
initial segment were internal there.
This argument also proves
consistency on enlarging the block.

Applying the same cancellations to \eqref{eq:recoverline}
shows that integral target changes carry $L_j(v)$ to the
corresponding $L_j(gv)$ and that
\begin{equation}\label{eq:linetorus}
 T_a(t)L_j(v)\sim L_j(v+(\langle t\rangle-1)v_a a).
\end{equation}
Consequently every fixed product of the elementary shears
acts with the same limiting rule, simultaneously on any
finite list.
For the scalars needed here this gives
$L_j(\langle t\rangle v)=L_j(v)$ for $t\ne0$.

Indeed on a basis vector $a$ this follows from
\eqref{eq:linetorus} since $T_a(t)$ fixes its integral
initial segment.
Apply a common product carrying $a$ to $v$ and
take the limit.
No choice of an action on all flags by
matrices over $S$ is needed.

\paragraph{Changing just the observed coordinates.}
The transport law for an initial segment only requires the coordinates that occur in its defining vector.

\begin{lemma}[Equivariance on the observed coordinates]
Let\label{res:intobserved} $v$ be a primitive target vector over $S$, $0\le j\le n$.
Write $E(a)$ for the linear observation with coefficient
vector $a$ over $R$. Suppose $g$ is an invertible integral
change of target coordinates and $\sigma$ a finite pattern
permutation such that
\[
 \sigma E(a)=E(ga)\qquad
 \text{for each coordinate vector }a\text{ with }v_a\ne0 .
\]
Then
\begin{equation}\label{eq:partialprefix}
             \sigma L_j(v)=L_j(gv).
\end{equation}

Taking $g=1$ shows that $L_j(v)$ is fixed over
$(E(a))_{v_a\ne0}$, with no restriction on the action
of $\sigma$ on the other coordinates.
\end{lemma}
\begin{proof}
Choose a fresh coordinate $i$ outside the blocks used for
$v,gv,g$ and $\sigma$.
Use $i$ instead of $e$ as source
in \eqref{eq:recoverline}, writing $P^{(i)}$ for the point
flag with this source.
Indeed swapping $e,i$ fixes the
two initial segment flags, which were constructed on target blocks
avoiding both.

Put $w=p^{n-j}v$ and present it as a sum of
letters $\langle t_l\rangle u_l$ with $u_l$ supported on
the indicated coordinates of $v$.
Such a presentation is
obtained one coefficient at a time.
For every partial sum
$u$ of the integral vectors in the word,
\[
 \sigma X_{i+u}=X_{i+gu},\qquad
 \sigma T_{\{i\}}^-=T_{\{i\}}^- .
\]
Here $i$ in a vector denotes its coordinate vector.
The
first assertion uses the observation $E(i)+E(u)$, and
the second uses freshness.
Expand the word by moving its
shears to the right as in the proof of
\eqref{eq:wordprojection}.

Its torus factors are defined
by precisely these pairs of flags and its final input is
$X_{i+\sum_l u_l}$.
Thus $\sigma$ carries the expanded word
to the word for $(t_l,gu_l)_l$ at every level $D$, since it
transports the complementary band projections.
Passing to
the limit gives
\[
 \sigma P^{(i)}(w)=P^{(i)}(gw).
\]
Apply $\sigma$ to \eqref{eq:recoverline} with source $i$
and compare with the identity for $gv$.
Both sides have
the common last summand $X_i$.
To cancel it, note that
$X_i$ pairs to zero with invariant flags by \eqref{eq:resind}.

Its opposite $T_{\{i\}}^-$ therefore has nonpositive pairing
with every invariant flag, hence zero invariant projection.
By \eqref{eq:resind} both signs pair to zero with the two
initial segment flags under comparison, which are supported off $i$.

The term $Z(Rp^ji)$ also splits under this grading by the
subgroup identities.
Translate back by $T_{\{i\}}^-$ and
cancel the remaining $Z(Rp^ji)$ by \eqref{eq:cancelprefix}
with loss zero.
This proves \eqref{eq:partialprefix}.
\end{proof}

\subsection{Polynomial tests from the diagonal action}\label{part:183}
The period bounds of Section~\ref{part:182} allow us to
extend a torus orbit on $K^\times$ to a polynomial test
on the projective line. The two opposite gradings determine
its values at zero and infinity.

Let $H,H^-$ be opposite flags of mean zero. If $y$ satisfies
the period bound for their grading, there is a test $\eta$
with $D(\eta)<\infty$ such that
\begin{align}
 \eta(t)&=\lim_D T_H(t)^{-1}y \quad(t\in K^\times),
 \label{eq:orbitfib}\\
 \eta(0)&=D_{H^-}y,\qquad \eta(\infty)=D_H y,
 \label{eq:orbitend}\\
 \ell_0(H,\eta)&=-[H^-,y],&
 \ell_\infty(H^-,\eta)&=-[H,y],\label{eq:orbitjet}\\
 D(\eta)&\le -[H^-,y]-[H,y].\label{eq:orbitcost}
\end{align}
In \eqref{eq:orbitend} the gradings are identified with their
bands using the opposite flag, with the limiting operation
understood in an ultrapower. We need this identity only when
the resulting flag can already be identified in the original
space.

\paragraph{Finite grading calculation.}
Use first a bounded integral grading $A$ with bands $E_i$,
$|i|\le R$, and opposite $A^-$ of weight $-i$.
Let
$\pi_i$ be the band projections.
To a step $B$ associate the
saturated step of polynomials $f$ for which every Laurent
coefficient of $\sum_i X^i\pi_i f$ lies in $B$.

Multiplication by a nonzero scalar polynomial is injective on
Laurent polynomials with coefficients in the quotient by $B$,
as one sees from the leading coefficient. Thus multiplication
and division preserve the condition, including division at
infinity, which merely decreases the degree bound. At a finite
$u\ne0$ every evaluation lies in $(\sum_i u^{-i}\pi_i)B$, and
\[
 f(X)=u^{-h}\sum_i X^{h-i}\pi_i b\quad(b\in B,\ h\ge R)
\]
realizes every value in that image.
In degree $<e$ its rank is
\[
 \sum_{h\in\Z}r\left(B\cap\bigoplus_{h-e<i\le h}E_i\right),
\]
since the coefficient at $h$ can use exactly those bands.

For $e>2R$ the two ends of the interval cut the support
separately. Summing the deficits relative to
$e\,r(B)$ gives
\[
 D_B=-[A,\one_B]-[A^-,\one_B].
\]
Indeed put $F(h)=r(B\cap\bigoplus_{i\le h}E_i)$ and
$G(h)=r(B\cap\bigoplus_{i>h}E_i)$. The changes in the
rank sum at the lower and upper ends are respectively
\[
 \begin{aligned}
 \sum_h(F(h)-\one_{h\ge0}r(B))
 &=-\sum_i i(F(i)-F(i-1))=[A^-,\one_B],\\
 \sum_h(G(h-e)-\one_{h<e}r(B))
 &=\sum_i i(G(i-1)-G(i))=[A,\one_B].
 \end{aligned}
\]
Here a jump at $i$ displaces the corresponding endpoint by
$i$ positions. The deficit is the negative of the total change.

At zero the constant coefficient in band $i$ is the
projection to that band of $B\cap\bigoplus_{l\le i}E_l$.
Thus the value is precisely the split grading by $A^-$.
For jets of length $m$, the part belonging to Laurent index
$h$ has rank $F(h)-F(h-m)$, since the coefficients in
bands $i\le h-m$ are discarded.

In $T_m(A)$ this entire
part has weight $h$, since the Taylor index is $h-i$.
Thus its weight law is the convolution of
$F(i)-F(i-1)$ with counting measure on $0,\dots,m-1$.
For $T_m(0)$ restriction to the jet has each weight
$0,\dots,m-1$ with mass $r(B)$ by the truncation formula.

Writing $b_i=F(i)-F(i-1)$, we obtain
\[
 \sum_h h\bigl(F(h)-F(h-m)\bigr)
 =\sum_i b_i\sum_{j=0}^{m-1}(i+j)
 =m\sum_i i b_i+\binom m2 r(B).
\]
The last term is the first moment for $T_m(0)$. The
difference divided by $m$ is $\sum_i i b_i=-[A^-,\one_B]$.
At infinity reverse the grading by replacing $X$ by $1/X$.
This proves the jet and degree formulas for a step.
They extend by summation to a finite flag, with the constant
bottom level included.
For that level the two endpoint
pairings are opposite and degree is zero.

\paragraph{Limits.}
Put $q=p^D$. At Frobenius level $D$ use the integral grading
$A$ of index $\lfloor qx\rfloor$ clipped to $[-R,R]$.
Write $\xi$ for the finite test so obtained from a finite
flag $y$ and $\eta_R=G_D\xi$. Its values at $t\ne0,\infty$
use $u=t^{1/q}$. By the level normalization,
\[
 \ell_0(A/q,\eta_R)=-[A^-/q,y],\qquad
 \ell_\infty(A^-/q,\eta_R)=-[A/q,y],\qquad
 D(\eta_R)\le-[A^-/q,y]-[A/q,y].
\]
Only the grading and the degree are divided by $q$, since
the weights of $y$ are unchanged.

Fix $D$. Let $\rho_R$ be the rank of the bands
$|\lfloor qx\rfloor|>R$. For $R'\ge R$ the two operators
agree on rank $1-\rho_R$. On any step $B$ the two images
therefore intersect in rank at least $r(B)-\rho_R$.
If $y$ has weights in $[-M,M]$, the step indicators have
distance at most $\sqrt{2\rho_R}$, so integration over the
levels and the cofinite distance formula give
\[
 d(\eta_R,\eta_{R'})\le 2M\sqrt{2\rho_R}\longrightarrow0 .
\]

For general $y$, write $\eta_b(y)$ for the test at clipping
radius $b$. The same formula gives
$d(\eta_b(y),\eta_b(y'))=d(y,y')$, hence
\[
 d(\eta_b(y),\eta_{b'}(y))
 \le 2d(y,y')+d(\eta_b(y'),\eta_{b'}(y')).
\]
First approximate $y$ by a bounded finite $y'$, then let
$b,b'\to\infty$.
Hence the limits exist,
the jet formulas pass by \eqref{eq:jetmixed} and the bound by lower semicontinuity.

As $D$ increases, the period bound compares the nonzero
finite values at levels $D'\ge D$ with loss $O(1/q)$,
uniformly in $t$.
The cofinite formula again gives a limit.
After unclipping, $A/q$ and $A^-/q$ differ from $H$ and
$H^-$ by at most $1/q$ in distance. This gives the two
jet identities and the degree bound by the same argument.

The formula at zero is the limit of the split gradings
for the partitions by $\lfloor qx\rfloor$, and similarly
at infinity.
To make the identification explicit, one may
choose clippings increasing so fast that the scaled grading
converges in distance and the finite tests tend to $\eta$.

In grading by the negative use the opposite half-open
intervals.
We give the endpoint argument also when there
are atoms at the cuts.
Write $H_*=H^-$ at zero and $H_*=H$
at infinity.
Let $A_j$ be the corresponding scaled finite
approximation, with the sign chosen so that $A_j\to H_*$.

For the grading $D_j$ on its bands, identified by the given
opposite, we have for fixed $t\ge0$
\[
 d(D_j y,D_j z)
 =d\big(D_j(y\boxplus tA_j),D_j(z\boxplus tA_j)\big)
 \le d(y\boxplus tH_*,z\boxplus tH_*)+2t\,d(A_j,H_*).
\]
Here $A_j$ is scalar on each band, so the equality uses
only translation on the graded pieces.
For the reverse
bound fix $j$.
Replace its finite chain of cuts by continuity
cuts of $H_*$ approaching each endpoint from the side
which assigns its mass to the prescribed band.

Each cut
converges in rank.
For finite $y,z$ the graded distances
therefore converge, by the intersection formula on each
subquotient, and for arbitrary flags use contraction and
approximation.
The fixed-chain bound in the proof of
\eqref{eq:grmetric} consequently gives
\[
 \inf_{t\ge0}d(y\boxplus tH_*,z\boxplus tH_*)\le d(D_jy,D_jz).
\]
Taking the limit in $j$ first in the upper bound and then
the infimum in $t$ identifies the endpoint grading. In
particular if $y\boxplus cH^-=z\boxplus cH^-$ for some
$c\ge0$ and $z$ splits under the grading, then $D_jz=z$
at zero, and the first inequality alone proves $\eta(0)=z$.

\subsection{The triangular test and its three contacts}\label{sec:trianglecontact}\label{part:184}
To prove \eqref{eq:localcontact}, we apply the orbit construction
of Section~\ref{part:183} to the Taylor basis. The successive
initial segments have lengths $n,n-1,\ldots,0$.

Take one family of degree $n$ on $n+1$ independent
coordinates of length $n$, reducing longer coordinates to
length $n$ if necessary. In Section~\ref{sec:polytest} take
\[
 \gamma(\mu)=\mu\one_U(\mu),\qquad k_U=\int_U\mu^2\frac{\dd\mu}{\mu}.
\]
Here $\kappa$ denotes the number of families. In the
single family the scalar $\int\gamma^2\dd\mu/\mu$ of the
cyclic pairing formula is now denoted by $k_U$.
In the coefficient module put
\[
 a_i(t)=\sum_{k=i}^n\binom ki t^{k-i}e_k,\quad
 a_i(\infty)=e_{n-i},\qquad
 C(t)=\mathop{\boxplus}_{i=0}^n L_{n-i}(a_i(t)).
\]
For integer $t$ this is precisely the test with function
$\gamma\one_{i+j<n}$ in the Taylor basis.
Over $S$ use the
same fixed order in computing the sum.
The Taylor matrix
is unit triangular and hence a product of elementary matrices
by elimination.

By \eqref{eq:linetorus} and the elementary
shear rule the flags in this basis, taken together, are
limits of common isometric images of the coordinate flags.
All flat sum identities in the original basis therefore
pass to this one.

By Lemma~\ref{res:intobserved} these values
are fixed over the given family, including when the family is
obtained by retaining only the first $n$ digits.

We need the congruence rule
\begin{equation}\label{eq:congruentC}
              C(t+h)=C(t)\qquad (h\in pS).
\end{equation}
The binomial identity
$\binom li\binom{l-i}{k-i}=\binom lk\binom ki$
gives
\[
 a_i(t+h)=a_i(t)+\sum_{k>i}\binom ki h^{k-i}a_k(t),
 \qquad \binom ki h^{k-i}\in p^{k-i}S .
\]
Elimination preserves this condition since
$p^{j-i}S\cdot p^{k-j}S\subseteq p^{k-i}S$ for $i<j<k$.
It suffices, before transport to the
basis at $t$, to shear $e_i$ by $p^{k-i}\langle u\rangle e_k$
and its negative, using the additive presentation of $S$.

For the integral shear $e_i\mapsto e_i\pm p^{k-i}e_k$,
the module $N=\sum_l Rp^l e_l$ is unchanged, since
$p^i e_i\mapsto p^i e_i\pm p^k e_k$. Hence the shear fixes
$C(0)=Z(N)$ by independence of the Smith basis.
Conjugate by $T_{e_k}(u)$, which fixes each initial segment
at zero. For $u\ne0$ the resulting operator still fixes
$C(0)$ and acts on the coefficients by the required shear
up to $\sim$ by \eqref{eq:linetorus}. The case $u=0$ is trivial.
Taking the limit for the finite product and then transporting
both sides by the same Taylor matrix at $t$ proves
\eqref{eq:congruentC}.

Write $V=\boxplus_i X_{e_i}$ and put
\[
 B(t)=\mathop{\boxplus}_i(n-i)X_{a_i(t)},\qquad
 H^-= \mathop{\boxplus}_i i X_{e_i},\quad H=(H^-)^{\rm opp},
 \quad H\boxplus nV=B(0),\quad H^-=B(\infty).
\]
Here $t$ in $B(t)$ is integral or infinity and the opposite
is taken in the signed coordinate grading.
Apply \eqref{eq:orbitfib}--\eqref{eq:orbitcost} with
$y=C(1)$. Indeed in the integral Taylor basis
\[
 C(1)=Z\Big(\sum_{i=0}^n Rp^i a_i(1)\Big),\qquad
 H=H\big(({-i})_{0\le i\le n}\big)
\]
in the notation of Proposition~\ref{res:intperiod}.
Thus \eqref{eq:allperiod} applies, and the coordinate
gradings have mean zero.

For nonzero finite $s$ the fiber is
$C(\langle s\rangle)$.
Indeed the inverse torus of $H$
acts up to $\sim$ as the product of $T_{e_k}(s^k)$, and
in the $i$th column this gives
$\langle s\rangle^i a_i(\langle s\rangle)$.
The leading symbol does not affect its initial segment.

We check both endpoint values. In the basis $a_i(1)$ the
flag $H^-$ still has weights $i$ through all digits,
since a coordinate may be sheared by those of higher weight.
Moreover
\[
 C(1)\boxplus H^-=C(0)\boxplus H^-.
\]
On $\{\gamma>0\}$ the combined functions divided by
$\gamma$ are $i+\one_{j<n-i}$, and elsewhere all functions
vanish. Every entry in coordinate $i+1$ is therefore at
least every entry in coordinate $i$. At each common height
the initial lengths are nondecreasing with $i$, so every
elementary addition of a higher coordinate to a lower one
preserves the sum by \eqref{eq:carry}. Summing the slices
gives the identity.

Passing to the grading by $H^-$ adds the same weight
on each graded summand on both sides. Cancelling it gives
$D_{H^-}C(1)=D_{H^-}C(0)=C(0)$, since $C(0)$ is split.
This proves $\eta(0)=C(0)$ by \eqref{eq:orbitend}.

Write $P(1+Z)=\sum_{j=0}^n b_j Z^j$. Under reversal the
$i$th Taylor coefficient becomes
\[
 [Z^i](1+Z)^n P((1+Z)^{-1})
 =\sum_{j=0}^i(-1)^j\binom{n-j}{i-j} b_j .
\]
The diagonal coefficients are units, and earlier jets
have at least as many initial digits as later ones.
Thus reversal fixes $C(1)$ by \eqref{eq:carry}.

Reversal sends
$H^-$ to $H\boxplus nV$.
Cancel the translation by $nV$
in its parallel set to obtain
$C(1)\boxplus H=C(\infty)\boxplus H$.
Thus $\eta(\infty)=C(\infty)$.

For an integer $v$ let $\tau_v(s)=s-\bar v$ and let $g_v$
be the integral change $e_i\mapsto a_i(v)$. Its action on
coefficients commutes with taking jets and preserves rank.
For $s\notin\{0,\bar v,\infty\}$ the Taylor composition law gives
\[
 (g_v\tau_v^*\eta)(s)=C(v+\langle s-\bar v\rangle)
                     =C(\langle s\rangle)=\eta(s),
\]
since the two arguments of $C$ agree modulo $pS$.
The cofinite distance formula gives $g_v\tau_v^*\eta=\eta$.
Evaluating at $\bar v$ and applying \eqref{eq:substjet} with
multiplicity one gives
\[
 \eta(\bar v)=C(v),\qquad
 \ell_{\bar v}(B(v),\eta)=\ell_0(B(0),\eta).
\]
Also $[\underline{B(v)},\eta]=[\underline{B(0)},\eta]$
by the isometry and constant identities of
Proposition~\ref{res:intpull}.

Put $A=\sum_i(n-i)^2$, $A'=\sum_i i(n-i)$. We have
\[
 [H^-,C(1)]=A' k_U,\qquad [B(0),C(1)]=A' k_U,
 \qquad [V,C(1)]=\binom{n+1}2 k_U .
\]
The first and third formulas follow in the Taylor basis
at $1$.
For the second, the two decreasing flags of initial
jets at $0,1$ are opposite as flags of free summands over $R$.
Indeed any $i$ initial jets at zero and $n+1-i$ at one are
a basis by the Chinese remainder theorem for $X^i,(X-1)^{n+1-i}$.

For each $i=0,\ldots,n$ intersect the first $i+1$ directions
at zero with the first $n+1-i$ at one.
The intersection
projects isomorphically onto the last successive quotient
on either side by the complementary basis assertion.

Generators of these intersections give a simultaneous
basis in reverse orders.
Earlier jets may be added to later
jets by \eqref{eq:carry}.
In this basis the weights for $B(0)$ are $n-i$ and
the initial lengths for $C(1)$ are $i$.
Thus \eqref{eq:digitpair} gives $\sum_i(n-i)i k_U=A' k_U$.
Since $C(1)=Z(N)$ for a submodule of the full block, it
lies in the parallel set of $V,V^-$, as does $H$. Translation
along this line therefore gives, using $H\boxplus nV=B(0)$,
\[
 [H,C(1)]=[B(0),C(1)]-n[V,C(1)]
 =\left(A'-n\binom{n+1}2\right)k_U=-A k_U .
\]
In particular
\begin{align}
 D(\eta)&\le (A-A')k_U=B_n k_U,\label{eq:trianglecost}\\
 \ell_v(B(v),\eta)&\ge A k_U,\qquad
 [\underline{B(v)},\eta]=A' k_U .\label{eq:trianglejet}
\end{align}
For $v=0$ add $nV$ in \eqref{eq:orbitjet} by
\eqref{eq:jetincrement}. For infinity use the other jet
identity directly. The constant pairings at these two points
follow by taking the cofinite limit in \eqref{eq:orbitfib},
since the torus preserves both coordinate flags $B(0)$
and $B(\infty)$. It also fixes $V$. All finite centers
follow by translation.

\paragraph{Converting to the unweighted triangle.}
Use $U$ from Section~\ref{sec:pairflags}, initially restricted
to $[l,h]$ with $h/l\le1+\epsilon'$.
The inputs at the three
points are the sums over all families of the full length $n$
Taylor functions $(n-i)Lb_v\one_{\mathcal J}$, with
$U\subset\mathcal J\subset(1,p)$.

Let $W_*$ be their
interpolant.
The change of parameter $t\mapsto-2/t$ takes
$0,1,2,\infty$ to $\infty,-2,-1,0$, respectively.
Thus
we use the indicated Taylor points as nodes and evaluate
at zero.

Test with $f^*\eta$ for a single family. Put
$t_v=\min(Lb_v/h,e'_v)$, $r_v=Lb_v/h-t_v$.
When $t_v>0$ the multiplicity $m$ at $v$ is at least
$t_v$ and $f(v)=v$. By \eqref{eq:substjet} of Proposition~\ref{res:intpull} and concavity
in the datum,
\[
 \ell_v(t_v B(v),f^*\eta)\ge
 (t_v/m)\ell_v(m B(v),f^*\eta)\ge t_v A k_U.
\]
For $t_v=0$ the same lower bound is zero.
Add $r_v B(v)$
by \eqref{eq:jetincrement}, increasing the pairing by at least $r_v A'k_U$
since pullback fixes constant tests and preserves pairings.
The remaining function on this family has common scalar
factor $\rho=Lb_v(\one_{\mathcal J}-\gamma/h)\ge0$.

Its constant pairing is nonnegative, as are those for
the other families.
For this family use the expression centered at $v$ when
$v$ is finite and the original expression at infinity.
The diagonal operators in \eqref{eq:orbitfib} preserve the
remaining function in this basis.

Indeed, on each coordinate let $X=G_n(\gamma)$ and
$Y=G_n(\rho)$. With $U_i^-$ the full opposite on that
coordinate, $X^-=G_n(\lambda-\gamma)\boxplus\lambda U_i^-$
for $\lambda\ge\|\gamma\|_\infty$. By \eqref{eq:digitpair}
and translation along the full line,
\[
 [Y,X^-]=n\int\rho(\lambda-\gamma)\frac{\dd\mu}{\mu}
             -\lambda n\int\rho\frac{\dd\mu}{\mu}
         =-[Y,X].
\]
Thus $Y$ splits under this coordinate grading. On different
coordinates the same conclusion follows from independence
and the mixed pairing formulas. The torus consequently fixes
the remaining sum. Its pairing can be computed against the
integral Taylor flag before the torus acts, and is nonnegative
by \eqref{eq:fixedpos}.

For other families
use \eqref{eq:resind}, since the general test values are
supported on the given family.
These comparisons pass to the
cofinite limit and are unchanged by pullback.
Thus adding the remaining terms by
\eqref{eq:jetincrement} cannot decrease the estimate.

Write $\xi=f^*\eta$. Evaluation preserves norms and contracts
distance, so $[W_*(0),\xi(0)]\ge[W_*,\xi]$. Using
$\xi(0)=C(f(0))$ and dividing \eqref{variational} by $h$
after applying \eqref{eq:substd} gives
\[
 [W_*(0),C(f(0))/h]\ge
 \frac{k_U}{h}\left(\sum_v(A t_v+A'r_v)-\delta B_n\right).
\]
Here a finite value of $f(0)$ is represented by any integer
lift.
Subdivide the original set by intervals of ratio at
most $1+\epsilon'$.
For its fixed $f$ the tests at $f(0)$
on the left add in one Taylor basis by \eqref{eq:digitpair}.

On each piece $\mu/h\in[(1+\epsilon')^{-1},1]$, so their
functions converge in $L^2$ to $\one_U\one_{i+j<n}$ as
$\epsilon'\downarrow0$. The integrand on that piece with
respect to $\dd\mu/\mu$ is
\[
 \frac{\mu^2}{h^2}
 \left(
 \sum_v\big(A\min(Lb_v,e'_v h)+A'(Lb_v-e'_v h)_+\big)
 -\delta B_n h\right).
\]
It is uniformly bounded for $1\le\mu\le h\le p$, and tends
to $\sum_v(Au_v+A'z_v)-\delta B_n\mu$. Dominated convergence
and superadditivity of the pairing, first over the pieces and
then over the independent families, prove \eqref{eq:localcontact}.

\section{Differentiation and Taylor estimates}\label{split:taylor}
We use the contacts of Section~\ref{sec:trianglecontact} to compare
differentiated polynomial families. We treat Taylor flags of unequal
lengths in Section~\ref{sec:unequaljet} and apply the resulting
estimates to the real layers in Section~\ref{sec:foldlocal}.

\subsection{A contact inequality for differentiated polynomials}
\label{sec:derivcontact}\label{part:185}
We adapt the triangular test of Section~\ref{sec:trianglecontact}
to the $k$th derivative. The degree falls from $r$ to $m=r-k$,
and the term $kV(f)$ at infinity changes the weight on each
diagonal $i+j=s$.

\begin{proposition}[Contact for differentiated Taylor data]
Consider\label{res:intderiv} a single family of $m+1$ coefficients over $\Z/p^h\Z$.
Assume
\[
 m,k\in\Z_{\ge0},\quad r=m+k\le h,\quad p>\max(5,r),\quad
 \varpi>0 .
\]
For measurable $\mathcal J\subset[3\varpi,4\varpi]\cap(1,p)$
put $f=\one_{\mathcal J}$. Use $B_v,V$ of
Section~\ref{sec:higheval} in degree $m$. Let $W_{m,k}$ be
the value at zero divided by $\varpi$ for the data
\[
 3\varpi B_{-1}(f),\quad 3\varpi B_{-2}(f),\quad
 4\varpi\big(B_\infty(f)\boxplus k V(f)\big)
\]
at the respective Taylor points. In coefficient order at zero set
\[
 a_s=\big(5r-k+(m-s)_+\big)\one_{s<h},\qquad
 A_{ij}(\mu)=a_{i+j} f(\mu).
\]

For the vector $E$ of independent uniform coefficients we claim
\begin{equation}\label{eq:derivcontact}
 [W_{m,k}(E),Z(A,E)]\ge\|Z(A,E)\|^2 .
\end{equation}
\end{proposition}
\begin{proof}
If $h=0$ both sides vanish. For $h\ge1$ first take a test of depth
$1\le l\le h$ on
$U\subset\mathcal J\cap[b,c]$, where $3\varpi\le b\le c\le4\varpi$.
Write $\gamma(\mu)=\mu\one_U(\mu)$,
$k_U=\int_U\mu^2\,\dd\mu/\mu$, $B(v)=B_v(\gamma)$
and $V_\gamma=V(\gamma)$. In the triangular construction of
Section~\ref{sec:trianglecontact} replace $C(t)$ by
\[
 C_l(t)=\mathop{\boxplus}_{i=0}^m L_{d_i}(a_i(t)),
 \qquad d_i=(l-i)_+ ,
\]
using length $h$ throughout and the Taylor basis of degree $m$.
Here $L_0=0$ and $L_d$ uses $\gamma$ on the first $d$ digits.
The congruence calculation now uses the submodule
\[
 N_l=\sum_{i=0}^m R p^{h-d_i}e_i,\qquad R=\Z/p^h\Z .
\]
For $i<j$ one has $d_i-d_j\le j-i$, hence
$h-d_i+j-i\ge h-d_j$. Thus the shear of $e_i$ by
$\pm p^{j-i}e_j$ preserves $N_l$. The same conjugation by
$T_{e_j}$ as in \eqref{eq:congruentC} proves the congruence
for $C_l$, also when $d_j=0$.

Use $H^-=\boxplus_i iX_{e_i}$ and its opposite $H$, so
$H\boxplus mV_\gamma=B(0)$. In the endpoint calculation
the weights after adding $H^-$ are $i+\one_{j<d_i}$ in units
of $\gamma$, each at most the smallest possible weight
$i+1$ in the next coordinate. The triangular change at one
therefore gives $\eta_l(0)=C_l(0)$ by \eqref{eq:orbitend}.
Reversal preserves $C_l(1)$ since the $d_i$ decrease, giving
$\eta_l(\infty)=C_l(\infty)$ by the same calculation with $H$.
Put
\[
 A_l=\sum_i(m-i)d_i,\qquad A'_l=\sum_i i d_i,\qquad
 D_l=\sum_i d_i,\qquad A_l+A'_l=mD_l .
\]
In the Taylor basis at one the pairings of $C_l(1)$ with
$H^-$ and $V_\gamma$ are $A'_lk_U$ and $D_lk_U$.
In the common basis for the two opposite Taylor filtrations
at zero and one,
\[
 [B(0),C_l(1)]=k_U\sum_{i=0}^m(m-i)d_{m-i}=A'_lk_U,
 \qquad [H,C_l(1)]=-A_lk_U .
\]
Thus \eqref{eq:orbitcost} gives $D(\eta_l)\le(A_l-A'_l)k_U$.
By \eqref{eq:orbitjet} the jet pairing at infinity is
$A_lk_U$, and that at zero with $B(0)$ is at least
$(-A'_l+mD_l)k_U=A_lk_U$ by \eqref{eq:jetincrement}.
The constant pairings with $B(0),B(\infty),V_\gamma$
are $A'_lk_U,A'_lk_U,D_lk_U$ by \eqref{eq:orbitfib}.
Translation as in Section~\ref{sec:trianglecontact} gives the
finite-point bounds at $-1,-2$. When $m=0$ take the constant
test $C_l(0)$, for which $A_l=A'_l=0$ and $D_l=l$.

Use the identity map for the test parameter.
At each finite
node use $3\varpi/c$ times the jet estimate by concavity.
At infinity take the full jet and add
$(4\varpi/c-1)B(\infty)$ and $(4k\varpi/c)V_\gamma$
by \eqref{eq:jetincrement}. The residual terms are
\[
 3\varpi B_v(f-\gamma/c)\quad(v=-1,-2),\qquad
 4\varpi\big(B_\infty(f-\gamma/c)\boxplus kV(f-\gamma/c)\big).
\]
Since $0\le\gamma/c\le f$, their constant pairings are
nonnegative by \eqref{eq:fixedpos} and the argument for
\eqref{eq:localcontact} in the corresponding Taylor basis.
Write $\Phi$ for the functional
of the three displayed data before normalization. As
$3\varpi/c\le1\le4\varpi/c$, the estimates give
\[
 \begin{aligned}
 \Phi(\eta_l)
 &\ge k_U\left(
 \frac{6\varpi}{c}A_l+A_l+
 \left(\frac{4\varpi}{c}-1\right)A'_l+
 \frac{4k\varpi}{c}D_l-(A_l-A'_l)\right)\\
 &=\frac{\varpi k_U}{c}(6A_l+4A'_l+4kD_l).
 \end{aligned}
\]
Apply \eqref{variational}, evaluate at zero and divide by
$\varpi c$. Evaluation preserves norms and contracts distances, so
\[
 [W_{m,k},C_l(0)/c]\ \ge\
 \frac{k_U}{c^2}(6A_l+4A'_l+4kD_l).
\]
At fixed $p,h,m,l$ partition $\mathcal J$ into finitely many
pieces $U\subset[b,c]$ with $c/b\le1+\delta$. Put
$M_{\mathcal J}=\int_{\mathcal J}\dd\mu/\mu$.
Since $0\le1-\mu/c\le\delta$ on each piece,
\[
 0\le M_{\mathcal J}-\sum_U k_U/c^2\le2\delta M_{\mathcal J},
 \qquad
 \sum_U\int_U D_l(1-\mu/c)^2\,\frac{\dd\mu}{\mu}
 \le D_l\delta^2 M_{\mathcal J}.
\]
Add by superadditivity and let $\delta\downarrow0$.
By \eqref{eq:digitpair} the summed test converges in distance
to the array $f(\mu)\one_{i+j<l}$ at zero.

For a fixed pair $(i,j)$ with $s=i+j$ the depth-$l$ test
contains this entry precisely for $s<l$. Thus
\[
 \sum_{l=1}^h(a_{l-1}-a_l)\one_{s<l}=a_s
\]
since $a_s=0$ for $s\ge h$. All these tests at zero belong
to the same coefficient grading, so their sum with these
nonnegative multipliers is $Z(A,E)$.
Superadditivity gives the lower bound
\[
 \int_{\mathcal J}\sum_{s=0}^{h-1} a_s
 \sum_{i=0}^{\min(m,s)}(6m-2i+4k)\,\frac{\dd\mu}{\mu}.
\]
For $0\le s<h$ put $u=\min(m,s)$. The diagonal $i+j=s$
has $u+1$ entries, and $5r-k+(m-s)_+=6m+4k-u$ gives
\[
 \sum_{i=0}^u(6m-2i+4k)=(u+1)(6m-u+4k)=(u+1)a_s .
\]
The lower bound is therefore $\|Z(A,E)\|^2$ by
\eqref{eq:digitpair}, proving \eqref{eq:derivcontact}.
\end{proof}

\subsection{Reversing a comparison at equality in the pairing}
\label{sec:reverse}\label{part:186}
We use the pairing bound of Section~\ref{sec:derivcontact}
to reverse a comparison of digit arrays. The first lemma
keeps track of both errors, the defect $\delta$ in the
original comparison and the shortfall $e$ in the pairing.

\begin{lemma}[Reversing a comparison by a pairing bound]
For\label{res:intreverse} independent uniform vectors over $\Z/p^h\Z$ use $\preceq$
for translation by addition in this group. Write $P,M$ for
the observations of two decreasing digit arrays $a\le b$,
$N=\|P\|$, $J=[M,P]$ on the same argument. Suppose $w$
is equivariant and fixed over its argument. Then
\begin{equation}\label{eq:reverse}
 w\preceq_\delta M,\quad [w,P]\ge J-e
 \quad\Longrightarrow\quad P\preceq_{\sqrt{2e+4\delta N}} w .
\end{equation}
Here $\delta,e\ge0$.
\end{lemma}
\begin{proof}
We prove the
assertion on an extension by independent uniforms, which
preserves all distances.

Take independent $B,T,R$, and put
$B'=B+T$, $B_0=B-R$, $T_0=T+R$.
Both $(B_0,T_0,R)$ and $(B,T_0,R)$ are independent uniform
triples by translation at fixed $R$. Set $S=P(B)\boxplus w(T)$.
The first two coordinates contribute $N^2+[w,P]$ by the
product metric, while $M(R)$ pairs to zero with their sum.
Thus superadditivity gives
\[
 [(P(B_0)\boxplus w(T_0))\boxplus M(R),
             P(B_0)\boxplus P(T_0)]\ge N^2+J-e .
\]
Use $P\preceq M$ to replace $B_0$ by $B$, then
$w\preceq_\delta M$ to replace $T_0$ by $T$, in the first
argument. In the first step $T_0$ is independent of $(B_0,R)$,
and in the second $B$ is independent of $(T,R)$.
For the first regrouping in \eqref{eq:disjointassoc} use the
cone generated by $P(B_0),M(R)$, and after the shear use
$P(B),M(R)$. Both cones have zero invariant projection by
independence. In the second step the ray generated by $P(B)$
has this property.
In the second argument use $P\preceq P$ and $B_0+T_0=B'$.
Its norm is $\sqrt2 N$, so the loss in the pairing is at
most $\sqrt2\delta N\le2\delta N$. Thus
\[
 [S\boxplus M(R),P(B')\boxplus P(T_0)]\ge N^2+J-e-2\delta N .
\]
This pairing can only increase on replacing $T_0$ by $R$.
Indeed add $G=K U(B,T)$ to the second argument, where
$K\ge\sup a$.
Indeed $B'$ is independent of $(T,R)$ and
$G=KU(B')\boxplus KU(T)$. Hence $P\preceq KU$ gives
\[
 \begin{aligned}
 &(P(B')\boxplus P(T_0))\boxplus G\\
 &\quad=(P(B')\boxplus KU(B'))\boxplus(P(T+R)\boxplus KU(T))\\
 &\quad=(P(B')\boxplus P(R))\boxplus G .
 \end{aligned}
\]
Put $Q=S\boxplus M(R)$. Both $Q$ and $P(B')\boxplus P(R)$
are parallel to the full line on $(B,T)$ by
Lemma~\ref{res:sabsFull} and independence. Therefore
\[
 \begin{aligned}
 [Q,P(B')\boxplus P(T_0)]+[Q,G]
 &\le [Q,(P(B')\boxplus P(R))\boxplus G]\\
 &=[Q,P(B')\boxplus P(R)]+[Q,G].
 \end{aligned}
\]
The last pairing without $G$ is $[S,P(B')]+J$ by the
product rule with the digit cone on $R$. Since
$[S,w(T)]=\|w\|^2$, superadditivity gives
\[
 [S,P(B')\boxplus w(T)]\ge N^2-e-2\delta N+\|w\|^2 .
\]
Both squared norms equal $N^2+\|w\|^2$. Hence
\[
 d(S,P(B')\boxplus w(T))^2\le2e+4\delta N,
\]
which is \eqref{eq:reverse}.
\end{proof}

\paragraph{Combining two comparisons.}
We combine two comparisons by splitting the arrays at a common level.

\begin{lemma}[Comparison with a maximum of arrays]
With\label{res:intmaximum} $w$ as in Lemma~\ref{res:intreverse}, let $X,Y$
be observations with decreasing arrays $0\le x,y\le K$. Suppose
there is a nonnegative measurable cut level $c$ depending on the
coordinate and function parameter but independent of the digit, such that
\[
 e_1=(x-c)_+\ge e_2=(y-c)_+,\qquad
 f_1=\min(x,c)\le f_2=\min(y,c).
\]
Let $P_\vee,P_\wedge$ be the observations with arrays
$\max(x,y)=e_1+f_2$ and $\min(x,y)=e_2+f_1$, respectively.
Then
\begin{equation}\label{eq:reversemax}
 X\preceq_\alpha w,\quad Y\preceq_\beta w
 \quad\Longrightarrow\quad P_\vee\preceq_{\alpha+\beta} w .
\end{equation}
\end{lemma}
\begin{proof}
For independent $A,D$ put $B=A-D$, $G=KU(D)$. Then
\begin{equation}\label{eq:maxsplit}
 (X(A)\boxplus Y(B))\boxplus 2G
 =P_\vee(A)\boxplus(P_\wedge(D)\boxplus 2G).
\end{equation}

To see this write $E_i,F_i$ for the observations of $e_i,f_i$.
Split the original sum on the independent factors $A,B$
into the sum of its upper and lower parts. By the two orders
and invariance under change of sign these are
\[
 u=E_1(A)\boxplus E_2(D),\qquad v=F_1(D)\boxplus F_2(B).
\]
In fact $E_2\preceq E_1$ replaces $B$ by $A-B=D$
in the upper sum, and $F_1\preceq F_2$ replaces $A$ by
$A-B=D$ in the lower sum. Put $v'=F_1(D)\boxplus F_2(A)$.
Since $f_2\le f_1+K$ and
$F_1(D)\boxplus G$ realizes this array, $B+D=A$ gives
\[
 v\boxplus G=F_2(B)\boxplus(F_1(D)\boxplus G)
 =F_2(A)\boxplus(F_1(D)\boxplus G)=v'\boxplus G .
\]
Also $\|v\|=\|v'\|$ and $[u,v]=[u,v']$ since in either
calculation the latter is the integral sum of
$e_1 f_1+e_2 f_2=e_1 f_2+e_2 f_1$.

Indeed wherever
$e_1>e_2$ we have $f_1=f_2=c$.
Thus $d(u,v)=d(u,v')$.
In the common digit cone on $(A,D)$ we have
$d(u\boxplus G,v'\boxplus G)=d(u,v')$. Thus the contraction
$z\mapsto z\boxplus G$ preserves the distance from $u$ to
$v$ and carries their midpoint to the midpoint of
$u\boxplus G,v'\boxplus G$. Doubling yields
\[
 (u\boxplus v)\boxplus 2G=(u\boxplus v')\boxplus 2G .
\]
In the right hand sum the two arrays on $A,D$ are
$e_1+f_2=x\vee y$ and $e_2+f_1=x\wedge y$ before adding
$2G$. This proves \eqref{eq:maxsplit}.

Now take a third independent $T$.
With $w(T)$ retained,
change first $X(A)$ to $X(A+T)$ and then $Y(B)$ to $Y(B+T)$.
In the first step $B$ is independent of $(A,T)$ and in the
second $A+T$ is independent of $(B,T)$.

The total term is
at most $\alpha+\beta$.
Add $2G$ by contraction.
At both
endpoints $T$ is independent of the displayed pair and its
difference.
Here is the regrouping needed to apply
\eqref{eq:maxsplit} when $w$ may have nonzero invariant
projection.

At either endpoint denote the pair by $A',B'$
and put $Z=X(A')\boxplus Y(B')$, $Z'=2G$, $W=w(T)$.
Each of $Z,Z',Z\boxplus Z'$ has zero invariant projection,
the last by \eqref{eq:maxsplit} in the independent coordinates
$A',D$.

Hence all three pair to zero with $W$ by
\eqref{eq:resind}.
By \eqref{eq:flatold} translation by $W$
preserves the distance between $Z,Z'$ and therefore their
midpoint $m$.
The midpoint of $Z\boxplus W,Z'$ lies within
$\|W\|/2$ of both $m$ and $m\boxplus W$ by contraction of
midpoints.
These points have distance $\|W\|$, so uniqueness
of their midpoint gives
\[
 (Z\boxplus W)\boxplus Z'=(Z\boxplus Z')\boxplus W .
\]

Now apply \eqref{eq:maxsplit} and regroup over $A',D,T$.
The common summand $P_\wedge(D)\boxplus 2G$ is on
a block independent of $(A,T)$ and drops out of the distance.
This proves \eqref{eq:reversemax}.
\end{proof}

\paragraph{Two Taylor families at an auxiliary prime.}
Here is the comparison under evaluation that we will use for
the derivative. It concerns a prescribed pair of families.
Use the scales of Section~\ref{sec:taylorlarge} with the
additional lower bound on the mass of \eqref{eq:approxproj},
\[
 \Lambda\ge G^{20000}.
\]
This is a fixed power condition in Section~\ref{sec:primes}.
One first bounds the individual realizations by a fixed power
$G$ of $\beta T'$, then includes the exponent of $G^{20000}$
among those used in choosing $c'$.

\begin{lemma}[Evaluation on two independent Taylor families]
Under\label{res:intfamilies} the preceding scale and prime mass conditions, take
Taylor data $x_v(E),y_v(F)$ at the three nodes on independent
uniform residue vectors $E,F$. The degrees may differ. For
each family assume
\[
 \text{degree}\le n,\qquad\text{depth}\le n,\qquad
 \text{factors}\le10n\varpi .
\]
Each family has one term per Taylor coefficient at each node,
with nonnegative scalar factor, combining multiples on the
same ray as at infinity in $W_{m,k}$. Fix the two degrees, depths,
scalar factors and mesh functions before choosing the prime.
Use the functions of
Section~\ref{sec:derivcontact} supported in $\mathcal J$,
allowing the truncations $\one_{j<g(\mu)}$ below.
Use the coordinate $t=-2/X$ on the interpolation line, so that
\[
 (\infty,-2,-1;0)\longmapsto(0,1,2;\infty).
\]
Here the last point is the evaluation point. Its change of
coordinate and the three local parameter changes are invertible
over $\Q$ and modulo every prime under consideration. Only
the interpolation points change, leaving the Taylor data attached
to each point unchanged. Let $\mathcal L$ denote evaluation
at infinity in this coordinate, followed by division by $\varpi$
and centering.

For $X=\mathcal L(x)$ and $Y=\mathcal L(y)$ we have
outside a set of weight $\le T^{-6}$
\begin{equation}\label{eq:pairresidue}
 \begin{split}
 d\big(\mathcal L((x_v\boxplus y_v)_v),X\boxplus Y\big)&\le T^{-6},\\
              \|\Pi X\|,\ \|\Pi Y\|&\le T^{-6}.
 \end{split}
\end{equation}
The same set works for every independent uniform pair of the
given sizes. Here
$\Pi$ denotes projection onto the invariant cone in the
residue model.
\end{lemma}
\begin{proof}
For each prime all placements of the prescribed independent
uniforms are conjugate. Indeed, on a common refinement each
joint value has the same number of preimages in both placements.
A permutation matching these fibres commutes with interpolation
and centering. It carries the invariant cone onto itself and
therefore commutes with its metric projection. It suffices
to prove both bounds for one placement per prime.

Choose two independent rational boxes on
separated sides and use the integral node approximants
$z_v,z'_v$ of Section~\ref{sec:taylorlarge}.
The supports of
the approximants can be kept disjoint.

Move the extra coordinates
of the first list away from the second box by a permutation
off the first box, then move the extra coordinates of the second
list off the enlarged first support.
The global errors to the
equivariant flags are unchanged.

For the reduction comparison
one can use the full periods couplings in the moved coordinates,
since their exceptional sets apply to all compatible residues.
In detail, move the coupled residue coordinates along with
each approximant.

Use disjoint auxiliary coordinates for the two couplings,
each disjoint from the other list. Each transport fixes
its own box, so the two residue vectors remain independent.

By the estimates preceding \eqref{eq:btaylor}, each input
has radius $\le G^4$ and height $\le G^6$. Its reduction is
within $\varpi T^{-12}$ of the prescribed datum outside
weight $T^{-10}$.

We spell out the exceptional weight, since the coarser bound
$1/10$ given for the three approximations in
Section~\ref{sec:taylorlarge} would not suffice here.
For a truncated function use \eqref{eq:scalarname} separately
on each side, with array $\one_{j<g(\mu)}$. For a family of
degree $m$ and depth $h$ use the residue vector obtained by the
full periods coupling on the original coefficients. At a finite
Taylor point $v=-2,-1$, the probability of a mismatch at index
$i$ is at most
\[
 (m+1)Y_{\rm sc}^h/\min_j Q_j+
 Q_i^{-1}\sum_{j>i}\binom ji 3^{j-i}Q_j\le\tau .
\]
Indeed the first term bounds the probability of any redraw.
Conditional on the higher coefficients the shift of the uniform
$i$th coefficient has absolute value at most the numerator of
the second term. At infinity only reversal is needed.
Each finite Taylor change is unitriangular in the residue
ring, and reversal is a permutation. Thus the transformed
vectors are individually uniform. The same original coupling
works for all three bases, including for $m=0$, when the
sum over $j>i$ is empty. For a scalar factor
$\varpi b$, $0\le b\le10n$, write
\[
 b=\lfloor b\rfloor+\{b\}.
\]
Before multiplication by $\varpi$, use $\lfloor b\rfloor$
copies of the flag and one copy scaled by $\{b\}$, omitting
zero terms. The copies are on the same ray, so their sum is
exact. Scaling the last copy cannot increase the approximation
error, radius or height. The six lists thus require at most
$6(n+1)(10n+1)<T$ terms for $T$ a sufficiently large power
of $\Theta$.

For each prescribed coefficient take the rational approximant
to the realization in \eqref{eq:scalarname}. By contraction
under reduction its local error is $\le 2e$ outside weight $e$.
The scalar exceptions have total weight at most $Te$.
For each term apply \eqref{rounding} at spacing $T^{-50}$
before summation. Its radius is now at most $G+2T^{-50}$,
its height at most $G$, and the steps remain words over $\Q$.
There are fewer than $T$ terms, hence the radius of each
partial sum is at most $r_*=2TG$. By \eqref{eq:arithbox}
its height is at most
\[
 TG+96Tr_*\log(2r_*T^{50})\le G^3.
\]
By the squared distance bound following \eqref{eq:arithbox},
the weight for a distance error exceeding $T^{-40}$ is at most
\[
 \frac{8d r_* T^{80}}{\Lambda}
   \big(2G^3+96r_*\log(2r_* T^{50})\big)
 \le \frac{G^8}{\Lambda}.
\]
Here $d\le G$ and $G\ge\varpi T^{100}\ge T^{130}$.
There are fewer than $T$ additions. Retain the same order of
addition in the rational and residue models. Contraction in
each argument adds the two incoming errors and the reduction
of the sum contributes at most $T^{-40}$ more. Thus at each
remaining prime the accumulated error before multiplication
by $\varpi$ is at most
\[
  10T(e+T^{-50}+T^{-40})\le T^{-35}.
\]
Here $e\le T^{-100}$ and $\Lambda\ge G^{20000}$.
With $\omega$ denoting total exceptional weight, the union
over all six lists satisfies
\[
 \omega_{\rm in}\le Te+TG^8/\Lambda\le T^{-10}.
\]
Center each sum, multiply by $\varpi$ and use \eqref{rounding}
at spacing one. Its height is at most $\varpi G^3\le G^6$
and its radius at most $2\varpi r_*+2\le G^4$.
The final rounding contributes at most $2/\varpi$ in normalized
distance. Thus $T^{-35}+2/\varpi\le T^{-12}$ on the same set
for all six inputs. No union over placements
of the two vectors is needed.

For each integral node sum $C=z_v\boxplus z'_v$, use
\eqref{eq:arithbox} over $\Q$ with $R=G^4$, $\delta=1$.
With $E_P$ the defect there we obtain
\[
 \operatorname{ht}(C)+\sum_P E_P\log P
 \le 2G^6+96G^4\log(2G^4)\le G^7 .
\]
Consequently
\[
 \sum_P\omega_P d(\bar C_P,\bar z_{v,P}\boxplus\bar z'_{v,P})^2
 \le 8G^4\sum_P\omega_P E_P\le 8G^{11}/\Lambda.
\]
The distance is at most one off weight $8G^{11}/\Lambda$.
For evaluation use the further chart $s=6/(t-3)$, sending
$(0,1,2;\infty)$ to $(-2,-3,-6;0)$ with determinant a unit
for $P\ge7$. Apply \eqref{eq:evdefect} and \eqref{eq:evweighted}
to each individual list and to the list of sums. An integral
radius $b_*=2\lfloor G^4\rfloor$ suffices at every node, so
we may use $n_0=3b_*\le6G^4$.

For each list let $d_P$ denote the unscaled distance between
the reduction of its evaluation and the evaluation of its
reductions. With $n_0\le6G^4$ the two bounds give
\[
 \sum_P\omega_P d_P^2
 \le\frac{8d n_0^2}{\Lambda}
     \big(3G^7+C n_0^2\log(2n_0)\big)
 \ll_M G^{30}/\Lambda .
\]
Thus $d_P\le1$ for all three lists outside weight
$O_M(G^{30}/\Lambda)$. In \eqref{eq:bandheight} take reference
zero, $b=b_*$, $s=3b_*$ and $m=1$. For each unscaled evaluation $J$ we have
\[
 \operatorname{ht}(J)\le 3G^7+O_M\big(G^8+G^4\log G\big)\le G^{14}.
\]
Centering preserves height and at most doubles the radius $n_0$.
Thus the normalized centered rational outputs $u,u',u''$ have
radii and heights $\le G^{14}$. For the list of sums,
contraction of evaluation and centering bounds the
normalized error by
\[
 \varpi^{-1}+3(\varpi^{-1}+2T^{-12})\le T^{-10}.
\]
The first term is the evaluation error and each of the three
node errors includes the reduction of one sum. The two
individual lists satisfy the same bound.

The integral node lists have disjoint supports and the
evaluation point is off the nodes, so \eqref{eq:evindep}
over $\Q$ gives $u''=u\boxplus u'$. Apply
Lemma~\ref{res:sitsum} to $u,u'$ with $H=G^{15}$,
$h=T^{-9}$. Indeed $H^{-1}\le h\le1$ and
$H^{10}=G^{150}\le\Lambda$. For the resulting approximant
$a$, contraction under reduction gives
\[
 d(\bar u'',\bar a)\le d(u'',a)\le T^{-9},\qquad
 d(\bar a,\bar u\boxplus\bar u')\le T^{-9}
\]
off weight $T^{-9}$. The triangle inequality and contraction
in each summand give the first distance in \eqref{eq:pairresidue}
with bound $3T^{-10}+2T^{-9}$.
Over $\Q$, \eqref{eq:invtrace} gives $[u,z]=m(u)m(z)=0$
for every invariant $z$, and likewise for $u'$. Thus
$\Pi u=\Pi u'=0$ in the rational model.
Apply \eqref{eq:bothproj} with constant
observation as in the proof of \eqref{eq:maskbound}, at
$D=G^{60}$, $J=\lceil G^{50}\rceil$ and
$\delta=\sigma=T^{-10}$.
Here $J\le 2G^{50}\le D$, $G^{14}\le D$,
$D^{-1}\le T^{-10}$ and $D^{140}=G^{8400}\le\Lambda$.
For either output of radius $R\le G^{14}$,
\[
 \frac{2R}{\sqrt{J\sigma}}\le 2 T^5G^{-11}\le T^{-10}.
\]
For either output the approximant has norm $\le2T^{-10}$,
also after reduction. Outside weight $2T^{-10}$ the
projection error is $\le2T^{-10}$, and contraction under
projection adds at most $T^{-10}$ for the residue comparison.
Thus
\[
 \max(\|\Pi X\|,\|\Pi Y\|)\le(2+2+1)T^{-10}\le T^{-6}
\]
after adjoining both exceptional sets to those already excluded.
Indeed the union for the six inputs, three node sums, three
evaluations, final sum and two projections has weight at most
\[
T^{-10}+24G^{11}/\Lambda+O_M(G^{30}/\Lambda)
 +T^{-9}+4T^{-10}\le T^{-6}.
\]
\end{proof}
In particular each use of \eqref{eq:pairresidue} below
requires just the indicated two lists, even if the substitution
producing the first uniform vector has a nontrivial kernel.

\paragraph{Cancellation of an intermediate evaluation.}
\begin{lemma}[Projection away from a residue evaluation]
Let\label{res:sitaway} $w$ be one of the centered normalized residue evaluations
just considered.
Assume $\|\Pi w\|\le T^{-6}$ and let $z$ be supported on
disjoint coordinates.
Let $P$ project onto the fixed set of all permutations off
a finite block containing $z$ and disjoint from the support
of $w$.
Then $Pw=\Pi w$ and
\begin{equation}\label{eq:cancelw}
 d(P(z\boxplus w),z)\le\sqrt{2T^{-6}\|z\|+T^{-12}} .
\end{equation}
\end{lemma}
\begin{proof}
Each node is centered and has zero invariant projection by
\eqref{eq:resind} and the digit construction. Evaluation
preserves the sum of the means. Thus \eqref{eq:interporder}
and \eqref{eq:resind} give $[w,z]\ge0$.

Exhaust the permutations off the given block by increasing
finite groups. Their fixed sets decrease to the range of $P$.
The projections $w_j$ of $w$ onto these sets converge to $Pw$,
since for $j\le k$ the projection inequality gives
\[
 d(w_j,w_k)^2\le d(w,w_k)^2-d(w,w_j)^2\le\|w\|^2.
\]
Indeed the squared distances from $w$ increase to a finite limit,
and the limit of the projections minimizes distance on the intersection.
Write $I$ for the given block. Each $w_j$ is the mean of a
finite orbit and hence is supported on a finite set off $I$.
For a permutation $\gamma$ on a finite set $D$ take a
permutation $g_j$ off $I$ moving that support away from $D$.
Then $g_j Pw=Pw$ and $\gamma g_jw_j=g_jw_j$, so
\[
 d(\gamma Pw,Pw)\le 2d(Pw,g_jw_j)=2d(Pw,w_j)\to0 .
\]
Thus $Pw$ is invariant and minimality gives $Pw=\Pi w$.
Put $u=z\boxplus w$. Since $P(tz)=tz$ for $t>0$,
$d(Pu,tz)^2\le d(u,tz)^2$. Expand, divide by $2t$ and let
$t\to\infty$. Together with $d(Pu,Pw)\le d(u,w)$ this gives
\[
 [P(z\boxplus w),z]\ge[z\boxplus w,z]\ge\|z\|^2,\qquad
 \|P(z\boxplus w)\|\le\|z\|+T^{-6}.
\]
Here $d(z\boxplus w,w)=\|z\|$ by the two-flag formula.
The squared distance formula gives \eqref{eq:cancelw}.
\end{proof}

In the composition rule of Section~\ref{sec:flagcompare}
take three independent blocks. Suppose the middle flag is
$w$, at least one outer flag is a digit array of zero
invariant projection, and the two outer norms sum to at
most $T$.

For the two comparisons of errors $\alpha,\delta$
the resulting error is at most
\[
                          2\alpha+2\delta+T^{-2}.
\]
For additive translation, writing the three independent
variables as $B,C,D$, the four substitutions are
\[
 \begin{aligned}
 (B,C,D)&\longmapsto(B,C+D,D)
          \longmapsto(B+C+D,C+D,D)\\
 &\longmapsto(B+C+D,C,D)\longmapsto(B+D,C,D).
 \end{aligned}
\]
Each arrow is invertible and preserves the uniform product law.
For the general composition rule the same argument uses the
specified translations and their inverses.
The ray of the specified
outer flag has zero invariant projection.
The rectangle
identity following \eqref{eq:resind}, with this ray and
the cone on the two other blocks, permits either regrouping.

The successive distances are bounded by $\delta,\alpha,\delta,\alpha$,
respectively, by contraction after regrouping.
At both ends the outer sum $z$ is supported on the same
two blocks, disjoint from the unchanged middle variable $C$.
Use the same projection fixing these outer blocks at both
ends, apply nonexpansion, and use Lemma~\ref{res:sitaway}
twice. The two projection errors together are bounded by
\[
 2\sqrt{2T^{-6}T+T^{-12}}\le T^{-2}
\]
for sufficiently large $T$. If the middle flag is a digit
array, it has zero invariant projection. In this case the
two endpoint errors vanish by the same calculation with
$\|\Pi w\|=0$ and $[w,z]=0$ by \eqref{eq:resind}.

\paragraph{Passage to the original degree.}
Use the notation of Section~\ref{sec:derivcontact}. For $r=0$
all the weights vanish and the final comparison is exact.
Assume $1\le r\le h\le n$ and suppose for
each $k=0,\ldots,r$ and $m=r-k$ we have an upper comparison
\begin{equation}\label{eq:derivupper}
 W_{m,k}\preceq_\delta Z(b^{(k)},\cdot),\qquad
 b^{(k)}\ge A,\qquad b^{(k)}=A\quad\text{on }\{A>0\}.
\end{equation}
The arrays may differ outside this set.
For $m=0$ only the datum $4k\varpi V(f)$ at infinity can
be nonzero. Since $r=k$, the array $A$ has entries
$A_{0j}=4k f$ for $j<h$. Evaluation of this one flag
and Lemma~\ref{res:intshear} give the comparison with
$b^{(k)}=A$ and zero error.
Use the fixed functions on the central mesh and take primes
satisfying Lemma~\ref{res:intfamilies} for the pairs of families of
degrees $m,r$ below, for every $k$.

This excludes weight
$\le(r+1)T^{-6}$.
Take $\delta\ge T^{-1}$, enlarging a
smaller tolerance if necessary.
Set
$N_*=6r\sqrt{(r+1)h\log p}$.
By \eqref{eq:digitpair}, $A_{ij}b^{(k)}_{ij}=A_{ij}^2$ gives
\[
 [Z(A,E),Z(b^{(k)},E)]=\|Z(A,E)\|^2
 \le (6r)^2(m+1)h\log p\le N_*^2 .
\]
Thus \eqref{eq:derivcontact} supplies $e=0$ in
Lemma~\ref{res:intreverse}, giving
\[
 Z(A,\cdot)\preceq_{2\sqrt{\delta N_*}} W_{m,k}.
\]

For $F(X)=\sum_{i=0}^r E_i X^i$ let $D_kF$ be the coefficient
of $t^k$ in $F(X+t)$. At any finite Taylor point $v$,
\[
 a_l(v)(D_k F)=\binom{l+k}k a_{l+k}(v)(F)
 \qquad (0\le l\le m).
\]
At infinity the formula is
$a_l(\infty)(D_k F)=\binom{r-l}k a_l(\infty)(F)$.
These identities follow by taking the coefficient of $t^k$
in $F(v+X+t)$ and reversing the $m+1$ output coefficients
at infinity. Since $r<p$, all the binomial factors are units.
In particular, for any output $(b_l)_{l=0}^m$ the equations
\[
 E_{l+k}=\binom{l+k}{k}^{-1}b_l\quad(0\le l\le m)
\]
leave $E_0,\ldots,E_{k-1}$ arbitrary. Each fibre has
$p^{hk}$ elements, so $D_k E$ is uniform. Multiplication by
the units preserves the digit observations.

The weights $3(m-l)$ in the finite bases
and $4(m-l+k)$ in the reversed basis are exactly the weights
on the selected coordinates of the degree $r$ data.
Consequently on independent $E,E'$ the shear
$E\mapsto E+E'$ preserves the sum of the two data at each
node, the first computed on $D_k E$ and the second on $E'$.

Indeed at a finite point the $l$th coordinate of $D_kE$
is paired with coordinate $l+k$ of $E'$, since
$m-l=r-(l+k)$. At infinity it is paired with coordinate
$l$ of $E'$, since $m-l+k=r-l$. Remove the common unit
in the translated coordinate and apply \eqref{eq:carry} with
$a=0$ to each pair. The selected coordinates are distinct,
so unused terms separate by \eqref{eq:disjointassoc}.
The pairs $(D_kE,E')$ and $(D_k(E+E'),E')$ have the same
product law, by conditioning on $E'$. They use exactly the
same two lists of mesh functions. Hence a single good set in
\eqref{eq:pairresidue} suffices for both ends of this shear,
and the two distances give
\[
 W_{m,k}(D_k\cdot)\preceq_{2T^{-6}} W_{r,0}.
\]
Pull the reverse comparison back by $D_k$ on both arguments.
Indeed $D_k(B+C)=D_k B+D_k C$ and independent uniform
$B,C$ have independent uniform images. In the composition
calculation take $w(C)=W_{m,k}(D_k C)$. Its invariant
projection has norm $\le T^{-6}$ by the same pair estimate.
The first outer array has norm $\le N_*$. At the three nodes
of the other outer family each coefficient is bounded in
magnitude by $3r$, $3r$, $4r$, respectively, after division
by $\varpi$. Thus its output norm is bounded by
$10r\sqrt{(r+1)h\log p}$ by
\eqref{eq:digitpair} and contraction of evaluation at the
three nodes. Their sum is $\le T$ by the scale assumptions.
Since $\delta\ge T^{-1}$ and $N_*\ge1$,
\[
 4\sqrt{\delta N_*}+4T^{-6}+T^{-2}\le5\sqrt{\delta N_*}
\]
for large $T$. Substituting $i-k$ for the output index in
$A$ changes $m-(i-k)-j$ to $r-i-j$ and leaves the first $k$
input coordinates unused. This gives
\begin{align*}
 Z(A^{(k)},\cdot)&\preceq_{5\sqrt{\delta N_*}} W_{r,0},\\
 A^{(k)}_{ij}&=\one_{i\ge k}\one_{i-k+j<h}
 \big(5r-k+(r-i-j)_+\big)f .
\end{align*}

Take successive maxima in increasing order of $k$. For
$k\ge1$ use the cut
\[
 c_i=(5r-k)f\one_{i\ge k}.
\]
Write $x$ for the preceding maximum and $y=A^{(k)}$.
For $i<k$ we have $c_i=y_{ij}=0$. For $i\ge k$ and $f=1$,
an old positive entry satisfies $i+j<h+k-1$ and
$x_{ij}\ge y_{ij}\ge c_i$. A newly positive entry satisfies
$i+j=h+k-1\ge r$, so $x_{ij}=0$ and $y_{ij}=c_i$.
Elsewhere both entries vanish. Thus
\[
 (x_{ij}-c_i)_+\ge(y_{ij}-c_i)_+,\qquad
 \min(x_{ij},c_i)\le\min(y_{ij},c_i).
\]
Lemma~\ref{res:intmaximum} adds the errors at each step.
For $j<h$ the least permissible $k$ is $(i+j+1-h)_+\le i$,
and this gives the largest coefficient. It follows that
\begin{align}
 Z(D,\cdot)&\preceq_{5(r+1)\sqrt{\delta N_*}}W_{r,0},
 \label{eq:derivlower}\\
 D_{ij}&=\one_{j<h}\big(5r+(r-i-j)_+-(i+j+1-h)_+\big)f .
 \notag
\end{align}
In particular $(D_{ij}-5r)_+=(r-i-j)_+f$.
On taking $r=h=n$ and $\mathcal J$ equal to the union of the
central cells this is $nP_i$. This last calculation concerns
arrays. Passing the comparison through subtraction also
requires the projection onto the input block.

\subsection{A distance calculation at equal mass}\label{sec:tight}\label{part:187}
The reverse comparison of Section~\ref{sec:reverse}
controls $d(X,W)$ once we know the two pairings with
the full partition. At equal mass their difference vanishes
in \eqref{eq:tight}.

\begin{lemma}[Distance from the difference of masses]
Suppose\label{res:intdistance} $X$ is the observation of a decreasing digit array
with entries in $[0,K]$, and $W$ equivariant with
$\|\Pi W\|\le\epsilon'$. On the same uniform residue vector let
$G=KU$. We claim
\begin{equation}\label{eq:tight}
 X\preceq_\alpha W,\quad W\preceq_0 G
 \quad\Longrightarrow\quad
 d(X,W)^2\le [W,G]-[X,G]+
 \alpha(2\|X\|+\|G\|)+\alpha^2/2+\epsilon'\|W\| .
\end{equation}
All distances and pairings without arguments use a single
common input.
\end{lemma}
\begin{proof}
For a uniform input $A$, equivariance gives
$\pi W(A)=W(\pi A)=W(A)$ whenever $\pi A=A$.
Thus $W(A)$ is fixed over $A$. The same holds for $X(A)$.
By Lemma~\ref{res:sabsFull} both lie in the parallel set
of the full line of $A$. A flag supported on an independent
block is orthogonal to both directions of this line by
\eqref{eq:resind}. Consequently addition of $G(A)$ is
isometric on the sums in question by
Lemma~\ref{res:sabsTrans}.

First put $F=E-D$ for independent $D,E$. The pairs
$(E,F),(D,F),(D,E)$ are all independent uniform pairs.
As $E=D+F$, the lower comparison gives
\[
 d(X(E)\boxplus W(F),X(D)\boxplus W(F))\le\alpha.
\]
By \eqref{eq:resind},
$[X(E),W(F)]=[X(E),G(D)]=0$.
Superadditivity before and after the substitution gives
\begin{align*}
 \|X\|^2&\le [X(E),X(E)\boxplus W(F)]\\
 &\le [X(E),(X(D)\boxplus W(F))\boxplus G(D)]
                      +\alpha\|X\|\\
 &=[X,W]+\alpha\|X\|.
\end{align*}
Indeed translation on the full line of $D$ and
$W\preceq_0G$ give, in order,
\begin{align*}
 (X(D)\boxplus W(F))\boxplus G(D)
 &=X(D)\boxplus(W(F)\boxplus G(D))\\
 &=X(D)\boxplus(W(E)\boxplus G(D))\\
 &=(X(D)\boxplus G(D))\boxplus W(E).
\end{align*}
The array $X(D)\boxplus G(D)$ has $K$ added to each entry
and has zero invariant projection. Apply the product formula
following \eqref{eq:resind} to its ray and the cone of flags
on $E$. Its contribution to the pairing with $X(E)$ is zero,
even when $\Pi W\ne0$.

For the other direction take independent $A,B$, $L=A+B$.
Set
\[
 x=X(L)\boxplus W(-A),\qquad x'=W(L)\boxplus G(A).
\]
Write $S(Y,Z)=(Y\boxplus Z)\boxplus G(L)$. Translating on
the full line of $L$ and using $-A+L=B$, we have
\begin{align*}
 x\boxplus G(L)&=S(X(L),W(B)),\\
 d(S(X(L),W(B)),S(X(A),W(B)))&\le\alpha,\\
 d(S(X(A),W(B)),S(G(A),W(B)))&\le d(X,G),\\
 S(G(A),W(B))&=x'\boxplus G(L).
\end{align*}
The two identities use $W\preceq_0G$ on the independent
pairs $(-A,L)$ and $(B,A)$, respectively. The first
inequality uses $X\preceq_\alpha W$ on $(A,B)$, and both
inequalities use nonexpansion under addition. Since $A,L$
are independent, $x,x'$ both lie in the parallel set of the
full line of $L$. Hence
\[
 d(x,x')\le d(X,G)+\alpha .
\]
The squared norms are $\|X\|^2+\|W\|^2$ and
$\|W\|^2+\|G\|^2$, respectively. Using the line on $A$
and $G(-A)=G(A)$ gives
\[
 [x,x']=[x,W(L)]+[x,G(A)]
 \le[X,W]+\epsilon'\|W\|+[W,G] .
\]
Indeed Lemma~\ref{res:absinv} applies with $X(L)$ of zero
invariant projection and gives
\[
 [x,W(L)]\le[X,W]+\|\Pi W(-A)\|\|W\| .
\]
In the parallel set of the full line on $A$,
\[
 [x,G(A)]=[X(L),G(A)]+[W(-A),G(-A)]=[W,G].
\]
Subtracting $d(X,G)^2$ from both sides of the squared
distance bound gives
\[
 2\|W\|^2-2[x,x']+2[X,G]\le 2\alpha d(X,G)+\alpha^2 .
\]
Thus
\[
 \|W\|^2-[X,W]\le[W,G]-[X,G]+\alpha d(X,G)+\alpha^2/2+
                       \epsilon'\|W\|.
\]
Add the two bounds and use
\[
 d(X,W)^2=(\|X\|^2-[X,W])+(\|W\|^2-[X,W]),\qquad
 d(X,G)\le\|X\|+\|G\|
\]
to obtain \eqref{eq:tight}.
\end{proof}

\paragraph{Varying the number of digits.}
We now prove the residue calculation for the intermediate
function of Section~\ref{sec:shorten}.
Put $h=n$ and take
$1\le r\le n$.
Extend the integer function $g$ to $\mu$
by constancy on the mesh cells, and by zero off them.

Suppose $0\le g\le h$ with support in the union $\mathcal J$
of the permitted central cells in $[3\varpi,4\varpi]$.
At each of the three nodes in Section~\ref{sec:derivcontact},
replace $f(\mu)\one_{j<h}$ on each coordinate by
$\one_{j<g(\mu)}$.

Denote the new outputs by $W^g_{m,k}$.
We claim that for any prescribed fixed $A_0>0$, outside
weight at most $\Theta^{-A_0}$,
\begin{align}
 d(W^g_{r,0},Z(D^g,\cdot))&\le\Theta^{-A_0},\label{eq:varydepth}\\
 D^g_{ij}(\mu)&=\one_{j<g(\mu)}
 \big(5r+(r-i-j)_+-(i+j+1-g(\mu))_+\big).\notag
\end{align}
The exceptional set is for the prescribed $g$. For several
families apply the estimate separately on each family.
As in Section~\ref{sec:shorten}, take
$n\log Y_{\rm sc}\le\Theta$ before fixing the power defining
$T$. Use the auxiliary prime range $\max(n,5)<p\le Y_{\rm sc}$
and the scales of Lemma~\ref{res:intfamilies}.

Indeed take $m=r-k$ and in \eqref{eq:derivcontact} use
\[
 A^g_{ij}(\mu)=(5r-k+(m-i-j)_+)\one_{i+j<g(\mu)} .
\]
We keep the ambient length $h$ even on the set $\{g=t\}$
with $t<m$. For $1\le l\le t$ take
\[
 c_{ij}=\one_{\{g=t\}}\one_{i+j<l}.
\]
Indeed $c$ is nonincreasing in both indices and
$c_{i,j+1}=c_{i+1,j}$ wherever both sides are defined.
Thus \eqref{eq:diagonalstep} holds even when $l<m$.
Use the unequal-length test of \eqref{eq:arrayjet} below
at the evaluation point $0$, distinct from $-1,-2,\infty$.
Its proof applies at the node $\infty$ in the reversed basis.
Indeed the jet bound there is the second identity of
\eqref{eq:orbitjet}, and the constant pairing calculation
uses the torus in that basis and the flag at $1$, fixed by
reversal. The proof of \eqref{eq:arrayjet} uses only the
diagonal action and the triangular test.

At the two finite nodes put the whole datum
$3\varpi(m-i)\one_{j<g}$ in the first array. At infinity
use respectively
\[
 \big(\mu(m-i)+4k\varpi\big)\one_{j<g},\qquad
 (4\varpi-\mu)(m-i)\one_{j<g}
\]
on $\mathcal J$, and zero elsewhere. On the support of $c$
the first differences in $i$ of the first arrays at the
finite nodes are bounded by $3\varpi\le\mu$.

At infinity
the differences of the two arrays in the reversed order are
\[
 \mu\one_{j<g}\ge0,\qquad (4\varpi-\mu)\one_{j<g}\ge0 .
\]
The contributions of the two finite nodes, infinity and
the subtracted term in \eqref{eq:arrayjet} sum to
\[
 6\varpi(m-i)+\mu(m-i)+4k\varpi
 +(4\varpi-\mu)i-(m-2i)\mu
 =\varpi(6m-2i+4k).
\]
Here reversal in the second array at infinity replaces
$m-i$ by $i$. After division by $\varpi$ we obtain
\[
 [W^g_{m,k},Z(c,\cdot)]\ge
 \int_{\{g=t\}}\sum_{i+j<l}(6m-2i+4k)\,\frac{\dd\mu}{\mu}.
\]
Here $0\le i\le m$ and $0\le j<h$. For $m=0$ the same
formula follows from the single nonzero datum.
Fix $1\le t\le h$ and write $a_s=5r-k+(m-s)_+$ for
$s<t$, $a_t=0$. The coefficients $a_{l-1}-a_l$ are
nonnegative. At $i+j=s<t$ their weighted sum is
\[
 \sum_{l=s+1}^t(a_{l-1}-a_l)=a_s.
\]
Since $s<t\le h$, the indices on this diagonal are exactly
$i=0,\ldots,u$ with $u=\min(m,s)$ and $j=s-i$.
Using $a_s=6m+4k-u$, the diagonal contributes
\[
 a_s\sum_{i=0}^u(6m-2i+4k)
 =(u+1)a_s(6m-u+4k)=(u+1)a_s^2 .
\]
The weighted tests lie in one flat, with disjoint supports
for different $t$. Superadditivity over $l,t$ gives
$[W^g_{m,k},Z(A^g,\cdot)]\ge\|Z(A^g,\cdot)\|^2$.

Let $E,F$ be independent uniform coefficient vectors of
degree $m$. Each Taylor change of basis commutes with
$E\mapsto E+F$. For every $\mu$ the two digit lengths
satisfy $g(\mu)\le h$ on $\mathcal J$, with both arrays
zero off $\mathcal J$. The ordered shear therefore preserves
the sum of the truncated datum on $E$ and the full datum on
$F$ at each node. Applying \eqref{eq:pairresidue} to $(E,F)$
and $(E+F,F)$ gives
\[
 d\big(W^g_{m,k}(E+F)\boxplus W_{m,k}(F),
        W^g_{m,k}(E)\boxplus W_{m,k}(F)\big)\le2T^{-6}.
\]
Thus $W^g_{m,k}\preceq_{2T^{-6}}W_{m,k}$.
In Section~\ref{sec:freshupper} use auxiliary degree $m$
and extra multiplicity $k$ at infinity.

Apply \eqref{eq:freshsecond} and the reduction argument
following it with exponent $B+3$. The full flag on the right
contributes $5m+4k$ at every digit $j<h$, while the second
term on $\mathcal J$ uses only the first $m$ digits. Thus
\[
 b^{(k)}_{ij}\big|_{\mathcal J}
   =(5m+4k+(m-i-j)_+)\one_{j<h}.
\]
For $m=0$ use the full rectangle with coefficient $4k$.
Since $5m+4k=5r-k$ and $i+j<g$ implies $j<h$, this upper
array agrees with $A^g$ on its positive set. The middle
evaluation $W_{m,k}$ has invariant projection of norm at
most $T^{-6}$ by the same pair comparison just used.
The outer array has zero invariant projection. By the
composition estimate following \eqref{eq:cancelw}, the
error is at most
\[
 4T^{-6}+2\Theta^{-B-3}+T^{-2}\le\Theta^{-B}
\]
for $T$ a sufficiently large power of $\Theta$.

Thus we have the analogue of
\eqref{eq:derivupper} for the variable depth with
$\delta=\Theta^{-B}$, for arbitrarily large fixed $B$.
For the subsequent pullback use \eqref{eq:pairresidue}
also for the truncated families of degrees $m,r$.

For the prescribed $g$, fix all these lists before selecting
the primes. At each $k$ use the pair of degrees $(m,m)$
with one truncation and the pair $(m,r)$ with both truncations.
The first pair compares the truncated evaluation with the
untruncated one. The second compares its pullback with
$W^g_{r,0}$ and bounds the invariant projection of the latter.
Since $D_k$ is surjective, conditioning on the second block
makes the translated first block uniform on the same space.
Hence the substitutions at the two ends require no further
exceptional sets. Taking $T\ge\Theta^{B+3}$, the two pairs
and the upper comparison for each $k$ exclude total weight
at most
\[
 (r+1)(2T^{-6}+\Theta^{-B-3})\le\Theta^{-B},
 \qquad r\le n\le\Theta .
\]
In particular $\delta\ge T^{-1}$.

Write $A^g$ for the array at degree $m=r-k$. Its entries
are bounded by $6r$. The upper array agrees with it wherever
it is positive, so
\[
 [Z(A^g),Z(b^{(k)})]=\|Z(A^g)\|^2,\qquad
 \|Z(A^g)\|\le N_*=6r\sqrt{(r+1)h\log p}.
\]
Lemma~\ref{res:intreverse} now gives
$Z(A^g)\preceq_{2\sqrt{\delta N_*}}W^g_{m,k}$.
For the pullback by $D_k$ the common depth $g(\mu)$ is
unchanged by the binomial units. In the finite Taylor bases
the selected indices are $l+k$ and at infinity they are $l$.
The calculation leading to \eqref{eq:derivlower} therefore
gives $W^g_{m,k}(D_k\cdot)\preceq_{2T^{-6}}W^g_{r,0}$.
The composition bound following \eqref{eq:cancelw} gives
error
\[
 4\sqrt{\delta N_*}+4T^{-6}+T^{-2}
 \le5\sqrt{\delta N_*}
\]
for the comparison with the pulled back arrays
\[
 A^{g,(k)}_{ij}=\one_{i\ge k}\one_{i+j<g+k}
             (5r-k+(r-i-j)_+).
\]
For $i\ge k$ use in \eqref{eq:reversemax} the cut
\[
             c=5r-k+(r-g-k+1)_+ .
\]
For $i<k$ use zero. More precisely, at the $k$th addition
($k\ge1$) put $x=\max_{b<k}A^{g,(b)}_{ij}$ and
$y=A^{g,(k)}_{ij}$. For $i<k$ we have $y=c=0$.
For $i\ge k$ write $s=i+j$. Then
\[
 \begin{array}{c|c}
 s<g+k-1&x\ge y\ge c\\
 s=g+k-1&x=0,\quad y=c\\
 s\ge g+k&x=y=0 .
 \end{array}
\]
In the first case $b=k-1$ contributes $y+1$, and the second
case is the only one with $y>0=x$. Thus
$(x-c)_+\ge(y-c)_+$ and $\min(x,c)\le\min(y,c)$ even
for $g<r$. If $j\ge g$, no $k\le i$ can satisfy $i+j<g+k$.
If $j<g$, the permitted indices are exactly
\[
 (i+j+1-g)_+\le k\le i.
\]
The weight decreases with $k$, so its maximum is $D^g_{ij}$
in \eqref{eq:varydepth}. Adding the $r+1$ comparison errors
by \eqref{eq:reversemax} gives
\[
 Z(D^g,\cdot)\preceq_\alpha W^g_{r,0},\qquad
 \alpha\le5(r+1)\sqrt{\delta N_*}.
\]

Finally write $W=W^g_{r,0}$.
We have
$\|\Pi W\|\le T^{-6}$ by \eqref{eq:pairresidue} at $k=0$.
Use the full flag with coefficient $a_v r\varpi$ at
each node, where $(a_\infty,a_{-2},a_{-1})=(4,3,3)$.
It is unchanged by the invertible Taylor change of coordinates.

For independent $E,F$, write $z_v$ for the unscaled node
data of $W^g_{r,0}$. All coefficients at $v$ are bounded by
$a_v r\varpi$ and the depth is at most $h$. Thus the ordered
shear gives
\[
 z_v(E+F)\boxplus a_vr\varpi U(F)
 =z_v(E)\boxplus a_vr\varpi U(F).
\]
Both $E+F$ and $E$ are independent of $F$. The original
data therefore pair to zero with both directions of the
line on $F$ by \eqref{eq:resind}. Apply \eqref{eq:reslineshift}
and divide by $\varpi$ to get
\[
 W(E+F)\boxplus10rU(F)=W(E)\boxplus10rU(F),
 \qquad W\preceq_0 10rU .
\]

For the full line $U,U^-$ on $E$, each $z_v(E)$ is fixed
over $E$ and hence parallel to that line. The lower bounds
from \eqref{eq:interporder} for $U$ and $U^-$ sum to zero,
whereas $[W,U]+[W,U^-]\le0$. Thus both bounds are equalities.
By \eqref{eq:digitpair} this gives
\[
 [W,U]=10\sum_{i=0}^r(r-i)\int g(\mu)\,\frac{\dd\mu}{\mu}
       =[Z(D^g,\cdot),U].
\]
Indeed, for $t=g(\mu)>0$ the involution
$(i,j)\mapsto(r-i,t-1-j)$ on $0\le i\le r$, $0\le j<t$
interchanges $(r-i-j)_+$ and $(i+j+1-t)_+$. Thus the sum
of the entries of $D^g$ is $5r(r+1)t$, also for $t=0$.
On $j<t$ we have $(i+j+1-t)_+\le i\le r$, so
$0\le D^g_{ij}\le6r$. Hence $X=Z(D^g,\cdot)$ and
$G=10rU$ satisfy
\[
 \|X\|,\|G\|\le 10r\sqrt{(r+1)n\log p}.
\]
The same bound holds for $\|W\|$ by contraction at the
three nodes, since $\sum_v a_v=10$. In \eqref{eq:tight}
the mass term vanishes and $\epsilon'=T^{-6}$.
$N_*,\|10rU\|\ll\Theta^2$, so taking $B=4A_0+20$ gives
\[
 \alpha\ll\Theta^{2-B/2},\qquad
 d(W,Z(D^g,\cdot))^2
 \ll\Theta^{4-B/2}+\Theta^{4-B}+T^{-6}\Theta^2
 \le\Theta^{-2A_0}
\]
for large $\Theta$ and sufficiently large $T$.
For a prescribed list of at most $\Theta^C$ functions $g$,
use $A_0+C+1$ in place of $A_0$ before choosing $B,T$.
The union of their exceptional sets then has weight at most
$\Theta^{-A_0-1}$.

\subsection{A bound for the Taylor flags above the interpolation scale}
\label{sec:higheval}\label{part:188}
We apply the diagonal action of Section~\ref{part:182}
to Taylor flags supported on $\mu\ge10\varpi$. For the
three prescribed weights we compare the output with
$5n\varpi V(f)$, then prove a norm bound for general
affine Taylor weights.
Let $p>\max(n,5)$. Take $\kappa$ independent families,
each consisting of $n+1$ independent uniform coordinates
of length $h$ over $\Z/p^h\Z$.

For a bounded nonnegative function $f$
write $B_v(f)$ for the sum over the families of
\[
 \mathop{\boxplus}_{i=0}^n(n-i)G_h(f,E(a_i(v))),
 \qquad
 V(f)=\mathop{\boxplus}_{\text{families},i}G_h(f,E_i).
\]
Thus the letters $B,V$ now include all families.
For measurable $\mathcal J\subset(1,p)$ with
$\inf\mathcal J\ge10\varpi$, $\varpi>0$, put $f=\one_{\mathcal J}$
and $(a_\infty,a_{-2},a_{-1})=(4,3,3)$.
At any off-node point the output $W$ for the three inputs
$\varpi a_v B_v(f)$, $v=\infty,-2,-1$, satisfies
\begin{equation}\label{eq:higheval}
 d(W,K\varpi V(f))^2
 \le \kappa(n+1)n^2 h\log p,\qquad K=5n .
\end{equation}
The evaluation coordinate here is the Taylor point, after
the change of variable in Section~\ref{sec:trianglecontact}.

\paragraph{One digit on one family.}
Use $h=\kappa=1$ and $\gamma=\mu\one_U$ for a measurable
piece $U$. Put $B(v)=B_v(\gamma)$, $V=V(\gamma)$,
$k_U=\int\gamma^2\dd\mu/\mu$, and
\[
 L_v=B(v)\boxplus\tfrac n2 V^-,\qquad
 M=\tfrac{n^2}4(n+1),\qquad
 \rho^2=(A-M)k_U=(M-A')k_U ,
\]
where $A,A'$ are as in \eqref{eq:trianglecost}.
The opposite
is the one in the paragraph on opposite flags following
\eqref{eq:cyclicsum}.
All $B(v)$ are parallel to this line.
The complementary jet basis argument of
Section~\ref{sec:trianglecontact} works for any two distinct
centers, including infinity by reversal or the degree bound.

In the simultaneous basis the two weight lists are
$(n-i)_{i=0}^n$ and $(i)_{i=0}^n$. Hence for $v\ne w$,
\[
 B(v)\boxplus B(w)=nV,\qquad
 [B(v),V]=\tfrac12 n(n+1)k_U,\qquad
 \|V\|^2=(n+1)k_U .
\]
Translation along this line gives $L_v\boxplus L_w=0$,
$[L_v,V]=0$ and $\|L_v\|^2=(A-M)k_U=\rho^2$.

We verify reproduction, since for higher degree this does not
follow just from opposition.
Repeat the construction of
\eqref{eq:trianglejet} with $y=B(1)$ in place of $C(1)$.
In length one all terms are full lines with multiplicities
$n-i$.

The congruence assertion holds since $pS=0$.
The period bound follows from \eqref{eq:allperiod} and addition.
With $H^-=B(\infty)$ and $H$ its opposite as in
Section~\ref{sec:trianglecontact}, \eqref{eq:orbitfib} gives
the Taylor flag at $\langle s\rangle$ for $s\ne0,\infty$.
At zero,
\[
 B(1)\boxplus H^-=nV=B(0)\boxplus H^-.
\]
Grading by $H^-$ and cancelling the common translation gives
$D_{H^-}B(1)=B(0)$. Reversal fixes $B(1)$ by the triangular
change of jets at one and sends $H^-$ to $H\boxplus nV$.
Cancelling $nV$ gives $B(1)\boxplus H=B(\infty)\boxplus H$,
and hence $D_H B(1)=B(\infty)$. These are the two fibres
in \eqref{eq:orbitend}.

For a finite rational centre $v$, translate the parameter by
$-v$ and apply the Taylor change at $v$ to the coordinates.
The general fibre is unchanged since
$v+\langle s-v\rangle=\langle s\rangle$ in length one.
The cofinite distance formula identifies the two tests.
Thus the resulting test has
\[
 \eta(v)=B(v),\qquad
 D(\eta)\le(A-A')k_U,\qquad \ell_v(B(v),\eta)\ge A k_U .
\]
Indeed, using $A+A'=2M$, we have
\[
 \begin{aligned}
 [H^-,B(1)]&=[B(0),B(1)]=A'k_U,\\
 [V,B(1)]&=\tfrac12 n(n+1)k_U,\qquad
 [H,B(1)]=(A'-2M)k_U=-A k_U .
 \end{aligned}
\]
These give the degree bound by \eqref{eq:orbitcost} and the
contact at infinity by \eqref{eq:orbitjet}. At zero use
$B(0)=H\boxplus nV$ and \eqref{eq:jetincrement} to obtain
\[
 \ell_0(B(0),\eta)\ge -A'k_U+n[\underline V,\eta]
 =(-A'+2M)k_U=A k_U,
\]
where the constant pairing is computed on the general fibre.
Translation gives the other finite centres.

Let $W_3$ interpolate $B(v)$ at $0,1,\infty$ and $W_c$
interpolate the $L_v$. Translation and \eqref{eq:interporder}
for both signs of $V$ give, at each rational point $t$,
\[
 W_3(t)=(3n/2)V\boxplus W_c(t),\qquad [W_c(t),V]=0.
\]
Deleting the third input leaves opposite data. Thus
Lemma~\ref{res:sabsOpp} and contraction give $\|W_c\|\le\rho$.
Conversely \eqref{variational} and norm-preserving evaluation
give
\[
 [W_3(t),B(t)]\ge[W_3,\eta]\ge
 \sum_{v=0,1,\infty}\ell_v(B(v),\eta)-D(\eta)
 \ge\big(3A-(A-A')\big)k_U .
\]
Decomposing along $V$ now gives
\[
 (2A+A')k_U\le[W_3(t),B(t)]
   =3M k_U+[W_c(t),L_t]\le3M k_U+\rho^2 .
\]
The outside terms agree. Thus $W_c(t)=L_t$ for every $t$,
as required in \eqref{centerinterp}.

\paragraph{The small gap and disjoint pieces.}
Write $\omega_v=\varpi a_v c$, where $c\ge0$ and $10\varpi c\le1$.
For these three weights
\[
                  0\le\Delta(N,\omega)\le1/p .
\]
In \eqref{score} one may first put the three centers at
finite points by a projective change in source and target,
since contact orders and degree are preserved.
A constant map meets at most one prescribed value, so its
score is bounded above by
\[
 2\max_v A_v-\sum_v A_v
 \le q\varpi c\Big(2\max_v a_v-\sum_v a_v\Big)+6\le6 .
\]

For a nonconstant map of positive score write $F=F_0^{p^j}$
with $F_0$ separable. Then
\[
 p^j\mid D,\qquad 2D<\sum_v A_v\le q,\qquad p^j\le q/p .
\]
Here $q$ and $p^j$ are powers of $p$ and $p^j\le D<q$.
At centres of positive contact the contact order is $p^j e_v$,
where $e_v$ is the local degree of $F_0$, since the prescribed
values are Frobenius fixed. The ramification bound gives
$\sum_{m_v>0}(e_v-1)\le2\deg F_0-2$ even in wild characteristic.
Since $2m_v-A_v\le m_v$,
\[
 R_A\le\sum_v m_v-2D
 \le p^j\sum_v e_v-2D
 \le p^j(2D/p^j-2+3)-2D=p^j.
\]
Divide by $q$ and let $q\to\infty$.

For integral data \eqref{eq:satfibre} preserves every step rank
at each ordinary point. Hence the norm is independent of
the evaluation point. Scaling and contraction extend this
conclusion to real data.

We may therefore compute the squared norm at
$t=0\notin\{\infty,-2,-1\}$. This is the only point at
which we use the direction $\sigma(t)$.

Approximate $\one_{\mathcal J}/\mu$ from below by nonnegative
simple functions, with values $c$ on disjoint pieces $U$
of $\mathcal J$.
On a given piece translate along $V$
to remove the common $n\omega_v V/2$ from each node.

For any remaining datum $z$ from the other pieces or
independent digits and families we have
$[z,V]=[z,V^-]=[z,L_t]=0$ for all $t$.
Indeed the two $V$ pairings follow in the basis of $z$
by disjointness of functions and the formula for the full
opposite, or by independence on other coordinates.

Also
$[z,B(t)]\ge0$ by \eqref{eq:fixedpos} and superadditivity.
Thus $[z,L_t]\ge0$ for all $t$, forcing zero by opposition.
The same equalities hold for interpolation of the remaining
data by \eqref{eq:interporder}.

For a pair of opposite directions $L_i,L_j$ the function
$a\mapsto[\one_{z_a},L_i]+[\one_{z_a},L_j]$ is nonpositive
and has integral $[z,L_i]+[z,L_j]=0$. Left continuity gives
zero at every step, as in the proof of \eqref{eq:gradedextra}.
Formula
\eqref{centerinterp} therefore adds exactly
\[
            K\varpi c V\boxplus\Delta(N,\omega)L_{\sigma(t)}
\]
to the remaining evaluation, with the last term omitted
for zero gap. The increase in squared norm satisfies
\[
 (K\varpi c)^2(n+1)k_U+\Delta^2\rho^2
 \le (K\varpi c)^2(n+1)k_U+(n+1)n^2\int_U\frac{\dd\mu}{\mu},
\]
since $\mu/p\le1$. Sum and take the limit by
contraction. This bounds the squared norm on separated digits
by $\|K\varpi V(f)\|^2+\kappa(n+1)n^2 h\log p$.

\paragraph{Restoring carries.}
We treat all the coordinates in one grading.
\begin{lemma}[Integral changes of coordinates on successive digits]
Let\label{res:intmatrix} $E$ be uniform on $(\Z/p^h\Z)^a$,
$e_j$ its vector of digits at depth $j$, $M$ invertible
over $\Z/p^h\Z$, $\bar M$ its reduction modulo $p$.
Write $Z_p(A_i,\cdot)$ for a decreasing array on coordinate
$i$ and $D$ for the one-digit construction. Then for
$\Xi=\boxplus_{j<h}U(E\bmod p^j)$,
\begin{equation}\label{eq:matrixprefix}
 d_\Xi\left(
 \mathop{\boxplus}_{i=1}^a Z_p(A_i,(ME)_i),\
 \mathop{\boxplus}_{j<h}\mathop{\boxplus}_{i=1}^a
                 D(A_{i,j},(\bar M e_j)_i)\right)=0 .
\end{equation}
\end{lemma}
\begin{proof}
Indeed $ME$ and $E$ generate identical initial segment partitions
at each length.

Put $Y_i=(ME)_i$, $H_i=\boxplus_{j<h}U(Y_i\bmod p^j)$,
$X_i=Z_p(A_i,Y_i)$ and let $B_i$ be its ordinary digit flag.
Then $\Xi=\boxplus_i H_i$. On coordinate $i$ the flag $H_i$
has array $(h-1-j)_{j<h}$ in both constructions. Thus
$X_i,H_i$ lie in the cone of decreasing arrays of
Proposition~\ref{res:sabsMetric}, and $B_i,H_i$ in the
ordinary digit cone. Both cones have zero invariant projection.
By Lemma~\ref{res:absind} we may therefore regroup each sum
after adding $t\Xi$. Contractivity gives
\[
 d\left((\mathop{\boxplus}_i X_i)\boxplus t\Xi,
        (\mathop{\boxplus}_i B_i)\boxplus t\Xi\right)
 \le\sum_i d(X_i\boxplus tH_i,B_i\boxplus tH_i)
 \longrightarrow0
\]
by \eqref{eq:gradedres} and the proof of
Proposition~\ref{res:sabsMetric}. Write the resulting digit vectors as
\[
 u_j=\bar M e_j+\psi_j(e_0,\ldots,e_{j-1}),\qquad
 Z_j=(e_0,\ldots,e_{j-1}).
\]
Indeed, writing $E_{<j}=\sum_{i<j}p^i\widetilde e_i$,
\[
 ME\equiv ME_{<j}+p^jM\widetilde e_j\pmod{p^{j+1}} .
\]
Thus the correction to $\bar M e_j$ depends only on $Z_j$.
Replace $u_j$ by $\bar M e_j$ in decreasing order of $j$,
one coordinate at a time.
Every intermediate vector of
digits is uniform on the product since the transformation is
triangular by depth with the same invertible diagonal
blocks $\bar M$.

In particular all earlier digits together
generate $Z_j$, and the current coordinate, with or without
its shift, is independent of them and of all the other
coordinates jointly.

In the current coordinates, the first $k$ digit blocks give the
partition of $E\bmod p^k$. Consequently
\[
 \Xi=\mathop{\boxplus}_{j<h}(h-1-j)U(u_j),
\]
where $u_j$ now denotes the current block, including any
coordinates already changed. Choose
$t\ge\max_{i,j}\|A_{i,j}\|_\infty$. For $j>0$ the function
on the coordinate being changed after adding $t\Xi$ is
$\gamma=A_{i,j}+t(h-1-j)\le t(h-j)$.
Each earlier digit at depth $l<j$ carries at least
$t(h-1-l)\ge t(h-j)$. By the ordered one-digit shear and
the arbitrary shift identity proved after \eqref{eq:oldsplit},
\[
 D(\gamma,u_{j,i})\boxplus t(h-j)U(Z_j)
   =D(\gamma,(\bar M e_j)_i)\boxplus t(h-j)U(Z_j).
\]
Separate the left side from the translated sum in the flat
cone of the current digits. After its replacement, restore
the other terms in the flat cone of the new digits. This
is legitimate because all remaining terms use only unchanged
digits with nonnegative functions. At $j=0$ there is no shift.
This proves \eqref{eq:matrixprefix}.
\end{proof}

Apply Lemma~\ref{res:intmatrix} to the Taylor matrices on all families.
At each depth the separated coordinates are obtained by
an invertible linear change of that digit block.
Hence they
are parallel to its full line and are independent of the
other depths.

Apply \eqref{eq:gradeconv} to the original
data.
Their graded images agree with those of the separated
data by \eqref{eq:matrixprefix} and \eqref{eq:grmetric}.
For the latter data apply \eqref{eq:interporder} with
the joint initial segment and its opposite, formed from the full
lines of the digit blocks as in Lemma~\ref{res:intextra}.

Indeed the two pairing differences in \eqref{eq:interporder}
are nonnegative, and their sum is at most zero since the
inputs are parallel to the line. Equality for the positive
direction therefore allows the grading to commute with
interpolation of the separated data. As grading preserves
norms, the upper bound for the separated data holds for
$\|W\|^2$ at every off-node point.
Finally $V(f)$ can be written
in every Taylor basis by \eqref{eq:cyclicsum}.
At the prescribed
off-node point we therefore have
\[
 [W,V(f)]\ge\sum_v\varpi a_v[B_v(f),V(f)]
 =K\varpi\|V(f)\|^2
\]
by \eqref{eq:interporder}, since
$\sum_v a_v=10$ and $\sum_{i=0}^n(n-i)=n(n+1)/2$.
Thus
\[
 d(W,K\varpi V(f))^2\le
 \|W\|^2-(K\varpi)^2\|V(f)\|^2
 \le \kappa(n+1)n^2h\log p ,
\]
proving \eqref{eq:higheval}.

\paragraph{The norm bound for an affine array of Taylor weights.}
We give a common norm bound for the three nodes of
Section~\ref{sec:transfer} and for the equal weights at the
three nodes of Section~\ref{sec:foldlocal}.
\begin{proposition}[Norm bound for affine Taylor weights]
Let\label{res:intaffine} $p>\max(r,5)$, $r\ge1$, and use $r+1$ independent
coordinates of length $h$. At each $v$ in a finite set
$N\subset\mathbb P^1(\mathbb F_p)$ use its Taylor basis
$T_r(\widetilde v)$ at any integral lift, with reversal at
infinity.

Denote by $X_v$ the sum of the arrays
\[
 K_{vij}=c_{vj}+(r-i)w_{vj},\qquad 0\le i\le r,\quad 0\le j<h,
\]
in these coordinates. Here $c_{vj},w_{vj}$ are bounded
nonnegative measurable functions in $\mu\in(1,p)$, decreasing
in $j$. Allow also flags $Y_v$ fixed over one common independent
finite random variable. With $m_i=r/2-i$, put
\[
 M_j=\sum_{v\in N}(c_{vj}+rw_{vj}/2),\qquad
 d_j=\mu\Delta\big(N,(w_{vj}/\mu)_{v\in N}\big).
\]
At any ordinary evaluation point we have
\begin{equation}\label{eq:rowupper}
 \|W((X_v\boxplus Y_v)_v)\|^2
 \le \|W(Y)\|^2+
 \sum_{j<h}\int_1^p\sum_{i=0}^r(M_j+m_i d_j)^2\,\frac{\dd\mu}{\mu}.
\end{equation}
\end{proposition}
\begin{proof}
Indeed separate the digits by \eqref{eq:matrixprefix} using
the same $\Xi$ at every node.
Write $B_v^*$ for the separated
datum.
The argument of \eqref{eq:gradedextra} applies to
this number of coordinates.

Both $X_v$ and $B_v^*$ pair
to zero with $Y_v$ by independence.
Since $B_v^*$ and $Y_v$
are parallel to the initial segment line, their mutual distance is
preserved by $D_\Xi$.
As $D_\Xi X_v=D_\Xi B_v^*$ and $\|X_v\|=\|B_v^*\|$,
\[
 d(D_\Xi X_v,D_\Xi Y_v)^2
 =d(B_v^*,Y_v)^2=\|X_v\|^2+\|Y_v\|^2=d(X_v,Y_v)^2 .
\]
A contraction preserving the endpoint distance preserves
the midpoint, by the triangle inequality and uniqueness of
geodesics. Doubling the midpoints gives
\[
 D_\Xi(X_v\boxplus Y_v)=D_\Xi(B_v^*\boxplus Y_v).
\]
Thus it suffices to compute the norm with separated digits,
by \eqref{eq:gradeconv} and equality on the parallel set.

We may compute both output norms at $s=0$, using the
saturated value if $0\in N$. Indeed evaluation of the
saturated filtration preserves its ranks, and at every
ordinary point it agrees with the given evaluation by
\eqref{eq:satfibre}. The resulting equality of norms passes
to real weights by contraction. Thus the rational evaluation
hypothesis of \eqref{centerinterp} holds even when
$N=\mathbb P^1(\mathbb F_p)$.

At one digit first make $w_{vj}/\mu,c_{vj}/\mu$ simple on
a common partition.
On a piece $U$ use $\gamma=\mu\one_U$
and the flags $V,L_v$ above with $n=r$.
The two contributions
are translations along $V$ with coefficients
$(c_{vj}+rw_{vj}/2)/\mu$ and centered terms
$(w_{vj}/\mu)L_v$.

As in the disjoint piece calculation
above, the remaining node data pair to zero with both signs
of $V$ and every $L_t$.
For $Y_v$ this uses the expression
of the opposite of $F_\gamma$ by the full opposite and
the complementary function in the proof of \eqref{eq:gradedextra},
now on each of the $r+1$ basis coordinates.

For the other
pieces use disjointness on the same family.
The step test
therefore holds by the integral argument following
\eqref{eq:gradedextra}.
These zero pairings persist for the
remaining interpolant by \eqref{eq:interporder}.
Translation
and \eqref{centerinterp} give an increment of squared norm
\[
 k_U\left((r+1)(M_j/\mu)^2+
                 (d_j/\mu)^2\sum_{i=0}^r m_i^2\right)
 =\int_U\sum_{i=0}^r(M_j+m_i d_j)^2\,\frac{\dd\mu}{\mu},
\]
since $M_j/\mu,d_j/\mu$ are constant on $U$ and
\[
 \sum_{i=0}^r m_i=0,\qquad \sum_{i=0}^r m_i^2=\frac{r(r+1)(r+2)}{12}.
\]

Add over the pieces and digits. Round the two ratios down
in multiples of $1/m$ on a common partition, after separating
the digits. Each unscaled function changes by at most $\mu/m$.
The resulting error in $K_{vij}$ is at most $(1+r)\mu/m$.
Also \eqref{score} gives
\[
 |\Delta(N,\omega)-\Delta(N,\omega')|
 \le\sum_{v\in N}|\omega_v-\omega'_v|
\]
by taking maxima and passing to the limit. Thus the errors
in $M_j$ and $d_j$ are at most $|N|(1+r)\mu/m$.
Since $\int_1^p\mu^2\,\dd\mu/\mu<\infty$, both sides converge
by the function metric and contraction of interpolation.
\end{proof}
For
several independent families apply \eqref{eq:rowupper} to one
at a time, putting the other families in $Y_v$. This adds the
integrals without increasing the coefficient of $\|W(Y)\|^2$.

\subsection{Taylor tests with unequal lengths}\label{sec:unequaljet}\label{part:189}
For \eqref{foldprofile} we need the triangular test of
Section~\ref{sec:trianglecontact} with variable initial
segment lengths. The condition \eqref{eq:diagonalstep}
relates neighboring Taylor coordinates and digit levels.

Fix degree $J$, depth $h$ and a prime $p>\max(J,5)$.
Write $Z_t(a)$ for the digit array $a_{ij}(\mu)$ on Taylor
coordinate $i$ at $t$, digit $j$ counted from zero, summed
over $0\le i\le J$, $0\le j<h$. Use a lift to an integer
at each finite point of $\mathbb F_p$. Write
\[
 (a,b)=\int_1^p\sum_{i,j}a_{ij}b_{ij}\frac{\dd\mu}{\mu},
 \qquad a^\vee_{ij}=a_{J-i,j},\qquad H_{ij}=(J-i)\mu .
\]
All arrays used as unsigned observations are nonnegative,
bounded and nonincreasing in $j$.

Suppose $c$ is also nonincreasing in $i$ and satisfies
\begin{equation}\label{eq:diagonalstep}
 c_{i,j+1}\le c_{i+1,j}\qquad(i<J,\ j+1<h).
\end{equation}
Let $N\subset\mathbb P^1(\mathbb F_p)$ consist of distinct
nodes and take $s\in\mathbb P^1(\mathbb F_p)\setminus N$.
Write $W$ for the evaluation at $s$ of the interpolant of
$Z_v(a^v+b^v)$, $v\in N$, using the reversed basis at infinity.

Assume that $b^v$ is nonincreasing in $i$ at every node
and, if $\infty\in N$, that $a^\infty$ is nonincreasing
in $i$ in the reversed basis. On the parameter support of
$c$ suppose at every node that
\[
                    a^v_{ij}-a^v_{i+1,j}\le\mu .
\]
Then
\begin{equation}\label{eq:arrayjet}
 [W,Z_s(c)]\ge
 \sum_v\big((a^v,c)+(b^v,c^\vee)\big)-(H-H^\vee,c).
\end{equation}
In this formula the brackets on the left concern the
interpolated flag, and the parentheses on the right are
ordinary integrals. Data of zero invariant projection
on other independent families may be included without changing
the right side. No monotonicity in $i$ is required of
$a^v$ at finite nodes beyond the displayed bound.

\paragraph{Construction of the test.}
First take $c_{ij}=\gamma\one_{j<d_i}$, where
$\gamma=\mu\one_U$, $0\le d_i\le h$ and
$d_i-d_{i+1}\in\{0,1\}$.
In the construction of
Section~\ref{sec:trianglecontact} take
$C(t)=\boxplus_i L_{d_i}(a_i(t))$ with coordinate length $h$.

Indeed put $R=\Z/p^h\Z$ and
$M_d=\sum_{i=0}^J Rp^{h-d_i}e_i$.
For $i<k$ we have
\[
 0\le d_i-d_k\le k-i,\qquad
 p^{h-d_i}p^{k-i}e_k\in Rp^{h-d_k}e_k.
\]
Thus the integral shear of $e_i$ by $\pm p^{k-i}e_k$
preserves $M_d$, even if $d_k=0$. The conjugation argument
of \eqref{eq:congruentC} now gives $C(t+u)=C(t)$ for $u\in pS$.
For reversal the transformed $i$th Taylor coefficient at
one involves only the coefficients of orders $k\le i$, with
$d_k\ge d_i$, and has diagonal entry $(-1)^i$.
Finally at the zero endpoint the combined weights satisfy
\[
 i+\one_{j<d_i}\le i+1+\one_{j'<d_{i+1}}
 \qquad(0\le j,j'<h).
\]
Thus the two endpoint calculations and the integral
translation of Section~\ref{sec:trianglecontact} give a
test $\eta$ with value $Z_t(c)$ at each rational point.
Its degree is at most $(H-H^\vee,c)$, and its jet pairing
at $v$ with $Z_v(H\one_U)$ is at least $(H,c)$.
Indeed put
\[
 A=k_U\sum_i(J-i)d_i,\qquad A'=k_U\sum_i i d_i,
 \qquad A+A'=Jk_U\sum_i d_i,\qquad
 k_U=\int_U\mu^2\frac{\dd\mu}{\mu}.
\]
With $H_0^-,H_0$ denoting the opposite flags called
$H^-,H$ in Section~\ref{sec:trianglecontact}, put
$V=Z_0((\gamma)_{ij})$. The increasing weights $i\gamma$
are unchanged by the Taylor change at one, so
$[H_0^-,C(1)]=A'$. In the simultaneous reversed basis the
length paired with $(J-i)\gamma$ is $d_{J-i}$. Thus
\[
 \begin{aligned}
 [H_0\boxplus JV,C(1)]&=k_U\sum_i(J-i)d_{J-i}=A',\\
 [H_0,C(1)]&=A'-Jk_U\sum_i d_i=-A .
 \end{aligned}
\]
By \eqref{eq:orbitcost} and \eqref{eq:orbitjet},
\[
 D(\eta)\le A-A',\qquad
 \ell_0(H_0,\eta)=-A'.
\]
The common flag $V$ is fixed by the torus. Hence its
constant pairing is $[V,C(1)]=k_U\sum_i d_i$ and
\eqref{eq:jetincrement} gives
$\ell_0(H_0\boxplus JV,\eta)\ge-A'+A+A'=A$.

At infinity the jet against $H_0^-$ already
equals $A$ by \eqref{eq:orbitjet}.
In fact $H_0^-$ has
function $i\gamma$ in the original basis, hence $(J-i)\gamma$
in the reversed one.
This proves the claimed estimate at
both ends, and translation gives every finite point.

We compute the pairing with a constant test $Z_v(b)$.
The torus at $v$ preserves every digit function in the basis
at $v$, since the generating lines in that basis and their
opposites have these functions in their parallel sets.

For finite $v$, write $T_v$ for the integral Taylor change
at $v$. In the coordinate $u=t-\bar v$, the general fiber
is $T_v\lim_D T_{H_0}(u)^{-1}C(1)$ by \eqref{eq:orbitfib}
and the translation argument of Section~\ref{sec:trianglecontact}.
The conjugate torus fixes $Z_v(b)$, so its pairing with this
fiber equals its pairing with $T_v C(1)$ for all $u\ne0$.
At infinity the original torus fixes the test flag.
The cofinite pairing formula therefore gives
\[
 [\underline{Z_v(b)},\eta]=
 \begin{cases}
 [Z_v(b),Z_{v+1}(c)] & (v\ne\infty),\\
 [Z_\infty(b),Z_1(c)] & (v=\infty).
 \end{cases}
\]
Here $v+1$ uses the chosen integral lift of $v$ plus one.

At infinity reversal sends $Z_\infty(b)$ to $Z_0(b)$
and fixes $Z_1(c)$ by the triangular change at one.
For a finite node translate to zero. Thus in both cases
we compare the flags at zero and one. When $b$ decreases
in $i$, the simultaneous basis from
Section~\ref{sec:trianglecontact} orders the two complete
flags of Taylor coordinates in opposite ways, whence
\[
 [Z_0(b),Z_1(c)]=
 \int_U\sum_{i=0}^J\sum_{j<d_{J-i}} b_{ij}\mu\,\frac{\dd\mu}{\mu}
 =(b,c^\vee).
\]
When $b$ increases in $i$, the Taylor change from zero
to one preserves $Z_0(b)$, giving
$[Z_0(b),Z_1(c)]=[Z_1(b),Z_1(c)]=(b,c)$.
Both calculations hold
for digit-dependent entries.

In the respective orders each
basis change adds only coordinates with at least the required
initial segment length at every level, so \eqref{eq:carry} applies.
In particular a function constant in $i$ has the same pairing
in both computations.

\paragraph{The jet when the slope is bounded.}
Suppress the index $v$ on $a$ and restrict it first to $U$.
Write $V=Z_v((\gamma)_{ij})$ and
\[
             a'_{ij}=a_{ij}\one_U+i\gamma .
\]
The slope hypothesis gives
\[
 a'_{i+1,j}-a'_{ij}
   =(a_{i+1,j}-a_{ij}+\mu)\one_U\ge0,\qquad
 a'_{ij}-a'_{i,j+1}=(a_{ij}-a_{i,j+1})\one_U\ge0 .
\]
In the flat cone at $v$ we have
\[
 Z_v(a\one_U)\boxplus JV=Z_v(H\one_U)\boxplus Z_v(a').
\]
Apply \eqref{eq:jetincrement} twice. Writing $Z=Z_v(a\one_U)$,
the two lower bounds are
\[
 \begin{aligned}
 \ell_v(Z\boxplus JV,\eta)
 &\ge \ell_v(Z_v(H\one_U),\eta)+[\underline{Z_v(a')},\eta],\\
 \ell_v(Z,\eta)
 &\ge\ell_v(Z\boxplus JV,\eta)+J[\underline{V^-},\eta].
 \end{aligned}
\]
Indeed $(Z\boxplus JV)\boxplus JV^-=Z$ in the parallel set
of the opposite pair by the calculation following \eqref{eq:cyclicsum}.

Every general value of $\eta$ lies in that parallel set,
so the cofinite formula gives
$[\underline{V^-},\eta]=-((\gamma)_{ij},c)$.
We conclude that
\[
 \ell_v(Z_v(a\one_U),\eta)\ge
 (H,c)+(a',c)-J((\gamma)_{ij},c)=(a,c).
\]

For the remaining part put $a''=a\one_{U^c}$ and let
$M$ have every entry $\|a\|_\infty\one_{U^c}$.
In the cofinite calculation the other flag is
$Y=Z_{v+1}(c)$ at finite $v$ and $Y=Z_1(c)$ at infinity.
It is fixed over the joint residue tuple. Since $M$ is
constant across coordinates and digits, its flag is
unchanged under the change to the basis of $Y$. Hence
\eqref{eq:fixedpos} and \eqref{eq:arraycompare} give
\[
 0\le[Z_v(a''),Y]\le[Z_v(M),Y]=(M,c)=0 .
\]
Restore this part and add $Z_v(b^v)$ by
\eqref{eq:jetincrement}, using the decreasing-order formula.

Each additional independent term has zero constant pairing
by \eqref{eq:resind}, so \eqref{eq:jetincrement} retains
the same lower bound. Let $\mathcal W$ be the interpolant
before evaluation. Evaluation contracts distances and
preserves norms, so \eqref{variational} gives
\[
 \begin{aligned}
 [W,Z_s(c)]&\ge[\mathcal W,\eta]\\
 &\ge\sum_v\big((a^v,c)+(b^v,c^\vee)\big)-(A-A').
 \end{aligned}
\]
Since $A-A'=(H-H^\vee,c)$, this proves \eqref{eq:arrayjet}
for one initial segment array.

At fixed $p,J,h$ put
\[
 c^{(q)}_{ij}=\frac{\mu}{q}\lfloor q c_{ij}/\mu\rfloor
 =\frac{\mu}{q}\sum_{\nu=1}^{\lceil q\|c\|_\infty\rceil}
       \one_{c_{ij}/\mu\ge\nu/q}\qquad(q\ge1,\ q\in\Z).
\]
For each $\nu$ write $d_i$ for the length of the initial
segment in $j$ on which $c_{ij}\ge\nu\mu/q$.
Monotonicity in $i$ gives $d_{i+1}\le d_i$. By
\eqref{eq:diagonalstep}, $1\le j<d_i$ implies
$c_{i+1,j-1}\ge c_{ij}\ge\nu\mu/q$, whence $d_i-1\le d_{i+1}$.
For each $\nu$ partition the parameter interval according
to the finitely many lists $(d_0,\ldots,d_J)$. Omit the
all-zero list. Each remaining piece $U$ is contained in
the parameter support of $c$, so the slope hypothesis holds
there. Apply the preceding estimate to its array
$\mu\one_U\one_{j<d_i}$ and multiply by $1/q$.
The interpolant $W$ is the same for all pieces. The test
values lie in one flat at $s$ and sum to $Z_s(c^{(q)})$,
so superadditivity gives the estimate for $c^{(q)}$.
By \eqref{eq:digitpair},
\[
 d(Z_s(c^{(q)}),Z_s(c))^2\le (J+1)h(p^2-1)/(2q^2).
\]
The right side of \eqref{eq:arrayjet} converges by
Cauchy--Schwarz in the array integral. Letting $q\to\infty$
proves the assertion.

\paragraph{Additional observations and ramified contacts.}
We give the form of the estimate allowing different multiplicities
at the nodes. We first need the following two bounds for the
test $\eta$ of a single initial segment array $c_{ij}=\mu\one_U\one_{j<d_i}$.
For $u$ fixed over any finite random variable and $B$ any full block
in any pattern coordinates,
\begin{equation}\label{eq:arraymass}
 [\underline u,\eta]\ge0,\qquad
 [\underline{U_B^-},\eta]\ge-\mathfrak m(c),\qquad
 \mathfrak m(c)=\int_1^p\sum_{i,j}c_{ij}(\mu)\frac{\dd\mu}{\mu}.
\end{equation}

In particular $u$ may use the same variables as the test.

To prove these bounds put $X(E)=\eta(t)$ in the family $E$,
where $t\in K^\times$ is fixed.
The value is given by the
Taylor columns at $\langle t\rangle$ over $S$, with lengths
$d_i$.
By \eqref{eq:partialprefix} it is fixed over $E$.

Thus it defines an equivariant family by matching uniform
tuples.
On any number of independent families the sum of the
corresponding flags has squared norm equal to the number
of families times $(c,c)$.
Also, for an independent family $E'$,
\[
 X(E+E')\boxplus X(E')=X(E)\boxplus X(E').
\]
Indeed both assertions hold in the coordinate bases by
independence and \eqref{eq:carry}.
Apply the same Taylor
matrix on every family.
More explicitly, the block diagonal
matrix is a product of elementary shears.

Use the common
isometries of \eqref{eq:linetorus} and the shear rule on the
finite list of coordinate vectors and their two-family sums.
The transformed two-family sums are the sums of the transformed
columns.

They give $X(E+E')$ by \eqref{eq:partialprefix}
applied to the integral shear between families.
The errors
tend to zero for the fixed list, proving both assertions.

For $r$ independent copies $E_\alpha$ and an invariant
flag $w$, superadditivity gives
\[
 r[X(E),w]\le
 \left[\mathop{\boxplus}_{\alpha=1}^r X(E_\alpha),w\right]
 \le\sqrt{r(c,c)}\,\|w\|.
\]
Letting $r\to\infty$ gives $[X(E),w]\le0$, so $X(E)$ has
zero invariant projection.
The argument of \eqref{eq:fixedpos} using the displayed
shear gives $[X(E),u]\ge0$. Furthermore
\[
                     [X(E),U(E)]=\mathfrak m(c).
\]
Indeed the torus in \eqref{eq:orbitfib} fixes $U(E)$
since the full partition splits under each coordinate
grading.
The pairing is therefore the one at $t=1$, given
by \eqref{eq:digitpair}.
Enlarge $B$ in its coordinates to
a block $B'$ determining $E$.

Enumerate the equal fibres of $E$ on $B'$ to split off
an independent uniform complement. This gives
$[X(E),U(B')]=\mathfrak m(c)$. Since $X(E)$ is fixed
over $B'$, it is parallel to the full line there. Thus
\[
 \begin{aligned}
 [X(E),U_B^-]
 &=[X(E),U(B'\setminus B)\boxplus U_{B'}^-]\\
 &\ge [X(E),U(B'\setminus B)]-\mathfrak m(c)
 \ge-\mathfrak m(c).
 \end{aligned}
\]
The last inequality uses the fixed-test bound just proved.
Taking the cofinite limit proves \eqref{eq:arraymass}.

\begin{lemma}[Contact under a ramified change of variable]
Use\label{res:intram} the degree, depth, nodes, evaluation point $s$ and
test array $c$ of \eqref{eq:arrayjet}.
Let $f$ be a rational map over $\mathbb F_p$ of degree $m\ge1$.
For integers $e_v\ge0$ assume
\[
 e_v>0\ \Longrightarrow\ f(v)=v,\quad M_v\ge e_v,
 \qquad e_v=0\ \Longrightarrow\ a^v=0,
\]
where $M_v$ is the local multiplicity of $f$ at $v$.

Replace the slope
condition in \eqref{eq:arrayjet} by
\[
              a^v_{ij}-a^v_{i+1,j}\le e_v\mu
              \quad\text{on the parameter support of }c.
\]
Keep the other monotonicity conditions there, including the
one at infinity. At each node take data
\[
 z_v=\big((Z_v(a^v)\boxplus Z_v(b^v))\boxplus u_v\big)
                  \boxplus\lambda_v U_{B_v}^-,\qquad \lambda_v\ge0 ,
\]
where $u_v,B_v$ are as in \eqref{eq:arraymass}. The two
Taylor terms may use different integral lifts of $v$.
For $W=\mathcal I_N(z;s)$ we have
\begin{equation}\label{eq:arrayram}
 \begin{aligned}
 [W,Z_{f(s)}(c)]\ge{}&
 \sum_{v\in N}\big((a^v,c)+(b^v,c^\vee)-\lambda_v\mathfrak m(c)\big)\\
 &{}-m(H-H^\vee,c).
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
First take a single initial segment array as above. Pull the test
back by $f$.

For $e_v>0$ put $x=Z_v(a^v/e_v)$ and $\rho=e_v/M_v$.
Then $0<\rho\le1$ and $e_v x$ is the point of parameter
$\rho$ on the segment from $0$ to $M_v x$.
By concavity, $\ell_v(0,f^*\eta)=0$ and \eqref{eq:substjet}
with $f(v)=v$, we get
\[
 \ell_v(e_v x,f^*\eta)
 \ge \frac{e_v}{M_v}\ell_v(M_v x,f^*\eta)
 =e_v\ell_v(x,\eta)\ge(a^v,c).
\]
Indeed $(a^v_{ij}-a^v_{i+1,j})/e_v\le\mu$ on the
parameter support of $c$, so the slope estimate applies.
For $e_v=0$ the contribution of $a^v$ vanishes.
For every constant flag $\underline z$,
\[
 [\underline z,f^*\eta]=[f^*\underline z,f^*\eta]
 =[\underline z,\eta].
\]
Use \eqref{eq:jetincrement} successively in the order
$Z_v(b^v),u_v,\lambda_v U_{B_v}^-$, retaining the given
parentheses. The reversed pairing is valid for the lift
used in $Z_v(b^v)$, independently of the lift in $Z_v(a^v)$.
By \eqref{eq:arraymass} we obtain
\[
 \ell_v(z_v,f^*\eta)\ge
 (a^v,c)+(b^v,c^\vee)-\lambda_v\mathfrak m(c).
\]

By \eqref{eq:substd},
\[
 D(f^*\eta)\le m(H-H^\vee,c),\qquad
 (f^*\eta)(s)=Z_{f(s)}(c).
\]
The variational inequality and contraction of evaluation
give \eqref{eq:arrayram}. For general $c$ use the same
height slices of $c/\mu$ as in \eqref{eq:arrayjet}.
The right side is additive in the slices, and their
values at $f(s)$ are in one flat. Thus superadditivity
and passage to the limit give the claim.
\end{proof}

\subsection{The local calculation for the real layers}
\label{sec:foldlocal}\label{part:190}
We compute the real layers of Section~\ref{part:156} at
the three nodes $1,2,-1$. The norm bound of
Section~\ref{sec:higheval} and the contact inequality of
Section~\ref{sec:unequaljet} give the distance estimate
\eqref{eq:foldeq} at zero.

Take $J,D=J+2r$ as in \eqref{foldprofile}, and put
$L=uH'$, $v=\mu/L$. Assume $p>\max(10L,J+7)$.
On a parameter subset of
$5/7\le v\le 3/2$ take digit functions $z_j$ with
\[
 0\le z_j\le1,\qquad z_j\le r(z_j-z_{j+1}),\qquad
 z_h=0 .
\]
They may vanish on part of this set. Put
\[
 g_j=Lz_j,\quad
 d_j=(6\min(g_j,\mu)-3g_j-2\mu)_+,\qquad
 C_{ij}=3(D/2)g_j+(J/2-i)d_j .
\]
Write $\supp z=\{\mu:z_0(\mu)>0\}$. Let $W$ be the unnormalized evaluation with the same array
$Y_{ij}=(J-i+r)g_j$ in the Taylor basis at each node.
Then
\begin{equation}\label{eq:foldeq}
 d(W,Z_0(C))^2\le h(J+1)J^2
       \int_{\supp z}(\mu/p)^2\,\frac{\dd\mu}{\mu}.
\end{equation}

In particular $C_{ij}/(3LD)=F_i(z_j,v)$.
Replacing $v$ by the upper endpoint of a logarithmic cell
of width $\eta\le1/10$ contributes at most $4\eta$ in each
normalized entry, since the two slopes of the tent in $v$
are $4,-2$. The corresponding distance is bounded by
$4\eta\sqrt{(J+1)h\int_{\supp z}\dd\mu/\mu}$.

\paragraph{The upper bound for the norm.}
\begin{lemma}[Norm bound on the central cells]
For\label{res:sitfold} the digit functions $z_j$ and arrays $Y,C$ of
\eqref{eq:foldeq}, with $p>\max(10L,J+7)$, one has
\begin{equation}\label{eq:foldnorm}
 \|W\|^2\le (C,C)+
 h(J+1)J^2\int_{\supp z}(\mu/p)^2\,\frac{\dd\mu}{\mu}.
\end{equation}
\end{lemma}
\begin{proof}
At each digit and parameter the centered Taylor data have
common scalar weight $\omega=g_j/\mu\le7/5$. At scale
$q=p^a$ put $A=2\lfloor q\omega/2\rfloor$. A constant
map has score at most $-A$ by \eqref{score}. For a
nonconstant map write $p^b$ for the inseparable degree,
$D_0$ for the separable degree and $e_i$ for the contact
orders of the separable part with the three prescribed
values, taking $e_i=0$ at a missed value. The three values
lie in $\mathbb F_p$, so the original orders are $p^b e_i$.
Put $t=A/p^b$. By the Wronskian bound
\cite[Tag~0C1F]{stacks},
\[
 \frac{R_A}{p^b}
 =\sum_i e_i-2D_0-\sum_i|t-e_i|
 \le\#\{i:e_i>0\}-2-\sum_i|t-e_i|.
\]
Positivity forces all three contacts and
$|e_i-e_j|\le\sum_l|t-e_l|<1$. Thus $e_i=e$ and
$3e-2D_0=1$, so $e$ is odd. If $b>a$, then
$t\le7/(5p)<2/3$, which excludes positivity. For $b<a$
we have $R_A/q\le1/p$. If $b=a$, then $t\le7/5$ forces
$e=1$ for a positive score. Hence $D_0=1$ and the
separable part fixes three distinct points, so it is the
identity. Its positive contribution has limit
\[
 \lim_{a\to\infty}\mu(1-3|A/q-1|)_+
 =\mu(1-3|\omega-1|)_+=d_j .
\]
We use below the resulting bound
\[
 0\le \mu\Delta\le\max(d_j,\mu/p).
\]

Apply Proposition~\ref{res:intaffine} in degree $J$ with
$c_{vj}=rg_j$ and $w_{vj}=g_j$. These functions decrease
by the hypothesis on $z_j$. On each separated digit use the
common translation $(D/2)g_j$ and the centered family of degree
$J$ from Section~\ref{sec:higheval}. The squared norm of the
output on this digit is
\[
 \int_1^p\left((J+1)(3Dg_j/2)^2+
      \sum_{i=0}^J(J/2-i)^2(\mu\Delta)^2\right)
       \frac{\dd\mu}{\mu}.
\]
Indeed \eqref{centerinterp} adds the centered term in
the maximizing direction and the translation contributes
three copies.
One first computes with simple functions
for $g_j/\mu$ and then passes to the limit by contraction.

The gap changes by at most three times the change of the
common weight by \eqref{score}.
Distinct digits, and
disjoint pieces of the parameter, split as in the proof
of \eqref{eq:higheval}.
In \eqref{eq:rowupper} the mixed terms vanish since
\[
 \sum_{i=0}^J(J/2-i)=0,\qquad
 \sum_{i=0}^J(J/2-i)^2=\frac{J(J+1)(J+2)}{12}.
\]
Both gaps vanish off $\supp z$. On $\supp z$ one has
$(\mu\Delta)^2-d_j^2\le(\mu/p)^2$, so
\[
 \|W\|^2-(C,C)
 \le \sum_{j<h}\int_{\supp z}\sum_{i=0}^J
 (J/2-i)^2\big((\mu\Delta)^2-d_j^2\big)\,\frac{\dd\mu}{\mu}
 \le h(J+1)J^2\int_{\supp z}(\mu/p)^2\,\frac{\dd\mu}{\mu}.
\]
This proves \eqref{eq:foldnorm}.
\end{proof}

\paragraph{The contact at the output.}
The array $C$ decreases in $i$ and each entry, as a function
of $g_j$ at fixed $\mu$, has slopes at least
$3D/2-3J/2=3r$. Since $0\le d_j\le g_j$,
\[
 C_{ij}-C_{i,j+1}\ge3r(g_j-g_{j+1})\ge d_j
                     = C_{ij}-C_{i+1,j}.
\]
Thus $C$ satisfies \eqref{eq:diagonalstep}.
At every node use the split
\[
 a_{ij}=r g_j+(J-i)\min(g_j,\mu),\qquad
 b_{ij}=(J-i)(g_j-\mu)_+ .
\]
Both arrays are decreasing in $j$, the first has successive
differences in $i$ at most $\mu$, and the second decreases
in $i$. In \eqref{eq:arrayjet} the integrand paired with
$C$ has coefficient
\[
 (3a+3b^\vee-H+H^\vee)_{ij}
 =3Dg_j/2+(J/2-i)(6\min(g_j,\mu)-3g_j-2\mu).
\]
Put $u_j=6\min(g_j,\mu)-3g_j-2\mu$. Subtracting $C$
from this coefficient gives $(J/2-i)(u_j-d_j)$.
Its pairing with $C$ vanishes pointwise after summation,
since
\[
 (u_j-d_j)\sum_{i=0}^J(J/2-i)C_{ij}
 =(u_j-d_j)d_j\sum_{i=0}^J(J/2-i)^2=0 .
\]
The digit norm formula gives $\|Z_0(C)\|^2=(C,C)$. Thus
\[
 [W,Z_0(C)]\ge(C,C),\qquad
 d(W,Z_0(C))^2\le\|W\|^2-(C,C).
\]
Now Lemma~\ref{res:sitfold} gives \eqref{eq:foldeq}.

\paragraph{The upper comparison outside the central cells.}
Take $0<\gamma\le1/20$, $J=\lceil60r/\gamma\rceil$,
$\eta\le\gamma/100$, $h\ge r$, and the mesh from index
$k_-$ through $\lceil\log2/\eta\rceil-1$.
Take $r\ge1$ and $u=7/5$ as in Section~\ref{sec:shorten}.
Then throughout the mesh
\[
 v=\mu/L\le 2e^\eta/u<3/2 .
\]
Assume $p>\max(10L,J+7)$ and $p>10/\min_{\rm mesh}v$,
using the lower endpoint for the minimum.

In the central cells of \eqref{foldprofile} keep
$Y$ as above, with $z_j=(1-(i_0+j)/r)_+$ for a fixed
$i_0\in[0,r]\cap\Z$.
In all other mesh cells take
\[
      Y_{ij}=(J-i+2r-j)L\one_{j<r}.
\]
Off the mesh take zero. Divide the evaluation by $3LD$.
We show that it is controlled under translation by the
array $K'$ of \eqref{eq:twoexcess}, with $l=i$ and the
chosen $i_0$. The error is bounded by
\begin{equation}\label{eq:outercontrol}
 C(\eta+p^{-1})\sqrt{(J+1)h\int_{\rm mesh}\dd\mu/\mu}.
\end{equation}

We first describe the possible directions on an outside
cell. The weights are equal at the three nodes, with
$\omega=L/\mu$. Besides the error $\mu/p$ already considered,
the positive gaps in function units take the form
\[
 d=6\min(L,e\mu)-3L-2m\mu
   =\mu-3|L-e\mu|,\qquad 2m=3e-1 .
\]
Indeed in the notation of the proof of \eqref{eq:foldnorm},
$b>a$ gives $t\le\omega/p<1/10$, incompatible with
$|t-e|<1/3$ for an integer $e\ge1$. For $b<a$ the score
in function units is at most $\mu p^{b-a}\le\mu/p$.
For $b=a$ the separable part is a degree $m$ map $f$
fixing each node with multiplicity $e$. Here $t\to\omega$
as $a\to\infty$, so a positive limiting contribution requires
$|L/\mu-e|<1/3$. In particular $e$ is odd by $2m=3e-1$.

For completeness we construct all the directions used in
the lower bound. Fix an odd $e\ge1$ with
$|L/\mu-e|<1/3$ somewhere on the mesh. Thus
$m=(3e-1)/2<3p/20$. In the $2m+2=3e+1$ coefficients of
two degree-$m$ binary forms $F,G$ over $\mathbb F_p$ impose
\[
 (X-vY)^e\mid F-vG\qquad(v=1,2,-1).
\]
These are at most $3e$ homogeneous linear conditions.
For a
nonzero solution let $c$ be the degree of its common factor
and $c_v$ the orders of that factor at the three nodes.
After cancellation the map cannot be constant, since that
would require $c_v\ge e$ at two or more nodes and
$c\ge 2e>m$.

Its degree $m-c$ is less than $p$, so it
is separable.
Write $e_v$ for its contact order with the
target $v$ at $v$, taking zero if it misses that target.
At a node with $e_v>0$, the derivative of the quotient has
a zero of order at least $e_v-1$ and its denominator is a
unit. The nonzero Wronskian of the cancelled forms has
degree at most $2(m-c)-2$ in the affine chart. Thus
$\sum_v(e_v-1)_+\le2(m-c)-2$, giving
\[
 3e-c\le\sum_v(e-c_v)_+\le\sum_v e_v
             \le 2(m-c)+1=3e-2c .
\]
Hence $c=0$ and $e_v=e$ at all three nodes. The map $f=F/G$
is unique, since the cross product of two solutions has
degree $2m<3e$ and vanishes to order at least $e$ at each
node. In particular the direction $f(0)$ belongs to
$\mathbb P^1(\mathbb F_p)$, with the reversed basis used
if $G(0,1)=0$.

The sets $|L/\mu-e|<1/3$ are disjoint and only finitely many
meet the mesh. On the outside cells set
\[
 d=\begin{cases}
 \mu-3|L-e\mu| & \text{if }|L/\mu-e|<1/3,\\
 0 & \text{otherwise}.
 \end{cases}
\]
The map $f^{p^a}$ has degree $mp^a$ and contact order
$p^ae$ at each node, since the nodes are rational over
$\mathbb F_p$. With $t_a=2p^{-a}\lfloor p^a\omega/2\rfloor$,
its contribution in function units is
\[
 \mu\big(6\min(t_a,e)-3t_a-2m\big)
 =\mu(1-3|t_a-e|)\longrightarrow d .
\]
Together with nonnegativity and the upper estimate, this gives
\[
 d\le\mu\Delta\le\max(d,\mu/p).
\]

On a piece with $d>0$ use the basis at $f(0)$ and the array
\[
 C_{ij}=\left(3(2r-j+J/2)L+(J/2-i)d\right)\one_{j<r}.
\]
For $d=0$ use the same formula in the original basis.
For $e\ge3$ the two linear pieces of $\mu-3|L-e\mu|$
meet at their maximum $L/e$. For $e=1$ the formula is
$d/L=\min(3-2v,4v-3)$ when positive. Write $v_-,v_+$ for
the endpoints of an outside cell. Since $v_+/v_-=e^\eta$,
\[
 \begin{aligned}
 v_+>1+\gamma&\ \Longrightarrow\
 v\ge(1+\gamma)e^{-\eta}\ge1+\gamma-2\eta,\\
 v_-<1-\gamma&\ \Longrightarrow\
 v\le(1-\gamma)e^\eta\le1-\gamma+2\eta .
 \end{aligned}
\]
At least one alternative holds. Using $4\eta\le\gamma$ in
the second gives $d/L\le1-2\gamma+4\eta$ in both cases.
Consequently
\begin{equation}\label{eq:outsideweight}
 \frac{C_{ij}}{3LD}
 \le\frac{6r+(2-\gamma+2\eta)J}{3D}\one_{j<r}
 \le\frac{(2-4\gamma/5)J}{3D}\one_{j<r}.
\end{equation}
Here $6r\le\gamma J/10$. The array decreases in both indices
and satisfies \eqref{eq:diagonalstep} since $3L\ge d$.

\paragraph{Contact in the varying direction.}
Apply Lemma~\ref{res:intram} with $e_v=e$, $\lambda_v=0$
and $u_v=0$. On the piece of this map split
the input at each node into
\[
 a_{ij}=\big((2r-j)L+(J-i)\min(L,e\mu)\big)\one_{j<r},
 \qquad b_{ij}=(J-i)(L-e\mu)_+\one_{j<r}.
\]
The successive differences of $a$ in $i$ are at most
$e\mu$. Put the data from all other pieces into $b$,
which is decreasing in $i$ and $j$. They pair to zero
with the reversed test by disjointness.

Indeed, putting $a_0=\min(L,e\mu)$, we find for $j<r$
\[
 3a_{ij}+3b^\vee_{ij}
 =3(2r-j+J/2)L+(J/2-i)(6a_0-3L).
\]
Since $(H-H^\vee)_{ij}=2(J/2-i)\mu$, the coefficient
paired with $C$ is
\[
              3a+3b^\vee-m(H-H^\vee)=C
                 \quad (j<r).
\]
By \eqref{eq:arrayram} the pairing with this piece in the
indicated basis is at least $(C,C)$. On the piece $d=0$
the test is constant in $i$ and basis independent by
\eqref{eq:carry}. For this test, extended by zero, each
node contributes $(Y,C)$ and
\[
 3\sum_{i=0}^J Y_{ij}C_{ij}
 =3(J+1)(2r-j+J/2)L C_{0j}
 =\sum_{i=0}^J C_{ij}^2\qquad(j<r).
\]
Thus \eqref{eq:interporder} gives the same lower bound.
On the central cells use \eqref{eq:arrayjet} as before,
putting the data from all other pieces into the second
array. They contribute zero on the support of the test.

\paragraph{Combining disjoint parameters.}
Here are details justifying addition in different bases.
On a parameter set $S$ let $V_S$ have function $\one_S$
in every coordinate and digit.
This flag is the same in any
of the bases by \eqref{eq:carry}.

Its opposite from the
paragraph following \eqref{eq:cyclicsum} is likewise unchanged.
Any component supported off $S$ pairs to zero with both
$V_S,V_S^-$, by computing in the basis of that component.
The same holds for any iterated sum of such components,
by superadditivity and opposition.

Its pairing with an array
on $S$ in a single basis is therefore zero by
\eqref{eq:fixedpos} and \eqref{eq:arraycompare}, bounding
that array by a multiple of $V_S$.
All sums are fixed over
the full tuple.
In particular their squared norms add.

The same argument works on a pair of independent tuples
with $V_S$ on both copies.
For a component that is already
a sum on the two copies use the basis of each copy separately,
regarded as a single block diagonal basis.

Let $Z_*$ be the sum of the components obtained above,
including the central ones.
The separated norm computation
of \eqref{eq:foldnorm} applies with the new translation
$(2r-j+J/2)L$ on the outside digits $j<r$.

Indeed by \eqref{eq:digitpair} and the preceding orthogonality
the contribution of each piece to $\|Z_*\|^2$ is $(C,C)$
in its chosen basis. On the outside cells the only difference
in the upper bound for $\|W\|^2$ comes from the squared gaps,
and $0\le(\mu\Delta)^2-d^2\le(\mu/p)^2$. Combining this
with the central estimate gives
\[
 \|W\|^2-\|Z_*\|^2
 \le h(J+1)J^2\int_{\rm mesh}(\mu/p)^2\,\frac{\dd\mu}{\mu}.
\]
By superadditivity $[W,Z_*]\ge\|Z_*\|^2$. Since
$\mu/L<3/2$ and $J\le D$, we obtain
\[
 \frac{\operatorname{dist}(W,Z_*)}{3LD}
 \le \frac{\sqrt{\|W\|^2-\|Z_*\|^2}}{3LD}
 \ll p^{-1}\sqrt{(J+1)h\int_{\rm mesh}\frac{\dd\mu}{\mu}}.
\]

Changing $v$ to the upper endpoint on the central cells
adds at most the error already evaluated in \eqref{eq:foldeq}.

Finally, on each outside piece the retaining array
is constant across the coordinates in \eqref{eq:outsideweight}.
Its observation is unchanged by the Taylor change since
it records the same initial segments on the whole tuple.

Apply the shear in this common basis by
\eqref{eq:outsideweight}.
On the central pieces use the
self shear.
To justify the final regrouping let $x_i,y_i$
be the output and retaining flags on piece $i$, evaluated
on the first and second tuples respectively.
Use the same
order of pieces at both ends of the shear.

Write
\[
 x=\boxplus_i x_i,\qquad y=\boxplus_i y_i,\qquad
 z=\boxplus_i(x_i\boxplus y_i).
\]
The retaining pieces add in the original basis, so $y$ is
an array of zero invariant projection. At either end the
tuples are independent, giving $[x,y]=[x_i,y_j]=0$ for
all $i,j$ by \eqref{eq:resind}. By disjointness of the
parameters on one tuple and on the pair,
\[
 \|x\boxplus y\|^2=\sum_i(\|x_i\|^2+\|y_i\|^2)=\|z\|^2 .
\]
Expanding both arguments by superadditivity and using
the vanishing of the pairings for distinct pieces gives
\[
 [x\boxplus y,z]\ge\sum_i(\|x_i\|^2+\|y_i\|^2)=\|z\|^2.
\]
Thus $d(x\boxplus y,z)=0$,
without assuming that $x$ has zero invariant projection.
Each $x_i\boxplus y_i$ is unchanged by the shear, proving
\eqref{eq:outercontrol}.

\part{Local pairings and height comparisons}\label{pt:heights}
\section{The pairing at a finite place}\label{sec:rays}\label{part:191}
In this section we express the contribution of a finite place
$v$ to the degree of Section~\ref{sec:degree} in terms of a pairing
$b_v(Y,n)$. Here $Y$ is a global filtration and $n$ a local
lattice. We compare the pairing with its reduction modulo $v$
and study its variation under translation. Both estimates
enter the height calculation in Section~\ref{sec:twosets}.

\subsection{The local ray}\label{part:192}
A centered filtration $Y$ determines a ray from the integral
lattice of Section~\ref{sec:base}. The limit along this ray
defines $b_v(Y,n)$ and fixes its sign in \eqref{rayineq}.

At an unramified place $v=(p,\iota)$ write $\mathcal V_v$ for the integral lattice in one
coordinate and $L_v(S)$ for the lattice of a step $S$.
Denote the local depth translation by $[a]_v$, with positive $a$
contracting the lattice. The local space $\mathcal X_v$ of the
model has origin $o=\mathcal V_v$, and the mean of a local lattice
$n$ is
\[
 m_v(n)=\ell_v(n,\mathcal V_v)-\ell_v(\mathcal V_v,n),
\]
where $\ell_v$ here denotes local relative length.

For a centered finite filtration $Y$ put
\[
\iota_v Y=\bigvee_{\beta\in\R}[-\beta]_v L_v(Y_\beta).
\]
For arbitrary flags we first subtract their means.

\begin{lemma}[Local image of a filtration]
The\label{res:srayimage} map $\iota_v$ extends continuously to centered filtrations
of finite second moment. For such $Y,Z$ the images are centered and
\[
 d(\iota_v Y,\iota_v Z)\le\operatorname{dist}(Y,Z).
\]
The ray $\gamma_Y(t)=\iota_v(tY)$ satisfies
\[
 \gamma_Y(0)=o,\qquad d(\gamma_Y(s),\gamma_Y(t))=|t-s|\,\|Y\|
 \quad(s,t\ge0).
\]
\end{lemma}
\begin{proof}
We use the CAT(0) inequality
\begin{equation}\label{cat}
 d(n,[x,z]_s)^2\le(1-s)d(n,x)^2+s d(n,z)^2-s(1-s)d(x,z)^2
 \qquad(0\le s\le1),
\end{equation}
where $[x,z]_s$ is the point at fraction $s$ of the segment.
Here $d$ denotes local distance.

To verify these assertions use Section~\ref{sec:localcat} with
the normalized length at $v$. Before centering write $\Lambda_v$
for the displayed join. For a finite flag $P$ the lattices
$L_v(P_a)$ decrease with $a$ and are pure of normalized rank
$r(P_a)$. Thus the pure case of \eqref{eq:localintegral} gives
$m_v(\Lambda_v P)=m(P)$. Write $Q+s$ for adding $s$ to the
weights of $Q$. Then
\begin{align*}
 \ell_v(\Lambda_v P,[-s]_v\Lambda_v Q)
 &=m_v(\Lambda_v P+\Lambda_v(Q+s))-m(Q+s)\\
 &\le m(P\vee(Q+s))-m(Q+s)
   =\int_\R r(P_a,Q_{a-s})\dd a .
\end{align*}
Indeed
\[
 \Lambda_v P+\Lambda_v(Q+s)\subseteq\Lambda_v(P\vee(Q+s)),
\]
with equality if either flag is constant. Joining with a constant
of weight $c$ replaces precisely the steps at $a\le c$ by the
full space. For the joint weights $U,V$ of $P,Q$,
\[
 \int_\R r(P_a,Q_{a-s})\dd a
 =\int_\R\Pr(U\ge a,\ V<a-s)\dd a
 =\mathbb E(U-V-s)_+ .
\]
Summing the two orders and integrating over $s\ge0$ gives
\[
 d(\Lambda_v P,\Lambda_v Q)^2
 \le\mathbb E\big((U-V)_+^2+(V-U)_+^2\big)
 =\operatorname{dist}(P,Q)^2
\]
by \eqref{eq:metricdepth}, with equality for $Q=0$.
This also extends the uncentered map $\Lambda_v$ by
continuity. For centered $Y$ the triangle inequality gives
\[
 |u-t|\|Y\|\le d(\gamma_Y(u),\gamma_Y(t))
       \le \operatorname{dist}(uY,tY)=|u-t|\|Y\|.
\]
Finite approximation and completeness give all the claims
for flags of finite second moment.
\end{proof}

\paragraph{Rational flags at an unramified place.}
Let $E$ denote extension to $M$ and $f$ the residue degree at
$\PP=\ker\iota$.
\begin{lemma}[Extension at an unramified place]
For\label{res:srayscalars} bounded finite rational flags $P,Q$,
\begin{equation}\label{eq:rationaldistance}
 \ell_v(\Lambda_v EP,\Lambda_v EQ)=
 \ell_p(\Lambda_p P,\Lambda_p Q).
\end{equation}
Consequently extension preserves the normalized local distance.
In particular the local images of two partition paths and their
positive dilates are at their global distance.
\end{lemma}
\begin{proof}
Here $\Lambda_p$ uses the rational lattice at the prime $p$.
Choose $D$ bounding the absolute weights and an integer $n>2D$.
Both joins contain $[D]o$ and lie in $[-D]o$. After translation
by $[D]$ they lie between $[2D]o$ and $o$, so reduction modulo
$[n]o$ leaves both relative lengths unchanged.
Before projection to $\PP$, each step lattice is a direct sum
of $d$ identical rational lattices. The same holds for the
translated joins, since finite joins and translations commute
with direct sums.
The matrix $[e_n]$ on the copy index
is conjugate over $\Z/p^n$ to $\operatorname{diag}(1_f,0)$.

Indeed let $U,V$ lift bases of the image and kernel modulo $p$,
respectively. By the residue decomposition $U$ has $f$ columns.
For $e=[e_n]$ and $C=(eU,(1-e)V)$,
\[
 C\equiv(U,V)\pmod p,\qquad p\nmid\det C,\qquad
 eC\equiv C\operatorname{diag}(1_f,0)\pmod{p^n}.
\]

Any such matrix
on the copy index preserves a direct sum of identical submodules,
by applying integral lifts of the matrix and its inverse.
The relative length of the projected pair is therefore $f$
times the rational relative length, and division by $f$
proves \eqref{eq:rationaldistance}.

Apply this also to shifted flags, integrate as in
\eqref{eq:metricdepth}, and pass to limits by Lemma~\ref{res:srayimage}.
For clarity, let $P=\Phi(E_1)$ be a partition path. To identify
its continuous local image, round its weights down to mesh
$1/j$ and clip at $\pm j$, obtaining $P^{(j)}$. In the finite
join for $\Lambda_p P^{(j)}$ every term above the bottom
weight lies in $U(E_1)$ by the one-ray reconstruction
following Lemma~\ref{res:moddecrease}. Thus
\[
 \Lambda_p P^{(j)}\subset U(E_1)+[j]o,\qquad
 \ell_p(\Lambda_p P^{(j)},U(E_1))
 \le\ell_p(o,[-j]U(E_1))\longrightarrow0.
\]
Since $P^{(j)}\to P$ in second moment and local metric
convergence implies length convergence, $\Lambda_p P\subseteq
U(E_1)$. Both means are zero, so equality holds. Now apply
Lemma~\ref{res:smodtwo} to the two paths. Positive dilates
are themselves path flags.
\end{proof}

\begin{lemma}[Existence and comparison of local pairings]
For\label{res:rayexist} a centered direction $Y$ and a local point $n$ the following limit exists.
\begin{equation}\label{raylimit}
 b_v(Y,n)=\lim_{t\to\infty}
 \frac{t^2\|Y\|^2-d(n,\gamma_Y(t))^2}{2t}
 \qquad(m(Y)=0).
\end{equation}
For arbitrary $Y$ use its centered translate. For centered $Y,Z$
one has $|b_v(Y,n)|\le\|Y\|\,|n|$ with $|n|=d(n,o)$, and
the two comparisons in \eqref{rayineq} below.
\end{lemma}
\begin{proof}
Put $a=\|Y\|$, $u(t)=ta-d(n,\gamma_Y(t))$. By the triangle
inequality $u$ is nondecreasing and $|u(t)|\le |n|$. Hence
\[
 a u(t)-\frac{u(t)^2}{2t}\longrightarrow a\sup_{t>0}u(t)
 =b_v(Y,n),\qquad |b_v(Y,n)|\le a|n|.
\]
For $a>0$ this is $b_v(Y,n)=-a b_c(n)$, where
$c(s)=\gamma_Y(s/a)$ and $b_c$ is the Busemann function
of \cite[II.8, Definition~8.17 and Lemma~8.18]{bh}.
We next show
\begin{equation}\label{rayineq}
 [Y,Z]\le b_v(Y,\iota_v Z),\qquad
 d(n,\iota_v Y)^2\le |n|^2+\|Y\|^2-2b_v(Y,n)
\end{equation}
for centered $Y,Z$.
For $t\ge1$, Lemma~\ref{res:srayimage} and \eqref{cat} at fraction $1/t$ give
\begin{align*}
 d(\iota_v Z,\gamma_Y(t))^2
 &\le\|Z\|^2+t^2\|Y\|^2-2t[Y,Z],\\
 d(n,\iota_v Y)^2
 &\le (1-t^{-1})|n|^2+\|Y\|^2
 -\frac{t^2\|Y\|^2-d(n,\gamma_Y(t))^2}{t}.
\end{align*}
Apply \eqref{raylimit} to both inequalities.

In particular $b_v(\rho Y,\iota_v(tY))=\rho t\|Y\|^2$ for
$\rho,t\ge0$.
Also \eqref{eq:actionplace} applied to the join defining
$\iota_v$ gives $\gamma\gamma_Y(t)=\gamma_{\gamma Y}(t)$,
first for finite flags and then by continuity.
Hence
\[
 b_v(\gamma Y,\gamma n)=b_v(Y,n)
\]
by \eqref{raylimit}, since $\gamma$ preserves local distances.
\end{proof}
\subsection{The Lipschitz bound}\label{part:193}
We bound the variation of $b_v(Y,n)$ in each argument.
The estimate will allow us to replace $Y$ by a rational
approximation in Section~\ref{part:207}.

\begin{lemma}[Variation in both arguments]
For\label{res:raylip} centered $Y,Z$ and local points $n,n'$,
the mixed difference satisfies
\[
 \big|(b_v(Y,n)-b_v(Z,n))-(b_v(Y,n')-b_v(Z,n'))\big|
 \le\operatorname{dist}(Y,Z)d(n,n').
\]
In particular,
\[
 |b_v(Y,n)-b_v(Z,n')|
 \le |n|\operatorname{dist}(Y,Z)+\|Z\|d(n,n').
\]
\end{lemma}
\begin{proof}
We recall the proof of Reshetnyak's quadrilateral inequality
\cite[Proposition~2.4, (2.4)]{sturm}. For points $a,b,c,d$ in the local space put
\[
 Q(a,b;c,d)=d(a,d)^2+d(b,c)^2-d(a,c)^2-d(b,d)^2 .
\]
For $h=[a,d]_{1/2}$, \eqref{cat} gives
\[
 d(b,c)^2\le2d(b,h)^2+2d(c,h)^2
 \le\sum_{x=b,c}\big(d(x,a)^2+d(x,d)^2\big)-d(a,d)^2.
\]
Hence $Q(a,b;c,d)\le d(a,b)^2+d(c,d)^2$. Subdivide $ab,cd$
into $m,k$ equal parts respectively and sum over the $mk$ pairs.
The left side telescopes, giving
\[
 |Q(a,b;c,d)|\le(k/m)d(a,b)^2+(m/k)d(c,d)^2.
\]
Here the opposite sign follows on interchanging $a,b$. Taking
$k/m\to d(c,d)/d(a,b)$ gives $2d(a,b)d(c,d)$ as upper bound,
with the cases of a zero distance immediate.

For $t>0$ denote the quotient in \eqref{raylimit} by
$B_t(Y,n)$. Then
\[
 \begin{aligned}
 &B_t(Y,n)-B_t(Z,n)-B_t(Y,n')+B_t(Z,n')\\
 &\qquad=\frac{Q(n,n';\gamma_Y(t),\gamma_Z(t))}{2t}.
 \end{aligned}
\]
By nonexpansion $d(\gamma_Y(t),\gamma_Z(t))\le
t\operatorname{dist}(Y,Z)$. The quadrilateral bound and
\eqref{raylimit} give the mixed estimate. Taking $n'=o$
bounds variation in the direction, since $b_v(Y,o)=0$.
Taking one direction zero bounds variation in the local
point. Adding the two bounds proves the assertion.
\end{proof}
\subsection{Integration over the steps}\label{part:194}
For a filtration with finitely many jumps, the limit in
Section~\ref{part:192} is a sum of signed relative lengths.
We compute this sum first for a bounded lattice and then pass
to the limit.

Write $\chi_v(A,B)=\ell_v(A,B)-\ell_v(B,A)$ and put
\[
 \partial_v(S,n)=\lim_{\phi\to\infty}
 \chi_v\big(n\cap[-\phi]_v L_v(S),L_v(S)\big).
\]
\begin{lemma}[Integration of the step contributions]
For\label{res:rayint} $m_v(n)=0$ and $Y$ of finite range we have
\begin{equation}\label{intpair}
 b_v(Y,n)=\int_\R\partial_v(Y_\beta,n)\dd\beta .
\end{equation}

\end{lemma}
\begin{proof}
First let $D_\phi=[-\phi]_v L_v(S)$, $\phi\ge0$.
Purity gives $o\cap D_\phi=L_v(S)$. The signed length
$\chi_v(n\cap D_\phi,L_v(S))$ is nondecreasing in $\phi$,
and contraction under intersection gives
\[
 -\ell_v(o,n)\le\chi_v(n\cap D_\phi,L_v(S))\le\ell_v(n,o).
\]
Thus the limit exists even without centering. For $S=0$
the expression is identically zero.
For the full step it is $\chi_v(n\cap[-\phi]_v o,o)$.
Since $o\subseteq[-\phi]_v o$ for $\phi\ge0$, this equals
\[
 m_v(n)-\ell_v(n,[-\phi]_v o)\longrightarrow m_v(n)=0
\]
by integrability of the relative depths. Thus only the bounded
interval between the extreme weights contributes, and translating
all weights leaves the integral unchanged.

To prove the formula first suppose $[D]o\subset n\subset[-D]o$.
Put $T=\iota_v(tY)$, $W_s=[s]T$ and center $Y$. In the
difference of \eqref{eq:metricdepth} for $(o,T)$ and $(n,T)$
one can combine the two half-lines. For $s\ge0$,
$\chi_v(o,W_s)=\chi_v(n,W_s)$ and translation gives
\[
 \begin{aligned}
 \ell_v(T,[-s]o)-\ell_v(T,[-s]n)
 &=\ell_v(W_s,o)-\ell_v(W_s,n)\\
 &=\ell_v(o,W_s)-\ell_v(n,W_s).
 \end{aligned}
\]
The other two terms use $W_{-s}$, so
\begin{align*}
 \tfrac12\{d(o,T)^2-d(n,T)^2\}
 &=\int_\R\{\ell_v(o,W_s)-\ell_v(n,W_s)\}\dd s\\
 &=\int_\R\chi_v(n\cap W_s,o\cap W_s)\dd s .
\end{align*}
The second equality follows by subtracting
$\ell_v(C,W_s)=\chi_v(C,C\cap W_s)$ for $C=o,n$ and using
$\chi_v(o,n)=0$. Write $\mathcal A$ for the finite set of
weights of $Y$. At $s=t\beta$ the join reduces to
\[
 W_s=\bigvee_{\alpha\in\mathcal A}
             [t(\beta-\alpha)]L_v(Y_\alpha),
\]
since on each constant interval of steps its right endpoint
gives the largest translate. If $|\beta-\alpha|>D/t$ for all
$\alpha\in\mathcal A$, write $W_s=A+B$, using $\alpha>\beta$
for $A$ and $\alpha<\beta$ for $B$.

Then
\[
 [-D]L_v(Y_\beta)\subseteq A\subseteq[-H]L_v(Y_\beta),
 \qquad B\subseteq[D]o
\]
for some $H\ge D$. For $C=n,o$ we have $B\subseteq C$,
so modularity gives
\[
 C\cap W_s=(C\cap A)+B,\qquad
 C\cap A=C\cap[-D]L_v(Y_\beta).
\]
The second equality follows by intersecting the bounds
on $A$ with $[-D]o$ and using purity.
Put $U=n\cap A$ and $V=o\cap A$. Since $A\cap B\subseteq U\cap V$,
modularity gives $(U+B)\cap A=U$ and $(V+B)\cap A=V$. Contraction
under intersection and sum yields
\[
 \ell_v(U,V)\le\ell_v(U+B,V+B)\le\ell_v(U,V)
 \le\ell_v(n,o)<\infty .
\]
The same holds in the reverse order. Hence
$\chi_v(n\cap W_s,o\cap W_s)=\chi_v(U,V)$.

Indeed for $\phi\ge D$, purity gives
$[-\phi]L_v(Y_\beta)\cap[-D]o=[-D]L_v(Y_\beta)$.
Hence $U=n\cap[-\phi]L_v(Y_\beta)$ and $V=L_v(Y_\beta)$.
Thus the integrand equals $\partial_v(Y_\beta,n)$.
It vanishes outside the
extreme weights enlarged by $D/t$.
For $t\ge1$ the enlargement by $D$ suffices and the
integrand is bounded in absolute value by $\ell_v(n,o)+\ell_v(o,n)$. Divide by $t$,
substitute $s=t\beta$ and apply dominated convergence.
For arbitrary centered $n$ put
$n_D=(n\cap[-D]o)+[D]o$ and $n'_D=[m_v(n_D)]n_D$.
By Section~\ref{sec:localcat}, $n_D\to n$ in distance and in
length, so $m_v(n_D)\to0$. Recentering moves $n_D$ by
$|m_v(n_D)|$, hence the bounded centered $n'_D$ also tend to
$n$. For any local $n,n'$ the difference of the two cutoff
expressions for $S$ is $\chi_v(n\cap D_\phi,n'\cap D_\phi)$.
Passing to the limit after contraction yields
\[
 |\partial_v(S,n)-\partial_v(S,n')|
 \le\max\{\ell_v(n,n'),\ell_v(n',n)\}\le d(n,n').
\]
For $n,n'_D$ the extreme steps contribute zero. We can
therefore pass to the limit in the finite sum and on the
left by Lemma~\ref{res:raylip}.
Translating the weights back does not change the integral.
\end{proof}
\subsection{Comparison with the first residue layer}\label{sec:rayred}\label{part:195}
The first residue layer gives an upper bound for the integral
in Section~\ref{part:194}. The error in \eqref{eq:upperray}
is independent of the dilation $s$, a fact used in
Section~\ref{sec:localrules}.

\begin{lemma}[Reduction at the first layer]
For\label{res:rayred} centered $Y,Z$ and $s\ge0$,

\begin{equation}\label{eq:upperray}
 b_v(Y,\iota_v(sZ))\le s[\overline Y,\overline Z]+2\|Y\|.
\end{equation}
The error is uniform in $s$.

\end{lemma}
\begin{proof}
For a step $S$ put $S^0=L_v(S)$, $o=\mathcal V_v$ and suppress
the subscript $v$ on translations. Use the saturation and
reduction rules of the local lattice model in the form
\[
 [-a]S^0\cap o=S^0\quad(a\ge0),\qquad
 \ell_v\big((S^0+[1]o)\cap(T^0+[1]o),[1]o\big)
       =r(\overline S\cap\overline T).
\]
Indeed purity gives $S^0\cap[a]o=[a]S^0$, and translation
by $[-a]$ gives the first identity. For the second, use the
intersection formula following Lemma~\ref{res:sflred}. The
length is divided by the residue degree, since before division
the intersection splits after scalar extension into that many
components of equal rank.

Suppose $W$ has integral weights. Shift them all by an integer
so that the resulting filtration $U$ has weights in $[0,N]$.
The uncentered test lattice is
\[
 n=\bigvee_{j=0}^N[-j](U_j)^0,\qquad
 o\subseteq n\subseteq[-N]o .
\]
Here $U_j$ denotes the step at level $j$. For $1\le j\le N$ let
$A_j=n\cap[-j]S^0$ and $A_0=S^0$. Saturation gives
$A_j\cap[1-j]o=A_{j-1}$. Splitting the defining join at $j$ gives
\[
 n\subseteq[1-j]o+[-N](U_j)^0,\qquad
 [j]A_j\subseteq S^0\cap\big([1]o+(U_j)^0\big).
\]

For the second inclusion use $[j]A_j\subseteq S^0\subseteq o$
and, by modularity and saturation,
\[
 o\cap\big([1]o+[-(N-j)](U_j)^0\big)
 =[1]o+\big(o\cap[-(N-j)](U_j)^0\big)=[1]o+(U_j)^0 .
\]
Now $[j]A_{j-1}=[j]A_j\cap[1]o$. Relative length is
measured modulo this intersection, so
\[
 \ell_v(A_j,A_{j-1})=\ell_v([j]A_j,[1]o)
 \le r(\overline S\cap\overline{U_j}).
\]
For $\phi\ge N$ the intersection defining $\partial_v(S,n)$
equals $A_N$ by saturation. Thus
\[
 \partial_v(S,n)=\sum_{j=1}^N\ell_v(A_j,A_{j-1}),\qquad
 \partial_v(S,[m(U)]n)=\partial_v(S,n)-m(U)r(S).
\]
Indeed, for $c=m(U)$ and $\phi\ge N$,
\[
 [c]n\cap[-\phi]S^0=[c]\big(n\cap[-(\phi+c)]S^0\big)=[c]A_N .
\]
Insert $[c]S^0$ between $[c]A_N$ and $S^0$ in the signed
length. Translation preserves $\chi_v$ and
$\chi_v([c]S^0,S^0)=-c\,r(S)$ by purity.
Since $[c]n=\iota_v W$, we get
\[
 \partial_v(S,\iota_v W)
 \le\sum_{j=1}^N r(\overline S\cap\overline{U_j})-r(S)m(U)
 =m_{\overline S}\big((\overline W)^{\rm cen}\big).
\]
Here the superscript denotes centering. In the restricted
moment of Section~\ref{sec:filadd}, $\overline U$ contributes
$r(\overline S\cap\overline{U_j})$ on $(j-1,j]$, and centering
subtracts $m(U)r(S)$ by rank preservation. For $Y$ with
weights $a_1>\cdots>a_q$, put $P=(\overline W)^{\rm cen}$.
Then $m(P)=0$ and
\[
 \int_\R m_{\overline{Y_\beta}}(P)\dd\beta
 =\sum_{i<q}(a_i-a_{i+1})m_{\overline{Y_{a_i}}}(P)
 =[\overline Y,P].
\]
The full and zero steps contribute zero. Thus \eqref{intpair} gives
\[
 b_v(Y,\iota_v W)\le[\overline Y,(\overline W)^{\rm cen}]
\]
for finite $Y$.

For finite $Z$ round $sZ$ down to integral weights $W$,
so $W_\beta=(sZ)_{\lceil\beta\rceil}$. The squared error
is at most one since the total rank is one.
Reduction preserves ranks and hence means and norms. Also
$\overline{S\cap T}\subseteq\overline S\cap\overline T$,
so it can only increase the pairing. Indeed the mixed
moment expansion in Section~\ref{sec:filadd} has nonnegative
coefficients on the intersection ranks, the products of
successive weight differences. Thus reduction is nonexpanding.
Centering is also nonexpanding, so
\[
 \max\{d(\iota_v W,\iota_v(sZ)),
 \operatorname{dist}((\overline W)^{\rm cen},s\overline Z)\}
 \le\operatorname{dist}(W,sZ)\le1.
\]
Lemma~\ref{res:raylip} and the quadrilateral inequality give
\[
 b_v(Y,\iota_v(sZ))\le b_v(Y,\iota_v W)+\|Y\|
 \le s[\overline Y,\overline Z]+2\|Y\|.
\]
Approximate $Y,Z$ by centered finite flags for each fixed
$s$. Both sides converge by Lemmas~\ref{res:srayimage}
and~\ref{res:raylip} and contraction under reduction. The limiting error $2\|Y\|$ is independent of $s$.
\end{proof}
\subsection{Enlarging a test by an independent random variable}
\label{sec:rayadd}\label{part:196}
We estimate the effect of adjoining a summand to the local
test of Section~\ref{part:195}. When the summand is independent
of the original test, the error term vanishes.

Write $b(y;x)=b_v(y,\iota_v x)$ for centered inputs.
\begin{lemma}[Enlargement of a local test]
For\label{res:rayplus} centered $x,y,u$,
\begin{equation}\label{eq:rayplus}
 b(y;x\boxplus u)\ge b(y;x)+[y,u]
          -\|y\|\sqrt{2(b(u;x)-[u,x])}.
\end{equation}
\end{lemma}
\begin{proof}
For $0<s<1$ set $m_s=[\iota_v x,\iota_v(u/s)]_s$.
By \eqref{cat}, for each $t>0$ the expression before the
limit in \eqref{raylimit} is concave in the local point,
hence so is $b_v(y,\cdot)$. Using \eqref{rayineq} gives
\[
 b_v(y,m_s)\ge(1-s)b(y;x)+s b(y;u/s)
                      \ge (1-s)b(y;x)+[y,u].
\]
Put $z=\iota_v(x\boxplus u)$. In the joint law of
$x,u$ with weights $a,b$, the three flags
$x\boxplus u,x,u/s$ have weights $a+b,a,b/s$,
respectively, by \eqref{eq:lowerset} and \eqref{eq:rankadd}
for finite flags and by approximation for the distance
identities in general. Thus nonexpansion for the first two
distances and \eqref{raylimit} with $t=s^{-1}$ for the
third give
\begin{align*}
 d(z,\iota_v x)^2&\le\|u\|^2,\\
 d(z,\iota_v(u/s))^2
 &\le\|x\|^2+(s^{-1}-1)^2\|u\|^2-2(s^{-1}-1)[x,u],\\
 d(\iota_v x,\iota_v(u/s))^2
 &=s^{-2}\|u\|^2-2s^{-1} b(u;x)+o(s^{-1}).
\end{align*}
Apply \eqref{cat} with vertex $z$. The coefficient of
$\|u\|^2$ is
$(1-s)+s(s^{-1}-1)^2-s(1-s)s^{-2}=0$, leaving
\[
 d(z,m_s)^2\le s\|x\|^2+
        2(1-s)(b(u;x)-[u,x])+o(1).
\]
By Lemma~\ref{res:raylip},
\[
 b_v(y,z)\ge (1-s)b(y;x)+[y,u]-\|y\|d(z,m_s).
\]
By \eqref{rayineq} the difference $b(u;x)-[u,x]$ is
nonnegative. Taking the upper limit in the squared distance
bound and then the lower limit on the right gives
\eqref{eq:rayplus}, also when this difference vanishes.
\end{proof}
\begin{lemma}[An independent summand]
Let\label{res:rayind} $x,y$ be centered and $u$ a nonnegative
multiple of a rational partition path on a finite block
disjoint from a finite block supporting $x$. Alternatively,
let the path be defined on a finite observation independent
of a finite observation over which $x$ is fixed. Then
\begin{equation}\label{eq:rayind}
 b(u;x)=[u,x]=0,\qquad
 b(y;x\boxplus u)\ge b(y;x)+[y,u].
\end{equation}

\end{lemma}
\begin{proof}
In the second case match the joint fibers with those of
copies on disjoint blocks as before Lemma~\ref{res:fljoint}.
Transport $y$ by the same permutation. The operations commute
with transport and both pairings are invariant by
Lemma~\ref{res:rayexist} and the global isometry, so the
first case suffices.

On disjoint blocks take $N=2^k$ copies $u_i$ of $u$, all
outside the block of $x$. By the product law of
Section~\ref{sec:changelimits},
\[
 u_*=\mathop{\boxplus}_{i=1}^N u_i,\qquad
 \|u_*\|^2=N\|u\|^2.
\]
Group the copies in pairs and repeat on the resulting sums.
At each stage the two summands $a,b$ in a pair are the
same multiple of partition paths on disjoint blocks, with
$[a,b]=0$, and $a\boxplus b$ is that multiple of the product
path. For $t>0$ put $z=\iota_v(t(a\boxplus b))$.
By Lemma~\ref{res:srayscalars} the distance between
$\iota_v(2ta)$ and $\iota_v(2tb)$ equals
$2t(\|a\|^2+\|b\|^2)^{1/2}$. Globally $t(a\boxplus b)$
is the midpoint of $2ta,2tb$ by Proposition~\ref{res:netmetric}
and continuity. Thus nonexpansion bounds both local distances
to $z$ by half the endpoint distance. Equality in the triangle
inequality places $z$ at the local midpoint. For any fixed
local point $w$, \eqref{cat} gives
\[
 d(w,z)^2\le
 \tfrac12\sum_{c=a,b}d(w,\iota_v(2tc))^2
 -t^2(\|a\|^2+\|b\|^2).
\]
Since $\|a\boxplus b\|^2=\|a\|^2+\|b\|^2$, subtract the
inequality from $t^2\|a\boxplus b\|^2$, divide by $2t$
and use \eqref{raylimit} with parameters $t$ and $2t$ to get
\[
 b_v(a\boxplus b,w)\ge b_v(a,w)+b_v(b,w).
\]
Now set $w=\iota_v x$. Each permutation taking the original
block of $u$ to a fresh copy can be chosen to fix the block
of $x$ pointwise. By equivariance and iteration,
$b(u_*;x)\ge\sum_i b(u_i;x)=N b(u;x)$.
Since $\sigma u=u$ for $\sigma\in G$, \eqref{eq:invtrace} and
disjoint support give $[x,u]=m(x)m(u)=0$. Thus by \eqref{rayineq},
\[
 0\le b(u;x)\le N^{-1}b(u_*;x)\le N^{-1/2}\|u\|\|x\|.
\]
Let $k\to\infty$ and apply Lemma~\ref{res:rayplus}.
\end{proof}
In particular put $x_0=x$ and $x_i=x_{i-1}\boxplus u_i$.
If each new path is defined on a finite observation independent
of the accumulated observation over which $x_{i-1}$ is fixed, then
\[
 b(y;x_q)\ge b(y;x)+\sum_{i=1}^q[y,u_i].
\]
Indeed, starting with an observation fixing $x$, adjoin each
new observation to the tuple. Any permutation preserving this
tuple fixes every preceding summand and hence the successive sums.
There is no independence requirement on $y$.

\subsection{Selecting primes for a decrease of the side}
\label{sec:saveprime}\label{part:197}
To decrease several sides at once in Section~\ref{sec:savebox},
we need a prime that works for all placements of the same
product. We first average the pairing over the available primes
and then use invariance under permutations.

Over $\Q$ put
\[
 T=\mathcal T,\qquad \beta=H',\qquad
 y_i=\beta e^{i\eta}\ (0\le i\le K),\qquad y_K\le(21/10)\beta .
\]
On each $(y_i,y_{i+1}]$, the functions $a_\alpha(j,\cdot)$
are constant, with
$1\ge a_\alpha(0,\mu)\ge a_\alpha(1,\mu)\ge\cdots\ge0$.
They vanish for $j\ge n$ or $\mu\notin(y_0,y_K]$.

Define
\[
 I(a)=\sum_{j<n}\int a(j,\mu)\,\dd\mu=\beta W(a),
       \qquad t=n y_K .
\]
There are $k$ entries, with dyadic sides $q_\alpha$, and
$N$ independent copies. Write $m=kN$. The following size
conditions suffice:
\begin{gather*}
 100\le z,\quad n\log Y_{\rm sc}\le z,\quad
k,K,z\le S,\quad 0<\eta\le z^{-3}/4,\quad
 S^{25}\le N\le S^{C_0},\\
 Y_{\rm sc}^n(\beta T)^{C_1}\le q_\alpha\le e^z .
\end{gather*}
Here $C_0$ is fixed.
Take $T$ larger than the required
fixed powers of $S$, then $\beta$ larger than the required
fixed powers of $T$, with $\log(\beta T)=O(\log x)\le S$,
and use the prime mass and interval conditions of
Section~\ref{sec:scalarchange} with sufficiently large
fixed powers.

Fix all exponents before choosing the scales. Take
$C_2$ sufficient for \eqref{eq:singlelower} and set
\[
 C_1>2C_2+100,\qquad
 \Omega_\alpha=q_\alpha 2^{-\lceil C_2\log_2 T\rceil}.
\]

Use the direct realizations of Section~\ref{sec:smallcell} at
precision $T^{40}$. With $b_{\rm f}$ denoting the exponent $b$
of Section~\ref{sec:highproof}, put
\[
 c=40b_{\rm f},\qquad e_*=T^{-c},\qquad
 \tau_*=(T^{40})^{-4b_{\rm f}-4}=T^{-4c-160}.
\]
Take $b_{\rm f}$ large enough for the scalar case of
Corollary~\ref{res:jsingle}. For independent uniforms $X_{\alpha l}$
of sides $q_\alpha$ let $P_l$ be the sum of these realizations
in copy $l$ and $P=\boxplus_l P_l$. For a subset $A$ of the $k$ indices
and a prime $p\in[T/4,T]$ put
\[
 V_p(X)=t\mathop{\boxplus}_{\alpha\in A,\ l\le N}
 U\big(\widetilde X_{\alpha l}\bmod p,\
       \lfloor\widetilde X_{\alpha l}/\Omega_\alpha\rfloor\big).
\]
Here $U$ on a possibly nonuniform index means the observation
of the partition into its fibers.
\begin{proposition}[Selection of one prime]
For\label{res:primechoice} every set $\mathcal P\subseteq [T/4,T]$ of primes with
$L=\sum_{p\in\mathcal P}\log p\ge T/8$, some $p\in\mathcal P$
satisfies, simultaneously for all placements,
\begin{equation}\label{eq:saveprime}
 b_p(P;V_p(X))\ge N\sum_{\alpha\in A} I(a_\alpha)
                             -2m\beta/z^2.
\end{equation}
\end{proposition}
\begin{proof}
As in Section~\ref{sec:rayadd}, the second argument after
a semicolon denotes its local image.

On a common finite refinement every tuple of input values
has the same number of preimages, by independence and
uniformity. Matching these fibers gives a single pattern
permutation $\sigma$ carrying one placement to the other.
Both the direct realizations and the partitions defining
$V_p$ commute with this permutation. Thus
\[
 b_p(\sigma P;\sigma V_p(X))=b_p(P;V_p(X))
 \qquad(p\in\mathcal P).
\]
It suffices to work on disjoint coordinate blocks.
If $n=0$ or $A=\varnothing$,
then $V_p=0$ and \eqref{eq:saveprime} holds for every $p$.
Assume $n,k\ge1$ and $A\ne\varnothing$.

\textit{Two precisions on the same mesh.} 
For each copy we construct a rational approximant $Y_l$ with
\[
 d(Y_l,P_l)\le S^{-30},\qquad
 \max\{\operatorname{rad}(Y_l),\operatorname{ht}(Y_l)\}
 \le\beta S^{C_3}
\]
for a fixed $C_3$. Apply \eqref{rectsum} at scale $S$ with
individual precision $S^{-40}$.

Use the same auxiliary prime measure for both precisions. We have
\[
 Y_{\rm sc}=2Y_0,\qquad
 n\log Y_{\rm sc},\log q_\alpha,K\le S,\qquad
 q_\alpha/Y_{\rm sc}^n\ge(\beta T)^{C_1}.
\]
Use exponent $40$ at scale $S$ for the coarse realizations.
For the fine realizations retain the construction of
Section~\ref{sec:primes} at scale $T^{40}$ with exponent
$b_{\rm f}$. Thus the two rectangle parameters are
\[
 S^{43},\qquad (T^{40})^{b_{\rm f}+3}=T^{c+120}.
\]
For $b=y_i$ on cell $i$ we have $e^\eta<1.09$
and $\beta\le b\le21\beta/10$. If $C_{\rm r}$ denotes the
rectangle exponent, choose the powers so that
\[
T^{(c+120)C_{\rm r}}\le\beta,\qquad
 (21\beta/10)^{C_{\rm r}}\le\min(Y_0,\Lambda),\qquad
\zeta\le T^{-(c+120)C_{\rm r}} .
\]
Taking $C_1>C_{\rm r}+2$ gives
$Y_{\rm sc}^n b^{C_{\rm r}}\le q_\alpha$ at both precisions.
These choices apply unchanged to every decreasing array on the
mesh with values in $[0,1]$, including all means used below.

Apply Lemma~\ref{res:sfltwice} with scale $S$, constant
index, $e=S^{-40}$ and $G$ the larger approximation bound,
increased to at least $100T^{40}$. Use the larger prime
mass bound $\Lambda\ge(G/e_*)^{20}$, since $e_*\le e$.
For one entry the excluded weights for the two realizations
and the comparison total at most $e+e_*+3e<1$.
The coarse tolerance in \eqref{eq:scalarname} is $S^{-164}$.
For the fine realization keep $\tau_*$, also when comparing
two different arrays below. Take the power of $T$ in $\beta$
at least $4c+481$, so that
\[
 10Y_{\rm sc}^n/q_\alpha\le10(\beta T)^{-C_1}
 \le T^{-4(c+120)}\le\tau_*\le S^{-172}.
\]
Thus even the original rectangle tolerances suffice. At a remaining
auxiliary prime $P$, use the same complete periods of $P^n$ and
the same uniform redraw on the remainder. The mismatch probability
is at most $Y_{\rm sc}^n/q_\alpha$.
Both residue observations thus have distance at most $e$
from the same digit flag. Formula~\eqref{eq:twicereduce}
bounds the distance before reduction by $2e+14e=16e$.
The auxiliary prime here may depend on the entry.

Round the coarse rational approximants at spacing $S^{-40}$
and sum within one copy. Each rounding adds at most $2e$
in distance and does not increase ordinary height by
Lemma~\ref{res:rounding} with zero tests. Center at the end.
Contraction gives total error at most
$k(16e+e+2e)\le 19S^{-39}\le S^{-30}$.
We give the height calculation below.
The distinction between
these two precisions allows division by $L$ below.

For rational grids $X,Y$ we use the inequality
\begin{align}
 \mathcal H(X\boxplus Y)
 &\le\mathcal H(X)+\mathcal H(Y)+C R\log(2R/h),\notag\\
 \mathcal H(X)&=\operatorname{ht}(X)-
        \sum_{p\in\mathcal P}(\log p)b_p(X;v_p),
 \label{eq:ratshift}
\end{align}
where $R,h$ are common radius and spacing and $v_p$ are
any centered tests.
This is Proposition~\ref{res:smoriginalgrid} over $\Q$
with the original origins, tests $v_p$ at $p\in\mathcal P$
and zero tests elsewhere. In fact the integral of the step
function $\chi$ in Lemma~\ref{res:supermod} is
$-\mathcal H$ by \eqref{intpair}, since the local weight
is $\log p$. The comparison of the two chains therefore
gives $C=96$. As $\chi(0)=\chi(\mathcal V)=0$,
scalar shifts leave $\mathcal H$ unchanged.
Approximants may thus be rounded by a translated
mesh of no greater height and returned to the common
mesh, with distance error at most $2h$ per input.

\textit{Integer depths.} 
First suppose $a_\alpha(j,\mu)=\one_{j<f_\alpha(i)}$
on cell $i$. Apply \eqref{eq:singlelower} over $\Q$, with
$\pi=p$, $\mathfrak n=(p)$, no extra indices, and cap $t$
for $\alpha\in A$, zero otherwise. The upper endpoint
is $y_K$. More explicitly, let $c_0$ cover the powers in
the proof of \eqref{eq:singlelower} over $\Q$ and take
$C_2\ge c_0+2$. For large $T$ we have
\[
 \frac{q_\alpha}{\Omega_\alpha}\ge T^{c_0},\qquad
 \Omega_\alpha\ge\frac{Y_{\rm sc}^n(\beta T)^{C_1}}{2T^{C_2}}
              \ge pT^{c_0},\qquad
 \beta/T\le t\le(21/10)n\beta\le\beta T .
\]
In particular, with $q'=q_\alpha$ the hypotheses of
Lemma~\ref{res:skerboxes} hold, as
$\mathrm N\mathfrak n=p$ and $\log q'\le z\le T$.
In applying that lemma to entry $\alpha$, its old side
$q'$ is $q_\alpha$, and its scale for the auxiliary realizations
on $Q_1,Dh^2$ is $T^3$. Choose the exponent $a_S$ of the local
change first, then $40b_{\rm f}>6a_S+100$, so that
\[
 \tau_* \le (T^3)^{-4a_S-4}.
\]
Use the side exponents of Lemma~\ref{res:skerboxes} for these
choices. The first coupling in the scalar case there has
tolerance $\tau_*$, so the original direct realizations are
unchanged.

Only after the local estimate will we use the approximants
at scale $S$. Since $y_i\ge\beta\ge3y_K/p$ and
$y_i f_\alpha(i)\le ny_K=t$, the part $V_{pl}$ of $V_p$
in copy $l$ satisfies
\[
 b_p(P_l;V_{pl}\boxplus r_p)
 \ge \gamma=\sum_{\alpha\in A}\sum_{i<K}\eta y_i f_\alpha(i)
                     -k\beta/(2T).
\]
Indeed for $f_\alpha(i)>0$ and $\alpha\in A$ the minimum
in Lemma~\ref{res:skerstairs} is
$\min(y_i,t/f_\alpha(i))=y_i$. The cells of depth zero
and entries outside $A$ contribute zero. The test $r_p$ of
\eqref{eq:actualr} uses fresh coordinates common to every copy.
Since the maximum coefficient is $t\le\beta T$,
$\|r_p\|,\|V_{pl}\boxplus r_p\|\le B=10t\sqrt{kz}$.
In particular $B\le21\beta S^2$. Corollary~\ref{res:jsingle}
proves \eqref{eq:singlelower} using the individual realizations
and the congruence comparison, before any height estimate for
decreasing sides.

For each $l$ move the extra coordinates of $Y_l$ to a
separate block by a permutation fixing the inputs of copy
$l$, hence also $P_l$. Round on the grid of spacing
$h=S^{-40}N^{-3}$, retaining the notation $Y_l$.
For its centering $Y_l^\circ$ we have
$d(Y_l^\circ,P_l)\le S^{-30}+2h\le2S^{-30}$.
For each $p$ place the common $r_p$ outside all these blocks
and inputs. Lemma~\ref{res:raylip} gives
\[
 b_p(Y_l^\circ;V_{pl}\boxplus r_p)
 \ge b_p(P_l;V_{pl}\boxplus r_p)-2S^{-30}B .
\]
Now insert each remaining path $U$ of $V_p$ in turn.
It is independent of the preceding test and
$[Y_l^\circ,U]=0$ by \eqref{eq:invtrace} over $\Q$.
By Lemma~\ref{res:rayind} the pairing cannot decrease.
Using \eqref{eq:disjointassoc} and invariance under
scalar shifts gives
\[
 b_p(Y_l;V_p\boxplus r_p)\ge\gamma-2S^{-30}B .
\]
Use \eqref{eq:ratshift} with $v_p=V_p\boxplus r_p$
and add the $N$ copies. Partial sums have radius
$\le 2N\beta S^{C_3}$ before centering. The sum of the ordinary
heights of the summands and the errors from their successive
additions is $\le\beta S^{C_4}$ for a fixed $C_4=C_4(C_0,C_3)$.

Since the height of the sum is nonnegative,
\[
 \sum_{p\in\mathcal P}(\log p)
       b_p(\boxplus_l Y_l;V_p\boxplus r_p)
 \ge LN(\gamma-2S^{-30}B)-\beta S^{C_4}.
\]
Centering commutes with the independent sum. Thus
\eqref{eq:disjointmetric} on the separate blocks gives
\[
 d((\boxplus_l Y_l)^{\rm cen},P)^2
 =\sum_l d(Y_l^\circ,P_l)^2 .
\]
The direct flag at one entry has norm
$\le\sqrt{n\log(y_K/\beta)}+e\le2\sqrt z$.
Each partition used in $V_p$ is a function of $X_{\alpha l}$
and hence has entropy at most $\log q_\alpha\le z$. Thus
\[
 d((\boxplus_l Y_l)^{\rm cen},P)\le2\sqrt N S^{-30},\qquad
 \|P\|\le2\sqrt{mz},\qquad \|V_p\|\le t\sqrt{mz}.
\]
The common auxiliary term is removed only once. In fact
\[
 |\iota_p(V_p\boxplus r_p)|\le t\sqrt{mz}+B,\qquad
 d(\iota_p(V_p\boxplus r_p),\iota_p V_p)\le\|r_p\|\le B
\]
by nonexpansion of the local map and of addition.
Apply Lemma~\ref{res:raylip} to the centered sum and $P$, then
use invariance under shifts to obtain
\[
 \big|b_p(\boxplus_l Y_l;V_p\boxplus r_p)-b_p(P;V_p)\big|
 \le2\sqrt N S^{-30}(t\sqrt{mz}+B)+2\sqrt{mz}B .
\]
Dividing this error by $m=kN$ and using
$B=10t\sqrt{kz}$ gives an upper bound
\[
 2S^{-30}t\sqrt{z/k}(1+10/\sqrt N)+20tz/\sqrt N
 =O(\beta S^{-10})
\]
since $t\le(21/10)\beta S$, $z\le S$ and $N\ge S^{25}$.
Also $2S^{-30}B/k=O(\beta S^{-28})$ and
$\beta S^{C_4}/(mL)\le8\beta S^{C_4}/T$.
Thus for $T\ge S^{C_4+10}$ the weighted average on the left
of \eqref{eq:saveprime} is bounded below by
\[
       N\sum_{\alpha\in A}\sum_{i<K}\eta y_i f_\alpha(i)
                    -m\beta S^{-6}.
\]

\textit{Fractional depths.} 
Take a power of two $D$ in $[S^{16},2S^{16}]$ and write
\[
       a_\alpha^l=\one_{Da_\alpha\ge l},\quad
       a_\alpha^*=\frac1D\sum_{l=1}^D a_\alpha^l,
               \qquad 0\le a_\alpha-a_\alpha^*<D^{-1}.
\]
All $a_\alpha^l$ have integer depths. For the same
original inputs let $P^l$ be their products over all
copies. Take the successive pairwise midpoints of these
$D$ flags in a balanced binary tree, obtaining $P^*$.
Then
\begin{equation}\label{eq:saveavg}
 d(P^*,P)\le\sqrt{mn}/D+\sqrt m\,T^{-2/5}\log_2(2D).
\end{equation}
At each vertex compare with the direct realization of
the mean function.
Here one can sharpen \eqref{eq:smallgram}
since the sides themselves satisfy the full-period bound.
For two such functions $a,b$ on one entry let $X_a,X_b$
be their direct realizations on the same input. Apply
Lemma~\ref{res:sfltwice} at scale $T^{40}$ with $e_*$,
$\tau_*$ and constant index. The common fine height
and radius bound $G_*$ is taken at least $100T^{40}$, with
$\Lambda\ge(G_*/e_*)^{20}$ as above. Outside a set of weight
$\le5e_*$, both reductions approximate their digit flags at
the same residue $E$. By \eqref{eq:digitpair} their distance
therefore differs from $\|a-b\|_2$ by at most $2e_*$.
Reduction contracts distances and preserves norms, while
\eqref{eq:twicereduce} bounds the loss by $14e_*$. Thus
\[
 |d(X_a,X_b)-\|a-b\|_2|\le16e_*,
 \qquad |\|X_a\|-\|a\|_2|\le e_* .
\]
The norm on arrays is for counting measure in the digit and
$\dd\mu/\mu$ in the function parameter. Thus each pairing
differs from its integral by $O(e_*\sqrt z)\le T^{-1}$.
With $u=(a+b)/2$ the midpoint inequality gives
\begin{align*}
 d\big(\tfrac12(X_a\boxplus X_b),X_u\big)^2
 &\le\tfrac12d(X_a,X_u)^2+\tfrac12d(X_b,X_u)^2
       -\tfrac14 d(X_a,X_b)^2\\
&\ll T^{-1}.
\end{align*}
Indeed, for each of the three pairs the squared distance differs
from the squared array distance by at most
$16e_*(2\sqrt z+16e_*)$, since the pointwise difference is
bounded by one and $n\log(y_K/\beta)\le z$. The array terms
cancel by $\|a-u\|_2=\|b-u\|_2=\|a-b\|_2/2$. The primes for
these comparisons may differ, since each bound concerns a
global distance.
Let $E_j$ be the largest distance at level $j$ from the
iterated midpoint to the product realizing the arithmetic
mean of the functions below that vertex. At the leaves
$E_0=0$. By \eqref{eq:disjointassoc} the midpoint of the
two comparison products is computed entry by entry.
Summing the preceding squared bound by \eqref{eq:disjointmetric}
and applying midpoint contraction gives
\[
 E_{j+1}\le\tfrac12 E_j+\tfrac12 E_j+O(\sqrt{m/T}),
 \qquad E_{\log_2 D}\le\sqrt m\,T^{-2/5}\log_2 D
\]
for sufficiently large $T$. For the final comparison,
\[
 d(X_{a_\alpha^*},X_{a_\alpha})
 \le D^{-1}\sqrt{n\log(y_K/\beta)}+16e_*
 \le D^{-1}\sqrt n+16e_* .
\]
By \eqref{eq:disjointmetric} the last errors combine to at most
$\sqrt m(\sqrt n/D+16e_*)$. As $16e_*\le T^{-2/5}$, adding
the bound for $E_{\log_2 D}$ proves \eqref{eq:saveavg}.

For each $l$ use the same inputs and sum the $N$ disjoint
approximants for the corresponding integral depths. Center
the sum and round once at spacing $h=S^{-40}N^{-3}$ by
Lemma~\ref{res:rounding} with zero tests. The resulting
grids $Z_l$ satisfy
\[
 d(Z_l,P^l)\le 2\sqrt N S^{-30}+2h,\qquad
 \operatorname{ht}(Z_l)\le\beta S^{C_4}.
\]
The height bound uses the ordinary grid inequality for the
$N-1$ additions. Write $Z$ for the sum of the $Z_l$ in the
same order of pairwise addition. Dividing
each partial sum by its number of leaves gives the
midpoint of the two preceding normalized sums, since
their numbers of leaves agree. Hence
\[
 d(Z/D,P^*)\le\max_l d(Z_l,P^l)\le4\sqrt N S^{-30}.
\]
Before division, all radii and heights are at most
$\beta S^{C_5}$ by \eqref{eq:arithbox}.

Put $\mathcal B(X)=\sum_{p\in\mathcal P}(\log p)b_p(X;V_p)$
and let $E_{\rm add}$ be the sum of the grid errors over
internal vertices. Add \eqref{eq:ratshift} on the tree.
Every internal height and pairing except at the root cancels,
so
\[
 \mathcal B(Z)\ge\sum_l\mathcal B(Z_l)
   -\sum_l\operatorname{ht}(Z_l)-E_{\rm add}
   +\operatorname{ht}(Z).
\]
Discard the last, nonnegative term. Divide by $DL$ and use
homogeneity and Lemma~\ref{res:raylip} at the leaves and
the root. With $\mathbb E_{\mathcal P}$ denoting the
weights $(\log p)/L$, we obtain
\[
 \mathbb E_{\mathcal P} b_p(P^*;V_p)
 \ge\frac1D\sum_l \mathbb E_{\mathcal P} b_p(P^l;V_p)
       -8\sqrt N S^{-30}t\sqrt{mz}-\frac{\beta S^{C_6}}L .
\]
The tests $V_p$ are common to all $l$, since $t=n y_K$
uses the fixed upper bound $n$ on the depths. We have
averaged over $\mathcal P$ before combining the flags.

Here are explicit bounds for the exponents in this averaging.
Write $C_{\rm r}$ for the fixed rectangle exponent in
Section~\ref{sec:layers}, increased to at least one.
For
the coarser approximation use the rectangle parameter
$S^{43}$ and $\epsilon_1=S^{-40}/10$ in the proof of
\eqref{rectsum}.

There are at most $2S^2$ terms per entry,
so $30(2S^2)S^{-43}+\epsilon_1<S^{-40}$ eventually.
The change to tolerance $S^{-164}$ contributes $o(S^{-40})$.
The full periods used for the finer approximation work
also at this tolerance.

The height and radius bounds
there, with $R_0=S^{43C_{\rm r}}$ and initial endpoint
$\beta$, are $\ll\beta S^6R_0$ on a single entry.
Summing $k\le S$ of these after rounding at spacing
$S^{-40}$ gives $C_3=43C_{\rm r}+15$ as one possible choice.
Indeed the total radius is $O(\beta S^7 R_0)$, the logarithm
in \eqref{eq:arithbox} is $O_{C_{\rm r}}(S)$ since
$\log(\beta T)\le S$, and there are at most $S$ additions.
The ordinary height is therefore $O_{C_{\rm r}}(\beta S^9R_0)$.
These bounds concern only
the contribution of the coarse rational approximants.

In comparing
them to the fixed observations by \eqref{eq:twicereduce}
use the larger of the two height bounds.

Put $h=S^{-40}N^{-3}$ as before. With common spacing $h$,
each sum on $N$ copies has radius at most
$2N\beta S^{C_3}$ before centering. The sum of the input
heights and the $N-1$ terms in \eqref{eq:ratshift} is
\[
 \ll N\beta S^{C_3}
       +N^2\beta S^{C_3}\log(4N\beta S^{C_3}/h)
 \le \beta S^{C_4},\qquad C_4=C_3+2C_0+4 .
\]
After centering and a further rounding each such sum has
radius at most $5N\beta S^{C_3}$. For the tree with $D$
leaves use $R=5DN\beta S^{C_3}$ at every vertex.

Both
the ordinary height estimate and its shifted version
therefore require at most
\[
 D\beta S^{C_4}+O(DR\log(2R/h))
 \le\beta S^{C_4+40}.
\]
Indeed $D\le2S^{16}$, $N\le S^{C_0}$ and
$\log(2R/h)=O_{C_0,C_3}(S)$. The two terms are bounded by
constant multiples of $\beta S^{C_4+16}$ and
$\beta S^{C_3+C_0+33}$ respectively. Thus
$C_5=C_6=C_4+40$ suffices even before division by $D$.
In particular these exponents can be fixed before choosing
the power of $x$ in $T$, the fine precision and the
auxiliary prime mass.

Choose $T\ge S^{C_6+10}$. Keep $\mathcal P$ fixed for
all $D$ integer depths. Since $n\le z\le S$,
\begin{align*}
 N\sum_{\alpha\in A}\big(I(a_\alpha)-I(a_\alpha^*)\big)
 &\le 2mn\beta/D,\\
 \|V_p\|\,d(P^*,P)
 &\le mt\sqrt z\big(\sqrt n/D+T^{-2/5}\log_2(2D)\big)
 \ll m\beta S^{-14}.
\end{align*}
Write $f_\alpha^l(i)$ for the depth of $a_\alpha^l$ on
cell $i$. Since $y_{i+1}-y_i=y_i(e^\eta-1)$,
\[
 \frac1D\sum_{l=1}^D\sum_{i<K}\eta y_i f_\alpha^l(i)
 =\frac{\eta}{e^\eta-1} I(a_\alpha^*) .
\]
Write $\mathcal E$ for the loss in transferring the uniform
average of the integer estimates to $P$. By the inequality
for $\mathbb E_{\mathcal P} b_p(P^*;V_p)$, \eqref{eq:saveavg}
and Lemma~\ref{res:raylip},
\[
 \begin{aligned}
 \frac{\mathcal E}{m\beta}
 &\le 8S^{-30}\frac{t}{\beta}\sqrt{z/k}
     +\frac{8S^{C_6}}{mT}
     +O(S^{-14})+\frac{2n}{D}\\
 &\ll S^{-10}.
 \end{aligned}
\]
Here the terms $O(S^{-14})$ and $2n/D$ account
for the changes $P^*\to P$ and $a_\alpha^*\to a_\alpha$,
respectively. Including the loss $m\beta S^{-6}$ at integer
depths therefore gives
\[
 \mathbb E_{\mathcal P} b_p(P;V_p)
 \ge \frac{\eta}{e^\eta-1}\,N\sum_{\alpha\in A}I(a_\alpha)
      -O(m\beta S^{-6}).
\]
Since $1-\eta/(e^\eta-1)\le\eta$ and $I(a_\alpha)\le 2n\beta$,
the remaining loss is at most
$2mn\beta\eta\le m\beta/(2z^2)$.
Since $z\le S$, the error $O(m\beta S^{-6})$ is also
at most $m\beta/(2z^2)$ in absolute value for large $S$.
Choose a prime attaining at least the weighted mean.
The permutation identity at the beginning of the proof
gives \eqref{eq:saveprime} at this prime for every placement.
\end{proof}
\paragraph{Allocation of primes.}
\begin{lemma}[Simultaneous choice of prime divisors]
Under\label{res:srayprimes} the hypotheses of Proposition~\ref{res:primechoice}, fix
a set $B$ of entries and new sides $q'_\alpha\ge1$ with
$q_\alpha/q'_\alpha\ge(\beta T)^{2c_{\rm side}}$ for $\alpha\in B$,
where $c_{\rm side}$ is sufficiently large and fixed.
There are primes $\mathcal R\subset[T/4,T]$ and subsets
$A_p\subseteq B$ such that
\[
 \sum_{p\in\mathcal R}\log p\le z,\qquad
 M_\alpha=\prod_{\substack{p\in\mathcal R\\ \alpha\in A_p}}p
 \quad(\alpha\in B)
\]
satisfy \eqref{eq:saveprod} and \eqref{eq:savelocal} below,
with $V_p$ formed from $A_p$.
\end{lemma}
\begin{proof}
Starting with $M=1$, at each step take
\[
        A=\{\alpha\in B:M T q'_\alpha(\beta T)^{2c_{\rm side}}
                                     \le q_\alpha\}.
\]
If $A$ is empty stop.
Otherwise select a new prime as in
Proposition~\ref{res:primechoice} for this $A$, from the unused primes
of $[T/4,T]$. Set $A_p=A$ and replace $M$ by $Mp$.
If $M_{\rm old}$ was the preceding product, every
$\alpha\in A$ satisfies
\[
 M=M_{\rm old}p\le M_{\rm old}T
 \le q_\alpha/(q'_\alpha(\beta T)^{2c_{\rm side}})
 \le q_\alpha\le e^z .
\]
Since $z\le S=o(T)$ and no prime occurs twice, the prime
number theorem \cite[(VI), p.~707]{zagier} gives
\[
 \#\{p:p\mid M\}\le\log M\le z,\qquad
 \sum_{\substack{T/4\le p\le T\\p\nmid M}}\log p
 =3T/4+o(T)-\log M\ge T/8 .
\]
Each selection increases $\log M$ by at least $\log(T/4)$.
Thus after at most $\lfloor z/\log(T/4)\rfloor$ selections the
procedure stops. The sets $A$ decrease, so at the first exclusion of
$\alpha\in B$ all the primes used so far, and no later primes,
divide $M_\alpha$. The failed inclusion test gives the strict
lower bound below.
For the upper bound use $p\le T$ at the last inclusion,
or the hypothesis on $q_\alpha/q'_\alpha$ if $M_\alpha=1$.
\begin{equation}\label{eq:saveprod}
 \frac{q_\alpha}{T q'_\alpha(\beta T)^{2c_{\rm side}}}
      < M_\alpha\le \frac{q_\alpha}{q'_\alpha(\beta T)^{2c_{\rm side}}} .
\end{equation}

Sum \eqref{eq:saveprime} with weights $\log p$ and use
$\sum_{\mathcal R}\log p=\log M\le z$ to obtain
\begin{equation}\label{eq:savelocal}
 \sum_{p\in\mathcal R}(\log p)b_p(P;V_p)
 \ge N\sum_{\alpha\in B} I(a_\alpha)\log M_\alpha-2m\beta/z .
\end{equation}
\end{proof}

\subsection{Height saved by changing a sublist of sides}
\label{sec:savebox}\label{part:198}
We use the primes selected in Section~\ref{sec:saveprime}
to replace $q_\alpha$ by $q'_\alpha$ for $\alpha\in B$.
The decrease in height is proportional to
$\sum_{\alpha\in B}I(a_\alpha)\log(q_\alpha/q'_\alpha)$.

Retain the data of Section~\ref{sec:saveprime}. As in
Lemma~\ref{res:srayprimes}, require
\[
 5^nT^{c_{\rm side}}\le q'_\alpha
 \le q_\alpha(\beta T)^{-2c_{\rm side}}\qquad(\alpha\in B).
\]
Use the precisions of Section~\ref{sec:smallcell},
\[
b=b_{\rm f},\qquad e_*=(T^{40})^{-b}=T^{-c},\qquad
 \tau=(T^{40})^{-4b-4}=\tau_*,
\]
with $b$ fixed in Section~\ref{sec:highproof}. After fixing
$C_2$ choose $c_{\rm side}$ sufficient for the small sides at
$p=5$ and satisfying
\[
 c_{\rm side}\ge \max\{1002,C_2+160(b+1)+100\}.
\]
Since $\tau=T^{-160(b+1)}$ and $\beta\ge1$, this gives
\[
 4T^{-c_{\rm side}}\le \min(\tau,T^{-1000}),\qquad
 2T^{C_2}(\beta T)^{-2c_{\rm side}}\le\tau^2 T^{-100}.
\]

Take $T$ large enough that $S^2=o(T^{1/2000})$ in
addition to the earlier power conditions.
\begin{proposition}[Decrease of the height on a sublist]
Assume\label{res:shortheight} the preceding bounds and
$\log T=O(\log x)$, $\log x=O(\log n)$, $S\ge x^\vartheta$.
Let $y$ be fixed over the old box and have a centered rational approximation
of height $D$, radius $R$ and error $o$, with
\[
 d(y,P)\le\varepsilon\sqrt m,\quad
 0\le\varepsilon\le1,\quad o\le S^{-10},\quad
 R\ge1,\quad \max\{D/\beta,R\}\le S^{O(1)}.
\]
Let $P'$ be the product on the changed box. There is a flag $y'$ fixed over that box with
$d(y',P')\le(\varepsilon+T^{-1/4})\sqrt m$ and a centered
rational approximation of height at most
\begin{equation}\label{eq:saveheight}
 D-N\sum_{\alpha\in B}I(a_\alpha)\log(q_\alpha/q'_\alpha)
      +O\big(m\beta(n^2+\varepsilon n z^2)\big).
\end{equation}
Its radius is $S^{O(1)}$ and its absolute error is
$\le o+T^{-9/10}$.
\end{proposition}
\begin{proof}
\textit{The change of indices.}
For $B=\varnothing$ take $y'=y$ with the original approximation.
Otherwise $m\ge1$. We may center $y$ since this contracts
both distances to $P$ and to the given centered approximant.
Choose $\mathcal R,A_p,M_\alpha$ by Lemma~\ref{res:srayprimes}.
In each changed coordinate take independent uniforms
$D_0,E,Z$ of sizes $q_\alpha,M_\alpha,q'_\alpha$.
Use the old argument
\begin{equation}\label{eq:saveinput}
 X=D_0+\widetilde E+M_\alpha\widetilde Z\bmod q_\alpha.
\end{equation}
For each fixed $(E,Z)$ the map $D_0\mapsto X$ is a permutation.
Thus $(X,E,Z)$ has the uniform product law, and the tuple of
old arguments, including the unchanged ones, is uniform on
the old box. In particular all selected prime inequalities
hold simultaneously on this realization by equivariance.
These letters are local to one coordinate. All triples
and unchanged inputs are mutually independent. Write $C$
for all pairs $(D_0,E)$, $F=U(C)$, and $Z_*$ for all
new arguments, including the unchanged ones. Put
\[
             \rho=S^{10},\qquad
       y'(Z_*)=\Pi_{Z_*}\big(y(X)\boxplus\rho F\big).
\]

In particular $\|F\|^2\le 2mz$. Write $P'$ for the
product of the new observations, using \eqref{eq:cellsmall}
on the changed sides. We claim
\begin{equation}\label{eq:savehidden}
       |[P(X),F]|\le mT^{-2},\qquad
       d(P(X)\boxplus\rho F,P'(Z_*)\boxplus\rho F)
                                  \le\sqrt m\,T^{-1/3}.
\end{equation}

Here is the verification for a single changed entry.
Write $q,M,q'$ for its sizes, $a$ for its array,
$B_0=D_0+\widetilde E\bmod q$, $H=U(B_0)$,
$x=J_q(B_0+M\widetilde Z)$.
The map $(D_0,E,Z)\mapsto(B_0,E,Z)$ permutes the product box,
so $(B_0,Z)$ is independent of $E$. Moreover the two joint
partitions $(D_0,E)$ and $(B_0,E)$ coincide. Consequently
\[
 U(D_0,E)=H\boxplus U(E),\qquad
 [x,U(D_0,E)]=[x,H]
\]
by \eqref{eq:disjointmetric} and polarization. We can work with
$H$ alone. Choose a fresh uniform $D$
of size $ML$ with $\log L$ near $T^{1/2000}$, independent
of all the other inputs. Write
\[
 G=U(D),\quad V=D+\widetilde B_0\bmod ML,\quad
 j=J_{ML}(V+M\widetilde Z),\quad \zeta=\xi_{q'}(a,Z).
\]
Since $\max\{\log q,\log q',\log M,n\log Y_{\rm sc}\}
\le z\le S$ and $\log(\beta T)\le S$, $S^2=o(T^{1/2000})$, both $L,ML$ are admissible
large sides. In particular, using \eqref{eq:saveprod},
\[
 q'T^{10}\le L,\qquad 4q\le\tau ML,\qquad
 4Mq'/q\le4(\beta T)^{-2c_{\rm side}}\le\tau .
\]

Thus we can use
\eqref{eq:htransport} with shift $M\widetilde Z$, giving
\begin{equation}\label{eq:savetrans}
 d(x\boxplus G,j\boxplus G)\le32e_* ,
\end{equation}
where $e_*\le T^{-100}$ denotes the scalar precision.
In the independent digits $V=R_0+M V_1$ with $R_0<M$,
\eqref{eq:modtransport} gives
\[
 d(j\boxplus U(R_0),J_L(V_1+\widetilde Z)\boxplus U(R_0))
                      \le16e_* .
\]
Indeed multiplication by $M$ is invertible at every
sampled prime since its factors are $\le T$, and no
representative error occurs in this formula. Write
$F_0=U(R_0)$, $F_1=U(V_1)$ and $j_1=J_L(V_1+\widetilde Z)$.
Since $R_0$ is independent of $(V_1,Z)$, superadditivity and
\eqref{eq:disjointmetric} give
\begin{align*}
 [j,U(V)]+\|F_0\|^2
 &\le [j\boxplus F_0,U(V)]\\
 &\le [j_1\boxplus F_0,F_1\boxplus F_0]+16e_*\|U(V)\|\\
 &= [j_1,F_1]+\|F_0\|^2+16e_*\|U(V)\|.
\end{align*}
Cancel $\|F_0\|^2$ and use \eqref{eq:hidebottom} to obtain
$[j,U(V)]\le 2T^{-12}$.
In \eqref{eq:hidebottom} use large side $L$, independent
shift side $q'$ and bottom modulus $5^n$ since $y_K/\beta\le21/10$.
More precisely, take $R_5=5^n$, $T'=T^{40}$ and an auxiliary
power of $5$ with logarithm in $[3T/2,2T]$, as in the proof of
Proposition~\ref{res:flcell}. The hypotheses for the low digits follow from
\[
 q'\ge R_5\max(4/\tau,T^{1000}),\qquad
 R_5/L\le T^{-1010},\qquad
 \log L+\log\lfloor q'/R_5\rfloor\le2T .
\]
Use the bound for the high digits with $\delta\le T^{-40}$.
With multiplier $T^{15}$ in Lemma~\ref{res:fldigits}, retaining
the actual squared norm in its last term as in
Section~\ref{sec:scalarchange}, the upper bound is
\[
 T^{15}\big(T^{-40}+4T^{20}\sqrt{e_{\rm bin}(R_5/L)}
                  +150e_*T^{20}\big)+T^{-14}\le T^{-12}
\]
since $e_{\rm bin}(v)\le2\sqrt v$ for $0\le v\le1/2$.
Applying \eqref{eq:monofull}
from zero gives $[j,F_i]\ge-T^{-20}$ for $i=0,1$, whence
\[
 0\le\Delta(F_1,F_0;j)
 =[j,U(V)]-[j,F_1]-[j,F_0]\le2T^{-12}+2T^{-20}.
\]
By \eqref{eq:assocdefect} the distance from $j\boxplus U(V)$
to $(j\boxplus F_0)\boxplus F_1$ is at most $3T^{-6}$.
Adding $F_1$ to the preceding comparison introduces no further
error by contraction. The $R_0$ coordinate is independent of
$(V_1,Z)$, so \eqref{eq:disjointassoc} allows $F_0$ to be added
last on the comparison side. By \eqref{eq:cellsmall} the total
error is at most $3T^{-6}+16e_*+T^{-1}$. Hence
\[
          d(j\boxplus U(V),\zeta\boxplus U(V))\le 2/T.
\]

To estimate $[x,H]$ put $K=H\boxplus G=H\boxplus U(V)$.
The change $(B_0,D,Z)\mapsto(B_0,V,Z)$ preserves product
measure. In these coordinates $j$ and $U(V)$ are supported
on $(V,Z)$ and $H$ on $B_0$. By \eqref{eq:disjointmetric}
and polarization, $[j,H]=0$ and $[j,K]=[j,U(V)]$.
Put $Q=H\boxplus\lambda G$, $\lambda=T^4$.
Since $Q\boxplus(\lambda-1)H=\lambda K$ in the flat of
the two observations, superadditivity gives $[j,Q]\le\lambda[j,K]$.

Return to the coordinates $(B_0,Z)$ and $D$. The flags
$x,H$ are supported on the first block and $G$ on the second.
All three have zero invariant component. Hence
\eqref{eq:disjointmetric}, applied also with zero endpoints,
gives
\[
 d(x\boxplus G,Q)^2=d(x,H)^2+(\lambda-1)^2\|G\|^2,\qquad
 \|Q\|^2=\|H\|^2+\lambda^2\|G\|^2.
\]
Polarize these identities. By the Lipschitz bound for the pairing,
\[
 [x\boxplus G,Q]-[j,Q]
 \le d(x\boxplus G,j)\|Q\|
 \le(32e_*+\|G\|)\|Q\|
\]
by \eqref{eq:savetrans} and contraction. Using
$\|G\|\|Q\|\le\lambda\|G\|^2+\|H\|^2/(2\lambda)$ gives
\begin{align*}
 [x,H]+\lambda\|G\|^2
  &=[x\boxplus G,Q]\\
  &\le [j,Q]+\|G\|\|Q\|+32e_*\|Q\|\\
  &\le 2\lambda T^{-12}+\lambda\|G\|^2+
            \|H\|^2/(2\lambda)+32e_*\|Q\| .
\end{align*}
Since $\log(ML)\le T$, $\|Q\|\le2T^5$. Cancelling
$\lambda\|G\|^2$ and applying \eqref{eq:monofull} from zero yields
\[
 -T^{-20}\le [x,H]\le 2T^{-8}+\frac{S}{2T^4}+64e_*T^5
       \le T^{-3}.
\]
Use \eqref{eq:boxchange} with
the two auxiliary variables $B_0,D$ and retained variable $Z$.

Indeed Lemma~\ref{res:flbox} applies with
$(a,b,F,G,G')=(x,j,H,G,U(V))$, $h=32e_*$ and $o=T^{-3}$.
Since $H(B_0)=\log q\le S$, its error satisfies
\[
 e_0\le32e_*+\sqrt{2T^{-3}+64e_*\sqrt S}\le T^{-1}.
\]
The projection over $Z$ of $\zeta\boxplus U(V)$ is $\zeta$
by independence. Contraction therefore puts the projection
of $j\boxplus U(V)$ within $2/T$ of $\zeta$.
We conclude
\[
             d(x\boxplus H,\zeta\boxplus H)\le 3/T .
\]
For $T_s u=u\boxplus sH$, Section~\ref{sec:resflag} gives
$T_{\rho-1}T_1=T_\rho$ since $\rho\ge1$. Thus contraction gives
\[
 d(x\boxplus\rho H,\zeta\boxplus\rho H)
 =d(T_{\rho-1}T_1x,T_{\rho-1}T_1\zeta)
 \le d(T_1x,T_1\zeta)\le3/T .
\]
Restore $\rho U(E)$ on its
independent block. By \eqref{eq:disjointmetric}, the squared
distances sum to at most $9m/T^2$ and the absolute value of
the sum of the pairings is at most $mT^{-3}$. This proves
\eqref{eq:savehidden}. By \eqref{eq:jointfix},
\[
 d(y',P')\le d(y(X),P(X))+\sqrt m\,T^{-1/3}.
\]

\textit{From the selected tests to the full partition.} 
For a prime $p\in\mathcal R$ and its active entries,
$p\mid M_\alpha$. Replace the two indices in $V_p(X)$ by
\[
        \big((\widetilde D_0+\widetilde E)\bmod p,\
                    \lfloor\widetilde D_0/\Omega_\alpha\rfloor\big).
\]
Condition on $(E,Z)$ and write $h=\widetilde E+M_\alpha\widetilde Z$.
Unless $\widetilde D_0+h$ crosses a boundary of an
$\Omega_\alpha$ block, the quotient is unchanged, no reduction
modulo $q_\alpha$ occurs and the residue modulo $p$ is unchanged
by $M_\alpha\widetilde Z$. Here $\Omega_\alpha\mid q_\alpha$,
so $q_\alpha$ itself is a boundary. Since
$\widetilde D_0\bmod\Omega_\alpha$ is uniform, the conditional
probability of a crossing is at most $h/\Omega_\alpha$.
As $h<M_\alpha q'_\alpha$, for each entry
\[
 \Pr(\text{disagreement})\le\frac{M_\alpha q'_\alpha}{\Omega_\alpha}.
\]

By \eqref{eq:saveprod},
$M_\alpha q'_\alpha/\Omega_\alpha
 \le2T^{C_2}(\beta T)^{-2c_{\rm side}}\le\tau^2T^{-100}$.
The new indices form a uniform product $W$.
Indeed each can be completed bijectively
to the pair $(D_0,E)$ by adjoining
\[
         \big(\widetilde D_0\bmod\Omega_\alpha,\
                         \lfloor\widetilde E/p\rfloor\big).
\]
One first recovers $D_0$, then $E\bmod p$, then $E$.
Including also the inactive pairs, this gives a uniform
complement $W'$ with $F=U(W)\boxplus U(W')$.
Write $A$ for the tuple in $V_p(X)=tU(A)$.
The union bound gives $\Pr(A\ne W)\le u:=m\tau^2 T^{-100}$,
and the common alphabet has size at most
$\prod_{\rm active}(p q_\alpha/\Omega_\alpha)\le e^{mz}$,
since $p\le M_\alpha\le\Omega_\alpha$ on every active entry.
Summing \eqref{eq:obsdist} through the joint observation
and recording the event $A\ne W$ gives
\[
 d(V_p(X),tU(W))
 \le2t\sqrt{e_{\rm bin}(u)+umz}\le\beta T^{-10}
\]
since $m\le S^{C_0+1}$, $n,z\le S$, $t\le3n\beta$ and
$T$ dominates the required powers of $S$.

By \eqref{eq:rayind} and \eqref{eq:monofull},
\begin{align*}
 b_p(P(X);tF)&\ge b_p(P(X);tU(W))+t[P(X),U(W')]\\
             &\ge b_p(P(X);V_p(X))-m\beta T^{-5}.
\end{align*}

For the second inequality split $W'$ into independent
coordinate complements and apply \eqref{eq:monofull} from the
zero array in each coordinate. The complement may depend on
the old argument in that coordinate. Its entropy is at most
$2z$ and the error in each pairing is at most $50e_*T^{20}$.
Thus the total loss is at most
\[
 50mt e_*T^{20}+\|P(X)\|\beta T^{-10}\le m\beta T^{-5},
\]
using $\|P(X)\|\le2\sqrt{mz}$. By Lemma~\ref{res:raylip},
\[
 |b_p(y(X);tF)-b_p(P(X);tF)|
 \le\varepsilon\sqrt m\,t\|F\|\le\varepsilon mt\sqrt{2z}.
\]
Since $\sum_{p\in\mathcal R}\log p\le z$, \eqref{eq:savelocal} implies
\begin{align}
 \sum_{\mathcal R}(\log p)b_p(y(X);tF)
 &\ge N\sum_{\alpha\in B}I(a_\alpha)\log M_\alpha
       -O\big(m\beta(1/z+\varepsilon n z^{3/2})\big).
 \label{eq:savemain}
\end{align}

\textit{The sign in the height calculation.} 
Set $Y=y(X)$.
In \eqref{eq:ratshift} take the same
test $tF$ at every selected prime.
Round the rational
approximation to $Y$ at mesh $T^{-4}$.
For $\rho F$ take offset zero in \eqref{eq:gaussianround} and
clip at the grid point
\[
 A=T^{-4}\left\lfloor T^4(1+\rho\sqrt{2mz}\log T)\right\rfloor
 \ge \rho\sqrt{2mz}\log T .
\]
Use both grids before centering.

For a standard normal $Z$ and $\sigma=\rho\|F\|$,
Cauchy--Schwarz gives
\[
 \|(|\sigma Z|-A)_+\|_2
 \le \sigma(\mathbb E Z^4)^{1/4}\Pr(|Z|>\log T)^{1/4}
 \le 6^{1/4}\rho\sqrt{2mz}\exp(- (\log T)^2/8)
 \le T^{-4}
\]
eventually, since $m\le S^{C_0+1}$ and $z\le S\le T$.
Hence \eqref{eq:gaussianround} and mesh averaging show that the
two errors are at most $o+2T^{-4}$ and $3T^{-4}$, with
added heights polynomial in $S$.
Write $Y_0,F_0$ for the two rounded flags and $h=T^{-4}$.
Since $\log T\le S$ eventually, all radii and the grid
addition error are polynomial in $S$. Expanding
\eqref{eq:ratshift}, the contribution at $p$ to the upper bound
for the ordinary height is $(\log p)$ times
\[
 b_p(Y_0\boxplus F_0;tF)-b_p(Y_0;tF)-b_p(F_0;tF).
\]
Replacing the two inputs by $Y,\rho F$ changes the sum pairing
by at most $t\|F\|(o+5h)$ and the two separate pairings together
by at most the same amount. Thus the height of the centered sum
is at most
\begin{align*}
 D+O(S^{C_7})+
 \sum_{\mathcal R}(\log p)\big\{&
 b_p(Y\boxplus\rho F;tF)-b_p(\rho F;tF)-b_p(Y;tF)\\
 &+2t\|F\|(o+5T^{-4})\big\}
\end{align*}
for fixed $C_7$, using contraction of addition and the
Lipschitz bounds.

By \eqref{perturb} the first difference
inside braces is bounded above by
\[
 t\left([Y,F]+\frac{\|Y\|^2}{2\rho}\right)
 \le t\left(mT^{-2}+\varepsilon m\sqrt{2z}+
                      \frac{9mz}{2S^{10}}\right)
\]
by \eqref{eq:savehidden} and $\|Y\|\le3\sqrt{mz}$.
Thus it is the negative of the pairing in
\eqref{eq:savemain} that remains. In fact the sum of the
positive errors inside braces, with weights $\log p$,
divided by $m\beta$, is
\[
 \ll nz\left(T^{-2}+\varepsilon\sqrt z+
     zS^{-10}+(o+5T^{-4})\sqrt{z/m}\right)
 \ll z^{-1}+\varepsilon n z^2,
\]
since $t\le3n\beta$, $n,z\le S$, $m\ge1$ and $o\le S^{-10}$.
The polynomial height errors are $\le\beta/z$ by the choice
of powers.
The use of the large coefficient $\rho$ here does not
multiply the old height.

Finally project over $Z_*$ by the rational estimate
of \eqref{eq:bothproj} with no residue conditions.
For a filtration of radius $R_*$ polynomial in $S$ and height
$D_*\le\beta S^{O(1)}$, take
\[
 \text{accuracy }T^{-2},\qquad
 N_{\rm av}=\lceil16(R_*+1)^2 T^4\rceil .
\]
With $C$ bounding the fixed constants, the size parameter satisfies
\[
 \log\max\{D_*,R_*,N_{\rm av},T^2,C\}=O(S+\log T),
 \qquad \log\beta\le S .
\]
Use the version for $\Q$ following \eqref{eq:bothproj}.
No residue conditions are imposed. The additional height is
\[
 \ll N_{\rm av}(R_*+1)(S+\log T)\le\beta/z ,
\]
by the choice of powers. Since $2R_*/\sqrt{N_{\rm av}}\le
T^{-2}/2$, the total error is at most
$o+5T^{-4}+3T^{-2}/2$.
The increase in
radius is at most one and the error is at most
$o+T^{-9/10}$.
Finally, by \eqref{eq:saveprod} and $I(a_\alpha)\le2n\beta$,
\begin{align*}
 0&\le N\sum_{\alpha\in B}I(a_\alpha)
      \log\frac{q_\alpha}{q'_\alpha M_\alpha}\\
 &\le 2mn\beta\big(\log T+2c_{\rm side}\log(\beta T)\big)
 \ll m\beta n\log n\le m\beta n^2 .
\end{align*}
Here $\log(\beta T)=O(\log x)=O(\log n)$, with constants
depending on the fixed exponents. This proves \eqref{eq:saveheight}.
\end{proof}
\paragraph{Deleting the changed entries.}
\begin{lemma}[Deletion and translation]
Assume\label{res:sraydelete} the hypotheses of Proposition~\ref{res:shortheight} with
$q'_\alpha=2^{6n}$ on $B$. After projection away from these
entries the height is bounded by
\[
 D-N\sum_{\alpha\in B} I(a_\alpha)\log q_\alpha
 +O\big(m\beta(n^2+\varepsilon n z^2)\big).
\]
The distance to the product of the retained observations is at
most $(\varepsilon+T^{-1/4})\sqrt m$, and the absolute
approximation error is at most $o+2T^{-9/10}$. Both translation
comparisons involving only retained inputs and the modulus of
continuity in those inputs keep their absolute error bounds.
\end{lemma}
\begin{proof}
The new side satisfies the required lower and separation bounds
when $\log q_\alpha\asymp n(\log x)^3$ and $n\ge x^\vartheta$.
The error in replacing the subtracted term in
\eqref{eq:saveheight} by $N\sum_{\alpha\in B}I(a_\alpha)\log q_\alpha$
is
\[
 N\sum_{\alpha\in B}I(a_\alpha)\log q'_\alpha
 \le12m\beta n^2\log2 .
\]

Apply \eqref{eq:bothproj} as in Proposition~\ref{res:shortheight}.
Projection adds at most $\beta$ to the height and $T^{-9/10}$
to the approximation error. By \eqref{eq:jointfix} the target
projects to the retained product, since the discarded centered
factor is independent of the retained coordinates. Contraction
gives the asserted distance bound.

Denote the retained tuple by $B$ and the new small
arguments by $Z$. Write $X=X(C,Z)$ for the changed
arguments of \eqref{eq:saveinput}. In these coordinates
the two operations are
\[
 f(B,Z,C)=y(B,X(C,Z))\boxplus\rho U(C),\qquad
 y'(B,Z)=\Pi_{B,Z} f,\qquad y''(B)=\Pi_B y' .
\]

Take an independent uniform tuple $A$ and an equivariant
flag $\xi(A)$ fixed over it. Write $A_B$ for a permutation
of $A$ depending on $B$, and $B_A$ for a permutation of
$B$ depending on $A$. For the lower comparison put
$A'=A$ or $A_B$. In either case $A'$ is independent of
$(B,Z,C)$. Applying \eqref{eq:disjointassoc} with
$\xi(A')$ on the independent block gives
\[
 (\xi(A')\boxplus y(B,X))\boxplus\rho U(C)
      =\xi(A')\boxplus f(B,Z,C).
\]

For the upper comparison use $A'=A$ and $B'=B$ or $B_A$.
Again $A'$ is independent of $(B',Z,C)$, so the identity
holds with $B'$ in place of $B$. In either comparison
$(A',B')$ and $(A,B)$ determine the same partition. Thus
\eqref{eq:jointfix} gives
\begin{align*}
 \Pi_{A,B,Z}(\xi(A')\boxplus f(B',Z,C))
 &=\xi(A')\boxplus y'(B',Z),\\
 \Pi_{A,B}(\xi(A')\boxplus y'(B',Z))
 &=\xi(A')\boxplus y''(B').
\end{align*}
For the lower comparison take $B'=B$ throughout.
Adding $\rho U(C)$ and projecting are contractions, so
both absolute error bounds persist.
For the continuity estimate take a coupling of two
retained tuples independent of $(C,Z)$ and use the same
$(C,Z)$ on both sides.

Apply \eqref{eq:pushcouple}
at the two projections.
Since $U(C)$ is unchanged, the
modulus for changes of the retained inputs is preserved.
\end{proof}

\paragraph{Use of the saving in shortening.}
In all four applications of Proposition~\ref{res:shortheight}
in Section~\ref{sec:shorten} take
\[
 z=\max_\alpha\log q_\alpha\asymp n(\log x)^3,\qquad
 \eta z^3=o(1).
\]
Thus $\log q_\alpha\asymp z$ implies
$q_\alpha\ge Y_{\rm sc}^n(\beta T)^{C_1}$ for every fixed $C_1$.

All repetition counts below are taken before fixing the
power of $x$ in $T$.
In particular $S^2=o(T^{1/2000})$ and
$z\le S$ in each application.
On an old side $q$ both
the direct realization and the observation of
\eqref{eq:cellsmall} are available.

For the latter one
can use $p=5$, since all the input functions to the saving
are supported in $[\beta,21\beta/10]$.
Even if a different
prime was used to construct that observation, compare it
with the direct realization by \eqref{eq:directsmall},
using the same larger side in both comparisons.

Thus on
$m$ independent old entries
\[
 d\left(\mathop{\boxplus}_i\xi_{q_i}(a_i,X_i),
        \mathop{\boxplus}_i J_{q_i}(a_i,X_i)\right)
       \le 2\sqrt m/T .
\]
This follows by \eqref{eq:disjointmetric} over $\Q$.
Thus one may use $\varepsilon+2/T$ in the proof of
Proposition~\ref{res:shortheight}. Its estimates hold up to
distance $2\sqrt m$, since $\|Y\|\le 2\sqrt{mz}+2\sqrt m
\le3\sqrt{mz}$ for $z\ge100$.
The change in the height allowance in \eqref{eq:saveheight}
is $O(m\beta n z^2/T)$, absorbed by $O(m\beta n^2)$.
On unchanged entries one may return to the initial observations
with the same normalized error $2/T$. Indeed the bound
before rounding the exponent in \eqref{eq:savehidden} is
$3\sqrt m/T$, so even with both changes the increment is
at most $7\sqrt m/T\le T^{-1/4}\sqrt m$.
The comparisons under translation concern the given filtration, which has not
been changed by either estimate.

First project out the zero truncation $s=0$ at its old
side.
This contributes no leading term since its function is zero.
Projecting first over all small inputs and the remaining
large coordinates, then over the retained inputs on both
sides, preserves the lower translation comparison as
in Section~\ref{sec:initial}.

Choose $S$ a fixed power of $x$ dominating the size of
the remaining list, $z,\eta^{-1}$ and $\kappa$. Take
$N=N_0\kappa$ copies with $N_0=\lceil S^{30}\rceil$.
Then $S^{25}\le N\le S^{32}$. One may take $C_0=301$
in Section~\ref{sec:saveprime} for all four applications.

Apply Lemma~\ref{res:sraydelete} to the positive indices $s<m-r$.
The leading terms cancel precisely for the indices removed.
The number of old entries divided
by the number retained is at most $(m+1)/(r+1)$, giving
the bound $X_1$ and bounded losses in the normalized
distance and translation errors.

For each repetition preceding a deletion or a decrease of
sides we can omit the final clipping in Section~\ref{sec:initial}.
Indeed, writing $R,D,o$ for the old radius, height and
approximation error, mesh rounding and centering alone give
\begin{align*}
 R_{\rm rep}&\le 2N(R+1),&
 o_{\rm rep}&\le\sqrt N\,o+2NT^{-4},\\
 D_{\rm rep}&\le ND+
 96N^2(R+1)\log(2N(R+1)T^4).
\end{align*}
The last summand is $\le\beta$ for our powers. In particular
these repetitions need no inequality between $R$ and $\sqrt N$.
With $m=kN$, the addition of $\rho F$ following \eqref{eq:saveinput}
and the projections give
\[
 R_{\rm new}\le
 4R_{\rm rep}+8(1+S^{10}\sqrt{2mz}\log T)
\]
by the clipping bound for $\rho F$ and the unit radius allowance per projection.
Thus $R_{\rm new}$ is polynomial in $S$ when $R$ is, since
$\log T\le S$ eventually.

The second application deletes the cap $B^-$ on side $b$
in the construction of \eqref{eq:midcap}.
Both $B^-$ and
$B^+$ vanish wherever $g=0$, so the negative mesh indices
in the upper comparison do not enter the saving.

The old
sides $b,b_0$ have logarithms differing by $n\log 2$.
With $N'=\lceil S^{30}\rceil$ the subtracted term per copy
is $H'\mathcal W(B^-)\log b$ up to the error calculated
immediately before \eqref{eq:midcap}.

For the third use the two lists in \eqref{eq:boxcutdist} on sides
$2^e,2^{e_x}$ with functions $L,Z^0$ respectively. The
initial distance bound for this pair is
$O((\epsilon+\sqrt\eta)\sqrt{|K|})$. Take $S=\Theta^{10}$
and $N=N_2$ from Section~\ref{sec:shorten}. Both functions
are supported on the nonnegative cells. Deletion of $L$
saves the asserted $N_2 H'\mathcal W(L)e\log2$ with error
\[
 O\left(N_2H'|K|\{n^2+(\epsilon+\sqrt\eta)n(e\log2)^2\}\right).
\]
The comparisons \eqref{eq:cutorder} involve only the second
input, so Lemma~\ref{res:sraydelete} preserves them.
After replication the modulus constant for changes of
the retained inputs is multiplied by at most $N_2$,
and the additive error by at most $N_2$, by contraction
in each summand.

In \eqref{eq:foldop} and the paragraph
on clipping the additive error was $2/\varpi$.
Thus the
hypotheses on the modulus in \eqref{eq:sideback} hold.

Finally take $S=\Theta^{2100}$ and $N=N_3$.
For every $\alpha\in\mathcal A$, change $2^{e'}$ to
$2^{f_\alpha}$. Indeed
\[
 2^{f_\alpha}\ge2^{6n}\ge5^nT^{c_{\rm side}},\qquad
 2^{e'-f_\alpha}\ge2^{2n}\ge(\beta T)^{2c_{\rm side}} .
\]
The normalized error increases by at most $T^{-1/4}$.
For clarity on the last clipping bound one can enlarge
$\Theta$ at the start by increasing $a$.
Before the
$N_3$ repetitions the number of entries and the radius
are each at most $S$.

Indeed the earlier list sizes are
bounded by $2\Theta^{450}|\Phi|(r+1)(J+1)D_0$.
For the radius, the bound at \eqref{eq:foldheight} is
$\Theta^6$.
The first split and $N_2$ additions contribute
at most $O(N_2\Theta^8)$ in radius.

The full flag in
the deletion has standard deviation at most $\sqrt{2mz}$
and coefficient $\Theta^{100}$ there, so its clipped
radius and the radius after recovery are $\le\Theta^{600}$
eventually.
The bisection recurrence multiplies this
bound by at most $O(D_0^2)$, allowing the clipped full partitions as well.

Thus $S$ suffices. With $N_3=\lceil S^{300}\rceil$ we have
\[
 m\le2S^{301},\qquad R_{\rm rep}\le 8S^{301},\qquad
 S^{10}\sqrt{2mz}\log T\le2S^{162}.
\]
The preceding bound for $R_{\rm new}$ gives $R_{\rm new}\le S^{303}$,
so $N_4=\lceil S^{700}\rceil\ge R_{\rm new}^2$.
The norm per square root of
the list size is $O(\sqrt n)$ by the distance estimate
and the support of the integer functions.

The replication
calculation in Section~\ref{sec:initial} therefore gives
radius at most $n$ times the square root of the final
list size.
No further leading term is incurred.

\section{Changing the lattice and choosing the origin}\label{split:origins}
We study how the pairing of Section~\ref{sec:rays} changes
when we replace the integral lattice. For the local arrays
in Section~\ref{sec:twosets} we need a single origin that
works for the entire finite family.

\subsection{Changing the integral lattice}\label{sec:raybase}\label{part:199}
We move the origin from $o$ to a centered lattice $n$.
The integral formula of Section~\ref{part:194} identifies the
change in the pairing. The metric comparison then controls
the effect of interchanging two successive changes.

Fix a centered lattice $n$ between $[D]o$ and $[-D]o$.
In $k$ coordinates replace $o^k$ by $n^k$ and replace
the pure lattice of a step $S$ by
\[
 L^n(S)=n^k\cap[-D]L_v(S).
\]
Purity shows that any larger cutoff gives the same answer.
Indeed $[-H]L_v(S)\cap[-D]o^k=[-D]L_v(S)$ for $H\ge D$.
Write $V=L_v(S)$. For $c\ge0$, purity in $[-D]o^k$ gives
\[
 [c]L^n(S)=[c]n^k\cap[c-D]V
           =[c]n^k\cap[-D]V=[c]n^k\cap L^n(S).
\]
Successive changes give the same lattice as a direct change.
Indeed, if $[H]o\subseteq p\subseteq[-H]o$ and $E\ge D+H$,
then $[E]n\subseteq p\subseteq[-E]n$ and
\[
 p^k\cap[-E]L^n(S)
 =p^k\cap[-E]n^k\cap[-E-D]V
 =p^k\cap[-H]V=L^p(S).
\]

The formula for $L^n$ commutes with intersections and direct
sums. For an integral matrix $A$ of size $h\times k$,
\[
 A n^k\subseteq n^h,\qquad A L_v(S)\subseteq L_v(AS)
 \quad\Longrightarrow\quad A L^n(S)\subseteq L^n(AS).
\]
To check preservation of rank, put
$U=L^n(S)$ and $V=L_v(S)$.
They are between $[D]V$ and
$[-D]V$.
Additivity of signed length and translation invariance
give
\[
 \ell_v(U,[c]U)=\chi_v(U,V)+c\,r(S)+\chi_v([c]V,[c]U)
               =c\,r(S).
\]
The residue model is formed in $n^k/[1]n^k$ by taking
$(L^n(S)+[1]n^k)/[1]n^k$.
This quotient carries the same
residue field action, since elements of the prime ideal
send $n$ into $[1]n$ and units act invertibly.

For scalar extension write $k_v=\OO_M/\PP$ for the residue
field acting on $n/[1]n$. For any finite extension $k'/k_v$
take $[k':k_v]$ copies and divide rank by $[k':k_v]$, representing
multiplication in a basis as in the proof of \eqref{frobexact}.
On steps extended from $k_v$, sums and intersections are
computed separately on each copy. Thus for
$A_S=L^n(S)+[1]n^k$ the reduced steps satisfy
\[
 r(\overline S\cap\overline T)
 =\ell_v(A_S\cap A_T,[1]n^k).
\]
Purity gives
$\ell_v(A_S,[1]n^k)=\ell_v(L^n(S),[1]L^n(S))=r(S)$.
Since $A_{S\cap T}\subseteq A_S\cap A_T$,
the joint upper tails can only increase, while the marginal
ranks are preserved. This gives the same first-layer and
metric comparisons at $n$.

The integrand in \eqref{eq:metricdepth} is independent of the
origin. The bounds on $n$ give finite length distance and
finite metric distance from $o$, so the triangle inequalities
give the same component at both origins. Additivity of signed
length gives $m_n(p)=m_v(p)-m_v(n)=m_v(p)$ for the means.
Write $R_n y$ for the image of a centered flag $y$ with these
new lattices. By Lemma~\ref{res:srayimage} it is centered.
For weights in $[-A,A]$ the defining join gives
\[
 [A+D]o\subseteq[A]n\subseteq R_n y
 \subseteq[-A]n\subseteq[-A-D]o .
\]

\begin{lemma}[Translation of the local pairing]
For\label{res:srayorigin} a bounded centered origin $n$, a centered local point $m$
and a centered direction $y$,
\begin{equation}\label{eq:changeorigin}
 b_n(y,m)=b_v(y,m)-b_v(y,n).
\end{equation}
\end{lemma}
\begin{proof}
First take $y$ finite and $[H]o\subseteq m\subseteq[-H]o$.
Set $V=L_v(S)$ and $U=L^n(S)$. For $\phi\ge H+D$,
$[D]V\subseteq U\subseteq[-D]V$ gives
\[
 m\cap[-(\phi-D)]V\subseteq m\cap[-\phi]U
     \subseteq m\cap[-(\phi+D)]V .
\]
For $a\ge H$, purity gives
\[
 [a]\bigl([-a]V\cap[-H]o\bigr)
 =V\cap[a-H]o=[a-H]V .
\]
Thus both extreme terms equal $m\cap[-H]V$. Increase $\phi$
to exceed the relative depths of $m$ at $n$ as well.
Since $U=n\cap[-D]V$, additivity of signed length gives
\[
 \partial_n(S,m)
 =\partial_v(S,m)-\chi_v(L^n(S),L_v(S))
 =\partial_v(S,m)-\partial_v(S,n),
\]
where $\partial_n$ denotes the step contribution at $n$.
Integrate by Lemma~\ref{res:rayint}. For centered finite
approximants $y_i$ to $y$ and bounded centered approximants
$m_i$ to $m$, Lemma~\ref{res:raylip} gives
\[
 |b_n(y_i,m_i)-b_n(y,m)|
 \le d(m_i,n)\operatorname{dist}(y_i,y)+\|y\|d(m_i,m).
\]
The same bound holds at $o$ with $d(m_i,o)$ in place of
$d(m_i,n)$, and $b_v(y_i,n)\to b_v(y,n)$.
Both origins use the same metric, so all errors tend to zero.
\end{proof}

Put $B_n(y,z)=b_n(y,R_n z)$ for centered $y,z$.
\begin{lemma}[Contraction under a change of origin]
For\label{res:basecontract} bounded centered origins $n,n'$, a centered local point $m$
and centered directions $y,z$, we have $B_n(y,z)\ge[y,z]$ and
\begin{align}
 d(m,R_n y)^2&\le d(m,n)^2+\|y\|^2-2b_n(y,m),\label{eq:basecmp}\\
 d(R_n y,R_{n'}y)&\le d(n,n').\label{eq:basecontract}
\end{align}
\end{lemma}
\begin{proof}
Lemma~\ref{res:rayexist} at $n$ gives both the pairing bound
and \eqref{eq:basecmp}. By Lemma~\ref{res:srayimage} and
\eqref{raylimit},
\[
 d(R_n y,R_n z)\le\operatorname{dist}(y,z),\qquad
 d(n,R_n y)=\|y\|,\qquad b_n(y,R_n y)=\|y\|^2 .
\]
For $t\ge1$ put $T_t=R_o(ty)$ and let
$h_t(n)$ be the point at fraction $1/t$ from $n$ to $T_t$.
For $a=n,R_n y$ we have
$d(a,T_t)^2=t^2\|y\|^2-2t b_v(y,a)+o(t)$.
Hence by \eqref{cat} and Lemma~\ref{res:srayorigin},
\begin{align*}
 d(R_n y,h_t(n))^2
 &\le(1-t^{-1})\|y\|^2+t^{-1}d(R_n y,T_t)^2
     -t^{-1}(1-t^{-1})d(n,T_t)^2\\
 &=2\|y\|^2-2b_n(y,R_n y)+o(1)=o(1).
\end{align*}
Now let $t\to\infty$ in
$d(h_t(n),h_t(n'))\le(1-t^{-1})d(n,n')$.

By \eqref{eq:changeorigin}, for any bounded centered origins
$p,q$ we have $b_p(y,m)-b_p(y,q)=b_q(y,m)$. Thus the
same limit argument works with $p,q$ in place of $o,n$.
Take $p=n$, $q=R_n(sz)$ for bounded centered $z$ and
$s\ge0$. For $t\ge0$ the point at fraction $1/k$ from $q$
to $R_n(ktz)$ equals $R_n((s+t-s/k)z)$ by ray isometry.
Letting $k\to\infty$ gives $R_q(tz)=R_n((s+t)z)$.
\end{proof}
\paragraph{Interchanging two directions.}
Put $D_n(u,z)=B_n(u,z)-[u,z]\ge0$.
\begin{lemma}[Interchange of two directions]
Let\label{res:raymove} $n$ be a bounded centered origin and $u,z$ centered directions.
The first inequality requires bounded $z$. The second holds without this restriction.
\begin{align}
 d(R_n(u\boxplus z),R_{R_n z}u)^2&\le2D_n(u,z),\label{eq:raymove}\\
 D_n(z,u)&\le D_n(u,z)/s+s\|z\|^2/2\qquad(0<s\le1).\label{eq:rayrev}
\end{align}
\end{lemma}
\begin{proof}
Put $m=R_n(u\boxplus z)$. Then $d(m,R_n z)\le\|u\|$ and
$b_n(u,m)\ge\|u\|^2+[u,z]$. By \eqref{eq:basecmp} at $R_n z$
and \eqref{eq:changeorigin},
\[
 d(m,R_{R_n z}u)^2
 \le2\|u\|^2-2b_n(u,m)+2B_n(u,z)\le2D_n(u,z).
\]
For \eqref{eq:rayrev}, first take bounded directions.
Put $q=R_n(sz)$. Ray continuation and \eqref{eq:changeorigin}
give
\begin{align*}
 D_n(u,z)-D_n(u,sz)
 &=b_n(u,R_n z)-b_n(u,q)-(1-s)[u,z]\\
 &=b_q(u,R_q((1-s)z))-(1-s)[u,z]\\
 &=D_q(u,(1-s)z)\ge0.
\end{align*}

By the Lipschitz bound for $b_n(u,\cdot)$ and
\eqref{eq:basecmp},
\[
 \|u\|^2-2B_n(u,sz)
 \le d(R_n u,R_n(sz))^2
 \le\|u\|^2+s^2\|z\|^2-2s B_n(z,u).
\]

Indeed for $d_0=d(R_n u,R_n(sz))$,
\[
 \|u\|^2-B_n(u,sz)\le\|u\|d_0\le(\|u\|^2+d_0^2)/2 .
\]
Thus $sD_n(z,u)\le D_n(u,sz)+s^2\|z\|^2/2$.
Use $D_n(u,sz)\le D_n(u,z)$ and pass to the limit by
approximation, keeping $z$ bounded in \eqref{eq:raymove}.
\end{proof}
\begin{lemma}[Distance between the two orders of translation]
For\label{res:sraycomm} a bounded centered origin $n$ and bounded centered
directions $u,z$ with $D_n(u,z)\le e\le1$ and
$\|z\|\le r'$, $r'\ge1$, we have
\begin{equation}\label{eq:raycomm}
 d(R_{R_n z}u,R_{R_n u}z)\le4\sqrt{r'}\, e^{1/4}.
\end{equation}
\end{lemma}
\begin{proof}
For $e>0$ take $s=\sqrt e/r'$ in \eqref{eq:rayrev}. Then
$D_n(z,u)\le\tfrac32r'\sqrt e$, also valid for $e=0$ by a limit.
Apply \eqref{eq:raymove} of Lemma~\ref{res:raymove} twice through $R_n(u\boxplus z)$ to get
\[
 d(R_{R_n z}u,R_{R_n u}z)
 \le\sqrt{2e}+\sqrt{3r'}\,e^{1/4}
 \le4\sqrt{r'}\,e^{1/4}.
\]
\end{proof}

\subsection{Choosing the origin for a finite family}\label{sec:linkwalk}\label{part:200}
Using the contractions of Section~\ref{sec:raybase}, we
choose one lattice at which the pairings in a prescribed
finite family vary little under the allowed moves.

Split the coordinates into two infinite sets $I_1,I_2$ of the same
types as the original set.
Write $\phi$ for transport into
$I_1$ by a fixed identification.
On any prescribed finite
support this is a pattern permutation, obtained by extending
the finite assignment to a bijection.

Two extensions have
the same effect since their quotient fixes the assigned
patterns.
The maps agree on finite supports and extend isometrically
by completion. For each pattern permutation $g$ let $g_1$
act by its transport on $I_1$ and fix $I_2$ pointwise. Then
\[
 \phi g=g_1\phi,\qquad \Pi\phi y=\Pi y.
\]
Indeed the second identity holds on each finite support
since pattern permutations fix the invariant cone pointwise,
and passes to the limit by \eqref{eq:perpsplit}.
Use this same $\phi$ at every place.

A walk of $a$ moves is given by
\[
 n_0=o,\qquad n_j=R_{n_{j-1}}z_j\quad(1\le j\le a),\qquad
 \Lambda=n_a,\qquad \ell=\sum_{j=1}^a\|z_j\|,
\]
where each $z_j$ is centered, bounded and supported on finitely
many coordinates of $I_2$. Hence $\Lambda$ is bounded and centered.

Use $L^\Lambda(\phi S)$ as the local lattice
of $S$.
\begin{lemma}[Change of pairing along a walk]
For\label{res:srayoffset} every walk of length $\ell$ with endpoint $\Lambda$, the
new lattice and residue maps are equivariant. Every centered
test $m$ at $\Lambda$ is centered at $o$, and
\begin{align}
 b_v^{\rm orig}(\phi y,m)
  &=\operatorname{off}_v(y)+b_v^{\rm new}(y,m),&
 \operatorname{off}_v(y)&=b_v^{\rm orig}(\phi y,\Lambda).
 \label{eq:linkoff}
\end{align}
The offset is invariant under pattern permutations, vanishes at
zero and is unchanged by centering. For centered $y,y'$,
\begin{equation}\label{eq:linklip}
 |\operatorname{off}_v(y)-\operatorname{off}_v(y')|
 \le\ell\,d(y,y'),\qquad
 \operatorname{off}_v(y)\ge-\ell\,j(y).
\end{equation}
\end{lemma}
\begin{proof}
Both origins have mean zero, so Lemma~\ref{res:srayorigin}
gives \eqref{eq:linkoff}. Since $g_1z_j=z_j$, equivariance
of the rays gives $g_1n_j=n_j$ inductively. Thus
\[
 L^\Lambda(\phi(gS))=g_1 L^\Lambda(\phi S),\qquad
 g_1([1]\Lambda)=[1]\Lambda .
\]
Reduction modulo $[1]\Lambda$ gives equivariance on residues.
Invariance of the original pairing under simultaneous transport
gives $\operatorname{off}_v(gy)=\operatorname{off}_v(y)$.
Lemma~\ref{res:raylip} and $d(o,\Lambda)\le\ell$ give its
Lipschitz bound.
For the lower bound use \eqref{eq:perpsplit} and
\eqref{eq:disjointzero},
\[
\begin{aligned}
 b_{n_{j-1}}(\phi y,n_j)&\ge[\phi y,z_j]=[\Pi y,\Pi z_j]\\
 &\ge-j(y)\|z_j\|.
 \end{aligned}
\]
For finite supports, \eqref{eq:changeorigin} now gives
\[
 \operatorname{off}_v(y)
 =\sum_{j=1}^a\big(b_v^{\rm orig}(\phi y,n_j)
                    -b_v^{\rm orig}(\phi y,n_{j-1})\big)
 \ge -j(y)\sum_{j=1}^a\|z_j\| .
\]
Pass to the limit by the Lipschitz bound and \eqref{eq:perpsplit}.
\end{proof}

\begin{lemma}[Vanishing on partition paths]
For\label{res:sraypaths} every rational partition path $u$ and every $t\ge0$,
$\operatorname{off}_v(tu)=0$.
\end{lemma}
\begin{proof}
By homogeneity it suffices to take $t=1$.
Lemma~\ref{res:srayoffset} gives the lower bound since
$j(u)=0$ by \eqref{eq:invtrace}.
For the upper
bound take $N=2^k$ copies $u_i$ on disjoint coordinates and put
$u_*=\boxplus_i u_i$.

For two sums $a,b$ over disjoint sublists of equal size,
put $w_c=\iota_v(2t\phi c)$ for $c=a,b$. By
Lemma~\ref{res:srayscalars},
$d(w_a,w_b)^2=4t^2(\|a\|^2+\|b\|^2)$.
Nonexpansion puts $w=\iota_v(t\phi(a\boxplus b))$ at
distance at most $d(w_a,w_b)/2$ from each endpoint.
Hence $w$ is the midpoint and
\[
 d(\Lambda,w)^2\le
 \tfrac12\sum_{c=a,b}d(\Lambda,w_c)^2
 -t^2(\|a\|^2+\|b\|^2).
\]
Use $\|a\boxplus b\|^2=\|a\|^2+\|b\|^2$ in
\eqref{raylimit} to obtain
$\operatorname{off}_v(a\boxplus b)\ge
\operatorname{off}_v(a)+\operatorname{off}_v(b)$.
Iterate over successive pairs of equal size.
Invariance and the product norm formula give
\[
 0\le N\operatorname{off}_v(u)
   \le b_v^{\rm orig}(\phi u_*,\Lambda)
   \le\ell\sqrt N\,\|u\|.
\]

Divide by $N$ and let $N\to\infty$.
\end{proof}

Consequently for any two disjoint
paths $a,b$ and any centered test $m$ the original inequality
passes through \eqref{eq:linkoff} to give
\[
 b_v^{\rm new}(a\boxplus b,m)
 \ge b_v^{\rm new}(a,m)+b_v^{\rm new}(b,m).
\]
For \eqref{eq:rayind} take $m=R_\Lambda(\phi x)$, first
with $x$ of finite support. For copies $u_i$ independent
of $x$, permutations fixing $x$ give equal pairings. Thus
\[
 0=[u,x]\le b_v^{\rm new}(u,m)
 \le N^{-1}b_v^{\rm new}(u_*,m)
 \le N^{-1/2}\|u\|\|x\|.
\]
Let $N\to\infty$ and approximate within the block of $x$.
The second assertion follows by \eqref{eq:rayplus}, whose
proof uses only the metric and ray inequalities at this origin.

For opposite partition paths $a,a'$ put $r=\|a\|=\|a'\|>0$.
By path isometry and \eqref{raylimit}, for $u=\phi a,\phi a'$,
\[
 d(m,\gamma_u(t))=tr-r^{-1}b_v^{\rm orig}(u,m)+o(1).
\]
The two distances sum to at least $2tr$. Let $t\to\infty$
and apply Lemma~\ref{res:sraypaths} in \eqref{eq:linkoff}. Thus,
also for $r=0$,
\begin{equation}\label{eq:walkopposition}
 b_v^{\rm new}(a,m)+b_v^{\rm new}(a',m)\le0 .
\end{equation}

\paragraph{Parameters.}
Let $(y_i,u_i)$ be a finite family of centered rational
flags of radius at most $R\ge1$ and height at most $B\ge0$.
Assume
\[
 \max(\|y_i\|,\|u_i\|)\le\rho/2,\quad
 \max(j(y_i),j(u_i))\le\eta,\quad
 A\ge1,\quad \rho\ge2,\quad 0<\eta\le1/\rho .
\]

Take $G$ at least the family size, $R,B,\rho,A,\eta^{-1},
\lambda$ and a sufficiently large fixed constant. We give
a construction with $\ell\le G^{412}$. Powers here are
chosen for convenience. Put
\[
 r=G^2,\quad r'=G^{10},\quad K=\lceil G^{400}\rceil,\quad
 L=2Kr',\quad \delta=G^{-200}/(1+\omega_v L).
\]
Here we take the fixed $\lambda$ in \eqref{eq:invfix}
at least $96$, enlarging it before choosing $G$.
Use \eqref{eq:invfix} to replace $y_i,u_i$ by centered rational
$y_i',u_i'$ of invariant norm at most $\delta$, radius at most $\lambda R$
and height at most $B+\lambda R\log(2R/\delta)$, changing
each by at most $\lambda\eta+\delta\le(\lambda+1)\eta$,
since $\delta\le G^{-200}\le\eta$. If $(\lambda+1)\eta>\rho/2$,
replace both flags by zero instead. This changes each by at
most $\rho/2$ and preserves all the upper bounds. Otherwise
the triangle inequality bounds both corrected norms by $\rho$.
Form
\[
 \mathcal Y=\{0,\phi y_i',A\phi u_i':i\},\qquad
 \mathcal P=\{(\phi y_i',A\phi u_i'),(\phi y_i',0):i\}.
\]
Allow every centered bounded direction $z$ on finitely
many coordinates of $I_2$ with $\|z\|\le r'$. For
$x=y_i'$ or $u_i'$ and $a=1$ or $A$ the supports are
disjoint. By \eqref{eq:perpsplit} and \eqref{eq:disjointzero},
\[
 [a\phi x,z]=a[\Pi x,\Pi z],\qquad
 |a[\Pi x,\Pi z]|\le A\delta\|z\|,\qquad
 \|a\phi x\|\le A\rho .
\]
Thus for every $y\in\mathcal Y$ and every allowed $z$,
\begin{equation}\label{eq:walkbound}
 \|y\|\le r,\qquad |[y,z]|\le A\delta r'\le G^{-180}=:\kappa .
\end{equation}

\paragraph{A bound independent of the prime.}
\begin{lemma}[Uniform bound before choosing the endpoint]
For\label{res:srayuniform} every walk of at most $2K$ allowed moves,
\begin{equation}\label{eq:walkupper}
 b_v^{\rm orig}(y,\Lambda)\le G^{30}\qquad(y\in\mathcal Y).
\end{equation}
\end{lemma}
\begin{proof}
At the single place $v$ take the zero test relative to
$\Lambda$, so $\Theta=\omega_v\ell$. To see that the lower
bound in \eqref{pureoffset} applies before choosing the
endpoint, consider any two grid flags $P,Q$. Choose one
permutation $g$ agreeing with $\phi$ on both supports. For
$V=P,Q,P\boxplus Q$, \eqref{eq:linkoff} gives
\[
 H_*(V)=\operatorname{ht}(gV)
            -\omega_v b_v^{\rm orig}(gV,\Lambda).
\]
Indeed the sum is supported on the union of the two supports,
and the offset ignores the mean. Proposition~\ref{res:smoriginalgrid}
at the original test $\Lambda$ therefore gives \eqref{gridshift}
for $H_*$. For any rational flag $U$ with centered translate $U^0$,
nonpositivity of degree and \eqref{eq:linklip} give
\[
 H_*(U)\ge-\Theta\|U^0\|\ge-\Theta\|U\|.
\]
This inequality, the grid bound, permutation invariance and
rounding with \eqref{eq:linklip} suffice for the disjoint-copy
proof of the lower bound in Lemma~\ref{res:pureoffset}.
They hold for every walk, independently of the stopping condition.
In detail, put $x=y_i'$ or $u_i'$ and let $H_*$ retain just
this place. Then
\[
 H_*(x)=\operatorname{ht}(x)-\omega_v b_v^{\rm orig}(\phi x,\Lambda),
 \quad j(x)(1+\Theta)\le\delta(1+\omega_v L)=G^{-200}.
\]
Using radius $\lambda R$ in the lower bound of
\eqref{pureoffset} and the upper bound on $\operatorname{ht}(x)$ gives
\[
 \omega_v b_v^{\rm orig}(\phi x,\Lambda)
 \le B+\lambda R\log(2R/\delta)
       +C\lambda^2 R\log^2(2\lambda R(1+\omega_v L)).
\]
Here $L\le4G^{410}$, so both logarithms are
$O(\log G+\log(1+\omega_v))$. Since $\omega_v\ge(\log2)/d$,
\[
 \frac{1+\log^2(1+\omega_v)}{\omega_v}\ll_M1 .
\]
Dividing by $\omega_v$ and multiplying by at most $A$ gives
an upper bound $O_M(G^4(1+\log^2 G))\le G^{30}$,
uniformly in the place and the endpoint.
\end{proof}

\paragraph{Stopping the walk.}
In the next calculation $b$ denotes the original pairing.
\begin{lemma}[Choice of a common endpoint]
For\label{res:stopping} the preceding families and allowed moves there is an endpoint $\Lambda$ within $2K$ moves such that,
for every $\mu$ obtained from it by at most two further
allowed moves,
\begin{align}
 b(y,\mu)-b(y,\Lambda)&\le e:=G^{-80} &&(y\in\mathcal Y),
 \label{eq:walkone}\\
 |b(y,R_\mu u)-b(y,R_\Lambda u)|&\le\varepsilon:=G^{-6}
                &&((y,u)\in\mathcal P).\label{eq:walktwo}
\end{align}
\end{lemma}
\begin{proof}
Use the function
\[
 F(n)=\sum_{y\in\mathcal Y}b(y,n)
        +G^{-110}\sum_{(y,u)\in\mathcal P}b(y,R_n u).
\]
By Lemmas~\ref{res:srayuniform} and~\ref{res:raylip}, for any
endpoint $n$ reached in at most $2K$ moves,
\[
 F(o)\ge-2G^{-109}r^2,\qquad
 F(n)\le(2G+1)G^{30}+2G^{-109}(G^{30}+r^2)\le G^{33}.
\]
In fact $\#\mathcal Y\le2G+1$, $\#\mathcal P\le2G$ and
\[
 |b(y,R_nu)-b(y,n)|\le\|y\|\,d(R_nu,n)
 =\|y\|\|u\|\le r^2 .
\]
For one move $n'=R_nz$, \eqref{eq:changeorigin},
\eqref{eq:walkbound} and Lemma~\ref{res:basecontract} give
\begin{align*}
 b(y,n')-b(y,n)&=B_n(y,z)\ge[y,z]\ge-\kappa
                       &&(y\in\mathcal Y),\\
 |b(y,R_{n'}u)-b(y,R_nu)|
 &\le r\,d(R_{n'}u,R_nu)\le rr' &&((y,u)\in\mathcal P).
\end{align*}
If \eqref{eq:walkone} fails at $\Lambda$, choose one violating
endpoint $\mu$ within two moves. The preceding bounds give
\[
 F(\mu)-F(\Lambda)\ge e-2(2G+1)\kappa-4G^{-109}rr'\ge e/2.
\]

Otherwise suppose \eqref{eq:walkone} holds for all endpoints
within two moves. In either move $n\mapsto R_n z$, for
$(y,u)\in\mathcal P$ we have $u\in\mathcal Y$, whence
\[
 D_n(u,z)
 =b(u,R_n z)-b(u,\Lambda)+b(u,\Lambda)-b(u,n)-[u,z]
 \le e+\kappa+\kappa .
\]
The middle difference is zero for the first move and at most
$\kappa$ for the second by \eqref{eq:walkbound} and
$B_\Lambda\ge[\cdot,\cdot]$. By Lemma~\ref{res:sraycomm},
\[
 b(y,R_{R_n z}u)\ge b(y,R_n u)
   -\kappa-4r\sqrt{r'}(e+2\kappa)^{1/4}.
\]
Here the intermediate comparison uses
$b(y,R_{R_n u}z)\ge b(y,R_n u)+[y,z]$.
Since $e+2\kappa\le2G^{-80}$ and $r\sqrt{r'}=G^7$,
the decrease in two moves is at most
\[
 2\kappa+8r\sqrt{r'}(e+2\kappa)^{1/4}
 \le 2G^{-180}+8\cdot2^{1/4}G^{-13}
 \le G^{-12}<\varepsilon .
\]
Thus failure of \eqref{eq:walktwo} implies an increase
$>\varepsilon$ in the corresponding unweighted summand, so
\[
 F(\mu)-F(\Lambda)
 \ge G^{-110}(\varepsilon-2G\cdot G^{-12})
       -2(2G+1)\kappa\ge G^{-117}.
\]
Either failure permits an increase of at least $G^{-117}$.
Starting at $o$, after $j<K$ failures we have used at most
$2j$ moves, so every candidate in the next comparison lies
within $2K$ moves. After $K$ failures the endpoint $n$ would satisfy
\[
 F(n)\ge F(o)+KG^{-117}\ge-2G^{-109}r^2+G^{283}>G^{33}.
\]
This contradicts the uniform upper bound. Thus we may stop
with $\ell\le2Kr'=L\le G^{412}$.
\end{proof}
\subsection{Independent variables at the chosen origin}\label{sec:linkind}\label{part:201}
At the origin chosen in Section~\ref{sec:linkwalk} we estimate
the failure of additivity for two independent sets of variables.
We keep the error explicit for use in Section~\ref{sec:linknet}.

In this subsection $b,\iota$ and bars refer to the new space.
Two lists are called independent if a common pattern permutation
puts them on disjoint finite sets of coordinates. Let $y,u$ be centered,
within $\eta$ respectively of $g y_i,g u_i$ for a common $g,i$.
In particular both have norm at most $\rho$. Let $z,w$ be
centered of norms at most $\rho$. Write
\[
 m_1=\iota(Au),\qquad m_2=\iota(Aw),\qquad
 m_{12}=\iota(A(u\boxplus w)),\qquad
 \gamma=C\lambda\rho^2\eta .
\]
\begin{proposition}[Pairings on independent coordinates]
At\label{res:srayindep} the endpoint of Lemma~\ref{res:stopping}, the following
bounds hold with an absolute constant $C$ in $\gamma$.
If $y$ and $z$ are independent, for every centered $m$ at
distance at most $A\rho$ from the new origin,
\begin{equation}\label{eq:linksup}
 b(y\boxplus z,m)\ge b(y,m)+b(z,m)-A\gamma.
\end{equation}
If $(y,u)$ and $(z,w)$ are independent, then
\begin{align}
 |b(y,m_{12})-b(y,m_1)|&\le A\gamma,\label{eq:linkkeep}\\
 b(y\boxplus z,m_{12})&\le b(y,m_1)+b(z,m_{12})+A\gamma .
 \label{eq:linksub}
\end{align}
Independence of $u$ and $(z,w)$ suffices for
\begin{equation}\label{eq:linkdrop}
 |b(z,m_{12})-b(z,m_2)|\le A\gamma.
\end{equation}

Finally if $y$ and $(z,w)$ are independent and $w$ lies within
$\xi$ of a flag of radius $\rho$, then
\begin{equation}\label{eq:linkstrip}
 [\overline{y\boxplus z},\overline w]
 \le [\overline z,\overline w]+\gamma+3\rho\xi.
\end{equation}
For $z=0$ the last error $3\rho\xi$ can be replaced by $\rho\xi$.
\end{proposition}

We first prove a comparison at an arbitrary bounded origin.
\begin{lemma}[Additivity estimate at a distant point]
Let\label{res:farpoint} $n,z$ be bounded and centered, $m$ a centered local
point and $y$ a centered direction. For $t>0$,
\begin{equation}\label{eq:farpoint}
 b_n(y,m)+b_n(z,m)-b_n(y\boxplus z,m)
 \le D_n(y,tz)+d(n,m)^2/(2t).
\end{equation}
\end{lemma}
\begin{proof}
Set $q=R_n(tz)$ and $f(a)=b_n(y,a)-b_n(y\boxplus z,a)$.
The quadrilateral inequality for $m,q$ and the two rays
from $n$, followed by \eqref{raylimit}, gives
\[
 f(m)-f(q)\le d(y,y\boxplus z)d(q,m)=\|z\|d(q,m).
\]
By $B_n\ge[\cdot,\cdot]$,
\[
 f(q)\le B_n(y,tz)-[y\boxplus z,tz]=D_n(y,tz)-t\|z\|^2.
\]
Add these bounds and apply \eqref{eq:basecmp},
\[
 \|z\|d(q,m)\le\frac{t\|z\|^2}{2}+\frac{d(q,m)^2}{2t}
 \le t\|z\|^2+\frac{d(n,m)^2}{2t}-b_n(z,m).
\]
When $m$ is bounded, reversing $m,n$ in \eqref{eq:farpoint}
bounds the negative of the same left side with $D_m(y,tz)$.
\end{proof}
\begin{proof}[Proof of Proposition~\ref{res:srayindep}]
We first put the two sets of coordinates in disjoint positions.
\paragraph{Placing the directions.}
Let $g_0$ put the two independent lists on disjoint
supports $I,J$. Use just $y$ in the first list for
\eqref{eq:linksup} and \eqref{eq:linkstrip}, and just $u$
for \eqref{eq:linkdrop}. Choose a copy $J'$ of $J$ of the
same coordinate types, disjoint from $I,J$, the support of
$g^{-1}g_0^{-1}$ and all corrected flags. Let $\pi$ exchange
$J$ and $J'$. Then
\[
 h_0=g^{-1}g_0^{-1}\pi g_0
\]
acts on the first list as $g^{-1}$, and the second list is
now supported on $J'$.
The new space is equivariant, so apply
this operation also to any free test $m$.
We can now
replace the relevant first inputs by $y_i',u_i'$ with error
at most $\theta=(\lambda+2)\eta$ in distance per input.

By \eqref{eq:linkoff} calculate in the original space
at $\Lambda$, embedding all inputs by $\phi$.
The finite union of the supports of the walk directions
lies in $I_2$. Exchange $\phi(J')$ with a copy in $I_2$
off this union. The exchange fixes each direction, hence
$\Lambda$, and fixes the corrected first inputs in $I_1$.
No support restriction is imposed on a free test $m$.

This last permutation acts on the test lattice too.
For the moment denote the resulting corrected inputs by
$y,u$ and the two other inputs by $z,w$.
Bounded truncation
and recentering let us suppose $z,w$ bounded, since these
operations preserve support, do not increase the norms,
and converge in distance.

\paragraph{The comparisons before perturbation.}
Take $t=G^8$. The directions $z,tz,Aw$ on the second
support have norms at most $G^9\le r'$, so all are allowed.
For \eqref{eq:linksup}
use Lemma~\ref{res:farpoint} at $\Lambda$ and
$D_\Lambda(y,tz)\le e+\kappa$. The total loss is at most
$e+\kappa+(A\rho)^2/(2t)$. For the remaining comparisons put
\[
 U=Au,\quad W=Aw,\quad \mu=R_\Lambda W,\quad
 N=R_\mu U,\quad M=R_\Lambda(U\boxplus W).
\]
Equations \eqref{eq:walkone} and \eqref{eq:raymove} give
$d(N,M)\le\sqrt{2(e+\kappa)}$. By Lemma~\ref{res:stopping}, \eqref{eq:walktwo},
\[
 |b_\Lambda(y,M)-b_\Lambda(y,R_\Lambda U)|
 \le\varepsilon+\rho\sqrt{2(e+\kappa)} .
\]
For $v=z$ or $tz$, the points $\mu,R_\mu v$ are within
one and two allowed moves, respectively. By \eqref{eq:walkone}
and \eqref{eq:walkbound},
\[
 b_\Lambda(U,R_\mu v)\le e,\qquad
 B_\Lambda(U,W)\ge[U,W]\ge-\kappa,\qquad [U,v]\ge-\kappa.
\]
Thus
\[
 0\le D_\mu(U,v)=b_\Lambda(U,R_\mu v)-B_\Lambda(U,W)-[U,v]
 \le e+2\kappa.
\]
Taking $s=\sqrt{e+2\kappa}/r'$ in \eqref{eq:rayrev} gives
$D_\mu(z,U)\le(3/2)r'\sqrt{e+2\kappa}$.
Since $b_\Lambda(z,N)-b_\Lambda(z,\mu)=[z,U]+D_\mu(z,U)$
and $|[z,U]|\le\kappa$, we obtain
\[
 |b_\Lambda(z,M)-b_\Lambda(z,\mu)|
 \le\kappa+2r'\sqrt{e+2\kappa}+\rho\sqrt{2(e+\kappa)}.
\]
This calculation uses only $u$ from the first list.

For \eqref{eq:linksub} the required error has the other
sign. Apply \eqref{eq:farpoint} at $N$ with test $\Lambda$.
Since $D_\mu(U,tz)\le e+2\kappa$, Lemma~\ref{res:sraycomm} gives
\[
 d(R_N(tz),R_{R_\mu(tz)}U)\le4\sqrt{r'}(e+2\kappa)^{1/4}.
\]
Both $\mu$ and $R_\mu(tz)$ are within two moves of $\Lambda$.
Write $b$ temporarily for the original pairing at $o$.
Then \eqref{eq:walktwo}, applied to $(y,U)$ at these two points,
gives
\[
 |b(y,R_{R_\mu(tz)}U)-b(y,N)|\le2\varepsilon .
\]
Indeed each pairing differs from $b(y,R_\Lambda U)$ by at
most $\varepsilon$. To estimate $D_N(y,tz)$, use
\eqref{eq:changeorigin} and insert the same translated point to obtain
\[
 \begin{aligned}
 D_N(y,tz)
 &=b(y,R_N(tz))-b(y,R_{R_\mu(tz)}U)\\
 &\quad+b(y,R_{R_\mu(tz)}U)-b(y,N)-[y,tz].
 \end{aligned}
\]
The first difference is controlled by the distance bound above,
so no stopping estimate at a third move is needed. Since
$|[y,tz]|\le\kappa$ and $\|y\|\le\rho$,
\[
 D_N(y,tz)\le 2\varepsilon+
 4\rho\sqrt{r'}(e+2\kappa)^{1/4}+\kappa .
\]
By \eqref{eq:changeorigin}, $b_N(x,\Lambda)=-b_\Lambda(x,N)$.
Since $d(N,\Lambda)\le\|U\|+\|W\|\le2A\rho$, the comparison
at $N$ gives
\[
 b_\Lambda(y\boxplus z,N)-b_\Lambda(z,N)
 \le b_\Lambda(y,N)+D_N(y,tz)+(2A\rho)^2/(2t).
\]
Replacing $N$ by $M$ on the left changes the difference by at most
$(\|y\boxplus z\|+\|z\|)d(N,M)\le3\rho d(N,M)$.
Apply \eqref{eq:walktwo} at $\mu$ on the right to obtain
\begin{align*}
 b_\Lambda(y\boxplus z,M)
 &\le b_\Lambda(y,R_\Lambda U)+b_\Lambda(z,M)\\
 &\quad+D_N(y,tz)+(2A\rho)^2/(2t)+
       \varepsilon+3\rho\sqrt{2(e+\kappa)} .
\end{align*}
All four errors are $O(G^{-4})$, since $e+2\kappa\le2G^{-80}$,
$\varepsilon=G^{-6}$ and
\[
 (2A\rho)^2/(2t)\le2G^{-4},\qquad
 r'\sqrt{e+2\kappa}\le 2G^{-30},\qquad
 \rho\sqrt{r'}(e+2\kappa)^{1/4}\le 2G^{-14}.
\]
Undo the changes of coordinates. Restoring $u$ moves
$m_1,m_{12}$ by at most $A\theta$, and restoring $y$
moves $y\boxplus z$ by at most $\theta$. Hence by
Lemma~\ref{res:raylip} each pairing changes by at most
\[
 (2A\rho)\theta+(2\rho)A\theta=4A\rho\theta .
\]
Since $G^{-1}\le\eta$ and $\theta=(\lambda+2)\eta$,
this proves \eqref{eq:linksup}--\eqref{eq:linkdrop}.

\paragraph{The first layer.}
For a step $S$ put $c_S=\one_S-r(S)$. Then at the new origin
\begin{equation}\label{eq:linkfirst}
 b(y,\iota c_S)=[\overline y,\overline{c_S}].
\end{equation}
Write $L_S=L^\Lambda(\phi S)$ and
$Q_S=\Lambda+[-1]L_S$ for the uncentered test. Translating by
one and reducing modulo $[1]\Lambda$ gives
\begin{align*}
 \ell_v(Q_S\cap[-1]L_T,L_T)
 &=\ell_v\big(([1]\Lambda+L_S)\cap L_T,[1]L_T\big)\\
 &=r(\overline S\cap\overline T).
\end{align*}
Indeed every common class has a representative in $L_T$
congruent to one in $L_S$, and $L_T\cap[1]\Lambda=[1]L_T$.
As $L_T\subseteq Q_S\subseteq[-1]\Lambda$, purity gives
$Q_S\cap[-a]L_T=Q_S\cap[-1]L_T$ for $a\ge1$.
Shifting the cutoff as in Lemma~\ref{res:rayred} gives
\[
 \partial_\Lambda(T,[r(S)]Q_S)
 =r(\overline S\cap\overline T)-r(S)r(T).
\]
For finite $y$, integrate with $T=y_\beta$ in \eqref{intpair}.
For general centered $y$ take centered finite approximants $y_j$.
By Lemma~\ref{res:raylip}, contraction under reduction and the
quadrilateral inequality, the changes on both sides of
\eqref{eq:linkfirst} are bounded by
$\|c_S\|\operatorname{dist}(y_j,y)\to0$.
Take $S$ a step of $w$. Transport $z,w$ to the fresh
coordinates as above and denote the corrected first input
by $y'$. If $h$ is this last permutation, it fixes $\Lambda$
and sends $Q_S$ to $\Lambda+[-1]L^\Lambda(h\phi S)$.
Thus \eqref{eq:linkfirst} can be evaluated before transport
and its local pairing computed after transport. Write $c_S$
for the transported direction. It is supported on the fresh
coordinates and $\|c_S\|^2=r(S)(1-r(S))\le1$.

Thus the two successive
moves with directions $c_S,tz$ are allowed, with
$t=G^8$ as before.
For $\mu=R_\Lambda c_S$,
\eqref{eq:walkone} and \eqref{eq:walkbound} give
\begin{align*}
 -\kappa&\le b_\Lambda(y',\mu)\le e,\\
 D_\mu(y',tz)&=b_\Lambda(y',R_\mu(tz))-b_\Lambda(y',\mu)
                    -[y',tz]\le e+2\kappa .
\end{align*}
With origin $\mu$ and test $\Lambda$, each term of
\eqref{eq:farpoint} satisfies
$b_\mu(v,\Lambda)=-b_\Lambda(v,\mu)$ by \eqref{eq:changeorigin}.
Since $d(\Lambda,\mu)^2=r(S)(1-r(S))\le1$, we obtain
\[
 b_\Lambda(y'\boxplus z,\mu)-b_\Lambda(z,\mu)
 \le b_\Lambda(y',\mu)+e+2\kappa+\frac1{2t}.
\]
For unbounded $z$ pass to the limit from its centered
truncations. Restoring $y$ contributes at most $\theta$ since
$d(\Lambda,\mu)\le1$. Hence by \eqref{eq:linkfirst},
\[
 [\overline{y\boxplus z},\overline{c_S}]
 -[\overline z,\overline{c_S}]
 \le 2e+2\kappa+(2t)^{-1}+\theta .
\]
For $z=0$ the first move alone gives $e+\theta$.
Let $W$ be the weight of $w$ and $W_\rho=\max(-\rho,\min(\rho,W))$.
The centered step sum on the same flag has weight
\[
 \int_{-\rho}^{\rho}(\one_{W\ge a}-\Pr(W\ge a))\,\dd a
 =W_\rho-\mathbb E W_\rho .
\]
Reduction preserves this single flag and its ranks. For either
$x=y\boxplus z$ or $x=z$ the joint law with the reduced
flag of $w$ gives
\[
 \int_{-\rho}^{\rho}[\bar x,\overline{c_{\{W\ge a\}}}]\,\dd a
 =[\bar x,\overline{w_\rho}],
\]
where $w_\rho$ has weight $W_\rho-\mathbb E W_\rho$.
Indeed the centered indicators are bounded by one and the
weight of $\bar x$ is integrable, so Fubini applies.
The integrated error is
$\le2\rho(2e+2\kappa+(2t)^{-1}+\theta)\le\gamma$,
independently of $A$. For an approximant $w_0$ of radius $\rho$
let $W_0$ be its weight in the joint law with $W$.
Since $|W-W_\rho|\le|W-W_0|$ and $\mathbb E W=0$,
\[
 \begin{aligned}
 d(\overline w,\overline{w_\rho})^2
 &\le d(w,w_\rho)^2=\operatorname{Var}(W-W_\rho)\\
 &\le\mathbb E|W-W_0|^2=d(w,w_0)^2\le\xi^2.
 \end{aligned}
\]
The additional error is at most $(\|y\boxplus z\|+\|z\|)\xi
\le3\rho\xi$, and at most $\rho\xi$ for $z=0$.
\end{proof}

\subsection{One choice for all local arrays}\label{sec:linknet}\label{part:202}
We now choose the finite family in Section~\ref{sec:linkwalk}
simultaneously for the arrays of Sections~\ref{sec:chains}--
\ref{split:exchange}. The bound on the exceptional primes
applies separately to each expression.

Fix a required
exponent $c\ge20$ before choosing the power of $x$ in $h$.
Use the following local precision parameters, in place of
the parameters of the upper estimate,
\[
 n_*=\lceil Z_*\rceil,\quad \mathcal T=Z_*^{c+2},\quad
 e_{\rm sc}=\mathcal T^{-c-8},\quad
 \tau_{\rm sc}=(e_{\rm sc}/\mathcal T)^4,\qquad A=b_*Z_* .
\]
Use the mesh of \eqref{eq:lowergrid} with $K=N_1J_p$ cells
of width $\eta_p$ in the logarithm. Let $a_\tau(l,\mu)$
take values in $[0,1]$, constant on these cells and zero
off them, decreasing weakly in $l$ and zero for $l\ge m$.
Use only sides $s$ with
\begin{equation}\label{eq:linkside}
 1\le m\le n_*,\qquad Y_{\rm sc}^mY_0\le s,\qquad
 d\log s\le\mathcal T .
\end{equation}
The lower bound uses only the occupied depth $m$. In particular $s=q,q'$ work for the occupied layers
by \eqref{rprime} and the estimates after \eqref{eq:lowergrid}.
At $s=p^{\lceil Z_*^5\rceil}$ all depths work since
$\log Y_{\rm sc}=O(\log x)$ and $p\le q_0^2$.

For each side, conjugate, cell and depth $j+1$ choose once
the equivariant rectangle realization of Section~\ref{sec:layers},
using $N=j+1$. In \eqref{rectsum} multiply it by the indicated
coefficient and sum over the $d$ conjugates with the same box
$X$. Fix the order and parentheses on the list of nonzero
terms, independently of the number of trailing zero layers.
Use zero for the empty sum. Thus extension of an array by zero
layers leaves the realization unchanged.

Write
$\mathcal Y(a;s,X)$ for the result.
Here are details of
the uniformity of this application.
The number of cells,
the total ratio and $p^d$ are at most $Z_*$.
Hence
$n_*\log Y_{\rm sc}\le\mathcal T$.
For rectangle precision
$T_2=\mathcal T^{c+20}$ take $h$ so large that
$T_2^C\le b_*$ for the rectangle exponent $C$.

Then take the powers defining $Y_0,\Lambda$ in
Section~\ref{sec:primes} sufficiently large to ensure
\[
 (h x\mathcal T)^{C'}\le Y_0,\qquad
 (G_0/e_{\rm sc})^{20}\le\Lambda,\qquad
 \zeta\le T_2^{-C},
\]
where $G_0$ bounds the rational radii and heights below
and $C'$ can exceed all the fixed powers needed for the
rectangles. Here $G_0$ is polynomial in $h x\mathcal T$
by the estimates after \eqref{rectsum}. These choices
are simultaneous by increasing the exponent of the prime
interval after that of the relative width. In fact, with
$C'$ sufficiently large and the power defining $\Lambda$
increased if necessary, every rectangle of depth $j+1\le m$
and lower endpoint $b$ satisfies
\[
 T_2^C\le b_*\le b\le b_*Z_*,\qquad b^C\le\min(Y_0,\Lambda),
 \qquad (2Y_0)^{j+1}b^C\le Y_{\rm sc}^mY_0\le s\le e^{T_2}.
\]
Also $e^{\eta_p}<1.09$ and $T_2\ge\max(100,\lambda,n_*)$.
Here and below the same proof applies with the increased
precision in Lemma~\ref{res:srayround}, chosen before the
rectangle realizations are fixed.

Here $P$ denotes an auxiliary prime. We take $Y_0>q_0^2$,
so the reductions at $P$ use the original lattices.
Only the places over $p\le q_0^2$ will change origin.
Equivariance passes to the sums, and their invariant
projections vanish by Proposition~\ref{res:sflsplit}.
As proved below, each array has a centered rational approximant
of radius and height $\le G_0$ at distance $\le e_{\rm sc}$.
\begin{proposition}[Reduction of sums with arbitrary joint law]
Fix\label{res:arrayreduce} $r\le\mathcal T$ arrays with $(s_i,m_i)$ satisfying
\eqref{eq:linkside} and set
\[
 V_i=\mathcal Y(a_i;s_i,X_i),\qquad 0\le t_i\le1\quad(1\le i\le r).
\]
Each $X_i$ is uniform on its box, with arbitrary joint law.
Fix the same order of pairwise addition on both sides.
Outside a set of auxiliary primes of weight at most $e_{\rm sc}$,
\begin{equation}\label{eq:linktarget}
 d\left(\overline{\mathop{\boxplus}_i t_i V_i}_P,
    \mathop{\boxplus}_i t_i
    \left(\mathop{\boxplus}_\tau
        Z_P(a_{i,\tau},E_{i,\tau})\right)\right)
 \le e_{\rm sc}
\end{equation}
whenever each $E_{i,\tau}$ is uniform modulo $P^{m_i}$ and
\[
 \Pr\big(E_{i,\tau}\ne \rho_P(\tau\widetilde X_i)
               \bmod P^{m_i}\big)\le\tau_{\rm sc}.
\]
The exceptional set can depend on the chosen expression and
inputs. It works for every such coupling. In particular two
occurrences of one input may use exactly the same residues.

\end{proposition}
\begin{proof}
For each distinct box input take the full periods following
\eqref{names} at the greatest depth required on that input.
On the remaining patterns use an independent uniform replacement.
The full periods give a uniform tuple of $d$ residues by the
splitting isomorphism. Take initial segments for smaller depths.
For each input separately this gives reference residues with
\[
\Pr\big(E^0_{i,\tau}\ne\rho_P(\tau\widetilde X_i)
 \bmod P^{m_i}\big)\le d/Y_0\le T_2^{-4}\le\tau_{\rm sc}.
\]
Indeed write $s_i=uP^m+v$ with $0\le v<P^m$ at the greatest
depth $m$ of this input. The discarded fraction is
\[
 1-(uP^m/s_i)^d\le dv/s_i\le dP^m/s_i\le d/Y_0.
\]
Both the complete periods and the fresh replacement give the
same uniform law. In particular, on repeated occurrences of this
input with depths $m_i\le m_j$ we take
$E^0_{i,\tau}=E^0_{j,\tau}\bmod P^{m_i}$. Separate fresh
coordinates for distinct inputs preserve any independence of
the original boxes. We do not require independence across boxes.
Expand by \eqref{rectsum}. At depth $j+1$ reduce the reference
residue modulo $P^{j+1}$. This preserves uniformity and cannot
increase the mismatch probability. The corresponding flag
agrees with that for the same array extended by zero to depth
$m_i$, since only the first $j+1$ digits enter.
We obtain at most $L=d\mathcal T K n_*\le\mathcal T^4$ terms
with the prescribed parentheses. Positive scaling distributes
over each binary addition, so we may include $t_i$ in the
rectangle coefficients. A factor zero removes the entire sum.

Write $Y$ for a rectangle realization, $F$ for its centered
rational approximant and $Z$ for the corresponding residue
flag. For a resulting coefficient $\alpha\in[0,1]$ round
$\alpha F$ by \eqref{rounding} at spacing $1/T_2$, obtaining
$Q$ with height at most $\alpha\operatorname{ht}(F)$. Then
\[
 d(Q,\alpha Y)\le3/T_2,\qquad
 d(\bar Q_P,\alpha Z)\le4/T_2
\]
outside weight $1/T_2$ for the second bound. Indeed reduction
contracts the first error, and the rectangle comparison adds
at most $1/T_2$. The exceptional set is independent of the
reference residue.
Use $S_0,B_*$
as after \eqref{rectsum}, with this $L$ and the largest
of the radius and height bounds.
Take $G_0\ge2S_0+B_*+L+d$. Every partial grid sum over
$j$ terms has radius $\le j(R_0+2/T_2)\le S_0$ by
\eqref{rounding} and \eqref{eq:rankadd}, where $R_0$ bounds
the radii before rounding. No intermediate recentering
is required.

The distance errors and exceptional weights from individual
terms total $O(L/T_2)$. At each addition $j$ let $A_{jP}$ be
the reduction of the grid sum and $B_{jP}$ the sum of the
two reductions. Retain the means until the final centering.
With a superscript $\circ$ denoting centering, put
\[
 D_{jP}=\frac{\|B_{jP}^\circ\|^2-[A_{jP}^\circ,B_{jP}^\circ]}{4S_0}.
\]
Reduction preserves means and individual norms and contracts
distance. In particular the pairings of the two inputs can
only increase. By the norm formula for their sum and equality
of the means,
$\|A_{jP}^\circ\|\le\|B_{jP}^\circ\|$, so
\[
 d(A_{jP},B_{jP})^2=8S_0D_{jP}
     +\|A_{jP}^\circ\|^2-\|B_{jP}^\circ\|^2\le8S_0D_{jP}.
\]
Use $B_{jP}^\circ/(4S_0)$ at the selected place over $P$
and zero elsewhere in \eqref{eq:retainres}. The oscillation is
at most one. For the two reduced inputs $u,v$ the identity
\[
 [u,B_{jP}^\circ]+[v,B_{jP}^\circ]=\|B_{jP}^\circ\|^2
\]
gives exactly $D_{jP}$ after subtracting the pairing with
$A_{jP}$ and dividing by $4S_0$. Sum over the additions.
Each intermediate height cancels, the final height is nonnegative,
and the sum of the initial heights and the merge errors is at most
$LB_0+\lambda L S_0\log(2S_0T_2)=B_*$. Thus
\[
 \sum_P\frac{\log P}{d}\sum_j D_{jP}\le B_*,
 \qquad
 \left(\sum_j d(A_{jP},B_{jP})\right)^2
 \le8S_0 L\sum_j D_{jP}.
\]
For $\epsilon_1=e_{\rm sc}/10$, discard primes with
$\sum_j D_{jP}>\epsilon_1^2/(8S_0L)$. Their weight is at most
\[
 \frac{8dS_0LB_*}{\epsilon_1^2\Lambda}\le\epsilon_1 .
\]
Indeed $S_0LB_*\le G_0^3$ and $\Lambda\ge(G_0/e_{\rm sc})^{20}$
give $8dS_0LB_*/(\epsilon_1^3\Lambda)\le
8000d\,e_{\rm sc}^{17}G_0^{-17}\le1$ for large $x$.
At an addition the error is at most the sum of the two
input errors plus $d(A_{jP},B_{jP})$ by contraction.
Induction with the prescribed parentheses therefore bounds the
total error from the additions by $\epsilon_1$. Within each
coordinate the rectangle targets sum exactly by
\eqref{eq:digitpair} on the common residue. Write $Q_*$ for
the final grid sum before centering, $V=\boxplus_i t_iV_i$
and $Z^0$ for the reference target. Thus
\[
 d(Q_*,V)\le3L/T_2,\qquad
 d(\overline{Q_*}_P,Z^0)\le4L/T_2+\epsilon_1 .
\]
The first estimate uses only contraction at each addition.
Hence $d(\bar V_P,Z^0)\le7L/T_2+\epsilon_1$ outside weight
$L/T_2+\epsilon_1$. Since $V$ is centered, removing the mean
of $Q_*$ does not increase its distance to $V$. This gives
the asserted rational approximation with radius $\le2S_0$
and height $\le B_*$ by the same telescoping estimate.

The excluded primes have been determined using the grid sums
and the individual rectangle estimates, before specifying
the new residues. For each occurrence separately,
\[
 \Pr(E_{i,\tau}\ne E^0_{i,\tau})
 \le\tau_{\rm sc}+d/Y_0\le2\tau_{\rm sc}.
\]
Change the assembled target in each coordinate in turn.
The new residues on repeated occurrences need not agree.
Since $m_i\log P\le\mathcal T$, Lemma~\ref{res:intcontinuity}
and contraction at every addition contribute in total at most
\[
 4d\mathcal T\Delta(2\tau_{\rm sc},\mathcal T)
 \ll_M \mathcal T^{-1/2}
       (e_{\rm sc}^{3/2}+e_{\rm sc}^2)=o(e_{\rm sc}).
\]
Indeed $\Delta(t,H)\le\sqrt3\,t^{3/8}+\sqrt{tH}$, and
$L/T_2\le\mathcal T^{-c-16}=o(e_{\rm sc})$. This proves
\eqref{eq:linktarget}.
We add squared norms only for independent coordinates and
retain the indicated sum for dependent inputs.
\end{proof}
\paragraph{Including observations in the sums.}
\begin{lemma}[Reduction with additional observations]
In\label{res:sraymixed} Proposition~\ref{res:arrayreduce} we may also use up to $\mathcal T$
terms $t\mathcal F(U)$, $0\le t\le1$, where $U$ is any
finite random variable on the coordinates with $H(U)\le\mathcal T^2$.
On the right use $tU_P(U)$, the same partition in the
residue model.

In particular $U$ may be the remainder of a
box coordinate on division by an integer which does not
divide its side.
Neither uniformity of $U$ nor independence
from the boxes is needed.

\end{lemma}
\begin{proof}
Each step of the partition path is a generating step. Its
reduction is the corresponding step of $U_P(U)$ by the
first layer construction of \eqref{eq:firstlayer}, projected
to the chosen residue embedding as after \eqref{joinexact}.
Passing from finite truncations by contraction gives
$\overline{t\mathcal F(U)}_P=tU_P(U)$ at every auxiliary
prime. On restriction of scalars each such step consists of
$d$ copies of the rational one. Division by $d$ in the
degree therefore gives \eqref{eq:gaussianround} with the same
normalization.

In Lemma~\ref{res:modround} use $\theta=0$ and
$\delta=1/T_2$ for the scaled path. Choose the clipping radius
\[
 R=\delta\lceil4\mathcal T^2 T_2^2\rceil\ge4\mathcal T^2 T_2 .
\]
Then both endpoints and all interior weights are in
$\delta\Z$, as required by \eqref{eq:retainres}.
The weight $X$ of the scaled path has variance
$\sigma^2=t^2H(U)\le\mathcal T^2$ by \eqref{observation}.
Since $\mathbb E X^4=3\sigma^4$, we obtain
\[
 \|(|X|-R)_+\|_2\le \frac{(\mathbb E X^4)^{1/2}}R
 \le\frac{\sqrt3\,\mathcal T^2}R,\qquad
 \operatorname{ht}\ll 1+\mathcal T .
\]
Hence the error is at most $(1+\sqrt3/4)/T_2<2/T_2$
both before and after reduction, with no prime excluded.
For $\sigma=0$ take zero.
Keep the rounded means until the
end, as after \eqref{eq:retainres}.
For at most $2\mathcal T$ arrays and $2\mathcal T$ observations,
including the two expressions in the comparison below, use
\[
 L=2d\mathcal T K n_*+2\mathcal T\le\mathcal T^4
\]
for large $x$, since $K\le Z_*$ and $n_*=\lceil Z_*\rceil$.
Enlarge $R_0,B_0$ to include the clipping radius and the
observation heights. With $S_0=L(R_0+2)$ and
$B_*=LB_0+\lambda LS_0\log(2S_0T_2)$ take
$G_0\ge2S_0+B_*+L+d$ as before. The same estimate for
$\sum_{P,j}(\log P)D_{jP}/d$ applies to these additions,
including those between a partition and an array. Thus the
additional input errors total $O(\mathcal T/T_2)$ and the
addition errors are at most $e_{\rm sc}/10$ outside weight
$e_{\rm sc}/10$.
All enlarged size bounds are still polynomial in $hx\mathcal T$
with exponents fixed before the choice of the prime mass.
\end{proof}

For two such expressions $U_1,U_2$ with residue targets
$V_1,V_2$, apply Lemma~\ref{res:sraymixed} to $U_1,U_2$
and $U_1\boxplus U_2$ with the same choices of residues.
The total excluded weight is at most $3e_{\rm sc}$. At a
remaining prime put $U_3=U_1\boxplus U_2$ and
$V_3=V_1\boxplus V_2$. For each $j=1,2,3$, preservation of
the norm under reduction gives
\[
 \left|\|U_j\|^2-\|V_j\|^2\right|
 \le e_{\rm sc}(2\|U_j\|+e_{\rm sc}).
\]
Use $2[U_1,U_2]=\|U_3\|^2-\|U_1\|^2-\|U_2\|^2$ and
the same identity for the targets. Thus twice the absolute
difference of pairings is bounded by
$4e_{\rm sc}(\|U_1\|+\|U_2\|)+3e_{\rm sc}^2$ by the triangle
inequality. We obtain
\[
 \left|[U_1,U_2]-[V_1,V_2]\right|
 \ll (1+\|U_1\|+\|U_2\|)e_{\rm sc}
\]
outside weight $3e_{\rm sc}$. In particular
\begin{equation}\label{eq:obspositive}
 [\mathcal Y(a;s,X),\mathcal F(U)]\ge -e_{\rm sc}\mathcal T^2
 \qquad(H(U)\le\mathcal T^2).
\end{equation}
Indeed choose a prime outside the three exceptional sets and
use full periods for $X$.

Its target $V_1$ on the $d$ independent
residues and the observation target $V_2$ satisfy
\[
 \|V_1\|^2\le d n_*\log Z_*,\qquad
 \|V_2\|^2=H(U),\qquad [V_1,V_2]\ge0 .
\]
The first bound integrates $a_\tau^2\le1$ over a range of
ratio at most $Z_*$ on each layer. The last uses
\eqref{eq:fixedpos} since $V_2$ is fixed over $U$.
Thus the comparison contributes $O_M(\mathcal T e_{\rm sc})$,
which gives \eqref{eq:obspositive} for large $x$.
For a list, superadditivity gives the sum of these lower
bounds even when its boxes are dependent.

\paragraph{A finite family of pairs.}
\begin{lemma}[Rounding two arrays on a common input]
Fix\label{res:srayround} $s,m$ as in \eqref{eq:linkside} and a uniform input $X$.
With the increased internal precision specified below, put
$a^\flat=e_{\rm sc}\lfloor a/e_{\rm sc}\rfloor$ entrywise.
Then
\[
 d(\mathcal Y(a;s,X),\mathcal Y(a^\flat;s,X))
 \le2\mathcal T e_{\rm sc}.
\]
The same construction works for both members of every pair.
\end{lemma}
\begin{proof}
For fixed $s,m$ use a single uniform reference input.
A common uniform residue tuple for two arrays on this input
is obtained by full periods as after \eqref{names}, since
$dP^m/s\le d/Y_0$.
Use the following precision from the outset, before fixing
any realizations $\mathcal Y$,
\[
 e_{\rm in}=e_{\rm sc}^4,\quad
 \tau_{\rm in}=(e_{\rm in}/\mathcal T)^4,\quad
 T_2=\mathcal T^{4c+50}.
\]
Increase the powers in $h,Y_0,\Lambda$ in that order as above,
using the enlarged polynomial bound $G_0$. Thus
\[
 d/Y_0\le T_2^{-4}\le\tau_{\rm in},\quad
 L/T_2\le\mathcal T^{-4c-46}=o(e_{\rm in}),\quad
 (G_0/e_{\rm in})^{20}\le\Lambda.
\]
Here $\tau_{\rm in}=\mathcal T^{-16c-132}$ and
$T_2^{-4}=\mathcal T^{-16c-200}$. Apply \eqref{eq:linktarget}
at this precision to the two realizations $U,V$ and their sum
on the common reference
residues. For this pair the three exceptional sets have total
weight at most $3e_{\rm in}<1$. The prime may depend on
the pair. The original tolerance $\tau_{\rm sc}$ still gives
error at most $e_{\rm sc}$ by the continuity estimate at the
end of Proposition~\ref{res:arrayreduce}.
At such a prime let $Z,Z^\flat$ be the targets for $U,V$.
Reduction preserves the norm of each individual flag, so
\[
 \max\big\{|\|U\|-\|Z\||,\ |\|V\|-\|Z^\flat\||,\
 |\|U\boxplus V\|-\|Z\boxplus Z^\flat\||\big\}\le e_{\rm in}.
\]
By \eqref{eq:digitpair} both target norms are at most
$B=\sqrt{dm\log P}$. Use the identity
\[
 d(U,V)^2=2\|U\|^2+2\|V\|^2-\|U\boxplus V\|^2
\]
also for the targets. The three differences of squares give
\[
 |d(U,V)^2-d(Z,Z^\flat)^2|\le(12B+5e_{\rm in})e_{\rm in}.
\]
The reference residues are independent across conjugates
by \eqref{splitbox}. Thus
\[
 d(Z,Z^\flat)^2
 =\sum_\tau\sum_{j<m}\int_1^P
 |a_\tau(j,\mu)-a_\tau^\flat(j,\mu)|^2\,\frac{\dd\mu}{\mu}
 \le B^2e_{\rm sc}^2 .
\]
Thus rounding entries down
to multiples of $e_{\rm sc}$ changes a realization by at most
\[
 e_{\rm sc}\sqrt{dm\log P}+O(\sqrt{\mathcal T}\,e_{\rm sc}^2)
 \le 2\mathcal T e_{\rm sc}.
\]
Indeed $P\le Y_{\rm sc}$ and \eqref{eq:linkside} give
$B^2\le d\log s\le\mathcal T$. In particular
$\max(\|U\|,\|V\|)\le\sqrt{\mathcal T}+e_{\rm in}
\le\mathcal T/3$ for large $x$.
\end{proof}

For each admissible $(s,m)$ fix one reference input and use
Lemma~\ref{res:srayround} for all ordered pairs on it. Extend
the shallower array by zero to the larger depth $m$ of the
pair. This preserves \eqref{eq:linkside} and the realization,
since zero terms were omitted. Include pairs $(a,0)$ and
$(a,a)$. For the rational approximants $y_i,u_i$ to the
rounded pair, equivariance gives a single permutation $g$
such that
\[
 \max\{d(\mathcal Y(a;s,X),gy_i),d(\mathcal Y(a';s,X),gu_i)\}
 \le(2\mathcal T+1)e_{\rm sc}\le\eta,
 \qquad \eta=10\mathcal T^2e_{\rm sc}.
\]
Indeed on the union of the two finite supports, the
reference input and $X$ have equally many patterns in each
corresponding fiber. Bijections of these fibers give one
permutation $g$ transporting both realizations, even when
their occupied depths differ. The approximants
have norms at most $\rho/2$ for $\rho=\mathcal T$, and invariant
norms $\le e_{\rm sc}$ by \eqref{eq:perpsplit} applied to the
rounded realizations. The family has size at most
\[
 n_* e^{\mathcal T}
 (1+\lfloor e_{\rm sc}^{-1}\rfloor)^{2d n_* K}
 \le\exp(\mathcal T^4).
\]
Indeed the logarithm of the count is at most
\[
 \log n_*+\mathcal T+
 2dn_*K\big(\log2+(c+8)\log\mathcal T\big)
 \le\mathcal T^4
\]
since $K,n_*\le\mathcal T$ and $c$ is fixed. This counts
ordered pairs after rounding, with no factor for their placements.
At each place take $R=\max(1,G_0)$, $B=G_0$ in the
parameters of Section~\ref{sec:linkwalk}. We have
\[
 0<\eta=10\mathcal T^{-c-6}\le1/\rho,\qquad
 \max(R,B,\rho,A,\lambda,\eta^{-1})\le\exp(\mathcal T^5)
\]
for large $x$, since the logarithms of these parameters
are $O(\log x)$. Thus Lemma~\ref{res:stopping} applies with
$G=\exp(\mathcal T^5)$. Its endpoint may vary with the place.
At each place
Proposition~\ref{res:srayindep} gives \eqref{eq:linksup}--\eqref{eq:linkstrip} with
\[
 \gamma\ll\lambda \mathcal T^4 e_{\rm sc}
      \le\mathcal T^{-c},\qquad
 \log(2+\Theta)\ll_M\mathcal T^5 .
\]

For the second assertion sum $\ell_v\le G^{412}$ with
weights $\omega_v$ over $p\le q_0^2$. The power of $x$
in this logarithmic bound is independent of that in $h$.
This order of choice is essential in the global comparison.

\section{The discrete estimate and the height of a sum}\label{sec:twosets}\label{part:203}
In this section we prove \eqref{discrete}, the arithmetic
inequality used in the lower height bound of Section~\ref{part:21}.
The local estimates of Sections~\ref{sec:chains}--\ref{split:exchange}
give two different contributions. At the places above $Q$ we
subtract the pairing with the common summand before applying
the height comparison of Section~\ref{sec:global}.

\subsection{The geometry used in the calculation}\label{part:204}
The sum of two filtrations is defined by their midpoint.
We use the metric inequalities of Section~\ref{sec:rays}
to bound the change in a local pairing when one summand
is a large multiple of the test direction.

In the metric cone of filtrations with origin $0$, set
\[
 \|Y\|=\operatorname{dist}(Y,0),\qquad
 [Y,Z]=\tfrac12(\|Y\|^2+\|Z\|^2-\operatorname{dist}(Y,Z)^2).
\]
Writing $Y\boxplus Z$ for twice the midpoint, we use
\begin{align*}
 \operatorname{dist}(Y\boxplus Z,Y'\boxplus Z')
 &\le\operatorname{dist}(Y,Y')+\operatorname{dist}(Z,Z'),\\
 \|Y\boxplus\rho Z\|^2
 &=\|Y\|^2+2\rho[Y,Z]+\rho^2\|Z\|^2\qquad(\rho\ge0).
\end{align*}
All the sums here have the indicated parentheses.
The proof needs no bilinearity of $[\, ,\,]$. A local test $n_v$
has norm $|n_v|$ equal to its distance from the local origin. Denote
the local pairing by $b_v(Y,n_v)$, abbreviated $b_v(Y)$ when the
test is fixed. Lemmas~\ref{res:rayexist} and~\ref{res:raylip} give, for centered filtrations,
\[
 |b_v(Y)-b_v(Z)|\le |n_v|\operatorname{dist}(Y,Z),\qquad
 |b_v(Y)|\le |n_v|\|Y\|.
\]

\begin{lemma}[Perturbation of a multiple of the test]
Let\label{res:perturb} $F,Z$ be centered, $t\ge0$, $\rho>0$ and $n_v=\iota_v(tF)$. Then
\[
 |n_v|=t\|F\|,\qquad b_v(\rho F)=\rho t\|F\|^2,
\]
and
\begin{equation}\label{perturb}
 b_v(Z\boxplus\rho F)-b_v(\rho F)
 \le t\big([Z,F]+\|Z\|^2/(2\rho)\big).
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{rayineq} and Lemma~\ref{res:rayexist},
\[
 \rho t\|F\|^2=[\rho F,tF]\le b_v(\rho F)
 \le \rho\|F\|\,|n_v|=\rho t\|F\|^2 .
\]
Put $u=\|Z\boxplus\rho F\|$. Applying the same norm bound
to the first term of \eqref{perturb} and using
$t(u-\rho\|F\|)^2/(2\rho)\ge0$, we bound its left side by
\[
 t\|F\|\,\|Z\boxplus\rho F\|-\rho t\|F\|^2
 \le \frac{t}{2\rho}\big(\|Z\boxplus\rho F\|^2-\rho^2\|F\|^2\big)
 =t\big([Z,F]+\|Z\|^2/(2\rho)\big).
\]
\end{proof}
\subsection{The three filtrations}\label{part:205}
The original variables and their translates give filtrations
$Y$ and $B$. A third filtration $F$ retains the residues
needed for the separate estimate over $Q$ in Section~\ref{part:206}.

Retain $a_0=h x$, and let $\mathcal V$ be the places in
\eqref{flatten} and $\mathcal Q$ the separate set over $Q$, with
$\sum_{\mathcal Q}\omega_v=\log Q$ and $\mathcal V\cap\mathcal Q=\varnothing$.
The case $I=0$ is immediate, so take $I\ge1$.

Index the original and added pieces by $i\in\mathcal J$
and denote the class of $i$ by $b(i)$.
Take jointly uniform independent vectors
\[
 X_i\in(\Z/q\Z)^d,\qquad
 Y_b\in(\Z/q'\Z)^d,\qquad q'=Q^{r'}q_0^N .
\]
With respect to the integral basis lift $Y_b$ by the least nonnegative
representatives and put
\[
 Z_i=X_i-\widetilde Y_{b(i)}\pmod q.
\]
For a finite random variable $U$, write $\mathcal F(U)$ for
the filtration of its partition into fibers.

Define
\[
 B=\mathcal F((Z_i)_i),\qquad
 F=\mathcal F(((Y_b\bmod Q^{r'})_b,(Z_i)_i)),\qquad
 H_0=|\mathcal J|d\log q .
\]
For each $i$ form $\mathcal P_i$ from the realizations $Y_{i,\tau}(X_i)$
in the prescribed order within the box. Put
\[
 Y=\mathop{\boxplus}_{i\in\mathcal J}\mathcal P_i,\qquad Z=Y\boxplus B .
\]
Use the parameters
\[
 t=2x^2a_0,\quad \rho=x^{10},\quad
 t_v=\lceil x\log^2 x\rceil a_0/p\quad(v\mid p,\ v\in\mathcal V).
\]
On $\mathcal Q$ take the image of $tF$. On $\mathcal V$ use the test
of Section~\ref{sec:chains}, formed by combining the local layer
filtrations on the $Y_b$ with $t_v B$.
Write
\[
 G_0=r'a_0\sum_b D(f_b)-
 \tfrac12 a_0\sum_{\nu,\tau}\int f_{\nu,\tau}^2 e^{-u}\dd u,
 \qquad I_v=\sum_b\mathcal I_v(u_{v,b}).
\]
\begin{lemma}[Independence after translation]
The\label{res:smtranslate} tuple $(Z_i)_i$ is uniform and independent of $(Y_b)_b$. In particular,
\[
 \|B\|^2=H_0,\qquad \|F\|^2=H_0+Idr'\log Q.
\]
\end{lemma}
\begin{proof}
For fixed $(Y_b)_b$ the map $(X_i)_i\mapsto(Z_i)_i$ is a translation
of the product group. Since $Q^{r'}\mid q'$, the residue
tuple has $Q^{Idr'}$ equally likely values. The two partitions
have $q^{d|\mathcal J|}$ and $q^{d|\mathcal J|}Q^{Idr'}$
equal fibers, respectively. Their squared norms are the logarithms
of these cardinalities.
\end{proof}
\subsection{Local estimates used}\label{part:206}
The estimates of Sections~\ref{sec:chains}--\ref{split:exchange}
have a common term involving $H_0$. We eliminate it separately
on $\mathcal V$ and $\mathcal Q$ before summing over the places.

For $v\in\mathcal V$ let $A_v$ be the mass defined in
\eqref{chainmass} and put $e_v'=(I+1)t_v x^{-8}$.
The three local estimates are
\begin{equation}\label{localthree}
 \begin{aligned}
 b_v(Y)&\ge A_v+I_v-e_v',\\
 b_v(B)&\ge t_vH_0-e_v',\\
 b_v(Z)&\le A_v+t_vH_0+e_v'
 \end{aligned}
 \qquad(v\in\mathcal V).
\end{equation}
Sections~\ref{part:220}, \ref{part:225} and \ref{part:226}
give these inequalities in order. The same weighted sum $A_v$
of local layer masses occurs in the first and third lines.
At $v\in\mathcal Q$, Sections~\ref{part:221} and~\ref{part:225}
give respectively
\begin{equation}\label{localQ}
 b_v(Y)\ge G_0-Ia_0 x^{-8},\qquad
 b_v(B)\ge tH_0-tx^{-8}.
\end{equation}
Lemma~\ref{res:jsplit} gives the first bound below and
Lemma~\ref{res:smweights} gives the other three.
\[
 [Z,F]\le H_0+Ix^{-9},\quad \|Z\|^2\le Ix^4,\quad
 \sum_{\mathcal V}\omega_v t_v\le a_0 x^2,\quad
 \sum_{\mathcal V\cup\mathcal Q}\omega_v |n_v|\le W:=a_0x^5\sqrt I .
\]
\begin{lemma}[Cancellation of the common term]
Assume\label{res:entropy} \eqref{localthree}, \eqref{localQ} and the preceding bounds. Then
\[
 b_v(Y)+b_v(B)-b_v(Z)\ge I_v-3e_v'\quad (v\in\mathcal V).
\]
For $v\in\mathcal Q$,
\begin{align*}
 b_v(Y)+b_v(B)-b_v(Z\boxplus\rho F)+b_v(\rho F)
 &\ge G_0-Ia_0x^{-8}-t(x^{-8}+Ix^{-9}+Ix^4/(2\rho))\\
 &\ge G_0-6Ih .
\end{align*}
\end{lemma}
\begin{proof}
For $v\in\mathcal V$ the lower bound from \eqref{localthree} is
\[
 (A_v+I_v-e_v')+(t_vH_0-e_v')-(A_v+t_vH_0+e_v')=I_v-3e_v'.
\]
For $v\in\mathcal Q$, Lemma~\ref{res:perturb} gives
\[
 b_v(Z\boxplus\rho F)-b_v(\rho F)
 \le t(H_0+Ix^{-9}+Ix^4/(2\rho)).
\]
Subtract this bound from the sum in \eqref{localQ}. Since
$t=2x^2a_0$, $\rho=x^{10}$ and $a_0=xh$,
\[
 \frac{Ia_0x^{-8}+t(x^{-8}+Ix^{-9}+Ix^4/(2\rho))}{Ih}
 =x^{-7}+2x^{-5}/I+2x^{-6}+x^{-3}\le6.
\]
\end{proof}

\begin{lemma}[Norms and total weight of the tests]
With\label{res:smweights} the parameters of Section~\ref{part:205}, for sufficiently large $x$,
\[
 \|Z\|^2\le Ix^4,\qquad
 \sum_{\mathcal V}\omega_v t_v\le a_0x^2,\qquad
 \sum_{\mathcal V\cup\mathcal Q}\omega_v|n_v|\le W.
\]
\end{lemma}
\begin{proof}
There are at most $I(x+O(L_1))$ pieces, each with
$d$ functions of depth at most $N$ and logarithmic width
at most $\log 2$.
Reduction preserves the norm of a single filtration.
For each coordinate choose a good auxiliary prime in
\eqref{names}. The array of a piece has entries in $[0,1]$,
so \eqref{eq:digitpair} gives
\[
 \|Y_\tau(X_i)\|\le e+
 \left(\sum_{j<N}\int_1^P A_\tau(j,y)^2\,\frac{\dd y}{y}\right)^{1/2}
 \le e+\sqrt{N\log 2}.
\]
This estimate needs no common prime for different pieces.

Within one box we use only the triangle inequality.
By Section~\ref{part:169} and Proposition~\ref{res:sflsplit}
the invariant projections vanish. Thus \eqref{eq:disjointmetric}
for the independent $X_i$ gives
\[
 \|Y\|^2=\sum_i\|\mathcal P_i\|^2
 \le |\mathcal J|d^2(e+\sqrt{N\log 2})^2 .
\]
Since $N=\lceil x\rceil$, $L_1=O_C(\log x)$ and
$r'\log Q\le\log q=x^2+O(e^{-x^2})$,
Lemma~\ref{res:smtranslate} now yields
\[
 \|Y\|^2\ll_M Ix^2,\qquad
 \|B\|^2=H_0,\qquad \|F\|^2=H_0+Idr'\log Q\ll_M Ix^3.
\]
Thus $\|Z\|^2\le2(\|Y\|^2+\|B\|^2)\ll_M Ix^3\le Ix^4$
for sufficiently large $x$.
For the test
above an ordinary $p$, the part on each $Y_b$ has norm
$\ll_M t_v(1+\sqrt{m\log p})$ with
$m=\lceil x\log^2x\rceil$.
Indeed the $m_1$ terminal cells per coordinate have total
logarithmic length $m_1\lambda_p\le\log p$.

By $\sigma_V(l)\le t_v$ just before \eqref{chainmass}
and \eqref{eq:digitpair}, the squared norm of each scaled
coordinate target is at most $m(\log p)t_v^2$.
For the $d$ coordinates together the triangle inequality suffices.
By \eqref{eq:linktarget} for a single array, the scaled error
for the box is at most $A e_{\rm sc}$, bounded by
\[
 A Z_*^{-3}=a_0/(q_0^3 Z_*^2)\le t_v
 \qquad(p\le q_0^2).
\]
The squared norms add across the independent boxes $Y_b$
by \eqref{eq:disjointmetric}, since the realizations have
zero invariant projection. Adding $t_vB$ by the triangle
inequality gives
\[
 |n_v|\ll_M t_v\big(\sqrt I(1+\sqrt{m\log p})+\sqrt{H_0}\big)
 \ll_M t_v x^{3/2}\sqrt I
\]
since $H_0\ll_M Ix^3$ and $\log p\le2L_1$. Thus
$|n_v|\le t_v x^2\sqrt I$ for large $x$.
Furthermore
\[
 \sum_{\mathcal V}\omega_v t_v\le
   a_0m\sum_{2\le j\le q_0^2}(\log j)/j
      \ll a_0 x\log^4 x\le a_0x^2 .
\]
Since $Q$ is fixed, we conclude that
\[
 \sum_{\mathcal V\cup\mathcal Q}\omega_v|n_v|
 \le a_0x^4\sqrt I+t(\log Q)\|F\|
 \ll_M a_0\sqrt I(x^4+x^{7/2}\log Q)=o(W).
\]
\end{proof}

\begin{lemma}[Height of the complementary pieces]
Let\label{res:smcomplement} $Y_c$ be the sum of the complementary pieces of $Y$.
For the choices of $C,h,Y_0,\Lambda$ below there is a word filtration $U_c$ with
\[
 \operatorname{dist}(U_c,Y_c)\le x^{-20},\qquad
 \operatorname{ht}(U_c)\le h/4 .
\]
\end{lemma}
\begin{proof}
The large side
$q$ is still available for all complementary pieces.
They have support in $a_0/q_0^2\le\mu\le a_0/q_0$.
Break their functions into rectangles, one for each
nonempty cell and coordinate, of height the indicated
integer depth.

Here $a$ is the exponent chosen before
\eqref{eq:lowergrid}.
We count the original cells of width
$\eta'$ before taking any local infima.
Since the cuts between
pieces are at cell boundaries, the number of rectangles is at most
\[
 d I(m'+Km_0)
 \le d I(1+2L_1m_0/\eta)
 \ll_{M,C} x^{2a+6}\log x\le x^{2a+10}
\]
for large $x$, with the exponent of $q_0$ fixed.
For this paragraph take precision
parameter $T_c=x^{10(a+30)}$ in Section~\ref{sec:layers}.
The rectangle construction and \eqref{eq:gaussianround}
give word approximants of radius $\le T_c^{C_1}$,
height $\le(a_0/q_0)T_c^{C_1}$ and error $\le 2/T_c$
for a fixed $C_1$, with distance error $\le 2/T_c$ after
reduction off weight $2/T_c$ at coupling tolerance $T_c^{-4}$.

Indeed the centered projected
choice there is approximated by its finite word $y_1$,
and its height is bounded by $u(100T_c^2)^{a_1}+S^{30}$
in the local notation of that construction, with $u$
the upper endpoint of the rectangle.

We can use the
full-period coupling of each input.
With $e,\tau_0$ as in
Section~\ref{sec:primes}, its redraw probability is at most
\[
 d(2Y_0)^N/q\le \exp(-x^2/2)\le\min(\tau_0,T_c^{-4})
\]
for large $x$, since $N\log(2Y_0)=O(x\log x)$. Thus the
same tuple works both for the coarser rectangle construction
and for the prescribed realizations of accuracy $e$ on
the complementary grid of width $\eta'$.

For this use increase $C$ in $q_0\in[x^C,2x^C]$ at the
outset so that
\[
                  x^{2a+12}T_c^{C_1}\le x^C/8 .
\]
The exponent $C_1$ was fixed by the rectangle estimate
before choosing $C$. Its hypotheses hold with the lower
endpoint $\ge a_0/q_0^2$ by taking the powers in $h$
and then in $Y_0,\Lambda$ large enough. In particular
$N\log(2Y_0)=O(x\log x)\le T_c$ and
$\log q\le T_c$. The total height of the individual words is at most
\[
 x^{2a+10}(a_0/q_0)T_c^{C_1}\le h/(8x).
\]

Write $\mathcal G$ for the bound $G_0$ of
Section~\ref{part:168}, distinct from the quantity $G_0$
in Section~\ref{part:205}. Put $H_c=\mathcal G^2$,
$\xi=T_c^{-1}$, and $L_c=x^{2a+10}$. We may suppose
\[
 \max\{100,d\}\le\lambda,\qquad
 \max\{\lambda,L_c^4,T_c,T_c^{C_1},h\}\le\mathcal G,\qquad
 e\le\xi,\qquad H_c^{10}\le\Lambda .
\]
Indeed the first choices determine $a,T_c,C_1$ before
the powers in Section~\ref{part:168} are fixed.

Form two sums of centered rational flags. In the first,
use the rectangle approximants, adding within each coordinate
first. In the second, use the rational approximants to the
prescribed realizations in \eqref{names}. Use the same order
and parentheses for coordinates and pieces in both sums.
At every addition use Lemma~\ref{res:sitsum} with size $H_c$
and tolerance $\xi$. In each sum there are at most $L_c$ terms,
including zero cells if necessary. For any partial sum with $j$
terms of radii at most $R$ the resulting radius is at most
$j(R+1)$. The total height added in either sum is at most
\[
 10\lambda L_c\big(L_c(R+1)+1\big)\log H_c .
\]
These bounds follow by induction, since each addition combines
two disjoint sets of terms. Since $\lambda$ is fixed
as in Section~\ref{part:168} and $L_c^4\le\mathcal G$, the bounds
with $R=\mathcal G$ and initial heights at most $\mathcal G$ are
$O_M(L_c^2\mathcal G\log\mathcal G)=o(H_c)$ for all partial sums. Thus each invocation
is valid. For the first sum we can use $R=T_c^{C_1}$.
Since $\log H_c=O(\log x)$, the added height is at most $h/8$
by the choice of the power in $h$. Write $U_c,V_c$ for the
two outputs. Thus $\operatorname{ht}(U_c)\le h/4$.

Exclude the exceptional primes for every term and addition,
and those for the distance comparison of $U_c,V_c$ following
Lemma~\ref{res:sitsum}. Their total weight is at most
$(6L_c+1)\xi<1$. At any remaining prime use the common
coupling above. In the second sum each reduced term is
within $2e$ of its prescribed digit filtration by contraction
and \eqref{names}. For the first sum the corresponding
error is at most $2\xi$. By \eqref{eq:digitpair}, adding the
rectangle targets in a given coordinate gives exactly the
target for that coordinate. Since addition is nonexpanding
in each argument, a sum with $j$ terms and $j-1$ additions
has error at most $2j\xi+(j-1)\xi$ at this prime. Indeed
the exceptional weights for the two sets of terms total at
most $(2\xi+e)L_c$, those for the additions at most
$2(L_c-1)\xi$, and the distance comparison excludes at most
$\xi$. Over the global field the second sum has term errors
at most $e$ and addition errors at most $\xi$. Consequently
\[
 d(U_c,V_c)\le d(\bar U_{c,P},\bar V_{c,P})+\xi
 \le (6L_c+1)\xi,\qquad d(V_c,Y_c)\le L_c(e+\xi).
\]
Thus $d(U_c,Y_c)\le (8L_c+1)/T_c\le x^{-20}$ for large $x$.
\end{proof}

For the complementary pieces use $U_c$ from
Lemma~\ref{res:smcomplement}. For the original pieces the
hypothesis $\mathcal H(\mathcal L)\le D_0$ preceding
\eqref{lowerH} supplies a centered word of radius at most
$x^{a''}$ and height at most $D_0$. Since each of the $I$
classes contains at most $x$ original pieces, the error is
$\le x^{-A}\sqrt{\#\mathcal L}\le x^{-16}\sqrt{xI}$ for $A\ge16$.
By Proposition~\ref{res:sflsplit} and \eqref{eq:disjointassoc},
the two groups of independent inputs give
$Y=Y_{\rm orig}\boxplus Y_c$ and $\Pi Y=0$.
Indeed every individual realization has zero invariant
projection by Section~\ref{part:169}. Add the two approximating
words on a mesh of spacing $x^{-20}$ and center.

Apply \eqref{eq:invfix} with tolerance
$\min(x^{-20},\delta_0)$, where $\delta_0$ is specified
below.
Put $D=x^{-16}\sqrt{xI}+9x^{-20}$. The distance to $Y$
before correction is at most $D$, since rounding the two
summands and centering adds at most $8x^{-20}$ by
\eqref{rounding}. Thus $j\le D$ by \eqref{eq:perpsplit}, and
the corrected flag $Y'$ satisfies
\[
 d(Y',Y)\le(1+\lambda)D+x^{-20}\le x^{-11}\sqrt{xI}\log x .
\]
For $B,\rho F$ apply
\eqref{eq:gaussianround} directly with spacing $x^{-20}$
and clipping radius $x^{30+a}$, then apply the same
invariant correction.

Indeed for $U=B,\rho F$ we have
$\sigma=\|U\|\ll_M x^{(a+23)/2}$ by $I\le x^a$.
For a standard normal variable $g$ and $L=x^{30+a}$,
\[
 \mathbf E\big[(\sigma g)^2\mathbf1_{\{|\sigma g|>L\}}\big]
 \le \sigma^2 e^{-L^2/(4\sigma^2)}\mathbf E[g^2 e^{g^2/4}]
 =2^{3/2}\sigma^2e^{-L^2/(4\sigma^2)}=o(x^{-40})
\]
when $\sigma>0$, and the tail vanishes for $\sigma=0$.
For $U=B,\rho F$ and each invariant $P$, the rational partition
defining $U$ is fixed by $G$, so \eqref{eq:invtrace} gives
\[
 d[U,P]=\sum_{\sigma\in G}[U,\sigma P]=d\,m(U)m(P)=0 .
\]
Thus $\Pi U=0$. The rounded centered flag has distance to $U$
and invariant norm both $\le 2x^{-20}$. After correction the
distance is $\le(2\lambda+3)x^{-20}\le x^{-6}$.
Take $R_*=10(1+x^{a''}+L_c(T_c^{C_1}+1)+x^{30+a})$.
This bounds all radii before invariant correction, including
the centered sum, since the two input radii increase by at
most $2x^{-20}$ each on rounding and centering at most doubles
the radius. The height added in forming the sum is at most
$96R_*\log(2R_*x^{20})$ by \eqref{rounding} and
Proposition~\ref{res:smoriginalgrid} over $M$ with the set of
places empty. Indeed both rounded inputs have spacing $x^{-20}$
before centering, and centering the sum preserves its height.
For each of the three corrections \eqref{eq:invfix} gives
\[
 R_{\rm new}\le\lambda R_*,\qquad
 \Delta\operatorname{ht}\le
 \lambda R_*\log\!\frac{2R_*}{\min(x^{-20},\delta_0)} .
\]
Together with \eqref{eq:gaussianround} this bounds the additional
heights by $O(x^{C_2}(1+\log(1/\delta_0)))$ with $C_2$
independent of the powers in $h$ and $Y_0$.

\subsection{Global comparison and the error}\label{part:207}
We pass to rational approximations and apply the shifted
height comparison of Section~\ref{sec:global} twice.
Eliminating the intermediate height leaves the two sums
of Section~\ref{part:206}.

For a test family $n$ on the union of the two sets write
\[
 H_n(P)=\operatorname{ht}(P)-
       \sum_v\omega_v\big(\operatorname{off}_v(P)+b_v(P,n_v)\big).
\]

Let $n'$ agree with $n$ on $\mathcal Q$ and be zero on $\mathcal V$.
The offsets are unchanged. Take rational approximations $Y',B',F'$
to $Y,B,\rho F$ respectively. By the preceding construction
the height bounds and distance bounds can be taken as
\[
 \begin{array}{c|c|c}
 &\text{height bound}&\text{distance bound}\\ \hline
 Y'&D_0+Ih&x^{-11}\sqrt{xI}\log x\\
 B'&h/x&x^{-6}\\
 F'&h/x&x^{-6}
 \end{array}
\]
with a common radius bound $R$ polynomial in $x$ as
above and invariant projections of norm at most
$\delta_0=1/(x(1+\Theta))$. Here $\Theta$ is the sum of
weighted local lengths in Section~\ref{sec:global}.

\begin{proposition}[Discrete lower bound]
For\label{res:discretelower} the arrays and scales of \eqref{discrete}, assume the
local estimates \eqref{localthree} and \eqref{localQ}, the
bounds of Section~\ref{part:206} and the rational approximations
above. If $\log(2+\Theta)$ is bounded by the prescribed fixed
power of $Z_*$, then for sufficiently large $x$,
\[
 \sum_{\mathcal V}\omega_v I_v+(\log Q)G_0
 \le D_0+\frac{Ia_0}{3\sqrt{x}}.
\]
\end{proposition}
\begin{proof}
We have $20\delta_0(1+\Theta)=20/x\le1$ and
$\sum_v\omega_v|n_v|\le W$ by Section~\ref{part:206}.
Thus Proposition~\ref{res:twotests} applies at spacing
$\delta_0/(1+\Theta+W)\le1/(1+W)$. It supplies centered
$P_1,P_2$ approximating $Y'\boxplus B'$ and $P_1\boxplus F'$
with respective errors at most $8/(1+W)$. With $\mu$ as
below it gives
\begin{align}
 H_n(P_1)&\le D_0+Ih+h/x+\mu-
      \sum_{\mathcal V\cup\mathcal Q}\omega_v(b_v(Y')+b_v(B')),\notag\\
 H_{n'}(P_1)&=H_n(P_1)+\sum_{\mathcal V}\omega_v b_v(P_1),\notag\\
 -\mu&\le H_{n'}(P_1)+h/x+
     \sum_{\mathcal Q}\omega_v(b_v(P_2)-b_v(F')).\label{twoglobal}
\end{align}
The middle equality is immediate from the definition since
$b_v(P,0)=0$.
For the outer inequalities the error in Section~\ref{sec:global} is
$\mu=C\lambda R\log^2(R(1+\Theta+W)/\delta_0)+10$, with $R$
the common range, $\lambda$ the arithmetic constant, $\Theta$ the
weighted sum of local lengths, and $\delta_0=1/(x(1+\Theta))$.

For the origins of Section~\ref{sec:linknet} the walk lengths
satisfy $\ell_v\le\exp(412T_{\rm loc}^5)$, where
$T_{\rm loc}=Z_*^{c_{\rm loc}+2}$ as on
page~\pageref{par:commonpowers}. Since all prime bases are at
most $q_0^2$ and the total weight above $p$ is at most $\log p$,
\[
 \Theta\le 2q_0^2(\log q_0)\exp(412T_{\rm loc}^5),\qquad
 \log(2+\Theta)\ll T_{\rm loc}^5.
\]
In particular the length bound involves no power of $h$.
For the error term use
\[
 \begin{aligned}
 \log\frac{R(1+\Theta+W)}{\delta_0}
 &=\log(Rx)+\log(1+\Theta)+\log(1+\Theta+W)\\
 &\le\log(Rx)+2\log(1+\Theta)+\log(1+W).
 \end{aligned}
\]
Take $R\le x^{b_R}$ and $T_{\rm loc}\le x^{b_L}$ with fixed
exponents independent of the power of $x$ in $h$.
Since $W=h x^6\sqrt I$, $I\le x^{a''}$ and $\log h=O(\log x)$,
\[
 \log\frac{R(1+\Theta+W)}{\delta_0}
 \ll x^{5b_L}+\log x,\qquad
 \mu\ll x^{b_R}(x^{5b_L}+\log x)^2+10.
\]
Here $\lambda$ is fixed with the field model. The additional
height of the rational approximations is
$O_M(x^{C_2}(x^{5b_L}+\log x))$ since
$\log(1/\delta_0)=\log x+\log(1+\Theta)$.
Impose also
\[
 h\ge x^{\max\{b_R+10b_L+2,\, C_2+5b_L+3\}} .
\]
Then $\mu\le h$ and the additional height is $o(h/x)$.
Both exponent requirements precede the choice of $Y_0$.

For $\mathcal A=\mathcal V,\mathcal Q$ write
$b_{\mathcal A}(P)=\sum_{v\in\mathcal A}\omega_v b_v(P,n_v)$.
The last two lines of \eqref{twoglobal} give
\[
 H_n(P_1)\ge-\mu-h/x-b_{\mathcal V}(P_1)
              -b_{\mathcal Q}(P_2)+b_{\mathcal Q}(F').
\]
Combining with the first line gives
\begin{align*}
 &\sum_{\mathcal V}\omega_v\{b_v(Y')+b_v(B')-b_v(P_1)\}\\
 &\quad+\sum_{\mathcal Q}\omega_v
 \{b_v(Y')+b_v(B')-b_v(P_2)+b_v(F')\}
 \le D_0+Ih+2h/x+2\mu .
\end{align*}
Write $d_Y,d_B,d_F$ for the three approximation errors in
Section~\ref{part:207}. By contraction,
\[
 d(P_1,Z)\le d_Y+d_B+\frac8{1+W},\qquad
 d(P_2,Z\boxplus\rho F)\le d_Y+d_B+d_F+\frac{16}{1+W}.
\]
In the ordinary sum, replacing $Y',B',P_1$ by $Y,B,Z$
thus changes the summand by at most
$|n_v|(2d_Y+2d_B+8/(1+W))$. Above $Q$ the four substitutions
give at most $|n_v|(2d_Y+2d_B+2d_F+16/(1+W))$.
The sets are disjoint and the sum of $\omega_v|n_v|$
over their union is at most $W$, so the total error is at most
\[
 W\left(2(d_Y+d_B+d_F)+\frac{16}{1+W}\right)\le
 W\left(2x^{-11}\sqrt{xI}\log x+4x^{-6}+\frac{16}{1+W}\right).
\]
Using $W=h x^6\sqrt I$ and $I,h\ge1$, we bound this by
\[
 2Ih\,x^{-9/2}\log x+4h\sqrt I+16\le22Ih.
\]
Also,
\[
 3\sum_{\mathcal V}\omega_v e_v'
 =3(I+1)x^{-8}\sum_{\mathcal V}\omega_v t_v
 \le3(I+1)a_0x^{-6}\le6Ih .
\]
By Lemma~\ref{res:entropy}, after these substitutions the
left side is at least
\[
 \sum_{\mathcal V}\omega_v I_v-3\sum_{\mathcal V}\omega_v e_v'
       +(\log Q)(G_0-6Ih),
\]
since $\sum_{\mathcal Q}\omega_v=\log Q$. The errors other
than $6Ih\log Q$ are bounded by
\[
 Ih+2h/x+2\mu+22Ih+6Ih\le33Ih.
\]
Thus we obtain
\[
 \sum_{\mathcal V}\omega_v I_v+(\log Q)G_0
 \le D_0+(33+6\log Q)Ih
 \le D_0+\frac{Ia_0}{3\sqrt x}
\]
for $\sqrt x\ge99+18\log Q$, since $a_0=xh$.
Moving $(\log Q)G_0$ to the right and substituting the
definitions of $G_0,I_v$ in Section~\ref{sec:twosets}
gives \eqref{discrete}.
\end{proof}
The subtraction of $b_v(F')$ inside the difference
$b_v(P_2)-b_v(F')$ in \eqref{twoglobal} is what makes the large
parameter $\rho$ usable.
\section{The shifted height comparison}\label{sec:global}\label{part:208}
In this section we prove \eqref{twoglobal}, used in
Section~\ref{part:207} to eliminate the intermediate height.
Although the local offsets can have large Lipschitz constants,
the error depends only logarithmically on their weighted sum.
The key step is to round the two filtrations on the same grid.

Let $\Pi P$ denote the metric projection onto the cone fixed by all
finite pattern permutations and put $j(P)=\|\Pi P\|$. Section~\ref{sec:orthogonal}
gives the following properties.
\begin{align*}
 |j(P)-j(P')|&\le\operatorname{dist}(P,P'),&
 j(P\boxplus P')&\le j(P)+j(P'),\\
 [P,gP]&=j(P)^2&&
 \text{if $g$ moves the support off itself}.
\end{align*}
Indeed, $g$ fixes $\Pi P$ and sends $P^\circ$ to a flag
supported off the support of $P^\circ$. Thus
\[
 [P,gP]=[\Pi P,\Pi P]+[P^\circ,gP^\circ]
        =\|\Pi P\|^2
\]
by \eqref{eq:perpsplit} and \eqref{eq:disjointzero}.
A finite word filtration has a finite support in the sense that
permutations confined to coordinates outside it fix the filtration.
There are arbitrarily many disjoint copies of every finite support.

Write $H_*$ for $H_n$ with all tests zero, retaining the same finite
set of places. Put $\Theta=\sum_v\omega_v\ell_v$, where $\ell_v$
is the length of the walk at $v$.
\begin{lemma}[Offsets and changes of coordinates]
For\label{res:smoffset} centered $P$ and any pattern permutation $g$,
\[
 -j(P)\ell_v\le\operatorname{off}_v(P)\le\|P\|\ell_v,\qquad
H_*(gP)=H_*(P),\qquad H_{gn}(gP)=H_n(P),
\]
where $gn$ is the transported family. Centering preserves $H_*$ and $H_n$.
\end{lemma}
\begin{proof}
The lower bound follows from \eqref{eq:linklip}. For the upper bound,
\eqref{eq:linklip} and $\operatorname{off}_v(0)=0$ give
\[
 |\operatorname{off}_v(P)-\operatorname{off}_v(P')|
 \le\ell_v\operatorname{dist}(P,P'),\qquad
 |\operatorname{off}_v(P)|\le\ell_v\|P\|
\]
for centered $P,P'$. The offsets are invariant under centering by
\eqref{eq:linkoff}--\eqref{eq:linklip}. Centering translates the weights by a constant.
It preserves the height, since the extreme steps have degree zero,
and preserves the pairings, since the tests are centered. Thus it
preserves both $H_*$ and $H_n$.

The transport of Section~\ref{sec:linkwalk} satisfies
$\phi g=g_1\phi$, with $g_1$ fixing every chosen origin.
Thus for the transported test $(gn)_v$,
\[
 b_v(gP,(gn)_v)=b_v(P,n_v),\qquad
 \operatorname{off}_v(gP)=\operatorname{off}_v(P).
\]
Summing and using height invariance gives both permutation
identities.
\end{proof}
In particular we may move $P$ with the tests held fixed whenever
$g$ fixes the tests.

\subsection{Grid inequality and rounding}\label{part:209}
We transfer the grid inequality from the original lattices to
the origins chosen in Section~\ref{sec:linkwalk}. On any two
finite supports one permutation suffices for both filtrations
and their sum.

Call $P$ a grid filtration of radius $r$ and spacing $\delta$ if
it has admissible finite steps and
\[
 P_a=P_{\delta\lceil a/\delta\rceil},\qquad
 P_{-r}=V,\qquad P_a=0\quad(a>r).
\]
\begin{proposition}[Height on a common grid]
Let\label{res:gridshift} $P,P'$ be grid filtrations of radius $r$ and spacing $\delta$.
Then $P\boxplus P'$ has radius $2r$ and spacing $\delta$.
For the linked tests above,
\begin{equation}\label{gridshift}
 H_n(P\boxplus P')\le H_n(P)+H_n(P')+
                      \lambda r\log(2r/\delta),\qquad 0<\delta\le r .
\end{equation}
\end{proposition}
\begin{proof}
Equation \eqref{eq:linkoff} supplies original local tests $\widetilde n_v$
and a common map $\phi$ with
\[
 b_v^{\rm orig}(\phi U,\widetilde n_v)
   =\operatorname{off}_v(U)+b_v(U,n_v).
\]
The embedding $\phi$ is fixed before choosing any of the
origins. Extend its assignment on the union of the supports
of $P,P'$ to one pattern permutation $g$. By equivariance
this union supports $P\boxplus P'$ as well. Thus the same
$g$ realizes $\phi$ on all three flags at every place.
By \eqref{eq:rankadd}, adding the weights on the two grids
gives jumps in $\delta\Z\cap[-2r,2r]$, with admissible steps
since the lattice is closed under finite sums and intersections.
Centering commutes with transport and leaves both sides of the
pairing identity unchanged. Thus even for grids of nonzero
mean, height invariance gives
\begin{align*}
 g(P\boxplus P')&=gP\boxplus gP',\\
 H_n(U)&=\operatorname{ht}(gU)
 -\sum_v\omega_v b_v^{\rm orig}(gU,\widetilde n_v)
 \qquad(U=P,P',P\boxplus P').
\end{align*}
Apply Proposition~\ref{res:smoriginalgrid} of Section~\ref{sec:mergegrid}
to $gP,gP'$.
\end{proof}
\subsection{Height under addition on two grids}\label{sec:mergegrid}\label{part:210}
We prove the original grid inequality of Section~\ref{part:209}
when the extra residue set is empty. At each replacement
$(A,B)\mapsto(A+B,A\cap B)$ the local defects cancel
against the corresponding terms in the degree.

Write $A,B$ for submodules
in one coordinate and $A_v=L_v(A)$, $B_v=L_v(B)$. Put
\[
 d_v(A,B)=\ell_v\big(L_v(A+B),A_v+B_v\big).
\]
In this calculation $\ell_v$ is relative length as in
Section~\ref{sec:rays}. For the original tests, define
\[
 \chi(A)=\deg_M A+\sum_v\omega_v\partial_v(A,\widetilde n_v).
\]
\begin{lemma}[Degree and local intersections]
We\label{res:supermod} have $\chi(0)=\chi(\mathcal V)=0$ for centered tests and
\begin{equation}\label{supermod}
 \chi(A)+\chi(B)\le\chi(A+B)+\chi(A\cap B)+4 .
\end{equation}

\end{lemma}
\begin{proof}
Let $e$ denote restriction of scalars. For $T(x,y)=(x+y,y)$,
$E=T(eA\oplus eB)$ and $\pi(x,y)=x$,
\[
 \pi E=e(A+B),\qquad \ker(\pi|_E)=0\oplus e(A\cap B).
\]
The integral maps $T,T^{-1}$ identify the lattice of
$eA\oplus eB$ with that of $E$. Thus the local images under
$\pi$ and $[I\ I]$ coincide, as do the global images, giving
$D(\pi,E)=D([I\ I],eA\oplus eB)$ and $D(T,eA\oplus eB)=0$.
Since $R(T)=1$, the two error terms $L(T)$ and $2d\log 2$
in Proposition~\ref{degword} sum to
\[
 d(\log3+\log2)+2d\log2=d\log24<4d.
\]
In fact Proposition~\ref{degword} gives
\[
 \begin{aligned}
 \deg E&\ge d(\deg_M A+\deg_M B)-d\log6,\\
 d\big(\deg_M(A+B)+\deg_M(A\cap B)\big)
 &\ge\deg E+D(\pi,E)-2d\log2 .
 \end{aligned}
\]
Combining these bounds and dividing by $d$ gives
\[
 \deg_M A+\deg_M B+d^{-1}D([I\ I],eA\oplus eB)
 \le\deg_M(A+B)+\deg_M(A\cap B)+4 .
\]
For $t=[I\ I]$ the local and global images are $A_v+B_v$
and $A+B$. Thus \eqref{placebound} gives
\[
 D_v(t,A\oplus B)=d_v(A,B),\qquad
 \sum_v\omega_v d_v(A,B)\le d^{-1}D(t,eA\oplus eB),
\]
also when the sum is restricted to the test family.

For the local calculation, restriction of scalars preserves
intersections, and the pure lattice of a rational intersection
is the intersection of the pure lattices. Projecting to the
place summand, equivalently intersecting with that summand,
gives $L_v(A\cap B)=A_v\cap B_v$.

For a test lattice $n$ put $q_n(U)=U+n$. Then
\[
 q_n(U+V)=q_n(U)+q_n(V),\qquad
 q_n(U\cap V)\subseteq q_n(U)\cap q_n(V).
\]
Since $\ell_v(U,n)=\ell_v(q_n(U),n)$, modularity
gives
\[
 \ell_v(U+V,n)+\ell_v(U\cap V,n)
 \le\ell_v(U,n)+\ell_v(V,n).
\]
Apply this to the depth translates $[-\phi]_v A_v$,
$[-\phi]_v B_v$.
Enlarging their sum to $[-\phi]_v L_v(A+B)$
contributes at most $d_v(A,B)$ by translation invariance of relative
length.
Indeed, for $U\subseteq V$ the difference
$\ell_v(V,n)-\ell_v(U,n)=\ell_v(V+n,U+n)\le\ell_v(V,U)$
by additivity and modularity. For a step $A$ and $\phi\ge0$ the
expression defining $\partial_v(A,n)$ before passage to
the limit is
\[
 \phi\, r_M(A)-\ell_v([-\phi]_v A_v,n),
\]
by additivity of the signed length along the inclusions from
$A_v$ and from $n\cap[-\phi]_v A_v$ into $[-\phi]_v A_v$.
The rank terms cancel by modularity. Letting $\phi\to\infty$ gives
\[
 \partial_v(A,n)+\partial_v(B,n)-d_v(A,B)
 \le \partial_v(A+B,n)+\partial_v(A\cap B,n).
\]
Adding with weights $\omega_v$ gives
\[
 \chi(A)+\chi(B)-\chi(A+B)-\chi(A\cap B)
 \le 4-d^{-1}D(t,eA\oplus eB)+\sum_v\omega_v d_v(A,B)\le4 .
\]
\end{proof}
\paragraph{An odd and even merge.}
Set $m=\lfloor r/\delta\rfloor$ and list the steps of $P$ as
$S_i=P_{(i-m)\delta}$, $1\le i\le 2m$. Use $S_0=\mathcal V$
and continue by zeros after $2m$. Define $S'_i$ similarly.
By \eqref{eq:rankadd}, keeping also the extreme steps,
\[
 C_i=(P\boxplus P')_{(i-2m)\delta}
    =\sum_{a+b=i,\ a,b\ge0}(S_a\cap S'_b)
 \qquad(1\le i\le4m).
\]
\begin{lemma}[Merging the two chains]
Let\label{res:smmerge} $N=2^q$ be the least power of two with $N\ge2m$.
After padding the two lists by zeros, at most $N(q+1)$
replacements
\[
 (A,B)\longmapsto(A+B,A\cap B)
\]
give $C_1,\ldots,C_{4m}$ followed by zeros.
\end{lemma}
\begin{proof}

For the two chains use Lemma~\ref{res:jmodchains}.
On the square $\{0,\ldots,2m\}^2$
the map
\[
 I\longmapsto\bigvee_{(a,b)\in I}(S_a\cap S'_b)
\]
takes unions and intersections of upward closed sets to
joins and meets.
In particular $S_i,S'_i$ are represented
by $\{a\ge i\},\{b\ge i\}$ respectively.
At the pair $(a,b)$
these two lists of indicators have respectively $a,b$ ones,
followed by zeros.

A join and meet sort a pair of binary digits in descending
order. After sorting, position $i$ is one exactly on
$\{a+b\ge i\}$. Its image is $C_i$, since for any
$a+b\ge i$ one can choose $a'\le a,b'\le b$ with
$a'+b'=i$, and then
$S_a\cap S'_b\subseteq S_{a'}\cap S'_{b'}$.
Thus it suffices to merge the two binary strings by the same
comparisons at each pair of indices.
This argument applies to the completed
rank lattice as well.

Use the odd--even merge of Batcher \cite{batcher}.
Merge the two odd subsequences recursively and do
the same for the even ones. Interleave the outputs starting
with the odd output. Its number of ones exceeds that in the
even output by
\[
 \lceil a/2\rceil+\lceil b/2\rceil-
 \lfloor a/2\rfloor-\lfloor b/2\rfloor\in\{0,1,2\}.
\]
When the difference is $0$ or $1$ the output is sorted.
If the even list contains $j$ ones and the odd list $j+2$,
the only inversion occurs at $(2j+2,2j+3)$. Comparing
$(2i,2i+1)$ for $1\le i<N$ therefore gives the required
upward closed sets at every $(a,b)$, hence the asserted flags.
If $C(N)$ is the number of comparisons for two lists of
length $N$, then $C(1)=1$ and
\[
 C(N)=2C(N/2)+N-1=N(q+1)-N+1\le N(q+1)
 \qquad(N=2^q>1).
\]
\end{proof}

\begin{proposition}[Height on the original grids]
For\label{res:smoriginalgrid} the original tests and two grid filtrations of radius $r$ and
spacing $0<\delta\le r$, inequality \eqref{gridshift} holds with
$\lambda=96$.
\end{proposition}
\begin{proof}
By Lemmas~\ref{res:smmerge} and~\ref{res:supermod}, the sum of $\chi$
decreases by at most $4N(q+1)$.
On $((i-m-1)\delta,(i-m)\delta]$ the first input has
step $S_i$. For $i\le0$ this is the full space, since
$P_{-m\delta}=P_{-r}$. For $i>2m$ it is zero. Both
extreme steps have $\chi=0$. The same calculation for $P'$
and for the output, with $2m$ in place of $m$ for the latter,
gives
\[
 H_n(P\boxplus P')-H_n(P)-H_n(P')
 =\delta\left(\sum_{i=1}^{2m}(\chi(S_i)+\chi(S'_i))
                  -\sum_{i=1}^{4m}\chi(C_i)\right)
\]
for the original tests by Lemma~\ref{res:rayint}.
Since $N<4m\le4r/\delta$ and $r/\delta\ge1$,
\[
 q+1<\frac{\log(2r/\delta)}{\log 2}+2
       \le\frac{3\log(2r/\delta)}{\log2}.
\]
Thus
\[
 4\delta N(q+1)\le\frac{48}{\log2}\,r\log(2r/\delta)
                   \le96r\log(2r/\delta).
\]
This proves \eqref{gridshift} for the original tests.
\end{proof}

\subsection{Rounding to the grid}\label{part:211}
To use Section~\ref{sec:mergegrid} for an arbitrary finite
filtration, we average over the origin of the grid.
Some translate does not increase the height.

\begin{lemma}[Rounding without increasing the height]
Let\label{res:rounding} $\delta>0$ and $\sum_v\omega_v|n_v|\le W$. Given a centered rational $P$ of radius $r$, there is a grid
filtration $P^0$ of radius $r+2\delta$ satisfying
\begin{equation}\label{rounding}
 \operatorname{ht}(P^0)\le\operatorname{ht}(P),\quad
 \operatorname{dist}(P^0,P)\le2\delta,\quad |m(P^0)|\le2\delta,\quad
 H_n(P^0)\le H_n(P)+4\delta(\Theta+W).
\end{equation}
\end{lemma}
\begin{proof}
Put $P^{[u]}_a=P_{\delta\lceil a/\delta\rceil+u}$ for $0\le u<\delta$.
On $((k-1)\delta,k\delta]$ this is the single step
$P_{k\delta+u}$. The extreme steps have degree zero, so
only $k$ with $-r-\delta\le k\delta\le r$ can contribute.
The integral is therefore a finite sum,
\[
 \frac1\delta\int_0^\delta\operatorname{ht}(P^{[u]})\dd u
 =-\sum_{k\in\Z}\int_0^\delta\deg_M P_{k\delta+u}\dd u
 =\operatorname{ht}(P).
\]
Choose $P^0=P^{[u]}$ of height at most this average. The weights on
the common chain satisfy
\[
 a^0=\delta\lfloor(a-u)/\delta\rfloor,\qquad
 0\le a-a^0<2\delta .
\]
Thus all weights are multiples of $\delta$ in
$[-r-2\delta,r+2\delta]$. The steps are inherited from
$P$, so every permutation fixing $P$ fixes $P^0$.
As the total rank is one,
$|m(P^0)|\le\operatorname{dist}(P^0,P)\le2\delta$.
Writing $\overline{P^0}$ for the centered translate, we obtain
\[
 H_n(P^0)-H_n(P)\le(\Theta+W)\operatorname{dist}(\overline{P^0},P)
 \le4\delta(\Theta+W)
\]
by the Lipschitz bounds for the offsets and pairings.
\end{proof}
\subsection{A lower bound with zero tests}\label{part:212}
Even when every test vanishes, the offsets in
Section~\ref{sec:global} remain. We bound their effect on
the height by averaging disjoint translates of a rounded
filtration.

\begin{lemma}[Lower bound for the shifted height]
For\label{res:pureoffset} centered rational $P$ of radius $R\ge1$ and
$j(P)(1+\Theta)\le1$ we claim
\begin{equation}\label{pureoffset}
 -C\lambda R\log^2(2R(1+\Theta))\le H_*(P)
 \le\operatorname{ht}(P)+1 .
\end{equation}
\end{lemma}
\begin{proof}
Lemma~\ref{res:smoffset} gives $H_*(P)-\operatorname{ht}(P)\le\Theta j(P)\le1$.
For the lower bound
put $\delta=(1+\Theta)^{-1}$ and take $U_0=P^0$ from
Lemma~\ref{res:rounding}. Then
\[
 r_0=3R,\quad \|U_0\|\le r_0,\quad
 j(U_0)\le3\delta,\quad H_*(U_0)\le H_*(P)+4.
\]
Form $U_{i+1}=U_i\boxplus g_i U_i$ without recentering.
By Proposition~\ref{res:gridshift}, induction gives spacing
$\delta$ and radius at most $2^i r_0$ for $U_i$.
In each doubling choose $g_i$ after fixing the
support of $U_i$, using fresh coordinates of the same types.
The new support lies in the union of the two copies.
The projection includes the constant component, since the
permutations fix constant filtrations. In particular
$\Pi(g_i U_i)=\Pi U_i$, and the two components orthogonal
to the invariant cone have disjoint supports. Thus
\[
 [U_i,g_iU_i]=j(U_i)^2,\qquad
 \Pi U_{i+1}=2\Pi U_i
\]
by Proposition~\ref{res:sflsplit} and \eqref{eq:disjointzero},
before any centering.
Invariance of $H_*$ and \eqref{gridshift} now give
\begin{align*}
 H_*(U_{i+1})&\le2H_*(U_i)+\lambda 2^i r_0
                    \log(2^{i+1}r_0/\delta),\\
 j(U_{i+1})&\le 2j(U_i),\qquad
 \|U_{i+1}\|^2=2\|U_i\|^2+2j(U_i)^2.
\end{align*}
Divide the last identity by $2^{i+1}$ and use
$j(U_i)\le 3\cdot 2^i\delta$. For $N=2^k$ this gives
\[
 2^{-k}\|U_k\|^2
 \le r_0^2+9\delta^2\sum_{i<k}2^i
 =r_0^2+9(N-1)\delta^2 .
\]
Summing the normalized height inequalities likewise yields
\[
 \|U_k\|^2\le N r_0^2+9N^2\delta^2,\qquad
 N^{-1}H_*(U_k)\le H_*(U_0)+k\lambda r_0\log(2Nr_0/\delta).
\]

Conversely put $\widehat U_k=U_k-m(U_k)$.
Since $\operatorname{ht}(\widehat U_k)\ge0$ and
$\|\widehat U_k\|^2=\|U_k\|^2-m(U_k)^2$,
Lemma~\ref{res:smoffset} gives
\[
 H_*(U_k)=H_*(\widehat U_k)\ge-\Theta\|\widehat U_k\|
 \ge-\Theta\|U_k\|.
\]
Hence
\[
 N^{-1}H_*(U_k)\ge-\Theta\big(r_0/\sqrt N+3\delta\big).
\]

Choose $k$ so that $(r_0/\delta)^2\le N=2^k<2(r_0/\delta)^2$. Then
\[
 \Theta(r_0/\sqrt N+3\delta)\le4\Theta\delta\le4,\qquad
 k+\log(2Nr_0/\delta)\ll\log(2R(1+\Theta)).
\]
Substitution gives \eqref{pureoffset} since $\lambda\ge100$.
\end{proof}
\subsection{Two applications with different tests}\label{part:213}
We first add $Y'$ and $B'$ with all tests present. We then
remove the tests on $\mathcal V$ and add $F'$. The lower
bound of Section~\ref{part:212} at the second step controls
the height left after the first.

Take $Y',B',F'$ as in Section~\ref{sec:twosets}, of radius $R\ge1$
and $j$ at most $\delta_0$, where
\[
0<20\delta_0(1+\Theta)\le1,\quad
 \delta=\frac{\delta_0}{1+\Theta+W},\qquad
 E=\lambda R\log^2(R/\delta).
\]
\begin{proposition}[Successive changes of test]
With\label{res:twotests} these hypotheses, the height bounds of
Section~\ref{part:207}, $\sum_v\omega_v|n_v|\le W$ and $n'$
obtained by setting the tests on $\mathcal V$ equal to zero
on the same set of places, there are centered
$P_1,P_2$ satisfying \eqref{twoglobal} with
$\mu=CE+10$ for an absolute $C$ and
\[
 \max\{d(P_1,Y'\boxplus B'),d(P_2,P_1\boxplus F')\}
 \le 8\delta .
\]
\end{proposition}
\begin{proof}
Write $U^0$ for a rounding at spacing $\delta$ and $\overline U$
for centering. Put
\[
 P_1=\overline{(Y')^0\boxplus(B')^0},\qquad
 P_2=\overline{P_1^0\boxplus(F')^0}.
\]
At each stage \eqref{rounding} and additivity of the mean give
\[
 \operatorname{dist}(\overline{U^0\boxplus V^0},U\boxplus V)
 \le 4\delta+|m(U^0)+m(V^0)|\le8\delta.
\]
In particular
\[
 \begin{array}{c|cc}
 &\text{radius at most}& j\text{ at most}\\ \hline
 P_1&2R+8\delta&2\delta_0+8\delta\\
 P_2&4R+24\delta&3\delta_0+16\delta .
 \end{array}
\]
Indeed for centered $U,V$ the corresponding output $P$ has
\[
 R(P)\le R(U)+R(V)+8\delta,\qquad
 j(P)\le j(U)+j(V)+8\delta .
\]
The first inequality adds the two rounded radii and the
absolute mean shift. The second uses projection contraction
and subadditivity of $j$. In particular
\[
 (1+\Theta)j(P_2)\le19(1+\Theta)\delta_0\le19/20 .
\]
Thus Lemma~\ref{res:pureoffset} applies to $P_2$ and the three inputs.
Use radius $R+2\delta$ for the two rounded inputs at the
first addition. The rounded inputs at the second addition
have radii $\le2R+10\delta\le3R$. The tests $n'$ have
total weighted norm at most $W$ and the offsets are unchanged.
Thus each rounding increases the relevant tested height by
at most $4\delta(\Theta+W)\le4\delta_0$. Applying
Proposition~\ref{res:gridshift} twice and using invariance
under centering gives
\begin{align*}
 H_n(P_1)&\le H_n(Y')+H_n(B')+8\delta_0+3\lambda R\log(6R/\delta),\\
 H_{n'}(P_2)&\le H_{n'}(P_1)+H_{n'}(F')+8\delta_0+
                                  3\lambda R\log(6R/\delta).
\end{align*}
Put $b_D(U)=\sum_{v\in D}\omega_v b_v(U,n_v)$ and
$E_g=8\delta_0+3\lambda R\log(6R/\delta)$. Then
$H_n=H_*-b_{\mathcal V\cup\mathcal Q}$ and
$H_{n'}=H_*-b_{\mathcal Q}$. The second grid inequality
can be written
\[
 H_*(P_2)-H_*(F')-E_g
 \le H_{n'}(P_1)+b_{\mathcal Q}(P_2)-b_{\mathcal Q}(F').
\]
Applying \eqref{pureoffset} to the three inputs from above
and to $P_2$ from below gives
\begin{align*}
 H_n(P_1)&\le D_0+Ih+h/x+2+E_g
 -b_{\mathcal V\cup\mathcal Q}(Y')-b_{\mathcal V\cup\mathcal Q}(B'),\\
 -C'E-E_g-1&\le H_{n'}(P_1)+h/x+b_{\mathcal Q}(P_2)-b_{\mathcal Q}(F').
\end{align*}
Here $R(P_2)\le6R$ and $1+\Theta\le1/\delta$, so the lower
bound for $H_*(P_2)$ is $-C'E$ with an absolute $C'$.
Since $E_g\ll E$, these are the outer inequalities of
\eqref{twoglobal} with $\mu=C''E+10$. The middle equality follows
from $H_{n'}-H_n=b_{\mathcal V}$.
\end{proof}
\subsection{Suppressing the invariant component at bounded height}
\label{sec:invfix}\label{part:214}
The projection in Section~\ref{sec:orthogonal} need not
preserve rationality. We use \eqref{eq:invtrace} and
\eqref{eq:perpsplit} to make the invariant component small
while retaining an explicit bound for the height.
\begin{lemma}[Rational approximation with small invariant component]
For\label{res:invfix} every centered rational $y$
with radius $R\ge1$, height at most $B$, and $0<\delta\le1$,
there is a centered rational $y'$ with
\begin{align}
 d(y',y)&\le\lambda j(y)+\delta,\qquad j(y')\le\delta,\notag\\
 R(y')&\le\lambda R,\qquad
 \operatorname{ht}(y')\le B+\lambda R\log(2R/\delta).
 \label{eq:invfix}
\end{align}
The new coordinates may avoid any prescribed finite set. Here
$\lambda$ can be enlarged once for the fixed field model,
independently of $y$ and the later size parameters.

\end{lemma}
\begin{proof}
Indeed the invariant cone is a real inner product space.
Pairing against each invariant vector is additive by
\eqref{eq:opp} and superadditivity, and opposites give
additive inverses. Thus the vector space identities
follow by pairing both sides against every invariant
vector, which separates them by the distance formula.
In particular the scalar product of two differences
can be calculated by expanding the four terms.

Take two distinct invariant submodules $A<B$ and set
$u=\one_B-\one_A$ in this space. Then
$\|u\|^2=r(B)-r(A)$ and
\[
 \sum_{\sigma\in G}[u,\sigma u]=d(r(B)-r(A))^2 .
\]
Indeed, apply \eqref{eq:invtrace} to the four terms separately.
By modularity,
\[
 [u,\sigma u]=r(B\cap\sigma B)
 -r\bigl((A\cap\sigma B)\vee(B\cap\sigma A)\bigr)\ge0.
\]
The identity contributes $r(B)-r(A)>0$, whence $r(B)-r(A)\ge1/d$.

Take a maximal chain of invariant submodules
$0=A_0<\dots<A_m=V$, $m\le d$. The differences
$u_i=\one_{A_i}-\one_{A_{i-1}}$ are orthogonal.
For any invariant submodule $B$,
\[
 [\one_B,u_i]=r(B\cap A_i)-r(B\cap A_{i-1})
       \in\{0,\|u_i\|^2\}.
\]
In fact $A_{i-1}\vee(B\cap A_i)$ is one of the two
endpoints by maximality. The squared norm of the
orthogonal projection of $\one_B$ onto the span of
the $u_i$ is thus $\sum_i[\one_B,u_i]=r(B)$.
This proves membership. Every step of an invariant
flag is invariant, so truncation and rounding show
that the $u_i$ span the entire invariant space.

Let $\mathcal C_0$ denote its centered part.
Suppose $a=\dim\mathcal C_0>0$. Fix an orthonormal basis
$(e_j)_{j=1}^a$. For $E=\pm e_j$, take a finite word flag $Z$
at distance at most $1/(2\sqrt a)$ from $E$ as in the proof
of Lemma~\ref{res:fltrace}. More explicitly, after clipping
and rounding $E$, approximate its finitely many steps by words
and take their successive sums from the highest level down.
Indeed if $S_1\subseteq\cdots\subseteq S_N$ are the steps
in this order and $T_i$ their word approximants, put
$T'_i=\bigvee_{k\le i}T_k$. With
$\Delta(U,V)=r(U)+r(V)-2r(U\cap V)$, modularity gives
\[
 \Delta(T'_i,S_i)
 =\Delta\left(\bigvee_{k\le i}T_k,\bigvee_{k\le i}S_k\right)
 \le\sum_{k\le i}\Delta(T_k,S_k).
\]
In fact joining both arguments with a fixed submodule
decreases $\Delta$ weakly, by the rank formula for sums.
For two flags with weights in $[-L,L]$, write $X,Y$ for the
weights under their joint law. Then
\[
 \mathbb E(X-Y)^2\le 2L\mathbb E|X-Y|
 =2L\int_{-L}^L\Pr\big(\min(X,Y)<s\le\max(X,Y)\big)\dd s .
\]
For steps $S,T$ at $s$ the integrand is
$r(S)+r(T)-2r(S\cap T)$. This tends uniformly to zero
for the fixed finite grid by the relative rank inequalities.
Centering preserves the required accuracy, since
$z_{j,\pm}=Z-m(Z)$ satisfies
\[
 \operatorname{dist}(z_{j,\pm},E)^2
 =\operatorname{dist}(Z,E)^2-m(Z)^2\le 1/(4a).
\]
Since projection is nonexpanding, every unit $u\in\mathcal C_0$ satisfies
\[
 \max_{j,\pm}[u,\Pi z_{j,\pm}]
 \ge\max_j|[u,e_j]|-\frac1{2\sqrt a}\ge\frac1{2\sqrt a}.
\]
If a vector of norm at most $1/(2\sqrt a)$ lay outside the
convex hull of the projections, strict separation by a unit
vector $u$ would contradict this inequality. For $j(y)>0$
apply the inclusion to $-\Pi y/(2\sqrt a\,j(y))$ and multiply
the convex coefficients by $2\sqrt a\,j(y)$. Indexing these
coefficients by $i=(j,\pm)$ gives
\[
 -\Pi y=\sum_i t_i\Pi z_i,\qquad t_i\ge0,\qquad
 \sum_i t_i\le2\sqrt a\,j(y).
\]
For $a=0$ or $j(y)=0$ take the empty sum.
Move the $z_i$ to pairwise disjoint copies of their finite supports
outside both the support of $y$ and the prescribed finite set,
matching coordinates of equal size. For each such permutation $g$,
\[
 \operatorname{ht}(gz_i)=\operatorname{ht}(z_i),\qquad
 \Pi(gz_i)=g\Pi z_i=\Pi z_i
\]
by invariance of degree and uniqueness of nearest points.
Let $y_*$ be the sum of $y$ and the $t_i z_i$ in any fixed order.
By additivity and contraction,
\[
 \Pi y_*=\Pi y+\sum_i t_i\Pi z_i=0,\qquad
 \operatorname{dist}(y_*,y)\le\sum_i t_i\|z_i\|\ll j(y),
\]
with constant depending only on the chosen flags.

Set $h=\delta/(20(2a+1))$. Round each summand by
\eqref{rounding} with spacing $h$ and add on the common grid
in the same order, obtaining $w$. By contraction and additivity
of the means,
\[
 \operatorname{dist}(w,y_*)\le2(2a+1)h,\qquad |m(w)|\le2(2a+1)h.
\]
Centering $w$ gives $y'$ with
$j(y')\le\operatorname{dist}(y',y_*)\le4(2a+1)h\le\delta$.
Since $j(y)\le R$, all partial radii and the final radius are at most
\[
 R+\sum_i t_i R(z_i)+4(2a+1)h\ll_M R.
\]
Each $t_i z_i$ is a word filtration since the weights may
be real. Its height is $t_i\operatorname{ht}(z_i)$ by a
change of variable, with zero height if $t_i=0$.
Thus \eqref{rounding} bounds the total height of the rounded
summands by $B+\sum_i t_i\operatorname{ht}(z_i)\le B+O_M(R)$.
Choose a constant $C_M\ge1$ so that all the above radii are at
most $C_M R$. With the set of places empty, \eqref{gridshift}
at spacing $h$ gives
\[
 \operatorname{ht}(y')=\operatorname{ht}(w)
 \le B+\sum_i t_i\operatorname{ht}(z_i)
       +2a\cdot96 C_M R\log(2C_M R/h)
\]
by Proposition~\ref{res:smoriginalgrid}. Here
$\log(2C_M R/h)=\log(2R/\delta)+\log(20(2a+1)C_M)$.
Absorbing these fixed constants gives \eqref{eq:invfix}.
In particular for any tests with $\sum_v\omega_v|n_v|\le W$,
the same $y'$ satisfies
\[
 H_n(y')\le H_n(y)+\lambda R\log(2R/\delta)
                +(\Theta+W)d(y',y)
\]
by the Lipschitz estimates used in \eqref{rounding}. The
correction and its support can be chosen before the tests.
\end{proof}
\subsection{Combination of independent lists}\label{sec:combine}\label{part:215}
We prove \eqref{addH} of Section~\ref{part:21}. To keep the
error independent of the number of lists, we first remove
the invariant components as in Section~\ref{sec:invfix}.

On disjoint supports the squared errors then add.
\begin{proposition}[Approximation of independent lists]
Write\label{res:combination} $b=1,\ldots,m$ for the repeated lists, $n_b$ for their
lengths, $n=\sum_b n_b$, and $X_b$ for the sum of the target
filtrations in list $b$. Suppose that each has approximation
parameters
\[
 (R,D_b,\varepsilon\sqrt{n_b}),\quad
 R\ge1,\quad mR\le\mathcal T,\quad n\le\mathcal T,\qquad
 100\le\lambda,\quad \lambda^{10}\le\mathcal T .
\]
Take $\lambda$ at least as large as the constants in
Proposition~\ref{res:gridshift} and Lemma~\ref{res:invfix} for $M$.
All individual inputs, both within and across lists, are jointly
independent as in Section~\ref{part:21}. The
combination gives parameters
\begin{equation}\label{combined}
 \left(2\lambda mR+1,\ \sum_b D_b+\lambda\mathcal T^3,\
              4\lambda(\varepsilon+\mathcal T^{-1})\sqrt n\right).
\end{equation}
\end{proposition}
\begin{proof}
The empty case uses the zero filtration. Assume $n\ge1$.

First, each summand associated to one input (including the sum
over all its automorphisms) is fixed by the stabilizer of that input
and has invariant projection zero.
By a pattern permutation put all individual inputs on
disjoint finite sets of coordinates.

Indeed the joint fibers of two such
realizations on a common enlargement have the same cardinalities
and can be matched by bijections.
Keeping the given order within each box,
\eqref{eq:disjointassoc} allows grouping by $b$.
Indeed for any subdivision of the inputs into two disjoint
sets, insert zeros in the complementary positions of each
sublist and add in the original order. Applying
\eqref{eq:disjointassoc} at each addition gives the sum
of the two sublist values. Iterate over the lists.
At the end apply the inverse
permutation.
Equivariance and invariance of the height preserve all
the bounds.

Put $\delta=\mathcal T^{-2}$. For an approximant $y_b^0$ to $X_b$
the projection satisfies $j(y_b^0)\le\varepsilon\sqrt{n_b}$.
Lemma~\ref{res:invfix} gives $y_b$
with
\begin{align*}
 R(y_b)&\le\lambda R,\qquad
 \operatorname{ht}(y_b)\le D_b+\lambda R\log(2R/\delta),\\
 j(y_b)&\le\delta,\qquad
 \operatorname{dist}(y_b,X_b)\le
 e_b:=(\lambda+1)\varepsilon\sqrt{n_b}+\delta .
\end{align*}
Indeed it moves the original approximant by at most
$\lambda j(y_b^0)+\delta$.
Let $I_b$ support the inputs of list $b$ and $K_b$ support $y_b$.
Choose pairwise disjoint fresh sets $J_b$ outside all $I_c,K_c$
with a size-preserving bijection from $K_b\setminus I_b$ onto
$J_b$. For each $b$ separately let $g_b$ exchange the matched
coordinates. As $g_b$ fixes $I_b$ pointwise,
\[
 g_bX_b=X_b,\qquad
 \operatorname{dist}(g_by_b,X_b)=\operatorname{dist}(y_b,X_b),
 \qquad \Pi(g_by_b)=\Pi y_b .
\]
Height and radius are unchanged. Replace $y_b$ by $g_by_b$.
The resulting pairs are supported on the disjoint sets $I_b\cup J_b$.

Write $y_b^\circ$ for the image of the moved $y_b$ under the
map in \eqref{eq:perpsplit}. This map preserves support and fixes
$X_b$. In fact
\[
 \operatorname{dist}(y_b^\circ,X_b)^2+j(y_b)^2
 =\operatorname{dist}(y_b,X_b)^2,\qquad
 \operatorname{dist}(y_b^\circ,y_b)=j(y_b).
\]
Both $y_b^\circ$ and $X_b$ belong to $\mathcal C^\perp$.
Each partial sum is in this cone and supported on the union
of the corresponding $I_b\cup J_b$. Thus successive applications
of \eqref{eq:disjointmetric} give
\[
 \operatorname{dist}\left(\mathop{\boxplus}_b y_b^\circ,
      \mathop{\boxplus}_b X_b\right)^2
 =\sum_b\operatorname{dist}(y_b^\circ,X_b)^2\le\sum_b e_b^2 .
\]
Use the same parentheses when restoring the invariant
components. Contraction of addition in each variable gives
\[
 d\left(\mathop{\boxplus}_b y_b,\mathop{\boxplus}_b y_b^\circ\right)
 \le\sum_b d(y_b,y_b^\circ)=\sum_b j(y_b)\le m\delta .
\]
Hence for the corrected rational approximants after permutation,
\[
 \operatorname{dist}\left(\mathop{\boxplus}_b y_b,
      \mathop{\boxplus}_b X_b\right)\le
         \left(\sum_b e_b^2\right)^{1/2}+m\delta .
\]

Round each $y_b$ with spacing $\delta$ by \eqref{rounding} and
add in the same order. The sum moves by at most $2m\delta$,
and its mean has absolute value at most $2m\delta$. Thus after
centering, the total error is at most
\[
\left(\sum_b e_b^2\right)^{1/2}+5m\delta
 \le(\lambda+1)\varepsilon\sqrt n+(\sqrt m+5m)\delta
 \le4\lambda(\varepsilon+\mathcal T^{-1})\sqrt n.
\]
Writing $S=m(\lambda R+2\delta)$, the final radius is at most
$S+2m\delta\le 2\lambda mR+1$. Apply \eqref{gridshift} with empty
tests to successive partial sums, all of radius $\le S$.

Since $S\le2\mathcal T^{11/10}$, $m\le\mathcal T$ and
$\delta=\mathcal T^{-2}$, the additional height is at most
\begin{align*}
 &m\lambda R\log(2R/\delta)+m\lambda S\log(2S/\delta)\\
 &\qquad\le12\lambda\mathcal T^{21/10}\log\mathcal T
 \le\lambda\mathcal T^3.
\end{align*}
Indeed $\log(2S/\delta)\le4\log\mathcal T$ and
$12\log\mathcal T\le\mathcal T^{9/10}$ for $\mathcal T\ge100^{10}$.
\end{proof}
In Proposition~\ref{res:combination} take
\[
 m=\sum_i r_i,\quad n=\sum_i r_i(K_{n_i}+J_{n_i}),\quad
 R=x^{a'},\quad \varepsilon=x^{-A-2}.
\]
The counts in Section~\ref{part:22} give
$\max(mR,n)\le x^{a''}\le\mathcal T$ for the chosen power of $x$.
By \eqref{upperH}, $\sum_b D_b=\sum_i r_iD_i$.
Substitution into \eqref{combined} gives the radius
$2\lambda(\sum_i r_i)x^{a'}+1$, the accuracy
$4\lambda(x^{-A-2}+\mathcal T^{-1})$ per $\sqrt n$ and
the height \eqref{addH}. The identity \eqref{mass} identifies
the leading terms when these arrays are reversed.

\section{How the local test produces the prime powers}\label{sec:chains}\label{part:216}
In this section we prove the lower bounds for $b_v(Y)$ in
\eqref{localthree} and \eqref{localQ}. At an ordinary place
$v\mid p$, the term for $p^a$ pairs two cells separated by
$a\log p$ in the mesh of Section~\ref{part:25}. Above $Q$,
a cell of depth $u$ contributes through the sum
$\sum_{l<u}(r'-l)=r'u-\binom{u}{2}$.

\subsection{Calculus for local arrays}\label{sec:localrules}\label{part:217}
The common approximation of Section~\ref{part:202} lets us
compare two realizations on the same residue coordinates.
We use it to translate one variable by another and to bound
the error in adding local pairings.

In the error estimates of Sections~\ref{sec:chains}--\ref{split:exchange}
we abbreviate $Z_*$ to $Z$. In pairings such as $[Z,F]$, the
letter $Z$ still denotes the filtration $Y\boxplus B$ of
Section~\ref{part:205}.
For any fixed $k$ increase $c$ in Section~\ref{sec:linknet} as needed.
For scalars our notation is
\[
 U\simeq V\ \Longleftrightarrow\ |U-V|\le Z^{-k},\qquad
 U\lesssim_0 V\ \Longleftrightarrow\ U\le V+Z^{-k}.
\]
For filtrations use distance in place of absolute difference.
For local points divide the distance by $A$, and for pairings
with local points divide the pairing by $A$.

Suppose there are at most $Z^b$ errors of size $Z^{-k'}$,
with factors at most $Z^b$ and at most $s$ successive square
roots, where $s$ is fixed. We use
\[
 k'>2^s(k+2b+2)
 \quad\Longrightarrow\quad
 Z^{2b}(Z^{-k'})^{1/2^s}<Z^{-k-2}.
\]
Fix the powers bounding the list lengths and the numbers of
copies before choosing $c$. Then fix the exponents for $h$
and for the split primes in Section~\ref{sec:linknet}, in
that order. In estimates using $\log Y_{\rm sc}=O(\log x)$
the implied constant may depend on these fixed exponents.
Only after these choices do we let $x$ tend to infinity.
The estimates are uniform in the indicated places and cells.
The auxiliary prime used to prove a comparison may depend
on that comparison, whereas the realizations and local
origins are fixed throughout.

Write $a(X)=\mathcal Y(a;q,X)$ when the side is clear,
$[a,c]_0=\sum_{\tau,l}\int a_\tau(l,\mu)c_\tau(l,\mu)
\,\dd\mu/\mu$, and $\|a\|_0^2=[a,a]_0$. Use the same
notation for coordinatewise sums over a list. Throughout the
next three lemmas the arrays and sides satisfy the realization
hypotheses of Section~\ref{sec:linknet}.

We record how a comparison at auxiliary primes gives a
global distance. Let $L,M$ be expressions in
Proposition~\ref{res:arrayreduce}, with total number of
terms at most $\mathcal T$, and $L_P,M_P$ their residue
expressions with the same parentheses. Apply
\eqref{eq:linktarget} to $L,M,L\boxplus M$ at one prime
outside the three exceptional sets, of total weight at most
$3e_{\rm sc}<1$. Use the same compatible residues in each
occurrence. Since reduction preserves norms,
\[
 \big|\|U\|^2-\|U_P\|^2\big|
 \le e_{\rm sc}(2\|U_P\|+e_{\rm sc})
 \qquad(U=L,M,L\boxplus M).
\]
The target of the last expression is $L_P\boxplus M_P$.
For polynomial lists the norms on the right are polynomially
bounded in $Z$, since each array has squared norm at most
$dn_*\log Z$ by \eqref{eq:digitpair} and the mesh ratio.
Hence
\[
 [L,M]\simeq[L_P,M_P],\qquad
 d(L,M)^2\simeq d(L_P,M_P)^2
\]
by polarization, using
$d(L,M)^2=2\|L\|^2+2\|M\|^2-\|L\boxplus M\|^2$.
For polynomially bounded nonnegative coefficients divide
both expressions by a common upper bound at least one,
then restore its square in these estimates.

\begin{lemma}[Pairing on a common box]
On\label{res:sloccommon} a common uniform random variable,
\[
 [a(X),c(X)]\simeq[a,c]_0,\qquad
 (a+c)(X)\simeq a(X)\boxplus c(X)
\]
when the sum is admissible.
The same is true with nonnegative
coefficients and bounded polynomial dilations after normalization.
For lists on independent boxes the pairings add.
\end{lemma}
\begin{proof}
At the largest occupied depth on $X$ use one uniform
residue tuple with independent conjugate coordinates,
truncated for the shorter array, as in the proof of
Proposition~\ref{res:arrayreduce}. For
$B=a(X)\boxplus c(X)$ the target has digit array $a+c$
by \eqref{eq:digitpair}, even if the sum exceeds one.
The preceding norm estimates give
\[
 2[a(X),c(X)]=\|B\|^2-\|a(X)\|^2-\|c(X)\|^2
 \simeq \|a+c\|_0^2-\|a\|_0^2-\|c\|_0^2=2[a,c]_0.
\]
When $a+c$ is admissible, put $D=(a+c)(X)$.
Pair each summand with $D$ by the formula just proved.
Superadditivity gives
\[
 d(B,D)^2\le\|B\|^2+\|D\|^2-2[a(X),D]-2[c(X),D]\simeq0.
\]
For a distance error $Z^{-k}$ use precision $Z^{-2k}$ for
the squared distance. More generally, on this same box
$\boxplus_i t_i a_i(X)$ and $(\sum_i t_i a_i)(X)$ have
identical targets by \eqref{eq:digitpair} whenever the sum
array is admissible. The squared distance comparison applies
directly, without increasing the number of square roots with
the list length. For two lists on the same independent
boxes apply \eqref{eq:disjointmetric} coordinatewise,
using the vanishing of the invariant projections in
Section~\ref{sec:linknet}.
\end{proof}

\begin{lemma}[Translation of nested arrays]
For\label{res:sloctrans} a uniform $X$ of side $q$ and an independent uniform
$D$ of side $s\le q/\Upsilon$, put $X^+=X+\widetilde D\bmod q$.
If $a\le c$ and the sides satisfy \eqref{eq:linkside}, then
\begin{equation}\label{eq:arrayshear}
 a(X^+)\boxplus c(D)\simeq a(X)\boxplus c(D).
\end{equation}
More generally, allow either order of the sides $q,s$.
Keep $X,D$ independent and let $X^+$ be uniform on any
admissible side with
\[
 \delta=\Pr\{\widetilde X^+\ne\widetilde X+\widetilde D\}
              \le\tau_{\rm sc}/4 .
\]
Then \eqref{eq:arrayshear} still holds. Both assertions also
hold for subtraction with the corresponding sign in $\delta$.
\end{lemma}
\begin{proof}
For the original modular shift, conditioning on $D$ bounds
the probability of a wrap in any coordinate by $ds/q$.
Here $\Upsilon$ is at least the power of $p$ chosen after
\eqref{eq:lowergrid}. Since $T_2\ge\mathcal T^{c+20}$ also
after the increase in Section~\ref{sec:linknet},
\[
 ds/q\le d/\Upsilon\le d/Y_0\le T_2^{-4}
 \le\mathcal T^{-44}\tau_{\rm sc}\le\tau_{\rm sc}/4 .
\]
In the general case $X^+$ and $D$ can be dependent.
To prove the assertion, let $m_a\le m_c$ be
the occupied depths, taking depth one for a zero array.

Choose an auxiliary prime for both sides of
\eqref{eq:arrayshear} and their sum. Couple $X,D$
independently on complete periods to uniform tuples $E,F$
of respective depths $m_a,m_c$ in all conjugates, using
fresh independent replacements off the complete periods.
These couplings may be made conditionally on $X,D$
without changing the law of $(X,D,X^+)$. Complete $E$ to
depth $m_c$ by fresh digits.
Then $(E+F,F)$ is jointly uniform and in each conjugate
\[
 \Pr\{E+F\not\equiv\rho_P(\tau\widetilde X^+)
                   \pmod {P^{m_a}}\}
 \le\delta+dP^{m_a}/q+dP^{m_c}/s\le\tau_{\rm sc}.
\]
The extra digits of $E$ never enter $Z_P(a,E)$ or
$Z_P(a,E+F)$ by \eqref{eq:resflag}.
On each cell slice both arrays at the same heights. At height
$t>0$ the respective segment lengths are
\[
 j=\#\{l:a_l\ge t\}\le\#\{l:c_l\ge t\}=k,
\]
so \eqref{eq:carry} applies with exponent zero.
To sum these identities, denote the two arrays on slice $i$
by $a_i,c_i$, including its thickness in their values.
Thus $a=\sum_i a_i$, $c=\sum_i c_i$. For $R=E$ or $E+F$ put
\[
 H_R(u,v)=\mathop{\boxplus}_{\tau}
 \big(Z_P(u_\tau,R_\tau)\boxplus Z_P(v_\tau,F_\tau)\big).
\]
In both cases $(R,F)$ has independent uniform coordinates.
By the product formula and \eqref{eq:digitpair},
\[
 H_R(a,c)=\mathop{\boxplus}_i H_R(a_i,c_i),\qquad
 \|H_R(a,c)\|^2=\|a\|_0^2+\|c\|_0^2 .
\]
Each coordinate contributes linearly on the cone of decreasing
arrays. Summing the slice identities gives $H_{E+F}(a,c)=H_E(a,c)$.
The two sides of \eqref{eq:arrayshear} thus have identical
targets. The squared distance estimate preceding
Lemma~\ref{res:sloccommon}, with precision $Z^{-2k}$, gives
\eqref{eq:arrayshear}. In particular no independence
of $X^+$ from $D$ enters the comparison before reduction.

For subtraction use the residue $E-F$ under the corresponding
bound on $\delta$. The positive shear sends
$(E-F,F)$ to $(E,F)$. Both pairs are uniform, so the same
argument requires only the original independence of $X,D$.
\end{proof}

\begin{lemma}[Pairings for dependent inputs]
For\label{res:slocpos} arbitrary uniform random variables, possibly dependent,
$[a(X),c(D)]\gtrsim_0 0$. This bound extends to polynomial
lists. For jointly uniform auxiliary residues, the squared
norm of the sum agrees to arbitrary precision with the sum
of the squared array norms.
\end{lemma}
\begin{proof}
For $L=a(X)$ and $M=c(D)$ choose one prime for $L,M,L\boxplus M$.
Couple the inputs separately on complete periods. The residue
tuple for each input has independent uniform conjugate
coordinates, though the two tuples may be dependent.
The target $L_P$ is a sum of decreasing arrays on independent
cyclic variables. The target $M_P$ is fixed over its residue
tuple, since every summand is fixed over a coordinate of
that tuple. Hence \eqref{eq:fixedpos} gives
\[
 [L_P,M_P]\ge0,\qquad [L,M]\gtrsim_0 0
\]
by the comparison preceding Lemma~\ref{res:sloccommon}.

The lower bound extends by superadditivity to
polynomial lists.
For the squared norm assertion we require compatible
jointly uniform residues at the auxiliary prime used for
the sum. The product formula and \eqref{eq:digitpair} give
the target squared norm $\sum_i t_i^2\|a_i\|_0^2$
for coefficients $t_i$. Apply \eqref{eq:linktarget}
and norm preservation.

In particular take $X$ of side $q$ and independent boxes
$D_j$ of sides $s_j\le q/\Upsilon$, independent of $X$.
Assume these sides satisfy \eqref{eq:linkside} at the required
depths. Couple $X,D_j$ to joint independent uniform residue
tuples $E,F_j$ on full periods. For $X+\widetilde D_j\bmod q$
use $E+F_j$ at the depth of the $j$th array, truncating
$E$ from the largest required depth. For each $j$ the
disagreement probability is at most
\[
 2d/Y_0+ds_j/q\le 2d/Y_0+d/\Upsilon\le\tau_{\rm sc}.
\]
The first term accounts for the two redraws and the second
for a wrap. Conditionally on $E$ the sums $E+F_j$ have
the same product uniform law, hence are jointly uniform.
\end{proof}

\paragraph{Reduction and addition.}
Bars now denote reduction at the fixed place over $p$.
\begin{lemma}[Defect of addition under reduction]
For\label{res:locred} filtrations $U,V$ of finite second moment,
\begin{equation}\label{eq:redsumerr}
 d(\overline{U\boxplus V},\bar U\boxplus\bar V)^2
 \le2\big([\bar U,\bar V]-[U,V]\big).
\end{equation}
\end{lemma}
\begin{proof}
Put $S=U\boxplus V$ and $T=\bar U\boxplus\bar V$.
Reduction preserves norms and contracts distance, hence
$[\bar R,\bar W]\ge [R,W]$ by polarization, also for
nonzero means. The two-flag joint law gives
$[S,U]=\|U\|^2+[V,U]$ and $[S,V]=[U,V]+\|V\|^2$.
Thus superadditivity gives
\[
 [\bar S,T]\ge[\bar S,\bar U]+[\bar S,\bar V]
 \ge[S,U]+[S,V]=\|S\|^2 .
\]
Hence $d(\bar S,T)^2\le\|T\|^2-\|S\|^2$, giving
\eqref{eq:redsumerr}. Replacing $U,V$ by $aU,bV$ with
$a,b\ge0$ multiplies the right side by $ab$. Thus arbitrary
inverse power precision persists for polynomially bounded
coefficients on increasing the initial precision.
\end{proof}

\begin{lemma}[Local addition]
Let\label{res:locadd} $U,V$ be centered filtrations. If
$[\bar U,\bar V]-[U,V]$ admits arbitrarily high inverse
power precision and the global norms are polynomially bounded
in $Z$, then, with the scales chosen for the required precision,
\begin{equation}\label{eq:localaddition}
 b_v(U,n)+b_v(V,n)\mathrel{\lesssim_{0}} b_v(U\boxplus V,n)
                  \qquad (|n|/A\le Z^b)
\end{equation}
for fixed $b\ge0$.
\end{lemma}
\begin{proof}
Write $\Delta=[\bar U,\bar V]-[U,V]\ge0$.
At the local origin take $y=U$, $z=V$ in
\eqref{eq:farpoint}. For bounded $V$ and $t>0$,
Lemma~\ref{res:rayred} gives
\[
 \begin{aligned}
 b_v(U,n)+b_v(V,n)-b_v(U\boxplus V,n)
 &\le b_v(U,\iota_v(tV))-t[U,V]+|n|^2/(2t)\\
 &\le t\Delta+2\|U\|+|n|^2/(2t).
 \end{aligned}
\]
This use of \eqref{eq:farpoint} also holds for a test $n$
of arbitrary mean. At the original origin its proof uses
only the quadrilateral inequality and \eqref{rayineq} at
the test point, both valid without centering that point.
Take $t=A Z^{2b+k+3}$ and divide by $A$. The error is at most
\[
 Z^{2b+k+3}([\bar U,\bar V]-[U,V])
      +2\|U\|/A+Z^{-k-3}/2 .
\]
For general $V$ truncate its weights and recenter.
At fixed $t$ pass to the limit by contraction of reduction
and addition and Lemma~\ref{res:raylip}.

For a total error $AZ^{-k}$ over at most $Z^h$ additions
take $K=k+h+1$, with $b,h\ge0$, and use the preceding
estimate with $K$ in place of $k$. Require at each step
\[
 0\le[\bar U,\bar V]-[U,V]\le Z^{-2b-2K-4},
 \qquad 2\|U\|/A\le Z^{-K-1}.
\]
The total normalized error is at most
$3Z^h Z^{-K-1}=3Z^{-k-2}\le Z^{-k}$.
Since $A=b_*Z$, the second condition holds for
$b_*\ge2Z^K\max\|U\|$, with the maximum over the additions.
Fix the polynomial norm bounds before increasing $b_*$.
\end{proof}

Conversely, once the three estimates in \eqref{localthree}
are established, their combination with the preceding
finite-$t$ bound at $n_v$ for $U=Y,V=B$ gives
\[
 \frac{I_v-3e'_v}{A}\le
 Z^{2b+k+3}\bigl([\bar Y,\bar B]-[Y,B]\bigr)
 +2\|Y\|/A+\tfrac12 Z^{-k-3}.
\]
If the left side exceeds the last two terms, then
$[\bar Y,\bar B]>[Y,B]$.

The dependence of the variables is important here. A positive
term $d_i s_i$ in \eqref{chainenergy} requires two occupied
cells on the same chain in one class. Each piece meets at most
one such cell, so the pieces $j,j'$ are distinct and satisfy
\[
 X_j-X_{j'}=Z_j-Z_{j'}\pmod q.
\]
Each $X_j$ is independent of $Z_{j'}$ for $j\ne j'$, but
the two tuples are not jointly independent. The rule of
Lemma~\ref{res:slocpos} for jointly uniform auxiliary residues gives no
preservation of this pairing at the fixed place.

We use two comparisons from Section~\ref{split:exchange}.
We state them here to specify the precision needed when
changing the test.
\begin{enumerate}
\item Let $(a_j)_j,(c_j)_j$ be two lists of polynomially bounded
length on the same independent uniform boxes. Both lists consist
of admissible arrays as in Section~\ref{sec:linknet}, in particular
$0\le a_j,c_j\le1$. Take the sides to satisfy the digit
conditions in Section~\ref{sec:digits} at depth $r$.
If the $c_j$ are stable at $r$ digits to arbitrary fixed
precision in the sense of \eqref{eq:stabres}, then
Proposition~\ref{res:locmass} gives
\begin{equation}\label{eq:massupper}
 \left[\overline{\mathop{\boxplus}_j a_j(X_j)},
       \overline{\mathop{\boxplus}_j c_j(X_j)}\right]
 \mathrel{\lesssim_{0}}\sum_{j,\tau,l}\int c_{j,\tau}(l,\mu)
                 \frac{\dd\mu}{\mu}.
\end{equation}

In particular if $c_j$ are indicators and $a_j=1$ on
their supports, the right side is the global pairing
to the indicated precision. The same applies to zero
entries.
\item For the second comparison, proved in
Proposition~\ref{res:jlocdisjoint}, suppose two lists occupy disjoint sets of chains.
For each list take the maximum depth at each cell over
its boxes. Assume these maxima sum to at most $r$ along
each chain. We use lists for which the sum of the two
total depths is $\le Z_*^3$ (there are $dJ_p$ cells, each
of depth at most $n_*$). With the side conditions of
Section~\ref{sec:digits}, the reduced pairing is
$\mathrel{\lesssim_{0}} 0$ for the same independent variables or for
inputs related modulo $p^r$ by
\begin{equation}\label{eq:chainshear}
 (X,D_1,\ldots,D_M)\longmapsto
 (X,X+D_1,\ldots,X+D_M).
\end{equation}
Here the second list may use a new independent tuple of
uniform boxes coupled to the indicated residues, with
probability of disagreement $\le\tau_{\rm sc}/16$ per
coordinate. The assertion concerns independence within
each tuple. A zero array can be used on the first coordinate.
\end{enumerate}

\subsection{The chains of cells}\label{part:218}
In the mesh of Section~\ref{part:25}, one displacement by
$\log p$ corresponds to $m_1$ cells and one application of
Frobenius. Grouping cells along these orbits turns the sum
over prime powers into \eqref{chainenergy}.

Fix $v\in\mathcal V$ with base $p$ and Frobenius $\phi$, and a class
$b$. Write $u_{\tau,j}$ for its array in \eqref{localenergy}. Suppress
the place from the notation, and write $\lambda_p$ for the local
width called $\lambda$ in that formula. For each
$V=(\tau_*,j_*)$ with $J_p-m_1\le j_*<J_p$ form the chain
\[
 (\tau_i,j_i)=(\phi^i\tau_*,j_*-im_1),
 \qquad 0\le i<h_V=1+\lfloor j_*/m_1\rfloor .
\]
The inverse indexing is
\[
 i=\lfloor(J_p-1-j)/m_1\rfloor,\qquad
 V=(\phi^{-i}\tau,j+im_1).
\]
Thus each cell occurs once.

Set
\[
 d_i=u_{\tau_i,j_i},\quad s_i=\sum_{k<i}d_k,\qquad
 c_i=\begin{cases}
 b_{j_i}/p&s_i=0,\\
 b_{j_i}&s_i>0 .
 \end{cases}
\]
\begin{lemma}[Chain expansion of the prime powers]
For\label{res:locchain} the array $u$ of a class at $v\in\mathcal V$ one has
\begin{equation}\label{chainenergy}
 \mathcal I_v(u)=
 \lambda_p\sum_V\sum_{i<h_V} b_{j_i}d_i s_i
 =\lambda_p\sum_V\sum_{i<h_V} c_i d_i s_i .
\end{equation}
\end{lemma}
\begin{proof}
For $k<i$ on a chain,
\[
 j_k-j_i=(i-k)m_1,\qquad
 \tau_i=\phi^{i-k}\tau_k,\qquad b_{j_i}=p^{k-i}b_{j_k}.
\]
Conversely the first two identities put the cells on the
same chain. The terms ending at $i$ in \eqref{localenergy}
therefore sum to
$\lambda_p b_{j_i}d_i\sum_{k<i}d_k=\lambda_p c_i d_i s_i$,
since $c_i\ne b_{j_i}$ only when $s_i=0$.
\end{proof}

Let $m=\lceil x\log^2 x\rceil$, $D_*=\lfloor m/2\rfloor$.
The support and depth conditions are
\[
 d_i>0\ \Longrightarrow\ j_i+m_1<J_p,\quad b_{j_i+1}\le2a_0,
 \qquad s_{h_V}\le D_* .
\]
Indeed $\mu\le a_0\le b_{J_p-m_1}$ on the support,
so positivity on the retained interval forces
$j_i<J_p-m_1$ and $b_{j_i+1}\le a_0e^\Delta\le2a_0$.
For every occupied index the point
$\log(a_0/b_{j_i})-\lambda_p/2$ belongs to $[0,2L_1]$
by Sections~\ref{part:24} and~\ref{part:25}. These points
are separated by at least $\log p$. Since $d_i\le N$,
$N=O(x)$ and $L_1=O(\log x)$, we obtain for large $x$
\[
 s_{h_V}\le N(2+2L_1/\log p)\le D_*,
 \qquad L_1=O(\log x).
\]

At a fixed coordinate the original pieces of the class have
disjoint supports by the separation of their starts. The
complement lies in $[L_1,2L_1]$ with $L_1>T$, and its
subdivision has disjoint interiors. A positive infimum
requires the entire retained interval to be in the support
of one piece, so at most one piece contributes to a given
cell. Moreover the time interval of each piece, across all
coordinates, has length at most $\log 2<\log p$. Thus it
contains at most one of the displayed points on each chain.

\subsection{The weights}\label{part:219}
We assign $d_i$ successive layers to cell $i$ of a chain
in Section~\ref{part:218}. Translating these layers back to
the origin adds $d_i s_i c_i$ to their sum. This is the
contribution required in \eqref{chainenergy}, apart from
the common factor $\lambda_p$.

For each chain define
\begin{align}
 \sigma_V(l)&=\sum_{i<h_V}c_i(s_{i+1}-\max(l,s_i))_+,\notag\\
 C_i&=\sigma_V(s_{i+1})+s_{i+1}c_i,\qquad
 T_i(l)=(C_i-l c_i)_+ .\label{chainweights}
\end{align}
\begin{lemma}[Sum of the chain weights]
For\label{res:locweights} the weights \eqref{chainweights} of the preceding class,
$0\le\sigma_V(l)\le t_v$ for all $l\ge0$, and
\begin{equation}\label{chainsurplus}
 \lambda_p\sum_V\sum_i\sum_{l<d_i} T_i(l)
 =\lambda_p\sum_V\sum_{l<D_*}\sigma_V(l)+\mathcal I_v(u).
\end{equation}
\end{lemma}
\begin{proof}
The nonempty segments $[s_i,s_{i+1})$ partition
$[0,s_{h_V})$. For an integer $l$ in the $i$th segment,
the earlier terms of $\sigma_V(l)$ vanish, and the later
ones contribute their full lengths. Hence
\[
 \sigma_V(l)=(s_{i+1}-l)c_i+\sum_{k>i}d_kc_k=C_i-lc_i,
 \qquad \sigma_V(l)-\sigma_V(l+1)=c_i .
\]
In particular for $0\le l<d_i$ we have
$T_i(l)=\sigma_V(s_i+l)+s_i c_i$. Thus
\[
 \sum_{l<d_i} T_i(l)
  =\sum_{l<d_i}\sigma_V(s_i+l)+d_i s_i c_i.
\]
Summing over $i$ and using $\sigma_V(l)=0$ for $l\ge s_{h_V}$
gives \eqref{chainsurplus} by Lemma~\ref{res:locchain}.
On a nonempty chain let $i_0$ be the first occupied index.
For each later occupied index $i$ we have
\[
 c_i=b_{j_i}=p^{-(i-i_0)} b_{j_{i_0}}
     =p^{1-(i-i_0)}c_{i_0}\le c_{i_0}\le 2a_0/p .
\]
In fact $c_{i+1}/c_i=1$ at the transition
$s_i=0<s_{i+1}$ and $1/p$ at every other transition,
since $b_{j_{i+1}}=b_{j_i}/p$. Thus the successive
slopes $-c_i$ on the nonempty segments are nondecreasing.

Thus on every
chain, including the empty one,
\[
 0\le\sigma_V(l)\le\sigma_V(0)
 =\sum_i d_i c_i\le 2D_*a_0/p\le t_v .
\]
\end{proof}
The test is concentrated on the terminal cells, where the
array itself vanishes since $j_*\ge J_p-m_1$. We have
$A=b_*Z_*\ge t_v$ since $Z_*\ge mq_0^3/p$.
The function $\sigma_V/A$ is decreasing in the weak sense,
takes values in $[0,1]$ and vanishes from depth $D_*$ on.
On a terminal cell $V$ give layer $l<D_*$
the value $\sigma_V(l)/A$ on $(b_{j_*},b_{j_*}e^{\lambda_p}]$.
All other values are zero. Denote the resulting layer function by
$w_b$. Each retained interval is the union of the first
$N_1-1$ fine intervals of its cell, and $D_*\le m$, so
\eqref{eq:linkside} holds for $q,q'$ as in
Section~\ref{sec:linknet}. The mass of $w_b$ after scaling is
\begin{equation}\label{chainmass}
 A_{v,b}:=A\sum_{\tau,l}\int_0^\infty w_b(\tau,l,\mu)
          \frac{\dd\mu}{\mu}=\lambda_p\sum_V\sum_{l<D_*}\sigma_V(l).
\end{equation}
Thus $A_v=\sum_b A_{v,b}$ in \eqref{localthree}. Notice the change
from $\dd\mu$ for the ordinary layer volume to $\dd\mu/\mu$ here.

\subsection{From a single cell to the sum}\label{part:220}
We apply the weights of Section~\ref{part:219} first to an
occupied cell, then to its class. The last step replaces the
separate variables $X_k$ by the common variable $Y_b$ while
retaining the differences $Z_k$.

Write $\mathcal Y(w;q,X)$ for the filtration assigned by the
realization to layer function $w$ and input $X$ modulo $q$
as in Section~\ref{sec:linknet}. If $U$ is a filtration, use
$\iota_v U$ for its local test. For piece $k$ of class $b$, put
\[
 n_{b,k}=\iota_v\big(A\mathcal Y(w_b;q,X_k)\big),\qquad
 n_v=\iota_v\left(
    \left(\mathop{\boxplus}_{b} A\mathcal Y(w_b;q',Y_b)\right)
                        \boxplus t_v B\right).
\]

Let $P_k$ be the realization on $X_k$ of the flattened piece,
with layers $0\le l<u^{(k)}_{\tau,j}$ on the retained intervals,
and $P_{k,V,i}$ its restriction to one occupied cell.
To state the single-cell comparison put
\[
 D_V(X)=\mathop{\boxplus}_{l<D_*}
  (\sigma_V(l)-\sigma_V(l+1))\mathcal F(X\bmod p^{l+1}),
 \quad \xi=b_*/\mathcal T .
\]
Reduction here uses the integral representative. With
$\gamma_i=c_i\{C_i/c_i\}$, where braces denote fractional part,
put $\epsilon_i=\gamma_i\one_{\gamma_i<\xi}$.
\begin{lemma}[Contribution of one occupied cell]
Fix\label{res:loccell} $a>0$ before choosing the scales. For an occupied cell
$(V,i)$ of the unique piece $k$ contributing there,
\begin{align*}
 b_v(P_{k,V,i},n_{b,k})\ \ge\
 &\lambda_p\sum_{l<d_i}(C_i-l c_i-\epsilon_i)_+\\
 &-N_1^{-1/2}\|P_{k,V,i}\|\|D_V(X_k)\|-b_* Z_*^{-a}.
\end{align*}
The subtraction of $\epsilon_i$ reduces the first line by
at most $\lambda_p d_i\xi$.
\end{lemma}
\begin{proof}
The last assertion follows from
$0\le u_+-(u-\epsilon_i)_+\le\epsilon_i\le\xi$.

The final positive difference of $T_i$ can be smaller than
the minimum in Proposition~\ref{res:locdigit}. Put
\[
 \alpha_l=(C_i-l c_i-\epsilon_i)_+,\qquad
 \sigma_l=\sigma_V(l).
\]
For $s_i\le l<s_{i+1}$ we have
$\sigma_{l+1}-\sigma_l=-c_i$. On occupied cells the $c_i$
are nonincreasing by Lemma~\ref{res:locweights} and its proof.
The polygonal line through $(l,\sigma_l)$ is convex, so its
supporting line on the $i$th segment gives
\[
 0\le\alpha_l\le T_i(l)\le\sigma_l,\qquad
 \alpha_l=0\quad(l\ge D_*).
\]
Write $C_i=q_ic_i+\gamma_i$, $q_i=\lfloor C_i/c_i\rfloor$.
Then
\[
 \alpha_l-\alpha_{l+1}
 =c_i\one_{l<q_i}+(\gamma_i-\epsilon_i)\one_{l=q_i},
 \qquad \gamma_i-\epsilon_i=\gamma_i\one_{\gamma_i\ge\xi}.
\]
Since $b_{j_i}=b_*e^{j_i\Delta}\ge b_*$ and $p\le\mathcal T$,
we have $b_{j_i}\ge c_i\ge b_*/p\ge\xi$. Thus
\[
 \alpha_l-\alpha_{l+1}\in\{0\}\cup[\xi,b_{j_i}].
\]
The same lower bound $\xi$ holds for the nonzero drops of $\sigma$.

Abbreviate $P=P_{k,V,i}$, $D=D_V(X_k)$ and let $n^V$ be the
test $n_{b,k}$ with just the terminal interval for $V$ retained.
Take $e=b_* Z_*^{-a-2}$. The digit pairing estimate
of Proposition~\ref{res:locdigit} for the single cell gives
\[
 \lambda_p\sum_{l<D_*}\alpha_l\one_{l<d_i}
 \le b_v(P,\iota_v D)+e.
\]
Here the interval has lower endpoint $b_{j_i}$ and
$a(l)=\one_{l<d_i}$, with $d_i\le N\le D_*\le m$.
For Proposition~\ref{res:locstab} give this cell depth
$d_i$ and every other cell depth zero. The total depth and
the maximum chain depth are both $d_i$, so $r=D_*$ suffices.
The side conditions hold even at depth $2D_*$, since
\[
 \log\big(\max(Y_{\rm sc}^m,p^{2D_*})\Upsilon^2\big)
 =O(x\log^3x)=o(\log q),\qquad
 \log(q\Upsilon)=O(x^2)<\log q_{\max}.
\]

At the same modulus and with the same variable $X_k$,
Section~\ref{sec:terminal} gives
\begin{align*}
 b_v(P,\iota_v D)&\le b_v(P,n^V)
       +N_1^{-1/2}\|P\|\|D\|+e,\\
b_v(P,n^V)&\le b_v(P,n_{b,k})+e.
\end{align*}
For the first inequality use \eqref{eq:terminalonly}.
Every nonzero drop of $\sigma$ has the form
$c_h\le b_{j_h}$ with the cell at index $h$ occupied, hence
is at most $b_{J_p-m_1}$. For the second inequality the
additional terminal weights are on chains other than $V$,
as required in the enlargement following \eqref{eq:terminalonly}.
Add the three inequalities and use $3e\le b_* Z_*^{-a}$.
\end{proof}

\begin{proposition}[Contribution of a class]
With\label{res:locclass} $n_{b,k}$ as above, for each class $b$ and $v\in\mathcal V$,
\[
 \sum_{k:b(k)=b} b_v(P_k,n_{b,k})
 \ge A_{v,b}+\mathcal I_v(u_{v,b})-\tfrac12 t_v x^{-8}.
\]
\end{proposition}
\begin{proof}
Fix a sufficiently large $a$ before choosing the scales.
For any two disjoint sublists of the occupied cells of piece
$k$, let $U,V$ realize the respective initial segment arrays.
The sublists lie on disjoint chains, since two occupied
cells of the same piece on a chain would give two points
in its support at distance at least $\log p>\log 2$.
On each chain the depth of the union is therefore at most
$N$, and over all cells it is at most $dJ_pN\le Z_*^3$.
Use $r=D_*$ with the same box in both lists. By
Lemma~\ref{res:sloccommon} and the identity case of \eqref{eq:chainshear},
\[
 [U,V]\simeq[\bar U,\bar V]\simeq0 .
\]
Order the occupied cells of $k$ and let $U_j$ be the realization
of the union of the first $j$ cells, $U_0=0$. Write $V_j$ for
the realization of cell $j$. The array sum is admissible, so
$U_{j-1}\boxplus V_j\simeq U_j$ by Lemma~\ref{res:sloccommon}.
The norm bounds for the test follow from
$\|A\mathcal Y(w_b;q,X_k)\|\ll_M t_v(1+\sqrt{m\log p})$
as in Lemma~\ref{res:smweights}. Thus by
\eqref{eq:localaddition} and Lemma~\ref{res:raylip},
\[
 b_v(U_j,n_{b,k})\gtrsim_0
 b_v(U_{j-1},n_{b,k})+b_v(V_j,n_{b,k}).
\]
If $dJ_p\le Z^\nu$, take each normalized error at most
$Z^{-a-\nu-2}$, increasing the precision of the distance
comparison to absorb $|n_{b,k}|/A$. Since $A=b_*Z$, summation gives
\[
 b_v(P_k,n_{b,k})\ge
 \sum_{V,i\ {\rm in}\ k} b_v(P_{k,V,i},n_{b,k})
                 -b_* Z_*^{-a}.
\]

By Lemma~\ref{res:loccell} the total loss before changing
the test is bounded by
\[
 \lambda_p\xi\sum_{V,i}d_i+
 N_1^{-1/2}\sum_{k,V,i}\|P_{k,V,i}\|\|D_V(X_k)\|
       +(\#\text{cells}+\#\text{pieces})b_*Z_*^{-a},
\]
with sums over this class. There are at most $Z_*^3$ layers
and at most $2Z_*^3$ cells and pieces together. Thus the first
and last terms sum to at most
$t_v Z_*^3(\mathcal T^{-1}+2Z_*^{-a})\le t_v x^{-10}$
for sufficiently large precision exponents. For the middle
term Lemma~\ref{res:sloccommon} gives
$\|P_{k,V,i}\|\le\sqrt{\lambda_p d_i}+Z_*^{-a}$
by taking the squared norm error at most $Z_*^{-2a}$.
The partition modulo $p^{l+1}$ has squared norm at most
$d(l+1)\log p$ by its number of values, even if $p^{l+1}\nmid q$.
Thus by the triangle inequality and telescoping,
\[
 \|D_V(X_k)\|\le \sigma_V(0)\sqrt{dD_*\log p}
                 \le t_v\sqrt{dD_*\log p}.
\]
There are at most $dJ_p\ll_M z\log x$ occupied cells
per class. Since $\lambda_p\le1/z$, $d_i\le N$,
$D_*\le m$ and $N_1\ge z^2$, the middle term is
\[
 \ll_M t_v z^{-1/2}(\log x)\sqrt{Nm\log p}
              +t_v x^{-10}=o(t_v x^{-8}) .
\]
Lemma~\ref{res:locweights} and \eqref{chainmass} now give the claim.
\end{proof}

\paragraph{Changing the class input.}
Write $u=w_b(X_k)$,
$V=(\boxplus_{b'\ne b}w_{b'}(Y_{b'}))\boxplus sB$,
$s=t_v/A$.

\begin{lemma}[Change of input within a class]
For\label{res:slocinput} each piece $k$ of class $b$ and $v\in\mathcal V$,
\[
 b_v(P_k,n_v)\ge b_v(P_k,n_{b,k})-b_*Z^{-2}.
\]
The sum of the errors over all pieces is at most $t_vx^{-8}/2$.
\end{lemma}
\begin{proof}
The class part of the test satisfies
\[
 w_b(Y_b)\boxplus s\mathcal F(Z_k)
       \simeq u\boxplus s\mathcal F(Z_k).
\]
For $s>0$ we have $0\le w_b/s\le1$. Apply
Lemma~\ref{res:loctranslate} with $(U,E)=(Y_b,Z_k)$ and
translated variable $X_k$. Indeed, by Lemma~\ref{res:locobs}
the joint law factors as the product of the uniform laws of
the $Y_{b'}$ and $Z_i$. Moreover
\[
 \Pr\{\widetilde X_k\ne\widetilde Y_b+\widetilde Z_k\}
 \le d q'/q\le \tau_{\rm sc}/4,\qquad
 H(Z_k)=d\log q .
\]
Thus \eqref{eq:fulltranslate} applies to $w_b/s$, including
nonintegral coefficients. Multiply by $s$. Both
$(Y_b,Z_k)$ and $(X_k,Z_k)$ are independent of
$((Y_{b'})_{b'\ne b},(Z_i)_{i\ne k})$, since $X_k$ is
determined by $(Y_b,Z_k)$. Put
\[
 V_0=\left(\mathop{\boxplus}_{b'\ne b}w_{b'}(Y_{b'})\right)
       \boxplus s\mathcal F((Z_i)_{i\ne k}).
\]
By \eqref{eq:disjointassoc} the normalized direction of $n_v$
is $(w_b(Y_b)\boxplus s\mathcal F(Z_k))\boxplus V_0$.
Contraction of addition and a second application of
\eqref{eq:disjointassoc} give
\[
 (w_b(Y_b)\boxplus s\mathcal F(Z_k))\boxplus V_0
 \simeq (u\boxplus s\mathcal F(Z_k))\boxplus V_0=u\boxplus V.
\]
By nonexpansion the normalized distance of $n_v$ from
$\iota_v(A(u\boxplus V))$ is therefore arbitrarily small.
If $s=0$, then $w_b=0$ and no translation is needed.

To compare the pairings with $V$, couple $Y_b$ on full periods
to a uniform residue $R$ modulo $p^{D_*}$ independently of the
$Z_i$ and the other class variables. With fresh uniform higher
digits $H$ put
\[
 X^*=\widetilde R+p^{D_*}\widetilde H+\widetilde Z_k\bmod q_{\max}.
\]
Conditionally on the observations defining $V$, the pair
$(R,H)$ still has its uniform product law and $Z_k$ is
fixed. Thus $X^*$ is uniform conditionally as well as
unconditionally. Moreover
\[
 \Pr(R_{D_*}(X^*)\ne R_{D_*}(X_k))
 \le d p^{D_*}/q'+d q'/q\le\tau_{\rm sc}/8.
\]
Indeed $q'/q\le Y_0^{-3}$ and
$\log(p^{D_*})=O(x\log^3 x)=o(\log q')$.
For Proposition~\ref{res:locstab} put depth $D_*$ on every
terminal cell and zero elsewhere. This dominates $w_b$ and
has total depth $dm_1D_*\le Z_*^3$ and maximum chain depth
$D_*$. Both $q$ and $q_{\max}$ satisfy the side conditions.
Thus for $u^*=w_b(X^*)$ we have $\bar u\simeq\overline{u^*}$
by \eqref{eq:stabres}.

To bound the pairing with $\bar V$, take $L$ independent
copies $u_j^*$ of $u^*$, jointly independent of the variables
defining $V$. Equivariance gives
$[\overline{u_j^*},\bar V]=[\overline{u^*},\bar V]$.
For any fixed polynomial choice of $L$, Lemma~\ref{res:locind}
and \eqref{eq:disjointmetric} give
\[
 \left\|\mathop{\boxplus}_{j=1}^L\overline{u_j^*}\right\|
 \le \left\|\overline{\mathop{\boxplus}_{j=1}^L u_j^*}\right\|+1
 =\sqrt L\,\|u^*\|+1 .
\]
By superadditivity,
\[
 [\overline{u^*},\bar V]\le
 (L^{-1/2}\|u^*\|+L^{-1})\|V\|.
\]
Choose the power in $L$ before fixing the precision.
The norms are polynomial in $Z$, so contraction and
the pairing Lipschitz bound give
$[u,V]\le[\bar u,\bar V]\lesssim_0 0$.

For $T=u,P_k$ each $Y_{b'}$ with $b'\ne b$ is independent
of $X_k$. Thus $[T,w_{b'}(Y_{b'})]=0$.
Since $H_0=|\mathcal J|d\log q\le\mathcal T^2$,
\eqref{eq:obspositive} and superadditivity give
\[
 [T,V]\ge s[T,B]\ge-s e_{\rm sc}\mathcal T^2 .
\]
To quantify the loss put
$\delta=Z^{-16}$ and require
\[
 [\bar V,\bar u]-[V,u]\le\delta,\quad
 [P_k,V]\ge-\delta,\quad
 d(n_v,\iota_v(A(u\boxplus V)))\le A\delta .
\]
The preceding norm bounds give $\|V\|,\|P_k\|\le Z$ and
$2Z/A\le\delta$ by the choice of $h$. Thus \eqref{eq:upperray}
and \eqref{rayineq} give
\[
 0\le\frac{b_v(AV,\iota_v(Au))-[AV,Au]}{A^2}
 \le[\bar V,\bar u]-[V,u]+\frac{2\|V\|}{A}\le2\delta .
\]
Apply \eqref{eq:rayplus} with $x=Au$ and increment $AV$.
By the Lipschitz bound and $A=b_* Z$,
\[
 b_v(P_k,n_{b,k})-b_v(P_k,n_v)
 \le A\big((1+Z)\delta+2Z\sqrt\delta\big)
 \le b_* Z^{-2}.
\]
Indeed $|\mathcal J|\le Z$, $b_*\le t_v$ and $Z\ge2x^8$
for large $x$, so
\[
 |\mathcal J|b_* Z^{-2}\le t_v/Z\le t_v x^{-8}/2 .
\]
\end{proof}

\paragraph{Error from taking cell infima.}
Let $P^{\rm fl}=\boxplus_k P_k$.
\begin{lemma}[Distance after taking cell infima]
At\label{res:locflat} every place in
this calculation, including those over $Q$, we have
\begin{equation}\label{eq:flatdist}
 d(Y,P^{\rm fl})^2\le16Id\,x^{-25}+Z_*^{-1}.
\end{equation}
\end{lemma}
\begin{proof}
To see this, couple the old and new realizations on
each box to the same depth-$m$ residues at one good
auxiliary prime.
For the shallower functions keep only
the required initial segment.
Use \eqref{names} and
\eqref{eq:linktarget}, with the distance comparison following
\eqref{eq:retainres} imposed as well.

Put $\epsilon=Z_*^{-10}$ and take $e,e_{\rm sc}\le\epsilon$
for the two prescribed realizations. For the old sum on one
box take the $d$ rational approximants prescribed before \eqref{names}
and combine them with the prescribed parentheses by
Lemma~\ref{res:sitsum} at tolerance $\epsilon$ per addition.
Contraction gives error $O_M(\epsilon)$ both globally
and on reduction outside weight $O_M(\epsilon)$.
For the new sum take the single rational approximant of
Section~\ref{sec:linknet} to $P_k$, and use
\eqref{eq:linktarget} for this whole array.
Apply the distance estimate following Lemma~\ref{res:sitsum}
to the two rational approximants.
All heights and radii are polynomial in $h x\mathcal T$
by Sections~\ref{sec:primes} and~\ref{sec:linknet}, so a
size parameter $H_1\ge\epsilon^{-1}$ dominating them with
$\Lambda\ge H_1^{10}$ is available.

Outside weight $O_M(\epsilon)$ per box the original distance
is at most the residue distance plus $O_M(\epsilon)$.
The full-period coupling error $dY_{\rm sc}^m/q$ is below
both prescribed tolerances. There are
$O(I(x+L_1))\le Z_*$ boxes, and the residue norms are
$\ll_M\sqrt{N(1+L_1)}$. Thus the exceptional weight and the
error in the sum of squared distances are respectively
\[
 \ll_M Z_*\epsilon<1,\qquad
 \ll_M Z_*\epsilon\bigl(\sqrt{N(1+L_1)}+\epsilon\bigr)
 \le Z_*^{-1}.
\]
Choose one such prime for all boxes. Denote by $a_{k,\tau}$
and $a^{\rm fl}_{k,\tau}$ the old and flattened layer indicators.
The $d$ residues on each box are jointly uniform by splitting,
and the boxes are independent. Both realizations and the
ordinary digit targets have zero invariant projection by
\eqref{names}, Section~\ref{sec:linknet} and the proof of
\eqref{eq:digitpair}. Apply \eqref{eq:disjointmetric}
across boxes and across conjugates in the residue targets.
By \eqref{eq:digitpair} and $a^{\rm fl}_{k,\tau}\le a_{k,\tau}$,
\[
 d(Y,P^{\rm fl})^2\le Z_*^{-1}
 +\sum_{k,\tau,l}\int
 (a_{k,\tau}(l,\mu)-a^{\rm fl}_{k,\tau}(l,\mu))
 \,\frac{\dd\mu}{\mu}.
\]

Here $K$ denotes the number of original mesh intervals,
with $K\le x^a$ and $z=x^{a+30}$ as in
Section~\ref{part:25}. In \eqref{complement} the maximum
at the endpoints agrees with the translated value of $f_\tau$
on every refined cell away from translated jumps.
Each of the at most $K+2$ jumps affects at most two adjacent
refined cells and hence at most four endpoints. Thus only
$O(K+1)$ boundaries of the complement matter before cutting
it into pieces. Including all piece boundaries gives
$O(K+x+L_1+1)$ per coordinate and class. For each boundary
at most two closed mesh intervals of width $\Delta$ meet it.
Even there the total depth over all pieces is at most $N$
almost everywhere, so the loss per boundary is at most $2N\Delta$.

On the remaining cells the
omitted last subinterval loses at most
$N(2L_1+2\Delta)/N_1$ in total.
The bound per class
and coordinate is therefore
\[
 \ll_M N\big((K+x+L_1+1)/z+(L_1+1)/z^2\big)
            =o(x^{-25}),
\]
which proves \eqref{eq:flatdist}. This uses separation
within each coordinate, including at the cuts.
\end{proof}

Sum Proposition~\ref{res:locclass} over the classes and apply
Lemma~\ref{res:slocinput}. In \eqref{eq:linksup} take
$(y,u)=(P_k,0)$, $z=\boxplus_{i<k}P_i$ and $m=n_v$.
The first pair belongs to the family of Section~\ref{sec:linknet}
up to the prescribed distance and a common permutation.
The two supports are disjoint after placing the independent
boxes on separate coordinates. By Lemma~\ref{res:smweights}
and \eqref{eq:flatdist},
\[
 \|z\|\le\|P^{\rm fl}\|\le\|Y\|+d(Y,P^{\rm fl})\le\mathcal T,
 \qquad |n_v|\le W/\omega_v\le A\mathcal T ,
\]
since $\omega_v\ge(\log2)/d$ and $W/A=q_0^3x^5\sqrt I/Z_*$.
The same bounds hold over $Q$. Thus the total error is at most
$|\mathcal J|A\gamma$. Lemma~\ref{res:locflat} bounds the
error in returning to $Y$ by
\[
 |n_v|\big(16Id\,x^{-25}+Z_*^{-1}\big)^{1/2}.
\]
For $v\in\mathcal V$, Section~\ref{sec:twosets} gives
$|n_v|\le t_vx^2\sqrt I$. Since $I\ge1$, $A/t_v\le Z_*$
and $|\mathcal J|\le Z_*$, the combined error divided by $It_v$
is at most
\[
 Z_*^2\gamma+4\sqrt d\,x^{-21/2}+x^2 Z_*^{-1/2}
 \le x^{-8}/4 .
\]
We obtain
\[
 A_v+I_v-b_v(Y)
 \le (I/2+1/2+I/4)t_vx^{-8}\le e'_v,
\]
as required in \eqref{localthree}.

\subsection{The test above the auxiliary prime}\label{part:221}
Above $Q$ we use the first $r'$ digits of $X_\nu$ to obtain
the linear and quadratic terms of $G_0$ in Section~\ref{part:206}.
We then compare this residue with the partition defining $F$.

Here $n_v=\iota_v(tF)$. Write $J=|\mathcal J|$ and
$\epsilon=Ia_0x^{-8}$. If $J=0$ the assertion is immediate.
\begin{lemma}[Contribution of a piece above the auxiliary prime]
The\label{res:slocpiece} following inequalities hold for all original pieces $\nu$
and all complementary pieces $i$, respectively,
\[
 \begin{aligned}
 b_v(P_\nu,n_v)&\ge
 \sum_{\tau,j}\lambda_Q b_j
 \left(r'u^{(\nu)}_{\tau,j}-\binom{u^{(\nu)}_{\tau,j}}2\right)
 -\frac{\epsilon}{4J},\\
 b_v(P_i,n_v)&\ge-\frac{\epsilon}{2J}.
 \end{aligned}
\]
\end{lemma}
\begin{proof}
Fix an original piece $\nu$ of class $b$. In
Proposition~\ref{res:locdigit} below use $p=Q$, $r=r'$ and on
a retained cell of depth $u=u^{(\nu)}_{\tau,j}>0$ take
\[
 a(l)=\one_{l<u},\qquad
 \alpha_l=b_j(r'-l)_+,\qquad
 \sigma_l=t\one_{l<r'} .
\]
Indeed $u\le N<r'$, $b_*\le b_j=b_*e^{j\Delta}\le a_0$ and
\[
 r'b_j\le x^2a_0=t/2,\qquad t/A=2x^2q_0^3/Z_*\le1 .
\]
Every positive drop of $\alpha$ equals $b_j$. The decreasing
test sequence $\sigma$ has a single drop of size $t$ at $r'-1$.
The test telescopes to $t\mathcal F(X_\nu\bmod Q^{r'})$.

The resulting lower bound on this cell, up to arbitrary
precision in units of $b_*$, is
\[
 \lambda_Q b_j\sum_{l=0}^{u-1}(r'-l)
 =\lambda_Q b_j\left(r'u-\binom{u}{2}\right).
\]
Distinct occupied cells belong to distinct chains since
the width of the piece is $\le\log 2<\log Q$.
Use \eqref{eq:localaddition} as for the ordinary places,
with depth $D_*$ for the disjoint-chain comparison.
For error $b_*Z^{-a}$ take target exponent $a+2$
and bound the cell count by $Z^h$ as above.

Indeed each chain of this piece has at most one occupied
cell, so the depth on it is at most $N\le D_*$.
For
\eqref{eq:localaddition} one compares the two parts of
the piece with one another.
The local point is fixed and
its norm divided by $A$ is at most $\sqrt{d r'\log Q}$.

For \eqref{eq:digitlower} one instead retains the first
$r'$ digits of the observation.
Stability of the cell
at $u$ digits implies stability at $r'$ digits because
\[
 R_u(X)=R_{r'}(X)\bmod Q^u,\qquad u\le r'.
\]
The side condition at this larger depth is verified
in Section~\ref{sec:alternating}. The realizing array on
the original box still has just $u$ occupied layers.

Write $R_b=Y_b\bmod Q^{r'}$ and put
\[
 D=(R_b+\widetilde Z_\nu)\bmod Q^{r'},\qquad
 W=((R_c)_{c\ne b},(Z_i)_i).
\]
Since $Q^{r'}\mid q'$, Lemma~\ref{res:locobs} gives
\[
 \Pr(D=z\mid W)=\Pr(R_b=z-\widetilde Z_\nu\bmod Q^{r'}\mid W)
 =Q^{-dr'} .
\]
Thus $D,W$ are independent and $F=\mathcal F(D)\boxplus
\mathcal F(W)$, with the first flag fixed over $D$. Also
\[
 \Pr(D\ne X_\nu\bmod Q^{r'})\le dq'/q\le d/Y_0^3,
\]
since the lifted sum $Y_b+Z_\nu$ need only avoid wrapping
modulo $q$. By \eqref{eq:obsdist} the squared distance
of the two observation flags is at most
$4(e_{\rm bin}(\delta)+\delta d r'\log Q)$ for
$\delta=d/Y_0^3$. This gives arbitrary precision in the
pairing after multiplication by $t$ and the norm of the
piece, by increasing the power in $Y_0$.

For every piece $P_i$ and either observation $U=W$ or
$U=(D,W)$ we have $[P_i,\mathcal F(U)]\gtrsim_0 0$.
Indeed $H(U)\le H_0+Idr'\log Q\le\mathcal T^2$, so
\eqref{eq:obspositive} applies. Its proof uses
\eqref{eq:fixedpos} on the target and the mixed norm
comparison of Lemma~\ref{res:sraymixed} for the observation.

Write $F_D=\mathcal F(D)$ and $F_W=\mathcal F(W)$.
The path $F_W$ is independent of the observation fixing $F_D$.
Thus \eqref{eq:rayind} gives
\[
 b_v(P_\nu,n_v)
 \ge b_v(P_\nu,\iota_v(tF_D))+t[P_\nu,F_W].
\]
Replacing $D$ by $X_\nu\bmod Q^{r'}$ in the first term
changes it by at most
$2t\|P_\nu\|\sqrt{e_{\rm bin}(\delta)+\delta d r'\log Q}$.
For complementary pieces \eqref{rayineq} gives
$b_v(P_i,n_v)\ge t[P_i,F]$.
Choose the precision so that the accumulated errors are at most
$\epsilon/(4J)$ on each original piece and $\epsilon/(2J)$
on each complementary piece.
\end{proof}

We sum Lemma~\ref{res:slocpiece} over the pieces.
Under $\mu=a_0e^{-s}$ the measure $a_0e^{-s}\dd s$
becomes Lebesgue measure with reversed orientation.
On
each retained interval $\int_{b_j}^{b_je^{\lambda_Q}}\dd\mu
\ge b_j\lambda_Q$.
Thus the quadratic subtraction contributes
at most $\frac12a_0\sum_\tau\int f_{\nu,\tau}(s)^2e^{-s}\dd s$.

For the linear term, cells touching a boundary of the
step function contribute $O_M(a_0N(K+1)\Delta)$ in mass.
On every other cell the relative loss in replacing
$e^\Delta-1$ by $\lambda_Q$ is $O(\Delta+1/N_1)$.
Consequently
\[
 0\le a_0r'D(f_\nu)-
 r'\sum_{\tau,j}\lambda_Q b_j u^{(\nu)}_{\tau,j}
 \ll_M a_0r'N\left(\frac{K+1}{z}+\frac1{N_1}\right)
 \le\frac{\epsilon}{4J}
\]
for large $x$, since $J\ll Ix$. Summing the pieces
therefore gives at least $G_0-\epsilon/2$ by additivity
of $D(f)$. By \eqref{eq:linksup} and Lemma~\ref{res:locflat}
the remaining term is at most
\[
 JA\gamma_{\rm link}+
 2a_0x^4\sqrt I\left(16Id\,x^{-25}+Z_*^{-1}\right)^{1/2}
 \le\epsilon/2 .
\]
This proves the first inequality of \eqref{localQ}.

\subsection{Concentrating the terminal test on one chain}
\label{sec:terminal}\label{part:222}
For a chain $V$ in Section~\ref{part:218}, the digit test
$D_{\sigma_V}(X)$ involves the entire residue modulo $p^{D_*}$.
We first copy its weights to all terminal cells. Averaging
over translations then removes the copies outside $V$.

Fix an occupied cell with terminal index $V$ and put $r=D_*$.
Write $y$ for its indicator array, $Y=y(X)$ and
$\sigma_l=\sigma_V(l)$.
Write $v$ for the array with
entries $\sigma_l/A$ on the retained part of terminal cell
$V$ only.

On the retained part of every other terminal
cell $V'$ put $c_l=\sigma_V(l)/A$, and set $c=0$ elsewhere.
In particular this copies the weights of $V$ even onto
empty chains.
The weights $\sigma_{V'}(l)/A$ will enter
only after \eqref{eq:terminalonly}.

In this subsection the local pairing is
denoted by $b$ to avoid confusion with the array $v$.
Set
\[
 u=v+c,\qquad S=y+\one_{V,\,l<r},\qquad
 D=D_\sigma(X),\qquad n(U)=\iota(AU).
\]
Both terms in $S$ have disjoint supports in the mesh.
We prove for every prescribed $k$
\begin{equation}\label{eq:terminalonly}
 b(Y,\iota D)\le b(Y,n(v(X)))+
       N_1^{-1/2}\|Y\|\|D\|+b_*Z^{-k}.
\end{equation}

\begin{lemma}[Distance for the filled terminal test]
For\label{res:locfill} the occupied cell and the array $u=v+c$ above, at
any fixed precision exponent $k'$ one has
\[
 d(n(u(X)),\iota D)^2\le \|D\|^2/N_1+O(A^2Z^{-k'}).
\]
\end{lemma}
\begin{proof}
Let $S_2=d\log p\sum_{l<r}\sigma_l^2$.
Then
\begin{align*}
 \|D\|^2&\le S_2,\\
 \|A u(X)\|^2&\simeq(1-N_1^{-1})S_2,\\
 b(Au(X),\iota D)&\gtrsim_0(1-N_1^{-1})S_2 .
\end{align*}
In the last two comparisons errors are measured in units
of $A^2$. For the first bound use the nested
partitions modulo $p^{l+1}$. Their successive entropy
increments are at most $d\log p$, even if $p^r\nmid q$.
With $R_l=X\bmod p^l$, formula \eqref{eq:pathsum} gives
\[
 \|D\|^2=\sum_{l<r}H(R_{l+1}\mid R_l)
 \left(\sum_{j=l}^{r-1}(\sigma_j-\sigma_{j+1})\right)^2
 \le d\log p\sum_{l<r}\sigma_l^2 .
\]
For the second bound sum over the $dm_1$ terminal intervals,
whose total logarithmic length is
$dm_1\lambda_p=(1-N_1^{-1})d\log p$.

For the third bound apply Proposition~\ref{res:locdigit}
on each terminal interval with $a(l)=\sigma_l/A$ and
$\alpha_l=\sigma_l$. In Proposition~\ref{res:locstab}
take depth $r$ on this interval alone. The total and maximum
chain depths both equal $r=D_*\le m$, even when the chain
to which the weights are copied was empty. If $\sigma=0$
there is nothing to prove. Otherwise \eqref{chainweights} gives
\[
 \sigma_l-\sigma_{l+1}
 =\sum_{i<h_V}c_i\one_{s_i\le l<s_{i+1}} .
\]
For a positive drop the unique contributing index has $d_i>0$.
If $s_i=0$, use $c_i=b_{j_i}/p$. If $s_i>0$, an earlier
occupied cell has left endpoint at least $p b_{j_i}$.
Thus in both cases
\[
 b_*/\mathcal T\le c_i\le2a_0/p\le b_{J_p-m_1},
 \qquad
 \gamma=\frac{\lambda_p}{A}\sum_{l<r}\sigma_l^2 .
\]

Under addition of the terminal intervals the partial arrays
have depth at most $r$ on each chain and total depth at
most $dm_1r\le Z_*^3$. Thus the disjoint chain comparison
applies at every split. The global pairing of the two
parts is $\simeq0$ by the common input rule and their reduced
pairing is $\lesssim_0 0$. Before the addition errors, the
sum of the main terms after multiplication by $A$ is
\[
 dm_1 A\gamma=(1-N_1^{-1})S_2 .
\]

Apply \eqref{eq:localaddition} with target exponent $k'+2$
and $Z^h$ bounding the number of terminal cells, and use
the realization rule for a sum on a common input.
Equation \eqref{eq:basecmp} now
gives
\[
 d(n(u(X)),\iota D)^2
 \le\|D\|^2-(1-1/N_1)S_2+O(A^2 Z^{-k'})
 \le\|D\|^2/N_1+O(A^2 Z^{-k'})
\]
at any fixed $k'$.
\end{proof}
It remains to remove $c$ in the pairing
with $Y$.

\paragraph{The auxiliary boxes.}
Take $M=\lceil Z^{2k+20}\rceil$ and independent uniform random variables $D_j$ of side $\lfloor q/\Upsilon\rfloor$,
$1\le j\le M$, independent of $X$. In this paragraph
$D_j$ denotes a box, distinct from the flag $D$.
Put
\begin{align*}
 X_j&=X+\widetilde D_j\bmod q,& C_j&=c(X_j),&
 C&=\mathop{\boxplus}_j C_j,\qquad C_0=M^{-1}C,\\
 T&=\mathop{\boxplus}_j y(D_j),&
 P&=v(X)\boxplus\mathop{\boxplus}_j S(D_j),&
 Y_*&=Y\boxplus T .
\end{align*}

For the ordinary primes we have
\[
 m\log Y_{\rm sc}+2r\log p+5\log\Upsilon
       =O(x\log^3 x)=o(\log q).
\]
With $L=\max(Y_{\rm sc}^m,p^{2r})$ this gives
\[
 L\Upsilon^4\le q,\qquad
 L\Upsilon^2\le q/(2\Upsilon)\le\lfloor q/\Upsilon\rfloor,
 \qquad q\Upsilon\le p^{\lceil Z^5\rceil}.
\]
Write $s=\lfloor q/\Upsilon\rfloor$. Since $2r\le m$ and
$\Upsilon\ge Y_0^2$, both $q,s$ satisfy \eqref{eq:linkside}
and the digit conditions at $2r$. Moreover
\[
 H(X,D_1,\ldots,D_M)=d(\log q+M\log s)
 \le d(M+1)\log q\le\mathcal T
\]
on taking the exponent defining $\mathcal T$ larger than
$2k+25$. This choice precedes that of $Y_0$.
Write $n_j=n(P\boxplus C_j)$,
$n'=n(P\boxplus C_0)$, $n_0=n(P)$. All norms divided by
the appropriate scales are bounded by fixed powers of $Z$.

\begin{lemma}[Translation of the filled test]
For\label{res:slocfillmove} each $1\le j\le M$,
\begin{equation}\label{eq:terminalmove}
 b(Y,n(u(X)))+A\|T\|^2\lesssim_0 b(Y_*,n_j).
\end{equation}
\end{lemma}
\begin{proof}
The variable $X_j$ is independent of the whole list $(D_i)_i$.
By Lemma~\ref{res:sloctrans} change $X$ to $X_j$ in $Y_*$
and $P$, retaining the $j$th term on $D_j$.
The required
inclusions of arrays are $y\le y$ and $v\le S$.

The other terms can be grouped away, by independence of
their coordinates.
In the changed expression for $P\boxplus C_j$
combine $v(X_j)$ and $c(X_j)$ to get $u(X_j)$, again
using independence of $(D_i)_i$ and then the common-variable
sum rule.

Apply \eqref{eq:linksup}, \eqref{eq:linkkeep}
and \eqref{eq:linkdrop} with first pair $y(X_j),u(X_j)$.
The first resulting term equals $b(Y,n(u(X)))$ by
equivariance.
The second is at least
$A[T,\boxplus_i S(D_i)]\simeq A\|T\|^2$ by \eqref{rayineq}
and $S=1$ on the support of $y$.

In \eqref{eq:linksup}
we may use $\rho=\mathcal T$ since all exponents in the
norm bounds are fixed before choosing $c$ in
Section~\ref{sec:linknet}.
\end{proof}

\paragraph{The translated list in the residue space.}
We give the details since the $X_j$ need not be independent.
For $0\le w_j\le1$ write $C(w)=\boxplus_j w_jC_j$ with
the same grouping as $C$, and put $v_0=\|c\|_0$.
\begin{lemma}[Pairings of translated sums]
For\label{res:sloctranssum} $w,w'\in[0,1]^M$,
\[
 [C(w),C(w')]\simeq[\overline{C(w)},\overline{C(w')}]
 \simeq v_0^2\sum_j w_jw'_j .
\]
\end{lemma}
\begin{proof}
Lemma~\ref{res:slocpos} for auxiliary residues gives
\begin{equation}\label{eq:translatednorm}
 \|C(w)\|^2\simeq v_0^2\sum_j w_j^2 .
\end{equation}

Take a tuple of independent uniform boxes $W_j$ of
side $q_{\max}$, $0\le j\le M$. Couple its first $2r$
digits to those of $(X,X_1,\ldots,X_M)$. Indeed first couple the residues
of $X,D_1,\ldots,D_M$ to independent uniforms by full
periods. Add the first to each of the others and complete
the digits with fresh independent uniforms.

The residue map $(u,v_1,\ldots,v_M)\mapsto
(u,u+v_1,\ldots,u+v_M)$ is a permutation modulo $p^{2r}$.
For each $j$ the redraws for $X,D_j$ and the wrap of
$X+\widetilde D_j$ have combined probability at most
\[
 d p^{2r}\left(1/q+1/\lfloor q/\Upsilon\rfloor\right)+d/\Upsilon
 \le \tau_{\rm sc}/16
\]
since $p^{2r}/s\le\Upsilon^{-2}$ and $s/q\le\Upsilon^{-1}$.
We use this estimate separately for each $j$.
Let $C^*(w)$ be the corresponding
weighted sum on the $W_j$, $j\ge1$. Then
\begin{equation}\label{eq:transferredC}
 \overline{C(w)}\simeq\overline{C^*(w)} .
\end{equation}
For an individual term this is \eqref{eq:stabres}, since
$c$ has depth $\le r$ on each chain.
To pass to the sum,
first note that $\overline{C^*(w)}$ is within arbitrary
precision of the sum of its reductions.

In detail, Lemma~\ref{res:sloccommon} gives
$w_jc(W_j)\simeq(w_jc)(W_j)$, with $w_jc$ admissible.
Apply Lemma~\ref{res:locind} to these realizations, and
use contraction and homogeneity of reduction to restore
$w_jc(W_j)$. This application requires only independent
boxes, without stability of the list.
For the translated list, no independence of the $X_j$ is
required. In the prescribed grouping, superadditivity gives
\[
 [C(w),C_j]\ge w_j\|C_j\|^2+\sum_{i\ne j}w_i[C_i,C_j].
\]
Each term with $i\ne j$ is bounded below up to the prescribed
error by zero using Lemma~\ref{res:slocpos}. Contraction gives
\[
 [\overline{C(w)},\overline{C_j}]
 \ge[C(w),C_j]\gtrsim_0 w_j v_0^2 .
\]
Pair with the sum of the weighted reductions on the $W_j$,
using individual stability.
The lower bound is
$v_0^2\sum w_j^2$ to the indicated precision.
The two squared norms have this same value by
\eqref{eq:translatednorm} and Lemma~\ref{res:sloccommon}
on the independent boxes, respectively. Reduction preserves
norms, so the squared distance formula proves
\eqref{eq:transferredC}.

For the upper bound on mixed pairings we work on the $W_i$.
Put $U_0=V_0=0$ and
\[
 U_j=\overline{\mathop{\boxplus}_{i\le j}(w_ic)(W_i)},\qquad
 V_j=\overline{\mathop{\boxplus}_{i\le j}(w'_ic)(W_i)}.
\]
The boxes are independent, so we may add the $j$th term last
before reduction. Lemma~\ref{res:locremove} gives
\[
 [U_j,V_{j-1}]\lesssim_0[U_{j-1},V_{j-1}],\qquad
 [U_{j-1},V_j]\lesssim_0[U_{j-1},V_{j-1}].
\]
Indeed the new box is independent of both preceding sums,
which are centered with zero invariant projection.
By contraction,
$d(U_j,U_{j-1})\lesssim_0 w_jv_0$ and
$d(V_j,V_{j-1})\lesssim_0 w'_jv_0$.
The quadrilateral inequality in the residue space yields
\[
 \begin{aligned}
 [U_j,V_j]+[U_{j-1},V_{j-1}]
 &\le [U_j,V_{j-1}]+[U_{j-1},V_j]\\
 &\quad +d(U_j,U_{j-1})d(V_j,V_{j-1}).
 \end{aligned}
\]
Hence $[U_j,V_j]-[U_{j-1},V_{j-1}]\lesssim_0 w_jw'_jv_0^2$.
Sum over $j$ and apply Lemma~\ref{res:sloccommon} and
\eqref{eq:transferredC}. For the reverse bound,
superadditivity and Lemma~\ref{res:slocpos} give
\[
 [\overline{C(w)},\overline{C(w')}]
 \ge [C(w),C(w')]\ge\sum_{i,j}w_iw'_j[C_i,C_j]
 \gtrsim_0 v_0^2\sum_j w_jw'_j .
\]
\end{proof}
In particular, if $P'$ is formed as $P$ with arrays bounded
by $S$ in place of $v,S$, the chain comparison
\eqref{eq:chainshear} gives
\begin{equation}\label{eq:crossC}
 [\overline{P'},\overline{C(w)}]\lesssim_0 0 .
\end{equation}
Use the tuple $W$ with zero first coefficient, then
\eqref{eq:transferredC} from the proof of Lemma~\ref{res:sloctranssum}.
The chain of $S$ is exactly $V$,
with depth $\le 2r$, and $c$ vanishes there.
The global pairing has lower bound zero up to the same
precision. Moreover
\begin{equation}\label{eq:ptmass}
 [\bar P,\bar T]\simeq[P,T]\simeq\|T\|^2
\end{equation}
Indeed for the second list take $0$ on $X$ and $y$ on
each $D_j$. The indicator $y$ occupies a single cell of depth
$\le r$, so Proposition~\ref{res:locstab} applies by the side
bounds above. Since $S=1$ on its support, Lemma~\ref{res:sloccommon},
contraction and \eqref{eq:massupper} give
\[
 M\|y\|_0^2\simeq[P,T]\le[\bar P,\bar T]
 \lesssim_0 M\|y\|_0^2\simeq\|T\|^2 .
\]

\begin{lemma}[Perturbation of a pairing]
For\label{res:locpert} $t\ge1$ and flags $\xi,\alpha,K,L$ with
$d(\xi,\alpha)\le\|K\|$ we have
\begin{equation}\label{eq:perturbcone}
 [\xi,L]\le[K,L]+\frac{\|L\|^2}{2t}
   +t(\|K\|^2-[\xi,K])+[\alpha,L\boxplus tK].
\end{equation}
\end{lemma}
\begin{proof}
For $S=L\boxplus tK$, superadditivity and the Lipschitz
bound give
\begin{align*}
 [\xi,L]+t[\xi,K]-[\alpha,S]
 &\le [\xi,S]-[\alpha,S]\le\|K\|\|S\|\\
 &\le\tfrac t2\|K\|^2+\tfrac1{2t}\|S\|^2
 =t\|K\|^2+[K,L]+\tfrac1{2t}\|L\|^2 .
\end{align*}
\end{proof}
\begin{lemma}[Local bounds for the translated tests]
For\label{res:slocpoint} $1\le j\le M$,
\[
 b(C_j,n_j)\gtrsim_0 A v_0^2,\qquad
 b(C_0,n_j)\lesssim_0 A v_0^2/M,\qquad
 b(T,n')\lesssim_0 A\|T\|^2 .
\]
\end{lemma}
\begin{proof}
Apply Lemma~\ref{res:locpert} in the residue space to the two lines
\[
\begin{array}{c|ccc}
 \xi&\alpha&K&L\\ \hline
 \overline{P\boxplus C_j}&\bar P&\overline{C_j}&\bar C\\
 \overline{P\boxplus C_0}&\overline{C_0}&\bar P&\bar T .
\end{array}
\]
In either line $[\xi,K]\gtrsim_0\|K\|^2$ by contraction and
the global lower bound on the cross term.
In both cases $d(\xi,\alpha)\le\|K\|$ by contraction.
In the first line take $R=(1+t)\overline{C(w)}$ with
$w_j=1$ and $w_i=1/(1+t)$ for $i\ne j$.
By Lemma~\ref{res:sloctranssum},
\[
 \begin{aligned}
 \|L\boxplus tK\|^2&\simeq (M+2t+t^2)v_0^2\simeq\|R\|^2,\\
 [R,L\boxplus tK]&\ge [R,L]+t[R,K]
 \simeq (M+t)v_0^2+t(1+t)v_0^2 .
 \end{aligned}
\]
Thus $L\boxplus tK\simeq R$.

In the second line take $P'$ with arrays $tv/(1+t)$ and
$(y+tS)/(1+t)$, both bounded by $S$. Since the boxes
$X,D_i$ are independent, \eqref{eq:disjointassoc} and
Lemma~\ref{res:sloccommon} give
$T\boxplus tP\simeq(1+t)P'$.
By \eqref{eq:ptmass} and Lemma~\ref{res:locred},
\[
 d\big(\overline{T\boxplus tP},L\boxplus tK\big)^2
 \le 2t\big([\bar T,\bar P]-[T,P]\big)\simeq0 .
\]
This gives $L\boxplus tK\simeq(1+t)\overline{P'}$.

By \eqref{eq:crossC} the last pairing in
\eqref{eq:perturbcone} is $\lesssim_0 0$ in both lines.
For any desired exponent $a>0$, choose $t$ a fixed power
of $Z$ with $\|L\|^2/(2t)\le Z^{-a-1}$ in both lines.
Require errors at most $Z^{-a-1}/(1+t)$ before multiplying
by $t$ or $1+t$. Then
\[
 \begin{aligned}
 [\overline{P\boxplus C_j},\bar C]&\lesssim_0
 [\overline{C_j},\bar C]\simeq v_0^2,\\
 [\overline{P\boxplus C_0},\bar T]&\lesssim_0
 [\bar P,\bar T]\simeq\|T\|^2.
 \end{aligned}
\]
Divide the first line by $M$ and apply \eqref{eq:upperray}
to both lines. The additional errors in units of $A$ are
$2\|C_0\|/A$ and $2\|T\|/A$.
For the lower bound, \eqref{rayineq} gives
\[
 b(C_j,n_j)/A\ge [C_j,P\boxplus C_j]
 \ge [C_j,P]+\|C_j\|^2\gtrsim_0 v_0^2 .
\]
\end{proof}

We give the finite forms of the variance and Jensen inequalities
\cite[Proposition~4.4 and Theorem~6.2]{sturm}, applying the latter
to $-f$ on the closed convex hull.
\begin{lemma}[Variance and concavity at the barycenter]
For\label{res:locvar} $M\ge1$ local points $n_j$ let $n_*$ minimize
$M^{-1}\sum_j d(n,n_j)^2$ in their closed convex hull.
Every continuous concave function $f$ on this hull satisfies
$f(n_*)\ge M^{-1}\sum_j f(n_j)$. For every local point $n'$,
\begin{equation}\label{eq:termvar}
 d(n_*,n')^2+\frac1M\sum_j d(n_*,n_j)^2
 \le\frac1M\sum_j d(n',n_j)^2 .
\end{equation}
\end{lemma}
\begin{proof}
Put $G(n)=M^{-1}\sum_jd(n,n_j)^2$. The midpoint inequality
makes minimizing sequences Cauchy. Projection onto the hull
decreases every distance to $n_j$, so the minimizer is global.
For $0<t<1$, \eqref{cat} gives
\[
 G(n_*)\le G([n_*,n']_t)
 \le (1-t)G(n_*)+tG(n')-t(1-t)d(n_*,n')^2 .
\]
Subtract $G(n_*)$, divide by $t$ and let $t\downarrow0$.

In the product with $\mathbb R$, the barycenter of
$(n_j,f(n_j))$ is $(n_*,M^{-1}\sum_j f(n_j))$. Projection
puts it in the closed convex hypograph of $f$, as required.
\end{proof}
\begin{lemma}[Distance to the mean translated test]
Let\label{res:slocmean} $n_*$ be the barycenter of $n_1,\ldots,n_M$.
For $k\in\Z_{\ge1}$ and $h=Z^{-8k-100}$, with the input precisions
chosen sufficiently small,
\[
 d(n_*,n')\le A\sqrt{6h},\qquad
 d(n_*,n_0)\le A(v_0/\sqrt M+4\sqrt h).
\]
\end{lemma}
\begin{proof}

Put $R^2=(1-1/M)v_0^2$. By nonexpansion and the computed
global pairings,
\[
 d(n',n_j)^2\le A^2 d(C_0,C_j)^2
         \le A^2(R^2+O(Z^{-k'})).
\]
Put $f_j=b(C_j,\cdot)-b(C_0,\cdot)$.
Lemma~\ref{res:slocpoint} and \eqref{eq:localaddition} give
\[
 f_j(n_j)\gtrsim_0 AR^2,\qquad
 \sum_j f_j(n_*)\lesssim_0 0.
\]
For the second inequality use the reduced pairings of disjoint
sublists in the successive sums of $C_j$ and
$|n_*|\le\max_j|n_j|$. The quadrilateral estimate gives
\[
 2A(f_j(n_j)-f_j(n_*))
 \le A^2 d(C_j,C_0)^2+d(n_j,n_*)^2 .
\]
Averaging and using \eqref{eq:termvar}, we get
\[
 A^2(R^2-O(Z^{-k'}))\le \frac1M\sum_j d(n_j,n_*)^2,
 \qquad d(n_*,n')/A\simeq0 .
\]

Since $\|T\|$ grows with the number of boxes, we specify the
errors. Take $k$ a positive integer, put $h=Z^{-8k-100}$,
and impose the bounds
\[
\begin{aligned}
 d(C_0,C_j)^2&\le R^2+h,&
 \|C_0\|^2&\le v_0^2/M+h,\\
 f_j(n_j)&\ge A(R^2-h),&
 \frac1M\sum_j f_j(n_*)&\le Ah .
\end{aligned}
\]
The last bound follows by applying \eqref{eq:localaddition}
with target exponent $8k+100$ for each single addition,
then dividing the sum of the $M-1$ errors by $M$.
Here $C_0=M^{-1}C$ and the pairing is homogeneous
in its first argument. In \eqref{eq:termvar} the upper
bound on the right is $A^2(R^2+h)$, whereas the preceding
quadrilateral estimate gives the lower bound
\[
 \frac1M\sum_j d(n_j,n_*)^2
 \ge 2A^2(R^2-2h)-A^2(R^2+h)=A^2(R^2-5h).
\]
Combining the two estimates gives the first assertion.
For the second use $d(n',n_0)\le A\|C_0\|$.
\end{proof}

Keep $n_*$ and $h$ as in Lemma~\ref{res:slocmean}.
Allow $Ah$ in Lemma~\ref{res:slocfillmove}, the upper
bound for $b(T,n')$ and \eqref{eq:linksub}. Apply
Lemma~\ref{res:locvar} with $f=b(Y_*,\cdot)$ and
Lemma~\ref{res:slocmean} to obtain
\[
 \begin{aligned}
 b(Y,n(u(X)))+A\|T\|^2&\le b(Y_*,n_*)+Ah,\\
 b(T,n_*)&\le A\|T\|^2+Ah+A\|T\|\sqrt{6h}.
 \end{aligned}
\]
Subtract these inequalities in the sense of bounding
$b(Y,n(u(X)))$ from above. The Lipschitz constant of
$b(Y_*,\cdot)-b(T,\cdot)$ is at most $d(Y_*,T)=\|Y\|$
by the quadrilateral inequality. Move this difference to
$n_0$ and use \eqref{eq:linksub}. We obtain
\[
 \frac{b(Y,n(u(X)))-b(Y,n(v(X)))}{A}
 \le 3h+\|T\|\sqrt{6h}+
                \|Y\|(v_0/\sqrt M+4\sqrt h).
\]
Require error $A^2h$ in Lemma~\ref{res:locfill}. Thus
$d(n(u(X)),\iota D)\le\|D\|/\sqrt{N_1}+A\sqrt h$.

The additional error after dividing by $A$ is at most
$\|Y\|\sqrt h$ besides the displayed $N_1^{-1/2}$ term
of \eqref{eq:terminalonly}. Now $\|Y\|,v_0\le Z^2$ and
$\|T\|\le Z^{k+13}$ by independence and
$Z^{2k+20}\le M\le Z^{2k+21}$. Hence
\[
 3h+Z^{k+13}\sqrt{6h}+5Z^2\sqrt h+Z^4 Z^{-k-10}
 \le Z^{-k-1}.
\]
Since $A=b_* Z$, this proves \eqref{eq:terminalonly}.
All accuracies here are fixed powers of $Z$ once $k$ is
given. The precision rule of Section~\ref{sec:localrules}
applies before the choice of the common origin.

\paragraph{Enlarging to the prescribed terminal weights.}
Let $w_b=v+w'$ be the actual array, so $w'$ is on chains
other than $V$. The global pairing of $v(X)$ and $w'(X)$
is $\simeq0$, as is their reduced pairing by the chain
comparison. Consequently
\[
 b(w'(X),n(v(X)))/A\simeq0
\]
by \eqref{eq:upperray} and \eqref{rayineq}. Now
$[Y,w'(X)]\gtrsim_0 0$. Apply \eqref{eq:rayplus} with
$x=Av(X)$ and added flag $Aw'(X)$, then the sum rule on
$X$. This gives $b(Y,n(v(X)))\lesssim_0 b(Y,n(w_b(X)))$.
Together with \eqref{eq:terminalonly} this proves both
of the test comparisons used above.

\subsection{Proof of the digit comparison}\label{sec:alternating}\label{part:223}
We prove the digit estimate used for the occupied cells in
Section~\ref{part:220}, for the prime $Q$ in Section~\ref{part:221}
and for the terminal weights in Section~\ref{sec:terminal}.
Alternating signs in the changes of variables will separate
the first $r$ digits from the remaining coordinates.
\begin{proposition}[Digit comparison]
Fix\label{res:locdigit} $k>0$ and choose the scales and sides as below. Let
$A=b_*Z_*$, $r\le x^2$, with $r=D_*$ or $(p,r)=(Q,r')$.
On one retained interval $(l_0,H]$ of logarithmic length
$\lambda_p=\log(H/l_0)$ in one coordinate take
a weakly decreasing array $0\le a(l)\le1$, zero elsewhere
and for $l\ge\min(r,m)$. Write $a(X)=\mathcal Y(a;q,X)$.
Suppose
\[
 \begin{gathered}
 0\le\alpha_j\le\sigma_j\le A,\qquad
 \sigma_j\ge\sigma_{j+1}\quad(j\ge0),\\
 \alpha_j-\alpha_{j+1}\in\{0\}\cup[b_*/\mathcal T,l_0]\quad(j\ge0),\\
 \sigma_j=0\quad(j\ge r).
 \end{gathered}
\]
For $X$ uniform on the box of side $q$,
\begin{equation}\label{eq:digitlower}
 b_v(a(X),\iota_v D_\sigma(X))\ge\gamma-b_*Z_*^{-k},
 \qquad \gamma=\lambda_p\sum_{j<r}\alpha_j a(j) .
\end{equation}
Use $a(j)=\one_{j<d_i}$ on an ordinary occupied cell and
$a(j)=\sigma_j/A$ on a terminal cell.
\end{proposition}
For $r=0$ the assertion is immediate.
Write $a$ for the
layer array of the given cell and $\mathcal Y(a;q,X)$ for its
realization. Define
\[
 D_\sigma(X)=\mathop{\boxplus}_{j<r}
 (\sigma_j-\sigma_{j+1})\mathcal F(X\bmod p^{j+1}),\qquad
 b(P,T)=b_v(P,\iota_v T).
\]
We use the stability in Section~\ref{sec:digits} for $a$ at $r$
digits, with arbitrarily high fixed precision. Its proof uses a
separate resampling argument.

\paragraph{Uniformity in the prime and in the cell.}
Here $Z=Z_*$ and $\mathcal T=Z^{c+2}$ is the local
parameter of Section~\ref{sec:linknet}. Fix the desired
$k$ in \eqref{eq:digitlower} first. In the following table
$u_0$ bounds the occupied depth on the original box,
$r$ is the precision of the residue, and $m'$ bounds
the depth on the translated boxes.
\[
 \begin{array}{l|ccc|c}
 &u_0&r&m'&\text{positive drops of }\alpha\\ \hline
 \text{occupied ordinary cell}&d_i&D_*&m&[\xi,b_{j_i}]\\
 \text{terminal cell}&D_*&D_*&m&[\xi,2a_0/p]\\
 \text{cell over }Q&u&r'&\max(m,r')&\{b_j\}
 \end{array}
\]
The first line uses the adjusted intercept $C_i-\epsilon_i$,
the second the copied sequence $\sigma_V$, and the third
the arithmetic progression of slope $-b_j$. The upper
endpoints in the last column are at most $l_0$ in the
respective applications. In all three lines $u_0\le r$
and $u_0\le m$. On the original side we require
\[
 Y_{\rm sc}^m Y_0\le q,\qquad d\log q\le\mathcal T,\qquad
 \max(Y_{\rm sc}^{m},p^r)\Upsilon^2\le q,\qquad
 q\Upsilon\le\exp(Z^2)\le q_{\max}.
\]
The third bound is checked below and implies the first.
For the last one use $\log q=x^2+o(1)$,
$\log\Upsilon\le\log p+2\log Y_0=O(\log x)$
and $\log q_{\max}=\lceil Z^5\rceil\log p$.
For a general $a$ take $u_0=\min(r,m)$, or the smaller bound
in the table when available. On this cell take $f=u_0$
and on all other cells take $f=0$. Then $a\le a_f$ and
both the total depth and the maximum depth on a chain are
$u_0\le Z_*^3$. Proposition~\ref{res:locstab} gives
\eqref{eq:stabres} at $u_0$ digits. The side conditions
at $r$ imply those at $u_0\le r$, and
\[
 \Pr(R_{u_0}(X)\ne R_{u_0}(X'))
 \le\Pr(R_r(X)\ne R_r(X'))
\]
by reduction modulo $p^{u_0}$.

For the precision, require each of the finitely many
comparisons below to have error at most $b_*Z^{-k-4}$
after summing over its digit indices. In units of $A$ this
is $Z^{-k-5}$. Fix the required input precisions for the
stability and continuity estimates first, by the rule in
Section~\ref{sec:localrules}, then take $c$ larger than
the resulting exponents and $2k+20,1000$. In particular
\[
 \sqrt{2Z^3/\mathcal T}\le Z^{-k-4}.
\]

For the interpolation below one may impose in addition
\[
 b_*\ge\mathcal T^{c+1000},\qquad
 Y_0\ge(b_*\mathcal T)^{4c+2000}.
\]
These are successive lower bounds on $h$ and on the
prime scale in Section~\ref{arithmetic}. With
$k_0=\lceil\mathcal T^{60}\rceil$ they imply
\[
 \frac{d(r+1)}{Y_0}+\frac{d(k_0+p+2)}{\Upsilon}
 =o(\mathcal T^{-4c-36})=o(\tau_{\rm sc})
\]
uniformly for $p=Q$ and $k_{\rm cut}<p\le q_0^2$,
where $k_{\rm cut}$ denotes the prime cutoff in
\eqref{finiteB}.
The two contributions bound, up to field
constants, redraws on the boxes and wraps in the moving
pair.

For the latter all shifts of the first box have
size at most $(k_0+p+2)$ times the side of the second,
and the side ratio is $p\Upsilon$.
One boundary strip
suffices for all the nodes.
The auxiliary prime used to
compare norms may depend on the insertion.
The scale
and the error bounds are common to all the insertions.

\paragraph{The change of variables.}
Use $\Upsilon=p^\upsilon$ as in Section~\ref{sec:digits}.
Take $\Omega=p^r w=p^r\lceil q/p^r\rceil$,
$m'=\max(m,r)$, and let
\[
L=p^r\left\lceil\max\{\Omega\Upsilon/p^r,
                Y_{\rm sc}^{m'}\Upsilon^2\}\right\rceil,\qquad
 h=\left\lceil\log(L\Upsilon/\Omega)/\log p\right\rceil .
\]
Thus
\[
 q\le\Omega\le q+p^r,\qquad
 N_j=\Omega p^{h+(r-j)(\upsilon+1)}\quad(0\le j\le r),\qquad
 \Omega\Upsilon\le L,\quad L\Upsilon\le N_r .
\]
To check the sizes of the boxes, first observe that
$\max(Y_{\rm sc}^m,p^r)\Upsilon^2\le q$ by the estimate
after \eqref{eq:lowergrid}. At $Q$ the precise inequality is
\[
 Q^{r'}\Upsilon^2\le
 \frac{q}{q_0^N Y_0^3}Q^2Y_0^4
 =q\,\frac{Q^2Y_0}{q_0^N}\le q,
\]
since $2\log Q+\log Y_0=O_M(\log x)=o(N\log q_0)$.
For the assertion at $q,\Omega$ the two lower bounds on
the side have different origins.
The array $a$ uses at
most $m$ layers, whereas the comparison of its reduction
keeps $r$ digits.

Thus for $p=Q$ the required lower bound
is $\Upsilon^2\max(Y_{\rm sc}^{m},Q^{r'})$, even if
$Y_{\rm sc}^{r'}>q$.
The translated tests below can have
up to $r$ occupied layers.
At $L$ and all $N_j$ we allow $m'$ layers. In fact put
$L_0=\max\{\Omega\Upsilon,p^rY_{\rm sc}^{m'}\Upsilon^2\}$.
Rounding first to a multiple of $p^r$ and then to a power
of $p$ times $\Omega$ gives
\[
 L_0\le L<L_0+p^r\le2L_0,\qquad
 L\Upsilon\le N_r<pL\Upsilon,\qquad
 N_j=N_r(p\Upsilon)^{r-j}.
\]
In particular $p^r\mid L$ and $p^r\mid N_j$.
The product in $L_0$ allows full periods of length $p^r P^{m'}$
for any auxiliary prime $P\le Y_{\rm sc}$, with a discarded
fraction at most $\Upsilon^{-2}$ per coordinate.
Since $\Omega\le 2q$, $r,m'\le x^2$ and
$\log Y_{\rm sc},\log\Upsilon,\log p=O_M(\log x)$
for fixed scale exponents,
\[
 \log(N_0\Upsilon)
 \le\log(2L_0)+(r+1)\log p+(r+2)\log\Upsilon
 \ll_M x^2\log x=o(Z_*^2).
\]
Thus $N_0\Upsilon\le q_{\max}$ and
$d(r+1)\log N_0\le\mathcal T$. Also
$\Omega\Upsilon\le2\exp(Z_*^2)$.
Realizations at depth $m$ agree
with those extended by zeros to depth $m'$ by the choice
on individual rectangles in Section~\ref{sec:linknet}.

Denote the original variable by $X^{(q)}$. Take $X$ uniform
at side $\Omega$. In each coordinate retain its representative
if it is $<q$ and otherwise draw afresh uniformly at side $q$,
independently across coordinates. Each value at side $q$
has probability $1/\Omega+(\Omega-q)/(\Omega q)=1/q$ and
\[
 \Pr(\widetilde X\ne\widetilde X^{(q)})
 \le d(\Omega-q)/\Omega\le d/\Upsilon^2=:\delta_{\rm box}.
\]
Put $P=\mathcal Y(a;\Omega,X)$. Both sides satisfy
\eqref{eq:linkside} at depth $m$. The continuity argument
of Section~\ref{sec:digits} applies since
$\delta_{\rm box}+2d/Y_0\le\tau_{\rm sc}$ after the two
replacements by full periods at an auxiliary prime.
Thus $d(P,a(X^{(q)}))\le Z_*^{-k-6}$ on fixing the precision
in advance. For $i\le r$ the two residues modulo $p^i$ disagree
with probability at most $\delta_{\rm box}$ and each takes
at most $p^{di}$ values.
By \eqref{eq:obsdist} and $\sum_{j<r}(\sigma_j-\sigma_{j+1})=\sigma_0$,
\[
 d(D_\sigma(X),D_\sigma(X^{(q)}))
\le 2A\sqrt{e_{\rm bin}(\delta_{\rm box})+\delta_{\rm box}dr\log p}.
\]
Both observation norms are at most $A\sqrt{dr\log p}$.
Since $\|P\|\le\sqrt{2d\mathcal T}$ by \eqref{eq:linktarget}
and \eqref{eq:digitpair}, Lemma~\ref{res:raylip} bounds the
change of pairing, divided by $b_*$, by
\[
 Z_*\sqrt{dr\log p}\, Z_*^{-k-6}
 +2Z_*\sqrt{2d\mathcal T}
 \sqrt{e_{\rm bin}(\delta_{\rm box})+\delta_{\rm box}dr\log p}
 \le Z_*^{-k-1}.
\]
Here $dr\log p\le Z_*^3$, $\Upsilon\ge Y_0^2$ and
$e_{\rm bin}(u)\le u\log(e/u)$ for $0<u<1$.

Take independent uniform box observations $V,A_1,\ldots,A_r$
of sides $N_0/\Omega,N_1,\ldots,N_r$, independent of $X$.
In each coordinate let $a_0=\Omega\widetilde V$,
$a_j=\widetilde A_j$ for $j\ge1$ and $T_0=\widetilde X$.
Put $\epsilon_j=(-1)^j$ for $0\le j\le r$. For $j<r$ define
\begin{align*}
 X_j&=a_j+\epsilon_j T_j\bmod N_j,\qquad
 \delta_j=(a_j+\epsilon_j T_j)\bmod p,\\
 T_{j+1}&=\frac{T_j-\epsilon_j(\delta_j-(a_j\bmod p))}{p},\\
 X'_j&=X_j+p\widetilde X_{j+1}\bmod N_j,\qquad
 H_j=\lfloor a_j/p\rfloor+a_{j+1}\bmod(N_j/p).
\end{align*}
Use the same formula for $X_r$. Remainders in the recursion
are least nonnegative ones. Since
$\delta_j-(a_j\bmod p)\equiv\epsilon_jT_j\pmod p$,
the new quotient is integral and, coordinatewise,
\[
 |T_{j+1}|\le(\Omega+p-1)/p\le\Omega .
\]
The initial coordinate has representative
$\Omega\widetilde V+\widetilde X<N_0$, so Euclidean division
recovers $(V,X)$. Inductively $T_j$ is known before
recovering $a_j$ from $X_j$ by translation for $j\ge1$.
Hence $(X_0,\ldots,X_r)$ is jointly uniform. For every $l$
the change to $(X'_0,\ldots,X'_{l-1},X_l,\ldots,X_r)$
is a bijection, with inverse given successively by
$X_j=X'_j-p\widetilde X_{j+1}\bmod N_j$ for $j=l-1,\ldots,0$.

The reason for alternating the signs is the exact identity
\[
 a_j+\epsilon_j T_j+p(a_{j+1}+\epsilon_{j+1}T_{j+1})
 =\delta_j+p(\lfloor a_j/p\rfloor+a_{j+1}).
\]
Write $w_j$ for the integral quotient in
$a_j+\epsilon_jT_j=\widetilde X_j+N_jw_j$.
Since $p\mid N_j$, the correction at the second coordinate
is the only one that survives:
\[
 \widetilde X'_j=\delta_j+
 p\left((H_j-N_{j+1}w_{j+1})\bmod(N_j/p)\right).
\]
Thus the low digit is always $\delta_j$. Conditionally on
$X,V,A_1,\ldots,A_j$, the translation of $a_{j+1}$ is
fixed and its coordinates have absolute value at most
$\Omega$. In each coordinate a nonzero quotient requires
$a_{j+1}$ to lie within $\Omega$ of an endpoint. Therefore
\[
 \Pr\big(\lfloor\widetilde X'_j/p\rfloor\ne H_j\big)
 \le\Pr(w_{j+1}\ne0)\le 2d\Omega/N_{j+1}.
\]
For fixed $V,(A_j)$, the observations
$(\delta_0,\ldots,\delta_j)$ and $X\bmod p^{j+1}$ determine each
other. In one direction divide the recursion successively modulo
decreasing powers of $p$. In the other use
\[
 \widetilde X\equiv\sum_{l=0}^j p^l\epsilon_l
       (\delta_l-(a_l\bmod p))\pmod {p^{j+1}} .
\]
In particular, conditionally on $(V,A_1,\ldots,A_r)$,
the $r$ digits are independent uniform vectors. Indeed
$p^r\mid\Omega$, so each residue vector of $X$ modulo $p^r$
has probability $p^{-dr}$, and the preceding two maps
are inverse bijections on the $p^{dr}$ possibilities.

\begin{lemma}[Recovery of the higher digits]
With\label{res:lochigh} the sides and independent uniform inputs in the preceding
change of variables, the following map is bijective.
\begin{equation}\label{eq:highbij}
 (V,A_1,\ldots,A_r)\ \longleftrightarrow\
 (H_0,\ldots,H_{r-1},C),\qquad C=\lfloor a_r/w\rfloor .
\end{equation}
\end{lemma}
\begin{proof}
For an explicit inverse compute
\[
 u_0=0,\qquad
 u_{j+1}=(H_j-\lfloor u_j/p\rfloor)\bmod(\Omega/p^{j+1})
                       \qquad(0\le j<r).
\]
Since $u_0=a_0\bmod\Omega=0$, the induction step is
\[
 u_j\equiv a_j\pmod{\Omega/p^j}
 \ \Longrightarrow\
 u_{j+1}\equiv H_j-\lfloor a_j/p\rfloor
 \equiv a_{j+1}\pmod{\Omega/p^{j+1}} .
\]
Here $p\mid\Omega/p^j$ and $\Omega/p^{j+1}\mid N_j/p$
for $j<r$. In particular, writing
$a_j=u_j+b\Omega/p^j$ gives
$\lfloor a_j/p\rfloor=\lfloor u_j/p\rfloor+b\Omega/p^{j+1}$.
Since $\Omega/p^r=w$, recover the representatives by
\[
 a_r=wC+u_r,\qquad
 a_j=p\big((H_j-a_{j+1})\bmod(N_j/p)\big)+(u_j\bmod p)
                          \qquad(j=r-1,\ldots,0).
\]
Finally $V=a_0/\Omega$. For every $w\ge1$ the two sides
have equal cardinality, since in each coordinate
\[
 (N_0/\Omega)\prod_{j=1}^r N_j
 =p^{r+h}\prod_{j=0}^{r-1}(N_j/p).
\]

In particular $C$ of side $p^{r+h}$ and the $H_j$ are jointly
uniform.
\end{proof}

\paragraph{Moving the layer tests.}
Write $B=\mathcal Y(a;N_0,X_0)$ and $P=\mathcal Y(a;\Omega,X)$.
For a tuple of observations $R=(R_j)_{j<r}$ of sides $n_j$ put
\[
 U(R)=A\mathop{\boxplus}_{j<r}\mathcal Y(e_j;n_j,R_j),
 \qquad V_\sigma(R)=\mathop{\boxplus}_{j<r}\sigma_j\mathcal F(R_j).
\]
Here $e_j$ is zero off the given coordinate and retained interval
and has value $\alpha_{l+j}/A$ on digit $l$ there. In this paragraph
write $X_\bullet=(X_j)_{j<r}$ and $X'_\bullet=(X'_j)_{j<r}$.
Let $E_0=\mathcal Y(e_0;N_0,X_0)$. The remaining entries
of $U(X_\bullet)$ are supported on independent blocks,
so \eqref{eq:disjointmetric} and polarization give
$[B,U(X_\bullet)]=A[B,E_0]$. Use depth $m'$ for both
arrays, extending $a$ by zeros. At an auxiliary prime outside
the three exceptional sets for $B,E_0,B\boxplus E_0$
in Proposition~\ref{res:arrayreduce}, take the same uniform
residue tuple for both occurrences of $X_0$. By the pairing
estimate preceding \eqref{eq:obspositive} and \eqref{eq:digitpair},
\[
 \left|[B,E_0]-\sum_{l<r}
 \int_{l_0}^H a(l)\frac{\alpha_l}{A}\,\frac{\dd\mu}{\mu}\right|
 \ll (1+\sqrt{d\mathcal T})e_{\rm sc}.
\]
Indeed $\|B\|,\|E_0\|\le\sqrt{2d\mathcal T}$ by
\eqref{eq:linktarget}. The integral sum is $\gamma/A$.
Since $A=b_*Z_*$ and $e_{\rm sc}=\mathcal T^{-c-8}$,
\eqref{rayineq} gives
\[
 b(B,U(X_\bullet))\ge A[B,E_0]\ge\gamma-b_*Z_*^{-k-4}.
\]
On replacing $X_j$ by $X'_j$ in order,
the calculation below bounds the change of the local test at
each step by $b_*/\mathcal T$. Thus the total pairing loss is
at most
\[
 \|B\|rb_*/\mathcal T\le b_*\sqrt{2Z_*^3/\mathcal T}
\]
by $\|B\|^2\le2d\mathcal T$, $d,r\le Z_*$.
We take $\mathcal T$ large enough that this is at most
$b_*Z_*^{-k-4}$. This proves the estimate at $U(X'_\bullet)$.

\paragraph{A weighted change by a multiple of $p$.}
We adapt the interpolation of Section~\ref{part:230} to the
change $X_j\mapsto X'_j$. In this calculation write $m$ for
$m'$, the common bound on the depths.
Write $\beta=b_*$, $T=\mathcal T$, $k_0=\lceil T^{60}\rceil$,
and $(l,H]$ for the interval. The actual functions on
$X_j,X_{j+1}$ in the moving plane are
\[
 f_i=\alpha_{i+j}\one_{(l,H]},\qquad
 g_i=\alpha_{i+j+1}\one_{(l,H]} .
\]
They interlace, since $f_i\ge g_i=f_{i+1}$, and
$d_i=f_i-g_i$ on the interval is either zero or lies in
$[\beta/T,l]$. At $j=r-1$ the second function is identically
zero since $\alpha_{i+r}\le\sigma_{i+r}=0$. Thus no
additional nonzero layer is needed on $X_r$. Keep all the
already translated and all the untouched entries as constant data.

Before the change the independent tuple is
\[
 (X'_0,\ldots,X'_{j-1},X_j,X_{j+1},\ldots,X_r)
\]
by the triangular bijection. Since $N_j/N_{j+1}=p\Upsilon$,
translation of $X_j$ by $a\widetilde X_{j+1}$ wraps in some
coordinate with probability at most $d|a|/(p\Upsilon)$.
This applies to $0,p$, the small representatives and each
negative interpolation node.

Here are the changes to the norm and loss calculations.
Use for $Z_2$ the sum of the squared function norms in
actual units. In the notation of \eqref{eq:exinsert}
replace $\beta m$ for each block mass by its actual
function integral and put
\[
 D_1=\sum_i\int_l^H d_i(y)\,\dd y,\qquad
 J(t)=\sum_i\int_l^H \min(t,y)d_i(y)\,\frac{\dd y}y .
\]
Here is the calculation for these weights. Set
\[
 M_X=\sum_i\int_l^H f_i\,\frac{\dd y}y,\qquad
 M_Y=\sum_i\int_l^H g_i\,\frac{\dd y}y
\]
and denote by $M_B$ the mass of all remaining entries,
in the same units.

Thus $M_X-M_Y=\int_l^H\sum_i d_i\,\dd y/y$.
For $d_i>0$ the two weights of the separated digit at
evaluation are $k_0 f_i-y$ and $k_0 g_i+y$. Indeed
$k_0d_i/y-2>0$ since $H\le\beta Z$ and
$k_0\beta/T>2\beta Z$. For $d_i=0$ there is no change
from the constant pair. The change in the sum of squares is
\[
 \one_{d_i>0}(-2k_0 y d_i+2y^2).
\]
After integration, \eqref{eq:gradednorm} and
\eqref{eq:planeplus} give the upper bound
$k_0^2Z_2-2k_0 D_1+mH^2$ for the squared norm on the
ideal data, since
\[
 \sum_{i<m}\int_l^H 2y^2\one_{d_i>0}\,\frac{\dd y}{y}
 \le m(H^2-l^2).
\]

For the reverse bound use the simultaneous test on
page~\pageref{par:test} with both moving functions in
actual units. At each ordinary node $\rho_i=d_i\le y$
is allowed in \eqref{eq:singlecell}, because
$f_i\ge g_i=f_{i+1}$. Before subtracting the degree bound,
the contribution on the moving plane is bounded below,
up to the subdivision and direction errors, by
\[
 (f+g,g)_P+(f,f-g)_P=(f,f)_P+(g,g)_P .
\]
The degree bound is $(y,f-g)_P=D_1$.

At a new node
use the second case of \eqref{eq:singlecell} with
$\rho_i=\min(t,y)$ on $(l,H]$. Insert $t$ times the
full partition of the second box at infinity, or
of the translated first box together with the remaining
boxes at a finite point. The observed direction has input
$t$ through all $m$ digits, including the last, while the
other has input zero. Thus the plane contributes
$tM_Y+J(t)$ in both cases. The other conjugates and quotients
are independent of the plane. Their full partitions give
nonnegative contributions against the plane test by
\eqref{eq:jetincrement}, \eqref{eq:constanttest} and
\eqref{eq:resind}. The constant test on the remaining boxes
contributes zero at infinity and $tM_B$ at the finite point
by \eqref{eq:digitpair}. The respective lower bounds, up to
the same errors, are therefore
\[
 tM_Y+J(t),\qquad t(M_Y+M_B)+J(t).
\]

At the endpoints,
\[
 J(l)=l(M_X-M_Y),\qquad J(H)=D_1.
\]
Thus the finite insertion at $t=l$ contributes $l(M_X+M_B)$
and the insertion at infinity at $t=H$ contributes $HM_Y+D_1$.

To check the errors, $Z^{10}\le T$, $r,m\le Z$, the
functions are bounded by $\beta Z$ and both the total entropy
of the boxes and that of the residue tuple are at most $T$.
For the former use $d(r+1)\log N_0\le T$ by the estimate
above for $N_0\Upsilon$.

For the latter, count at most
$d(r+1)m$ digits of entropy $\log P\le\log Y_{\rm sc}$ each.
Thus $Z_2\le \beta^2 Z^2 T$, and the bound
on the squared norm of each insertion is $\beta^2 Z^2T$.
After division by $\beta Z$ all entries are at most
one.

By \eqref{eq:budgettail}, for a standard normal
$G'$ the squared excess of the ideal datum before
division at radius $\beta T^4$ is at most
\[
 (\beta Z)^2 T\,\mathbb E (|G'|-T^{7/2}/Z)_+^2
       \le\beta^2 T^{-500}.
\]
As in \eqref{eq:ordinputs} the same clipping therefore
works for the approximants.
For $K\ge T^{300}$ auxiliary directions, $0\le\rho_i,d_i\le y$
on $(l,H]$, so
\[
 4m(\rho,f-g)_P/K\le 2m^2H^2/K
 \le 2\beta^2Z^4 T^{-300}=O(\beta^2 T^{-290}).
\]
Choose the subdivision to have at most this order of error.

These errors remain $o(\beta^2)$ even after multiplication
by $k_0^2$. For each ordinary node take a centered rational
approximation to the list divided by $A$ as in the proof
of \eqref{eq:linktarget}. After multiplication by $A$ denote
it by $y_i$ and the ideal residue datum by $B_{c_i}$.
At every good prime $P$,
\[
 d(\bar y_{i,P},B_{c_i})\le 2A e_{\rm sc}.
\]
Choose one such prime to estimate the tail. For clipping
$C_b$ at $b=\beta T^4$, preservation of the weight law
and contraction give
\[
 d(y_i,C_b y_i)\le 4A e_{\rm sc}+\beta T^{-250}.
\]
Center the clipped datum and round it on the unit grid
by \eqref{rounding}. As in \eqref{eq:ordinputs} these
operations do not increase height. Thus the final $z_i$
has radius $\le2\beta T^4$ and, for every compatible
coupling outside weight $e_{\rm sc}$,
\[
 d(\bar z_{i,P},B_{c_i})
 \le 6A e_{\rm sc}+\beta T^{-250}+2\le AT^{-190}.
\]
Here $c>1000$ and $\beta\ge T^{c+1000}$.

In these formulas $c_i=-i$ for $1\le i\le k_0$. Write $X^{(a)}$ for
$X_j+a\widetilde X_{j+1}\bmod N_j$ and $\mathcal B$ for
the tuple of all boxes other than the moving pair. Put
\[
 F_1=\mathcal F(X_{j+1}),\qquad
 F_{2,s}=\mathcal F(X^{(s)},\mathcal B)\quad(0\le s<p).
\]
At $c_i$ replace $X_j$ by $X^{(c_i)}$, keeping the other
boxes fixed. Denote the clipped and rounded data by $z_i$
and their interpolant by $W$.
At infinity and at $s$ use integral approximations
$z_\infty,z_s$ to $HF_1,lF_{2,s}$ respectively, with
error at most three and radius at most
$R_{\rm ins}=\lceil\beta^2T^6\rceil$.
Indeed their variances before rounding are at most
$\beta^2Z^2T$, so the clipping error in \eqref{eq:gaussianround}
is at most $\sqrt3\,\beta^2Z^2T/(R_{\rm ins}-2)$ when two units are left for rounding.
Write $W_a$ for the interpolant with $(a,z_a)$ added.
Write $W_\varnothing=W$ and put
\[
 E_0=\beta^2 T^{30},\quad R=k_0^2Z_2-2k_0D_1,\qquad
 C_\varnothing=0,\quad C_\infty=HM_Y+D_1,\quad
 C_s=l(M_X+M_B).
\]
Construct the test on page~\pageref{par:test} for
$(f,g)/(\beta Z)$, multiply it by $\beta Z$ and add the
constant tests on the remaining independent coordinates.
Call the result $\chi$. Keep the data and $\rho$ in their
original units. By \eqref{eq:phiplus} for the full list
of ideal data,
\[
 \|\chi\|\le\sqrt{Z_2}+\beta T^{-240},\qquad
 \Phi_a(\chi)\ge k_0Z_2-D_1+C_a
               -O((k_0+1)\beta^2T^{-240}),
\]
where $\Phi_a$ is the functional for the indicated list.
Indeed the degree is deducted once for the entire test.
After dilation by $k_0$ the errors in the variational
expression are bounded by a constant times
\[
 k_0(k_0+1)\beta^2 T^{-240}+
 k_0^2\beta T^{-240}(2\sqrt{Z_2}+\beta T^{-240})
 =o(E_0)
\]
since $\sqrt{Z_2}\le\beta Z\sqrt T$ and $k_0\le 2T^{60}$.
Thus
\[
 2k_0\Phi_a(\chi)-k_0^2\|\chi\|^2\ge R+2k_0C_a-O(E_0).
\]

For each list choose an auxiliary prime as in the proof of
\eqref{eq:exnorm}. At a finite insertion start with the
independent tuple $(X^{(s)},X_{j+1},\mathcal B)$.
In each scalar coordinate of side $N$ write $N=uP^m+v$,
$0\le v<P^m$. Keep the quotient and remainder modulo $P^m$
on the first $uP^m$ values. On the last $v$ values redraw
an independent uniform pair in the same ranges. This gives
a product of uniform quotients and residues even on the
redrawn part. Apply the splitting isomorphism to the residues.
If $E_s,E_1$ are the two moving residue vectors,
use $E=E_s-sE_1$ for the original first vector. The shear
preserves joint uniformity. At $c_i$ the first vector is
$E_s+(c_i-s)E_1$. In the original boxes the corresponding
translation is also by $c_i-s$ modulo $N_j$. A redraw
or a wrap in this translation has probability at most
\[
 d(r+1)/Y_0+d(k_0+p)/(p\Upsilon)\le\tau_{\rm sc}.
\]
The quotient in the approximation to $F_{2,s}$ belongs
to $X^{(s)}$, before the subtraction. At infinity use the
original tuple. Outside the redraw event the observed boxes
and their quotient and residue data determine one another.
By
\eqref{eq:obsdist}, with $\delta=d(r+1)/Y_0$, the resulting
distance error for the full observation is at most
$2\sqrt{e_{\rm bin}(\delta)+2T\delta}\le T^{-300}$,
since the logarithms of both alphabet sizes are at most
$2T$. Thus the insertion error is at most $3+HT^{-300}$.
All the integral data have heights bounded by fixed powers
of $\beta,T,G_0$. Their total radius is at most
$2k_0\beta T^4+R_{\rm ins}$, and the points have representatives
of size $\le k_0+p+1$. The reductions remain distinct since
$P>k_0+p+1$. Choose a finite evaluation point off the nodes,
for instance $p+1$. Increasing the exponent of $\Lambda$ in
advance, \eqref{eq:allpoints} excludes weight at most $1/10$
for error one. Together with the ordinary approximations
this excludes weight at most $1/10+k_0T^{-190}$. The prime
may depend on the insertion. At such a prime there are also
at least $\lceil T^{300}\rceil$ directions outside the nodes
and the evaluation point.

Contraction therefore bounds the difference of the two
interpolant norms by
\[
 1+k_0AT^{-190}+3+HT^{-300}
  \le 3+(k_0+1)AT^{-190}=: \delta
\]
since $H\le A$ and $\beta\ge T^{c+1000}$.
Since the ideal norm is $\le(k_0+1)\beta Z\sqrt T$,
\[
 \delta\bigl(2(k_0+1)\beta Z\sqrt T+\delta\bigr)=o(\beta^2).
\]
The variational lower bound and the upper bound for the
ordinary data now give
\[
 \|W_a\|^2\ge R+2k_0 C_a-O(E_0),\qquad
 \|W\|^2\le R+mH^2+O(E_0).
\]
By \eqref{variational} and the local upper bound,
\[
 D(W)\le\tfrac12\bigl((\textstyle\sum_i\|z_i\|)^2-\|W\|^2\bigr)
 \le k_0D_1+O(E_0),
\]
Indeed with $S=\sum_i\|z_i\|$ we have
$D(W)\le S\|W\|-\|W\|^2\le(S^2-\|W\|^2)/2$.
Also $\|z_i\|\le\sqrt{Z_2}+AT^{-190}$, so
$S^2\le k_0^2Z_2+o(E_0)$.
For a nonempty insertion write $\Phi$ for the original
functional. By \eqref{variational},
\[
 \|W_a\|^2=\Phi(W_a)+\ell_a(z_a,W_a)
 \le [W,W_a]+\ell_a(z_a,W_a).
\]
Substitute $2[W,W_a]=\|W\|^2+\|W_a\|^2-d(W,W_a)^2$.
Since $d(W,W_a)\le\|z_a\|$, \eqref{eq:jetmixed}
with the other datum zero gives
\[
 \tfrac12(\|W_a\|^2-\|W\|^2)\le\ell_a(z_a,W_a)
 \le\ell_a(z_a,W)+\|z_a\|^2.
\]
Since $mH^2+\|z_a\|^2\ll E_0$, we obtain
\begin{align*}
 \|W\|^2&=k_0^2Z_2-2k_0D_1+O(E_0),&
 D(W)&\le k_0D_1+O(E_0),\\
 \ell_\infty(z_\infty,W)-D(W)&\ge k_0HM_Y-O(E_0),&
 \ell_s(z_s,W)&\ge k_0l(M_X+M_B)-O(E_0).
\end{align*}
Here $z_\infty,z_s$ are the two rounded insertions and
$s=0,\ldots,p-1$ is a rational lift.
Let $H_s$ be the saturated evaluation at $s$ and $F_1,F_{2,s}$
the full partitions at infinity and at $s$, respectively.
Bars now denote reduction at $p$.
For $q'$ at least twice the insertion radii,
\eqref{eq:ordlocal} and \eqref{eq:ordinfty} give
\begin{align*}
 H[H_s,\bar F_1]&\ge k_0HM_Y+\sum_v O_v(q')-O(E_0),\\
 l[H_s,\bar F_{2,s}]&\ge k_0l(M_X+M_B)-O_s(q')-O(E_0).
\end{align*}
Rounding contributes at most $3\|W\|\ll E_0$.

The two observations are independent and inverse translation
recovers the whole tuple. Thus
$\bar F_1\boxplus\bar F_{2,s}=\overline{T^+}$.
For the opposite $T^-$ of $T^+$ before reduction we obtain
\[
 H\bigl([H_s,\bar F_1]+[H_s,\bar F_{2,s}]\bigr)
 \le-H[H_s,\overline{T^-}]
 \le k_0H(M_X+M_Y+M_B)+O(E_0).
\]
The first inequality follows by superadditivity twice.
For the second, \eqref{eq:ordconstant} gives
$[H_s,\overline{T^-}]\ge\sum_i[z_i,T^-]$. As in
\eqref{eq:ordopp}, apply the distance comparison after
Lemma~\ref{res:sitsum} to $z_i$ and a rounded approximation
to $T^-$. More explicitly, choose $G$ bounding the heights
and radii of the $z_i$ and exceeding $\beta T^{100}$.
Use mesh $G^{-1}$ and radius $G^2$ for the negative path,
whose variance is $\le T$. Its approximation error is
$\le 2/G$ by \eqref{eq:gaussianround}. With size $G^3$,
precision $G^{-1}$ and $\Lambda\ge G^{30}$, the distance
between $z_i$ and $T^-$ decreases by at most $5/G$ at a
good auxiliary prime $P$. This prime need only be good
for the given $i$. Since the two norms are preserved,
\[
 [z_i,T^-]\ge [\bar z_{i,P},\overline{T^-}_P]
                   -5(\|z_i\|+\sqrt T)/G
 \ge -(M_X+M_Y+M_B)-AT^{-190}\sqrt T-O(1)
\]
by \eqref{eq:fixedpos}. The errors multiplied by $k_0H$
are $O(E_0)$.
Multiplying the second lower bound by $H/l$ and adding gives
\[
 \sum_{v\in\mathbb F_p}O_v(q')
       \le (H/l)O_s(q')+O((1+H/l)E_0).
\]

Taking $s$ of minimum loss and using $H/l\le e^{1/50}$,
$p\ge5$, gives
\[
 (1-e^{1/50}/p)\sum_{v\in\mathbb F_p}O_v(q')\ll E_0 .
\]
For any shorter jet first apply this bound at length
$\max(q',2R_{\rm ins})$ and then use monotonicity. Thus
$O_0(q')\ll E_0$ for every integer $q'\ge1$.
The only lower bound on
positive differences used here was $\beta/T$ for
the adjusted function, which explains the subtraction
of $\epsilon_i$.

For the required distance between local points, use
\eqref{eq:ordaverage} and \eqref{eq:ordmove} with the two
lifts $0,p$, $R_0=\lceil2\beta T^4\rceil$ and
$q'=\lceil\beta/T^{14}\rceil$.
These proofs apply to
the shifted lattice by purity and integral functoriality
in Section~\ref{sec:raybase}.

The valuation of a rational integer is unchanged since $p$
is unramified. Use depth $2R_0$ in \eqref{eq:ordaverage}.
Some $s=pi$ with $0\le i<q'$ satisfies
\[
 I_s\le4k_0R_0q'+2R_0 O_0(q')/q'.
\]
Set $n_a=\iota_v\big((W(a)/k_0)^\circ\big)$, with the circle
denoting centering. Both $0,p$ lie off the negative nodes.
Apply \eqref{eq:ordmove} twice with the same $s$ to obtain
\[
 \begin{aligned}
 d(n_0,n_p)^2
 &\le16R_0+8 I_s/k_0
 \ll R_0+q'R_0+\frac{R_0\beta^2T^{30}}{k_0q'}\\
 &\ll\beta T^4+\beta^2T^{-10}+\beta^2T^{-12}
 \ll\beta^2 T^{-10}.
 \end{aligned}
\]
For the comparison \eqref{eq:exreturn} we have
\[
 \sum_{i=0}^{m-1}d_i(y)=(\alpha_j-\alpha_{j+m})\one_{(l,H]}(y),
 \qquad 0\le D_1\le A(H-l)\le\beta^2 Z^2 .
\]
Apply the return argument separately at $a=0,p$, not at
the averaging point. Write $U_a$ for the original sum in
actual units with first box $X^{(a)}$, and $B_a$ for its
ideal residue target. Couple $X^{(a)}$ first, using
$E=E_a-aE_1$ as for the finite insertion. Choose the
auxiliary directions away from $\bar a$ and the ordinary
nodes. Increasing the bounds for $G$ and $\Lambda$ as in
\eqref{eq:exreturn}, we may use one prime good for the
ordinary inputs, the realization of $U_a$, evaluation and
the distance comparison. Indeed the integral approximation
bounds above are polynomial, and \eqref{eq:bandheight} at
$a$ uses only linear forms $X-(c_i-a)$ of height
$\le k_0+p+1$. For $x_a=W(a)/(k_0\beta)$ the bounds of
\eqref{eq:exreturn} then give
\[
 \begin{aligned}
 d(x_a,U_a/\beta)&\le
 d(\bar x_{a,P},\overline{U_a/\beta}_P)+O_M(T^{-20}),\\
 d(\bar x_{a,P},W^P(\bar a)/(k_0\beta))
 &\le (k_0\beta)^{-1}+ZT^{-190},\\
 d(\overline{U_a/\beta}_P,B_a/\beta)&\le Z e_{\rm sc}.
 \end{aligned}
\]
Here the normalized array is multiplied by $A/\beta=Z$.
The ideal upper bound and ordinary variational test give
\[
 d(W^P,k_0\chi)^2\le2k_0D_1+O_M(\beta^2T^{30}),\qquad
d(\chi(\bar a),B_a)\le\beta T^{-240}.
\]
Evaluation contracts distance. Since $U_a$ is centered,
centering $x_a$ can only improve the comparison. Thus
$d(x_a,U_a/\beta)$ is
\[
 \ll_M \frac{Z}{\sqrt{k_0}}+\frac{T^{15}}{k_0}
       +\frac1{k_0\beta}+T^{-20}\le T^{-9}
\]
for sufficiently large $T$. By nonexpansion the change of
test is at most $O_M(\beta T^{-5})+2\beta T^{-9}\le\beta/T$.

To specify the remaining arithmetic inputs, write $T\leadsto T'$
if $b(B,T)\le b(B,T')+\varepsilon$ with
$\varepsilon=b_*Z_*^{-k-4}$. All the following comparisons use
the maximum of the finitely many required stability and scale
exponents. Take fresh independent $R_j$ of side $L$ and put
\[
 D=V_\sigma(X'_\bullet-\widetilde R),\quad
 E=V_\sigma(R),\quad U'=U(X'_\bullet),\quad
 U_R=U(R),\quad V'=V_\sigma(X'_\bullet).
\]
The difference in $D$ is componentwise modulo $N_j$. The six
comparisons, in order, are
\begin{align*}
 U'&\leadsto U'\boxplus D\leadsto U_R\boxplus D
 \leadsto(U_R\boxplus D)\boxplus E\\
 &\leadsto(U_R\boxplus V')\boxplus E
 \leadsto U_R\boxplus V'\leadsto V'.
\end{align*}
We justify the six arrows. Normalize the flags of size
$A$ by $A$ when applying Section~\ref{sec:localrules}.
All normalized norms are polynomial in $Z$ by the bounds
on log sides, the sum of the coefficients divided by
$A$ and the number of entries.

\begin{enumerate}
\item Put $Z_j=X'_j-\widetilde R_j\bmod N_j$ in this
paragraph.
The tuple $Z_\bullet$ is independent of $R$.
Since $p^r\mid L$, the first $r$ digits of $R_j$ are
exactly uniform.
Complete them with fresh high digits to
independent boxes of side $q_{\max}$, then add $\widetilde Z_j$
modulo $q_{\max}$.

The results are independent of $Z_\bullet$.
Call the results $W_j$.
They have the low digits of
$X'_j$ even through a wrap, since $p^r$ divides both
$N_j$ and $q_{\max}$.
All $e_j$ are stable by the order
assertion of Section~\ref{sec:digits} under the indicator
of the first $r$ digits of the cell.
In particular
\[
 \overline{U'/A}\simeq
 \mathop{\boxplus}_{j<r}\overline{e_j(W_j)} .
\]
Indeed on the original independent tuple $X'_\bullet$
pass from the reduction of the sum to the sum of the
reductions by the independent addition estimate of
Section~\ref{sec:stablelists}.
Then use stability on each
term and contraction.

The right side is perpendicular to
$\overline{D/A}$.
In the product coordinates $W,Z_\bullet$
it suffices to pair with both directions of each full
line on $Z_j$.
Each summand gives zero against both
directions by independence and preservation of the two
pairings in the proof of \eqref{eq:fullforward}.

This persists under addition by superadditivity and opposition.
More explicitly, each of the two pairings is nonnegative,
and their sum is at most zero. The reduction of $D/A$ is
the weighted sum of its reduced full lines by independent
addition. The same argument with the weighted opposite gives
$[\overline{D/A},\overline{U'/A}]\simeq0$.

Before reduction $[U'/A,D/A]$ and $[B,D/A]$ are
$\gtrsim_0 0$ by the joint comparison with observations,
using \eqref{eq:fixedpos} at an auxiliary prime. Put
$u=U'/A$, $v=D/A$. Then \eqref{eq:upperray} gives
\[
 0\le\frac{b(D,U')-[D,U']}{A^2}
 \le[\bar v,\bar u]-[v,u]+2\|v\|/A\simeq0 .
\]
By \eqref{eq:rayplus} the loss divided by $A$ is
at most $-[B,v]+\|B\|\sqrt{2(b(D,U')-[D,U'])/A^2}$.
\item For each $j$ with $\sigma_j>0$ use the normalized
function $A e_j/\sigma_j$.
Its entries are at most one
since $\alpha_{l+j}\le\sigma_j$.
By the common-variable
rule its realization multiplied by $\sigma_j$ equals
$A e_j(X'_j)$ to arbitrary precision in units of $A$,
and likewise on $R_j$.

Apply \eqref{eq:fulltranslate}
with input $R_j$, translating observation $Z_j$ and
output $X'_j$.
Conditionally on $R_j$, the translating box $Z_j$ is
uniform of side $N_j$, so the probability of a wrap is at most
\[
 dL/N_j\le d/\Upsilon\le\tau_{\rm sc}/4,\qquad
 H(Z_j)=d\log N_j\le Z_*^3 .
\]
Multiply this comparison by $\sigma_j$.
At $\sigma_j=0$ both terms
vanish.
Regroup by independent pairs $(Z_j,R_j)$ using
\eqref{eq:disjointassoc}. This gives the required comparison
of $U'\boxplus D$ with $U_R\boxplus D$ without reassociating
dependent summands.
\item Each $U_R$ entry is fixed over $R_j$, and the
$Z_j$ are independent of $R$. Thus $U_R\boxplus D$ is
parallel to each full line of the $R_j$. Insert the terms
$\sigma_j\mathcal F(R_j)$ successively. Translations along
these independent lines commute and preserve parallelism
to each of the other lines. At each step \eqref{eq:fullforward}
applies, and $[B,\mathcal F(R_j)]=0$ since $R$ is fresh.
This inserts $E$ with no loss.
\item In the splitting $R,Z_\bullet$ regroup as
$U_R\boxplus(D\boxplus E)$. For each $j$ the pair
$(Z_j,R_j)$ and the pair $(X'_j,R_j)$ determine one
another, and each is a product of independent uniforms.
Hence $D\boxplus E=V'\boxplus E$ by the full partition
identity, with the common coefficient $\sigma_j$ on
each pair. Regroup using $R,X'_\bullet$.
\item Now $B$ and $U_R\boxplus V'$ are parallel to the
same full lines on $R$ in the original splitting of $R$
from all the other inputs. Apply \eqref{eq:fullray}
on these lines and $[B,E]=0$ to remove $E$.
\item Remove the independent entries of $U_R/A$ one
at a time by \eqref{eq:linkdrop}, using
$y=u=e_j(R_j)$ there and $z=B$. The loss in actual
units is at most $rA\gamma_{\rm link}$, where
$\gamma_{\rm link}$ is the error of Section~\ref{sec:linkind}.
\end{enumerate}
All errors here can be made $\le\varepsilon$ per arrow.

\begin{proof}[Conclusion of the proof of Proposition~\ref{res:locdigit}]
Put $\mathbf A=(A_1,\ldots,A_r)$ and
\[
 T=D_\sigma(X)\boxplus\sigma_0\mathcal F(V),\qquad
 J=V_\sigma((\delta_j,H_j)_{j<r}),\quad
 K=\left(\mathop{\boxplus}_{j<r}(\sigma_0-\sigma_j)\mathcal F(H_j)\right)
                 \boxplus\sigma_0\mathcal F(C).
\]
We have
\[
 V'\leadsto J\leadsto J\boxplus K
       =T\boxplus\sigma_0\mathcal F(\mathbf A)\leadsto T .
\]

For the first arrow use the preceding bound on the probability
of a wrap. If $U$ takes at most $n$ values and
$J_0=\one_{U\ne g(V)}$ has mean $\delta$, then
\[
 H(U\mid V)=H(J_0\mid V)+H(U\mid V,J_0)
 \le e_{\rm bin}(\delta)+\delta\log n .
\]

Identify $(\delta_j,H_j)$ with $\delta_j+pH_j$ by the
bijection of representatives. The probability of disagreement
with $X'_j$ is at most
$2d\Omega/N_{j+1}\le2d/\Upsilon^2=:\delta_*$.
Applying the inequality in both directions and summing
\eqref{eq:obsdist} with coefficients $\sigma_j$ gives
\[
 \|B\|d(V',J)
 \le 2\|B\|rA\sqrt{e_{\rm bin}(\delta_*)+\delta_*d\log N_0}
 \le\varepsilon .
\]
Indeed $e_{\rm bin}(u)\le u\log(e/u)$ for $0<u<1$.
Here $\log(e/\delta_*)=O_M(\log x)$, $\|B\|^2\le2d\mathcal T$
and $\log N_0\le\mathcal T$. Thus the middle expression divided
by $b_*$ is
\[
 \ll_M r Z_*\mathcal T/\Upsilon
 \le Z_*^2\mathcal T/Y_0^2=o(Z_*^{-k-4})
\]
by the choice of the separation exponent after $k$.

For the second arrow, $J,K$ lie on the flat of independent
observations $\delta_j,H_j,C$.
Indeed the $\delta_j$
are jointly uniform and independent of $(H,C)$ by
the low-digit inversion and Lemma~\ref{res:lochigh}.
Insert the terms of $K$ successively by \eqref{eq:fullforward}.
Each partial sum stays in this flat, so
\[
 b(B,J\boxplus K)-b(B,J)
 \ge\sum_{j<r}(\sigma_0-\sigma_j)[B,\mathcal F(H_j)]
       +\sigma_0[B,\mathcal F(C)] .
\]
Each pairing is bounded below by $-e_{\rm sc}\mathcal T^2$
by \eqref{eq:obspositive}, since the observations have
entropy $\le d\log N_0\le\mathcal T$. The total loss is
at most $(r+1)A e_{\rm sc}\mathcal T^2\le\varepsilon$.
For the equality, \eqref{eq:highbij} and the recursion identify
the fibers of $(\delta_0,\ldots,\delta_j,H,C)$ and
$(X\bmod p^{j+1},V,\mathbf A)$. By the independent product rule
and \eqref{eq:pathsum},
\begin{align*}
 J\boxplus K
 &=\mathop{\boxplus}_{j<r}(\sigma_j-\sigma_{j+1})
   \mathcal F(\delta_0,\ldots,\delta_j,H,C)\\
 &=\mathop{\boxplus}_{j<r}(\sigma_j-\sigma_{j+1})
   \mathcal F(X\bmod p^{j+1},V,\mathbf A)
 \\
 &=T\boxplus\sigma_0\mathcal F(\mathbf A).
\end{align*}

The last arrow is equality by
\eqref{eq:fullray} for the independent block $\mathbf A$,
since $B,T$ are fixed over $(X,V)$.

Finally let $F=\mathcal F(V)$ and $c=\sigma_0 H(V)$ with
$H$ denoting entropy. The last change of input uses
\begin{align*}
 b(B,T)+b(F,T)&\le b(B\boxplus F,T)+\varepsilon,
 & b(F,T)&\ge c,\\
 b(B\boxplus F,T)&\le b(P\boxplus F,T)+\varepsilon,
 & b(P\boxplus F,T)&\le b(P,T)+c+\varepsilon,\\
 b(P,T)&\le b(P,D_\sigma(X))+\varepsilon .
\end{align*}

For the first bound observe that $X_0$ and $X$ have
the same first $r$ digits since $p^r\mid\Omega$.
Thus $\bar B\simeq\bar P$ by \eqref{eq:stabres}.
In the product placement $P$ is perpendicular to both
directions of the full line of $V$.

Hence $[\bar P,\bar F]=0$
by preservation of opposite directions as proved before
\eqref{eq:fullray}.
By \eqref{eq:fixedpos} we have
$[B,F]\gtrsim_0 0$.
Use \eqref{eq:localaddition} on $B,F$ with target exponent
$k+5$ for this single addition, so $AZ^{-k-5}=\varepsilon$.
The lower
bound for $b(F,T)$ follows from \eqref{rayineq}
and independence of $X,V$.
The second line uses
\[
 B\boxplus F\simeq P\boxplus F ,
\]
the full translation estimate with lift
$\widetilde X+\Omega\widetilde V$ proved in the
change to the largest side in Section~\ref{sec:digits}.
For the upper bound on $b(P\boxplus F,T)$, put
$T_0=D_\sigma(X)$.

Since $P$ is perpendicular to the full line of $V$, we have
$[P\boxplus F,F]=H(V)$ and $b(P,T)=b(P,T_0)$.
By \eqref{eq:fullray},
\[
 b(P\boxplus F,T)=b(P\boxplus F,T_0)+c .
\]
For the opposite $F^-$, superadditivity along the same line gives
\[
 b(P,T_0)=b((P\boxplus F)\boxplus F^-,T_0)
 \ge b(P\boxplus F,T_0)+b(F^-,T_0)=b(P\boxplus F,T_0).
\]
Here $b(F^-,T_0)=[F^-,T_0]=0$ by the two opposite
inequalities of \eqref{rayineq} on the independent block.
The contribution $c$ cancels.
Including
the first change of side, all losses are bounded by
$b_*Z_*^{-k-1}+15\varepsilon\le b_*Z_*^{-k}$ since $Z_*\ge100$.
\end{proof}

Taking $k=a_{\rm err}+2$ for the exponent $a_{\rm err}$ called
$a$ in the single-cell estimate gives the required precision.

\section{Residue comparisons and stability}\label{sec:residue}\label{part:224}
In this section we combine the residue observations used in
\eqref{localthree} and \eqref{localQ}. Section~\ref{split:exchange}
will complete the comparison and bound $[Z,F]$ in Section~\ref{part:206}.

The difference variables $Z_i$ allow us to combine the pieces
of each class on a single variable $Y_b$. We then determine how
many digits of $Y_b$ suffice for the local pairing.

\subsection{Translation and merging}\label{part:225}
Temporarily denote the tuples of variables in
Section~\ref{part:205} by
\[
 X=(X_i)_i,\qquad Y=(Y_b)_b,\qquad
 Z=(X_i-\widetilde Y_{b(i)}\bmod q)_i .
\]
Outside Lemma~\ref{res:locobs}, $Y$ and $Z$ again denote
filtrations. Keeping the partition $B=\mathcal F((Z_i)_i)$ allows us to replace
the separate realizations on $X_i$ by a single realization
on $Y_b$ in each class.
\begin{lemma}[Complementary observations]
With\label{res:locobs} the independent uniform inputs of Section~\ref{part:205},
$Z$ is uniform and independent of $Y$. Moreover
\begin{equation}\label{entropyb}
 \|B\|^2=[B,F]=H_0,\qquad
 \|F\|^2=H_0+I d r'\log Q .
\end{equation}
\end{lemma}
\begin{proof}
For fixed $Y=y$, translation permutes $(\Z/q\Z)^{d|\mathcal J|}$.
Hence
\[
 \Pr(Z=z\mid Y=y)=q^{-d|\mathcal J|}=\Pr(Z=z)
 \qquad(\Pr(Y=y)>0).
\]
Since $Q^{r'}\mid q'$, the $Y_b\bmod Q^{r'}$ are independent
uniform vectors, jointly independent of $Z$. The refinement
of $B$ by $F$ gives $[B,F]=\|B\|^2=H_0$ by \eqref{observation},
and the additional squared norm is $\sum_b d\log(Q^{r'})=Idr'\log Q$.
\end{proof}
For centered $P,U$ the local comparison \eqref{rayineq} gives $b_v(P,\iota_v U)\ge[P,U]$.
In particular $b_v(B,\iota_v(tF))\ge tH_0$, proving the second
part of \eqref{localQ}. At an ordinary place put
\[
 W_v=\mathop{\boxplus}_b\mathcal Y(w_b;q',Y_b),\qquad
 s=t_v/A,\qquad U=W_v\boxplus sB,\qquad n_v=\iota_v(AU).
\]
The bijection $((X_i)_i,(Y_b)_b)\mapsto ((Z_i)_i,(Y_b)_b)$ of the product
index sets puts $B$ and $W_v$ on disjoint factors.
The realizations have zero invariant projection, as does
the partition path by \eqref{eq:invtrace}. Thus
$[B,W_v]=0$ by Lemma~\ref{lem:orth}.
Superadditivity and \eqref{rayineq} give
\[
 b_v(B,n_v)\ge A[B,W_v\boxplus sB]
 \ge A[B,W_v]+As\|B\|^2=t_v H_0 .
\]

Let $P^{\rm fl}=\boxplus_k P_k$ for the flattened pieces of
Section~\ref{part:220}. To form $\widehat P$, sum their arrays
within each class, realize the resulting array on $Y_b$ modulo
$q'$ and sum over $b$. Proposition~\ref{res:locmerge}
gives, at any requested fixed precision exponent
$a$ with scales chosen accordingly,
\begin{equation}\label{merge}
 \operatorname{dist}(P^{\rm fl}\boxplus B,\widehat P\boxplus B)
     \le Z_*^{-a}.
\end{equation}
It applies because at any fixed coordinate $\tau$ the flattened
pieces in a class have disjoint sets of occupied cells, and their
depths are bounded by $m$. The same difference
observation $B$ occurs on both sides. Removing it would amount to
comparing realizations on different inputs without retaining their
relative translations.

\subsection{Upper estimate at the ordinary places}\label{part:226}
We use \eqref{merge} from Section~\ref{part:225} to bound
$b_v(Y\boxplus B,n_v)$ at $v\in\mathcal V$. The term from the
merged arrays is bounded by $A_v$ up to the approximation error.
The independent observation $B$ contributes exactly $t_vH_0$
to the comparison on the residue space.

Write $\bar P$ for the reduction of $P$ at $v$. We use
\[
 P^*=\widehat P\boxplus B,\qquad A=b_*Z_*,\qquad
 \max(\|U\|,\|P^*\|)\le Z_*^{\kappa+2},\qquad \kappa=9.
\]

There are at most $Z_*$ boxes. For either list,
Lemma~\ref{res:sloccommon} bounds the squared norm per box by
$dm\log Z_*+1$. The squares add by \eqref{eq:disjointmetric},
and $H_0\ll_M Ix^3$ by Section~\ref{sec:twosets}. Hence
\[
 \max(\|U\|,\|P^*\|)\le
 \sqrt{Z_*(dm\log Z_*+1)}+\sqrt{H_0},
 \qquad 0<s=\frac{mq_0^3}{pZ_*}\le1 .
\]

\begin{lemma}[Reduction of the merged test]
At\label{res:slocmerged} each $v\in\mathcal V$, with $P^*,U$ as above,
\begin{align}
 b_v(P^*,\iota_v(AU))&\le
       A[\overline{P^*},\overline U]+b_*Z_*^{-3},
             \label{rescaleb}\\
 [\overline{P^*},\overline U]&\le
       \sum_b A_{v,b}/A+sH_0+Z_*^{-4}.
             \label{rescalem}
\end{align}
\end{lemma}
\begin{proof}
For the first inequality use \eqref{eq:upperray} with
$2\|P^*\|\le 2Z_*^{\kappa+2}\le b_*Z_*^{-3}$.
For the second use the product coordinates
$((Y_b)_b,(Z_i)_i)$ of Lemma~\ref{res:locobs}.
Both $\widehat P$ and $W_v$ are supported on the first
factor. For either direction $w$ of the partition line
on the second factor and $X=\widehat P,W_v$, we have
\[
 [X,w]=[X,w^\circ]=0
\]
by $\Pi X=0$, \eqref{eq:perpsplit} and \eqref{eq:disjointzero},
since removing the invariant component preserves support.
Thus the filtrations lie in the common parallel set,
with zero coordinate along the line of $B$.
Lemma~\ref{res:slocline} preserves these two zero pairings
and commutes with adding $B$ or $sB$ there. The reduced
sums have line coordinates $\sqrt{H_0}$ and $s\sqrt{H_0}$.
The product metric therefore gives
\[
 [\overline{P^*},\overline U]
 =[\overline{\widehat P},\overline{W_v}]+sH_0 .
\]
Apply Proposition~\ref{res:locmass} at exponent $4$ to the
two lists on the $Y_b$, with second list $w_b$ of mass
$A_{v,b}/A$ by \eqref{chainmass}. Only this second list
requires stability.

More precisely, first fix the precision exponent $a'$ required
by Proposition~\ref{res:locmass} for output exponent $4$ and
list size at most $Z_*$. We need only
$\mathrm{Stab}_{D_*}(w_b,Z_*^{-a'})$ in \eqref{eq:stabres}.
For Proposition~\ref{res:locstab} take depth $D_*$ on the
terminal cells and zero elsewhere. This dominates $w_b$ by
\eqref{chainmass} and the preceding bound $\sigma_V(l)\le t_v\le A$.
There is one terminal cell per chain, so the maximum chain
depth is $D_*$ and the total is $dm_1D_*\le Z_*^3$.
Uniformly for $p\le q_0^2$,
\[
 \log\big(\max(Y_{\rm sc}^m,p^{D_*})\Upsilon^2\big)
 =O(x\log^3 x)=o(\log q'),\qquad
 \log(q'\Upsilon)=O(x^2)<\log q_{\max}.
\]
Thus the side $q'$ satisfies both requirements.
\end{proof}
Use \eqref{merge} with $a=\kappa+6$. The pairing error is at most
$2A\|U\| Z_*^{-\kappa-6}\le2b_*Z_*^{-3}$. By
Lemma~\ref{res:slocmerged},
\[
 b_v(P^{\rm fl}\boxplus B,n_v)\le
 A_v+t_v H_0+4b_* Z_*^{-3}\le A_v+t_v H_0+b_* Z_*^{-1}.
\]

Lemma~\ref{res:locflat}, contraction and $|n_v|\le t_v x^2\sqrt I$
now give the third inequality of \eqref{localthree},
\[
 b_v(Y\boxplus B,n_v)-A_v-t_vH_0
 \le b_*Z_*^{-1}+t_v x^2\sqrt{I(16Id\,x^{-25}+Z_*^{-1})}
\le (I+1)t_vx^{-8}.
\]
Indeed $b_*/t_v=p/(mq_0^3)\le1$ and $Z_*\ge x^{120}$ give
\[
 b_*Z_*^{-1}\le t_v x^{-8},\qquad
 x^2\sqrt{I(16Id\,x^{-25}+Z_*^{-1})}
 \le 4\sqrt d\,I x^{-21/2}+\sqrt I\,x^{-58}\le Ix^{-8}
\]
for large $x$.

\subsection{How many residue digits are needed?}\label{sec:digits}\label{part:227}
To justify \eqref{rescalem} in Section~\ref{part:226} we
show that the required number of digits is bounded by the
largest sum of depths along a single chain. We first prove
stability at the total depth, then separate the chains.
We also prove \eqref{merge} at the end of this subsection.

Fix the residue characteristic $p\le Z_*$ and denote reduction at
$v$ by a bar. Take $1\le m\le n_*$ and
$\upsilon=\lceil2\log Y_0/\log p\rceil$, so that
$Y_0^2\le\Upsilon\le pY_0^2$ for $\Upsilon=p^\upsilon$.
For the largest side $q_{\max}=p^J$ we assume
\[
 J=\lceil Z_*^5\rceil,\qquad \Upsilon=p^\upsilon,\qquad
 r\le Z_*^3,\qquad
 \max(Y_{\rm sc}^m,p^r)\Upsilon^2\le q,\qquad
 q\Upsilon\le q_{\max}\ \text{or}\ q=q_{\max}.
\]

Here $m$ bounds the number of layers, $r$ counts residue digits,
and the exponents in the separation conditions may be increased
for any prescribed precision. Write $R_r(X)$ for reduction of the
least representatives of $X$ modulo $p^r$, coordinate by coordinate
in the fixed integral basis. This convention also covers
$p^r\nmid q$. Put
\[
 C_a(q,X)=\overline{\mathcal Y(a;q,X)}.
\]
The assertion $\mathrm{Stab}_r(a,\delta)$ is
\begin{equation}\label{eq:stabres}
 \Pr(R_r(X)\ne R_r(X'))\le\tau_{\rm sc}/8\quad\Longrightarrow\quad
 \operatorname{dist}(C_a(q,X),C_a(q',X'))\le\delta
\end{equation}
for uniform, possibly dependent $X,X'$ at any two such sides.

\paragraph{Resampling the higher digits.}
On the largest box consider the simpler assertion
\begin{equation}\label{eq:resample}
 \operatorname{dist}\big(C_a(q_{\max},X),
 C_a(q_{\max},\widetilde{R_r(X)}+p^r\widetilde H)\big)
 \le\delta,
\end{equation}
where $H$ is uniform modulo $p^{J-r}$ independently of $X$.
\begin{lemma}[Stability from resampling]
For\label{res:locsample} an admissible $a$ and the side conditions above,
\eqref{eq:resample} at sufficiently high precision implies
$\mathrm{Stab}_r(a,Z_*^{-k})$ for every fixed requested $k$.
\end{lemma}
\begin{proof}
Take $\epsilon_0=Z_*^{-k-3}$ and require \eqref{eq:resample}
with $\delta\le Z_*^{-2k-16}$. This stronger precision accounts
for the square root in \eqref{eq:redsumerr} in the proof of
Lemma~\ref{res:loclift}.

Use Lemma~\ref{res:loclift} for each marginal. Given
$(X,X')$, sample the two lifts independently according to
their conditional laws, keeping a variable already on the
largest box unchanged. Each lift changes the filtration by at most
$\epsilon_0$ in reduced distance and changes the first $r$ digits
with probability at most $\tau_{\rm sc}/16$. For the resulting
$Y,Y'$,
\[
 \Pr(R_r(Y)\ne R_r(Y'))\le(1/16+1/8+1/16)\tau_{\rm sc}.
\]
Take $H$ uniform modulo $p^{J-r}$ independently of the entire
coupling, and use it in both resamplings. For any fixed $H$ the
map $b\mapsto\widetilde b+p^r\widetilde H$ is injective on the
low digits. Thus the two resampled variables disagree with the
same probability, at most $\tau_{\rm sc}/4$. By continuity their
reduced distance is at
most $\epsilon_0$. Since $\delta\le\epsilon_0$,
\[
 d(C_a(q,X),C_a(q',X'))\le
 2\epsilon_0+2\delta+\epsilon_0\le5\epsilon_0\le Z_*^{-k}.
\]
\end{proof}

For integer depths $f_{\tau j}\le m$ write $a_f$ for the
indicator of the first $f_{\tau j}$ layers of each retained cell.
\begin{proposition}[Stability at the maximum chain depth]
Let\label{res:locstab} $0\le a\le a_f$ be admissible, with
$\sum_{\tau,j}f_{\tau j}\le Z_*^3$ and
$\sum_{(\tau,j)\in V} f_{\tau j}\le r$ on every chain $V$.
Under the preceding side conditions, for every fixed $k$
the scales may be chosen so that $\mathrm{Stab}_r(a,Z_*^{-k})$
holds.
\end{proposition}
\begin{proof}
First suppose $a_f$ is supported on a single chain $V$ and put
$s=\sum_{(\tau,j)\in V}f_{\tau j}$. Starting from zero, add
one layer at a time. Lemmas~\ref{res:locincrement}
and \ref{res:locsample} give stability of $a_f$ at depth $s$.
For $r\ge s$ use
\[
 R_s(X)=R_r(X)\bmod p^s,\qquad p^s\Upsilon^2\le p^r\Upsilon^2 .
\]
Lemma~\ref{res:locorder} then gives stability for every
admissible $0\le a\le a_f$, on increasing the precision for $a_f$.
Here Lemma~\ref{res:locincrement} treats the complete list
of $s$ increments in one application, so the precision loss
in Lemma~\ref{res:locsample} occurs only once.

For several chains set $a_V=a\one_V$. On the largest box the
decomposition estimate \eqref{eq:chaincut} has the form
\[
 \operatorname{dist}\left(C_a(q_{\max},X),
       \mathop{\boxplus}_V C_{a_V}(q_{\max},X)\right)
       \le Z_*^{-k_1-3}.
\]
Put $R=\sum_{\tau,j}f_{\tau j}$. For a union $B$ of chains write
$f_B=f\one_B$ and $s_B=\sum_{\tau,j}(f_B)_{\tau j}$. Enumerate
the $s_B$ increments in $f_B$, repeating a cell according to
its depth. Lemmas~\ref{res:locincrement} and~\ref{res:locsample}
give stability of $a_{f_B}$ at $s_B$. Since
\[
 R_{s_B}(X)=R_R(X)\bmod p^{s_B},\qquad
 a\one_B\le a_{f_B},\qquad s_B\le R ,
\]
Lemma~\ref{res:locorder} gives stability of $a\one_B$ at $R$.
Only the total depth is used here. The largest side is admissible
at every such depth, since
\[
 R+2\upsilon\le Z_*^3+O(\log x)<J,\qquad
 m\log Y_{\rm sc}+2\log\Upsilon=O(Z_*\log x)<J\log p .
\]
Consequently \eqref{eq:chaincut} applies there to both $X$
and $X'=\widetilde{R_r(X)}+p^r\widetilde H$, which is again
uniform. Now $R_r(X')=R_r(X)$, so the single-chain comparison
at depth $r$ applies term by term at exponent $k_1+3$.
Since there are at most $Z_*^2$ chains, contraction gives
\[
 d(C_a(q_{\max},X),C_a(q_{\max},X'))
 \le (2+Z_*^2)Z_*^{-k_1-3}\le Z_*^{-k_1}.
\]
Choose $k_1=2k+16$ as in Lemma~\ref{res:locsample}.

This proves stability at the maximum chain depth, used with
$r=D_*$ and $r=N$. To see that the number of successive
square roots is bounded independently of the number of chains,
put
\[
 a^{(j)}=\sum_{i=1}^j a\one_{V_i},\qquad
 v_j=C_{a\one_{V_j}}(q_{\max},X).
\]
Bound the common-variable addition error and the increase
in the pairing of $a^{(j-1)}$ with $a\one_{V_j}$ on reduction
by $e$ each. Lemma~\ref{res:locred} gives
\[
 d\big(C_{a^{(j)}}, C_{a^{(j-1)}}\boxplus v_j\big)
       \le e+\sqrt{2e}.
\]
The pairing bound here is applied to the realization of
$a^{(j-1)}$ itself, using the total depth.

For the left-associated
sum, contraction gives
\[
 d\big(C_{a^{(j)}},(\cdots(v_1\boxplus v_2)\boxplus
                  \cdots)\boxplus v_j\big)
 \le (j-1)(e+\sqrt{2e})\qquad(j\ge2).
\]
Thus $e=Z_*^{-2k_1-14}$ suffices uniformly for
\eqref{eq:chaincut}. Only distances are accumulated in this
induction. The use of \eqref{eq:chaincut} at total depth
precedes the comparison at maximum chain depth, as detailed
in Section~\ref{sec:chainexchange}.
\end{proof}

\paragraph{Changing to the largest side.}
Here is the lift used above.
Throughout this argument
$\simeq$ allows arbitrary fixed precision in
\eqref{eq:resample}.
If two uniform boxes have equal
least lifts except with probability $\le\tau_{\rm sc}/2$,
their realizations of a given array are within arbitrary
precision.

Indeed write $V,V'$ for these realizations. Choose a common
good auxiliary prime for $V,V'$ and $V\boxplus V'$ in
\eqref{eq:linktarget}, excluding weight at most $3e_{\rm sc}$.
Use the same uniform residues in all three comparisons, obtained
from the first input by full periods. The mismatch for the
second input is at most $\tau_{\rm sc}/2+d/Y_0\le\tau_{\rm sc}$.
Writing $T$ for the common target, we have
\[
 \max\{|\|V\|-\|T\||,|\|V'\|-\|T\||,
          |\|V\boxplus V'\|-2\|T\||\}\le e_{\rm sc}
\]
by preservation of individual norms. Hence
\[
 d(V,V')^2
 =2\|V\|^2+2\|V'\|^2-\|V\boxplus V'\|^2
 \ll (1+\|T\|)e_{\rm sc}.
\]
Since $\|T\|\le d\sqrt{m\log Z_*}$, this suffices at any
prescribed fixed precision by increasing $c$. Contraction
gives the same continuity after reduction, as used in
Lemma~\ref{res:locsample}.

\begin{lemma}[Lifting to the largest box]
Fix\label{res:loclift} $k\ge1$. Under the side conditions
above, suppose \eqref{eq:resample} holds with
$\delta\le Z_*^{-2k-16}$, and take the other comparisons
in the proof at precision $Z_*^{-2k-16}$.
For a uniform input $X$ on an admissible side $q$ one can
couple it to a uniform $Y$ of side $q_{\max}$ with
\[
 \Pr(R_r(X)\ne R_r(Y))\le\tau_{\rm sc}/16,\qquad
d(C_a(q,X),C_a(q_{\max},Y))\le Z_*^{-k-3}.
\]
\end{lemma}
\begin{proof}
For $q=q_{\max}$ take $Y=X$. For a smaller side $q$, write
\[
 \Omega=p^r\lfloor q/p^r\rfloor,\qquad
 M=\lfloor q_{\max}/\Omega\rfloor .
\]
Couple $X$ to $D$ uniform on side $\Omega$ by retaining
the common part and redrawing on the excess.
Their lifts
differ with probability at most $dp^r/q$.
Let $V$ on
side $M$ and $H$ on side $p^{J-r}$ be fresh independent
boxes.

Couple $L=D+\Omega V$, uniform on side $\Omega M$, to $L'$
uniform on side $q_{\max}$, retaining $L$ with probability
$(\Omega M/q_{\max})^d$ and otherwise drawing uniformly
from the complement. Since $\Omega\ge q-p^r\ge q/2$,
\[
 Y_{\rm sc}^mY_0\le q/2\le\Omega\le\Omega M\le q_{\max},
 \qquad d\log q_{\max}=dJ\log p\le\mathcal T .
\]
Thus the intermediate array sides satisfy \eqref{eq:linkside} and
\[
 \Pr(\widetilde X\ne\widetilde D)\le dp^r/q,\qquad
 \Pr(\widetilde L\ne\widetilde L')\le d\Omega/q_{\max},
\]
both at most $d/\Upsilon\le\tau_{\rm sc}/16$ for large $x$.

Put $Y=\widetilde{R_r(D)}+p^r\widetilde H$ and
$Y'=\widetilde{R_r(L')}+p^r\widetilde H$. The first $r$
digits of $D$ are uniform since $p^r\mid\Omega$. Choose
the coupling of $L,L'$ independently of $H$. Thus $Y,Y'$
are both uniform on the largest box, and
\[
 \Pr(Y\ne Y')\le\Pr(L\ne L')\le d\Omega/q_{\max}
\]
since $R_r(L)=R_r(D)$. By continuity at the two ends
and \eqref{eq:resample} for $L'$ in the middle, we obtain,
suppressing the sides,
\[
\max\{d(C_a(L),C_a(L')),d(C_a(L'),C_a(Y')),
              d(C_a(Y'),C_a(Y))\}\le Z_*^{-2k-16}.
\]

To remove $V$ we have the global identity up to small
distance
\[
 a(L)\boxplus\mathcal F(V)\simeq
 a(D)\boxplus\mathcal F(V).
\]
Apply Lemma~\ref{res:loctranslate} with input $D$, output
$L$ and observation $V$. Indeed $D$ is independent of $V$,
$H(V)=d\log M\le dJ\log p$, and
$\widetilde L=\widetilde D+\Omega\widetilde V$ identically.
Independence of $L$ and $V$ is unnecessary.
Write $U=\overline{\mathcal F(V)}$.

Put $\epsilon=Z_*^{-2k-16}$. Require error $\le\epsilon$
in each of the three comparisons from $C_a(L)$ to $C_a(Y)$,
the global translation and the comparison of the squared
array norms. We may bound each individual norm by $Z_*^4$,
since $H(V)\le dJ\log p$ and $\|a\|_0^2\le dm\log Z_*$.

Both $C_a(Y)$ and $C_a(D)$ are perpendicular to the line
of $U$ in the splitting $V,(D,H)$ by Lemma~\ref{res:slocline}.
Thus
\[
 |[C_a(L),U]|\le3\epsilon Z_*^4,\qquad
 |[a(L),\mathcal F(V)]|\le3\epsilon Z_*^4.
\]
For the second inequality write $B_T=a(T)\boxplus\mathcal F(V)$
for $T=L,D$. Since $D,V$ are independent,
\[
 \begin{aligned}
 2|[a(L),\mathcal F(V)]|
 &\le d(B_L,B_D)(\|B_L\|+\|B_D\|)
        +\big|\|a(L)\|^2-\|a(D)\|^2\big|\\
 &\le (4Z_*^4+1)\epsilon .
 \end{aligned}
\]
The increase of the pairing on reduction is therefore at most
$6\epsilon Z_*^4$. By \eqref{eq:redsumerr}
the distance between $\overline{a(L)\boxplus\mathcal F(V)}$
and $C_a(L)\boxplus U$ is at most $\sqrt{12\epsilon Z_*^4}$.
For $D$ the corresponding distance is zero. Translation by
$U$ is isometric on the common parallel set, whence
\[
 \begin{aligned}
 d(C_a(Y),C_a(D))
 &=d(C_a(Y)\boxplus U,C_a(D)\boxplus U)\\
 &\le4\epsilon+\sqrt{12\epsilon Z_*^4}.
 \end{aligned}
\]
Adding the continuity error $\le\epsilon$ from $D$ to $X$
gives a bound $\le Z_*^{-k-3}$. This proves the lift since
$R_r(Y)=R_r(D)$.
\end{proof}

\begin{lemma}[Stability of a smaller array]
Suppose\label{res:locorder} $0\le a\le s$ are admissible and $s$ satisfies
\eqref{eq:stabres} at depth $r$ to arbitrary fixed precision.
Then $a$ satisfies the same assertion, on increasing the
initial precision as necessary.
\end{lemma}
\begin{proof}
For a final error $Z_*^{-k_0}$ set $k=2k_0+16$ and impose
$\mathcal T^{-1}\le Z_*^{-4k-8}$. Take independent uniform
$H_1,H_2,D,W$ of respective sides
$p^{J-r},p^{J-r},q_{\max},q_{\max}/\Upsilon$
and put $E=R_r(D+W)$.
The side $q_{\max}/\Upsilon$ satisfies \eqref{eq:linkside}
and is divisible by $p^r$ since $r+2\upsilon\le J$.
Conditionally on $(D,H_1,H_2)$, $R_r(W)$ is uniform, hence
$E$ is uniform and independent of this triple.

Let $A_j=E+p^rH_j$ and $D_j=A_j-W\bmod q_{\max}$.
Conditionally on $W$, $R_r(D)$ is uniform and hence so are
$A_j$ and $D_j$ individually. In particular $D_j$ is independent
of $W$, and $R_r(D_j)=R_r(D)$. Thus
\[
 \overline{a(W)\boxplus s(D)}
 \simeq \overline{a(W)\boxplus s(D_j)}
 \simeq \overline{a(A_j)\boxplus s(D_j)} .
\]
For the first comparison apply Lemma~\ref{res:locind} and
stability. For the second apply \eqref{eq:arrayshear} with
a change of side from $W$ to $A_j$. Indeed independence gives
\[
 \Pr\{\widetilde A_j\ne\widetilde W+\widetilde D_j\}
 \le d\,\frac{q_{\max}/\Upsilon}{q_{\max}}
 \le\tau_{\rm sc}/4 .
\]
Put $\Phi=\overline{a(W)\boxplus s(D)}$, $R=C_s(D)$ and
$g=\|a\|_0^2$. Contraction gives
$d(\Phi,R)\le\|a(W)\|$. For the other bound put
$T_j=a(A_j)\boxplus s(D_j)$. Use the shear before reduction and the
independence of $W,D_j$ to get
\[
 \|T_j\|^2\simeq\|a(W)\boxplus s(D_j)\|^2
 =\|a(W)\|^2+\|s(D_j)\|^2 .
\]
Thus, without assuming independence of $A_j,D_j$,
\[
 \begin{aligned}
 2[\bar T_j,C_a(A_j)]&\ge 2[T_j,a(A_j)]\\
 &=\|T_j\|^2+\|a(A_j)\|^2-\|s(D_j)\|^2\simeq2g .
 \end{aligned}
\]
By the preceding reduced comparisons and Lipschitz continuity
of the pairing, taking the distance errors small compared
with the reciprocal of $1+\sqrt g$, we obtain
\[
 d(\Phi,R)\lesssim_0\sqrt g,\qquad
 [\Phi,C_a(A_j)]\gtrsim_0 g\qquad(j=1,2).
\]
Write $Y_j=C_a(A_j)$ and $U=Y_1\boxplus Y_2$. We have
\[
 g\le\|s\|_0^2\le dm\log Z_*\le Z_*^3,\qquad
 \|R\|^2\le Z_*^3+1,\qquad \|Y_j\|^2\le g+\mathcal T^{-1}.
\]
Since $(E,H_1,H_2)$ is independent of $D$, we can use
$l=\lceil Z_*^{4k+18}\rceil$ copies of $R$ independent of
this triple and of one another. As at the end of the proof of
Lemma~\ref{res:locincrement}, Lemma~\ref{res:locind} gives
\[
 [R,U]\le(\|R\|/\sqrt l+1/l)\|U\|\le\epsilon\|U\|,
 \qquad \epsilon=Z_*^{-2k-4}.
\]
Take the errors in the two preceding comparisons for $\Phi$
at most $\epsilon$. The final distance calculation in that proof
gives $d(Y_1,Y_2)\le Z_*^{-k}$. Conditional on $E$, the variables
$A_1,A_2$ have independent uniform higher digits, so their joint
law gives \eqref{eq:resample} for $a$ with
$\delta=Z_*^{-2k_0-16}$. Lemma~\ref{res:locsample} gives the
claimed stability with error $Z_*^{-k_0}$.
\end{proof}

\begin{lemma}[One digit per increment]
Under\label{res:locincrement} the side conditions of this subsection let $f_i$ be
integer depth arrays with
\[
 f_0=0,\quad f_r=f,\quad 0\le f_i\le m,\qquad
 f_{i+1}-f_i=\one_{\{(\tau_i,j_i)\}}\quad(0\le i<r).
\]
If $r\le Z_*^3$, then $a_f$ satisfies \eqref{eq:resample}
with $\delta=Z_*^{-k}$ for every prescribed $k\ge1$, on
choosing the scales accordingly.
\end{lemma}
\begin{proof}
Put $a=a_f$ and
\[
 g=\sum_{\tau,l}\int_0^\infty a(\tau,l,\mu)^2\frac{\dd\mu}{\mu}
 =r\lambda_p\le Z_*^3 .
\]
The case $r=0$ is immediate. For $r>0$ fix $k\ge1$, set
$\epsilon=Z_*^{-2k-4}$ and require $\mathcal T^{-1}\le\epsilon^2$.

Choose $h=\lceil Z_*^{3/2}\rceil$ in this paragraph only,
$u=p^h$, $S=u^2$, and $B_0=p^{J-2hr}$. Thus the sides are
\[
 M_i=S^{r-i}B_0,\qquad N_i=M_i/u\quad(0\le i<r),
 \qquad M_r=B_0,\quad M_0=q_{\max}.
\]
Since $2hr=O(Z_*^{9/2})$ and $m\log Y_{\rm sc}=O(Z_*\log x)$,
$u$ exceeds $Y_{\rm sc}^m$ times every fixed power of
$\beta\mathcal T$ and $Y_0$ for large $x$. Also $B_0$
exceeds every fixed power of $S^r$ and $u$. Here
$\log x=O(\log Z_*)$ and the other scale exponents are
fixed before $x$ tends to infinity. All sides used below
satisfy \eqref{eq:linkside} and the sum of their logarithms
times $d$ is below $\mathcal T$.

Let $X_i$ be independent uniform boxes of sides $N_i$.
Starting with a fresh uniform $W_r$ of side $B_0$ put
$W_i=\widetilde X_i+p^{2h}\widetilde W_{i+1}\bmod M_i$.
The $W_i$ are individually uniform by descending induction.
Indeed $p^{2h}\mid N_i$ and $M_i=p^{2h}M_{i+1}$. The low
$2h$ digits of $X_i$ are uniform, and conditionally on $X_i$
the higher digits of $W_i$ are a fixed translate of
$W_{i+1}$ modulo $M_{i+1}$. Here $W_{i+1}$ depends only on
the later inputs and $W_r$, hence is independent of $X_i$.
Write $a_i=a_{f_{r-i}}$ and use the reduced sums
\[
 \Phi=\overline{\mathop{\boxplus}_{i<r}\mathcal Y(a_i;N_i,X_i)},
 \qquad R=\overline{\mathop{\boxplus}_{1\le i<r}\mathcal Y(a_i;N_i,X_i)},
 \qquad
 \Phi'=\overline{\mathop{\boxplus}_{i<r}\mathcal Y(a_i;M_i,W_i)} .
\]

Before reduction the summands with $i\ge1$ are independent
of $X_0$. By contraction and Section~\ref{sec:localrules},
\[
 d(\Phi,R)\le\|\mathcal Y(a_0;N_0,X_0)\|\le\sqrt g+\epsilon .
\]

Take further independent boxes $D_j$ of side $S^r$
and $Z_j$ of side $B_0$ for $j=1,2$. Let $\pi_j$ add
$p^{r-i}D_j$ modulo $N_i$ to each $X_i$, and interchange
$W_r$ with $Z_j$. This is a permutation of the finite
uniform product since the translating box is retained.
Define
\[
 C=\sum_{i<r} S^i\widetilde X_i,\qquad
 b=\sum_{i<r}(S/p)^i,\qquad E=C\bmod p^r.
\]
\[
 A_j=C+p^r b\widetilde D_j+S^r\widetilde Z_j
                    \pmod {M_0}.
\]
Since $p^r\mid N_0$, the term $X_0$ makes $E$ uniform
independently of $(X_i)_{1\le i<r}$. Given all $X_i$, the two $A_j$ are
independent uniform lifts of $E$. Indeed $b\equiv1\pmod p$,
so $p^rbD_j$ is uniform on the multiples of $p^r$ modulo
$S^r$, and $S^r Z_j$ supplies the higher digits.

Thus
\[
 A_j=\widetilde E+p^r\widetilde H_j,\qquad
 (E,H_1,H_2,(X_i)_{1\le i<r})\ \text{is jointly uniform}.
\]
Since $S^iM_i=M_0$, the recursion gives
$W_0\equiv C+S^r\widetilde W_r\pmod{M_0}$.
Under $\pi_j$ this becomes $A_j$ unless one of the
translations wraps modulo $N_i$. Hence
\[
 \Pr(\pi_jW_0\ne A_j)\le
 \sum_{i<r} d p^{r-i}S^r/N_i\le\tau_{\rm sc}/4 .
\]
For
$Y_j=C_a(q_{\max},A_j)$ and $Y=C_a(q_{\max},W_0)$ the three
input estimates are
\begin{align*}
 g&\le[\Phi',Y]+\epsilon/3,\\
 [\Phi',Y]&\le[\Phi,\pi_j Y]+\epsilon/3,\\
 [\Phi,\pi_j Y]&\le[\Phi,Y_j]+\epsilon/3 .
\end{align*}
The first inequality follows by contraction, then
superadditivity before reduction, since the first term
is the test itself and each other pairing is
$\gtrsim_0 0$ by Section~\ref{sec:localrules}.
The third follows by continuity and the preceding
probability estimate. For the second we verify
\begin{equation}\label{eq:digshift}
 \Phi'\simeq\Phi,\qquad \pi_j\Phi\simeq\Phi .
\end{equation}

Indeed by equivariance and the pairing inequality,
\[
 \left|[\Phi',Y]-[\Phi,\pi_jY]\right|
 \le\big(d(\Phi',\Phi)+d(\pi_j\Phi,\Phi)\big)\|Y\| .
\]
Here $\|Y\|\le\sqrt g+\epsilon\le 2Z_*^2$.
In particular it suffices to prove both distance bounds
in \eqref{eq:digshift} with error $\epsilon/(12Z_*^2)$.

For the local change in \eqref{eq:digshift}, the two
arrays are $a_i,a_{i+1}$, with $a_r=0$. Their difference
is exactly the indicator of one retained interval in one
layer of one conjugate, by the hypothesis on $f_{r-i}-f_{r-i-1}$.
Write $T=\mathcal T$, $\beta=b_*$ and $k_0=\lceil T^{60}\rceil$.
Replace $X$ by a uniform $X'$ on the new side, where
\[
 c\in p\mathbb Z_{\ge0},\qquad \log(1+c)\le T,\qquad
 \Pr(\widetilde X'\ne\widetilde X+c\widetilde Y)
     \le\tau_{\rm sc}/4 .
\]
Write $T_0,T_1$ for the underlying variables of the two
other blocks, with $Y$ a function of $T_1$. Require
$(X,T_0,T_1)$ to have product law. The entries within
either block need not be independent.

In each block we have a uniform underlying variable
and jointly uniform auxiliary residues for its entries
together with an independent remainder as in
\eqref{eq:coupleblocks}.
The side of $X$ exceeds that
of $Y$ by at least $u$.
The translating entry may have
zero array.

In fact \eqref{eq:exfib} at $0,c$ compares the two
reduced sums at the same finite point.
We give details
of the adaptation so this assertion uses no stability.
Take the interpolation nodes $c_i$ negative as below.

For these and for lifts $0,\ldots,p-1$ use the original
side of $X$ after translation.
It is only in
\eqref{eq:exreturn} at $c$ that one uses the new side.
There couple $X$ before translation. Write $E_X,E_Y$ for
the auxiliary residue tuples of $X,Y$. The triangular map
\[
 (E_X,E_Y)\longmapsto(E_X+cE_Y,E_Y)
\]
preserves product measure, whether or not $c$ is a unit.
At the new side the first coordinate agrees with the
residue of $X'$ except for the exceptional event above
and the two coupling errors. These latter errors are
$o(\tau_{\rm sc})$ in the two applications below.
For all the ordinary nodes together the additional wrap
probability is $O_M((k_0+p)/u)$, by a single boundary strip
on the original side. Thus \eqref{eq:linktarget} applies
to each individual sum, with the same auxiliary coordinates.
The union of its exceptional sets for these $k_0+1$ sums
has weight at most $(k_0+1)e_{\rm sc}$.

A collision at the auxiliary prime between $c$ and a
node $c_i$ requires divisibility of the nonzero integer
$c-c_i$. Since $|c_i|\le k_0+2$, their total exceptional
weight is
\[
 \ll_M \Lambda^{-1}\sum_i\log|c-c_i|
 \ll_M k_0(T+\log(2k_0))/\Lambda .
\]
Use $\log H_s\ll_M T+\log(2k_0)$ in the Taylor matrix
estimate of \eqref{eq:exreturn}. This increases the required
height bound by at most a fixed power of $T$.

In this argument keep the same order
and parentheses throughout the successive changes.
In
\eqref{eq:linktarget} the original entries need only be
individually uniform.
At the auxiliary prime the ideal
entries are on independent coordinates after the shear,
so \eqref{eq:disjointassoc} there permits grouping the
two moving coordinates together.

Here are the full partitions for the loss estimate.
Let $T_0,T_1$ generate the first and second blocks.
Use $E_0',E_1'$ for their respective tuples of auxiliary
residues, $D_0',D_1'$ for the complementary indices in
\eqref{eq:coupleblocks}, and $E_Y$ for the coordinate
of $Y$ in $E_1'$.

For $0\le a<p$ set
$X_a=X+a\widetilde Y$ modulo the original side.
Conditionally on $(T_0,T_1)$ it is uniform.
Couple
$X_a$ in full periods with residue $E_a$ and quotient
$D_a$, independently of the two external couplings,
and put $E=E_a-aE_Y$.
The tuple
\[
 (E,D_a,E_0',D_0',E_1',D_1')
\]
has product law by translation for each fixed $E_Y$.
At the ordinary node $c_i$ the residue is
$E_a+(c_i-a)E_Y$ except for redraws, the mismatch
for $Y$ and wraps at $a,c_i$. The wraps contribute
$O_M((k_0+p)/u)$ in probability. For the two insertions
the full indices and their approximations are
\[
 \begin{array}{c|c|c}
 &\text{original}&\text{auxiliary}\\ \hline
 \infty&T_1&(E_1',D_1')\\
 a&(X_a,T_0)&(E_a,D_a,E_0',D_0').
 \end{array}
\]
The error in full partitions is bounded by
\eqref{eq:coupleblocks} and the identical entropy estimate
for $X_a$. This coupling need only be made for one $a$
at a time. In particular it never identifies the quotients
of $X$ and $X_a$.

Write $m_1$ for the sum of the function masses in the
second block including $Y$, and $m_2$ for that of $X$
and the first block.
Let $R_1,R_{2,a}$ be the reductions
of the two original full partitions.
These observations
are independent and together determine $(X,T_0,T_1)$,
since $Y$ is determined by $T_1$.

Thus
$R_1\boxplus R_{2,a}=R$ is independent of $a$.
In \eqref{eq:exinsert} the unchanged entries in the
second block contribute their masses times $H\beta$
at infinity, those in the first block their masses
times $L\beta$ at $a$.

This follows by splitting the
auxiliary indices in the table and using \eqref{eq:digitpair}
on the observed coordinates, \eqref{eq:resind} on the
others.
The plane contributes $H\beta m_Y+D_1$ and
$L\beta m_X$ respectively, up to the stated errors.

In the following local calculation only, write $k=k_0$,
$E_0=\beta^2T^{30}$ and take an integer
$q\ge2\lceil\beta^2T^6\rceil$. All inserted radii are at
most $q/2$. With $C$ the saturation of the reduction of
$W$, the insertion inequalities give
\begin{align*}
 H[C(a),R_1]&\ge kH\beta m_1+
             \sum_{v\in\mathbb F_p}O_v(q)-O(E_0),\\
 L[C(a),R_{2,a}]&\ge kL\beta m_2-O_a(q)-O(E_0),\\
 H[C(a),R]&\le kH\beta(m_1+m_2)+O(E_0).
\end{align*}

For the last line use the opposite of the full partition
as in \eqref{eq:ordopp}. Multiply the second inequality by
$H/L$ and add the first. Since
$[C(a),R_1]+[C(a),R_{2,a}]\le[C(a),R]$, this gives
\[
 \sum_{v\in\mathbb F_p}O_v(q)-\frac HL O_a(q)
 \ll (1+H/L)E_0 .
\]
The same $W$ and $q$ occur for every $a$. Thus we may
choose $O_a(q)\le p^{-1}\sum_v O_v(q)$, obtaining
\[
 (1-H/(Lp))\sum_{v\in\mathbb F_p}O_v(q)
 \ll (1+H/L)E_0 .
\]
Since $H/(Lp)\le e^{1/50}/2<1$, we have
$O_0(q)/(k\beta^2)\ll T^{-30}$, where $k=k_0$ in this
interpolation. Write $V_0,V_c$ for the original sums at
the two lifts. As $p\mid c$, their residue point is the
same. The value argument following \eqref{eq:exreturn}
gives
\[
 \max_{s=0,c} d\big(\overline{V_s},C(0)/(k\beta)\big)
 \le T^{-9}+
 \left(\frac{2O_0(q)+4\|W\|}{k\beta^2}\right)^{1/2}
 \ll_M T^{-9},
\]
where $W$ is the interpolant. Indeed
$\|W\|\ll k\beta\sqrt T+\sqrt{E_0}$ by \eqref{eq:exnorm},
so $\|W\|/(k\beta^2)\ll T^{-30}$ since $\beta\ge T^{1000}$.
Comparing both lifts to the same $C(0)/(k\beta)$ gives
$O_M(T^{-9})$ per change and $O_M(rT^{-9})$ in total.
Neither an insertion at $c$ nor \eqref{eq:exinf} is needed.
We now restore $k$ as the requested precision exponent.

For the first assertion in \eqref{eq:digshift}, take
$i=r-1,\ldots,0$ successively.
The earlier entries
are $X_l$, $l<i$.
The later entries are $W_l$, $l>i$,
including $W_r$ with array zero.
Put $X=X_i$,
$Y=W_{i+1}$, $c=S$.

The new input is $W_i$.
The wrap probability is at most $d/u$, since $S W_{i+1}$
is uniform on the multiples of $S$ and $N_i=M_i/u$.
The second block is generated by the independent
$X_l$ for $l>i$ and $W_r$.

Couple these independent variables in full periods modulo
$P^m$ and retain their quotients. Write $F_l$ for their
residue tuples, with $F_r$ coming from $W_r$. For $l>i$ set
\[
 E_r=F_r,\qquad E_l=F_l+S E_{l+1}\quad (l<r).
\]
This is an invertible triangular transformation over
$\mathbb Z/P^m\mathbb Z$. Thus the $E_l$ remain independent
and uniform, jointly independent of the quotients.
The probability of a redraw or wrap anywhere in this block
is at most
\[
 \eta=d(r+1)(Y_{\rm sc}^m/B_0+1/u).
\]
Off this event $E_l$ is the residue of $W_l$. The new
full index and the original one determine one another
there by $F_l=E_l-S E_{l+1}$ and the retained quotients.
Each conditional entropy is at most
$e_{\rm bin}(\eta)+\eta T$ since both index sets have
logarithmic size at most $T$. As $\eta=o(T^{-b})$ for
every fixed $b$, \eqref{eq:obsdist} proves the full
partition estimate in \eqref{eq:coupleblocks}. This gives
the first assertion by summation.

For the second assertion take $D=D_j$ and, for
$e=0,1$, define
\[
 V_r^e=eD,\qquad
 V_i^e=X_i+pV_{i+1}^e\bmod N_i\quad(i<r).
\]
For $e=0$ leave the last $X_{r-1}$ unchanged and omit
the zero terminal input.
For $e=1$ retain $D$ with zero
array.
The triangular bijection makes the new entries
jointly uniform and independent of $D$ for $i<r$.

Apply the same local change with $c=p$ in descending order.
For $i<r-1$ the translating entry has side
$N_{i+1}=N_i/S$. For $i=r-1$ only the case $e=1$ requires
a translation, by $pD$. Conditioning on the later variables,
\[
 \Pr(\text{wrap at }i)\le
 \begin{cases}
 dp/S & i<r-1,\\
 dpS^r/N_{r-1} & i=r-1.
 \end{cases}
\]
At each step the already transformed entries in the second
block are independent by triangularity. Their full period
couplings require only redraws, with probability at most
$d(r+1)Y_{\rm sc}^m/S^r$, since the possible extra side
$S^r$ is smaller than $N_{r-1}$. This too is $o(T^{-b})$
for every fixed $b$, and the same conditional entropy
estimate applies. Thus both reduced sums on the $V_i^e$
are $\simeq\Phi$.
Off the union of the two sets of wrap events we can
subtract the two recursions in the integers. Starting with
$\widetilde D$ at $r$, the difference is multiplied by $p$
at each step, whence
\[
 V_i^1=V_i^0+p^{r-i}D\pmod {N_i}.
\]

By continuity and independent addition we may therefore
replace $V_i^1$ by $V_i^0+p^{r-i}D\bmod N_i$. Since $V^0$
is jointly uniform independently of $D=D_j$,
\[
 \big(V^0,(V_i^0+p^{r-i}D\bmod N_i)_{i<r}\big)
 \ \stackrel{\rm law}{=}\ (X,\pi_j X).
\]
A matching of the joint fibers carries the two sums to
$\Phi,\pi_j\Phi$ simultaneously. The two chains involve
at most $2r$ changes, and the continuity errors can be
taken below $\epsilon/(24Z_*^2)$ in total. Since
$T^{-1}\le\epsilon^2$ and $r\le Z_*^3$, we also have
$rT^{-9}=o(\epsilon/Z_*^2)$. This proves \eqref{eq:digshift}
and hence $[\Phi,Y_j]\ge g-\epsilon$.

Put $U=Y_1\boxplus Y_2$. The stabilizer of $(E,H_1,H_2)$
fixes $U$. Take $l$ independent copies $R_i$ of the entire
reduced list $R$, jointly independent of $(E,H_1,H_2)$.
Equivariance gives $[R_i,U]=[R,U]$. To bound the sum of
these copies, write $R_i=\overline{B_i}$ for the reduction
of the corresponding independent block and put
$S_j=\boxplus_{i\le j}B_i$. In this calculation we associate both
sums of blocks from the left. Then for $j\ge2$,
\[
 [S_{j-1},B_j]=0,\qquad
 0\le[\overline{S_{j-1}},R_j]\le(2l^2)^{-1}.
\]
Indeed the lower bound follows by contraction. For the
upper bound use Lemma~\ref{res:locremove} with the added
list $B_j$, the other list $S_{j-1}$ and zero remaining
term. Equation~\eqref{eq:redsumerr} gives
\[
 d(\overline{S_j},\overline{S_{j-1}}\boxplus R_j)
 \le 1/l,\qquad
 d(\overline{S_l},\boxplus_{i\le l} R_i)\le(l-1)/l
\]
by contraction with successive addition from the left.
Orthogonality before reduction now gives
$\|\boxplus_i R_i\|\le\sqrt l\|R\|+1$. Hence
\[
 l[R,U]\le [\boxplus_i R_i,U]\le
      (\sqrt l\|R\|+1)\|U\| .
\]
Each of the at most $r\le Z_*^3$ independent summands
before reduction has squared norm at most $g+1$. Thus
\[
 \|R\|\le\sqrt{r(g+1)}\le2Z_*^3,\qquad
 l=\lceil Z_*^{4k+18}\rceil,\qquad
 \frac{\|R\|}{\sqrt l}+\frac1l\le Z_*^{-2k-4}=\epsilon .
\]
There are at most $lr$ entries, with total entropy
$\le dlrJ\log p\ll_M Z_*^{4k+27}$ since $p\le Z_*$.
Choose $c$ after fixing these powers. For instance take
the error per removed entry in Lemma~\ref{res:locremove}
at most $(2rl^2)^{-1}$ to obtain the preceding bound on
the pairing of blocks. Thus $[R,U]\le\epsilon\|U\|$.

For the order comparison above use the same
argument with the one independent term $C_s(D)$ in place
of $R$, bounding its squared norm by the integral of
$s^2$ plus one.
Thus
\begin{align*}
 2(g-\epsilon)&\le [\Phi,U]
   \le(\sqrt g+2\epsilon)\|U\|
   \le(\sqrt g+2\epsilon)^2+\|U\|^2/4,\\
 \operatorname{dist}(Y_1,Y_2)^2
 &=2\|Y_1\|^2+2\|Y_2\|^2-\|U\|^2\\
 &\le4/\mathcal T+8\epsilon+16\epsilon\sqrt g+16\epsilon^2
 \le Z_*^{-2k}.
\end{align*}
Here we used \eqref{eq:superpair}, Lipschitz continuity in the
first argument and $\|Y_j\|^2\le g+\mathcal T^{-1}$.
The joint law of $(A_1,A_2)$ is that of two independent
uniform lifts conditional on the first $r$ digits. Equivariance
therefore gives \eqref{eq:resample} for every realization of
this law.
\end{proof}

\paragraph{Merging by class.}
For each $b$ let $J_b$ be its set of pieces, $P_b$ their
flattened sum, $\widehat P_b$ the realization of the merged
function, and $B_b=\mathcal F((Z_i)_{i\in J_b})$.
In this paragraph $f_i$ includes the complementary pieces.
For the retained interval $I_j=(b_j,b_je^{\lambda_p}]$ put
\[
 d_{i,\tau,j}=\inf_{\mu\in I_j}
        f_{i,\tau}(\log(a_0/\mu)),\qquad
 u_{\tau,j}=\sum_{i\in J_b}d_{i,\tau,j}.
\]
The infima are integers. If $d_{i,\tau,j}>0$ then this piece
is positive throughout $I_j$ in that coordinate.

Separation
of the original starts, the gap before the complement and
the half-open subdivision of the complement force every other
piece of the class to vanish there in the same coordinate.
Consequently on the retained cell we have the exact identity
\[
 \one_{l<u_{\tau,j}}=\sum_{i\in J_b}\one_{l<d_{i,\tau,j}}
 \qquad(l\ge0).
\]
All terms vanish on the omitted subinterval.
This gives
the disjoint sum of the digit arrays $a_i$ used below.
The order of operations matters.
A cell straddling the cut
between two positive pieces can have both infima zero.

Its loss was counted among the boundary cells in
\eqref{eq:flatdist}.
\begin{proposition}[Merging the pieces of a class]
For\label{res:locmerge} the flattened pieces on the inputs of Section~\ref{part:205},
with the disjoint retained cells just described,
\[
 P_b\boxplus B_b\simeq\widehat P_b\boxplus B_b .
\]
Consequently \eqref{merge} holds at every prescribed fixed precision.
\end{proposition}
\begin{proof}
Suppress $b$. At an auxiliary prime couple the $Z_i$ and
$Y_b$ independently in full periods of $P^m$ as in
\eqref{eq:coupleblocks}.

Write $D_i,E$ for their
residue vectors in the conjugate coordinates, $F_0$
for the full partition of all the $D_i$ and their
independent remainders, and $T_i=E+D_i$.
The map $(E,(D_i)_i)\mapsto(E,(T_i)_i)$ is a bijection of
the product of the residue groups, so the $T_i$ are jointly
uniform. Conversely each $T_i$ separately is uniform given
$F_0$, since $E$ is independent of that observation.

They are compatible with $X_i$ since
$\Pr(\widetilde X_i\ne\widetilde Z_i+\widetilde Y_b)
\le d q'/q$.
This and the redraw probabilities are
within the allowed tolerance by the choice of $q'$.
The full partition of the original $Z_i$ differs
from $F_0$ by arbitrary precision in distance, by
the conditional entropy estimate of \eqref{eq:coupleblocks}.

Write $V(a,T)$ for the sum of the digit targets on
the conjugate coordinates, $m(a)$ for its mass, and
$A_K=\sum_{i\in K}a_i$ for the disjoint arrays.
Let $J=J_b$, $n=|J|$ and
\[
 U_K=\mathop{\boxplus}_{i\in J} V(A_{K\cup\{i\}},T_i),
 \qquad V=V(A_J,E).
\]
For $k\notin K$ put $D^{(k)}_i=T_i-T_k$ for $i\ne k$,
$D^{(k)}_k=T_k$. These again form a jointly uniform
tuple. Put $R_k=\boxplus_{i\ne k} V(a_k,D^{(k)}_i)$.
We claim
\begin{equation}\label{eq:mergechange}
 U_{K\cup\{k\}}=U_K\boxplus R_k .
\end{equation}

To see this, write $U'=U_{K\cup\{k\}}$. In the flat
of the original tuple, the increment is $a_k$ on
the coordinates other than $k$, disjoint from the
old functions there. Thus
\[
 \|U'\|^2=\|U_K\|^2+\|R_k\|^2,\qquad
 [U',U_K]=\|U_K\|^2 .
\]
The following two comparisons control the changed basis.
On the original tuple enlarge the functions of $U_K$ to
$A_J$ at $k$ and $A_{J\setminus\{k\}}$ elsewhere.
This is an enlargement since $k\notin K$.
In changing $T_i$ to $T_i-T_k$ the retained variable $T_k$
has the larger array. Thus the residue identity in the proof
of Lemma~\ref{res:sloctrans} applies. Each change is invertible
on the product group, so the next pair is again independent
and uniform. Hence the enlarged sum is unchanged on passing
to $D^{(k)}$.

It pairs
to zero with $R_k$ in the new coordinates.
The added
functions on the old coordinates pair nonnegatively
with $R_k$ by \eqref{eq:fixedpos} and superadditivity.
Thus $[U_K,R_k]\le0$.
Next split off the common
function $a_k$ from $U'$ on every coordinate.

This
common sum is again unchanged by the shear and pairs
with $R_k$ to $\|R_k\|^2$.
The remainder pairs
nonnegatively, so $[U',R_k]\ge\|R_k\|^2$.
It follows that
\[
 [U',U_K\boxplus R_k]\ge\|U'\|^2,\qquad
 \|U_K\boxplus R_k\|^2\le\|U'\|^2,
\]
which proves \eqref{eq:mergechange}.

Each $D_i^{(k)}$, $i\ne k$, is recorded by $F_0$, so
$[R_k,F_0]\ge(n-1)m(a_k)$ by the initial segment mass formula.
For $U_J$ change to $D^{(k)}$ for any fixed $k$.
The $k$th entry is independent of the entire observation
$F_0$ and the other entries are fixed over it.

They
can be included in its coordinate system by the
invertible change from $(D_i)_i$ to $D_k,(D_i-D_k)_{i\ne k}$.
In this basis $F_0$ is the sum of the full flags on the
independent differences, on $D_k$ and on the remainders.
The common $A_J$ on all coordinates is unchanged by these
shears. Each of the $n-1$ differences contributes $m(A_J)$
by \eqref{eq:digitpair}, whereas the entry $T_k$ contributes
zero by independence. Thus $[U_J,F_0]=(n-1)m(A_J)$.
By superadditivity in \eqref{eq:mergechange} and disjointness,
\[
 (n-1)m(A_J)\ge[U_\varnothing,F_0]+(n-1)\sum_{i\in J}m(a_i)
 =[U_\varnothing,F_0]+(n-1)m(A_J).
\]
Conversely $[U_\varnothing,F_0]\ge0$ by superadditivity
and the separate independence of each $T_i$ from $F_0$.

For each $i$, put $c_i=V(a_i,T_i)$, $c'_i=V(a_i,E)$.
We have $c_i\boxplus F_0=c'_i\boxplus F_0$ by the full
translation identity on the digit coordinates. Splitting
$V=c'_i\boxplus V(A_{J\setminus\{i\}},E)$ inside its
flat and using independence from $F_0$ gives
\[
 V\boxplus F_0=V(A_{J\setminus\{i\}},E)
                          \boxplus(c_i\boxplus F_0).
\]
Hence $[c_i,V\boxplus F_0]\ge\|c_i\|^2$ by
\eqref{eq:fixedpos}. Consequently
\[
 [U_\varnothing\boxplus F_0,V\boxplus F_0]
 \ge\sum_i\|c_i\|^2+\|F_0\|^2 .
\]
By the zero pairing just proved and disjointness of the
functions, the right side is the squared norm of either sum.
Hence the sums agree. The empty class gives zero directly.

To pass back to the original flags, put
$D=P_b\boxplus B_b$ and $D'=\widehat P_b\boxplus B_b$.
Apply Lemma~\ref{res:sraymixed} to $D,D'$ and $D\boxplus D'$
with the same residue choices at repeated inputs.
The total exceptional weight is at most $3e_{\rm sc}<1$.
The number of terms and the entropy of the common partition
are polynomial in $Z_*$, so the hypotheses hold on increasing
the scale exponent. At one remaining prime put
$J_0=V\boxplus F_0$ and
$\rho=e_{\rm sc}+2d(\overline{B_b}_P,F_0)$.
The three reductions are within $\rho$ of $J_0,J_0,2J_0$,
respectively, by the equality just proved and contraction.
Norm preservation therefore yields
\[
 \begin{aligned}
 d(D,D')^2
 &=2\|D\|^2+2\|D'\|^2-\|D\boxplus D'\|^2\\
 &\le4(\|J_0\|+\rho)^2-(2\|J_0\|-\rho)_+^2\\
 &\le12\|J_0\|\rho+4\rho^2 .
 \end{aligned}
\]
Here $\|J_0\|\le\sqrt{m(A_J)}+\|F_0\|$ is polynomial
in $Z_*$ and $\rho$ can be made smaller than any prescribed
inverse power. This proves the assertion for one class
as in \eqref{eq:fulltranslate}. Regrouping by independent
classes gives
\[
 d(P^{\rm fl}\boxplus B,\widehat P\boxplus B)
 \le\sum_b d(P_b\boxplus B_b,\widehat P_b\boxplus B_b).
\]
For $I\le Z_*$ take the error at each class at most
$Z_*^{-a-1}$. The sum is then at most $Z_*^{-a}$,
which proves \eqref{merge}.
\end{proof}

\subsection{Operations on stable lists}\label{sec:stablelists}\label{part:228}
The reduction of an independent sum and the removal inequality
\eqref{eq:resremove} need no stability hypothesis. We can
therefore apply them in the proof of \eqref{eq:digshift} in
Section~\ref{sec:digits}. We invoke \eqref{eq:stabres} when
changing the variables of a list, with the precision convention
of Section~\ref{sec:localrules}.

\begin{lemma}[Reduction of independent sums]
For\label{res:locind} $n\le Z_*^b$ with fixed $b$, let $V_1,\ldots,V_n$
be realizations on independent boxes. Then
\[
 V=\mathop{\boxplus}_{i=1}^n V_i
 \quad\Longrightarrow\quad
 \bar V\simeq\mathop{\boxplus}_{i=1}^n\overline{V_i}.
\]
\end{lemma}
\begin{proof}
The empty sum is zero, so take $n\ge1$.
First check the radius for a single $V_i$. Choose a prime
outside the exceptional set of \eqref{eq:linktarget} for
this term alone. Use the jointly uniform tuple of $d$ residues
from full periods, and denote the target by $Z_i$.
Put $R=\sqrt{\mathcal T}$ and clip $V_i$ to $[-R,R]$,
obtaining $V_i^R$. Reduction preserves the weight law.
Since $x\mapsto (|x|-R)_+$ is $1$-Lipschitz, the joint law
of the reduction and $Z_i$ gives
\[
 d(V_i,V_i^R)\le e_{\rm sc}+
 \left(\int (|x|-R)_+^2\,\dd\mu_{Z_i}(x)\right)^{1/2}.
\]
Apply Lemma~\ref{res:intgauss} with $L=d$, depth $m_i$,
$M_0=1$ and $S=\mathcal T$. The entries decrease in the
digit index and $m_i\log P\le\mathcal T$. The comparison
variance is $\sigma_i^2=d m_i\log P\le Z_*^3$ for large $x$.
In particular $\|V_i\|\le\sigma_i+e_{\rm sc}\le Z_*^2$.

Use \eqref{eq:budgettail} with the convex function
$x\mapsto (|x|-R)_+^2$. For $X\sim N(0,\sigma^2)$ with $\sigma>0$,
\[
 \mathbb E (|X|-R)_+^2
 \le e^{-R^2/(4\sigma^2)}\mathbb E[X^2e^{X^2/(4\sigma^2)}]
 =2^{3/2}\sigma^2e^{-R^2/(4\sigma^2)} .
\]
Given $h>0$, take $c>2b+2h+10$ and $c\ge20$. For any sublist
sum $W$, add its clipped terms with exactly the same parentheses.
After centering, its radius is at most $2nR\le\mathcal T$,
since $2n/\sqrt{\mathcal T}\le 2Z_*^{b-(c+2)/2}=o(1)$.
By contraction of addition and centering, its distance $\xi$ from $W$ satisfies
\[
 \mathcal T\xi\le
 \mathcal T Z_*^b\left(e_{\rm sc}
 +2^{3/4}Z_*^{3/2}\exp(-\mathcal T/(8Z_*^3))\right)
 =o(Z_*^{-2h}).
\]
Zero variance contributes no Gaussian error. No common auxiliary
prime for different sublists is needed.

At any addition let $V,W$ be the two sums on disjoint sublists.
Write $V=V_{i_j}\boxplus\cdots\boxplus V_{i_1}$ and put
$S_0=0$, $S_l=V_{i_l}\boxplus S_{l-1}$. By
\eqref{eq:disjointassoc} we have $S_j=V$ before reduction.
Apply \eqref{eq:linkstrip} with
\[
 (y,u)=(V_{i_l},0),\qquad (z,w)=(S_{l-1},W).
\]
The first pair belongs to the family up to the prescribed error.
The second is independent of it, and all norms are at most
$nZ_*^2\le\mathcal T$. Hence by summing the inequalities,
\[
 [V,W]=0,\qquad
 0\le[\bar V,\bar W]\le n(\gamma+3\mathcal T\xi).
\]
The lower bound follows by contraction. Thus
\eqref{eq:redsumerr} and contraction at each addition give
a total error at most
$(n-1)\sqrt{2n(\gamma+3\mathcal T\xi_{\max})}$,
where $\xi_{\max}$ is the largest distance above. This is
$o(Z_*^{-k})$ for $h>k+2b+1$ since
$\gamma\le\mathcal T^{-c}$. The proof works for each fixed
choice of parentheses on the reduced side.
\end{proof}
In particular, suppose $X$ and $X'$ are internally independent
lists of the same length $1\le n\le Z_*^b$ and, for every $i$,
\[
 \mathrm{Stab}_r(a_i,\delta),\qquad
 \Pr\{R_r(X_i)\ne R_r(X'_i)\}\le\tau_{\rm sc}/8 .
\]
Writing $V(X)=\boxplus_i a_i(X_i)$, we have
\[
 d\big(\overline{V(X)},\overline{V(X')}\big)
 \le 2(n-1)\sqrt2\,Z_*^{-h}+n\delta.
\]
Indeed, for any prescribed $h>0$ use the clipping estimate
in Lemma~\ref{res:locind} with $h'=h+b+2$ in place of $h$,
choosing $c>2b+2h'+10$ and $c\ge20$ from the outset. Then
\[
 n(\gamma+3\mathcal T\xi_{\max})
 \le Z_*^b\big(\mathcal T^{-c}+o(Z_*^{-2h'})\big)
 \le Z_*^{-2h}.
\]
Thus the lemma applies separately to both lists with
error at most $(n-1)\sqrt2\,Z_*^{-h}$ each.
Contraction with the same parentheses bounds the distance
between the sums of reductions by the sum of the distances
in \eqref{eq:stabres}. This implication uses only the stated
individual stability estimates.

\begin{lemma}[Removal of independent summands]
Let\label{res:locremove} $V,W$ be sums as in Lemma~\ref{res:locind}.
Let $U$ be centered with zero invariant projection and
polynomially bounded norm. Assume all supports are finite.
If the boxes of $V$ are jointly independent of the combined
observation supporting $U$ and $W$, then
\begin{equation}\label{eq:resremove}
 [\overline{V\boxplus U},\bar W]\lesssim_0[\bar U,\bar W].
\end{equation}
No independence between $U$ and $W$ is required.
\end{lemma}
\begin{proof}
Write $S_0=U$, $S_j=V_j\boxplus S_{j-1}$. By
\eqref{eq:disjointassoc}, $S_n=V\boxplus U$.
Choose $b$ so the two lengths and $\|U\|$ are at most $Z_*^b$.
Then $\|S_{j-1}\|\le Z_*^b(1+Z_*^2)$ and $\|W\|\le Z_*^{b+2}$.
Take $h>k+b$, then $c$ as in Lemma~\ref{res:locind}.
The pair $(V_j,0)$ is covered by the finite family, and
$V_j$ is independent of the joint support of $(S_{j-1},W)$.
Thus \eqref{eq:linkstrip} applies with
$(y,u,z,w)=(V_j,0,S_{j-1},W)$ and $\rho=\mathcal T$.
The preceding clipping estimate for $W$ gives
$\gamma+3\rho\xi\le Z_*^{-h}$, whence
\[
 [\bar S_j,\bar W]-[\bar S_{j-1},\bar W]\le Z_*^{-h}.
\]
Summing gives \eqref{eq:resremove} without commuting reduction
with the sum of dependent terms.
\end{proof}

\paragraph{Changing sides.}
For $r\le Z_*^3$ take powers of $p$ of sizes
\[
 Q_0=p^{\lceil Z_*^4\rceil},\quad
 Q_1=Q_0\Upsilon^2,\quad Q_2=Q_0\Upsilon^4 .
\]
They satisfy the side conditions in Section~\ref{sec:digits},
including $Q_2\Upsilon\le q_{\max}$.
The lower bound follows
from $m\log Y_{\rm sc}=O(Z_*\log x)$,
$\log\Upsilon=O(\log x)$.
Write $N\le Z_*^b$ for the number of boxes, with $b$ fixed,
and let $G$ be the identity or the matrix in
\eqref{eq:chainshear}. It acts on the box index, leaving the
integral basis index fixed. Stability below means
\eqref{eq:stabres} to the precision required by
Section~\ref{sec:localrules}.
\begin{lemma}[Change of sides for stable lists]\label{res:slocsides}
Let
$X,W_1,W_2$ be three lists on admissible sides, each list
internally independent, with
\[
 \Pr\{R_r(W_{\nu,i})\ne(GR_r(X))_i\}\le\tau_{\rm sc}/16
            \qquad(\nu=1,2).
\]
There is no independence hypothesis between the lists.
For arrays stable at $r$ digits, reduced pairings on
$(X,W_\nu)$ agree to arbitrary precision with those on lifts
of $(B,GB)$, where $B$ is uniform modulo $p^r$. The new sides
may be $Q_0,Q_1,Q_2$ or $q_{\max}$, with any coupling preserving
the product law within each list and the given low digits.
For a common stable array $s$ repeated on every box,
$\overline{s(X)}\simeq\overline{s(W_\nu)}$.
\end{lemma}
\begin{proof}
Take
a tuple $B$ of independent uniform low digits by full periods
from $X$, completing on remainders with fresh random digits.
We may choose the separation so that at each input
\[
 \Pr\{B_i\ne R_r(X_i)\}\le d/\Upsilon^2
                \le \tau_{\rm sc}/(32\max(1,N)).
\]
Thus $(GB)_i$ disagrees with $R_r(W_{\nu,i})$ with
probability at most $\tau_{\rm sc}/16+\tau_{\rm sc}/32$,
by the union bound on the initial errors.
Since $\det G=1$,
$GB$ is itself uniform on the product.

Lift $B,GB$ to
tuples $X^*,W^*$ on any of the displayed power sides
or the largest side by adjoining fresh independent high
digits.
By \eqref{eq:stabres} and the preceding addition
argument we may replace either $(X,W_\nu)$ by $(X^*,W^*)$
in a reduced pairing to arbitrary precision.

Indeed, writing $A,C$ and $A^*,C^*$ for the two pairs of
reduced sums, Lemma~\ref{res:netquad} gives
\[
 |[A,C]-[A^*,C^*]|
 \le d(A,A^*)\|C\|+\|A^*\|d(C,C^*).
\]
If the two norms are at most $Z_*^b$, use distance errors
at most $Z_*^{-k-b-1}$ for pairing error at most $Z_*^{-k}$.
For any prescribed coupling of the lifts, sample their
conditional joint law given $B$ on a common refinement.
It has the prescribed product marginals within the two lists.
The disagreement probabilities depend only on the low digits
and remain at most $3\tau_{\rm sc}/32<\tau_{\rm sc}/8$.

For a repeated common array $s$ the reduced sum is unchanged
to this precision by the matrix itself. For the nonidentity
case take a product tuple $T$ with low digits $B$, side $Q_0$
on the first box and $Q_1$ elsewhere. Add the first box in
turn to each other box modulo $Q_1$. Each step is a bijection
of the product and induces the required addition modulo $p^r$.
For each step group the affected pair first on both sides
by \eqref{eq:disjointassoc} before reduction. By
\eqref{eq:arrayshear} and contraction the two sums differ
by at most $Z_*^{-k-b-2}$ at the chosen precision.
Thus the initial and final reduced sums differ by at most
$(N-1)Z_*^{-k-b-2}$. Compare them respectively to the sums
on $X,W_\nu$ by the distance estimate following
Lemma~\ref{res:locind}, since the final low digits are $GB$.
\end{proof}
\paragraph{Increasing an array.}
Write $a(X)=\boxplus_i a_i(X_i)$ for a list and use $s(X)$
when all entries use the same array $s$.
\begin{lemma}[Monotonicity for stable arrays]
Use\label{res:locincrease} the admissible sides and internally independent lists
of the preceding coupling. Suppose $a_i,s,c_i$ are stable
at depth $r$, with
\[
 a_i\le s,\qquad
 \Pr(R_r(W_i)\ne (GR_r(X))_i)\le\tau_{\rm sc}/16
 \quad\text{for all }i .
\]
Then
\begin{equation}\label{eq:incstable}
 [\overline{a(X)},\overline{c(W)}]\lesssim_0
 [\overline{s(X)},\overline{c(W)}]
\end{equation}
One may use $W_1$ on the left and $W_2$ on the right if
each satisfies the displayed condition. This includes $G=1$.
\end{lemma}
\begin{proof}
The following argument
uses the comparisons of a full partition and its
translates, which we detail below.

By Lemma~\ref{res:slocsides} we can work on independent tuples
$E,D$ with low digits uniform modulo $p^r$, and $X$
with low digits $E+D$.
Put the test $c(W)$ on fresh
lifts of $G(E+D)$ to the largest side.
In this description
one first couples $X$ to uniform low digits, then samples
$D$ independently and uses their difference for $E$.

Take the side of $E$ to be $Q_1$, that of $D$ to be $Q_0$,
and use $X=E+\widetilde D\bmod Q_1$.
The tuples $X,D$
are independent, so
\begin{align*}
 [\overline{a(X)},\overline{c(W)}]
 &\lesssim_0 [\overline{a(X)\boxplus s(D)},\overline{c(W)}]\\
 &\simeq [\overline{a(E)\boxplus s(D)},\overline{c(W)}].
\end{align*}

Indeed $D$ is independent of $W$, since the conditional
law of $W$ given $(E,D)$ below depends only on $X$, which
is independent of $D$. Thus
\[
 [\overline{s(D)},\overline{c(W)}]\ge[s(D),c(W)]=0
\]
by contraction and independence. Write $A=a(X)$, $S=s(D)$
and $C=\overline{c(W)}$. The two independent lists together
satisfy the estimate of Lemma~\ref{res:locind} at the addition
of $A$ and $S$. Hence
\[
 \begin{aligned}
 d(\overline{A\boxplus S},\bar A\boxplus\bar S)^2
 &\le 2[\bar A,\bar S]\simeq0,\\
 [\bar A\boxplus\bar S,C]&\ge[\bar A,C]+[\bar S,C]\ge[\bar A,C].
 \end{aligned}
\]
This gives the first step since $\|C\|\le NZ_*^2$.
For the second, group
the terms on the independent pairs $(E_i,D_i)$ before reduction.
The pairs $(X_i,D_i)$ are likewise independent. Use
\eqref{eq:arrayshear} on each pair and contraction under
addition and reduction.
For the last comparison use $W'= \widetilde{R_r(GD)}+
p^r\widetilde H$ with fresh independent high digits $H$.

Use $W=W'+G\widetilde E\bmod q_{\max}$ in the preceding
calculation.
This is a uniform completion of $G(E+D)$
modulo $p^r$, independent of $E$ as a tuple, since $G$
has determinant one.
Since $G$ acts bijectively modulo $p^r$, $W'$ is uniform
on the product of the largest boxes and independent of $E$.
Each coordinate of $G\widetilde E$ is a sum of at most two
representatives of side $Q_1$. Thus for each $i$,
\[
 \Pr\{\widetilde W_i\ne\widetilde W'_i+(G\widetilde E)_i\mid E\}
 \le 2d Q_1/q_{\max}\le 2d/\Upsilon^3\le\tau_{\rm sc}/4 .
\]
Apply \eqref{eq:fulltranslate} to $W',W$ with observation $E$.
Indeed $H(E)=Nd\log Q_1\le Z_*^{b+6}$ for large $x$
by $\log p,\log\Upsilon=O(\log x)$. Also
$\|a(E)\boxplus s(D)\|\le 2NZ_*^2$, so distance error
$Z_*^{-k-b-4}$ suffices for pairing error $o(Z_*^{-k})$.
The translation inequality \eqref{eq:oppositemove} below
with $u=\mathcal F(E)$, $\alpha=a(E)\boxplus s(D)$,
$\beta=c(W)$ and $\beta'=c(W')$ bounds the last pairing by
\[
 [\overline{a(E)\boxplus s(D)},\overline{c(W')}]
 \lesssim_0[\overline{s(D)},\overline{c(W')}].
\]
Here we used Lemma~\ref{res:locremove}.
Conditionally on $(E,D)$ the variable $W'$ is uniform on the
fiber above $GR_r(D)$. Since $p^r$ divides $Q_1$ and $q_{\max}$,
translation by $G\widetilde E$ maps this fiber bijectively to
the one above $GR_r(X)$. Hence $W$ given $X$ is uniform on
the latter fiber. The two pairs $(X,W)$ and $(D,W')$ have
the prescribed laws with first sides $Q_1$ and $Q_0$,
respectively. Equivariance and the coupling give \eqref{eq:incstable}.
\end{proof}

\paragraph{Full observations and a translation.}
We justify the cancellation used here.
Take two opposite
rational partition paths $u,u'$, for instance the full paths
with jumps at $1,-1$ on a block in a fixed product indexing.
One may also take products on disjoint blocks with the same
nonnegative coefficients on the two sides, by
\eqref{eq:disjointmetric}.

It matters here that both directions
are paths, since we use the isometry \eqref{eq:twocol} at the
original origin and the vanishing of both offsets.
\begin{lemma}[Reduction along a partition line]
For\label{res:slocline} the opposite paths $u,u'$ above, $\bar u,\bar u'$ are
opposite at the chosen origin. If $x$ is parallel to their
original line, then for $w\in\{u,u'\}$,
\[
 [\bar x,\bar w]=[x,w],\qquad
 \overline{x\boxplus w}=\bar x\boxplus\bar w .
\]
\end{lemma}
\begin{proof}
At the new origin take $S=u_t$ and $m=\iota_v c_S$ in
\eqref{eq:walkopposition}. By \eqref{eq:linkfirst},
\[
 [\bar u,\one_{\bar S}-r(S)]+
 [\bar u',\one_{\bar S}-r(S)]\le0 .
\]
For $T>0$ let $g_T(s)=\max(-T,\min(T,s))$. For either
$w=u$ or $w=u'$ let $(X,Y)$ have the joint weight law of
$\bar w,\bar u$. Since $\mathbb E X=0$ and $\mathbb E|X|<\infty$,
Fubini's theorem gives
\[
 \begin{aligned}
 \int_{-T}^T[\bar w,\one_{\bar S}-r(S)]\,\dd t
 &=\mathbb E\left(X\int_{-T}^T\one_{\{Y\ge t\}}\,\dd t\right)\\
 &=\mathbb E\big(X(T+g_T(Y))\big)
 =[\bar w,g_T(\bar u)] .
 \end{aligned}
\]
Here $S=u_t$ and the convention at a jump does not affect the
integral. Thus
\[
 [\bar u,g_T(\bar u)]+[\bar u',g_T(\bar u)]\le0,\qquad
 \mathbb E|Y-g_T(Y)|^2=\mathbb E(|Y|-T)_+^2\longrightarrow0 .
\]
By Cauchy--Schwarz the pairings converge to those with $\bar u$.
Since $\|\bar u'\|=\|\bar u\|$, we obtain
\[
 -\|\bar u\|^2\le[\bar u',\bar u]\le-\|\bar u\|^2 .
\]
Thus $\bar u,\bar u'$ are opposite, also for this origin.
If $x$ is parallel to the original line, contraction and
\eqref{eq:superpair} give
\[
 0=[x,u]+[x,u']\le[\bar x,\bar u]+[\bar x,\bar u']
 \le[\bar x,\bar u\boxplus\bar u']=0 .
\]
Both increases are nonnegative, so each vanishes. In particular
$\bar x$ is parallel to the reduced line, and for either direction $w$
\[
 d(\overline{x\boxplus w},\bar x\boxplus\bar w)^2
 \le 2\big([\bar x,\bar w]-[x,w]\big)=0
\]
by \eqref{eq:redsumerr}.
\end{proof}
For $x$ parallel to $u,u'$, apply \eqref{eq:walkopposition}
at $m=\iota_v x$. By \eqref{rayineq},
\[
 0=[u,x]+[u',x]\le b_v(u,m)+b_v(u',m)\le0 .
\]
Thus $b_v(u,\iota_v x)=[u,x]$ and likewise for $u'$.
Thus for
\emph{every} centered $y$, \eqref{eq:rayplus} gives
\begin{equation}\label{eq:fullforward}
 b_v(y,\iota_v(x\boxplus u))\ge b_v(y,\iota_v x)+[y,u].
\end{equation}
Since $x\boxplus u$ is still parallel to the line,
the reverse step with $u'$ gives the upper bound
$b_v(y,\iota_v x)-[y,u']$. When $[y,u]+[y,u']=0$ we get
\begin{equation}\label{eq:fullray}
 b_v(y,\iota_v(x\boxplus u))=b_v(y,\iota_v x)+[y,u]
\end{equation}
with both flags parallel to the same line.
Also
$b_v(y\boxplus u,m)\ge b_v(y,m)+b_v(u,m)$
when $y$ is parallel to the line.
In fact
$D_o(tu,y)=t(b_v(u,\iota_v y)-[u,y])=0$, so
\eqref{eq:rayrev} gives $D_o(y,tu)=0$ on letting
$s\downarrow0$.

At fixed $t>0$ apply \eqref{eq:farpoint}
first with bounded centered truncations of $u$, then pass
to $u$ by continuity in the flag metric.
The remaining
error $d(o,m)^2/(2t)$ tends to zero as $t\to\infty$.

\begin{lemma}[Comparison using two opposites]
Suppose\label{res:slocopposite} $u,u'$ and $u,u''$ satisfy Lemma~\ref{res:slocline}.
Let $\alpha,\beta'$ be parallel to $u,u'$, and $\beta$
parallel to $u$ and another opposite $u''$. Then
\begin{equation}\label{eq:oppositemove}
 [\bar\alpha,\bar\beta]\le[\bar\alpha,\overline{\beta'}]+
 \|\alpha\|\,d(\beta\boxplus u,\beta'\boxplus u).
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{res:slocline} both sums with $u$ commute with
reduction, each by its own opposite. Thus
\begin{align*}
 [\bar\alpha,\bar\beta]+[\bar\alpha,\bar u]
 &\le[\bar\alpha,\overline{\beta\boxplus u}]\\
 &\le[\bar\alpha,\overline{\beta'\boxplus u}]
       +\|\alpha\|d(\beta\boxplus u,\beta'\boxplus u)\\
 &=[\bar\alpha,\overline{\beta'}]+[\bar\alpha,\bar u]
       +\|\alpha\|d(\beta\boxplus u,\beta'\boxplus u).
\end{align*}
To justify the last equality, put $A=\bar\alpha$, $B=\overline{\beta'}$,
$V=\bar u$, $V'=\overline{u'}$. Both $A$ and $B$ are parallel
to $V,V'$ by Lemma~\ref{res:slocline}. In particular
$[A,V']=-[A,V]$. Lemma~\ref{res:sabsTrans} gives the reverse
translation, whence
\[
 [A,B]=[A,(B\boxplus V)\boxplus V']
 \ge [A,B\boxplus V]-[A,V].
\]
The reverse inequality is \eqref{eq:superpair}. No common
opposite for $\beta$ and $\beta'$ is required.
\end{proof}

For the application to $u=\mathcal F(E)$, place $E$ and $(D,H)$
on disjoint blocks by matching the equal fibers of their joint
uniform law. Write $u'$ for the negative full path on the first
block in this indexing. For $x$ supported on the first block
and $y$ supported on the second with $\Pi y=0$, we have
\[
 [x,u]+[x,u']=0,\qquad
 [y,w]=[y,w^\circ]=0\quad(w=u,u')
\]
by \eqref{eq:fullparallel}, \eqref{eq:perpsplit} and
\eqref{eq:disjointzero}. Superadditivity now gives
\[
 0\le[x\boxplus y,u]+[x\boxplus y,u']
 \le[x\boxplus y,u\boxplus u']=0 .
\]
Apply this to $x=a(E)$ and $y=s(D)$, and also to $x=0$ and
$y=c(W')$. For $c(W)$ repeat the construction with the
independent pair $E,W$. Transport back by the two respective
permutations. Both positive paths are $u=\mathcal F(E)$,
although their opposites can differ.

For clarity, the distance required in \eqref{eq:oppositemove}
is small by the following full-partition version of
\eqref{eq:arrayshear}.
\begin{lemma}[Translation with a full observation]
Let\label{res:loctranslate} $U,V$ be tuples of uniform boxes, independent within each
tuple, on possibly different admissible sides. Suppose $E$ is
a finite random variable independent of $U$, with
$H(E)\le Z_*^b$ for fixed $b$. Assume each tuple has at most
$Z_*^b$ entries. For each $i$ assume there is
an integral function $f_i$ such that
\[
 \Pr\{\widetilde V_i\ne\widetilde U_i+f_i(E)\}
              \le\tau_{\rm sc}/4 .
\]

Then for the same admissible array list $a$ on both tuples,
\begin{equation}\label{eq:fulltranslate}
 a(U)\boxplus\mathcal F(E)\simeq
 a(V)\boxplus\mathcal F(E).
\end{equation}
\end{lemma}
\begin{proof}
At a good auxiliary prime couple $U$ in full periods to
independent uniform residues, jointly independent of $E$.
Translate each by the conjugate reductions of $f_i(E)$.
The compatibility error for the $i$th box is at most
\[
 d/Y_0+\Pr\{\widetilde V_i\ne\widetilde U_i+f_i(E)\}
 \le d/Y_0+\tau_{\rm sc}/4.
\]
This bound is needed separately for each box.

Here is the equality of the residue targets in detail. Write
$R$ for the full tuple of reference residues, $g(E)$ for the
tuple of reduced translations and $Z(R)$ for the sum of the
digit flags. Introduce a fresh independent uniform tuple $D$
on the same product of cyclic groups. Then
\[
 \begin{aligned}
 Z(R)\boxplus U_P(D,E)
 &=Z(R+D)\boxplus U_P(D,E)\\
 &=Z(R+g(E))\boxplus U_P(D,E).
 \end{aligned}
\]
For the first equality use $(R,D,E)$ and for the second put
$R'=R+g(E)$, $D'=D-g(E)$. For each value $e$ of positive
probability and each $r,s$ in the product group $\Gamma$,
\[
 \Pr(R'=r,D'=s\mid E=e)
 =\Pr(R=r-g(e),D=s+g(e)\mid E=e)=|\Gamma|^{-2}.
\]
Thus $R',D',E$ are independent, $R'+D'=R+D$ and
$U_P(D',E)=U_P(D,E)$ since the two observed tuples determine
one another.

In each product splitting, separate $U_P(E)$ from the full
observation of the uniform translating tuple. For each coordinate
of depth $m_i$, slice the array and the constant array one at
the same heights as in Lemma~\ref{res:sloctrans}. On every
slice the segment lengths satisfy $j\le m_i$, so apply
\eqref{eq:carry} with $k=m_i$ and exponent zero. The product
identity \eqref{eq:digitpair} on the independent coordinates
reassembles the slices. This proves both equalities above.

At the two ends $D$ is independent of $(R,E)$ jointly.
As $U_P(D)$ is a generating flag, $\Pi U_P(D)=0$ by the
proof of Lemma~\ref{res:absind}. Hence translation by
$U_P(D)$ preserves distances on the entire other block
by the calculation following \eqref{eq:resind}. Removing
this common summand gives
\[
 Z(R)\boxplus U_P(E)=Z(R+g(E))\boxplus U_P(E).
\]

This argument allows nonuniform $E$ in the translation
identity \eqref{eq:knowndigit} with unit multipliers equal
to one. The same observation is retained once for the list.
Put $B=a(U)\boxplus\mathcal F(E)$ and
$C=a(V)\boxplus\mathcal F(E)$. For precision $Z_*^{-k}$
choose $c$ with $2Z_*^b\le\mathcal T$ and
$(c+2)(c+6)>2k+1$. Apply Lemma~\ref{res:sraymixed} to
$B,C,B\boxplus C$ using the same residues at repeated inputs.
The exceptional weight is at most $3e_{\rm sc}<1$ and
$d/Y_0+\tau_{\rm sc}/4\le\tau_{\rm sc}$.
The three targets are $J,J,2J$ for
$J=Z(R)\boxplus U_P(E)$. By \eqref{eq:digitpair},
\[
 \|J\|\le\sum_i\sqrt{dm_i\log Z_*}+\sqrt{H(E)}
 \le\mathcal T^2 ,
\]
where $m_i\le n_*$ is the depth of entry $i$.
Reduction preserves each norm. Thus the errors in the
three norms relative to $\|J\|,\|J\|,2\|J\|$ are at most
$e_{\rm sc}$. With $j=\|J\|$ we have
$\|B\boxplus C\|^2\ge (2j-e_{\rm sc})_+^2
\ge4j^2-4je_{\rm sc}$, so
\[
 \begin{aligned}
 d(B,C)^2
 &=2\|B\|^2+2\|C\|^2-\|B\boxplus C\|^2\\
 &\le (12\|J\|+5e_{\rm sc})e_{\rm sc}
 \le17\mathcal T^2e_{\rm sc}\le Z_*^{-2k}
 \end{aligned}
\]
for large $x$. This proves \eqref{eq:fulltranslate}.
\end{proof}

In Lemma~\ref{res:locincrease} the wrap
probability is at most $2d(\#\text{boxes})Q_1/q_{\max}$.
This proves the asserted comparison.

\section{Disjoint chains and the complementary observation}\label{split:exchange}
We complete the stability argument of Section~\ref{sec:residue}
by comparing arrays supported on disjoint chains. We then
bound the pairing by the mass of the second list in
Proposition~\ref{res:locmass} and prove the auxiliary estimate
of Lemma~\ref{res:jsplit}.

\subsection{Disjoint chains and exchange of two increments}
\label{sec:chainexchange}\label{part:229}
To bound the pairing of arrays on disjoint chains in
Section~\ref{sec:localrules}, we exchange two increments
between independent boxes. Iteration leaves pairs with
one zero entry, to which Lemma~\ref{res:locremove} applies.

Start with two indicator arrays $a_f,a_{f'}$ on disjoint sets
of chains, using the same independent boxes. Put
\[
 r_1=\sum_{\tau,j} f_{\tau j},\qquad
 r_2=\sum_{\tau,j} f'_{\tau j},\qquad r_1+r_2\le Z_*^3 .
\]
For now take sides admitting $r_1+r_2$ digits. We use only
the total-depth comparison of Section~\ref{sec:digits}.

In each array order the individual
increments so that each initial segment still consists of
initial segments in every cell.
Denote these indicators by
$F_0,\ldots,F_{r_1}$ and $G_0,\ldots,G_{r_2}$.

Take $n\le Z^b$ for a fixed $b$.
On each of $n$ independent boxes of side $Q_0$ place an index
$(i,j)$ indicating the pair $F_i,G_j$. For a multiset $M$
of indices let $\Phi(M)$ be the pairing between the reductions
of the corresponding two sums. This is well defined by
permutation equivariance and the disjoint product identities.
Allow up to $n+r_2+1$ boxes. The elementary operations are
\begin{align}
 \Phi(M)&\lesssim_0\Phi(M\cup\{(i,j)\}),\label{eq:exadd}\\
 \Phi(M\cup\{(i,j)\})&\lesssim_0\Phi(M)
                       \qquad(ij=0),\label{eq:exdel}\\
 \Phi(M\cup\{(i+1,j+1),(i,j)\})
 &\lesssim_0\Phi(M\cup\{(i+1,j),(i,j+1)\}).
 \label{eq:exswap}
\end{align}
For \eqref{eq:exadd} denote the old sums before reduction by
$A,B$ and the added flags by $C,D$. Lemma~\ref{res:locind}
and superadditivity give
\[
 \Phi(M\cup\{(i,j)\})\gtrsim_0
 \Phi(M)+[\bar A,\bar D]+[\bar C,\bar B]+[\bar C,\bar D].
\]
Reduction increases each pairing. Before reduction the first
two cross terms vanish by independence, and the last is
$\simeq[F_i,G_j]_0=0$ by Lemma~\ref{res:sloccommon} and
disjointness of the chains.
For \eqref{eq:exdel} apply \eqref{eq:resremove} to the
only possible nonzero new term.

For \eqref{eq:exswap} put $h=r_1+r_2$.
Lemmas~\ref{res:locincrement} and~\ref{res:locsample}
apply separately to every $F_i,G_j$ at depths $i,j$,
respectively. Agreement modulo $p^h$ implies both required
agreements. Couple the first distinguished box to side $Q_1$
by retaining these $h$ digits and drawing independent upper
digits. By Lemma~\ref{res:locind}, stability changes each
reduced sum by arbitrarily small distance. Apply the
calculation below at unequal sides and then restore the
original side. The arrays on all other boxes remain fixed.

\begin{lemma}[Number of exchanges]
Suppose\label{res:sloccount} each operation in \eqref{eq:exadd}--\eqref{eq:exswap}
has error at most $\delta$. Then \eqref{eq:excount} below holds
using at most $n+r_2+1$ boxes.
\end{lemma}
\begin{proof}
To remove an index $(r_1,r_2)$ with both entries positive,
insert the $r_2$
indices $(r_1-1,j)$, $0\le j<r_2$. Apply \eqref{eq:exswap}
with $j=r_2-1,\ldots,0$ in this order. The first index
becomes $(r_1,0)$ and is deleted. The remaining line is
\[
              (r_1-1,1),\ldots,(r_1-1,r_2).
\]
To decrease the first index from $i$ to $i-1$ insert $(i-1,0)$.
For $j=1,\ldots,r_2$ in order apply
\[
 \{(i,j),(i-1,j-1)\}\longmapsto\{(i,j-1),(i-1,j)\}.
\]
Deleting $(i,0)$ leaves $(i,1),\ldots,(i,r_2-1)$ and $(i-1,r_2)$.

Repeat on the shorter upper line until the entire line has
moved down.
At zero delete the line.
No more than one
extra temporary box beyond the line is used.
With error
at most $\delta$ per operation the result, including the
cases of zero depths, is
\begin{equation}\label{eq:excount}
 \Phi(n\{(r_1,r_2)\})
 \le4n(r_1+1)(r_2+1)^2\delta ,
\end{equation}
since $\Phi(\varnothing)=0$. Indeed for positive depths
the initial insertions, swaps and first deletion take
$2r_2+1$ operations. Each line descent takes
$\sum_{j=1}^{r_2}(2+j)$, and the final line takes $r_2$
deletions. Thus the count per original index is
\[
 3r_2+1+(r_1-1)r_2(r_2+5)/2
 \le4(r_1+1)(r_2+1)^2 .
\]
When one depth vanishes a single deletion suffices.
\end{proof}
For arrays $a_i\le a_f$, $c_i\le a_{f'}$ on the two lists
of boxes related by \eqref{eq:chainshear}, first use
Lemma~\ref{res:locincrease} to increase every $a_i$ to $a_f$.
The common array sum on the first list can be replaced
by the same sum on the second by Lemma~\ref{res:slocsides}.

Now increase $c_i$ to
$a_{f'}$ with the identity matrix.
This reduces the bound to Lemma~\ref{res:sloccount}.
Once all arrays are stable at the maximum chain depth, the
increases and shears require agreement only to this depth.
The two final indicator sums use the same variables. Couple
these to side $Q_0$ at that depth and apply \eqref{eq:excount}
there, where all $r_1+r_2$ digits are available.

\paragraph{Order of the deductions.}
First use \eqref{eq:excount} at total depth on the largest
box.
For arrays bounded by these indicators, apply
Lemmas~\ref{res:locincrement}, \ref{res:locsample} and
\ref{res:locorder} at total depth to each indicator separately.
Apply the resulting disjoint chain
inequality to a chain and the union of the preceding chains
on that box.

By \eqref{eq:redsumerr} and the common-variable
sum rule, reduction of the union differs to arbitrary
precision from the sum of the two reductions.
Adding one
chain at a time gives
\begin{equation}\label{eq:chaincut}
 C_a(q_{\max},X)\simeq
          \mathop{\boxplus}_V C_{a\one_V}(q_{\max},X).
\end{equation}
The number of chains is at most $Z_*^2$. We can now apply
the separate resampling estimates on the chains to obtain
stability at the maximum chain depth. Only after this step
do we use \eqref{eq:incstable} and the repeated shear at
that smaller depth.

\paragraph{The two moving coordinates.}
Write $X,Y,B$ for the large box, the small box and the
remaining list.
Write $X_a=X+a\widetilde Y\bmod Q_1$ for
$a\in\OO_M$.
Thus $(X_a,Y,B)$ has the same law
as $(X,Y,B)$, and each determines the other.
In this
paragraph $x_a,u_a$ denote the \emph{reduced} sums on
these inputs with indices $(i+1,j+1),(i,j)$, respectively,
on the two marked boxes, leaving the indices on $B$
unchanged.

Let $u'$ be the second reduced sum with the
two marked entries exchanged at $a=0$.
In particular
\[
 N=\|x_a\|^2,\quad U=\|u_a\|^2,\quad e=[x_a,u_a]
\]
are independent of $a$. Also $\|u'\|^2\simeq U$ by the
independent array norm calculation. Write $R_X,R_Y,R_a^*$
for the reduced full partitions of $X,Y,(X_a,B)$,
respectively, and $R$ for that of $(X,Y,B)$. Thus
$R_Y\boxplus R_a^*=R$ for every $a$.

For a single family write $w_a$ for the moving sum,
$w'$ for its exchange and $\tau,j_0$ for its new cell.
Write $m_X,m_Y,m_B$ for the integrals of the arrays
on the three blocks, summed with measure $\dd\mu/\mu$
over layers and conjugates. Put $m_*=m_X+m_B$.
In particular $m_X-m_Y=\lambda_p$.

\begin{lemma}[Pairings with the two full partitions]
With\label{res:slocfull} opposites of $R_X,R_Y,R$ adapted to the original product splitting,
$w_0,w'$ are parallel to the three lines and
\begin{equation}\label{eq:exmasses}
 [R_X,w_0]\simeq[R_Y,w']\simeq m_X,\qquad
 [R_Y,w_0]\simeq[R_X,w']\simeq m_Y .
\end{equation}
The pairing with $R$ is $\simeq m_*+m_Y$ in both cases.
\end{lemma}
\begin{proof}
We first compute a single pairing before reduction. For a
uniform box $X$ and $V=\mathcal Y(a;s,X)$, write
\[
 M(a)=\sum_{\tau,l}\int_1^\infty a_\tau(l,\mu)\frac{\dd\mu}{\mu}.
\]
We claim
\[
 \big|[V,\mathcal F(X)]-M(a)\big|\le e_{\rm sc}\mathcal T^2.
\]
Indeed $H(X)=d\log s\le\mathcal T$ by \eqref{eq:linkside}.
Apply Lemma~\ref{res:sraymixed} to $V$, $\mathcal F(X)$
and their sum. Choose a prime outside the union of the three
exceptional sets, of weight at most $3e_{\rm sc}$.
For the residue target $V_P$ below, polarization as after
that lemma gives
\[
 \big|[V,\mathcal F(X)]-[V_P,U_P(X)]\big|
 \ll_M \mathcal T e_{\rm sc},
 \qquad \|V_P\|^2\le d n_*\log Z_*.
\]

For a box of side $s$ and occupied depth $m$ put
$D=P^m$, $k=\lfloor s/D\rfloor$ at the auxiliary prime $P$.
Keep its lift in $[0,kD)^d$ and redraw uniformly in this
smaller box otherwise.
The new lift has the form $E+DJ$
where $E,J$ are independent uniforms of sides $D,k$.

The probability of redrawing is at most
$\delta=dD/s\le d/Y_0$ by \eqref{eq:linkside}.
In either
direction the two indices recover one another off this event.
By \eqref{eq:obsdist} their full partitions differ by at most
\[
 2\sqrt{e_{\rm bin}(\delta)+\delta d\log s}.
\]
Here $d/Y_0\le\tau_{\rm sc}$, so the residues
$E_\tau=\rho_P(\tau E)\bmod D$ are admissible in
\eqref{eq:linktarget}. By \eqref{splitbox} they are independent
uniforms and determine $E$. Thus
\[
 V_P=\mathop{\boxplus}_\tau Z_P(a_\tau,E_\tau),\qquad
 U_P(E,J)=U_P(J)\boxplus\mathop{\boxplus}_\tau U_P(E_\tau).
\]
In this product all terms on distinct factors pair to zero.
Taking the constant digit functions $1$ on all $m$ layers
in \eqref{eq:digitpair} gives $U_P(E_\tau)$, hence
\[
 [V_P,U_P(E,J)]
 =\sum_{\tau,l<m}\int_1^P a_\tau(l,\mu)\frac{\dd\mu}{\mu}
 =M(a).
\]
The support lies in $[1,P]$. Replacing $U_P(E,J)$ by $U_P(X)$
changes the pairing by at most
\[
 2\|V_P\|\sqrt{e_{\rm bin}(\delta)+\delta d\log s}
 \ll_M \mathcal T e_{\rm sc}
\]
by the choice of $Y_0$. This proves the claim for large $x$.

On the product $(X,Y,B)$ each summand is supported on its
own factor. By \eqref{eq:fullparallel} and the independent
splitting the sums are parallel to the indicated lines.
Lemma~\ref{res:slocline} preserves these pairings.
For the full partition of any union of factors, the original
pairing is the sum of the individual pairings on those factors.
Thus the error for $N_B$ boxes is at most
$N_B e_{\rm sc}\mathcal T^2$, where $N_B\le n+r_2+1$.
Exchanging the two marked arrays
interchanges their masses, proving \eqref{eq:exmasses}.
\end{proof}
We give the single increment calculation below.
To specify
exactly which part of it is needed, put $\beta=b_*$,
$L=b_{j_0}$, $H=L\exp(\lambda_p)$,
$s_a=\rho_v(\tau a)$ with $\rho_v$ the residue map, and let $\ell$ and $D$ be the
jet functional and functional value of Section~\ref{sec:node}.

Use $a$ in a set of small representatives of the residue
field containing $0,1$.
We may also prescribe one further
small lift of either of these two residues.
There is a
finite-functional value test $\xi$ for which
\begin{align}
 \xi(s_a)&\simeq w_a,\qquad
 \|\xi\|^2\lesssim_0\|w_0\|^2,\qquad
 [\xi,\underline{R^-}]\gtrsim_0-(m_*+m_Y),
 \label{eq:exfib}\\
 \ell_{s_a}(t w_a,\xi)&\gtrsim_0 t\|w_a\|^2
                 &(0\le t\le\beta),\label{eq:exself}\\
 \ell_{s_a}(tR_a^*,\xi)&\gtrsim_0 t m_*,
 \qquad \ell_0(tR_X,\xi)\gtrsim_0 t m_X
                 &(0\le t\le L),\label{eq:exlow}\\
 \ell_s(tR_s,\xi)-D(\xi)&\gtrsim_0 t m_Y
                 &(H\le t\le\beta Z^6).
 \label{eq:exhigh}
\end{align}
In the last line $(s,R_s)=(0,R_X),(\infty,R_Y)$.
Here $R^-$ is the opposite of $R$ and underlining denotes
a constant test.

Errors in jet or functional value inequalities are
measured after division by $\beta$, including after changes
of variable by powers of $p$ bounded by a fixed power of $Z$.
If $[R_X,w_1]\lesssim_0 m_Y$, we also have
\begin{equation}\label{eq:exinf}
 \xi(\infty)\simeq w',\qquad
 \ell_\infty(tR_Y,\xi)\gtrsim_0 t m_X,\qquad
 \ell_\infty(t' w',\xi)\gtrsim_0 t'\|w'\|^2
\end{equation}
for $0\le t\le L$, $0\le t'\le\beta$.
Only the second family needs this additional assertion.

\paragraph{Transversality at one.}
\begin{lemma}[Comparison at the unit residue]
For\label{res:slocunit} the second family of increments, $[R_X,u_1]\simeq m_Y$ and
\begin{equation}\label{eq:transverse}
 [x_0,u_1]\lesssim_0[x_0,u'] .
\end{equation}
\end{lemma}
\begin{proof}
Lift the first $r_1+r_2$ digits of $Y$ to a new box $V$
of side $Q_2$ with independent remaining digits. With $G$ and
$G^+$ denoting the arrays at $j,j+1$, respectively, we claim
\[
 u_1\simeq
 \overline{G(X)\boxplus G^+(V+\widetilde X\bmod Q_2)
                   \boxplus G_B(B)} .
\]
Here $G_B$ denotes the unchanged list.
Indeed in the order $(G^+,G)$ the change on the first $r_1+r_2$
digits is
\[
 (X+Y,Y)\longmapsto(X+Y,Y-(X+Y))=(X+Y,-X).
\]
Here is an explicit coupling. Put $h=r_1+r_2$. With fresh
independent upper digits lift $R_h(X_1)$ to a box $A$ of
side $Q_0$ and $R_h(Y)$ to a box $D$ of side $Q_1$.
The low digits are independent uniforms, since addition of
the second to the first is invertible modulo $p^h$ and
$p^h\mid Q_0\mid Q_1$. These lifts are independent of $B$.
Set $D'=D-\widetilde A\bmod Q_1$. Then
\[
 (A,D')\ \text{has the law of }(A,D),\qquad
 R_h(D')=-R_h(X),\qquad
 R_h(A)=R_h(V+\widetilde X\bmod Q_2).
\]
By stability at $h$ and Lemma~\ref{res:locind} we may
first replace $(X_1,Y)$ by $(A,D)$. As $G\le G^+$ and
$Q_0/Q_1=\Upsilon^{-2}$, the subtraction case of
\eqref{eq:arrayshear} replaces $D$ by $D'$ in the sum
$G^+(A)\boxplus G(D)$. It remains to reverse the sign of $D'$.
For a uniform box $D$ the lift of
$-D\bmod q$ is the negative lift plus a fixed vector
except when a coordinate vanishes, of probability at most
$d/q$.

On the auxiliary residues use the same affine
change $E\mapsto -E+c$, where $c$ is the reduction of
the vector with all entries $q$ in the chosen basis.
The new residues are uniform and the disagreement in each
conjugate is $\le d/Y_0+d/q\le\tau_{\rm sc}$.

Negation
preserves the digit flag by unit invariance in
\eqref{eq:resflag}.
The constant shift preserves it by
\eqref{eq:knowndigit} with a one-point index, whose
observation is zero.
Hence the two-term comparison of
Section~\ref{sec:localrules} gives equality up to the
required precision.
Now $(-D'\bmod Q_1,A)$ and $(X,V+\widetilde X\bmod Q_2)$
agree at depth $h$ and each is a product independent of $B$.
Stability at $h$ and Lemma~\ref{res:locind} prove the claim.

The translated box $V+\widetilde X\bmod Q_2$ is independent
of $X,B$. Thus Lemma~\ref{res:slocfull} on the new boxes
gives $[R_X,u_1]\simeq m_Y$.
To prove \eqref{eq:transverse}, lift the $Y$-entry of $x_0$ to $V$ as well.
Put $V'=V+\widetilde X\bmod Q_2$, $U=\mathcal F(X)$ and
$J(W)=G^+(W)\boxplus G_B(B)$. For each $W=V,V'$ the
pair $(W,B)$ is independent of $X$. In this product
decomposition $G(X)$ and $J(W)$ have zero invariant
projection. Apply \eqref{eq:disjointassoc} with $U^\circ$
on the $X$ factor and zero on the other factor.
The same identity holds with $U$ in place of $U^\circ$,
since \eqref{eq:perpsplit} is an isometry onto the product
$\mathcal C^\perp\times\mathcal C$ and addition is twice
the midpoint. Indeed $(v,P)$ has preimage $v\boxplus P$
by the cancellation in Proposition~\ref{res:sflsplit}.
Thus
\[
 (G(X)\boxplus J(W))\boxplus U
 =G(X)\boxplus(J(W)\boxplus U).
\]
Apply \eqref{eq:fulltranslate} to $(V,B)$ with retained
observation $X$ and translation $(\widetilde X,0)$.
Conditionally on $X$ the wrap probability is at most
$dQ_1/Q_2=d/\Upsilon^2$. Hence
\[
 d\big(J(V)\boxplus U,J(V')\boxplus U\big)\simeq0 .
\]
Adding $G(X)$ contracts this distance.
In Lemma~\ref{res:slocopposite} take $\alpha$ to be the
first sum on $(X,V,B)$ before reduction,
$\beta'=G(X)\boxplus J(V)$ and $\beta=G(X)\boxplus J(V')$.
The first two use the opposite of $U$ adapted to
$X,(V,B)$, while $\beta$ uses the one
adapted to $X,(V',B)$. This proves the inequality on
these lifts. Return by stability at total depth.
\end{proof}
If the kernels of $\rho_v\tau$ and $\rho_v\tau'$ differ,
they are distinct maximal ideals containing $p\OO_M$.
The Chinese remainder theorem supplies $a$ with respective
residues $0,1$. Reducing its integral basis coefficients
modulo $p$ preserves both residues and gives house $O_M(p)$.
Use this same $a$ as the additional lift in both families.
Since the two lifts in each family give a single evaluation,
\[
 d(x_a,x_0)\le d(x_a,\xi(0))+d(\xi(0),x_0),\qquad
 d(u_a,u_1)\le d(u_a,\zeta(1))+d(\zeta(1),u_1),
\]
where $\xi,\zeta$ are the respective tests of \eqref{eq:exfib}.
Take each of the four errors at most
$Z^{-k-1}/(1+\sqrt N+\sqrt U)$, possible by the polynomial
norm bounds. Since $[x_a,u_a]=e$, Lemma~\ref{res:netquad} gives
\[
 e-[x_0,u_1]\le
 \sqrt U\,d(x_a,x_0)+\sqrt N\,d(u_a,u_1)\simeq0.
\]
Now apply Lemma~\ref{res:slocunit}.

\paragraph{Aligning the two intervals.}
For equal kernels write $\tau'=\phi^l\tau$ with
$\phi$ the Frobenius of order $f$. This uses the
unramified hypothesis. Let $j_1,j_2$ be the two cell
indices. Choose $b,b'\ge0$ with minimum zero and
\[
 b'-b\equiv l\pmod f,\qquad
 0<|j_1-j_2-(b'-b)m_1|\le fm_1/2 .
\]
Indeed take $a$ nearest to
$(j_1-j_2-lm_1)/(fm_1)$ and put $b'-b=l+af$, using
the positive and negative parts. Either nearest integer
is allowed at a tie.

To verify the strict lower bound write
$i_\nu=\lfloor(J_p-1-j_\nu)/m_1\rfloor$. If
$j_1-j_2=(b'-b)m_1$, then $i_2-i_1=b'-b$ and
\[
 j_1+i_1m_1=j_2+i_2m_1,\qquad
 \phi^{-i_2}\tau'=\phi^{l-i_2}\tau=\phi^{-i_1}\tau .
\]
These are precisely the two components of the terminal
index in Section~\ref{sec:chains}, contrary to disjointness.
Put
$P=p^b$, $P'=p^{b'}$.
Both are at most
$p^{J_p/m_1}p^{f/2}\le Z^2$.
Pull the two tests back
by $z\mapsto z^P,z^{P'}$ and call them $\xi,\zeta$
respectively.

They now have the same set of $n=p^f$
nodes corresponding to the lifts $a$, since the unique
$P$-th root of $\rho_v(\tau a)$ is also the $P'$-th
root of $\rho_v(\tau'a)$.
Denote these nodes by $v_a$.
In fact if $v_a^P=\rho_v(\tau a)$, the exponent of
Frobenius carrying $\rho_v(\tau a)$ to $v_a^{P'}$ is
$b'-b\equiv l\bmod f$.

The norms are unchanged. For clarity let $F_P(z)=z^P$
and write $\xi_0$ for the first test before pullback.
At a node $v_a$ one has
$z^P-v_a^P=(z-v_a)^P$ in characteristic $p$.
At infinity the reciprocal coordinate also goes to its
$P$th power. Splitting the jets into the $P$ residue
classes of the exponent as in Proposition~\ref{res:intpull} gives
\[
 \ell_{v_a}(PtA,F_P^*\xi_0)=P\ell_{v_a^P}(tA,\xi_0),
 \qquad D(F_P^*\xi_0)\le P D(\xi_0),
\]
the latter by pulling back approximants in the relaxed
functional. The same formulas hold at infinity and with
$P'$ for the second family. Thus a lower bound for
$\ell-D$ is multiplied by $P$ or $P'$, respectively.

Pairings with constant tests are unchanged.
In particular
the upper endpoints after the change satisfy
\[
 \max(P,P') b_* e^{J_p\Delta}
 \le 2Z^2\beta p q_0^3\le\beta Z^3
\]
by \eqref{eq:lowergrid}. Thus both \eqref{eq:exhigh}
inequalities extend at least to the larger of the two new
endpoints, and both \eqref{eq:exself} inequalities still
hold throughout $[0,\beta]$.

Write $[L_1,H_1]$, $[L_2,H_2]$ for the resulting intervals,
$L_0=\min L_i$, $H_0=\max H_i$ and $\theta=e^{-\eta_p}$.
Then
\begin{equation}\label{eq:exgap}
 H_0/L_0\le e^{\lambda_p}\sqrt n\le n/2,\qquad
 H_1\le\theta L_2\quad\text{or}\quad H_2\le\theta L_1 .
\end{equation}
Indeed $n\ge5$, $\lambda_p\le1/50$, and the distance
between the left endpoints in logarithms is at least
$\log p/m_1=\lambda_p+\eta_p$.

\paragraph{Using all the finite points.}
\begin{lemma}[Comparison at the finite nodes]
For\label{res:slocfinite} equal kernels, let $\xi,\zeta$ be the two tests after the
preceding changes of variable. Under
\eqref{eq:exfib}--\eqref{eq:exhigh} and \eqref{eq:exgap},
$e\lesssim_0[\xi,\zeta]$.
\end{lemma}
\begin{proof}
Use exactly one lift for each of the $n$ distinct nodes,
omitting any additional lift with the same residue.
Take $0<\delta\le1$, a power of $Z^{-1}$ to be fixed before $c$.
Put $\chi=\xi\boxplus\delta\zeta$ and
\[
 g_a(z)=\ell_{v_a}(z,\xi)+\delta\ell_{v_a}(z,\zeta)
                         -\ell_{v_a}(z,\chi),\qquad
 g_a=\max\{g_a(L_0 R_a^*),g_a(\delta\beta x_a)\}.
\]
Write $z_a$ for a maximizing datum in this pair and
$z_\infty=H_0R_Y$. By \eqref{eq:phiplus}, applied once
to the whole list,
\[
 \sum_a g_a\le \ell_\infty(z_\infty,\chi)-D(\chi)
 -\big(\ell_\infty(z_\infty,\xi)-D(\xi)\big)
 -\delta\big(\ell_\infty(z_\infty,\zeta)-D(\zeta)\big).
\]
For any $w$,
$\ell_\infty(z,\chi)-D(\chi)\le[z,\chi(w)]$
by \eqref{variational} for the single datum $z$
(its interpolant is constant) and contraction of evaluation.
Thus by \eqref{eq:exhigh}, writing superscripts $1,2$
for the two lists and $m_I=m_I^1+\delta m_I^2$ in this
paragraph,
\[
 \sum_a g_a\lesssim_0 H_0\big([R_Y,\chi(v_d)]-m_Y\big)
\]
for any index $d$. Choose $d$ with smallest $g_d$.
By \eqref{eq:exlow} and \eqref{eq:localceiling},
\[
 L_0[R_d^*,\chi(v_d)]\gtrsim_0 L_0m_*-g_d .
\]

On the other hand
\begin{align*}
 [R_Y,\chi(v_d)]+[R_d^*,\chi(v_d)]
 &\le[R,\chi(v_d)]\le-[R^-,\chi(v_d)]\\
 &\le-[\underline{R^-},\chi]\lesssim_0 m_*+m_Y
\end{align*}
by \eqref{eq:exfib}. More precisely, let $o$ bound the
error of each input jet inequality and the error of
the constant-test pairing multiplied by $H_0$, after
pullback. Let $o_1$ bound the two squared norm errors.
For $r_0=H_0/L_0$ and $0<\delta\le1$, the preceding
three estimates give
\[
 ng_d\le\sum_a g_a
 \le r_0g_d+(4+2r_0)o,\qquad
 g_d\le10o .
\]
Indeed the high and constant terms each contribute at most
$2o$, and the low term contributes at most $2r_0o$.
No sign condition on $g_d$ is needed. By \eqref{eq:exgap},
\[
 g_d\le\frac{4+2r_0}{n-r_0}o
 \le (8/n+2)o\le10o .
\]

Put $z=\delta\beta x_d$. Apply \eqref{eq:jetmixed} between
$z$ and $\beta u_d$ with the other test zero. Here
\[
 d(z,\beta u_d)^2=\beta^2(U-2\delta e+\delta^2N)
\]
since $[x_d,u_d]=e$. The self estimate \eqref{eq:exself}
at $\beta u_d$ now gives
\begin{align*}
 \ell_{v_d}(z,\zeta)
 &\gtrsim_0\beta U-\beta\|\zeta\|
                   \sqrt{U-2\delta e+\delta^2N}\\
 &\gtrsim_0\beta(\delta e-\delta^2N/2).
\end{align*}
In the second line use $2ab\le a^2+b^2$ and
$\|\zeta\|^2\lesssim_0 U$. By \eqref{eq:localceiling}
and norm preservation under evaluation,
\[
 \ell_{v_d}(z,\chi)\le\delta\beta[x_d,\chi(v_d)]
 \le\delta\beta\sqrt N\,\|\chi\|.
\]
Since $g_d(z)\le g_d$,
\[
 \delta\beta N+\delta\beta(\delta e-\delta^2N/2)
 \lesssim_0\ell_{v_d}(z,\chi)
 \le \tfrac12\delta\beta(N+\|\chi\|^2).
\]
The lower bound for $\ell_{v_d}(z,\zeta)$ loses at most
$o+\beta o_1/2$. Thus the left inequality in the last
display contributes at most $12o+\delta\beta o_1/2$. Using
$\|\chi\|^2\le N+2\delta[\xi,\zeta]+\delta^2U+(1+\delta^2)o_1$
on the right gives
\[
 e\le[\xi,\zeta]+\tfrac12\delta(N+U)
       +\frac{12o}{\delta^2\beta}+\frac{2o_1}{\delta}.
\]
For example, require $o/\beta,o_1\le Z^{-3h}$ and take
$\delta=Z^{-h}$ with $h\ge1$. Then
\[
 e-[\xi,\zeta]\le(14+(N+U)/2)Z^{-h}.
\]
The choice of $h$ uses only the initial box count and depth
bounds, since $N,U$ are at most the total entropy plus one.
\end{proof}
\paragraph{Using the gap.}
\begin{lemma}[Comparison across the gap]
Under\label{res:slocgap} the hypotheses of Lemma~\ref{res:slocfinite}, assume
also \eqref{eq:exinf} for the second family. Then
$[\xi,\zeta]\lesssim_0[x_0,u']$.
\end{lemma}
\begin{proof}
The two orders in \eqref{eq:exgap} use different points.
The following table specifies the contact point $s$, a
second point $w$, two tests and two vectors.
\[
\begin{array}{c|cc|cc|cc|c|c|c}
 &s&w&\psi&\omega&y&y'&R_s&L&P_s\\ \hline
 H_1\le\theta L_2&\infty&0&\zeta&\xi&u'&x_0&R_Y&L_2&P'\\
 H_2\le\theta L_1&0&\infty&\xi&\zeta&x_0&u'&R_X&L_1&P
\end{array}
\]
Take $z=\theta L R_s$, $\epsilon=(1-\theta)P_s\beta$
and $z'=z\boxplus\epsilon y$. The bounds
\eqref{eq:exlow}, \eqref{eq:exinf} and
\eqref{eq:exmasses} give
\[
 \ell_s(z/\theta,\psi)\gtrsim_0[z,y]/\theta,\qquad
 \ell_s(P_s\beta y,\psi)\gtrsim_0 P_s\beta\|y\|^2 .
\]
The second bound at zero uses \eqref{eq:exself}.
Let $o_0$ bound both displayed errors in absolute loss
and put $e_s=d(\psi(s),y)$. The local ceiling gives
$\ell_s(z,\psi)\le[z,y]+\|z\|e_s$.
In the parallel set of $R_s$ and its chosen opposite the
direction $R_s$ belongs to the Euclidean factor. Thus
\[
 \theta(z/\theta)\boxplus(1-\theta)(P_s\beta y)
 =z\boxplus\epsilon y=z',\qquad
 d(z,z')=\epsilon\|y\| .
\]
The point $z'$ is at fraction $1-\theta$ on this segment.
Taking the two lower bounds with weights $\theta$ and
$1-\theta$ gives by concavity
\begin{align*}
 \ell_s(z',\psi)&\ge [z,y]+\epsilon\|y\|^2-o_0,\\
 \Delta(\psi)&:=\ell_s(z',\psi)-\ell_s(z,\psi)
       \ge\epsilon\|y\|^2-g,\qquad g=o_0+\|z\|e_s .
\end{align*}
Write $\|\psi\|^2\le\|y\|^2+o_1$, enlarging $o_1$ for
the exchanged norm if needed. Since $d(z,z')=\epsilon\|y\|$,
homogeneity in the test gives
\[
 d(z,z')^2+\|\epsilon\psi\|^2-2\Delta(\epsilon\psi)
 \le\epsilon^2 o_1+2\epsilon g .
\]
Apply \eqref{eq:jetresidual} with test $\epsilon\psi$.
Since $\epsilon>0$ this gives
\[
 [\psi,\omega]\le\frac{\Delta(\omega)}\epsilon
       +\|\omega\|\sqrt{o_1+2g/\epsilon}.
\]
For the upper bound put $e_w=d(\omega(w),y')$ and let
$z^-$ be the opposite of $z$ along the chosen product line.
Choose $B_-,B_+$ with
\[
 \ell_s(z,\omega)-D(\omega)\ge B_-,\qquad
 -[z^-,y']\le B_+.
\]
Both may be taken equal to $\theta Lm_Y^\omega$ up to
the errors in \eqref{eq:exhigh} and \eqref{eq:exmasses},
respectively. Indeed $\theta L$ is at least the upper
endpoint of the lower interval, and $y'$ is parallel
to the indicated line. Here $m_Y^\omega$ is the original
small-box mass of that family. Since $y$ is in the
parallel set of $z,z^-$, we have $z'\boxplus z^-=\epsilon y$.
Consequently
\[
 [z',y']+[z^-,y']\le\epsilon[y,y'] .
\]
The single datum inequality with evaluation at $w$ now gives
\begin{align*}
 \Delta(\omega)&\le [z',y']+\|z'\|e_w-B_-\\
 &\le\epsilon[y,y']+B_+-B_-+(\|z\|+\epsilon\|y\|)e_w .
\end{align*}
Combining these estimates and dividing by $\epsilon$ yields
\[
 [\psi,\omega]\le [y,y']+
 \frac{B_+-B_-+(\|z\|+\epsilon\|y\|)e_w}{\epsilon}
 +\|\omega\|\sqrt{o_1+2g/\epsilon}.
\]

With $h$ as in the proof of Lemma~\ref{res:slocfinite}, require
\[
 \max\{o_0/\beta,o_1,e_s,e_w,|B_+-B_-|/\beta\}
 \le Z^{-3h}.
\]
With $D_0=(1+\eta_p^{-1})(1+\|z\|/\beta)$ we have
$\beta/\epsilon\le 1+\eta_p^{-1}$, since $e^{\eta_p}\ge
1+\eta_p$. Thus
\[
 [\psi,\omega]-[y,y']\le
 (D_0+\|y\|)Z^{-3h}
 +\|\omega\|\sqrt{1+2D_0}\,Z^{-3h/2}.
\]
Here $D_0$ is polynomially bounded independently of $h,c$,
by \eqref{eq:lowergrid}, $L/\beta\le Z^3$ and
$\|R_s\|^2\le dJ\log p$.
The two norm factors are bounded
by the square root of the total box entropy plus two.

Write $n_{\rm box}$ for the number of boxes in
\eqref{eq:excount}, distinct in meaning from the field
size $n=p^f$. Put $M_0=4n_{\rm box}(r_1+1)(r_2+1)^2$.
Given $k$, choose $h$ using polynomial upper bounds for
the coefficients so that
\[
 \begin{aligned}
 M_0\big(&\big(14+(N+U)/2\big)Z^{-h}
 +(D_0+\|y\|)Z^{-3h}\\
 &+\|\omega\|\sqrt{1+2D_0}\,Z^{-3h/2}\big)
 \le Z^{-k}/2 .
 \end{aligned}
\]
This includes the finite comparison of
Lemma~\ref{res:slocfinite}. Only then choose $c$ to attain
the preceding precisions, taking the errors of addition,
deletion and the remaining changes in each exchange together
at most $Z^{-k}/(2(1+M_0))$ per operation.
This proves $[\xi,\zeta]\lesssim_0[x_0,u']$.
\end{proof}

For equal kernels combine Lemmas~\ref{res:slocfinite} and
\ref{res:slocgap}, using Lemma~\ref{res:slocunit} for the
hypothesis of \eqref{eq:exinf}. Together with the case of
distinct kernels this proves \eqref{eq:exswap} subject to
the single increment estimates.

\subsection{Interpolation for one additional digit}\label{part:230}
We prove the evaluation and jet estimates
\eqref{eq:exfib}--\eqref{eq:exinf} used in the exchange of
Section~\ref{part:229}. In the interpolation of
Section~\ref{sec:resorder} the two arrays now differ at one
digit in one conjugate. The common functions on the other
digits may be arbitrary initial segment indicators. We
retain the jet estimates at the finite points and at infinity.

Write $T=\mathcal T$, $k=\lceil T^{60}\rceil$,
$E_0=\beta^2T^{30}$, and use $S$ for the interpolation
variable.
Take representatives $a$ of the $p^f$ elements
modulo $\ker(\rho_v\tau)$.
Use $0,\ldots,p-1$ on the
prime subfield.

For the other classes reduce integral basis
coefficients modulo $p$ to $[0,p)$.
The houses are $O_M(p)$
and no representative is a negative rational integer.
Fix the optional extra lift before constructing $W$.
Among $-k-2,\ldots,-1$ choose $k$ distinct integers $c_i$
avoiding its image under $\tau$. This excludes at most
one integer, and $\tau$ fixes every rational integer.
Thus the same nodes work for all the insertions over $M$,
even if their reductions at $v$ coincide with insertion points.

At $c_i$ form the global sum
underlying $w_{c_i}$.
Round its multiple by $\beta$ to
integral data $z_i$ as in \eqref{eq:ordinputs}, and
let $W$ interpolate the $z_i$.
The two parameters in
the norm estimate are
\[
 Z_2=\beta^2(m_*+m_Y),\qquad
 D_1=\beta(H-L).
\]
Here the first formula uses the indicator hypothesis.

At an auxiliary split prime $P$ use the joint residue
coordinates of the boxes and all their conjugates.
Denote by $E,F$ the $\tau$-coordinates of $X,Y$.
In this plane the ideal datum $B_s$ at a finite direction
$s$ has functions $f,g$ on $E+sF,F$, where
\[
 f_i=\beta a_{X,\tau}(i,\cdot),\quad
 g_i=\beta a_{Y,\tau}(i,\cdot),\quad
 f_i-g_i=\beta\one_{i=i_0}\one_{(L,H]} .
\]
Here $i_0$ is the new digit.
At infinity put $f$ on $F$
and $g$ on $E$.
On every other conjugate of this pair
the two functions coincide, so the shear by any integral
scalar leaves their sum unchanged by \eqref{eq:carry}.

Thus the remaining data are constant in the direction,
with their original functions multiplied by $\beta$.
In what follows $B_s$ includes this constant summand when
it denotes the entire ideal datum. At $s=\tau a$ the finite
datum uses precisely the conjugate of the translate by $a$,
and at infinity it gives the exchanged functions.
All directions in these
residue formulas are reduced at the chosen auxiliary
embedding.

Here and below the precision choices can be made as follows.
Increase $c$ to exceed $1000$ and the fixed exponents of
the lists.
The total entropy of $X,Y,B$ and the number
of their conjugate digits are each at most $T$.

Take
$\beta\ge T^{1000}$ by increasing the exponent in $h$.
In the full-period couplings of \eqref{eq:coupleblocks}
replace $n$ by the occupied depth $m$.
The split coordinate
map is invertible modulo $P^m$ by the discriminant condition.

For a specified finite $a$ couple $X_a$ first, as in
\eqref{eq:coupleblocks}. Conditional on $(Y,B)$ the inverse
translation $X=X_a-a\widetilde Y\bmod Q_1$ preserves the
uniform law. In the auxiliary coordinates subtract the same
multiple modulo $P^m$. These two subtractions agree on
residues when there is neither a redraw nor a wrap at $a$.
Write $r$ for the
probability of a redraw on any box and $w$ for the
probability of a wrap at one or more of the nodes.

For all small lifts the integral multiplication matrices bound
the shifts in each basis coordinate by $C_M(k+p)Q_0$.
A wrap at any node therefore puts the same original box
within this distance of a face. Thus
\[
 w\le 2d C_M(k+p)Q_0/Q_1\ll_M(k+p)\Upsilon^{-2}
\]
without another factor of $k$.
The two requirements used below are
\[
 r+w\le \tau_{\rm sc},\qquad r\le T^{-900}.
\]
Indeed $r=O_M(T/Y_0)$ and $Q_0/Q_1=\Upsilon^{-2}\le Y_0^{-4}$.
Choose the power in $Y_0$ so that each probability is at
most $\tau_{\rm sc}/8$.
The same coupling with $X$ first
works for infinity.
Only $r$ enters the entropy estimate
for the inserted full partition.

A wrap can change the
coupling to the data at the other nodes, which is covered
by the first inequality.
Clipping at $\beta T^4$, rounding with unit mesh and
\eqref{eq:linktarget} now give
\[
 R(z_i)\le 2\beta T^4,\quad
 d(\bar z_{i,P},B_{c_i})\le\beta T^{-190},\quad
 |m(z_i)|\le\beta T^{-190}
\]
outside weight $T^{-190}$ per entry. Indeed the tail
bound in the proof of \eqref{eq:ordinputs} applies with
variance at most $T$ before dilation, and centering
before rounding contributes at most the approximation error.
The height of each datum is bounded by a fixed polynomial
in the approximation bounds of Section~\ref{sec:linknet}
and $\beta T$, by the sum and rounding estimates there.

For any one additional datum used below, choose $P$ good
also for evaluation and for all these approximations.
The verification in \eqref{eq:ordnorm} applies with the
following changes.
Take the evaluation point off the nodes,
using $0$ or $1$ if possible.

The Taylor matrices are now
over the number field.
All entries in each embedding
are bounded by $(C_M(k+p+2))^{O(n_0)}$ for total radius
$n_0$.
Nonzero differences of distinct points contribute
at most $O_M(k^2\log(2k+p))$ in logarithmic norm for
the excluded primes, by the product formula.

The reciprocal
chart at infinity has integral reversal matrix.
Thus
\eqref{eq:allpoints} gives an exceptional weight less
than $1/10$ for error one, by taking the exponent of
$\Lambda$ after these polynomial bounds, exactly as in
\eqref{eq:ordnorm}.
This argument only needs a prime
separately for each choice of datum and point.

\paragraph{Norm and insertions.}
For $0\le t\le\beta Z^6$ let
\[
 J(t)=\beta\int_L^H\min(t,y)\,\frac{\dd y}y.
\]

Take the additional datum $z$ at $\tau a$ to be an
integral rounding of $t$ times the full partition of
$X_a$ with or without $B$. At infinity use the observation
of $Y$. Denote the interpolant with this addition by
$W_z$. Use $m_D=m_B$ if $B$ is included and $0$ otherwise.
\begin{lemma}[Norm before and after insertion]
For\label{res:slocinsert} the interpolant $W$ and the extra datum $z$ above,
uniformly for $0\le t\le\beta Z^6$,
\begin{align}
 \|W\|^2&=k^2Z_2-2kD_1+O(E_0),\label{eq:exnorm}\\
 \|W_z\|^2&\ge k^2Z_2-2kD_1+
       2k\{t\beta(m_Y+m_D)+J(t)\}-O(E_0).
 \label{eq:exinsert}
\end{align}
\end{lemma}
\begin{proof}
For the extra observation the standard deviation is at most
$t\sqrt T\le\beta T^{3/2}$, since $Z^6\le T$. At radius
$R=\lceil\beta^2T^6\rceil$, the clipping error with two
units left for rounding is at most
\[
 \frac{\sqrt3\,t^2T}{R-2}\le 2\sqrt3\,T^{-3}.
\]
Thus \eqref{eq:gaussianround} gives an integral approximation
of error at most three, also for $0\le t<1$.

We specify the inserted flag on the residue side.
Let
$\mathcal O$ be the observed index, one of $X_a,(X_a,B),Y$,
the last at infinity.
Couple the observed boxes first.
For a box of side $Q$ keep the quotient and residue in
each full period of $P^m$, and on the remainder draw a
fresh uniform pair in the same ranges.

Apply the split
coordinate map to the residues.
For $\mathcal O$ write
$\mathcal O_P$ for this tuple of conjugate residues and
quotients.
It has independent entries.
With the redraw
probability $r$ above we have
\[
 H(\mathcal O\mid\mathcal O_P)+H(\mathcal O_P\mid\mathcal O)
 \le 2e_{\rm bin}(r)+2rT .
\]
Indeed outside the redraw event each index determines the other,
and both index sets have cardinality at most $e^T$.

By \eqref{eq:obsdist} and Cauchy--Schwarz the change in
the full partition contributes at most
\[
 2\sqrt{3r^{3/4}+rT}\le T^{-300}
 \qquad(r\le T^{-900}).
\]
At a finite point use subtraction of $aY$ on the residues
to recover the original first box. This is a bijection
with the second box retained and the earlier wrap estimate
ensures compatibility at the ordinary nodes.

Let $D$ denote the observed plane coordinate and $D_\gamma$
the other observed conjugates of that box. Thus
\[
 \begin{array}{c|cc}
 &D&D_\gamma\quad(\gamma\ne\tau)\\ \hline
 \tau a&E+\rho_P(\tau a)F&
          E_\gamma+\rho_P(\gamma a)F_\gamma\\
 \infty&F&F_\gamma
 \end{array}
\]
where $E_\gamma,F_\gamma$ denote the residue coordinates of
$X,Y$.
The entries in this display are taken modulo $P^m$.
In particular the full partition of $D$ uses this exact
lift.
The remaining entries of $\mathcal O_P$ consist of
the observed quotients and, when present, the residues of
$B$.

For the datum $z$ the distance after reduction to
$tU(\mathcal O_P)$ is at most $3+tT^{-300}$.
Hence by
contraction the discrepancy in each interpolant norm is
at most
\[
  1+k\beta T^{-190}+3+tT^{-300}.
\]
Here the first unit allows for the evaluation error.
The ideal norms are $\le k\beta\sqrt T+t\sqrt T$ by the
entropy bound, \eqref{eq:digitpair} and contraction.
Write $\Delta=4+k\beta T^{-190}+tT^{-300}$.
Since $t\le\beta T$, $k\le 2T^{60}$ and $\beta\ge T^{1000}$,
the discrepancy in squared norms is at most
\[
 \Delta\big(2(k\beta+t)\sqrt T+\Delta\big)
 \ll \beta^2T^{-139/2}=o(E_0).
\]

Here are the details of the ideal calculation. The pair
$f,g$ interlaces at every height. Hence the changes of basis
in \eqref{eq:ordnorm} apply separately on each slice.
On every digit where $f_i=g_i$ the score in \eqref{eq:gradednorm}
is zero, and the integrand including its factor $1/2$ is
$k^2(f_i^2+g_i^2)$. On digit $i_0$ in $(L,H]$ the indicators
give $(f_{i_0},g_{i_0})=(\beta,0)$. Here
$\omega=\beta/y\le1$ and $k\omega>2$, since $\beta\le L$
and $k\beta>2H$. Thus Lemma~\ref{res:kermany} and its score
calculation give $\Delta=k\beta/y-2$. In particular
\[
 \tfrac12\{(k\beta)^2+(k\beta-2y)^2\}
 =k^2\beta^2-2k\beta y+2y^2 .
\]
Integrating against $\dd y/y$ and including the constant
terms as justified below gives the upper bound
\[
 k^2Z_2-2kD_1+2\int_L^H y^2\,\frac{\dd y}y .
\]
Here is the justification for the constant terms, also
valid for the decreasing functions of \eqref{eq:twostairs}.
Let $C_0$ be their sum on the blocks disjoint from the
moving plane, and $B_v$ the plane data alone.

Write
$\mathcal N(B)$ for the right hand side of
\eqref{eq:gradednorm} for the plane. Then
\begin{equation}\label{eq:planeplus}
 \|W((B_v\boxplus C_0)_v)\|^2
       \le\mathcal N(B)+k^2\|C_0\|^2 .
\end{equation}
This is \eqref{eq:gradedextra} with $Y_v=C_0$,
$a_v=f$, $c_v=g$ in the actual units of the input.
Indeed grade just by the joint initial segments of the two
moving coordinates. By \eqref{eq:resind}, $C_0$ pairs
to zero with the grading and its opposite. It is therefore
in the parallel set. Adding $C_0$ preserves the comparison
at graded distance zero, since
\[
 (B_v\boxplus C_0)\boxplus t\Xi
      =(B_v\boxplus t\Xi)\boxplus C_0
\]
on the independent blocks, and likewise for the
separated digits.
Apply the argument of
\eqref{eq:gradednorm} to the resulting separated list.
At each digit include $C_0$ with the remaining independent
data.

The two directions in the digit calculation still
pair to zero with all these data and with their evaluation,
by support and \eqref{eq:resind}.
After the last digit the
only data left are $k$ copies of $C_0$.

Their evaluation
is $kC_0$ by the simultaneous steps formula.
This gives
\eqref{eq:planeplus}.

For the lower bounds let $\chi_0$ be the plane test
constructed on page~\pageref{par:test} and take
$\chi=\chi_0\boxplus\underline{C_0}$. We have
\[
 [\chi_0,\underline{C_0}]=0,\qquad
 \|\chi\|^2=\|\chi_0\|^2+\|C_0\|^2,\qquad
 D(\chi)\le D(\chi_0).
\]

For the first equality, the lower bound zero follows on
each elementary test from \eqref{eq:constanttest} and
\eqref{eq:resind}, hence on the sum by superadditivity.
Evaluation gives the reverse bound, since the evaluated
plane test is supported on the plane and $C_0$ has zero
invariant projection.

Consequently the distance between $\chi_0$ and
$\underline{C_0}$ equals the distance between their
evaluations. Contraction sends the midpoint to a point
within half this distance of each endpoint, hence to the
unique midpoint. Homogeneity now gives
$\chi(s)=\chi_0(s)\boxplus C_0$. For empty data
$\Phi=-D$, so \eqref{eq:phiplus} and
$D(\underline{C_0})=0$ give the degree bound.
For the entire list, including the insertion when present, use
$\Phi(\chi)\ge\Phi(\chi_0)+\Phi(\underline{C_0})$.
At every ordinary node \eqref{eq:jetincrement} gives
\[
 \begin{aligned}
 \ell_v(B_v\boxplus C_0,\chi_0)
 &\ge\ell_v(B_v,\chi_0)+[\underline{C_0},\chi_0]
 =\ell_v(B_v,\chi_0),\\
 \ell_v(B_v\boxplus C_0,\underline{C_0})
 &=[B_v\boxplus C_0,C_0]=\|C_0\|^2 .
 \end{aligned}
\]
The last equality uses $[B_v,C_0]=0$ and the two-flag formula.
At insertion the constant test contributes its pairing with
the inserted observation.

This proves the needed bounds without a
choice of opposite for the entire decreasing function.

Take $T^{300}\le K\le2T^{300}$ auxiliary directions.
Choose them away from the $k$ ordinary directions,
the insertion (if present) and the evaluation point.
Take $P>k+K+2$, excluding also the primes dividing a
nonzero difference of the prescribed finite nodes.
At most $k+K+2$ directions have now been specified in
$\mathbb P^1(\mathbb F_P)$. Send a remaining direction to infinity over
$\mathbb F_P$, acting on the plane by a lift of the basis
change as in \eqref{eq:ordnorm}. Thus the interpolation
nodes, the auxiliary nodes and the evaluation point are
finite in the new chart, also for insertion at the old infinity.

The two functions
interlace, so the stabilizer calculation preceding
\eqref{eq:singlecell} applies.
In the simultaneous test
one may divide the target functions by their common upper
bound and scale the test back, by homogeneity in the test.

The input functions and $\rho$ are left unchanged.
Add the remaining functions as constant
tests on independent blocks.
The elementary tests in the construction of $\chi_0$ have
total weighted degree at most $(y,f-g)_P=D_1$.
By the evaluation estimate and orthogonality,
$\|\chi\|\le\sqrt{Z_2}+\beta T^{-250}$.

At any ordinary node use the data $f,g$ and
$\rho=f-g$ in \eqref{eq:singlecell}, allowed since
$\beta\le L$.
Before subtracting the degree bound, the plane contributes at least
\[
 (f+g,g)_P+(g+\rho,f-g)_P-\beta^2T^{-240}.
\]
Adding the other functions gives $Z_2-\beta^2T^{-240}$.
For the extra datum use $t,0$ on the plane with the
specified direction first and $\rho_i=\min(t,y)$ on
$(L,H]$.
The second case of \eqref{eq:singlecell} gives
$t\,m(g)+J(t)$ up to the same error.

Indeed the first input function at insertion is $t$ at every
digit, so $\rho_i\le\min(t,y)$ suffices even at the last digit.
Here $m(g)$ includes the factor $\beta$. At either kind of node
the loss from the auxiliary directions satisfies
\[
 \frac{4m}{K}(\rho,f-g)_P
 \le\frac{4m\beta(H-L)}K
 \le 4\beta^2 T^{-298},
\]
since $m\le T$, $H\le\beta T$ and $K\ge T^{300}$.
Take the subdivision error below $\beta^2T^{-240}/2$ for
the finite set of data under consideration.

For clarity, put $m_{\gamma,Y}$ equal to the mass on the
$\gamma$-coordinate of $Y$ before dilation. For $\gamma\ne\tau$
the common data on $E_\gamma,F_\gamma$ can be written in a
basis with first coordinate $D_\gamma$ by the shear identity.
The second direction can be taken to be $F_\gamma$ at a
finite point and $E_\gamma$ at infinity. Thus the constant
test contributes
\[
 [C_0,tU(\mathcal O_P)]
 =t\beta\left(\sum_{\gamma\ne\tau}m_{\gamma,Y}+m_D\right)
 =t\{\beta(m_Y+m_D)-m(g)\}
\]
by \eqref{eq:digitpair} and independence, including independence
of the quotients.
For the plane test insert all the extra
full partitions together by \eqref{eq:jetincrement}.
Their constant pairing is nonnegative by \eqref{eq:constanttest}
and \eqref{eq:resind} on the elementary tests and by
superadditivity on their sum.

This leaves the plane term $t\,m(g)+J(t)$. Put
$A_t=t\beta(m_Y+m_D)+J(t)$ and let $W^{\rm id}$ be the
interpolant of the ideal data with insertion. Apply
\eqref{eq:phiplus} to the elementary tests for the whole
list, as on page~\pageref{par:test}. Thus
\[
 \Phi(\chi)\ge kZ_2+A_t-D_1-(k+1)\beta^2T^{-240}.
\]
By \eqref{variational},
$\|W^{\rm id}\|^2\ge 2k\Phi(\chi)-k^2\|\chi\|^2$.
Consequently a lower bound for $\|W^{\rm id}\|^2$ is
\[
 2k\{kZ_2+A_t-D_1-(k+1)\beta^2T^{-240}\}
       -k^2(\sqrt{Z_2}+\beta T^{-250})^2 .
\]

For the original list omit $A_t$. Here $D_1$ is deducted
only once. The error of the lower bound is at most
\[
 2k(k+1)\beta^2T^{-240}
 + k^2\beta T^{-250}(2\sqrt{Z_2}+\beta T^{-250})=o(E_0)
\]
since $Z_2\le\beta^2T$ and $k\le2T^{60}$.
The integral remainder in the upper bound equals
$H^2-L^2\le\beta^2 Z^2=o(E_0)$. Together with the squared
norm comparison this proves \eqref{eq:exnorm} and
\eqref{eq:exinsert}.
\end{proof}

For the original list $\|z_i\|\le\sqrt{Z_2}+\beta T^{-190}$
by norm preservation and the approximation at a good prime.
Put $S_z=\sum_i\|z_i\|$. By \eqref{variational} and
\eqref{eq:localceiling},
\[
 D(W)+\|W\|^2=\sum_i\ell_{c_i}(z_i,W)
 \le S_z\|W\|\le\tfrac12(S_z^2+\|W\|^2).
\]
Since $S_z^2\le k^2 Z_2+o(E_0)$,
Lemma~\ref{res:slocinsert} gives
\[
 2D(W)\le\Big(\sum_i\|z_i\|\Big)^2-\|W\|^2
       \le 2kD_1+O(E_0).
\]
For the insertion, $\|z\|^2\le(t\sqrt T+3)^2=o(E_0)$.
The original functional at $W_z$ is at most $[W,W_z]$.
Consequently $\|W_z\|^2-[W,W_z]\le\ell_s(z,W_z)$.
By \eqref{eq:jetmixed} the error in replacing $W_z$ by $W$ is
at most $\|z\|d(W_z,W)\le\|z\|^2$, whence
\[
 \ell_s(z,W)\ge
 \tfrac12(\|W_z\|^2-\|W\|^2)-\|z\|^2.
\]
Combining these bounds with \eqref{eq:exinsert} gives
\begin{align}
 D(W)&\le kD_1+O(E_0),\notag\\
 \ell_s(z,W)&\ge k\{t\beta(m_Y+m_D)+J(t)\}-O(E_0),
 \label{eq:exjet}
\end{align}
where $s$ denotes the global point of insertion.
Moreover by the argument of \eqref{eq:ordreturn},
\begin{equation}\label{eq:exreturn}
 d\big(W(s)/(k\beta),w_s^{\rm glob}\big)\le T^{-9},
\end{equation}
where $w_s^{\rm glob}$ is the original sum on $X_a,Y,B$
at $\tau a$, or the exchanged sum at infinity. Write
$W^P$ for interpolation of the ideal data $B_{c_i}$.
Let $\Phi_P$ be the functional for the $k$ ordinary ideal
data alone. Choose the auxiliary directions away from $\bar s$
and all the ordinary nodes. By \eqref{eq:planeplus} and
the preceding lower estimate with no insertion,
\begin{align*}
 \|W^P\|^2&\le k^2Z_2-2kD_1+H^2-L^2,\\
 2k\Phi_P(\chi)-k^2\|\chi\|^2&\ge k^2Z_2-2kD_1-O(E_0).
\end{align*}
Since $[W^P,\chi]\ge\Phi_P(\chi)$ and $H^2-L^2=o(E_0)$,
subtraction and the evaluation estimate give
\[
 d(W^P,k\chi)^2=O(E_0),\qquad
 d(\chi(\bar s),B_s)\le\beta T^{-250}.
\]

We give the prime selection for the reverse comparison.
Set $b=\lceil2\beta T^4\rceil$ and let $H_s\ge2$ bound
the houses of $c_i$, $s$ when finite and $c_i-s$ when
defined.
Let $G$ bound the heights of the $z_i$ and the
height and radius of a rational approximant $y$ to
$w_s^{\rm glob}$ within $T^{-190}$, as provided in the
proof of \eqref{eq:linktarget}.
With $x=W(s)/(k\beta)$,
\eqref{eq:bandheight} applied with reference zero gives
\[
 R(x)\le b/\beta,\qquad
 k\beta\operatorname{ht}x\le
 kG+O_M\big((kb)^2\log(24kbH_s)\big).
\]
The linear forms are $X-(c_i-s)$ at finite $s$ and
$c_iX-1$ at infinity. In the latter case the input at
$c_i^{-1}$ is unchanged because changing local parameter
acts triangularly on its Taylor coefficients.

Take $\mathcal H=(T^{20}+G+kb+\log H_s)^5$ and
$\Lambda\ge\mathcal H^{10}$. This uses only a fixed
power of the initial parameters. By the distance estimate
for two rational summands after \eqref{eq:retainres},
with spacing parameter $T^{-20}$ and arbitrary means,
outside weight $T^{-20}$ we have
\[
 d(x,w_s^{\rm glob})\le
 d(\bar x_P,\overline{w_s^{\rm glob}}_P)+T^{-20}+2T^{-190}.
\]

Choose $P$ also good for evaluation at $s$, the $k$
inputs and the realization of $w_s^{\rm glob}$.
The extra weight excluded is at most
$1/10+(k+1)T^{-190}+O_M(k^2\log(2H_s)/\Lambda)$.
In particular the choice may depend on $s$.
By \eqref{eq:evdefect}, contraction in the data and
the coupling at $s$,
\begin{align*}
 d(\bar x_P,W^P(\bar s)/(k\beta))&\le (k\beta)^{-1}+T^{-190},\\
 d(\overline{w_s^{\rm glob}}_P,B_s/\beta)&\le T^{-190}.
\end{align*}
Evaluation contracts the distance between $W^P$ and $k\chi$, so
\[
 d(W^P(\bar s)/(k\beta),B_s/\beta)
 \le \frac{d(W^P,k\chi)}{k\beta}+T^{-250}.
\]
Thus, by the triangle inequality,
\[
d(x,w_s^{\rm glob})\ll_M
 \frac{\sqrt{E_0}}{k\beta}+(k\beta)^{-1}+T^{-20}
 \ll T^{15}/k+T^{-20}.
\]
This proves \eqref{eq:exreturn}.
Removing the mean contributes at most $T^{-190}$ in normalized
units, by the bound on $m(z_i)$.

\paragraph{Loss at the finite points and at infinity.}
Reduce $W$ and saturate at the chosen local origin as
in Section~\ref{sec:resorder}, obtaining $C$.
Put
$\xi=C/(k\beta)$, and write $O_s(q)$ for the loss of
$q$ jets of $W$ at a residue point.
The proof of
\eqref{eq:allorders}--\eqref{eq:ordconstant} is unchanged
over the number field.

Indeed \eqref{eq:changeorigin}
uses pure lattices functorial for integral matrices,
so every Taylor kernel still reduces into the corresponding
kernel and direct sums preserve rank.
The transition
matrices at the integral finite lifts and at infinity
have unit determinant.

The finite set in
\eqref{eq:ordinfty} can be any set of distinct finite
points, here all $p^f$ residues.
More generally one
may exchange zero and infinity in that estimate.
For constant tests the proof of \eqref{eq:ordconstant}
also gives the lower bound before evaluation on $C$,
since reduction into $C_e$ already gives the generic
intersection rank inequality upon division by $e$.

Let $T^-$ be the global opposite of the full partition in
the product splitting, reducing to $R^-$. The constant test has
degree zero. Thus \eqref{variational} and the preceding rank
inequality give
\[
 [C,\underline{R^-}]\ge [W,\underline{T^-}]
                  \ge\sum_i[z_i,T^-].
\]
For each $i$ separately choose a prime as in the proof of
\eqref{eq:ordopp}, good also for the approximation to $B_{c_i}$.
The change in the pairing on reduction is $O_M(1)$ and
$\|T^-\|\le\sqrt T$. By \eqref{eq:fixedpos},
\[
 [z_i,T^-]\ge -\beta(m_*+m_Y)
                 -O_M(1+\beta T^{-190}\sqrt T).
\]
Here the mass includes every block. Since
$k(1+\beta T^{-190}\sqrt T)\ll E_0/(\beta T^2)$, we obtain
\[
 [C,\underline{R^-}]\ge
       -k\beta(m_*+m_Y)-O_M(E_0/(\beta T^2)).
\]
Norm preservation on steps and \eqref{eq:exnorm} give
\[
 \|\xi\|^2=\frac{\|W\|^2}{k^2\beta^2}
 \le m_*+m_Y+O(T^{-90}).
\]
The independent array norm calculation gives
$\|w_0\|^2\simeq m_*+m_Y$ since the arrays are indicators.
This proves the norm assertion in \eqref{eq:exfib}.

Fix an integer $q\ge2\lceil\beta^2 T^6\rceil$. For each
insertion the rounded datum has radius at most $q/2$ and
$d(\bar z,tR_s)\le3$ for the corresponding single box.
For $H\le t\le\beta Z^6$ we have $J(t)=D_1$. At $s=0,\infty$,
\eqref{eq:ordlocal} and monotonicity bound the loss by $O_s(q)$.
Since $D(C)+O_s(q)\le D(W)$ by \eqref{eq:allorders}, we obtain
\[
 \ell_s(tR_s,C)-D(C)
 \ge \ell_s(z,W)-D(W)-3\|C\|
 \ge kt\beta m_Y-O(E_0).
\]
Indeed $\|C\|=\|W\|\le k\beta\sqrt T+O(\sqrt{E_0})$
by \eqref{eq:exnorm} and $Z_2\le\beta^2T$. Thus
\[
 \frac{3\|C\|}{E_0}\ll\frac{T^{30+1/2}}\beta+
 \frac1{\beta T^{15}}=o(1)
\]
by $k\le2T^{60}$ and $\beta=b_*\ge T^{c+1000}$.
The term $kJ(t)=kD_1$ cancels the upper bound for the degree
up to $O(E_0)$. Divide by $k\beta$ and use
$E_0/(k\beta^2)=T^{30}/k\le T^{-30}$ to get \eqref{eq:exhigh}.
Thus no bound
on the separate loss at infinity is needed at this stage.
For $t\le L$ we have $J(t)=t\beta(m_X-m_Y)$. In particular
\begin{align*}
 H[C(s_a),R_Y]&\ge kH\beta m_Y+\sum_{v'}O_{v'}(q)-O(E_0),\\
 L[C(s_a),R_a^*]&\ge kL\beta m_*-O_{s_a}(q)-O(E_0).
\end{align*}
For the first line take $t=H$ at infinity with $m_D=0$.
In \eqref{eq:ordinfty} the term $kJ(H)=kD_1$ cancels the
degree bound, leaving the sum over all finite residue points.
For the second take $t=L$ at $\tau a$ with $m_D=m_B$.
Then
\[
 L\beta(m_Y+m_B)+J(L)=L\beta(m_X+m_B)=L\beta m_*.
\]
Apply \eqref{eq:ordlocal} at $s_a$. In both lines the
replacement of the rounded datum in the pairing costs at
most $3\|C\|\ll E_0$.

\begin{lemma}[Sum of the losses at finite points]
For\label{res:slocloss} $q\ge2\lceil\beta^2 T^6\rceil$ and
$\varnothing\ne S\subseteq\mathbb F_{p^f}$ put
$O_S=\sum_{v'\in S}O_{v'}(q)$.
Then
\begin{equation}\label{eq:finitejetloss}
 \left(1-\frac{H}{L|S|}\right)O_S
      \ll (1+H/L)E_0 .
\end{equation}
\end{lemma}
\begin{proof}
In the first inequality above retain just the losses in $S$. For every $s_a\in S$,
\[
 \begin{aligned}
 [C(s_a),R_Y]+[C(s_a),R_a^*]
 &\le [C(s_a),R]\le -[C(s_a),R^-]\\
 &\le -[C,\underline{R^-}]
 \le k\beta(m_*+m_Y)+O(E_0/(\beta T^2)).
 \end{aligned}
\]
Indeed $(Y,X_a,B)$ is a product indexing of the original
block.
The full path on it is unchanged.
Its two factors
remain additive on reduction by \eqref{eq:redsumerr} and
the parallel line argument preceding \eqref{eq:fullforward}.

The opposite of the original full path therefore works for
every $a$.
Evaluation preserves norms and contracts distance
to the constant test, which gives the third inequality.
Put $r_0=H/L$. Multiplying the second insertion inequality by
$r_0$ and adding the first gives
\begin{align*}
 kH\beta(m_Y+m_*)+O_S-r_0O_{s_a}(q)
 &\le H\big([C(s_a),R_Y]+[C(s_a),R_a^*]\big)
      +O((1+r_0)E_0)\\
 &\le kH\beta(m_Y+m_*)+O((1+r_0)E_0),
\end{align*}
since $H\le\beta T^2$. The mass terms cancel.

Sum over one representative of each point in $S$. This yields
\[
 (|S|-r_0)O_S\ll |S|(1+r_0)E_0
\]
since the local loss depends only on the residue point, even
if a second lift is used elsewhere. Division by $|S|$ gives
\eqref{eq:finitejetloss}. We require no positivity of
$|S|-r_0$ until we take $S$ to be the full field.
\end{proof}

Apply Lemma~\ref{res:slocloss} to the entire residue field.
Since $p^f\ge 2$ and $H/L=e^{\lambda_p}\le e^{1/50}$,
\[
 1-\frac{H}{Lp^f}\ge1-\frac{e^{1/50}}2>\frac25 .
\]
Hence $0\le O_{v'}(q)\le O_S\ll E_0$ for each finite
point $v'$, uniformly in $q$ in the stated range.
The loss depends only on the residue point, even for the
extra lift. For $0\le t\le L$ we have
$J(t)=t\beta\log(H/L)=t\beta(m_X-m_Y)$. Applying
\eqref{eq:ordlocal} to the rounded datum in \eqref{eq:exjet}
therefore gives
\[
 \ell_{s_a}(tR_a^*,C)
 \ge kt\beta(m_X+m_B)-O_{s_a}(q)-O(E_0).
\]
At $a=0$ omit $B$ in the insertion to obtain the same
bound for $R_X$ with $m_B=0$. Divide by $k\beta$ and
use $E_0/(k\beta^2)\le T^{-30}$ to get \eqref{eq:exlow}.

For the value and the self pairing let $s$ be one of
the off-node lifts, with reduction $v'$, and set
$Y_s=W(s)/k$. The flag $W(s)$ has integral weights
and radius at most $2k\beta T^4$. Write $Y_s^0$ for $Y_s$
rounded down to integral weights. Then
$d(Y_s^0,Y_s)\le1$, and $\bar Y_s$ below denotes the
reduction of the unrounded flag. The $k$ ordinary nodes
avoid $s$, and $k\ge2$, so \eqref{eq:offjet} with
$c=k$ and test $W$ yields
$\ell_s(Y_s,W)\ge k^{-1}\|W\|^2$.
Since $R(Y_s^0)\le 2\beta T^4+1\le q/2$,
\eqref{eq:ordlocal} applies to $Y_s^0$ with loss at most
$O_{v'}(q)$ by monotonicity in the jet length.
Changing the datum before and after reduction loses at most
$\|W\|+\|C\|=2\|W\|$ by \eqref{eq:jetmixed}. Hence
\[
 \ell_{v'}(\bar Y_s,C)\ge
 k^{-1}\|W\|^2-O_{v'}(q)-2\|W\| .
\]
Here $\|\bar Y_s\|=\|C(v')\|/k$ by norm preservation,
without any assertion that evaluation commutes with reduction.
By the local ceiling,
$[C(v'),\bar Y_s]\ge\ell_{v'}(\bar Y_s,C)$.
Subtracting $2k[C(v'),\bar Y_s]$ from $2\|W\|^2$
and dividing by $k^2\beta^2$ gives
\[
 d\big(\xi(v'),\bar Y_s/\beta\big)^2\le
 \frac{2O_{v'}(q)+4\|W\|}{k\beta^2}.
\]
For finite $v'$ the right side is $O(T^{-30})$.
By \eqref{eq:exreturn} and contraction,
$\delta_s=d(\bar Y_s/\beta,w_a)\le T^{-9}$.
This proves the value assertion of \eqref{eq:exfib}. For
the self pairing, \eqref{eq:jetmixed} gives
\[
 \frac{\ell_{v'}(\beta w_a,\xi)}{\beta}
 \ge \|\xi\|^2-\frac{O_{v'}(q)+2\|W\|}{k\beta^2}
                  -\delta_s\|\xi\|.
\]
Since $\|\bar Y_s/\beta\|=\|\xi\|$, we have
$\|\xi\|^2\ge\|w_a\|^2-\delta_s(\|\xi\|+\|w_a\|)$.
For $0\le t\le\beta$ concavity and $\ell_{v'}(0,\xi)=0$
give
\[
 \ell_{v'}(t w_a,\xi)\ge
 \frac{t}{\beta}\ell_{v'}(\beta w_a,\xi).
\]
Thus the normalized error is at most
\[
 \frac{t}{\beta}\left(
 \frac{O_{v'}(q)+2\|W\|}{k\beta^2}
 +\delta_s(2\|\xi\|+\|w_a\|)\right),
\]
which proves \eqref{eq:exself}.

Finally use the insertion at zero with $t=H$, observing
$X$ only. The version of \eqref{eq:ordinfty} with the
roles reversed, evaluated at $s_1=1$, gives
\[
 kH\beta m_Y+O_\infty(q)\le H[C(1),R_X]+O(E_0).
\]

By \eqref{eq:exfib} and the assumed bound for
$[w_1,R_X]$, this gives $O_\infty(q)/(k\beta^2)
\lesssim_0 0$, since $H/\beta\le Z$. The same value
and self pairing argument now applies to the exchanged
sum at infinity. Equation \eqref{eq:exjet} with $t\le L$
at infinity and \eqref{eq:ordlocal} give the remaining
inequality in \eqref{eq:exinf}. This finishes the single
increment calculation.

\paragraph{Uniform error in the exchange.}
We record how the loss at infinity enters \eqref{eq:excount}.
In this paragraph write $T=\mathcal T$ and let $\nu$ bound
the absolute errors in \eqref{eq:exmasses}, the upper error
in $[R_X,w_1]\le m_Y+\nu$ for the second family and the
discrepancy in squared norms upon exchange.

Put
$\omega_0=\nu+T^{-9}\le1$.
Measure errors in $\ell$ and
$D$ for $\xi$ after division by $\beta$, and distances
between values of $\xi$ without that division.
Fix a power
${\mathfrak B}=Z^{a_1}\ge2$ bounding the following quantities before the choice of
$c$.
\[
 \begin{gathered}
 \|R\|,\ \|R_X\|,\ \|R_Y\|,\ \|R_a^*\|,\ 
 1+\|w_a\|,\ 1+\|w'\|,\quad
 Z^6,\ P,\ P',\ 1+\eta_p^{-1},\\
 n,\quad r_1+r_2+1,\quad
 \text{the number of boxes used in the exchange}.
 \end{gathered}
\]
Here $P,P'$ are the powers in the change of variable,
$n=p^f$ is the number of finite points, and the norm bounds
are imposed on both families. Such a power exists since
$d\log q_{\max}\le d(Z^5+1)\log p$, the lists have fixed
polynomial length and each box has at most $n_*$ layers.
The bound $1/\eta_p\ll z^3$ follows from \eqref{eq:lowergrid}.

Before the changes of variable the finite value error is $O(T^{-9})$,
by \eqref{eq:exreturn} and the square root of the normalized
finite loss $O(T^{-30})$. The upper error in squared norm
is $O(T^{-30})$ by \eqref{eq:exnorm}. At infinity the
preceding insertion at zero gives
\[
 \frac{O_\infty(q)}{k\beta^2}
 \le \frac H\beta\big(\nu+\|R_X\|\,d(\xi(1),w_1)\big)
                +O(T^{-30})\ll {\mathfrak B}^2\omega_0 .
\]
Thus the value error there is $O({\mathfrak B}\sqrt{\omega_0})$.
For either value write $w$ for the target and
$\delta_s=d(\bar Y_s/\beta,w)$. In the self pairing the
change of datum and the change of squared norm together
contribute at most
\[
 \delta_s(2\|\xi\|+\|w\|)\ll\mathfrak B T^{-9}
\]
in normalized units, in addition to the local loss and the
rounding error $O(\|\xi\|/\beta)$.

The jet bounds from \eqref{eq:exjet} contribute $O(T^{-30})$
in these units before the local losses.
Consequently all
the errors used after the two changes of variable, including
the constant pairings multiplied by $H_0/\beta$, are
$O({\mathfrak B}^4\sqrt{\omega_0})$.

Indeed each jet bound acquires
at most one factor $P$ or $P'$, and $H_0/\beta\le {\mathfrak B}^2$.
The same estimates apply to the extra lift for distinct
kernels.

For equal kernels use first Lemma~\ref{res:slocfinite} for $e-[\xi,\zeta]$
with $0<\delta\le1$. In Lemma~\ref{res:slocgap} we have
$\|z\|/\beta\le {\mathfrak B}^3$, $\beta/\epsilon\le {\mathfrak B}$,
$g/\beta\ll {\mathfrak B}^4\sqrt{\omega_0}$ and
$(B_+-B_-)/\beta\ll {\mathfrak B}^4\sqrt{\omega_0}$.
In fact Lemma~\ref{res:slocfinite} gives
\[
 e-[\xi,\zeta]\ll
 {\mathfrak B}^2\delta+
 {\mathfrak B}^4\delta^{-2}\sqrt{\omega_0}.
\]
In Lemma~\ref{res:slocgap} the value errors $e_s,e_w$ are
$O({\mathfrak B}\sqrt{\omega_0})$. Hence
\[
 \begin{aligned}
 \frac{B_+-B_-+(\|z\|+\epsilon\|y\|)e_w}{\epsilon}
 &\ll {\mathfrak B}^5\sqrt{\omega_0},\\
 \|\omega\|\sqrt{o_1+2g/\epsilon}
 &\ll {\mathfrak B}^{7/2}\omega_0^{1/4}.
 \end{aligned}
\]
Adding, with $\omega_0,\delta\le1$, gives for both orders of the gap
\[
 e-[x_0,u']\ll_M {\mathfrak B}^8
       \big(\delta+\delta^{-2}\omega_0^{1/4}\big).
\]
The fourth root allows for recovery of the value at
infinity and then for the square root in
\eqref{eq:jetresidual}. For different kernels include
also the error of \eqref{eq:transverse}, which may be
required to be at most $\nu$.

For example, to obtain total error at most $Z^{-a}$,
$a\ge1$, put $\delta=Z^{-a-2}{\mathfrak B}^{-14}$ and require
$\nu,T^{-9}\le\delta^{16}$.
Take the errors of
\eqref{eq:exadd}, \eqref{eq:exdel} and of changing sides
at most $\delta$ per operation.

The count in Lemma~\ref{res:sloccount} is at most $4\mathfrak B^4$, so the total is
$O_M({\mathfrak B}^{12}\delta)=o(Z^{-a})$.
To attain the required $\nu$ we use stability at the total
number of increments. The proof of \eqref{eq:digshift}
uses only the finite point estimates, which precede the
application of the bound on $[R_X,w_1]$.

\paragraph{From the exchange to stability.}
We now conclude the disjoint chain comparison of
Section~\ref{sec:localrules}. The depth used in the exchange
can exceed the depth available on the original boxes.

\begingroup
\edef\insertnumber{\thetheorem a}
\renewcommand{\thetheorem}{\insertnumber}
\renewcommand{\theHtheorem}{jlocdisjoint}
\begin{proposition}[Pairing on disjoint chains]\label{res:jlocdisjoint}
Let $a_i\le a_f$ and $c_i\le a_{f'}$ be admissible arrays,
$1\le i\le n$, with $n$ polynomially bounded in $Z_*$.
Suppose $f,f'$ are supported on disjoint sets of chains and
\[
 R=\sum_{\tau,j}(f_{\tau j}+f'_{\tau j})\le Z_*^3,\qquad
 \max_V\sum_{(\tau,j)\in V}(f_{\tau j}+f'_{\tau j})\le r .
\]
Let $X,W$ be internally independent lists on sides admissible
at depth $r$ in Section~\ref{sec:digits}. For $G$ the identity
or the map in \eqref{eq:chainshear}, assume
\[
 \Pr\{R_r(W_i)\ne (GR_r(X))_i\}\le\tau_{\rm sc}/16
 \qquad(1\le i\le n).
\]
Then for each fixed $k\ge1$, with the scales chosen accordingly,
\[
 [\overline{a(X)},\overline{c(W)}]\le Z_*^{-k}.
\]
\end{proposition}
\addtocounter{theorem}{-1}
\endgroup
\begin{proof}
First use only sides admitting $R$ digits. Each indicator
$F_i,G_j$ of Section~\ref{sec:chainexchange} has total depth
at most $R$. Lemmas~\ref{res:locincrement} and~\ref{res:locsample}
therefore give \eqref{eq:stabres} at $R$ by truncation of residues.
In this deduction \eqref{eq:digshift} uses the finite values
in \eqref{eq:exfib}, obtained from \eqref{eq:exreturn}
and \eqref{eq:finitejetloss} with the two blocks in
Section~\ref{sec:digits}. To bound the finite losses we
insert a datum at infinity using \eqref{eq:exjet}, which
follows from \eqref{eq:exnorm} and \eqref{eq:exinsert}.
This step requires no bound on $O_\infty(q)$.

Thus Lemma~\ref{res:slocunit} applies at total depth. Its
estimate for $[R_X,u_1]$ supplies the additional hypothesis
of \eqref{eq:exinf} for the second family. For equal kernels,
Lemmas~\ref{res:slocfinite} and~\ref{res:slocgap} give
\[
 e\lesssim_0[\xi,\zeta]\lesssim_0[x_0,u'] .
\]
For distinct kernels the lift with residues $0,1$ gives
$e\lesssim_0[x_0,u']$ directly by \eqref{eq:transverse}. By Lemma~\ref{res:slocsides}
at depth $R$ we may change the first marked side from $Q_0$
to $Q_1$ and back. The two pairings at unequal sides are
$e$ and $[x_0,u']$, respectively, proving \eqref{eq:exswap}.
By Lemma~\ref{res:sloccount} and the uniform error estimate above,
for independent boxes $D_i$ of side $Q_0$ we have
\[
 [\overline{a_f(D)},\overline{a_{f'}(D)}]
 =\Phi(n\{(r_1,r_2)\})\lesssim_0 0,\qquad
 r_1=\sum f_{\tau j},\quad r_2=\sum f'_{\tau j}.
\]

For the comparison at total depth on the largest box take
$n=1$, $G=1$ and $W=X$. Lemma~\ref{res:locorder} gives stability
of both arrays at $R$. Apply \eqref{eq:incstable} in each
argument and Lemma~\ref{res:slocsides} at $R$ to get
\[
 [C_{a_1}(q_{\max},X),C_{c_1}(q_{\max},X)]
 \lesssim_0 \Phi(\{(r_1,r_2)\})\lesssim_0 0 .
\]
This holds for every such pair. In particular it applies
to each partial union of chains and the next chain of a
single array. Their global pairing is $\simeq0$ by
Lemma~\ref{res:sloccommon}. Thus \eqref{eq:redsumerr} gives
\eqref{eq:chaincut}, with the accumulated error bounded in
the proof of Proposition~\ref{res:locstab}. This supplies
the decomposition used there and completes the proof of
stability at the maximum chain depth.

Finally apply Proposition~\ref{res:locstab} to each entry
and both indicators at $r$. By Lemmas~\ref{res:locincrease}
and~\ref{res:slocsides},
\[
 \begin{aligned}
 [\overline{a(X)},\overline{c(W)}]
 &\lesssim_0 [\overline{a_f(X)},\overline{c(W)}]
 \simeq [\overline{a_f(W)},\overline{c(W)}]\\
 &\lesssim_0 [\overline{a_f(W)},\overline{a_{f'}(W)}]
 \simeq [\overline{a_f(D)},\overline{a_{f'}(D)}].
 \end{aligned}
\]
For the middle comparison in the first line choose $b$
with $\|\overline{c(W)}\|\le Z_*^b$ uniformly in the
lists, using the individual norm bounds and polynomial
length. Take $\epsilon=Z_*^{-k-2}$ and use the repeated
array assertion of Lemma~\ref{res:slocsides} to precision
$\epsilon Z_*^{-b}$. Lemma~\ref{res:netquad} then gives
\[
 \big|[\overline{a_f(X)},\overline{c(W)}]
      -[\overline{a_f(W)},\overline{c(W)}]\big|
 \le Z_*^b\,\epsilon Z_*^{-b}=\epsilon .
\]
The second application of \eqref{eq:incstable} interchanges
the arguments and uses $G=1$ on $(W,W)$.
For the last change take the same lift $D$ in both
arguments of Lemma~\ref{res:slocsides} at depth $r$.
Its side $Q_0$ also admits $R$ digits, so the indicator
estimate on $D$ applies without requiring $R$ digits
on $X,W$. With precision $\epsilon$ in each of the other
three comparisons and the indicator estimate, the total
is at most $5\epsilon\le Z_*^{-k}$.
\end{proof}

\subsection{Four comparisons on the residue space}\label{sec:fourres}\label{part:231}
We prove \eqref{eq:massupper} by translating the variables,
using stability from Section~\ref{sec:digits}, removing the
independent summands and pairing with a full partition.
The resulting mass bound gives \eqref{rescalem}.

Write $P(X)$ and $C(X)$ for the sums of the realizations of
the first and second lists, respectively. The second list is
stable and its $b$th entry has function mass $A_{v,b}/A$.

In \eqref{rescalem} these are the merged functions and
$w_b$, respectively, with $r=D_*$.
In \eqref{eq:ptmass} take
the second list to be the cell indicators on the smaller boxes
and zero on the first, with $r$ at least the depth of the cell.
In this application $a^2=a$ for every indicator, so the mass
is the squared array norm of the second list.
Write $X_b$ for the independent box inputs of sides $q_b$,
with $p^r\Upsilon^2\le q_b\le q_{\max}$ and the digit
side conditions of Section~\ref{sec:digits}.

Subscript
$\max$ means that all sides are changed to $q_{\max}$.
In this argument choose $\kappa$ for the list at hand.
If there are at most $Z_*^a$ boxes one may take $\kappa=a+8$.
Indeed each box has entropy $\le d\lceil Z_*^5\rceil\log p$,
and an array on it has squared norm at most
$dm\log Z_*+1$.

This also covers the longer list in
\eqref{eq:ptmass}, for which the copy count is fixed before
the internal precision is chosen.
\begin{proposition}[Upper bound by the mass of a stable list]
For\label{res:locmass} the independent inputs and admissible lists above, assume
the second list is stable at $r$ digits to arbitrary fixed
precision. Then for any fixed $k$, with the scales chosen accordingly,
\[
 [\overline{P(X)},\overline{C(X)}]
 \le \sum_b A_{v,b}/A+Z_*^{-k}.
\]
\end{proposition}
\begin{proof}
Take independent uniform digits $D,H$ of sides $p^r,p^{J-r}$
independent of $X$.

Put
\[
 \begin{aligned}
 X'&=X-\widetilde D\bmod(q_b)_b,&
 D^+&=\widetilde D+p^r\widetilde H,\\
 W&=D^++\widetilde{R_r(X')}\bmod q_{\max},&
 L&=P(X')\boxplus\mathcal F(D).
 \end{aligned}
\]
Translation for fixed $D$ makes $X'$ independent of $(D,H)$.
Conditionally on $X'$, $W$ is a translate of the uniform
tuple $D^+$, so $W$ is independent of $X'$ as well.
Since $p^r\mid q_{\max}$,
\[
 R_r(W_b)=D_b+R_r(X'_b)\pmod{p^r}.
\]
For $X_b$ the same identity holds unless the sum
$\widetilde X'_b+\widetilde D_b$ wraps modulo $q_b$.
Conditioning on $D_b$ and using the uniformity of $X'_b$,
\[
 \Pr(R_r(W_b)\ne R_r(X_b)\mid D_b)
 \le\sum_{j=1}^d\frac{(\widetilde D_b)_j}{q_b}
\le\frac{dp^r}{q_b}\le\frac{d}{\Upsilon^2}\le\tau_{\rm sc}/8 .
\]

For $k\ge1$ take $e=Z_*^{-k-1}$, with stronger auxiliary
precisions as needed for the four inequalities
\begin{align*}
 [\overline{P(X)},\overline{C(X)}]
 &\le [\overline L,\overline{C(X)}]+e\\
 &\le [\overline L,\overline{C_{\max}(D^+)}]+2e\\
 &\le [\overline{\mathcal F(D)},\overline{C_{\max}(D^+)}]+3e\\
 &\le \sum_b A_{v,b}/A+4e.
\end{align*}
We explain the hypotheses and where each error enters.
\begin{enumerate}
\item Put $F=\mathcal F(D)$, $P=P(X)$, $C=C(X)$ and
$\theta=e/(4Z_*^{\kappa+1})$. Independence gives
$[P,F]=[C,F]=0$ before reduction. At the chosen origin we need
\[
 0\le[\bar P,\bar F]\le\theta^2,\qquad [\bar C,\bar F]\ge0 .
\]
The lower bounds follow by contraction. For the upper bound
use \eqref{eq:linkstrip} as in Lemma~\ref{res:locind}, adding
the entries of $P$ one at a time with $w=F$.
Indeed $\sigma^2=H(D)=ndr\log p\le Z_*^{\kappa}$, so the
centered clipping of $F$ at $\sqrt{\mathcal T}$ has radius
at most $2\sqrt{\mathcal T}$ and error $\xi$ satisfying
\[
 \xi^2\le 2^{3/2}Z_*^\kappa
          \exp(-\mathcal T/(8Z_*^\kappa)).
\]
Each entry is independent of the preceding entries together
with $D$. The partial norms are at most $n Z_*^2$.
Choosing $c$ sufficiently large in terms of $\kappa,k$ gives
$n(\gamma+3\mathcal T\xi)\le\theta^2$.
By \eqref{eq:redsumerr},
\[
 d(\overline{P\boxplus F},\bar P\boxplus\bar F)\le\sqrt2\,\theta .
\]
Use Lemma~\ref{res:loctranslate} with $U=X'$, $V=X$,
$E=D$ and $f_b(D)=\widetilde D_b$. The probability of a
wrap is at most $dp^r/q_b$ as above. Thus
$d(P\boxplus F,L)\le\theta$ with the precision increased
if necessary. Superadditivity and contraction give
\[
 [\bar C,\bar P]\le [\bar C,\bar P\boxplus\bar F]
 \le [\bar C,\bar L]+(1+\sqrt2)\theta\|C\|
 \le [\bar C,\bar L]+e .
\]
\item Replace $\overline{C(X)}$ by
$\overline{C_{\max}(W)}$ using stability and
Lemma~\ref{res:locind}.
To remove $\widetilde{R_r(X')}$ from $W$, take
$\alpha=L$, $\beta=C_{\max}(W)$,
$\beta'=C_{\max}(D^+)$ and $u=\mathcal F(X')$ in
Lemma~\ref{res:slocopposite}.

Indeed place $X'$ and $(D,H)$ on disjoint blocks as in the
application following Lemma~\ref{res:slocopposite}. The first
block supports $P(X')$, the second supports both $\mathcal F(D)$
and $C_{\max}(D^+)$. The latter two have zero invariant
projection. Thus $L$ and $\beta'$ are parallel to the same
line through $u$. For $\beta$ use instead the independent
pair $X',W$.
The translating vector is a function of the
retained observation $X'$.
For fixed $X'$ each coordinate of $D_b^+$ is uniform on
$\{0,\ldots,q_{\max}-1\}$. Thus
\[
 \Pr\big(\widetilde W_b\ne\widetilde{D_b^+}+
      \widetilde{R_r(X'_b)}\mid X'\big)
 \le\frac{\sum_{j=1}^d(\widetilde{R_r(X'_b)})_j}{q_{\max}}
 \le\frac{dp^r}{q_{\max}}\le\frac d{\Upsilon^2}.
\]
This verifies \eqref{eq:fulltranslate} for $U=D^+$,
$V=W$, $E=X'$ and $f_b(X')=\widetilde{R_r(X'_b)}$,
also when $q_b=q_{\max}$. Indeed $H(X')\le ndJ\log p$
is polynomially bounded in $Z_*$. Put
$\delta=e/(2Z_*^{\kappa+3})$. For $n$ boxes, take the
errors of Lemma~\ref{res:locind} at most $\delta/4$ per list
and the stability errors at most $\delta/(2n)$ per entry
(the empty list is immediate). Then
\[
 d(\overline{C(X)},\bar\beta)\le\delta,\qquad
 d(\beta\boxplus u,\beta'\boxplus u)\le\delta ,
\]
where the second comparison uses the same precision in
\eqref{eq:fulltranslate}. The first estimate contributes
at most $\delta\|L\|$ by the Lipschitz bound for the pairing.
For the second apply \eqref{eq:oppositemove} in the direction
\[
 [\bar L,\bar\beta]\le[\bar L,\overline{\beta'}]+\delta\|L\| .
\]
The total error is at most $2\delta\|L\|\le e$.
\item The test now depends on $(D,H)$ independently of
$X'$. Apply Lemma~\ref{res:locremove} with $U=\mathcal F(D)$,
removing all the entries of $P(X')$.
\item Put $U=C_{\max}(D^+)$. We have
\[
 [U,\mathcal F(D,H)]\simeq\sum_b A_{v,b}/A,\qquad
 [U,\mathcal F(H)]\gtrsim_0 0 .
\]

For the first identity use
$\mathcal F(D^+)=\mathcal F(D,H)$, since
$D=D^+\bmod p^r$ and $H=\lfloor\widetilde{D^+}/p^r\rfloor$.
In particular the $D_b^+$ are independent uniforms of side
$q_{\max}$. Write $U_b$ for the corresponding summands of $U$.
By the independent product formula and the single-box estimate
in the proof of Lemma~\ref{res:slocfull},
\[
 \begin{aligned}
 [U,\mathcal F(D,H)]&=\sum_b[U_b,\mathcal F(D_b^+)],\\
 \left|[U_b,\mathcal F(D_b^+)]-A_{v,b}/A\right|
 &\le e_{\rm sc}\mathcal T^2 .
 \end{aligned}
\]
Here the function mass is independent of the box side, by
\eqref{chainmass} for the chain functions and by integration
of the indicators for \eqref{eq:ptmass}. The auxiliary prime
may be chosen separately for each summand.

For the second estimate, the entropy of the tuple $H$ of
higher digits equals $nd(J-r)\log p\le\mathcal T^2$.
By \eqref{eq:obspositive}, which uses \eqref{eq:fixedpos},
and superadditivity,
\[
 [U,\mathcal F(H)]\ge -n e_{\rm sc}\mathcal T^2 .
\]
In both comparisons the transfer of the pairing uses the
two-term norm calculation following Lemma~\ref{res:sraymixed}.

Since $U$ is supported on the full block $(D,H)$,
\eqref{eq:fullparallel} and Lemma~\ref{res:slocline}
preserve its pairing with $\mathcal F(D,H)$ under reduction.
To split the reduced observation, place $D,H$ on independent
blocks. The positive and negative full paths on the $D$ block
are both orthogonal to $\mathcal F(H)$ by \eqref{eq:perpsplit}
and \eqref{eq:disjointzero}, since $\Pi\mathcal F(H)=0$.
Thus Lemma~\ref{res:slocline} gives the exact equality
\[
 \overline{\mathcal F(D,H)}
 =\overline{\mathcal F(D)\boxplus\mathcal F(H)}
 =\overline{\mathcal F(D)}\boxplus\overline{\mathcal F(H)} .
\]
By \eqref{eq:superpair} and contraction we obtain
\[
 \begin{aligned}
 [U,\mathcal F(D,H)]
 &= [\bar U,\overline{\mathcal F(D)}\boxplus
                         \overline{\mathcal F(H)}]\\
 &\ge [\bar U,\overline{\mathcal F(D)}]+[\bar U,\overline{\mathcal F(H)}]\\
 &\ge [\bar U,\overline{\mathcal F(D)}]+[U,\mathcal F(H)] .
 \end{aligned}
\]

Indeed, for $n\le Z_*^a$ choose $c$ so that
$(c+2)(c+6)>a+k+1$. Then both errors are bounded by
$n e_{\rm sc}\mathcal T^2\le Z_*^{a-(c+2)(c+6)}\le e/2$
for large $x$.
\end{enumerate}
This proves the estimate with error $\le Z_*^{-k}$.
\end{proof}
Place the common observation $B$ on a block independent of
$X$ and take the opposite $B^-$ in this product indexing.
For $V=P(X),C(X)$, the zero invariant projection of $V$
and \eqref{eq:disjointzero} give $[V,B]=[V,B^-]=0$.
By Lemma~\ref{res:slocline} the two reduced pairings
still vanish, and reduction commutes with addition of
either $B$ or $sB$. In the parallel set of the reduced
line both reduced flags therefore have zero component
along the line. Since $\|\bar B\|^2=H_0$, we get
\[
 [\overline{P(X)\boxplus B},\overline{C(X)\boxplus sB}]
 =[\overline{P(X)},\overline{C(X)}]+sH_0 .
\]
Take $k=4$ in Proposition~\ref{res:locmass} to obtain
\eqref{rescalem}.
For \eqref{rescaleb} the local comparison
\eqref{eq:upperray} on centered inputs gives
\[
 b_v(y,\iota_v(Au))\le A[\overline y,\overline u]+2\|y\|.
\]
With $y=P^*$, $2\|y\|\le2Z_*^{\kappa+2}\le b_*Z_*^{-3}$
by the choice of $b_*$.

\subsection{Why the auxiliary prime is split}\label{part:232}
To estimate $[Z,F]$ in Section~\ref{part:206}, recall that
$Z=Y\boxplus B$. We take cell infima at a place above $q_0$.
Since $q_0$ splits completely, its Frobenius is the identity
and the Galois coordinate stays fixed along each chain.

\begingroup
\edef\insertnumber{\thetheorem a}
\renewcommand{\thetheorem}{\insertnumber}
\renewcommand{\theHtheorem}{jsplit}
\begin{lemma}[Pairing at the completely split auxiliary prime]
For\label{res:jsplit} the complementary functions in \eqref{complement}
and the realization of Section~\ref{part:206}, the pairing at a
place above $q_0$ satisfies $[Z,F]\le H_0+Ix^{-9}$.
\end{lemma}
\addtocounter{theorem}{-1}
\endgroup
\begin{proof}
Put $L_1=\log q_0$. Choose $\mu_0$ in the retained interval
of the terminal cell. Then on the chain
\[
 \mu_i=q_0^{-i}\mu_0,\qquad
 t_i=\log(a_0/\mu_i)=t_0+iL_1,\qquad \tau_i=\tau .
\]
The sum of the individual infima
at cell $i$ is at most $f_\tau(t_i)+P_\tau(t_i)$, even at a
cut between pieces. Since the support lies in $[0,2L_1)$,
at most two sampled times contribute. With $t$ the representative
of $t_0$ modulo $L_1$ in $[0,L_1)$, the total depth satisfies
\[
 \sum_i d_i\le f_\tau(t)+P_\tau(t+L_1)\le N
\]
by the pointwise bound following \eqref{complement}.
Thus the merged depths satisfy the chain bound with $r=N$.
Their total is at most $dJ_{q_0}N\le Z_*^3$ by \eqref{eq:lowergrid}.
For $p=q_0$ and $m=\lceil x\log^2 x\rceil$ we have
\[
 \log\big(\max(Y_{\rm sc}^m,q_0^N)\Upsilon^2\big)
 =O(x\log^3 x)=o(\log q'),\qquad
 \log(q'\Upsilon)=O(x^2)<\log q_{\max}.
\]
These are the side conditions of Proposition~\ref{res:locstab}.

Put $V_0=(Y_b\bmod Q^{r'})_b$ and $D_0'=(Y_b\bmod q_0^N)_b$.
Since $q'=Q^{r'}q_0^N$ and $(Q,q_0)=1$, the Chinese remainder
theorem and Lemma~\ref{res:locobs} give
\[
 \Pr(V_0=z,D_0'=z'\mid (Z_i)_i)
 =(Q^{r'})^{-Id}(q_0^N)^{-Id}
\]
for every pair of residues. Summing over $z'$ and over $z$ gives
the two marginal probabilities $(Q^{r'})^{-Id}$ and $(q_0^N)^{-Id}$.
Neither depends on $(Z_i)_i$. Averaging over $(Z_i)_i$ therefore
preserves the product law.

Choose $\widetilde H$ independently of the original variables,
uniform modulo $q_{\max}/q_0^N$, and use the fixed representatives
$\widetilde D_0'$ to form $Y^+=\widetilde D_0'+q_0^N\widetilde H$.
Each residue $w$ modulo $q_{\max}$ determines just one pair of
lower and higher digits. Hence
\[
 \Pr(Y^+=w\mid V_0=z)
 =(q_0^N)^{-Id}(q_{\max}/q_0^N)^{-Id}=q_{\max}^{-Id}.
\]
Thus $Y^+$ is independent of $V_0$ and
$Y_b^+\equiv Y_b\bmod q_0^N$ for every $b$.
Write $\widehat P^+$ for the realization on $Y^+$.
Apply Proposition~\ref{res:locstab} to each of the $I$ entries
and Lemma~\ref{res:locind} to the two sums, each time with
error at most $Z_*^{-\kappa-5}$. The total distance error is
at most $(I+2)Z_*^{-\kappa-5}\le Z_*^{-\kappa-3}$.

Put $R=\overline{\widehat P^+}$ and $S=\overline{\mathcal F(V_0)}$.
The same norm bounds as for $P^*$ give
$\|R\|\le Z_*^{\kappa+2}$, while $\|S\|^2=Idr'\log Q\le Z_*^{2\kappa}$.
Take $L=\lceil Z_*^{4\kappa+14}\rceil$ independent copies
of the input list of $\widehat P^+$, jointly independent
of $V_0$. Write $R_i$ for their reduced sums. Each pair
$(R_i,S)$ has the original pairing by equivariance.
Choose the exponent of the internal precision after fixing
$\kappa$. The concatenation of the $L$ lists still has
polynomial length in $Z_*$. Denote their unreduced sums by
$V_i$. Use Lemma~\ref{res:locind} with error $(L+1)^{-1}$
on each list and on the concatenation, grouping by copies.
Contraction of addition gives
\[
 d\left(\mathop{\boxplus}_i R_i,
      \overline{\mathop{\boxplus}_i V_i}\right)
 \le \frac{L}{L+1}+\frac1{L+1}=1 .
\]
Before reduction the $V_i$ have disjoint supports and zero
invariant projection. Hence
$\|\boxplus_i V_i\|^2=L\|R\|^2$. By norm preservation and
superadditivity,
\[
 L[R,S]\le [\boxplus_i R_i,S]\le(\sqrt L\|R\|+1)\|S\|
 \le L Z_*^{-3}.
\]
Thus
\[
 \operatorname{dist}(\overline{\widehat P},\overline{\widehat P^+})
 \le Z_*^{-\kappa-3},\qquad
 [\overline{\widehat P^+},\overline{\mathcal F(V_0)}]\le Z_*^{-3}.
\]
The pairing is Lipschitz in its first argument with constant the
norm of the second. Since reduction preserves the norm,
\[
 \left|[\overline{\widehat P},\overline{\mathcal F(V_0)}]
       -[\overline{\widehat P^+},\overline{\mathcal F(V_0)}]\right|
 \le Z_*^{-\kappa-3}\|\mathcal F(V_0)\|\le Z_*^{-3}.
\]
Consequently
\[
 [\widehat P,\mathcal F(V_0)]
 \le[\overline{\widehat P},\overline{\mathcal F(V_0)}]
 \le2 Z_*^{-3}\le Z_*^{-2}.
\]
The first inequality follows from contraction. Split off the
independent common partition $B$ in $F=\mathcal F(V_0)\boxplus B$.
Then
\[
 [P^*,F]=[\widehat P,\mathcal F(V_0)]+H_0 .
\]
Indeed the squared norms and squared distance defining the
pairing split over the independent factors.
By Proposition~\ref{res:locmerge} and $\|F\|\le\sqrt I x^2\le Z_*^\kappa$,
\[
 [P^{\rm fl}\boxplus B,F]\le H_0+Z_*^{-2}+Z_*^{-\kappa-3}\|F\|
 \le H_0+Z_*^{-1}.
\]

Finally \eqref{eq:flatdist} gives
$\operatorname{dist}(Y,P^{\rm fl})^2\le16Id\,x^{-25}+Z_*^{-1}$
at this place. The squared errors of the independent pieces add.
With $\|F\|^2\le Ix^4$ from Section~\ref{sec:twosets} and
$Z_*\ge x^{120}$ this gives
\[
 [Z,F]\le H_0+Z_*^{-1}+
 \sqrt I\,x^2(16Id\,x^{-25}+Z_*^{-1})^{1/2}\le H_0+Ix^{-9}.
\]
\end{proof}

\part{Zero exclusion and Artin holomorphy}\label{pt:zeros}
\section{Zero exclusion from a one-sided prime estimate}\label{zero}\label{part:233}
Starting from \eqref{one} of Proposition~\ref{res:kerone}, we first
prove convergence after summing over $G$. Two nearby completely split
primes $q<q'$ then give a short translation of length $\log(q'/q)$
from the long translations in \eqref{increment}. This yields the
individual limits and hence \eqref{Z} of Section~\ref{sec:orders},
independently of the quadratic argument.

Section~\ref{part:238} gives a second calculation of the limits
by effective Chebotarev.

\subsection{The arithmetic estimate}\label{part:234}
Both $Z$ and $X'$ in Proposition~\ref{res:kerone} may
depend on $c$. To sum over $G$, we replace them by $\infty$ and $qX$,
respectively, with error $O_{M,B,\alpha}(X^{-\alpha})$.

Write
\[
 W_4(y)=\int_0^y\frac{1-(1-v)_+^4}{v}\dd v,\qquad
 K_X(p)=X^{-1}W_4(X/p),\qquad F(y)=4-W_4(y)/y .
\]
Here $F$ is a scalar kernel, unrelated to the previous vector tests.
Fix $0<\alpha<1/2$. We require an exponent $A=A(M,\alpha)\ge1$
with the following property. For each fixed $B>A$, suppose that
\[
 X\ge X_0(M,B,\alpha),\qquad X^A\le q\le X^B,\qquad
 q\ \text{a rational prime splitting completely in }M .
\]
For every $c\in G$ there must exist $Z,X'$ satisfying
\[
 Z\ge(qX)^2,\qquad (1-X^{-\alpha})qX\le X'\le qX
\]
and
\begin{equation}\label{one}
 \sum_{p\le Z}a_c(p)\log p\,[K_X(p)-K_{X'}(p)]
 \le \frac4d\log q+O_{M,B,\alpha}(X^{-\alpha}).
\end{equation}
The case $B\le A$, including $q=X^A$ when $B=A$, follows by
restricting the range for the upper exponent $A+1$.

\begin{lemma}[Removal of the two cutoffs]
For\label{res:kerincrement} $c\in G$ put
\[
 B_c(t)=\sum_p a_c(p)\frac{\log p}{p}F(e^t/p).
\]
This series converges locally uniformly on $\R$. On $[0,\infty)$
the partial sums and $B_c$ have a common Lipschitz constant.
Under \eqref{one}, for the same $X,q$ and $t=\log X$,
\[
 0\le B_c(t+\log q)-B_c(t)
 \le 4d^{-1}\log q+O_{M,B,\alpha}(e^{-\alpha t}).
\]
\end{lemma}
\begin{proof}
For $v>0$,
\[
 \frac{1-(1-v)_+^4}{v}=4\int_0^1(1-av)_+^3\dd a .
\]
Integrating with $v=by$ gives
\[
 F(y)=4\int_0^1\int_0^1[1-(1-aby)_+^3]\dd a\dd b .
\]
Thus $F$ increases from $0$ to $4$. For $0<y\le1$ expansion gives
\[
 F(y)=3y-\tfrac43 y^2+\tfrac14 y^3,\qquad yF'(y)\ll y .
\]
For $y\ge1$ we have
\[
 W_4(y)=W_4(1)+\log y,\qquad
 yF'(y)=\frac{W_4(1)-1+\log y}{y}.
\]
Local uniform convergence follows from
\[
 \sup_{|t|\le T}\frac{\log p}p F(e^t/p)\ll_T\frac{\log p}{p^2}.
\]
For $x=e^t\ge1$ and $j\ge0$,
Chebyshev's inequality $\sum_{p\le y}\log p\ll y$ \cite[(III), p.~706]{zagier} gives
\begin{align*}
 \sum_{2^jx<p\le 2^{j+1}x}\frac{\log p}{p}
 \left|\frac{x}{p}F'(x/p)\right|
 &\ll \frac{x}{(2^jx)^2}\,2^{j+1}x\ll 2^{-j},\\
 \sum_{2^{-j-1}x<p\le 2^{-j}x}\frac{\log p}{p}
 \left|\frac{x}{p}F'(x/p)\right|
 &\ll \frac{1+j}{x}\,2^{-j}x=(1+j)2^{-j}.
\end{align*}
Since $0\le a_c(p)\le1$, summation over $j$ bounds the
derivative of every partial sum uniformly in $t\ge0$.
Passing to the limit in the Lipschitz inequality gives the
same bound for $B_c$. For $X^{-\alpha}\le1/2$ and $q\ge X\ge2$
we have $X'\ge qX/2\ge X$. Thus
$K_X(p)=(4-F(X/p))/p$ gives
\[
 0\le\sum_{p\le Z}a_c(p)\log p\,[K_{X'}(p)-K_{qX}(p)]
 \ll\log(qX/X')\le 2X^{-\alpha}.
\]
For $p>Z$ one has $qX/p\le1$. Using $F(y)\ll y$ there
and summing Chebyshev's bound on the intervals
$(2^jZ,2^{j+1}Z]$, we get
\[
 0\le\sum_{p>Z}a_c(p)\log p\,[K_X(p)-K_{qX}(p)]
 \ll qX\sum_{p>Z}\frac{\log p}{p^2}\ll\frac{qX}{Z}.
\]

Here $qX/Z\le(qX)^{-1}\le X^{-2}$.
On $\mathcal S\cap[1,Z]$ split the difference at $X'$.
Since $K_X\ge K_{X'}\ge K_{qX}$, the two resulting sums
are bounded by the sums over all $p\le Z$. Thus
\eqref{one} and the two error bounds give, for every finite
prime set $\mathcal S$,
\[
 0\le\sum_{p\in\mathcal S}a_c(p)\log p\,[K_X(p)-K_{qX}(p)]
 \le \frac4d\log q+O_{M,B,\alpha}(X^{-\alpha}).
\]
Letting $\mathcal S$ increase to all primes gives
\begin{equation}\label{increment}
 B_c(t+\log q)-B_c(t)\le4d^{-1}\log q+O(e^{-\alpha t}),
 \qquad t=\log X .
\end{equation}
\end{proof}
\subsection{Pairs of split primes}\label{sec:pairs26}\label{part:235}
For Section~\ref{part:237} we need split primes in $[e^{at},e^{bt}]$
with $e^{-\lambda t}\le\log(q'/q)\le e^{-\mu t}$ for
$0<\mu<\min(a,\lambda)$. A positive lower bound for the sum of
reciprocals of the split primes in this interval suffices.

Write $\mathcal Q$ for the completely split unramified
rational primes.
\begin{lemma}[Reciprocal sum over split primes]
For\label{res:kerrecip} each $a>0$ there are $b>a$ and $c_0>0$
such that
\begin{equation}\label{eq:recipsplit}
 \sum_{\substack{q\in\mathcal Q\\e^{at}\le q\le e^{bt}}}
 \frac1q\ge c_0\qquad(t\text{ sufficiently large}).
\end{equation}
\end{lemma}
\begin{proof}
For $u>0$,
\[
 \log\zeta_M(1+u)=d\sum_{q\in\mathcal Q}q^{-1-u}+R(u),
 \qquad R(u)\longrightarrow R(0)\quad(u\downarrow0).
\]
By normality, each unramified prime of residue degree one splits
completely. The remaining terms at $p\nmid D_M$ satisfy
\[
 \sum_{\mathfrak p\mid p}
 \sum_{j f_{\mathfrak p}\ge2}\frac{p^{-j f_{\mathfrak p}(1+u)}}j
 \le d\sum_{n\ge2}p^{-n}\ll_M p^{-2}.
\]
The finitely many ramified factors are continuous at $u=0$.
The simple pole at one, as in Section~\ref{part:6} for the
trivial character \cite[\S5, (5.5)--(5.8)]{lo}, gives
$\log\zeta_M(1+u)=-\log u+\log\operatorname{Res}_{s=1}
\zeta_M(s)+o(1)$. Subtract the expansions at $u=v/t$ and
$2v/t$ for fixed $v>0$ to obtain
\[
 \sum_{q\in\mathcal Q}\frac{q^{-v/t}-q^{-2v/t}}q
       \longrightarrow\frac{\log2}{d}.
\]
Below $e^{at}$ the sum is
$\ll(v/t)\sum_{p\le e^{at}}(\log p)/p\ll va$ for large $t$.
Above $e^{bt}$ it is $\ll\sum_{j\ge0}e^{-2^jbv}$, by
$\sum_{e^s<p\le e^{2s}}1/p\ll1$ for $s\ge1$.
Both estimates follow by partial summation from
\[
 \sum_{n<p\le2n}\log p\le\log\binom{2n}n\le2n\log 2
 \quad\Longrightarrow\quad \sum_{p\le x}\log p\ll x
\]
by dyadic summation. Choose $v$ small and then $b>a$ large
so that each discarded part is at most $(\log 2)/(4d)$ for
large $t$. Since $0\le q^{-v/t}-q^{-2v/t}\le1$,
\eqref{eq:recipsplit} follows with $c_0=(\log 2)/(4d)$.
\end{proof}

\begin{lemma}[Nearby split primes]
For\label{res:kernear} $a,b$ as in Lemma~\ref{res:kerrecip}, let $\lambda>0$.
Take either fixed $0<\eta\le1$ or $\eta=e^{-\mu t}$ with
$0<\mu<\min(a,\lambda)$. Then
all sufficiently large $t$ admit $q,q'\in\mathcal Q$ with
\begin{equation}\label{eq:nearshifts}
 e^{at}\le q<q'\le e^{bt},\qquad
 e^{-\lambda t}\le\log(q'/q)\le\eta .
\end{equation}
\end{lemma}
\begin{proof}
Partition $[at,bt]$ into $O_{a,b}(1+t/\eta)$ intervals
of length at most $\eta$. In the absence of such a pair,
the occupied part of each has diameter at most $e^{-\lambda t}$.

If its least prime is $q$, the reciprocal mass in it is at most
\[
 \frac{1+q(\exp(e^{-\lambda t})-1)}q
 \le e^{-at}+2e^{-\lambda t}.
\]
For either choice of $\eta$ this contradicts \eqref{eq:recipsplit},
since
\[
 c_0\ll_{a,b}(1+t/\eta)(e^{-at}+2e^{-\lambda t})=o(1).
\]
\end{proof}
\subsection{The scalar limit and its rate}\label{part:236}
Since $\sum_{c\in G}a_c(p)=\one_{p\nmid D_M}$, the sum of
\eqref{increment} over $G$ involves only rational primes.
We first prove convergence and then estimate the remainder
for the individual bounds in Section~\ref{part:237}.

Put
\[
 S_c(t)=B_c(t)-4t/d,\qquad S(t)=\sum_c S_c(t),\qquad
 P_c(s)=\sum_p a_c(p)(\log p)p^{-s},\qquad P(s)=\sum_c P_c(s).
\]
Both Dirichlet series converge absolutely for $\Re s>1$.
\begin{lemma}[Mean over the group]
The\label{res:kermean} function $S(t)$ has a finite limit $C$ as $t\to\infty$.
\end{lemma}
\begin{proof}
Write
\[
 D(t)=\int_0^t\left(e^{-u}
   \sum_{\substack{p\le e^u\\p\nmid D_M}}(\log p)(u-\log p)-1\right)\dd u
 \qquad(t\ge0).
\]
Chebyshev's bound gives
\[
 \sum_{p\le e^u}(\log p)(u-\log p)
 =\int_1^{e^u}\sum_{p\le x}\log p\,\frac{\dd x}x\ll e^u .
\]
Thus $D$ is Lipschitz. Put
\[
 k(v)=12e^{-v}-24e^{-2v}+12e^{-3v},\qquad
 H(r)=\one_{r\ge0}\{1-(1+r)e^{-r}\}.
\]
For $y>0$ direct integration gives
\[
 \begin{aligned}
 \int_0^\infty k(v)H(\log y+v)\dd v
 &=\begin{cases}
 3y-\tfrac43y^2+\tfrac14 y^3,&y\le1,\\
 4-(25/12+\log y)/y,&y\ge1
 \end{cases}\\
 &= F(y).
 \end{aligned}
\]
For the first case use
$\int_0^\infty e^{-jv}H(v)\dd v=1/(j(j+1)^2)$.
For the second use $\int k=4$, $\int k(v)e^{-v}\dd v=1$
and $\int v k(v)e^{-v}\dd v=13/12$ on the positive half-line.
Integrating the contribution of a prime from $\log p$ to $t$
gives
\[
 D(t)+t=\sum_{p\nmid D_M}\frac{\log p}{p}H(t-\log p).
\]
Since $k(v)=12e^{-v}(1-e^{-v})^2\ge0$, Tonelli's theorem
applies to $k(v)(D(t+v)+t+v)$. The integral is finite
by the Lipschitz bound. Subtracting $4t$ gives
\begin{equation}\label{eq:scalarforward}
 S(t)=\int_0^\infty k(v)D(t+v)\dd v+\int_0^\infty v k(v)\dd v .
\end{equation}

For $\Re z>0$ the summands of $D'(t)+1$ have transforms
\[
 (\log p)\int_{\log p}^{\infty}(t-\log p)e^{-(1+z)t}\dd t
 =\frac{(\log p)p^{-1-z}}{(1+z)^2}\qquad(p\nmid D_M).
\]
The sum is absolutely integrable with the exponential weight,
by the same calculation at $\Re z$. Since $D(0)=0$ and
$D(t)=O(t)$, integration by parts gives
\[
 \int_0^\infty D(t)e^{-zt}\dd t=\frac{A(z)}z,\qquad
 A(z)=\frac{P(1+z)}{(1+z)^2}-\frac1z .
\]

For $\Re s>1$ the Euler product gives
\[
 P(s)+\frac{\zeta'}{\zeta}(s)
 =-\sum_{p\mid D_M}(\log p)p^{-s}
   -\sum_p(\log p)\sum_{j\ge2}p^{-js}.
\]
The right side converges locally uniformly for $\Re s>1/2$.
This gives a meromorphic continuation of $P$, with
$P(1+z)=1/z+O(1)$ at zero. Hence $A$ is regular at zero.
For the other points of the imaginary axis recall that
for $y\ne0$ and $\sigma>1$,
\[
 \zeta(\sigma)^3|\zeta(\sigma+iy)|^4|\zeta(\sigma+2iy)|\ge1
\]
by $3+4\cos v+\cos(2v)=2(1+\cos v)^2$ in the Euler product.
A zero at $1+iy$ would force the left side to tend to zero.

Thus $A$ extends holomorphically across each point of the
imaginary axis, with $A(0)\in\R$ by continuity from the
positive real axis. Put $g(t)=D(t)-A(0)$. Its Laplace transform
$L(z)=(A(z)-A(0))/z$ has the same property.
Take $\widehat\phi\in C_c^\infty(\R)$ with $\widehat\phi(0)=1$.
Its inverse transform $\phi$ is a Schwartz function of integral
one. For $\xi>0$, $e^{-\xi s}g(s)$ is integrable on the
positive half-line. Fourier inversion
\cite[Theorem~8.26]{folland} and Fubini give
\[
\int_0^\infty g(s)e^{-\xi s}\phi(t-s)\dd s
 =\frac1{2\pi}\int_{\R}
   e^{-iyt}\widehat\phi(y)L(\xi-iy)\dd y .
\]

Let $\xi\downarrow0$ at fixed $t$, using linear growth
of $g$ and uniform convergence on the compact frequency
support. The resulting right side tends to zero as
$t\to\infty$ by the Riemann--Lebesgue lemma \cite[Theorem~8.22(f)]{folland}. Replace $\phi$
by $\phi_R(v)=R\phi(Rv)$ for any fixed $R>0$. The difference
between $g(t)$ and the convolution on the half-line is at most
\[
\frac{\operatorname{Lip}(g)}R
 \int_{\R}|v\phi(v)|\dd v
 +|g(t)|\int_{Rt}^\infty|\phi(v)|\dd v .
\]
The last term tends to zero for fixed $R$ by rapid decay.
Send $t\to\infty$ and then $R\to\infty$. Hence $D(t)\to A(0)$.
Now $D$ is bounded, so dominated convergence in
\eqref{eq:scalarforward} gives
\[
 S(t)\longrightarrow C=4A(0)+\int_0^\infty v k(v)\dd v .
\]
\end{proof}

\begin{lemma}[Weighted convergence of the mean]
Assume\label{res:kerrate} \eqref{one} for a fixed $0<\alpha<1/2$ and every
fixed $B>A$. For the limit $C$ of Lemma~\ref{res:kermean},
\[
 \int_0^\infty |S(t)-C|e^{\sigma t}\dd t<\infty
 \quad(0<\sigma<\alpha),\qquad S(t)-C=O(e^{-\alpha t/4}).
\]
\end{lemma}
\begin{proof}
Take $a=A$ in Lemma~\ref{res:kerrecip} and fix $B=b$ from that
lemma. We can then choose a shift in Lemma~\ref{res:kerincrement}
for every large $t$, with the same implied constant for all shifts.
Take $t_0=t$ and $t_{j+1}=t_j+\log q_j$ with such a shift
at each $t_j$. Then $t_{j+1}\ge2t_j$ and summing
\eqref{increment} over $c$ and over $j$ gives
\[
 C-S(t)\le C_1\sum_{j\ge0}e^{-\alpha t_j}\ll e^{-\alpha t}.
\]
Indeed $t_j\ge 2^jt\ge(j+1)t$ and only the sum over $c$
needs to converge. In particular no separate limit for $S_c$
is used here.

For $0<\Re z<1$ the Mellin integral below converges absolutely
since $F(y)\ll\min(y,1)$. In the double integral for $F$,
the substitution $u=aby$ contributes $(ab)^z$ for $ab>0$.
Fubini is justified by the same integral at $\Re z$.
The boundary terms for $1-(1-u)_+^3$ against $u^{-z}$
vanish at both ends, so integration by parts gives
\begin{align}
 J(z)&=\int_0^\infty F(y)y^{-z-1}\dd y
 =\frac4{(1+z)^2}\frac3z\int_0^1 (1-y)^2y^{-z}\dd y\notag\\
 &=\frac{24}{z(1+z)^2(1-z)(2-z)(3-z)} .\label{mult}
\end{align}
In particular the multiplier has no zero. On the same strip,
for any real constant $C_c$,
\begin{equation}\label{laplace}
 \int_0^\infty (S_c(t)-C_c)e^{-zt}\dd t
 =J(z)P_c(1+z)-\frac4{dz^2}-\frac{C_c}{z}
 -\int_{-\infty}^0 B_c(t)e^{-zt}\dd t .
\end{equation}
Indeed, with $\sigma=\Re z$, the sum of the absolute
integrals of the prime terms over $\R$ is
$J(\sigma)P_c(1+\sigma)<\infty$ by the change $y=e^t/p$.
The same substitution gives the first term of \eqref{laplace}.
Since $B_c(t)\ll e^t$ for $t\le0$, the last integral
converges locally uniformly for $\Re z<1$ and is holomorphic there.

Sum \eqref{laplace} with any constants adding to $C$.
By the continuation of $P$ in the proof of Lemma~\ref{res:kermean},
the sum on the right is meromorphic on $-\alpha<\Re z<1$.
It is regular at every nonzero real point of this strip.
Indeed the Euler product handles $1+z>1$, and for $0<s<1$
the alternating series gives
\[
 (1-2^{1-s})\zeta(s)
 =\sum_{n\ge1}\big((2n-1)^{-s}-(2n)^{-s}\big)>0,
\]
by continuation from $s>1$. The paired series converges
locally uniformly for $\Re s>0$, since its $n$th term is
$s\int_{2n-1}^{2n}u^{-s-1}\dd u$.
For real $z\downarrow0$, boundedness and convergence of $S$ give
\[
 z\int_0^\infty(S(t)-C)e^{-zt}\dd t
 =\int_0^\infty(S(u/z)-C)e^{-u}\dd u\longrightarrow0.
\]
Thus the possible pole at zero is removable.

By the one-sided bound and continuity on compact intervals
choose $C_2>0$ with $h_0(t)=S(t)-C+C_2e^{-\alpha t}\ge0$
on $[0,\infty)$. Its Laplace transform $L$ adds
$C_2/(z+\alpha)$ to the preceding continuation, so $L$ is
regular along $(-\alpha,1)$. We use Landau's positivity
argument \cite[Theorem~1.5.3]{arendt}. The abscissa of
convergence $\gamma$ is at most zero since $h_0$ is bounded.
If $\gamma>-\alpha$, take a disc of radius $4\epsilon$
about $\gamma$ contained in the strip, small enough that
the continuation is holomorphic on the disc.
Its Taylor series at $x=\gamma+\epsilon$ has radius at least
$3\epsilon$. On the real interval $(\gamma,1)$ the continuation
agrees with the integral by uniqueness. At $x$ one can
differentiate under the integral to every order by convergence
at $x-\epsilon/2$. By monotone convergence,
\[
 \int_0^\infty h_0(t)e^{-(x-2\epsilon)t}\dd t
 =\sum_{n\ge0}\frac{(2\epsilon)^n}{n!}
   \int_0^\infty t^nh_0(t)e^{-xt}\dd t
 =L(x-2\epsilon)<\infty,
\]
contrary to $x-2\epsilon<\gamma$. Hence $\gamma\le-\alpha$.

Now $|S(t)-C|\le h_0(t)+C_2e^{-\alpha t}$, giving
\begin{equation}\label{eq:totalrate}
 \int_0^\infty |S(t)-C|e^{\sigma t}\dd t<\infty
 \qquad(0<\sigma<\alpha).
\end{equation}
Average over $[t,t+h]$, $h=e^{-\alpha t/4}$, and use the
Lipschitz bound on $S$. With $\sigma=\alpha/2$ we get
\[
 |S(t)-C|\ll h+h^{-1}e^{-\alpha t/2}\ll e^{-\alpha t/4}.
\]
\end{proof}
\subsection{Recovering each class}\label{part:237}
Subtracting the other $d-1$ upper bounds from the sum estimated
in Section~\ref{part:236} gives a lower bound for each increment.
We compare the two shifts of Section~\ref{sec:pairs26} to obtain
the individual limits, then use the permutation character of $G/H$
to deduce \eqref{Z}.

\begin{lemma}[Separate limits]
Under\label{res:kerseparate} the hypotheses of Lemma~\ref{res:kerrate}, each
$S_c(t)$ tends to a constant $C_c$ with $\sum_c C_c=C$.
Moreover $E_c(t)=S_c(t)-C_c$ satisfies \eqref{lowerE} and
$\int_0^\infty |E_c(t)|e^{\sigma t}\dd t<\infty$ for
$0<\sigma<\alpha$.
\end{lemma}
\begin{proof}
Put $\rho=\alpha/4$. For every fixed $B>A$ and all the shifts in
\eqref{increment},
\begin{equation}\label{eq:absincrements}
 |S_c(t+\log q)-S_c(t)|\ll_B e^{-\rho t}.
\end{equation}

For the lower bound use Lemma~\ref{res:kerrate} and
\eqref{increment} in
\[
 \Delta S_c=\Delta S-\sum_{c'\ne c}\Delta S_{c'},\qquad
 \Delta f=f(t+\log q)-f(t).
\]

Apply Lemma~\ref{res:kernear} with $a=3A$, $\lambda=\rho/2$,
$\eta=e^{-\rho t/4}$ and fix $B=b$. Put $h=\log(q'/q)$.
For $t\le s\le2t$ and large $t$,
\[
 e^{A(s+h)}\le e^{3At}\le q<q'\le e^{Bt}\le e^{Bs}.
\]
Thus \eqref{eq:absincrements} applies to $q$ at $s+h$ and
to $q'$ at $s$. Since $s+h+\log q=s+\log q'$,
\[
 |S_c(s+h)-S_c(s)|\ll_B e^{-\rho t}.
\]
For $t\le u\le2t$ put $N=\lfloor(u-t)/h\rfloor$.
Summing $N$ increments and using the Lipschitz bound on the
remaining interval gives
\[
 |S_c(u)-S_c(t)|\ll_B Ne^{-\rho t}+h
 \le t e^{-\rho t/2}+e^{-\rho t/4}.
\]
On successive intervals $[2^jt,2^{j+1}t]$ choose the primes anew.
Hence
\[
 \sup_{u\ge t}|S_c(u)-S_c(t)|
 \ll_B\sum_{j\ge0}e^{-\rho 2^jt/4}\ll_B e^{-\rho t/4}.
\]
It follows that $S_c(t)\to C_c$ and $\sum_c C_c=C$.

Return to the original one-sided estimate \eqref{increment}
along the sequence $t_0=t$, $t_{j+1}=t_j+\log q_j\ge2t_j$
of Lemma~\ref{res:kerrate}. Uniformly in $n$ and $c$,
\[
 S_c(t_n)-S_c(t)\le C_3\sum_{j<n}e^{-\alpha t_j},
 \qquad
 \sum_{j\ge0}e^{-\alpha t_j}
 \le\sum_{j\ge0}e^{-(j+1)\alpha t}
 =\frac{e^{-\alpha t}}{1-e^{-\alpha t}} .
\]
Letting $n\to\infty$ gives, for $E_c(t)=S_c(t)-C_c$,
\begin{equation}\label{lowerE}
 E_c(t)\ge -C_3\sum_{j\ge0}e^{-\alpha t_j}
       \ge -C_4 e^{-\alpha t}.
\end{equation}
Since $\sum_c E_c=S-C$, the opposite bound is
$E_c(t)\le |S(t)-C|+(d-1)C_4e^{-\alpha t}$. In conjunction
with \eqref{eq:totalrate} this proves
\[
 \int_0^\infty |E_c(t)|e^{\sigma t}\dd t<\infty
 \qquad(0<\sigma<\alpha,\ c\in G).
\]
\end{proof}

\begin{proposition}[Zero exclusion in intermediate fields]
Suppose\label{res:kerzero} \eqref{one} holds for $M/\Q$ for every
$0<\alpha<1/2$ and every fixed $B>A(M,\alpha)$.
Then $P_c(s)-1/(d(s-1))$ is holomorphic on $\Re s>1/2$
for each $c\in G$, and \eqref{Z} holds for every $E=M^H$.
\end{proposition}
\begin{proof}
Fix $\alpha$ and take the constants of Lemma~\ref{res:kerseparate}.
The weighted integral makes the left side of \eqref{laplace}
holomorphic for $\Re z>-\alpha$. Hence on $-\alpha<\Re z<1$,
\[
 P_c(1+z)=\frac1{J(z)}
 \left(\frac4{dz^2}+\frac{C_c}z+H_c(z)\right),
 \qquad \frac1{J(z)}=\frac z4+O(z^2)\quad(z\to0),
\]
where $H_c$ is the sum of the two integrals in \eqref{laplace},
both taken with positive sign. They are holomorphic on the
strip, and the expansion follows from \eqref{mult}. This
formula agrees with the defining series on $0<\Re z<1$.
Hence $P_c(s)-1/(d(s-1))$ extends holomorphically to
$\Re s>1-\alpha$. The extensions for different $\alpha$
agree on every overlap by uniqueness, giving a single
holomorphic function on $\Re s>1/2$.

For $E=M^H$ let $\pi_H$ be the permutation character of $G/H$.
For $p\nmid D_M$ fix $\PP\mid p$ in $M$, with Frobenius $g$
and decomposition group $D=\langle g\rangle$. The map
\[
 xH\longmapsto v=(x^{-1}\PP)\cap\OO_E
\]
has fibers the $D$-orbits, since $H$ acts transitively on
the primes of $M$ above $v$. The stabilizer of $xH$ in
$D$ is $D\cap xHx^{-1}$, the decomposition group of $\PP$
over $xE$. As $p$ is unramified, multiplicativity of residue
degrees gives
\[
 |D\cdot xH|=\frac{|D|}{|D\cap xHx^{-1}|}=f(v/p).
\]
Thus primes of norm $p$ correspond to fixed points of $g$,
and their number is
\[
 r_E(p)=\pi_H(g)=\frac1{|H|}\sum_{x\in G}\one_H(x^{-1}gx)
       =[E:\Q]\sum_{c\in H}a_c(p).
\]
Indeed each element of the conjugacy class of $g$ occurs
$|C_G(g)|$ times as $x^{-1}gx$. Now use the formula for
$a_c(p)$ in Section~\ref{sec:twoinputs}.
The Euler product gives, for $\Re s>1$,
\[
 -\frac{\zeta_E'}{\zeta_E}(s)
   =[E:\Q]\sum_{c\in H}P_c(s)+R_H(s).
\]
For $p\nmid D_M$ and $\Re s\ge\sigma>1/2$ the part of
$R_H$ above $p$ satisfies
\[
 \left|\sum_{v\mid p} f_v\log p
     \sum_{\substack{j\ge1\\jf_v\ge2}}p^{-jf_v s}\right|
 \le [E:\Q](\log p)\frac{p^{-2\sigma}}{1-p^{-\sigma}},
 \qquad f_v=[\OO_E/v:\mathbb F_p],
\]
since the residue degrees sum to $[E:\Q]$. The finitely many omitted
Euler factors have holomorphic logarithmic derivatives for
$\Re s>0$.

The polar term is exactly
$[E:\Q]|H|/(d(s-1))=1/(s-1)$.
Thus for $\Re s>1$ we have
\[
 \frac{((s-1)\zeta_E(s))'}{(s-1)\zeta_E(s)}
 =-[E:\Q]\sum_{c\in H}\left(P_c(s)-\frac1{d(s-1)}\right)-R_H(s)
\]
with right side $L_H(s)$ holomorphic on $\Re s>1/2$.
On this simply connected half-plane put
\[
 Z_H(s)=\zeta_E(2)\exp\left(\int_2^s L_H(w)\dd w\right).
\]
Then $Z_H$ never vanishes. On $\Re s>1$ the quotient
$(s-1)\zeta_E(s)/Z_H(s)$ has zero derivative and value
one at $s=2$. Thus $Z_H$ continues $(s-1)\zeta_E(s)$
throughout $\Re s>1/2$, proving \eqref{Z} for $E=M^H$.
Applying this to the normal closure of an arbitrary
number field gives \eqref{Z} when \eqref{one} holds for all $M$.
\end{proof}
This derivation uses no instance of Theorem~\ref{block}.

\subsection{A second calculation of the constants}\label{part:238}
Effective Chebotarev gives the constants $C_c$ of
Section~\ref{part:237} directly by partial summation and convolution.
It also gives the estimate for split primes used in
Section~\ref{sec:primes}.
\begin{lemma}[Weighted Chebotarev estimate]
For\label{res:kercheb} fixed $M/\Q$ and $c\in G$ one has
\[
 \sum_{p\le y} a_c(p)\log p=y/d+O_M(y e^{-b_0\sqrt{\log y}})\qquad(y\ge2)
\]
for some $b_0>0$.
\end{lemma}
\begin{proof}
Let $\mathcal C$ be the
conjugacy class of $c$, and let $\pi_{\mathcal C}(y)$ count
unramified primes up to $y$ in that class.
For $M\ne\Q$
apply the unconditional estimate \cite[Theorem~1.3, (1.6)--(1.7)]{lo}
to $M/\Q$.

Since $M$ is fixed, so is the threshold in (1.6). For each fixed
$b>0$ any exceptional zero $\beta_0<1$ contributes
\[
 \mathrm{Li}(y^{\beta_0})\ll_M y^{\beta_0}
 \ll_{M,b}y e^{-b\sqrt{\log y}}.
\]
Thus for some $b=b(M)>0$,
\[
 \sum_{p\le y}a_c(p)=\frac{\pi_{\mathcal C}(y)}{|\mathcal C|}
 =\frac{\mathrm{Li}(y)}d+O_M(y e^{-b\sqrt{\log y}}).
\]
For $M=\Q$ the same estimate follows by summing over
the two classes of a fixed quadratic extension and restoring
the finitely many ramified primes. Integrate $\log u$ against
this counting function. The main integral is $(y-2)/d$
up to a bounded endpoint term. The remainder is
\[
 \ll_M y\log y\,e^{-b\sqrt{\log y}}+
  \int_2^y e^{-b\sqrt{\log u}}\dd u
 \ll_M y e^{-(b/2)\sqrt{\log y}},
\]
by splitting at $\sqrt y$. This proves the weighted estimate.
\end{proof}

\begin{lemma}[Constants for the smoothed prime sums]
For\label{res:skerconstant} fixed $M/\Q$ and $c\in G$, put $k_1(v)=e^v F'(e^v)$.
The limits
\[
 b_c=\lim_{t\to\infty}\left(\sum_{p\le e^t}a_c(p)\frac{\log p}p-t/d\right),
 \qquad C_c=\lim_{t\to\infty}S_c(t)
\]
exist and satisfy $C_c=4b_c-d^{-1}\int_\R v k_1(v)\dd v$.
\end{lemma}
\begin{proof}
Set $\theta_c(y)=\sum_{p\le y}a_c(p)\log p$ and
$R_c(y)=\theta_c(y)-y/d$. Partial summation for $t\ge0$ gives
\[
 \begin{aligned}
 \sum_{p\le e^t}a_c(p)\frac{\log p}p
 &=e^{-t}\theta_c(e^t)+\int_1^{e^t}\theta_c(y)\frac{\dd y}{y^2}\\
 &=\frac td+\frac1d+e^{-t}R_c(e^t)
   +\int_1^{e^t}R_c(y)\frac{\dd y}{y^2}.
 \end{aligned}
\]
By Lemma~\ref{res:kercheb}, $e^{-t}R_c(e^t)\to0$ and
$\int_1^\infty |R_c(y)|\dd y/y^2<\infty$ by the substitution
$u=\sqrt{\log y}$. Hence $b_c=1/d+\int_1^\infty R_c(y)\dd y/y^2$.
By the estimates in Lemma~\ref{res:kerincrement},
$\int_\R k_1=4$ and $k_1(v)\ll(1+|v|)e^{-|v|}$. Write $A_c(t)$
for the prime sum above, extended by zero for $t<0$. Then
\[
 B_c(t)=\int_\R k_1(v)A_c(t-v)\dd v
 =\int_{-\infty}^t k_1(v)\big((t-v)/d+b_c\big)\dd v+o(1).
\]
The first equality follows by integrating $k_1$ up to $t-\log p$,
the second by dominated convergence for the bounded remainder.
The exponential tail allows the upper limit to be replaced by
$\infty$ with error $o(1)$.
\end{proof}

With Lemma~\ref{res:skerconstant} one can pass directly from the separate
limits to \eqref{lowerE}, using split primes in
$[e^{At},e^{Bt}]$ from the same estimate with $c=1$.
Summing \eqref{lowerE} gives the nonnegative correction
for \eqref{eq:totalrate}. The scalar Laplace argument and
subtraction of the other lower bounds then apply unchanged.

\section{The smoothing functions and their moduli}\label{sec:kernel}\label{part:239}
We construct the functions and moduli used to prove \eqref{one}
of Section~\ref{part:234}. The two families of filtrations will
be compared in Sections~\ref{split:interval}--\ref{split:summation}.

For a completely split prime $q$ we first take
$X=m^2$, $X'=vm^2$ with $v/q=1+O(1/m)$.
Integration in Section~\ref{part:255} gives the normalization
$K_X(p)=X^{-1}W_4(X/p)$.

\subsection{Functions and arithmetic bounds}\label{part:240}
In Section~\ref{part:255} we integrate the bounds \eqref{shape}
after the change of variables $y\mapsto r_\nu y$. To obtain a
difference of kernels, both bounds must have the same coefficient
$R_*b_*$.

For $y>0$ write
\[
 g_4(y)=\frac{1-(1-y)_+^4}{y},\qquad W_4(y)=\int_0^y g_4(t)\dd t.
\]
Since $yg_4(y)=4\int_0^y(1-t)_+^3\dd t$, we have
$0\le g_4\le4$ and $yg_4(y)$ is nondecreasing.
There are fixed integers $A,c\ge1$ such that for each fixed integer
$B\ge A$, all sufficiently large integers $m$ and each completely
split prime $m^{2A-1}\le q\le m^{2B}$ we can choose
\[
 Z=(qm^2)^2,\quad 2\le\ell\ll_B\log m,\quad
 4Z\le\mathcal T,\quad \log\mathcal T\le\ell,
\]\[
 0<\eta\le1/m,\quad v=e^{L\eta}\in q[1-6/m,1-4/m],
\]
with $L$ integral. Use the mesh $y_i=\beta_* e^{i\eta}$,
$0\le i\le K_*$, where $K_*\le2L$ and $\log(\beta_*\mathcal T)\le\ell$.
Set
\[
 j_0=\beta_* v,\qquad w=j_0 m^c,\qquad M_1=mw,\qquad a=m^2w.
\]
Choose $k\ge1$ nonincreasing functions $t_\nu$ with nonnegative
integer values, constant on each $(y_i,y_{i+1}]$, such that
\[
 t_\nu\big|_{(0,j_0]}=n_\nu\le2m,\qquad
 t_\nu\big|_{(H_\nu,A_\nu]}=1,\qquad
 t_\nu\big|_{(A_\nu,\infty)}=0.
\]
The mesh endpoints satisfy
\[
 j_0\le H_\nu,\quad M_1/c\le H_\nu\le c M_1,\qquad
 A_\nu=r_\nu a,\quad 1/2\le r_\nu\le2,\quad
 A_\nu\le y_{K_*}\le vj_0.
\]

In particular $v j_0\ge A_\nu$, and $H_\nu<A_\nu$ once $m>2c$.
We also construct measurable functions $F_\nu$ on $[j_0,\infty)$
such that
\[
 0\le F_\nu(y)\le\min(m,cM_1/y),\qquad
 F_\nu(y)\le t_\nu(y)\quad(j_0\le y\le A_\nu),
\]
and for $j_0\le y\le z$,
$y F_\nu(y)\le z F_\nu(z)$ and $F_\nu(z)\le F_\nu(y)+10$.
With $R_*=\sum_\nu r_\nu$, $E=\ell^c$, $m/E\le b_*\le m$,
the comparisons for $y\ge2j_0$ are
\begin{align}
 \sum_\nu r_\nu F_\nu(r_\nu y)&\ge R_* b_* g_4(y/w)-kE,\notag\\
 \sum_\nu r_\nu t_\nu(r_\nu y)&\le R_* b_* g_4(y/w)+kE,\qquad
 \sum_\nu r_\nu n_\nu\le 4R_* b_*+kE.\label{shape}
\end{align}

\subsection{The origin of the fourth power}\label{sec:profiles}\label{part:241}
Integrating the square in $P$ below first in $z$ and then in $u$
gives $(m'/96)(1-(1-x)_+^4)$. Averaging the lengths of the
superlevel sets gives the common main term of Section~\ref{part:240}.
Put
\[
 b_1=\lfloor m/4\rfloor-1,\quad m'=4(b_1+1),\quad
 \Omega=6\log m',\quad b_*=\frac{m'}{96\Omega}.
\]
Here $m-3\le m'\le m$ and $\ell\ge\log(4Z)\ge4\log m$.
Since $c=40\kappa+2$ in Section~\ref{sec:moduli}, for large $m$
\[
 \frac m{\ell^c}\le\frac m{1152\log m}
 \le\frac{m'}{576\log m'}=b_*\le m .
\]
For $x>0$, $z>0$ and $\lambda\ge0$ define
\[
 P(z,x)=\int_0^{x/2}\!\left(1-2u-\frac{4z}{m'u}\right)_+^2\frac{\dd u}{u},
 \qquad
 D_\lambda(x)=|\{z>0:P(z,x)>\lambda\}|,\quad
 f_\lambda(x)=D_\lambda(x)/x .
\]

\begin{lemma}[Averaging the levels]
Let\label{res:kerthreshold} $m$ be sufficiently large. For each $\lambda\ge0$,
$D_\lambda$ is nondecreasing and $f_\lambda$ is nonincreasing.
For any power of two $m^6\le J\le2m^6$ the endpoint
sums at $\lambda_l=l\Omega/J$ satisfy \eqref{thresholdsum}
for all $x>0$.
\end{lemma}
\begin{proof}
The superlevel sets are initial intervals and $P(z,x)$ increases
weakly in $x$, as does $D_\lambda(x)$. Since
\[
 P(xz,x)=\int_0^{1/2}
 \left(1-2xt-\frac{4z}{m't}\right)_+^2\frac{\dd t}t,
\]
$f_\lambda(x)=|\{z>0:P(xz,x)>\lambda\}|$ decreases weakly in $x$.
The support conditions $4z/m'<u<\min(x,1)/2$ give
\[
 P(z,x)\le\log^+\frac{m'\min(x,1)}{8z},\qquad
 D_\lambda(x)\le\frac{m'}8\min(x,1)e^{-\lambda}.
\]

For each $u>0$, integration in $z$ gives
\[
 \int_0^\infty\left(1-2u-\frac{4z}{m'u}\right)_+^2\dd z
 =\frac{m'u}{4}\int_0^{(1-2u)_+}s^2\dd s
 =\frac{m'u}{12}(1-2u)_+^3 .
\]
Apply Tonelli to $\one_{\{0<\lambda<P(z,x)\}}$ and then
to the nonnegative integrand defining $P$. Thus
\begin{align*}
 \int_0^\infty D_\lambda(x)\dd\lambda
 &=\int_0^\infty P(z,x)\dd z
 =\frac{m'}{12}\int_0^{x/2}(1-2u)_+^3\dd u\\
 &=\frac{m'}{96}(1-(1-x)_+^4).
\end{align*}

Take a power of two $J$ with $m^6\le J\le 2m^6$ and
$\lambda_l=l\Omega/J$. For $\delta=0,1$ the two endpoint sums satisfy
\begin{equation}\label{thresholdsum}
 \left|J^{-1}\sum_{l=0}^{J-1} f_{\lambda_{l+\delta}}(x)
        -b_* g_4(x)\right|
 \le \frac{m'}8\min(1,1/x)\left(\frac1J+\frac{e^{-\Omega}}{\Omega}\right).
\end{equation}
Indeed monotonicity gives
\[
 0\le\frac1J\sum_{l=0}^{J-1}f_{\lambda_l}(x)
 -\frac1\Omega\int_0^\Omega f_\lambda(x)\dd\lambda
 \le\frac{f_0(x)-f_\Omega(x)}J,
\]
with the same bound for the integral minus the right endpoint sum.
Integrating the exponential bound over $[\Omega,\infty)$ gives the
remaining term.
\end{proof}

\subsection{Integer levels from a finite recurrence}\label{part:242}
Direct rounding of $f_\lambda$ need not preserve the height estimates
of Section~\ref{sec:familybounds}. Instead we construct integer levels
by a finite recurrence and estimate the rounding error in
\eqref{levelround}.

For $2\le b\le b_1$ put
\[
 e=\frac1{2b+2},\quad \gamma=(1+8e-4bx/m')_+,\quad
 N_b=\left\lceil 2(b+4)^2\log(24(b+4)^4)\right\rceil .
\]
Starting with $h^{(0)}=0$ on the nonnegative integers, impose
$h_{-1}=h_0+\gamma$ at each step and apply
\[
 (Th)_i=\tfrac12\left(\left(\tfrac{h_{i-1}+h_i}2-e\right)_+
                     +\left(\tfrac{h_i+h_{i+1}}2-e\right)_+\right),
 \qquad h^{(n+1)}=Th^{(n)} .
\]
Write $h_{b,i}(x)=h_i^{(N_b)}$.
\begin{lemma}[Finite recurrence]
For\label{res:kerdisc} $x>0$, $2\le b\le b_1$ and $i\ge0$,
\begin{equation}\label{discsquare}
 (\gamma-4ei-3e)_+^2\le8e h_{b,i}(x)\le(\gamma-4ei)_+^2 .
\end{equation}
The upper bound holds at every iteration for arbitrary
$\gamma\ge0$ and $e>0$, with $h_i^{(n)}$ in place of $h_{b,i}(x)$.
\end{lemma}
\begin{proof}
Write $\gamma/(4e)+1/2=r+\theta$,
$r\in\Z_{\ge0}$, $0\le\theta<1$. Then
\[
 H_i=2e\big[(1-\theta)(r-1-i)_+^2+\theta(r-i)_+^2\big]
\]
is a fixed point. If $r=0$, then $\gamma<2e$ and $H_i=0$
for $i\ge0$, with $(\gamma/2-e)_+=0$ at the boundary.
For the remaining fixed point calculation assume $r\ge1$.
The quadratic expression extends to $i=-1$ since
\[
 H_{-1}-H_0=2e\big((1-\theta)(2r-1)+\theta(2r+1)\big)
 =4e(r+\theta-1/2)=\gamma .
\]
For $0\le i<r-1$ both averages are at least $e$ and
\[
 (TH)_i-H_i=\tfrac14(H_{i-1}-2H_i+H_{i+1})-e=0.
\]
At $i=r-1$ the two positive parts are $4e\theta$ and zero,
so $(TH)_{r-1}=2e\theta=H_{r-1}$. For $i\ge r$ both vanish.
For $i<r$ put $d_i=r-1-i+\theta\ge0$. Then
\[
 \frac{8eH_i}{16e^2}
 =d_i^2+\theta(1-\theta)\in[d_i^2,(d_i+1/2)^2],\qquad
 \gamma-4ei=4e(d_i+1/2).
\]
For $i\ge r$ both $H_i$ and $(\gamma-4ei-2e)_+$ vanish.
Consequently
\[
 (\gamma-4ei-2e)_+^2\le8eH_i\le(\gamma-4ei)_+^2 .
\]

By monotonicity of $T$, $0\le h^{(n)}\le H$. Put
$E_i^{(n)}=H_i-h_i^{(n)}$, $R=r+2$ and $p_i=R^2-(i+1/2)^2$.
With reflection at zero, $E_{-1}^{(n)}=E_0^{(n)}$ and $p_{-1}=p_0$.
For $0\le i<r$,
\[
 E_i^{(n+1)}\le
 \frac{E_{i-1}^{(n)}+2E_i^{(n)}+E_{i+1}^{(n)}}4,\qquad
 \frac{p_{i-1}+2p_i+p_{i+1}}4=p_i-\frac12
 \le\left(1-\frac1{2R^2}\right)p_i.
\]
The first inequality uses the $1$-Lipschitz property of the
positive part. At $n=0$, $8eE_i^{(0)}\le\gamma^2$ and
$p_i\ge p_r=(r+2)^2-(r+1/2)^2>1$ for $0\le i\le r$.
Since $E_r^{(n)}=0$, induction with these boundary values gives
\[
 8e(H_i-h_i^{(n)})\le\gamma^2(1-1/(2R^2))^n p_i
 \qquad(0\le i<r).
\]
Return to the prescribed $e,\gamma$. We have
$\gamma/(4e)\le(b+5)/2$, so
$r\le(b+6)/2$, $R\le b+4$ and $\gamma\le1+8e\le7/3$.
At $n=N_b$ the right side is bounded by
\[
 \gamma^2 R^2\exp(-N_b/(2R^2))
 \le\frac{(7/3)^2}{24(b+4)^2}\le e^2 .
\]
For $z=\gamma-4ei-2e$ this gives
\[
 8e h_{b,i}\ge\max(0,z_+^2-e^2)\ge(z-e)_+^2
 \qquad(0\le i<r).
\]
For $i\ge r$ the last positive part vanishes. This proves
\eqref{discsquare}.
\end{proof}
Define
\[
 V_i(x)=\sum_{b=2}^{b_1}\log(1+1/b)\,8e_b h_{b,i}(x),
 \qquad \Phi_\lambda(x)=\max(1,\#\{0\le i<m':V_i(x)>\lambda\}),
\]
where $e_b=(2b+2)^{-1}$.
\begin{lemma}[Integral levels]
For\label{res:kerlevel} $x>0$, $\lambda\ge0$, the function $\Phi_\lambda(x)$ is
nonincreasing in each argument, satisfies \eqref{levelround}
and equals one for $x\ge m'/3$.
\end{lemma}
\begin{proof}
The update is order preserving in the sequence and in $\gamma$.
If $h_i$ decreases weakly in $i$, then the extension by
$h_{-1}=h_0+\gamma$ does also, so the adjacent averages and
their positive parts after subtraction of $e$ are nonincreasing.
Since $\gamma$ decreases weakly in $x$, induction gives both
monotonicities of $V_i(x)$ and hence those of $\Phi_\lambda(x)$.
Moreover \eqref{discsquare} gives
\[
 0\le V_i(x)\le(7/3)^2\log((b_1+1)/2)\le\Omega,\qquad
 V_i(x)=0\quad(i\ge m'),
\]
since $\gamma/(4e_b)\le(b+5)/2<m'$.
We have
\[
 P(ix,x)\le V_i(x)\quad(i\ge1),\qquad
 V_i(x)\le P((i-5)x,x)\quad(i\ge6).
\]
Indeed on $2bx/m'<u<2(b+1)x/m'$ the logarithmic length is
$\log(1+1/b)$ and
\[
 1-2u-\frac{4ix}{m'u}\le 1-4bx/m'-4e_b i.
\]
The part below $4x/m'$ vanishes for $i\ge1$. For the reverse
comparison put $j=i-5$, $S=4bx/m'$. When $1-S-4e_b j-12e_b>0$,
\[
 2u+\frac{4jx}{m'u}\le S+S/b+2j/b\le S+4e_b j+12e_b,
\]
since $S/b+2j/b-4e_bj=(S+4e_bj)/b<1/b\le12e_b$.
In fact, writing $e=e_b$ and $\gamma=(1+8e-S)_+$, the two
comparisons with \eqref{discsquare} use
\[
 (1-S-4ei)_+\le(\gamma-4ei-3e)_+,\qquad
 (\gamma-4ei)_+=(1-S-4ej-12e)_+
\]
where the second identity uses $i\ge6$ and $j=i-5$.
Squaring and integrating on each interval yields the asserted
bounds on $V_i$. Counting the initial segments now gives
\begin{equation}\label{levelround}
 f_\lambda(x)\le\Phi_\lambda(x)\le f_\lambda(x)+6 .
\end{equation}

Put $j=\Phi_\lambda(x)$. If $j<m'$, monotonicity gives
$P(jx,x)\le V_j(x)\le\lambda$, so $D_\lambda(x)\le jx$.
For $j=m'$ use $f_\lambda\le m'/8$.
Conversely if $j>6$, then
\[
 P((j-6)x,x)\ge V_{j-1}(x)>\lambda,\qquad
 D_\lambda(x)\ge(j-6)x .
\]
For $j\le6$ the upper bound is immediate.
If $x\ge m'/3$ then $\gamma=0$ for all $b\ge2$ and
$\Phi_\lambda(x)=1$.
\end{proof}
\subsection{Assembly of the functions}\label{part:243}
Using the integer levels of Section~\ref{part:242}, we pair the
left and right endpoint sums in \eqref{thresholdsum}. For fixed
$\alpha$ the endpoints $H_\alpha,A_\alpha$ are independent of $l$.

Index the $k=J^2$ functions by $\nu=(\alpha,l)$, $0\le\alpha,l<J$.
With the endpoints of Lemma~\ref{res:kerendpoints}, define the
mesh indices $I_\alpha,J_\alpha$ and the scale $r_\alpha$ by
\[
 H_\nu=H_\alpha=y_{I_\alpha},\qquad
 A_\nu=A_\alpha=y_{J_\alpha},\qquad r_\alpha=A_\alpha/a .
\]
The rounding in \eqref{endpoint} gives $2M_1/3\le H_\nu\le 2M_1$
and $3/4\le r_\alpha\le2$.
Take $k_0$ as in Section~\ref{sec:moduli}. Since
$k_0\ge m^{40\kappa^2}\ge m^c$ and $r_\alpha\le2$,
\[
 x_0=\frac1{2k_0}\le\frac1{2m^c}\le\frac{j_0}{r_\alpha w}.
\]
Set
\[
 n_\nu=\Phi_{\lambda_l}(x_0),\qquad
 F_\nu(y)= f_{\lambda_{l+1}}(y/(r_\alpha w)),
\]
\[
 t_\nu(y)=
 \begin{cases}
 n_\nu & 0<y\le j_0,\\
 \Phi_{\lambda_{l+1}}(y_i/(r_\alpha w))
    &y_i<y\le y_{i+1},\quad L\le i<J_\alpha,\\
 0 & y>A_\nu .
 \end{cases}
\]

\begin{proposition}[Bounds for the two families]
For\label{res:kershape} the parameters of Section~\ref{part:240} and the common
endpoints above, $t_\nu,F_\nu$ satisfy the individual function
bounds of that section and \eqref{shape} for $E\ge200$.
\end{proposition}
\begin{proof}
Since $x_0\le j_0/(r_\alpha w)$, monotonicity and \eqref{levelround} give
\[
 F_\nu(j_0)\le f_{\lambda_{l+1}}(x_0)
 \le\Phi_{\lambda_l}(x_0)=n_\nu=t_\nu(j_0).
\]
On each cell $y_i<y\le y_{i+1}$ in $(j_0,A_\nu]$ put
$x_i=y_i/(r_\alpha w)$. Since $x_i\ge x_0$, monotonicity and
\eqref{levelround} give
\[
 F_\nu(y)\le f_{\lambda_{l+1}}(x_i)
 \le\Phi_{\lambda_{l+1}}(x_i)=t_\nu(y)
 \le\Phi_{\lambda_l}(x_0)=n_\nu .
\]
Thus $t_\nu$ is nonincreasing and $1\le n_\nu\le m'\le m$.
On $(H_\nu,A_\nu]$, $x_i\ge H_\nu/(r_\alpha w)\ge m/3$, so
$t_\nu=1$. The bound on $D_\lambda$ gives
\[
 0\le F_\nu(y)\le\frac{m'}8\min(1,r_\alpha w/y)
 \le\min(m,M_1/(4y)),\qquad
 y F_\nu(y)=r_\alpha wD_{\lambda_{l+1}}(y/(r_\alpha w)).
\]
Thus $F_\nu$ is nonincreasing, hence measurable, and
$yF_\nu(y)$ is nondecreasing.

For $y\ge2j_0$, $r_\alpha y\ge3j_0/2>j_0$ and the argument of
$f$ in $F_\nu(r_\alpha y)$ is $y/w$. If $r_\alpha y\le A_\alpha$,
the cell index $i$ is independent of $l$ and $x_i\ge e^{-\eta}y/w$.
Otherwise every $t_{\alpha,l}(r_\alpha y)$ vanishes.
Since $J\ge m^6$ and $e^{-\Omega}=(m')^{-6}$, the right side
of \eqref{thresholdsum} is at most one uniformly in its argument.
Use the right endpoints in \eqref{thresholdsum} and
\eqref{levelround} to obtain
\[
 \frac1J\sum_l F_{\alpha,l}(r_\alpha y)\ge b_* g_4(y/w)-1,
 \qquad
 \frac1J\sum_l t_{\alpha,l}(r_\alpha y)
 \le b_* g_4(e^{-\eta}y/w)+7 .
\]
Since $xg_4(x)$ is nondecreasing, for $x>0$
\[
 b_*\big(g_4(e^{-\eta}x)-g_4(x)\big)
 \le b_*(e^\eta-1)g_4(x)\le8m\eta\le8 .
\]
At $x_0$ the left endpoint sum gives
$J^{-1}\sum_l n_{\alpha,l}\le4b_*+7$.
Multiplication by $Jr_\alpha$ and summation over $\alpha$
give the common coefficient $Jb_*\sum_\alpha r_\alpha=R_*b_*$.
Each error is at most $15R_*\le30J^2=30k\le kE$, proving
\eqref{shape}.
\end{proof}
\subsection{Choice of the moduli}\label{sec:moduli}\label{part:244}
In \eqref{one} of Section~\ref{part:234} the lower exponent $A$
must be independent of $B$. We fix $\kappa,c,c'$ and hence $A$
before choosing $\mathcal T=m^b$ in terms of $B$. All exponents
are fixed before $m$ tends to infinity.
Take an integer $\kappa\ge2$ sufficiently large for the estimates of
Sections~\ref{sec:familybounds} and \ref{sec:sharpinterval}.

Use $c=40\kappa+2$, $S=m^{40\kappa}$ and $k_0=\lceil S^\kappa\rceil$.
Take $c'=10^7\kappa^3>100\kappa^2+100$ and $A=c+c'+3$.
Then $S^3\le m^{c'}$ and $8k_0m^2\le m^{c'}$ for large $m$.
For the given $B$ take
\[
 \mathcal T=m^b,\qquad b>(4B+5)d+2B+c+c'+10,
\]
increasing $b$ as necessary to dominate the required powers of $S$.
Choose $\eta=m^{-c'}$ and
\[
 L=\left\lfloor\eta^{-1}\log(q(1-5/m))\right\rfloor,\qquad
 K_*=\left\lceil\eta^{-1}\log(4v m^{c+2})\right\rceil .
\]
Then $q(1-6/m)\le v\le q(1-4/m)$, $K_*\le2L$ and
\[
 \mathcal T^{-1}\le\eta,\quad
 K_*,\,e^{K_*\eta},\,(4Z)^d,\,J^2\le\mathcal T,
 \qquad 8 k_0m^2\le v .
\]
Indeed $v=e^{L\eta}$ satisfies
$q(1-5/m)(1-\eta)\le q(1-5/m)e^{-\eta}\le v\le q(1-5/m)$.
Since $\eta\le1/m$ this gives the asserted range.
Uniformly for $m^{2A-1}\le q\le m^{2B}$ we have
\begin{align*}
 \frac{8k_0m^2}{v}&\ll m^{40\kappa^2+3-2A}=o(1),
 &\frac{2mw}{k_0j_0}&\le2m^{c+1-40\kappa^2}=o(1),\\
 e^{K_*\eta}&\le4e^\eta v m^{c+2}=o(v^2),
 &(4Z)^d&\le4^d m^{(4B+4)d}.
\end{align*}
In particular $e^{K_*\eta}\le v^2=e^{2L\eta}$, so $K_*\le2L$.
Also $4a\le y_{K_*}\le vj_0$ and $6a/(vj_0)=6m^{c+2}/v=o(1)$.
The remaining bounds follow from
$K_*=O_B(m^{c'}\log m)$, $J^2\le4m^{12}$ and the choice of $b$.
In particular $a/\beta_*=v m^{c+2}$ does not depend on
the choice of $\beta_*$.

Here are the two larger parameters for the successive comparisons.
Choose $c_1\ge100$ dominating the fixed exponents in the
single-list estimate and the approximation of the second test.
Set
\begin{equation}\label{eq:innerlevels}
 T_1=\mathcal T^{20},\qquad N=\lceil T_1^{c_1}\rceil,\qquad
 T_2=\mathcal T^{20c_1+2}.
\end{equation}
Thus $kN\le2\mathcal T^{20c_1+1}\le T_2$ for $k=J^2$.
Take the lower bounds on $c_1$ together, including the
one below for the approximation of $W$. Choose the exponent
$C$ in the modulus margins below large enough that $\mathcal T^C$
dominates the fixed powers of $T_1,T_2$ in the side and
separation conditions. For example a requirement $T_2^u$
requires exponent $(20c_1+2)u$. The factor
$q^{(n+1)/d}$ in a side bound is kept separately.
The use of $N$ here is local to the comparison of many copies.

Take $\beta_*=\mathcal T^{b_1'}$ with $b_1'$ sufficiently large.
The two rational inputs have radii $\le S^3$. The combined radii,
rounding errors and unscaled observations are bounded by fixed
powers of $N,T_1,T_2,S$ and the logarithms of the height bounds.

We verify this explicitly after \eqref{commonrefund}.
Choose $b_1'$ so that all these powers, and all lower
bounds on $\beta_*$ in the realization estimates, are
$\le\sqrt{\beta_*}$.
In particular take
\[
 k_0(k_0 S)^\kappa,\ (Sv)^\kappa,\ S^{60},\
 (S^3)^C,\ T_2^{100}\le\sqrt{\beta_*}.
\]
Here is a simultaneous choice for the applications of
Section~\ref{sec:layers}. We give it explicitly because an
estimate for a fixed coupling does not by itself allow an
increase in the probability of disagreement. Put
\[
 U_*=T_2^{30},\qquad
 \mathcal T^{-a_0}=U_*^{-2a_*},\qquad
 D=U_*^{4a_*+100}.
\]

Choose $a_*\ge 4C_0+1000$ bounding the precision exponents for
\[
 T_0\in\{T_1,T_1^3,T_2,T_2^{20},T_2^{30}\},
\]
where $C_0\ge1$ is the rectangle exponent. For the last
comparison use $c_2=a_*$. The exponents here specify precision
relative to the scale $T_0$ itself and can be fixed before
$c_1$. The side exponents are chosen separately. In particular
we take both $c_S$ in the single-list construction and $c_2$
in the interval argument at least $2C_0$, increasing the
subsequent side exponents accordingly.

Then
\[
  30\big(6+(4a_*+100)(C_0+1)\big)
\]
suffices for the power of $T_2$ in the approximation of $W$
below. Take $c_1$ at least this large. After fixing $c_1$,
$a_0=60a_*(20c_1+2)$ is determined. Increase $b_1'$ so
that $D^{C_0}$ and $U_*^{10a_*+1000}$ are at most
$\sqrt{\beta_*}$. Choose the later prime parameters with
$\zeta\le D^{-C_0}$ and $\min(Y_0,\Lambda)$ exceeding
$(\beta_* U_*)^{2C_0}$ and the height requirements below.

Use rectangle parameter $D$ on all the sides where we need
the same maps.
In the rectangle hypotheses take $b$ equal
to the left endpoint of the cell, so $\beta_*\le b\le
\beta_* U_*$.
Each required side $Q$ at depth $n$ has
$Q\ge Y^n(\beta_*T_0)^{2C_0}$ by the side bounds below.
Since $U_*\le\beta_*$ and $Y=2Y_0$, we have
\[
 (2Y_0)^n b^{C_0}\le Y^n(\beta_*U_*)^{C_0}
 \le Y^n(\beta_*T_0)^{2C_0}\le Q,\qquad
 \log Q\le U_*\le D .
\]
Also $D^{C_0}\le b$ and $b^{C_0}\le\min(Y_0,\Lambda)$.
Since $Y\ge1$, these bounds persist at smaller occupied
depths. If a box of side $Q$ occurs several times,
take the greatest required depth $n$ on that box. At a split
prime $P$ write $Q=tP^n+r$, $0\le r<P^n$. The complete periods
occupy a fraction $(tP^n/Q)^d$ of the box, and
\[
 1-(tP^n/Q)^d\le dr/Q\le dY^n/Q .
\]
On these periods the residues at all $d$ embeddings are jointly
uniform by the splitting isomorphism. On the complement use
a fresh uniform tuple. Use the initial segments of this same
tuple for every smaller depth on the box. Fix the realization
once per rectangle and side, omitting terms of coefficient zero.
For each expression fix the parentheses, including those
within a single box. Count each occurrence separately.
Even allowing $U_*^4$ array entries, expansion by
\eqref{rectsum} uses at most $L=U_*^8$ terms for large $m$,
where $L$ temporarily denotes the bound on the number of terms,
since the numbers of conjugates, digits and cells are each
at most $U_*$. Take
\[
 S_0=L(D^{C_0}+2),\qquad
 B_*=L\beta_*U_*D^{C_0}+\lambda LS_0\log(2S_0D),
 \qquad \epsilon_1=U_*^{-2a_*}/10 .
\]
For each normalized rectangle term, scale its rational
approximation by the coefficient and apply \eqref{rounding}
with spacing $1/D$. As in Proposition~\ref{res:arrayreduce}
the distance error before reduction is at most $3/D$, and
the error against the reference residue is at most $4/D$
outside weight $1/D$. In particular the individual errors
and exceptional weights total $O(L/D)=o(\epsilon_1)$.
At addition $j$ take $D_{P,j}$ as after \eqref{rectsum}.
Every partial sum of $l$ grid terms has radius
$\le l(D^{C_0}+2/D)\le S_0$. Retain the means until the
final centering. Summing \eqref{eq:retainres}
over the additions cancels each intermediate height once, so
\[
 \sum_P\omega(P)\sum_j D_{P,j}\le\frac{dB_*}{\Lambda}.
\]
Put $K_0=\epsilon_1^2/(8S_0L^2)$. Since there are fewer
than $L$ additions, outside the primes with some $D_{P,j}>K_0$
the accumulated distance error is at most
$L\sqrt{8S_0K_0}=\epsilon_1$. The excluded weight is at most
\[
 \frac{dB_*}{\Lambda K_0}
 =\frac{8dS_0L^2B_*}{\Lambda\epsilon_1^2}
 \le\epsilon_1
 \qquad\text{if}\qquad
 \Lambda\ge 8d S_0L^3B_*/\epsilon_1^3 .
\]
By contraction, before centering the grid sum is within
$3L/D$ of the exact sum. Its reduction is within
$4L/D+\epsilon_1$ of the prescribed residue sum outside
weight $L/D+\epsilon_1$. Thus the reduction of the exact
sum has error at most $7L/D+\epsilon_1$ there.
Centering gives a rational approximation of radius
$\le2S_0$, height $\le B_*$ and error $\le3L/D$.

All these bounds involve only fixed powers of $\beta_*U_*$.
Hence before increasing the coupling tolerance the distance
and exceptional weight are each $\le U_*^{-2a_*}$ per
expression. For several prescribed orders take the union
of the corresponding exceptional sets.

Now let $T_0$ be one of the five scales, $1000\le a'\le a_*$
and $\tau_0=T_0^{-4a'-4}$.
Apply the complete-period construction above independently on
independent inputs. Since $C_0\ge1$ and
$\sqrt{\beta_*}\ge U_*^{10a_*+1000}$, we have
\[
 \frac{dY^n}{Q}\le\frac d{b^{C_0}}\le\frac d{\beta_*}
 < D^{-4}=U_*^{-16a_*-400}\le\tau_0 .
\]

For a list whose entries need not be jointly uniform, make
these first couplings separately for each entry.
Indeed the
bound for the addition defects compares the reduction of a
sum to the sum of the individual reductions, without any
hypothesis on their joint law.

For triangular lists use the
bijections and the wrap estimates
given at their respective applications, comparing each
individual entry first with its own full-period coupling.
For a second uniform residue coordinate agreeing with the
same lift outside probability $\tau_0$, the two residues
therefore disagree with probability at most $2\tau_0$.
Apply Lemma~\ref{res:intcontinuity} to the entire array in
this coordinate, after using \eqref{rectsum} on the residue side.
Thus the additional distance is at most
\[
 4\Delta(2\tau_0,T_0)
 \ll T_0^{-3(a'+1)/2}+T_0^{-2a'-3/2}
\]
since $n\log P\le T_0$.

At scale $T_0$ there are at most $T_0^4$ coordinates.
Thus before restoring scalar multipliers the distance is
bounded by
\[
 U_*^{-2a_*}+4T_0^4\Delta(2\tau_0,T_0)
 \ll_{a_*} T_0^{-2a'}+T_0^{(5-3a')/2}
                       +T_0^{5/2-2a'}=o(T_0^{-a'}).
\]
The exceptional set is unchanged. The comparison uses
contraction at each addition with the original parentheses.
When two orders are compared, one must also identify the
two residue sums. For a jointly uniform tuple this follows
from \eqref{eq:digitpair} on each coordinate and the product
metric across coordinates. Marginal uniformity alone suffices
for the distance bound with a fixed order.

\paragraph{Uniformity over the interpolation nodes.}
The table gives the number of ordinary nodes per change.
A dash means that only the realizations are used.
\[
\begin{array}{c|l|c}
 T_0&\text{comparison}&\text{nodes}\\ \hline
 T_1&\text{original lists in \eqref{twoheight}}&-\\
 T_1^3&\text{change of the auxiliary test in \eqref{eq:singlelower}}
       &\lceil T_0^{60}\rceil\\
 T_2&\text{transport to the middle digit}&-\\
 T_2^{20}&\text{intervals in \eqref{eq:midaux}}&\lceil T_0^{60}\rceil\\
 T_2^{30}&\text{changes of residue and lift in \eqref{eq:auxmoves}}
        &\lceil T_0^{60}\rceil
\end{array}
\]
In the three interpolation arguments fix a comparison,
including its additional evaluation point, before choosing
a good auxiliary prime.
There are $O(T_0^{60})$ data,
including the finite residue representatives and infinity.

For each datum use the preceding bound separately.
Thus the
union of the exceptional sets has weight $O(T_0^{60-a'})$.
When a full partition occurs, include the quotient in its
residue description. On the complementary part of each box
redraw both quotient and residue with the uniform product law
of the complete periods. On the complete periods the pair
determines the original representative and conversely.
For an observation of a translated box use that box for this
construction before undoing the translation on the residues.

For mismatch probability
$\le\tau_0$ and logarithms of cardinalities $\le 2T_0^2$,
the additional distance is at most
\[
 2\sqrt{H_2(\tau_0)+2T_0^2\tau_0}
 \ll_{a_*} T_0^{-2a'-1}.
\]
Here $H_2(t)=-t\log t-(1-t)\log(1-t)$.
Record the event of failure and, on failure, the
missing symbol, in both directions. Apply \eqref{eq:obsdist}
through the joint refinement.

Consequently even summing the distances over the data,
allowing $T_0^4$ such observations per datum and restoring
a factor $\le\beta_* T_0^2$, contributes at most
\[
 O_{a_*}\left(\beta_*T_0^{62}
   (T_0^{-a'}+T_0^{3-2a'})\right)
   =o(\beta_* T_0^{-190}).
\]
The logarithmic sizes used here follow from $d\log Q_*\le
dm\ell^2\le\mathcal T$ and the numbers of underlying boxes.
In the first change there are at most $2k$ of them, in the
interval comparison at most $2(n+2)$, and in the last
comparison at most $T_2^4$, with $n=2m$. Multiplication by
$\mathcal T$ gives at most $2T_0^2$ in the three cases
$T_0=T_1^3,T_2^{20},T_2^{30}$, respectively. The product of
the quotient and residue cardinalities on complete periods
does not exceed the original box cardinality.

For a prescribed lift off the ordinary nodes we must also
exclude collisions after reduction. For two distinct points take
integral representatives with nonzero determinant
$\alpha\in\OO_M$. Every split prime at which the points
coincide, or one representative vanishes, divides
$N_{M/\Q}\alpha$. The same criterion includes infinity.
Thus the sum of $\log P$ for such primes is at most
$\log|N_{M/\Q}\alpha|$.

The logarithmic houses are $O_M(T_0^2)$, so the same bound
holds for the logarithm of the absolute norm of each such
determinant. Summing over all pairs gives
\[
 \ll_M T_0^{122}/\Lambda\le T_0^{122}/U_*^{400}
 \qquad(\Lambda\ge U_*^{400}).
\]
Only the resulting distance inequality, which no longer
contains the auxiliary prime, is used for all the possible
lifts.

In particular the number of lifts in the two residue
classes compared below need not be bounded independently
of $\beta_*$.

\paragraph{Heights and the auxiliary primes.}
Choose the intermediate height bounds $G,G_1,G_2$ successively
as sufficiently large fixed powers of $\beta_*\mathcal T$
to contain the stated intermediate bounds, allowing a factor
$T_i^{c_1}$ on increasing the scale to $T_i$.

With $D_*=(200\ell)^\kappa$, impose $S^{50}\le G$ and
\[
 10ka\big(m\ell^2+D_*+E+1\big)+10S^{31}\le G
\]
for the two applications in Section~\ref{part:250}.
This is a condition on the exponent of $G$ alone. Indeed
$a=\beta_*vm^c m^2$ with $v\le q\le m^{2B}$,
and $\ell=O_B(\log m)$ with a fixed constant chosen below.
Any strictly positive margin in the exponent absorbs these
logarithmic factors for all sufficiently large $m$.
No lower bound on $\beta_*$ depends on a positive power of
these heights. Their logarithms are $O_B(\log m)\le S$.
Take $b_2'$ large enough that
\[
 \zeta=\mathcal T^{-b_2'}\le\min\{D^{-C_0},S^{-\kappa},S^{-300}\}
\]
and that all remaining thin interval conditions hold.

Apply Lemma~\ref{thinprimes} with
\[
 V=\mathcal T^{b_3'},\qquad b_3'>3db_2',\qquad Y=2Y_0.
\]
The weights and their normalization are
\[
 \omega(P)=\frac{\log P}{\Lambda},\qquad
 \Lambda=\sum_P\log P\gg_M\mathcal T^{b_3'-(d+1)b_2'}.
\]
Thus increasing $b_3'$ makes both $Y_0$ and $\Lambda$ exceed
any prescribed fixed power of $\beta_*\mathcal T$.

In particular we require $G^{1000}$, $(4aS)^\kappa$ and the twentieth
powers of all ratios of height bound to realization precision
to be at most $\min(Y_0,\Lambda)$. We also impose
$\Lambda\ge\max(U_*^{400},8d S_0L^3B_*/\epsilon_1^3)$,
where $L=U_*^8$ in this last requirement.
Choose $\ell$ a sufficiently
large constant times $\log m$ to dominate all the logarithms
above and $\log(\beta_*\mathcal T)$.

Then $2m\log Y\le
\mathcal T$ and $\ell^u=o(m)$ for each fixed $u$.
This choice of $\ell$ affects only logarithmic factors and
does not change the power margins.

We choose a common factor $N_0$ large enough for both depths,
leaving $\log(q_\nu/N_0)$ of size $(n_\nu+1)d^{-1}\log q+O(\ell)$.
Take $X_0=(2Y_0\mathcal T^W)^{2m+2}$ with $W$ fixed so large that
\[
 X_0\ge Y^{2m}(\beta_*\mathcal T)^{C(2m+2)},\qquad
 \ell^c\le\log X_0\ll_B m\log m .
\]
We also require $W$ to suffice for the individual realization theorems.

By the prime number theorem \cite[(VI), p.~707]{zagier},
\[
 \sum_{\substack{Z<Q\le4Z\\ Q\nmid D_M}}\log Q
 =3Z+o(Z)>\log X_0,
\]
where $Q$ runs over primes. Indeed $Z=q^2m^4\ge m^{4A+2}$
whereas $\log X_0\ll_B m\log m$. Multiply these primes until the
product first reaches $X_0$. Then
\[
 X_0\le N_0=\prod_{Q\in\mathcal Q_0}Q\le4ZX_0
\]
with no splitting condition on $Q$. Thus $N_0$ is squarefree,
$(N_0,qD_M)=1$ since $q<Z$, and
$\sum_{Q\in\mathcal Q_0}\log Q=\log N_0$. Take the fixed
field integer $m_0$ as in Lemma~\ref{res:skermultiplier} and set
\begin{align*}
 v_1&=\lceil\mathcal T^C\rceil,\qquad
 e(n)=\left\lceil\log_2\big(\mathcal T^C q^{(n+1)/d}\big)\right\rceil,\\
 q(n)&=m_0N_0\,2^{e(n)}v_1,\qquad q_\nu=q(n_\nu),\qquad
 Q_*=q(2m).
\end{align*}
\begin{lemma}[Divisibility and logarithms of the moduli]
For\label{res:skermoduli} integral $0\le n_\nu\le2m$ and all sufficiently large $m$, uniformly
in the prescribed range of $q$, we have
$q_\nu\mid Q_*$, $\log Q_*\le m\ell^2$ and \eqref{digitlog}.
\end{lemma}
\begin{proof}
Since $n_\nu\le2m$, the quotient $Q_*/q_\nu=2^{e(2m)-e(n_\nu)}$
is integral. Uniformly in $q$ in the prescribed range,
\[
 \log Q_*\le\log X_0+\log(4Z)
  +\frac{2m+1}{d}\log q+2C\log\mathcal T+\log(4m_0)
 \ll_{M,B}m\log m .
\]
Since $\ell^2/\log m\to\infty$, this gives $\log Q_*\le m\ell^2$
for large $m$. After removing the common factor we have
\begin{equation}\label{digitlog}
 \log(q_\nu/N_0)\le (n_\nu+1)d^{-1}\log q+(2C+3)\ell.
\end{equation}
Indeed $\log(8m_0)\le\ell$, $\log\mathcal T\le\ell$, and each
rounding contributes at most $\log 2$.
\end{proof}

On the same input we use the identity automorphism modulo $q_\nu$
for the upper interval and $\sigma$ modulo $Q_*$ for the lower layers.

\paragraph{Side lengths at the two inner scales.}
We verify the power margins for \eqref{twoheight} and
\eqref{eq:midaux} together. Use $n=2m$, $t_2=20c_1+2$,
$M_\nu=N_0\,2^{e(n_\nu)}$ and $\Omega_\nu=m_0M_\nu$.
Write $c_{\rm list}$ for the exponent denoted by $c_0$
in the single-list estimate below. In the interval-chain
argument fix the precision $a'\le a_*$, then the side
exponent $c_2$ there and the exponent $b_2$ of the
auxiliary power of $q$. Take
\[
 c_F>\max\{200(b_2+c_2+2),30a_*+20\},\qquad
 C\ge\max\{20c_{\rm list},t_2 c_F\}.
\]
These are further lower bounds on $C$ before choosing
$\beta_*,Y_0,W$. In particular the bound on $c_1$ coming
from the approximation of the extra flag uses $a_*,C_0$
and is independent of $C$.
\begin{lemma}[Lower bounds for the auxiliary sides]
With\label{res:skerside} the preceding choices, put $T=T_2$. For $0\le R\le n+1$,
$1\le u\le T^{20(b_2+1)}$ and
$R'=\lceil Y^n(\beta_*T^{20})^{c_2}\rceil$ we have
$2u^{4R+4}R'\le M_\nu$. Moreover, for integers
$1\le\Gamma\le(\beta_*T)^4$ and $1\le j\le2n+1$,
\[
 q_{ij}:=\Gamma^{n+3}\left\lfloor\frac{M_\nu}{\Gamma^{n+3+j}}\right\rfloor
 \ge\Gamma^{n+4}Y^n(\beta_*T^{30})^{a_*}.
\]
Both $q'=q_\nu$ and $q'=Q_*$ satisfy $q'/\Omega_\nu\ge T_1^{c_{\rm list}}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{res:skermoduli} and the definitions of $v_1,e(n)$,
\begin{align*}
 q'/\Omega_\nu&\ge v_1\ge T_1^{c_{\rm list}},\\
 M_\nu/N_0&\ge T_2^{c_F}q^{(n_\nu+1)/d},\\
 M_\nu&\ge N_0\ge
 Y^n(\beta_*\mathcal T)^{C(n+2)}
 \ge Y^n(\beta_*T_2)^{c_F(n+2)} .
\end{align*}

In particular $M_\nu$ supplies the first scale margin
$Y^n(\beta_*T_1)^{c_{\rm list}}$ even at full depth, since
$C\ge20c_{\rm list}$. At the second scale, for every
$R\le n_\nu+1$ we have
\[
 T^{c_F}q^{R/d}\le M_\nu/N_0,\qquad
 d\log M_\nu\le dm\ell^2\le T .
\]
This uses the actual number of increments for $\nu$. The
separate bound for $u^{4R+4}R'$ holds up to $R=n+1$.

For the first assertion use the hypotheses on $R,u,R'$ to get
\[
 2u^{4R+4}R'\le
 4Y^n(\beta_*T)^{80(b_2+1)(n+2)+20c_2}\le M_\nu .
\]
For $\Gamma\le(\beta_*T)^4$ and $1\le j\le2n+1$,
\[
 \frac{M_\nu}{\Gamma^{n+4+j}}\ge
 Y^n(\beta_*T)^{c_F(n+2)-4(3n+5)}
 \ge 2Y^n(\beta_*T^{30})^{a_*}.
\]
Indeed $c_F\ge30a_*+20$ leaves an exponent greater than
$30a_*+1$. The argument of the floor in $q_{ij}$ is at least
two. Consequently
\[
 q_{ij}\ge M_\nu/(2\Gamma^j),\qquad
 q_{ij}/\Gamma^{n+4}\ge Y^n(\beta_*T^{30})^{a_*}.
\]
\end{proof}
The bound on $q_{ij}$ concerns its size. Divisibility is
needed only through $\Gamma^{n+3}$. All the power choices here
affect only the auxiliary scales and the threshold on $m$.
In particular they do not increase the lower exponent $A$
when $B$ varies.

\subsection{A common choice of the two endpoints}\label{part:245}
Since $P_-+P_+=1$ near $M_1$, complementary thresholds give a
common boundary $H_\alpha$ for the two families of
Section~\ref{part:243}. We estimate the errors from rounding both
endpoints on the logarithmic mesh.
For $0\le i<J$ write
\[
 C_i(u)=\min(1,(Ju-i)_+),\qquad
 \sum_i C_i(u)=Ju\quad(0\le u\le1).
\]

Let $\xi=1/20$, $h=m^{-40}$ and
$u(y)=\lfloor h^{-1}\log(2y/j_0)\rfloor$ for $y>0$.
Take nonnegative weights $\pi_s$, normalized
to sum to one and supported on $|s|\le\lceil\xi/h\rceil$.
Explicitly these are proportional to $\psi(e^{sh})$ where
\[
 \psi_0(t)=\xi^{-1}[\min(1+\xi/2-t,2t-2+\xi/2)]_+,\qquad
 \psi_{i+1}(t)=\max(\psi_i(t)-t/(20N),\psi_i(t)/2)
\]
for $t>0$, $N=\lceil800\ell\rceil$, $\psi=\psi_N$.
The support of $\psi_0$ gives the
stated support, and $\psi(1)>0$. Set
\[
 P_{b,d}(y)=\sum_s\pi_s\one_{[b,d)}(u(y)-s),\quad
 P_-=P_{0,u(M_1)},\qquad P_+=P_{u(M_1),u(a)} .
\]
Each transition about $Y=j_0/2,M_1,a$ is confined to
$|\log(y/Y)|\le \xi+2h$. For large $m$ these intervals are disjoint.
In particular $P_-=0$ below $j_0/3$, and on the middle interval
$P_-+P_+=1$.

Put $R=\lceil\xi/h\rceil$ and $F(t)=\sum_{s\le t}\pi_s$
for $t\in\Z$. Then
\[
 P_{b,d}(y)=F(u(y)-b)-F(u(y)-d).
\]
For each $\alpha$ choose $\theta_\alpha\in(\alpha/J,(\alpha+1)/J)$
such that neither $\theta_\alpha$ nor $1-\theta_\alpha$ belongs
to the finite range of $F$. Put
\[
 b_\alpha=\min\{t:F(t)>\theta_\alpha\},\qquad
 d_\alpha=\min\{t:F(t)>1-\theta_\alpha\}.
\]
Both indices lie in $[-R,R]$. Since $u(a)-u(M_1)>2R+1$,
the two changes of $P_+$ occur separately. Consequently
\[
 \{P_+>\theta_\alpha\}=[H_\alpha^0,A_\alpha^0),\qquad
 \begin{cases}
 H_\alpha^0=(j_0/2)e^{h(u(M_1)+b_\alpha)},\\
 A_\alpha^0=(j_0/2)e^{h(u(a)+d_\alpha)} .
 \end{cases}
\]
For $y>j_0$ one has $P_-(y)=1-F(u(y)-u(M_1))$,
so $P_-(y)>1-\theta_\alpha$ precisely for $y<H_\alpha^0$.
Round $H_\alpha^0,A_\alpha^0$ upwards to the mesh $y_i$,
obtaining $H_\alpha,A_\alpha$. Use $(H_\alpha,A_\alpha]$
for the rounded interval, since endpoint values do not affect
the integrals.

\begin{lemma}[Common rounded endpoints]
For\label{res:kerendpoints} sufficiently large $m$ the endpoints satisfy \eqref{endpoint} and
\[
 H_\alpha/M_1,\ A_\alpha/a\in[0.8,1.3e^\eta] .
\]
\end{lemma}
\begin{proof}
Each unrounded ratio lies in
$[e^{-\xi-2h},e^{\xi+2h}]\subset [0.8,1.3]$.
For large $m$ the endpoints are in the mesh range since
$j_0<0.8M_1$ and $1.3a<4a\le y_{K_*}$.
Rounding increases each by a factor at most $e^\eta$.
For $u\in[0,1]$,
\[
 C_\alpha(u)\ne\one_{\{u>\theta_\alpha\}}
 \quad\Longrightarrow\quad \alpha<Ju<\alpha+1.
\]
Thus at most one index contributes before rounding, and only within
a transition interval. With $\|f\|_*^2=\int_0^\infty |f(y)|^2\dd y/y$
we obtain
\begin{align}
 \sum_\alpha\|C_\alpha(P_+)-\one_{(H_\alpha,A_\alpha]}\|_*^2
 &\le 2+4J\eta,\notag\\
 \sum_\alpha\|\one_{(j_0,\infty)}
 (C_{J-1-\alpha}(P_-)-\one_{(0,H_\alpha]})\|_*^2
 &\le 2+2J\eta,\label{endpoint}\\
 J\int_0^\infty P_+(y)\dd y&\le\sum_\alpha A_\alpha+2a.\notag
\end{align}
For the first two bounds use $(u+v)^2\le2u^2+2v^2$ and the
logarithmic length $\le\eta$ lost per endpoint.

For the last bound integrate
\[
 JP_+(y)\le\sum_\alpha\one_{\{P_+(y)>\theta_\alpha\}}
 +\one_{(0,2a]}(y)
 \le\sum_\alpha\one_{(0,A_\alpha]}(y)+\one_{(0,2a]}(y),
\]
using upward rounding in the second inequality.
\end{proof}
\subsection{Three approximating families}\label{part:246}
We approximate the smoothed intervals of Section~\ref{part:245},
the iterates of Section~\ref{part:242} and the rectangles below
$j_0$. We express all three estimates in the notation of
Section~\ref{sec:transfer}.
For a family of
nonnegative measurable layers $s_\nu(i,y)$, nonincreasing in
$i$ and zero for $i\ge n$, with positive integral moduli
$Q_\nu$ and a fixed field automorphism $\tau$, write $\mathcal R(s;B,\epsilon)$
for the following conclusion at scale $S$.

For every jointly uniform box input $X_\nu\in(\Z/Q_\nu\Z)^d$ there is
a centered rational filtration of radius at most $S^3$ and
height $\le B$ with local
errors $\epsilon_p\ge0$, $\sum_p\omega(p)\epsilon_p\le\epsilon$.

At each test prime $p$ the distance of its reduction $\bar y_p$,
where $y$ denotes the rational filtration, to the sum of
the prescribed layer filtrations on independent uniform residues
modulo $p^n$ is at most $\epsilon_p$.

More precisely, the same filtration and the same numbers
$\epsilon_p$ must serve every jointly uniform residue tuple
$(E_\nu)_\nu$ at $p$ satisfying
\[
 \Pr\big(E_\nu\ne\rho_p(\tau\widetilde X_\nu)\bmod p^n\big)
 \le S^{-20}\qquad\text{for each }\nu .
\]
Here $\widetilde X_\nu$ uses the least representatives
in the integral basis, as in \eqref{names}.

By Section~\ref{sec:moduli}, for
a fixed sufficiently large $\kappa\ge31$ one has
\[
 c=40\kappa+2,\quad S\ge m^{40\kappa},\quad
 S^\kappa\le k_0,\quad 2mw\le k_0j_0,\quad
 8k_0m^2\le v,\quad 6a\le vj_0,\quad \eta\le m^{-40}.
\]
Here $S^{31}\le a$ by the choice of $\beta_*$, and
$\log S\le\ell\ll_B\log m$. For depth $n$ the moduli satisfy
$p^n(4aS)^\kappa\le Q_\nu$, $\log Q_\nu\le m\ell^2$ on the test
primes. We use the following specializations of the arithmetic
construction, with $D_*=(200\ell)^\kappa$.

\begin{enumerate}
\item For a common modulus $Q$ and the $J$ layers
$\one_{i=0} C_\alpha(P_+)$ at depth one, we obtain
$\mathcal R$ in Section~\ref{sec:sharpinterval} with
\[
 B=J\left(\log Q\int P_+\dd y+4aD_*\right),
 \qquad\epsilon=m^{-30}.
\]
For $P_-$ the upper support endpoint is at most $2M_1$,
so $4a$ may be replaced by $2M_1$. On the depth $2m$
modulus, reduction of a compatible residue tuple modulo $p$
preserves joint uniformity and can only decrease the
disagreement probabilities. Thus we may extend these layers
by zero to depth $2m$. Since $\int P_-\dd y\le2M_1$,
\[
 B\le2JM_1(m\ell^2+D_*)\le5JaD_* .
\]
\item For fixed $\alpha$ let
\[
 L_b=\frac{b+5}{b+1}\frac{m'r_\alpha w}{2b},\qquad
 \widetilde\gamma_b(y)=\frac{b+5}{b+1}
 \left[2\min(1,k_0y/L_b)-1-2y/L_b\right]_+ .
\]
Replace $\gamma$ by $\widetilde\gamma_b(y)$ in the iteration
\eqref{discsquare}, retaining the same $e_b,N_b$, and denote the
resulting sum $V_i$ by $\widetilde V_{\alpha,i}(y)$.
Under division by $(b+5)/(b+1)$ the subtraction in the
iteration becomes $e_b(b+1)/(b+5)=1/(2b+10)$.

For the $J$ families indexed by $l$ with layers
$C_l(\widetilde V_{\alpha,i}/\Omega)$ at depth $2m$,
we obtain $\mathcal R$ with
$B=JaD_*$ and $\epsilon=m^{-30}$.
\item Put
\[
 B_\nu(i,y)=\one_{\{\beta_*<y\le j_0\}}
       \one_{\{i<t_\nu(y)-t_\nu(vy)\}} .
\]
For one $\nu$ this has $\mathcal R$ at depth $2m$ with bound
$M_1$ and error $m^{-38}$.
\end{enumerate}

\begin{lemma}[Addition of simultaneous approximations]
Suppose\label{res:skeradd} there are at most $S$
summands and at most $S$ entries in the resulting list,
$n\log P\le S$ for every test prime $P$, and the individual
errors in the bounds are at most one.

Assume the layers decrease weakly in the digit index, are bounded
by $S$ and satisfy $\sum_j B_j\le G$, $G^{1000}\le\Lambda$ as in
Section~\ref{sec:transfer}. For disjoint groups of inputs the sum
has bound
\[
 \left(\sum_j B_j+S^{30},\ \sum_j\epsilon_j+1/S\right).
\]
The same bound holds on one tuple with the same moduli and
automorphism for all summands, provided the resulting layers
are bounded by $S$.
\end{lemma}
\begin{proof}
Fix a jointly uniform input and choose one approximant for
each summand on its prescribed subtuple. At each prime
restrict a single compatible uniform residue tuple to the
same subtuples. For disjoint groups the product metric
identifies the sum of the targets. On a common tuple,
\eqref{eq:digitpair} adds their layers coordinatewise.

Apply Lemma~\ref{res:sitsum} at each addition with
$H=G^2$, $h=S^{-12}$ and $\lambda=C_M\ge\max(100,d)$.
After $j$ summands the radius is at most
$jS^3+(j-1)h\le2S^4$. The total extra height is at most
$10SC_M(2S^4+S^3+1)\log H<S^{30}$ since $\log G\le S$.
Thus every intermediate height is at most $G+S^{30}\le H$.
Writing $f_P$ for the sum of the individual local errors,
contraction gives
\[
 d(\bar y_P,Z_P)\le f_P+Sh,\qquad
 \sum_P\omega(P)f_P\le\sum_j\epsilon_j
\]
outside a set $\mathcal E$ of weight at most $Sh$ for the distance
inequality. The weighted bound includes all primes. In fact
$\mathcal E$ depends only on the rational summands and the chosen
additions, so the inequality holds for every compatible tuple
at each $P\notin\mathcal E$. Clip at $\pm S^3/2$ and recenter as
after \eqref{eq:budgettail}. The radius is now at most $S^3$.
For each tuple the error is at most $f_P+Sh+S^{-3}$
off $\mathcal E$, and at most $S^3+S^2$ on $\mathcal E$.
These bounds are independent of the tuple and their weighted
sum is at most
\[
 \sum_j\epsilon_j+S^{-3}+(1+S^3+S^2)S^{-11}
 \le\sum_j\epsilon_j+1/S .
\]
\end{proof}

\begin{lemma}[Dilation with a fixed radius bound]
Under\label{res:skerdilate} the preceding size hypotheses, for lists of at most $S$ entries
with $n\log P\le S$ at every
test prime, the following implication holds with pointwise bounds
on the functions.
\begin{equation}\label{eq:familydilation}
 \begin{gathered}
 \mathcal R(s;B,e),\qquad 0\le u\le S,\qquad
 us_\nu\le S,\qquad ue\le1\\
 \Longrightarrow\qquad \mathcal R(us;uB,ue+1/S).
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
Dilating an approximant by $u$ multiplies its height and
all residue distances by $u$. Its radius may now exceed
$S^3$. For the new residue target $Z$ the Gaussian comparison
\eqref{eq:budgettail} uses standard deviation at most
\[
 \max_{\nu,i,y} us_\nu(i,y)
            \sqrt{(\#\text{entries})\,n\log P}\le S^2,
\]
where a supremum suffices. Hence clipping at $\pm S^3/2$
and centering increases the error by at most $1/S$ as
above and leaves the height at most $uB$. This argument
also applies to functions depending on the test prime, with
the same bounds at every prime.
\end{proof}

Apply Lemma~\ref{res:skeradd} three times on the same
jointly uniform tuple $(X_{\alpha,l})_{\alpha,l}$.
For the $P_-$ layers group by $l$ and permute $\alpha$
to $J-1-\alpha$ within each group. For the iterates group
by $\alpha$, and for $B_\nu$ take singletons. Each grouping
partitions the input indices. The three resulting rational
flags can therefore be compared on the same residue tuple.
Add them by the common-tuple assertion of
Lemma~\ref{res:skeradd}. Before capping, the layers are
bounded by three and the error is at most
\[
 2Jm^{-30}+km^{-38}+4/S<1 .
\]
Choose $G$ as in Section~\ref{sec:moduli} with
$6kaD_*+kM_1+4S^{30}\le G$. This bounds the final
height and also the sum of the three heights before the
last addition.

Apply
\eqref{splitcost} at one with $q_\alpha=Q_*$ on every
entry and smaller side $\lfloor Q_*/S^{20}\rfloor$.
Indeed $Q_*\ge8P^{2m}S^{40}$,
$2k\le S$ and the total entropy of both lists satisfies
\[
 2kd\log Q_*\le 2kdm\ell^2\le S^2 .
\]
Delete the smaller boxes by the estimate after
\eqref{eq:budgettail}. Thus after the three disjoint
additions the common sum, cap and deletion together contribute
at most $3S^{30}\le S^{31}$ and $3/S\le4/S$ extra.

\begin{lemma}[Comparison with the indicator layers]
Let\label{res:kerswitch} $x$ be the sum of admissible realizations of cell indicators
$a_\nu(i,y)$ of depth $\le2m$ in a fixed direction on
the $k$ jointly uniform box inputs, with any fixed order
of addition. Take the moduli $Q_\nu=q_\nu$ or $Q_\nu=Q_*$
of Section~\ref{sec:moduli}. Suppose $y$ realizes
$\mathcal R(s;B,\epsilon)$ at depth at most $2m$ on these
same inputs, sides and automorphism, with $B\le G$,
$s_\nu\le1$, $\epsilon\le1$.
Then
\begin{equation}\label{errswitch}
 d(y,x)^2\le
 \sum_{\nu,i}\|s_\nu(i,\cdot)-a_\nu(i,\cdot)\|_*^2+
 10^4 k^2(\epsilon+e_{\rm sc})\,2m\ell ,
\end{equation}
where $e_{\rm sc}=m^{-30}$ bounds the realization errors.
\end{lemma}
\begin{proof}
Use the realizations of Section~\ref{sec:layers} at $H=\beta_*$
with the common rectangle choices of Section~\ref{sec:moduli}.
There the initial precision is $\mathcal T^{-a_0}$, and the
estimates at the enlarged tolerances are still at most
$e_{\rm sc}$.

For the rectangles in \eqref{rectsum},
\[
 \beta_*\le y_i\le\beta_*\mathcal T,\qquad
 \#\{\text{rectangles}\}\le2mK_*\le2\mathcal T^2,\qquad
 \max\{2m\log(2Y_0),\log Q_*\}\le\mathcal T.
\]
The choice of $N_0$ makes every side at least
$(2Y_0)^{2m}(\beta_*\mathcal T)^C$, with $C$ increased for the
required precision. This verifies the rectangle hypotheses.
Specifically, use the bounds $2S_0,B_*$ of
Section~\ref{sec:moduli} for the radius and height of each
rational approximant. We take $G\ge\max(2S_0,B_*)$ there,
since both bounds are fixed powers of $\beta_*U_*$ up to
logarithmic factors.

To prove \eqref{errswitch}, extend both arrays by zero to depth
$2m$. At each $P$ couple the boxes independently by full periods
modulo $P^{2m}$. If $D_{\rm rect}$ is the rectangle parameter of
Section~\ref{sec:moduli}, the failure probability per entry is bounded using
\[
 \frac{dP^{2m}}{Q_\nu}\le\frac{dY^{2m}}{X_0}
 \le\min\{D_{\rm rect}^{-4},S^{-20}\}.
\]
Here the left side bounds the probability by a union over
the $d$ integral coordinates. The last inequality follows
from the power margin in $X_0$. Reduction to a smaller depth
preserves the uniform product law, can only decrease the
failure probability and leaves the zero-extended target
unchanged. Thus one tuple serves both comparisons.

Use the same parentheses for the rational sum $x'$ as
for $x$. Apply Lemma~\ref{res:sitsum} with $H=G^3$,
$h=S^{-12}$ at its $k-1$ additions. By contraction
\[
 d(x',x)\le ke_{\rm sc}+(k-1)h.
\]
At each entry, reduction of the rational approximant is
within $e_{\rm sc}$ of the reduced realization, hence
within $2e_{\rm sc}$ of its target off weight $e_{\rm sc}$
by \eqref{names}. Summing with the same parentheses gives
\[
 d(\bar x'_P,Z_P(a,E))\le 2ke_{\rm sc}+(k-1)h
 \quad\text{off weight }ke_{\rm sc}+(k-1)h .
\]
Here the product law of $E$ identifies the joint target.

The radius at any node is at most $kG+(k-1)h\le 2kG$.
With $\lambda=\max(100,d)$ the height there is at most
\[
 kG+10\lambda k(4kG+1)\log(G^3)\le G^3 ,
\]
by induction from the leaves, since $k,\log G\le S$ and
$G\ge S^{50}$. Also $G^{-3}\le h$ and $(G^3)^{10}\le\Lambda$.
Apply the distance comparison after \eqref{eq:retainres}
also to $x'$ and $y$, losing at most $2h$ off weight $h$.

The excluded weight is at most
$k(e_{\rm sc}+h)+h<1/2$, whereas the primes with
$\epsilon_P>2\epsilon$ have weight at most $1/2$ by averaging.
Choose a prime outside both sets. By \eqref{eq:digitpair} its
targets are at distance
\[
 D=\left(\sum_{\nu,i}\int_1^P|s_\nu(i,u)-a_\nu(i,u)|^2
                    \frac{\dd u}{u}\right)^{1/2}
 \le\sqrt{2km\ell}.
\]
The triangle inequality before and after reduction gives
\[
 \begin{aligned}
 d(x,y)&\le ke_{\rm sc}+(k-1)h+2h
   +2ke_{\rm sc}+(k-1)h+D+2\epsilon\\
 &\le D+2\epsilon+8ke_{\rm sc}.
 \end{aligned}
\]
Indeed $h=S^{-12}\le e_{\rm sc}$. With
$\delta=2\epsilon+8ke_{\rm sc}\le10k$ we have
\[
 2D\delta+\delta^2
 \le(2\sqrt{2km\ell}+10k)\,8k(\epsilon+e_{\rm sc})
 \le10^4 k^2(\epsilon+e_{\rm sc})\,2m\ell .
\]
Extend the integrals in $D^2$ to the positive axis to obtain
\eqref{errswitch}.
\end{proof}

\subsection{The bounds of truncation, iteration and rectangles}
\label{sec:familybounds}\label{part:247}
We prove the last two bounds of Section~\ref{part:246} and justify
the common dyadic subdivision for the first. Before choosing
$\kappa$ in Section~\ref{sec:moduli}, fix $c_0,a_1,c_{\rm rect}$
in the following order.
\[
 c_0=300d+45,\qquad a_1=3000(c_0+1)^2+60000,\qquad
 c_{\rm rect}=3(a_1+5),\qquad \kappa\ge c_{\rm rect}+50 .
\]
Here $c_0$ is the exponent of \eqref{eq:iterwindow}.
In the rectangle construction its inner iteration still uses
$c_0$, whereas $c_{\rm rect}$ bounds the powers of the
external precision parameter. The other requirements on
$\kappa$ may increase it with all three powers held fixed.

Write $J=2^h$, $d_S=\lceil S^{20}\rceil$,
$Q'=Qd_S^{2h}$. Then
\begin{equation}\label{eq:qenlarged}
 \log Q'\le\log Q+42h\log S\le2m\ell^2,
 \qquad h=O(\log m).
\end{equation}
All the intermediate moduli retain the lower bound on $Q$.
Write $G$ for the height limit on the intermediate
operations. We use the bounds of Section~\ref{sec:moduli},
\[
 S^{50}\le G,\quad k_0(k_0S)^\kappa\le\beta_*,
 \quad (Sv)^\kappa\le\beta_*,\quad
 (4aS)^\kappa\le \min(Y_0,\Lambda),\quad
 \log Y,\log S\le\ell.
\]
In the applications the bounds on $G$ also cover the cubes of
the iteration endpoints and the sum of the bounds before
truncation. The letter $v$ here is the mesh ratio $j_0/\beta_*$.

\paragraph{Simultaneous splitting.}
\begin{lemma}[Dyadic subdivision at a common modulus]
Let\label{res:skerdyadic} $A$ be a measurable layer function of depth $n$,
weakly decreasing in the digit index, with $0\le A\le\Theta$
and $1\le\Theta\le S$. Suppose it has bound $(B,e)$ at
$Q'$ as in \eqref{eq:qenlarged} for a single conjugate. Assume
\[
 J\le S^{1/4},\quad B+hS^{46}\le G,\quad J(e+3h/S)\le1,
 \qquad Q>8P^n S^{40}
\]
at every test prime. Then the $J$ functions $C_j(A/\Theta)$
on inputs of side $Q$ jointly satisfy \eqref{eq:clipfamily}.
\end{lemma}
\begin{proof}
Applying \eqref{splitcost} to the whole list replaces
each entry $F$ at side $Q_0$ by
\[
 \min(F,t)\text{ at } Q_0,\qquad (F-t)_+
 \text{ at } Q_1,\qquad Q_1S^{20}\le Q_0 .
\]
The term increase for the list is $(S^{30},1/S)$.
Apply this once at $t$ and then at zero, with the second
new side $Q_2=Q_0/d_S^2$ and $Q_1=Q_0/d_S$. Delete the
zero entries by the unused-input estimate. Thus both pieces
are now at $Q_2$, at total increase $(3S^{30},3/S)$ by
the deletion estimate following \eqref{eq:budgettail}.

After $r$ such rounds the list is
\[
 F_{r,j}=\min\{\Theta 2^{-r},(A-j\Theta 2^{-r})_+\},
 \quad 0\le j<2^r,\qquad Q_r^*=Qd_S^{2(h-r)}.
\]
Indeed the two pieces at $t=\Theta 2^{-r-1}$ are the entries
$2j$ and $2j+1$ of the next list. At $r=h$ apply
Lemma~\ref{res:skerdilate} with $u=J/\Theta$.
Allowing for the final rational approximation
gives $C_j(A/\Theta)$ jointly on the $J$ inputs, with
\begin{equation}\label{eq:clipfamily}
 B'\le\frac J\Theta(B+hS^{46}),\qquad
 e'\le\frac J\Theta(e+3h/S)+1/S .
\end{equation}
At most $2J$ entries occur, even before deleting the zero
terms in the last round. Their joint entropy is at most
\[
 2Jd\log Q'\le4Jdm\ell^2\le S^2.
\]
Each new side is at least $Q>8P^nS^{40}$, and
$n\log P\le\log Q\le S$. After $r$ rounds the bounds are
$B+3rS^{30}\le B+hS^{46}\le G$ and
$e+3r/S\le e+3h/S\le1$. These inequalities also bound
the intermediate steps by taking $r$ to be the number of
the current round. Finally $u\le J\le S$,
$u F_{h,j}\le 1$ and $u(e+3h/S)\le1$, as required
in \eqref{eq:familydilation}.
\end{proof}

\paragraph{The iterated family.}
\begin{lemma}[Height of the iterated layers]
Under\label{res:skeriterate} the modulus and precision hypotheses of Section~\ref{part:246},
fix $\alpha$. At depth $2m$ the $J$ families
$C_l(\widetilde V_{\alpha,i}/\Omega)$ have simultaneous bound
$(JaD_*,m^{-30})$ at $Q$.
\end{lemma}
\begin{proof}
Take $A=\widetilde V_{\alpha,i}(y)$ and $\Theta=\Omega$.
In Section~\ref{sec:step} take
\[
 s=S,\quad b_0=b+5,\quad n'=2b_0+5,\quad
 \lambda=L_b,\quad t=L_b/k_0,\quad e=(2b_0)^{-1},
 \quad D=N_b,\quad q_1=Q' .
\]
The boundary datum is $g(y)=(2\min(1,y/t)-1-2y/\lambda)_+$.
By homogeneity
\[
 A=\sum_{b=2}^{b_1} c_b h_i^{(N_b)}(g,e),\qquad
 c_b=8e_b\log(1+1/b)\frac{b+5}{b+1}.
\]
The fixed point argument proving the upper bound in
\eqref{discsquare} applies to every nonnegative boundary
datum and every number of steps. Since
$\widetilde\gamma_b\le7/3$, summing the bounds
$8e_b h_i^{(N_b)}(\widetilde\gamma_b,e_b)\le(7/3)^2$
with weights $\log(1+1/b)$ gives
\[
 0\le A\le(7/3)^2\log((b_1+1)/2)\le\Omega .
\]
We check the iteration conditions directly, since $N_b$ can
exceed $b_0$.
At every intermediate time the fixed point
bound applied to $g\le1$ gives
$8e h_i\le(1-4ei)_+^2$, so $h_i=0$ for $i\ge b_0$
and $h_i\le b_0/4$.

The first iterate has supremum norm at most $g/4$ at each $y$,
and the update is nonexpanding in the supremum norm
for a fixed boundary datum. Thus $h_i^{(j)}\le jg/4$.
For two boundary data $g,\tilde g$ the same argument gives
\[
 \|T_g h-T_{\tilde g}h'\|_\infty
 \le\|h-h'\|_\infty+\tfrac14|g-\tilde g|.
\]
The two linear pieces of $g$ on its positive set satisfy $|y g'(y)|\le2$
away from the corner. Hence the Lipschitz constant of $h_i^{(j)}$
in $\log y$ is at most $j/2$. The successive differences in $i$
remain between zero and $g$ as in Section~\ref{sec:step}.
Thus the hypotheses on the iterates hold throughout.
Once $n'\le2m$, extension by zeros preserves the bound.
Indeed reduction of a compatible uniform residue modulo
$P^{2m}$ to one modulo $P^{n'}$ preserves uniformity,
does not increase the mismatch probability and gives
the same target by \eqref{eq:digitpair}.

For \eqref{eq:iterwindow} take $c=c_0$, $s=S$, $G'=G$,
and require
$\zeta\le S^{-300}$ in Section~\ref{sec:moduli}.
We have
\[
 n'\le2m,\quad N_b,2m,2m\ell^2\le\sqrt S,\qquad
 (k_0 S)^{c_0}\le L_b/k_0,\qquad L_b^{c_0}\le Y_0 .
\]
Here the parameter denoted by $Y$ in \eqref{eq:iterwindow}
is $Y_0$, so $P>Y_0$ at every test prime. Indeed
$k_0\ge S^\kappa$ and
\[
 k_0(k_0 S)^{c_0}\le\beta_*\le w\le L_b\le 2mw\le 4aS,
 \qquad (4aS)^\kappa\le Y_0
\]
by $a=m^2w$ and $\kappa\ge c_0$.
For the large box in the step use
$Q_{\rm aux}=Y_0\max(Q',(2Y_0)^{n'+6})\lceil S^{20}\rceil$.
Then $\log Q_{\rm aux}\ll m\ell^2$ by \eqref{eq:qenlarged}.
This verifies $d\log Q_{\rm aux}\le S/2$ directly.
For the side we use the stronger margin in the definition
of $X_0$. In fact, for the depth $2m$ side,
\[
 Q'\ge Q\ge N_0\ge X_0\ge (2Y_0)^{2m}
               (\beta_*\mathcal T)^{C(2m+2)}
       \ge4(2Y_0)^{n'}S^{20}.
\]
The factor $2^{2m}$ covers primes close to $Y_0$. With the
intermediate height bound $G$, the choice of heights and the
lifting estimate of Section~\ref{sec:step} give
\[
 \max(S^{50},L_b)\le G\le\Lambda^{1/1000},\qquad
 \log G\ll\ell,\quad \sigma^2\ll_M m\ell^2,\quad
 \rho^2\ll_M m\ell^4.
\]

Hence the per-step term
$S^{30}+4C_M L_b\rho^2\log(2Y_0^2)$ is
$\ll_M S^{30}+L_b m\ell^5$.
In the notation of \eqref{eq:itercost} this yields, for a fixed $C_1$,
\[
 \begin{aligned}
 N_b(C_*+S^{30})+3S^{30}
 &\le C_1 N_b(S^{30}+L_bm\ell^5)\\
 &\le N_b L_b(2m\ell^2)\ell^{c_0}=:B_b,\\
 e'_b&=(4N_b+3)/S\le10N_b/S .
 \end{aligned}
\]
Indeed $L_b\ge S^{60}$ and $\ell^{c_0-3}$ absorbs the
fixed constant for large $m$. To check the height hypothesis
before applying \eqref{eq:itercost}, use $N_b\le\sqrt S$,
$2m\ell^2\le\sqrt S$ and $\ell^{c_0}\le S$. Then
\[
 B_b\le L_b S^2\le L_b^3\le G .
\]
The last inequality is the choice of $G$ in
Section~\ref{sec:moduli}, with $L_b\le2mw$. Since
$N_b\le\sqrt S\le S/10$, the step and error conditions hold.

Now $c_b\ll b^{-2}$, $N_b\ll b^2\log(2b)$,
$L_b\ll mw/b$. Thus
\[
 \sum_b c_bN_b\ll m\log m,\qquad
 \sum_b c_bN_bL_b\ll mw\log^2m .
\]
In Lemma~\ref{res:skerdilate} use $u=c_b$ and
$e=10N_b/S$. We have $c_b\ll1$, $N_b\le\sqrt S$ and
$h_i^{(N_b)}\le N_b/4$, so $c_be\le1/2$ and
$c_bh_i^{(N_b)}\le S$ eventually. Each new error
$c_be+1/S$ is therefore at most one. The sum of the
scaled heights satisfies, for a fixed $C_2$,
\[
 \sum_b c_bB_b\le C_2 a\ell^{c_0+4}
 \le\tfrac12 aD_*\le G/2
\]
since $\kappa>c_0+4$ and $D_*=(200\ell)^\kappa$.
The sum of the functions is bounded by $\Omega\le S$.
Lemma~\ref{res:skeradd} now gives on the common input
\begin{align*}
 B&\le 2m\ell^{c_0+2}\sum_b c_bN_bL_b+S^{30}
       \le \tfrac12 aD_*+S^{30},\\
 e&\le S^{-1}\left(10\sum_b c_bN_b+\#\{b\}+1\right)
       \ll m^2/S .
\end{align*}
Here $\log m\le\ell$ and $a=m^2w$. Since
$S^{30}+hS^{46}\le\min(a,G)/2$ and $J\le2m^6$, we have
\[
 B+hS^{46}\le\min(aD_*,G),\qquad
 J(e+3h/S)+1/S\ll m^8/S=o(m^{-30}).
\]
Apply Lemma~\ref{res:skerdyadic} with $1\le\Omega\le S$
to obtain $B'\le JaD_*$ and $e'\le m^{-30}$.
\end{proof}

\paragraph{The bottom interval.}
\begin{lemma}[Realization below the first threshold]
Under\label{res:skerbottom} the hypotheses of Section~\ref{part:246}, each $B_\nu$ at
depth $2m$ and modulus $Q$ has bound $(M_1,m^{-38})$.
\end{lemma}
\begin{proof}
On $(\beta_*,j_0]$ put $d(y)=n_\nu-t_\nu(vy)$. This is
nondecreasing from a value at least zero to at most $2m$.
For $0\le j\le2m$ let $p_j$ be the last endpoint through
which $d(y)\le j$, using $\beta_*$ for the empty interval.
Repeated endpoints are allowed. Then
\[
 B_\nu(i,y)=\sum_{j=1}^{2m}\one_{i<j}
                        \one_{(p_{j-1},p_j]}(y).
\]
Indeed the half-open convention gives
$\{y:d(y)\le j\}=(\beta_*,p_j]$ within the bottom interval,
and $p_{2m}=j_0$. Thus $d=j$ on $(p_{j-1},p_j]$.
Here $t_\nu(y)=n_\nu$ for $y\le j_0$, and $d=0$
on $(\beta_*,p_0]$ contributes nothing.
Take the rectangle estimate of Section~\ref{sec:rectangles} with precision
$T=m^{40}$, depth $2m$ and the original side $Q$.
Write $R=100T^2$, $S_{\rm rect}=R^{a_1+5}$ and
$s=R^{24}$ for the inner iteration. For large $m$,
\[
 S_{\rm rect}\le T^{c_{\rm rect}}\le S,\qquad
 2m\log(2Y),\ \log Q\le T .
\]

For each nonempty interval take $l=p_{j-1}$, $u=p_j$.
Here $u/l\le v$ and $u\le j_0\le a$. The estimates needed
for the three choices of boundary data are
\[
 \begin{aligned}
 (S_{\rm rect}u/l)^{a_1}
 &\le(Sv)^\kappa\le\beta_*\le l,\\
 (uS_{\rm rect})^{a_1}
 &\le(4aS)^\kappa\le\min(Y_0,\Lambda),\\
 (2Y_0)^{2m}(uS_{\rm rect})^{a_1}
 &\le X_0\le Q .
 \end{aligned}
\]
For the last line, $uS_{\rm rect}\le aS=\beta_*vm^{c+2}S$
and $vm^{c+2}S\le\mathcal T$ by the choice of its exponent
in Section~\ref{sec:moduli}. Thus
$(uS_{\rm rect})^{a_1}\le(\beta_*\mathcal T)^{C(2m+2)}$
for large $m$. These direct inequalities replace the narrow
interval hypothesis in Section~\ref{sec:layers}.
In particular
$k\le40(u/l)s^{c_0+1}$ gives
$(ks)^{c_0}\le l/(4s^{c_0})$ by the first line.

For the height limits in Sections~\ref{sec:layers}
and~\ref{sec:rectangles} put
$G_1=(uS_{\rm rect})^{50}$ and $G'=(us^{c_0+20})^3$.
Then
\[
 (G')^{1000}\le G_1^{1000}
    \le(uS_{\rm rect})^{a_1}\le\Lambda,\qquad
 \log G'\ll_{B,M}\log m\le R^2,\qquad
 \zeta\le S^{-\kappa}\le s^{-300}.
\]
Here $24(c_0+20)\le a_1+5$ and $a_1\ge50000$.
Also $u\le j_0$ gives $\log u=O_B(\log m)\le T$,
so the logarithmic bounds in the rectangle construction
hold for these intervals as well. The last side bound
above gives $4P^{2m}s^{20}\le Q$ at every test prime,
as required on decreasing to $Q$ after restriction to
depth $j$. Extend by zeros to depth $2m$ as above.
Before making any equivariant choice, take the rational bound
\[
 \text{error}\le R^{-1}\le T^{-1},\qquad
 \text{height}\le uR^{a_1}\le uT^{c_{\rm rect}}.
\]
The radius is $\le S^3$ and the coupling tolerance $\ge S^{-20}$.
Add the rectangles on the same input by Lemma~\ref{res:skeradd}.
Disjoint supports bound
their sum by one. Thus
\[
 \sum_{j=1}^{2m}p_j T^{c_{\rm rect}}+S^{30}
 \le 2mj_0m^{40c_{\rm rect}}+S^{30}\le mw=M_1,\qquad
 2m/T+1/S\le m^{-38},
\]
using $w=j_0m^{40\kappa+2}$ and $S^\kappa\le\beta_*$.
\end{proof}

\section{Evaluation on a digit plane}\label{split:digitplane}
We first prove the centered interpolation formula
\eqref{centerinterp} for a reproducing family. Applying it to the
systems of Section~\ref{sec:onespec} yields the weights
\eqref{eq:dirweight}.

\subsection{Two evaluations with equal digit data}\label{sec:equaldigits}\label{part:248}
Prescribe the same digit function on $k$ distinct lines in a plane
over $\mathbb F_p$. The rank-two interpolation formula
\eqref{centerinterp} determines the directions and weights of the
two components of the interpolated flag. Section~\ref{sec:sharpinterval}
uses these evaluations to construct the interval approximation.

Let $p$ be the test prime, $E_1,E_2$ a uniform pair, and write
$D_t(a)=Z_p(a,E_1+tE_2)$, $D_\infty(a)=Z_p(a,E_2)$.
Use the same nonnegative bounded measurable function $f(y)$ on
the lines at $v\in N$, with $k=|N|\ge3$ distinct finite nodes.

At $1<y<p$ put $\omega=f(y)/y$, and let $\Delta$ be the gap
of \eqref{score} with every weight $\omega$.
\begin{lemma}[Stabilization of the maximizing direction]
For\label{res:skerdirection} each $y$ with $\Delta>0$ and $s\in\mathbb P^1(\mathbb F_p)$, the positive
maximizer at $q=p^r$ takes a constant value $\sigma(s)$ at $s$
for all sufficiently large $r$. This value is measurable in $y$
on $\{\Delta>0\}$.
\end{lemma}
\begin{proof}

Fix $y$ with $\Delta>0$. Write $A_v(q)=2\lfloor q\omega/2\rfloor$
and let $F_q=g_q/f_q$ maximize \eqref{score}. For $v\in N$,
\[
 0\le A_v(pq)-pA_v(q)\le 2(p-1),\qquad
 g_q^p-vf_q^p=(g_q-vf_q)^p.
\]
The coprime pair $(f_q^p,g_q^p)$ has degree $p\deg F_q$.
Since $A\mapsto 2\min(A,m)-A$ is $1$-Lipschitz, for all
sufficiently large $q=p^r$ we have
\[
 R_{A(pq)}(F_q^p)
 \ge pR_{A(q)}(F_q)-2(p-1)k
 \ge pq\Delta/2-2(p-1)k>0.
\]
The determinant inequality in the proof of
Lemma~\ref{randompoints} holds over $\overline{\mathbb F}_p$
and allows at most one map of positive score. Thus
$F_{pq}=F_q^p$.

Coefficient Frobenius preserves the score,
so after normalizing one nonzero coefficient to one we have
$f_q,g_q\in\mathbb F_p[X]$. Hence for every rational $s$,
\[
 F_{pq}(s)=F_q(s)^p=F_q(s)
 \quad\text{in }\mathbb P^1(\mathbb F_p).
\]
The threshold may depend on $y$. At each stage the positive
direction, extended by a fixed direction when the maximum is
zero, depends only on the measurable integer tuple $A(q)$.
Its eventual value on $\{\Delta>0\}$ is therefore measurable.
\end{proof}

We state the rule proved in Proposition~\ref{res:skerplane}
after the abstract interpolation argument. Since
$0\le\Delta\le kf/y$ by \eqref{score}, the evaluation at $s$
has nonnegative weights, a common weight $a$ in two independent
directions and an extra weight $b$ in direction $\sigma(s)$, where
\begin{equation}\label{eq:dirweight}
 a=(kf-y\Delta)/2,\qquad b=y\Delta .
\end{equation}
When $b=0$ the choice of direction is immaterial.
In particular
if $\sigma(s)$ takes only two values $t,t'$ on $\{b>0\}$, the
answer is the sum of the two digit flags on these directions
with functions $a+b\one_{\sigma(s)=t}$ and
$a+b\one_{\sigma(s)=t'}$.

The common part may use any basis
of the plane.
Different measurable pieces in $y$ combine by
orthogonality, and the squared norm of a single digit is
$\int_1^p f^2\dd y/y$.

\subsection{Interpolation of a reproducing family}
Write $\mathcal I_N(z;s)$ for evaluation, with saturated
evaluation at a node as in Section~\ref{sec:node}.
We first prove the following centered interpolation formula.
For projective nodes use \eqref{score} with $f,g$ homogenized
to degree $D$. For $v=[a:b]$ take
\[
 m_v=\min\{A_v,\ord_v(ag-bf)\}.
\]
Use $[1:X]$ on the affine line and $[t:1]$ with $t=1/X$
near $[0:1]$. At this last node the contact order is
$\ord_{t=0}(t^Df(1/t))$. For distinct primitive pairs
$(f,g),(f',g')$ the determinant $fg'-f'g$ is a nonzero form
of degree $D+D'$. In a basis beginning with the target vector
the second entries vanish to orders at least $m_v,m'_v$, so
\[
 D+D'\ge\sum_v\min(m_v,m'_v)
 \ge\sum_v(m_v+m'_v-A_v),\qquad R_A(F)+R_A(F')\le0 .
\]
The maximum is again nonnegative. Indeed, in degree
$h=\tfrac12\sum_v A_v$ the
homogeneous conditions $\ord_v(ag-bf)\ge A_v$ impose at most
$2h$ linear conditions over $\mathbb F_p$ on $2h+2$ coefficients.
Removing the common factor of degree $j$ loses at most $j$ in
$\sum_v m_v$. The same Frobenius comparison as for \eqref{score}
proves convergence of the normalized maxima.
\begingroup
\edef\insertnumber{\thetheorem a}
\renewcommand{\thetheorem}{\insertnumber}
\renewcommand{\theHtheorem}{jcenter}
\begin{proposition}[Interpolation for a reproducing family]
In\label{res:jcenter} the normalized model take a family $L_t$,
$t\in\mathbb P^1(\mathbb F_p)$,
with
\[
 L_t\boxplus L_{t'}=0\quad(t\ne t'),\qquad
 \mathcal I_{\{0,1,\infty\}}(L;t)=L_t .
\]

Let $N\subseteq\mathbb P^1(\mathbb F_p)$ and let $z_v$, $v\in N$,
be flags of finite second moment.
Suppose each step $U$ of each $z_v$ satisfies
$[\one_U,L_i]+[\one_U,L_j]=0$ for distinct
$i,j\in\{0,1,\infty\}$, where $\one_U$ is the unit step on $U$.
Then for node weights $\omega_v\ge0$ and
$s\in\mathbb P^1(\mathbb F_p)$,
\begin{equation}\label{centerinterp}
 \mathcal I_N((\omega_v L_v\boxplus z_v)_v;s)
 =\Delta(N,\omega)L_{\sigma(s)}\boxplus\mathcal I_N(z;s).
\end{equation}
Here $\sigma(s)$ is the eventual value at $s$ of the maximizing
maps when $\Delta>0$. If $\Delta=0$ the directional term is zero.
Reproduction is required at every rational evaluation point.
\end{proposition}
\addtocounter{theorem}{-1}
\endgroup
We prove Proposition~\ref{res:jcenter} first for atomless families.
The final approximation preserves both opposition and reproduction.

\paragraph{The rank-two calculation behind \eqref{centerinterp}.}
We give the reduction to the action on a half-integral grading.
In this paragraph $K$ is the algebraically closed coefficient
field of characteristic $p$. A grading has projections $\pi_i$,
$i\in\Z$, with weight $i+1/2$ on the $i$th summand and finite
second moment. Write $T_0$ for its filtration. The action we construct below is a representation $\rho$ of
$\mathrm{SL}_2(K)$ on the model, with
\[
 \rho\begin{pmatrix}t^{-1}&0\\0&t\end{pmatrix}\pi_i
       =t^{-2i-1}\pi_i,\qquad
 T_s=\rho\begin{pmatrix}1&0\\s&1\end{pmatrix}T_0 .
\]
At infinity use the Weyl element.

The lower unipotent of
parameter $u$ acts by $\sum_{l\ge0}u^l U_l$ with $U_l$
lowering the index by $l$. The upper unipotent uses $V_l$
raising it by $l$. The formulas are interpreted on the graded
blocks. Call a step stable if it is preserved by the projections
and all these coefficients. We first work with finitely many
indices and data $z_v$ with stable steps of bounded integral
weights.

Let $A_v=2n_v$, $B=\sum n_v$, and work first at finite nodes.
Consider the polynomial module
\[
 \mathcal L=\{(x,y)\in K[X]^2:
       (X-v)^{2n_v}\mid y-vx\text{ for every }v\in N\}.
\]
For the standard vectors $e_1,e_2$, the columns
$(1,u)$ and $D^2e_2$ form a basis, where
$D=\prod_v(X-v)^{n_v}$ and $u\equiv v\bmod (X-v)^{2n_v}$
at every node, by the Chinese remainder theorem.
Indeed $y-ux$ is divisible by $D^2$.
The determinant ideal is therefore $(D^2)$.
When the leading coefficient vectors of two basis columns
are dependent, subtract a scalar times a monomial multiple
of the shorter column from the longer to cancel its leading
term. This preserves the basis and decreases the sum of
degrees, so the process stops.

Scale to determinant $D^2$. Independence of the two leading
vectors shows that the degrees sum to $\deg D^2=2B$.
Thus for the resulting columns $u_1,u_2$ in increasing
order of degree and some integer $0\le G\le B$ we have
\[
 \deg(h_1u_1+h_2u_2)
 =\max(\deg h_1+B-G,\deg h_2+B+G).
\]

For a coprime pair $(f,g)$ of degree $d$ the shortest multiple
in $\mathcal L$ has degree
\[
 d+\sum_v(2n_v-m_v)=B-R_A(g/f)/2.
\]
Consequently the primitive direction of the first column
has score $2G$, and every other direction has score at most
$-2G$ since it needs a nonzero second coefficient.
This also gives the optimum after scalar extension, as a
reduced basis over $\mathbb F_p$ remains reduced over $K$.

Choose a point outside the nodes and the evaluation point
and move it to infinity by a change of variable over $K$.
This gives finite source coordinates $b_v$ and $x$ for the
nodes and evaluation point.
Keep their target lines fixed.

The substitution on homogeneous polynomials of each degree
is invertible.
It preserves the Taylor conditions since the
new local parameter is the old one times a unit and the
allowed coefficient spaces increase with the order.

It also preserves saturation, since it carries products of linear
forms to products of linear forms and commutes with multiplication.
Thus the evaluation images correspond even at nodes.
In this chart put $D=\prod_v(X-b_v)^{n_v}$.
For a target vector $\ell_v$ the local condition on a
column $u$ is now $(X-b_v)^{2n_v}\mid\det(\ell_v,u)$.
Choose $h_v\in\mathrm{SL}_2(K)$ with first column $\ell_v$.
The local module at $b_v$ has basis
$h_ve_1,(X-b_v)^{2n_v}h_ve_2$, and elsewhere it is full.
Thus the global module is free of rank two over the principal
ideal domain $K[X]$, with determinant ideal $(D^2)$, also
when a target is vertical. The same column reduction applies.

The source substitution preserves the degree and all orders
of contact of primitive homogeneous pairs, and acts bijectively
on them. If the maximum over $K$ is positive, its unique map
descends by coefficient Frobenius in the original coordinates.
If it is zero, nonnegativity over $\mathbb F_p$ gives equality
of the two maxima as well.

Divide the two columns by $D$ to obtain a rational matrix
of determinant one.
At $b_v$ its lattice in a determinant-one
basis starting with the target vector for $v$ has exponents
$-n_v,n_v$.
At infinity its columns
have growth orders $-G,G$ with independent leading vectors.

Thus the diagonal action gives the local weights
$2n_v(i+1/2)$ and the output weights $2G(i+1/2)$.
Here is the change of basis argument.
For an integral flag
$z$ the local condition on rational sections is membership in
\[
 \mathcal L_v(z)=\sum_a t^{-a}z_a[[t]],\qquad t=X-b_v,
\]
using its integral jumps.
Choose integral radii $R_v$ bounding the absolute weights at
each node, and put $R_\Sigma=\sum_v R_v$. At integral level
$c$ the numerator space is $V_{R_\Sigma+1-c}$, interpreted
as zero for nonpositive index. Write the section as
$F/\prod_v(X-b_v)^{R_v}$ with $\deg F\le R_\Sigma-c$.
The coefficients of orders
$j=-R_v,\ldots,R_v-1$ must belong to $z_{-j}$ at $b_v$,
lower coefficients vanish and higher ones are unrestricted.

This is exactly the Taylor condition, since the other factors
are units.
Conversely a rational section with these conditions,
no other finite poles and order at least $c$ at infinity
has such a numerator, by clearing the indicated poles.

Thus the series notation only requires finite coefficient
spaces.
In multiplying by a matrix of pole order $l$, a test
through order $j$ needs the input only through order $j+l$.
After clearing the scalar denominators these tests and the
condition at infinity are inverse images under maps on finite
lists of coefficients.

The action on finitely many grades extends to rational functions
and integral local changes of basis.
To see this, on a chart
with a unit pivot use elementary triangular elimination and
the diagonal torus.
All expressions there are polynomials in
the entries and the inverse pivot.

The identities on overlaps hold over $K$, hence as rational
identities. Indeed, after clearing denominators each coefficient
takes values in the finite-dimensional span of the finitely many
operator products appearing in the expansion. Taking coordinates
in this span reduces the assertion to polynomial identities over
the infinite field $K$. This also applies to multiplication of
matrices on the corresponding product charts. The charts cover
determinant-one matrices over a local ring, since at least one
entry is a unit.
For a stable step each triangular coefficient and
each projection preserves the step, so the integral group
preserves $\mathcal L_v(z_v)$ in both directions.

Write $g$ for the matrix of the two columns divided by $D$,
and $k_i=2i+1$. Locally at $b_v$ it has the form
\[
g=h_v\operatorname{diag}(t^{-n_v},t^{n_v})c_v(t),
 \qquad c_v(t)\in\mathrm{SL}_2(K[[t]]),
\]
where the first column of the constant $h_v$ is the target
direction.
Indeed in the $h_v$ basis the first row has order at least
$-n_v$ and the second at least $n_v$. Removing the diagonal
factor gives an integral matrix of determinant one.
On grade $i$ the diagonal acts by $t^{-n_vk_i}$.
Since the projections preserve every old step,
\[
 \mathcal L_v(z_v)=
 \bigoplus_i\sum_a t^{-a}\big((z_v)_a\cap E_i\big)[[t]] .
\]
The factor $\rho(c_v)$ preserves this lattice in both
directions and $\rho(h_v)$ fixes each old step as a subspace.
Thus the image on grade $i$ has coefficients in
$(z_v)_a\cap\rho(h_v)E_i$ at order $-a-n_vk_i$.
By \eqref{eq:rankadd} this is precisely the lattice for
$z_v\boxplus A_vT_v$.

Away from the nodes both $g$ and its inverse are integral.
At infinity, with $t=1/X$, we have instead
$g=b_\infty(t)\operatorname{diag}(t^G,t^{-G})$ with integral
invertible first factor, by independence of the leading
columns.

Write $\mathcal S(c),\mathcal S'(c)$ for the old
and new spaces of rational sections at level $c$.
Then
\begin{equation}\label{eq:frameshift}
 \mathcal S'(a)=\rho(g)\left(\bigoplus_i
                  \pi_i\mathcal S(a-Gk_i)\right).
\end{equation}
Indeed the factor $\rho(b_\infty)$ preserves $t^a V[[t]]$
in both directions.
The remaining diagonal factor multiplies
grade $i$ by $t^{Gk_i}$, giving the stated order at infinity.
For the reverse inclusion apply $\rho(g)^{-1}$ and then
$\pi_i$ to a new section.

The finite conditions are now
the old ones because all old steps split under the projections.
Each projected section has order at least $a-Gk_i$ at infinity.
This also covers levels with zero section space.

We explain the specialization at a pole of $g$ using
only polynomial operations on finitely many coefficients.
In the chosen affine chart complete the primitive first
direction $(f,g_1)$ to a polynomial matrix $g_0$ of determinant
one by B\'ezout.

The matrix $g^{-1}g_0$ is upper triangular
over $K(X)$.
Both $\rho(g_0)$ and its inverse have polynomial
entries in the endomorphisms of the graded space.
Indeed
Euclidean elimination factors $g_0$ into elementary polynomial
matrices and a constant diagonal matrix, and the divided
power expansions are finite.

Let $B_i(c)$ be the saturation on grade $i$ of the numerator
space for $\pi_i\mathcal S(c)$. These are the grade summands of
the old saturated step. Indeed the projections commute with
all scalar multiplications, so the splitting holds before
division, after division by any common denominator, and on
taking the directed join. The same commutation shows that
each divided power preserves the old saturated step since it
preserves every Taylor condition.

Consequently for $l\ge0$
\[
 V_l B_i(a-Gk_i)\ \subseteq\
 B_{i+l}(a-Gk_i)\ \subseteq\ B_{i+l}(a-Gk_{i+l}).
\]
Here $V_l$ is the raising operator. Thus at a finite point
$x$ outside the nodes and poles, the action of
$g^{-1}g_0$ preserves the direct sum of the indicated
evaluated steps in both directions. Evaluating \eqref{eq:frameshift} there and using
\eqref{eq:satfibre} gives the following new step, since
the scalar denominators are units at $x$ and $g_0=g(g^{-1}g_0)$,
\[
 \rho(g_0(x))\left(\bigoplus_i B_i(a-Gk_i)(x)\right).
\]

For specialization at all finite points write $H=\rho(g_0)$
and $J=H^{-1}$, of polynomial degrees at most $d_H,d_J$.
For a saturated step $C$ put
\[
 C'_e=\{F:\deg F<e,\ JF\in C_{e+d_J}\}.
\]
Here and below we use the affine chart to write a homogeneous
form by its dehomogenization. Padding by zero coefficients is
multiplication by a power of the linear form at infinity,
so it preserves and reflects membership. For a linear form
$L$ we have $J(LF)=L(JF)$, whence
$LF\in C'_{e+1}$ if and only if $F\in C'_e$.
Thus $C'$ is saturated. Moreover
\[
 JC'_e\subset C_{e+d_J},\qquad HC_e\subset C'_{e+d_H},
\]
the second inclusion following from $JH=1$ and padding.
Evaluating and taking increasing joins gives
$C'(x)=H(x)C(x)$ at every finite $x$.

Apply this construction to the direct
sum in the display.
Its fibres and those of the new step agree off a finite set.
Call the two saturated steps $B,C$ and their common rank $r_0$.
Lemma~\ref{res:sitgeneric} gives, for every $x$,
\[
 r_0\ge r(B(x)\cap C(x))\ge
 \lim_{u\ {\rm cofinite}}r(B(u)\cap C(u))=r_0.
\]
Strictness of rank gives equality of the fibres, without
any finite generation hypothesis.

In particular at a node we specialize $g_0$, whose first
column is nonzero there by coprimality. To identify the result,
write $Z$ for the old flag evaluated at $x$. Its steps are
stable, so $\rho(g_0(x))Z_c=Z_c$ for every $c$. The degree
$i$ space of the translated grading is $\rho(g_0(x))E_i$.
The displayed sum at level $a$ is therefore
\[
 \sum_i\bigl(Z_{a-Gk_i}\cap\rho(g_0(x))E_i\bigr)
       =\bigl(Z\boxplus 2G T_{F(x)}\bigr)_a
\]
by \eqref{eq:rankadd}, where $F$ denotes the primitive
direction in this chart. Indeed an upper triangular change
of the completing column preserves $T_0$, so the translated
filtration depends only on the first line.

Hence for any maximizing $F$ one obtains
\[
 \mathcal I_N((A_v T_v\boxplus z_v)_v;s)
 =R_A(F)T_{F(s)}\boxplus\mathcal I_N(z;s).
\]
If a maximizer differs from the first direction then $G=0$,
so both choices give the same flag.

\paragraph{Real weights and unbounded gradings.}
For $q=p^e$ use the even weights of \eqref{score} and round
$qz_v$ to bounded integral flags.
First truncate the tails to
norm error at most one, then round with step one.
This contributes
at most $1+\sqrt m$ per datum for total mass $m$ and preserves
stability.

At prime-field nodes and evaluation point, Frobenius
gives $\mathcal I_N(qx;s)=q\mathcal I_N(x;s)$.
The proof at nodes, following the doubling construction
below, uses only \eqref{eq:frobinterp}, \eqref{eq:satfibre}
and constancy of saturated fibre rank. At each node
$0\le q\omega_v-A_v<2$ and $\|T_v\|=\|T_0\|$.
On division by
$q$, the combined error from both interpolations is at most
\[
 \frac{|N|}{q}\big(2\|T_0\|+2(1+\sqrt m)\big)
\]
by changing one node at a time using Lemma~\ref{lem:evlip}
and the contraction of saturated evaluation described below.
For unequal weights the estimate
\[
 0\le A_v(pq)-pA_v(q)\le2(p-1)
\]
holds separately at every node. If $\Delta>0$, the argument
preceding \eqref{eq:dirweight} makes $F_q(s)$ eventually constant.
If $\Delta=0$, the direction term tends to zero in norm. This proves
\eqref{centerinterp} for bounded grading and arbitrary stable data.

\paragraph{Removing the bound on the grading.}
Let $m_i=r(E_i)$, so that $\sum_i (i+1/2)^2m_i<\infty$.
For a positive integer $b$, set
\[
 O_b=\bigvee_{g\in\mathrm{SL}_2(K)}\rho(g)G_{\ge b}.
\]
The Weyl element takes $E_i$ onto $E_{-i-1}$ and hence
$G_{\ge b}$ onto $G_{<-b}$. The remaining translates of
$G_{\ge b}$ have the form $U(x)G_{\ge b}$.

Indeed the upper triangular
subgroup preserves that tail and the projective line indexes
its left translates, allowing repetitions.
In a middle grade $k$
the projections of all these translates are contained in
$\bigvee_{i\ge b} U_{i-k}E_i$. Indeed on $E_i$ the $k$th
component of $U(x)$ is $x^{i-k}U_{i-k}$. The estimate is
independent of the number of translates. There are $2b$ middle
grades $-b\le k<b$, so
\[
\begin{aligned}
 r(O_b)&\le\sum_{i<-b}m_i+(2b+1)\sum_{i\ge b}m_i\\
 &\le\frac{2b+2}{(b+1/2)^2}\sum_i(i+1/2)^2m_i\longrightarrow0 .
 \end{aligned}
\]
Invariance under the torus gives stability under all projections.
For an individual projection first isolate the desired character
on a finite interval of indices by linear combinations of torus
elements.
The characters there are linearly independent since
$K$ is infinite.

For a linear combination $P_n$ agreeing with $\pi_i$ on
$-n\le j<n$, the rank of $P_n-\pi_i$ is at most
$\sum_{j<-n}m_j+\sum_{j\ge n}m_j$. Since $P_n O_b\subset O_b$,
the rank of $\pi_iO_b$ modulo $O_b$ is bounded by this same
quantity for every sufficiently large $n$, and hence is zero.
For example $\pi_{i-l}U(1)\pi_i=U_l\pi_i$ preserves $O_b$.
Summing over a finite interval and then letting its endpoints
tend to $-\infty,+\infty$ proves stability under $U_l$,
since the omitted domain has rank tending to zero.
The same argument applies to $V_l$.
On the
quotient the grading is bounded, stable steps remain stable
and the directional flags are precisely the images of the old
ones, by equivariance.

We give details of passage to this quotient since a projection
need not preserve intersections.
Denote its map on flags by $J_b$
and put $\epsilon_b=r(O_b)$.
For any fixed subspace of $h$
coordinates its rank changes by at most $h\epsilon_b$.

Put $J=J_b$ and $\kappa(A)=r(A\cap O_b^{\oplus h})$ on $h$
coordinates. Since $r(JA)=r(A)-\kappa(A)$ and $J$ preserves sums,
\[
 \begin{aligned}
 0&\le r(JA\cap JB)-r(J(A\cap B))\\
  &=\kappa(A+B)-\kappa(A)-\kappa(B)+\kappa(A\cap B)
    \le h\epsilon_b .
 \end{aligned}
\]
Consequently for any fixed finite flags the distances of the
images tend to the original distances, and the image of the sum
differs from the sum of the images by a distance tending to zero
by \eqref{eq:rankadd}.

Keep the quotient rank unnormalized. For arbitrary flags use
\[
 r(JA,JB)=r(A,B)-\kappa(A+B)+\kappa(B)\le r(A,B).
\]
Integrating this inequality in both orders as in
Section~\ref{part:54} gives $d(JP,JQ)\le d(P,Q)$.
Clipping and rounding now prove the same assertions for each
fixed pair of flags.

For fixed integral interpolation data consider one numerator
space inside $h$ coefficient coordinates. Its image lies in
the numerator space for the quotient data. To bound the
difference write all Taylor conditions as one scalar map
$T$ into $l$ coefficient coordinates with $TF\in W$, where
$W$ is the product of the prescribed steps. Write $T'$ for
the same matrix on the quotient. Then
\[
 \begin{aligned}
 r\big((T')^{-1}(JW)\big)-r\big(J(T^{-1}W)\big)
 &\le (h+l)\epsilon_b .
 \end{aligned}
\]
Indeed the graph of $T$ projects onto that of $T'$.
Intersect the graph with the product of the full domain
and $W$, apply the preceding intersection bound, then project
to the domain. A linear image of nested spaces cannot increase
their rank difference. This also applies to evaluation.

Let $B$ and $B'$ be corresponding saturated steps before and
after taking the quotient, and let $s_0$ lie off the nodes.
By \eqref{eq:satfibre},
$r(B'(s_0))-r(JB(s_0))=o(1)$ for each fixed step.
At any point $s$ we have $JB(s)\subseteq B'(s)$, since projection
commutes with the scalar polynomial identities defining
saturation and with increasing joins. By the constancy of the
fibre ranks in Section~\ref{sec:node},
\[
 0\le r(B'(s))-r(JB(s))
 \le r(B'(s_0))-r(JB(s_0))+\epsilon_b .
\]
Thus the discrepancy tends to zero also at a node.
There are only finitely many levels for fixed bounded integral
data, so the corresponding distance tends to zero.
For real inputs choose bounded integral flags $u_v$ and a
common $q=p^f$ with $\sum_v d(z_v,q^{-1}u_v)\le\eta$.
By contraction in both models, and Frobenius covariance at
the rational nodes and evaluation point,
\[
 \begin{aligned}
 d\big(J\mathcal I_N(z;s),\mathcal I_N(Jz;s)\big)
 &\le 2\eta+q^{-1}
 d\big(J\mathcal I_N(u;s),\mathcal I_N(Ju;s)\big).
 \end{aligned}
\]
Let $b\to\infty$ at fixed $u,q$, then $\eta\downarrow0$.
This proves
\[
 d\big(J_b\mathcal I_N(z;s),\mathcal I_N(J_bz;s)\big)\to0 .
\]
To see that the same quotient works throughout, put
$X_v=\omega_v T_v\boxplus z_v$, $D=\Delta T_{\sigma(s)}$
(with $D=0$ if $\Delta=0$), and $H=\mathcal I_N(z;s)$.
For any $\eta>0$ take $b$ so large that the last distance is
at most $\eta$ for both $X$ and $z$, and
\[
 d(J_b(A\boxplus B),J_bA\boxplus J_bB)\le\eta
\]
for $(A,B)=(D,H)$ and every $(\omega_v T_v,z_v)$.
By contraction and the bounded formula in the quotient,
\[
 d\big(J_b\mathcal I_N(X;s),J_b(D\boxplus H)\big)
 \le (|N|+3)\eta .
\]
Let $b\to\infty$ and then $\eta\downarrow0$.

\subsection{From three-point reproduction to the action}
To complete the proof of Proposition~\ref{res:jcenter}, we derive
the triangular actions from three-point reproduction and then
remove the assumption on atoms.
Assume first that the weight distributions of $L_s$ have no
atoms for $s\in\mathbb P^1(\mathbb F_p)$. Put $Q=p^j$.
The opposite pair $L_0,L_\infty$ gives a grading with
\[
 G_{\ge i}=(L_0)_{i/Q},\qquad
 G_{<i}=(L_\infty)_{-i/Q},\qquad P_i=(L_1)_{i/Q}.
\]
For any two distinct directions $s,t$, opposition and
atomlessness give complementary steps $(L_s)_u,(L_t)_{-u}$.
In particular $P_i$ is complementary both to $G_{<i}$ and
to $G_{\ge-i}$. Write $\pi_i$ for the projection onto
$G_{\ge i}\cap G_{<i+1}$ along $G_{<i}+G_{\ge i+1}$.
Indeed, the projections onto $G_{\ge i}$ along $G_{<i}$
have pairwise products equal to the projection with the larger
index. Their successive differences are the $\pi_i$, and
the sum over $-N\le i<N$ tends to the identity in rank.

\paragraph{Divided differences from the loss of rank.}
\begin{lemma}[Binomial operators on the third flag]
For\label{res:skerbinomial} the atomless reproducing family above, $Q=p^j$, $h=1/Q$,
every integer $a\ge0$ and every real $\beta$, one has
\begin{equation}\label{eq:bintransfer}
 D_a (L_1)_\beta\subseteq (L_1)_{\beta-ah},\qquad
 D_a=\sum_i\binom{-i-1}{a}\pi_i .
\end{equation}
\end{lemma}
\begin{proof}
Generalized binomial coefficients mean coefficients of formal
power series over the integers mapped to $K$.

Let $\Lambda=p^{j+m}$ and $q=p^m$.
Round the weights of
$\Lambda L_0,\Lambda L_1,1+\Lambda L_\infty$ down to integers
and clip them to $[-R,R]$, obtaining $A,C,B$ respectively.
Here $1+$ is scalar translation.

Choose $J$ with $p^J>a$.
For each $m$ we may take $R$ an arbitrarily large multiple of
$q p^J$, large enough that every clipping error in distance
is at most one.
By opposition and atomlessness, $A$ and $B$
have exactly opposite integer weights on the common grading.

Indeed $\lfloor1-x\rfloor=-\lfloor x\rfloor$ off the integers.
Write $Y$ for the interpolation of $A,B,C$ at $0,\infty,1$.
At mass one each rounding changes the flag by distance at most one.
Including clipping and the translation at infinity, the three
distances from the scaled inputs are at most $2,3,2$,
respectively. By reproduction, Frobenius scaling and contraction,
\[
 d(Y(1),\Lambda L_1)\le7,\qquad
 d(C,Y(1))\le9 .
\]
All saturated fibres have the same weight law. Hence
\[
 \big|\|C\|^2-\|Y\|^2\big|
 \le9(\|C\|+\|Y(1)\|)=O(\Lambda+1),
\]
uniformly in the clipping radius.

For $d\ge1$ let $V(d,l)$ be the space of values $F(1)$ of
polynomials of degree $<2R+d$ with coefficients $f_k$ satisfying
\[
 f_k\in A_{R-k}\cap B_{k-R-d+1},\qquad
 [T^i]F(1+T)\in C_{l-i}\quad(i\ge0).
\]
Set $\epsilon(s,d)=r(C_{R-s})-r(V(d,R-s))\ge0$. We claim
\begin{equation}\label{eq:triangloss}
 \sum_{\substack{s\ge0,\ d\ge1\\s+d\le4R}}\epsilon(s,d)
       =\tfrac12(\|C\|^2-\|Y\|^2).
\end{equation}
In fact let $V_e$ be the original section space of degree $<e$.
It vanishes for $e\le2R$ since the two endpoint requirements
are then incompatible in every grade.
For $e=2R+t$ filter
by divisibility by $(X-1)^s$.

Write $F=(X-1)^s F_s$. At $0$ and $\infty$ the corresponding
homogeneous linear form is a unit. In either local parameter
multiplication by its $s$th power and by the inverse series
are triangular on the jets, preserving the successive step
conditions. At $1$ the new conditions start at $R-s$.
Thus the map $F\mapsto F_s(1)$ on the $s$th filtered
space has image $V(t-s,R-s)$ and kernel the next filtered
space. The term with $s=t$ vanishes by the two endpoint
conditions in degree $<2R$.
Thus
\[
 \sum_{s<t}\epsilon(s,t-s)
 =\sum_{i=0}^{2R+t-1}r(C_{3R-i})-r(V_{2R+t}).
\]
The first $2R$ summands are zero. The weights of $Y$ are at
least $-3R$ by the radius bound and at most $R$ since
\[
 0=r(V_{2R})=\mathbb E(Y-R)_+ .
\]
Indeed, by \eqref{eq:satfibre}, with $V_0=0$,
\[
 r(V_e)=\sum_{j=1}^e r(Y_{3R-j+1})
       =\mathbb E(Y-3R+e)_+,
\]
where in the expectation $Y$ denotes the integral weight.
For either integer weight $x$ of $C$ or $Y$,
\[
 \sum_{t=1}^{4R}(x-R+t)_+
 =\frac{(x+3R)(x+3R+1)}2 .
\]
The sum of the ranks of the $C$ steps for a fixed $t$ is
$\mathbb E(C-R+t)_+$. Summing the difference over $t$ therefore
gives \eqref{eq:triangloss}, since the means of $C$ and $Y$
agree by cancellation of the two endpoint means.

Fix $N\ge1$ and $0<\theta<h$. Put $W=\lceil\theta\Lambda\rceil-1$
and $F_0=\lfloor\Lambda\beta\rfloor$. Thus $W\sim\theta\Lambda$
and $W/\Lambda<\theta$ even at an integral endpoint. Choose
the multiple $R$ above to exceed both $q(N+2)$ and
$|F_0|+2W+qa+1$. For $m$ large the rectangle
$s=R-F_0+b$, $0\le b<W$, $1\le d\le W$ lies in the triangle
in \eqref{eq:triangloss}. Some pair thus satisfies
\[
 r(C_l)-r(V(d,l))\ll(\Lambda+1)/W^2,\qquad l=F_0-b .
\]

As $b+1\le W$, we have
\[
 -R< l-qa\le l<R,\qquad
 \beta-ah-\theta<\frac{l-qa}{\Lambda}
                 \le\frac l\Lambda\le\beta.
\]
At these interior integral levels clipping and rounding
therefore give $(L_1)_\beta\subseteq C_l$ and
$C_{l-qa}\subseteq (L_1)_{\beta-ah-\theta}$.

It remains to compare the $qa$th coefficient at $1$ with
$D_a F(1)$.
In the $i$th coarse grade, $-N\le i<N$, all coefficients
with
\[
 R-q(i+1)\le k<R-qi
\]
satisfy $\binom{k}{qa}=\binom{-i-1}{a}$ in $K$.
Indeed
$(1+T)^q=1+T^q$ gives the coefficient
$\binom{\lfloor k/q\rfloor}{a}$, and adding $R/q$ to the
upper index does not change it since $p^J\mid R/q$ and
$a<p^J$.

Below the displayed interval $R-k\ge q(i+1)$, so
$f_k\in A_{q(i+1)}\subseteq G_{\ge i+1}$ and $\pi_i f_k=0$.
Above it,
\[
 k\ge R-qi\quad\Longrightarrow\quad k-R-d+1\ge-qi-d+1>-R .
\]
Thus $B_{k-R-d+1}$ and translation by one confine $\pi_i f_k$
to the bottom strip of width $d/\Lambda<\theta$ in that grade.
Hence
\[
 \pi_i f_k\in (L_0)_{ih}\cap (L_\infty)_{-ih-d/\Lambda}.
\]
Both fine steps here are preserved by the coarse projection,
since the cuts of the opposite pair refine the coarse
decomposition. Their intersection is supported on
$[ih,ih+d/\Lambda]$, strictly below $ih+\theta$.

Thus the rank of the space containing
all differences $D_a F(1)-[T^{qa}]F(1+T)$ is at most
\[
 E(N,\theta)=r(G_{\ge N})+r(G_{<-N})+
 \sum_{-N\le i<N}\big(r((L_0)_{ih})-r((L_0)_{ih+\theta})\big).
\]
The coefficient belongs to $C_{l-qa}$. Thus $D_a V(d,l)$
is contained in the sum of this step and the error space of
rank at most $E(N,\theta)$. Also
\[
 r\big(D_a(L_1)_\beta,D_a V(d,l)\big)
 \le r\big((L_1)_\beta,V(d,l)\big)\le r(C_l)-r(V(d,l)).
\]
The triangle inequality for directed ranks now gives
\[
 r\big(D_a(L_1)_\beta,(L_1)_{\beta-ah-\theta}\big)
 \le E(N,\theta)+O((\Lambda+1)/W^2).
\]
First send $m$ to infinity. Next decrease $\theta$ to zero
at fixed $N$, using atomlessness for the finite sum and left
continuity for the target step. Finally let $N$ increase.
Strictness of rank gives \eqref{eq:bintransfer}.
\end{proof}

Taking $\beta=b/Q$ in Lemma~\ref{res:skerbinomial} gives
\[
 \left(\sum_i\binom{-i-1}{a}\pi_i\right)P_b\subseteq P_{b-a}
 \qquad(a\ge0,\ b\in\Z).
\]
The sum denotes the diagonal operator. The same inclusion holds
with coefficients $\binom{-i}a$ and $\binom{i+1}a$ by expanding
$(1+X)^{-i}=(1+X)(1+X)^{-i-1}$ and substituting
$-X/(1+X)$ into $(1+X)^{-i-1}$. The coefficient at $a$ uses
only orders at most $a$.

\paragraph{Construction of the two triangular groups.}
Write $E_i=\pi_i V$ for a graded summand in the ambient space
$V$ and $G_{\le i}=G_{<i+1}$. There is a unique graph map
\[
 A_i:E_i\longrightarrow P_i\cap G_{\le i},\qquad
 \pi_i A_i=1 .
\]
Indeed $P_i$ is complementary to $G_{<i}$, so project along
$G_{<i}$. Define $U_l$ on $E_i$ by $\pi_{i-l}A_i$, $l\ge0$.
\begin{lemma}[Divided powers of the triangular action]
For\label{res:skerdivided} the grading and graph maps above,
$U_bU_a=\binom{a+b}aU_{a+b}$ for all $a,b\ge0$.
The family $U(x)=\sum_{l\ge0}x^lU_l$ and the family $V(x)$
obtained by reversing the grading are additive actions with
$U(1)G_{\ge i}=V(1)G_{<-i}=P_i$.
\end{lemma}
\begin{proof}
By Lemma~\ref{res:skerbinomial} and its coefficient variants we have
\[
 \sum_k\binom{i-k}{a}\pi_k A_i=A_{i-a}U_a|_{E_i}.
\]
The left side lies in $P_{i-a}$ by multiplying the generating
series for $\binom{-k}{b}$ by $(1+X)^i$ and taking degree $a$.

It is supported in $G_{\le i-a}$ since
$\binom{i-k}{a}=0$ for $0\le i-k<a$. Its top component is
$U_a|_{E_i}$, proving the identity by uniqueness. At $k=i-a-b$
we obtain
\[
 U_bU_a=\binom{a+b}a U_{a+b},\qquad
 U(x)=\sum_{l\ge0}x^l U_l,\qquad U(x)U(y)=U(x+y).
\]
Here $U_0=1$.
For a finite interval $I$ retain only its grades.
For $I\subset J$ the finite triangular matrices on $I,J$,
extended by zero, differ only in blocks having input or output
in $J\setminus I$. The difference therefore has rank at most
$2\sum_{i\notin I}r(E_i)$. This tends to zero as $I$ exhausts
$\Z$, so the operators exist as rank limits of their finite
rectangles.

Multiplication passes to the limit because multiplying an error
on either side does not increase its rank.
For any one block
of a triangular product the intermediate indices in fact lie
between the two given indices.

On $E_k$ the map $U(1)$ is $A_k$. Thus for $k\ge i$ its
image lies in $P_k\subseteq P_i$. Since $U(-1)$ is the inverse,
$r(U(1)G_{\ge i})=r(G_{\ge i})=r(P_i)$ by complementarity
with $G_{<i}$, proving equality.
For the reversed grading $E'_k=E_{-k-1}$ we have
$G'_{\ge i}=G_{<-i}$ and $G'_{<i}=G_{\ge-i}$. The second
complementarity and the coefficients $\binom{k+1}{a}$ in
the original grading give the same construction, now raising
indices, with $V(1)G_{<-i}=P_i$.
\end{proof}

If a step splits under all the $\pi_i$ and under the two
complementary decompositions defining $A_i$ and its reverse,
both graph projections preserve it, hence so do $U_l,V_l$.
For the tests in \eqref{centerinterp} this splitting follows
directly from the zero sum of opposite pairings.
Indeed, on a
step $S$ that sum is minus the integral of the nonnegative defect
\[
 r(S)-r(S\cap L_a)-r(S\cap L'_{-a})
\]
for an atomless opposite pair $L,L'$.

The formula follows by
changing the sign of the integration variable for $L'$.
Continuity of the two intersection ranks follows from absence
of atoms, so every such defect vanishes. For $L_0,L_\infty$
take successive differences of the resulting commuting
projections to get the individual grades.

\paragraph{The group relations.}
We verify that the two additive groups of
Lemma~\ref{res:skerdivided} give the stated action.
Let $A,B$ be the two indexed flags $G_{\ge i},G_{<-i}$ and let
$D(t)$ act by $t^{-i}$ on $E_i$ for $t\ne0$. Conjugating by
$D(t)$ scales the arguments of $U,V$ by $t,t^{-1}$ respectively.
Consequently
\[
 U(s)A=V(s^{-1})B\quad(s\ne0),\qquad
 U(s)B=B,\quad V(s)A=A .
\]
Thus the indices of the flags $A_s=U(s)A$, $A_\infty=B$ transform
under $U(x)$ by $s\mapsto s+x$ and under $V(y)$ by
$s\mapsto s/(1+ys)$, with the projective conventions.

Put
\[
 N(t)=U(t)V(-1/t)U(t),\qquad W=N(1).
\]
The map on indices is $s\mapsto-t^2/s$.
In particular $W$
exchanges the two flags, whence
\[
 WE_i=W(G_{\ge i}\cap G_{<i+1})
     =G_{<-i}\cap G_{\ge-i-1}=E_{-i-1}.
\]
Since $N(t)=D(t)WD(t)^{-1}$, we get
\[
 N(t)W^{-1}=H(t),\qquad H(t)|_{E_i}=t^{-2i-1}.
\]
Further $N(-1)=W^{-1}$ gives $W^2=H(-1)$.
Conjugation by $W$ reverses the grading, so $WU(x)W^{-1}$
and $V(-x)$ are both unitriangular with strictly raising
off-diagonal terms. Both take $B$ to $A_{-1/x}$ for
$x\ne0$, and fix $B$ for $x=0$. Their quotient therefore
preserves $B$ as well as $A$. It preserves every intersection
$G_{\ge i}\cap G_{<i+1}=E_i$, and its diagonal blocks are
the identity. The finite sums of the $\pi_i$ tend to the
identity in rank, so the quotient is the identity.

For clarity, these identities suffice to check every product.
The lower triangular group is represented by $U(x)H(t)$,
with $H(t)U(x)H(t)^{-1}=U(t^2x)$. Move all torus factors
past $W$ by $WH(t)=H(t^{-1})W$. Reduce a pair of Weyl
letters by $W^2=H(-1)$ or, for $x\ne0$, by
\[
 WU(x)W=V(-x)H(-1)
 =U(-1/x)H(1/x)WU(-1/x)H(-1).
\]
Each replacement removes at least one Weyl letter.

The two
remaining normal forms $U(a)H(t)$ and $U(a)H(t)WU(b)$
give the respective matrices
\[
 \begin{pmatrix}t^{-1}&0\\ at^{-1}&t\end{pmatrix},
 \qquad
 \begin{pmatrix}-b/t&-1/t\\ t-ab/t&-a/t\end{pmatrix}.
\]
The upper right entry distinguishes the cases. In the first
case the first column recovers $t,a$, and in the second the
top line recovers $t,b$ and the bottom right entry recovers
$a$. Thus any word representing the identity acts trivially.
These forms exhaust the group by elimination, proving the
representation assertion.

Write $m=r(V)=1$. For $s=0,1,\infty$ the resulting filtration has steps
\[
 (T_s)_a=(L_s)_{\lceil a-1/2\rceil/Q},\qquad
d(Q^{-1}T_s,L_s)\le\sqrt m/(2Q).
\]
Indeed the rescaled flag replaces a weight in
$[i/Q,(i+1)/Q)$ by $(i+1/2)/Q$. This also proves finiteness
of the second moment of the grading used above.

For the action family, the three-point rule with unit weights
follows from the integral calculation by testing the identity
map raised to the $p^e$th power.
At each of the three nodes its
contact order is $p^e$.

Write $q=p^e$, $A=2\lfloor q/2\rfloor$. At infinity use
$1/X$ as parameter on both lines. Thus
\[
 R_A(X^q)=3A-2q=
 \begin{cases}q,&2\mid q,\\q-3,&2\nmid q.\end{cases}
\]
For $q>3$ this is positive, so the two column degrees above
force $X^q$ to be the unique maximizing map. Hence $\Delta=1$
and the output direction at each $\mathbb F_p$-point is unchanged.
The same holds
after scaling the family by $Q^{-1}$ by Frobenius covariance.

Using the assumed reproduction of $L$ and changing the three
inputs one at a time gives
\[
 \max_s d(Q^{-1}T_s,L_s)\le3\sqrt m/(2Q)
\]
on the rational points. Apply the action formula with weights
$\omega_v/Q$. The gap scales by $1/Q$ and the maximizing
direction is unchanged when the gap is positive, by shifting
the stage in \eqref{score}. The error in \eqref{centerinterp}
is at most $(\sum_v\omega_v+\Delta)3\sqrt m/(2Q)$.
Let $j\to\infty$.

\paragraph{Removal of atoms.}
We can make the weight laws atomless using a sequence of
doublings. In the doubled model the lattice for $h$ coordinates
is the old lattice for $2h$ coordinates with half its rank.
Send $S$ to $S\oplus S$, and use the ordinary two by two
action on the copies.

Let $T_s$ be its centered line flag,
of weight $1/2$ on the line $(1,s)$ and $-1/2$ on the quotient,
using the vertical line at infinity. Replace each $L_s$ by
\[
 \widetilde L_s=(L_s\oplus L_s)\boxplus p^{-i}T_s .
\]
The two opposite axes in the old and new factors split
simultaneously.
Indeed for any two different directions use
their lines as a basis of the two copies, and on each copy
use the splitting of the old opposite flags.

For an old step $S$, write $S^{(2)}=S\oplus S$. In a basis
starting with the line of $T_s$, the two copies carry the
translations $L_s+p^{-i}/2$ and $L_s-p^{-i}/2$. Hence
\[
 [\one_{S^{(2)}},\widetilde L_s]
 =\tfrac12\sum_{\varepsilon=\pm1}
   \left([\one_S,L_s]+\varepsilon p^{-i}r(S)/2\right)
 =[\one_S,L_s].
\]
This proves the required compatibility of every doubled test
step. The doubled old flags are stable under the action on the
copies since each scalar matrix preserves every doubled step.

Apply the bounded grading calculation above with coefficient
$p^{-i}$ on the triple, with the doubled old flags as stable data.
The identity map at coefficient one and the Frobenius shift give
gap $p^{-i}$ and direction $s$ at evaluation $s$.

Put $T=\{0,1,\infty\}$ and let $\iota$ denote doubling.
The bounded grading formula and the old reproduction identity give
\[
 \mathcal I_T(\widetilde L;s)
 =p^{-i}T_s\boxplus\mathcal I_T(\iota L;s)
 =p^{-i}T_s\boxplus\iota L_s=\widetilde L_s .
\]
Here only the grading of the two copies is bounded.
The stable input flags may have arbitrary finite second moments,
including atoms.

For mass one the distance moved is $p^{-i}/2$, and the law
is convolved with $\tfrac12(\delta_{-p^{-i}/2}+\delta_{p^{-i}/2})$.
Iterate for $i\ge i_0$.
We describe the limiting space explicitly.
For every finite number of coordinates take the union under
the doubling embeddings and complete in the step distance
$\delta$.

Finite meets and joins extend by contraction.
Scalar
matrices act on the union by the same matrix on each copy,
and images and preimages extend since they contract directed
rank differences.
The rank identities persist by continuity.

For $A\subseteq B$ the step distance is $r(B)-r(A)$.
Thus increasing and decreasing sequences are Cauchy and their
limits are their joins and meets by closedness of inclusion.
For an arbitrary family choose finite joins whose ranks approach
the supremum of all finite join ranks, and take their successive
cumulative joins. Adjoining any member to the limit increases
its rank by zero. Hence the limit is the join of the family.

Thus the preceding rank arguments, including
complementary projections represented by their graphs, apply
in this completion.
Equivalently one may calculate there with
graphs.
The graph of the projection onto $A$ along $B$ is
$\{(a+b,a):a\in A,b\in B\}$, a scalar image of $A\oplus B$.

Composition uses intersection and projection.
Single-valuedness
and full domain are the rank conditions of zero vertical kernel
and full first projection.
Limits of operators Cauchy in the rank
of their differences exist because the distance between two
graphs is twice that rank and both conditions are closed.

The embeddings preserve interpolation. For integral inputs
the section spaces double. The saturated spans double as well,
since the product of two denominators works for both components.
This remains true for an embedding into the completion.
At fixed degree and fixed denominator the defining identities
use only scalar matrices and finite lattice operations.
For the directed join over denominators, choose an increasing
sequence attaining the supremum of the ranks in the limit.
Its image has the same limiting rank and hence equals the join
of the images. The same argument applies to the fibre spans.
For real inputs use contraction and passage to the limit.

For integral data write $J_N(z;s)$ for the saturated fibre.
Let $B_a,B'_b$ be the steps of two interpolants at levels
$a,b$. By Lemma~\ref{res:sitgeneric},
\[
 r(B_a(s)\cap B'_b(s))\ge
 \lim_{x\ {\rm cofinite}}r(B_a(x)\cap B'_b(x)).
\]
The marginal ranks are constant in $s$. Summing over the finitely
many cuts in the joint rank formula thus gives
\[
 d(J_N(z;s),J_N(z';s))^2
 \le\lim_{x\ {\rm cofinite}}d(J_N(z;x),J_N(z';x))^2
 \le\left(\sum_{v\in N}d(z_v,z'_v)\right)^2 .
\]
For the last inequality use \eqref{eq:satfibre} and
Lemma~\ref{lem:evlip} off the nodes. In particular the first
inequality permits $s\in N$.

For fixed integral data, put $q=p^f$. We check the Frobenius
identity at a node as well. At level $\ell$ for $qz$ compare
the level $a=\lceil\ell/q\rceil$ for $z$. Use homogeneous
coordinates and the substitution
$[X:Y]\mapsto[X^q:Y^q]$. A section at the old level pulls
back to one satisfying the new Taylor conditions, since orders
are multiplied by $q$ and the nodes are rational over $\mathbb F_p$.
Its degree is $q(R_\Sigma-a)$, so multiplication by any form of
degree $qa-\ell$ gives an allowed section of degree $qR_\Sigma-\ell$.
For every polynomial in the old saturation, pull back a
denominator in its defining polynomial identity and multiply it by such a
nonzero form. The result places the pulled-back polynomial in
the new saturation. This inclusion passes to the directed join.

Consequently at every point $s$ the old saturated fibre at $s^q$
is contained in the new fibre at $s$. Off the nodes the two ranks
agree by \eqref{eq:frobinterp} and \eqref{eq:satfibre}. In applying
the affine formula one may use a chart avoiding the nodes and the
point, with the inverse Frobenius chart on the source. Both ranks
are constant on the projective line, so equality holds at every
point. In particular $J_N(qz;s)=qJ_N(z;s)$ for rational $s$.

Now compare two different roundings. For $a\le b$ use this
identity to move the first to level $b$ before applying
contraction. With $D_a,D_b$ as in Section~\ref{part:46},
\[
 d\big(p^{-a}J_N(p^aD_a z;s),p^{-b}J_N(p^bD_b z';s)\big)
 \le\sum_{v\in N}d(D_a z_v,D_b z'_v).
\]
The right side tends to zero for $z=z'$ as $a,b\to\infty$.
For arbitrary $z,z'$ passage to the limit gives the required
contraction.

\begin{proof}[Conclusion of the proof of Proposition~\ref{res:jcenter}]
In this complete space the new flags converge, since the total
displacement is at most $p^{-i_0}$.
Put $d_a=p^{-(i_0+a-1)}$ for $a\ge1$. After division by
$d_a$ the first $a$ signed increments sum to a fixed translate
of an integer with $a$ base-$p$ digits in $\{0,1\}$.
The $2^a$ sums are therefore separated by at least $d_a$.
The remaining increments have total absolute value at most
$d_a/(2(p-1))$.

Fix $x$ and $a$. At every later stage, condition on the old
weight and all increments after the first $a$. At most one
partial sum puts the weight in $(x-d_a/3,x+d_a/3)$.
Hence the mass of this interval is at most $2^{-a}$.
Distance convergence implies weak convergence by the joint
coupling, so the same upper bound holds for the limiting law
on this open interval. Letting $a\to\infty$ gives zero mass at $x$.

Opposition, the compatibility
equalities and reproduction pass to the limit by continuity.
Apply the atomless case there and return along the isometry.
The error is at most $(\sum_v\omega_v+\Delta)p^{-i_0}$.
Letting $i_0$ increase proves \eqref{centerinterp}.
\end{proof}

\subsection{Evaluation of bounded measurable digit functions}
We apply Proposition~\ref{res:jcenter} on one measurable set and then pass to bounded measurable functions in \eqref{eq:dirweight}.

\begingroup
\edef\insertnumber{\thetheorem a}
\renewcommand{\thetheorem}{\insertnumber}
\renewcommand{\theHtheorem}{jpiece}
\begin{lemma}[Evaluation on one measurable subset]
Let\label{res:jpiece} $N$ consist of $k\ge3$ distinct finite rational nodes.
Fix a measurable $I\subset(1,p)$, put $\gamma(y)=y\one_I(y)$,
$V=D_0(\gamma)\boxplus D_\infty(\gamma)$, and take $\omega\ge0$.
At each node let $z_v$ be a finite sum of $D_t(g)$, $t\in\mathbb P^1(\mathbb F_p)$,
with $g$ bounded, nonnegative, measurable and supported off $I$. For the common weight
$\omega$ let $\Delta$ be the gap in \eqref{score} and $\sigma(s)$
the direction of Lemma~\ref{res:skerdirection} when $\Delta>0$.
At every rational $s$,
\[
 \mathcal I_N((\omega D_v(\gamma)\boxplus z_v)_v;s)
 =\left(\tfrac{k\omega-\Delta}{2}V\boxplus
   \Delta D_{\sigma(s)}(\gamma)\right)\boxplus\mathcal I_N(z;s),
\]
where the directional term is zero if $\Delta=0$.
\end{lemma}
\addtocounter{theorem}{-1}
\endgroup
\begin{proof}
Take $\gamma(y)=y\one_I(y)$ on $(1,p)$. Throughout this
subsection use Borel representatives in
Lemma~\ref{res:sabsTransport}. The one-digit isometry and
Proposition~\ref{res:absmeasure} give
\[
 d(D(\gamma,e),D(\delta,e))^2
 =\int_1^p|\gamma(y)-\delta(y)|^2\,\frac{\dd y}{y}
\]
for a uniform digit $e$. Thus the flag is independent of the
representative. For a finite measurable partition choose the representatives
disjoint by subtracting the preceding sets.
Write $D_t=D_t(\gamma)$, $H_t$ for the dual hyperplane
filtration with covector annihilating the direction $t$, and
$V=D_0\boxplus D_\infty$, $V'=H_0\boxplus H_\infty$.
By the plane identities of Section~\ref{sec:onespec},
\[
 V\boxplus V'=0,\qquad
 L_t=\tfrac12(D_t\boxplus H_t),\qquad
 D_t=L_t\boxplus\tfrac12 V,\qquad H_t=L_t\boxplus\tfrac12 V'.
\]
Indeed in a basis consisting of $t$ and a different direction,
$H_t$ is opposite to the second coordinate. Their plane sum
is independent of basis by the shears. Thus $L_t$ and $L_{t'}$
are opposite for $t\ne t'$, and lie in the parallel set of
$V,V'$. Put $T=\{0,1,\infty\}$. In the notation of
Section~\ref{sec:onespec}, with $P=p$, the function
$u^{-1}\gamma(\pi(u))$ takes the values $1$ and $p^{-1}$ on
the two parts of $\pi^{-1}I$ and vanishes elsewhere.
Restrict $(*)$ to these orthogonal summands by
\eqref{eq:summandtest}, scale the second by $p^{-1}$ and
add. Thus $(*)$ holds for $X_\gamma$, and
Lemma~\ref{res:sabsTriple} gives
\[
 \mathcal I_T((L_v)_{v\in T};s)=L_s
 \qquad(s\in\mathbb P^1(\mathbb F_p)).
\]
Here one may pass through a rank-preserving inclusion $\iota$
of the digit model. For integral data the homogeneous Taylor
conditions commute with $\iota$, as do sums of monomial
multiples, inverse images under multiplication by $L_s^{2R}$
and evaluation, where in this calculation $L_s$ denotes the
linear form of Lemma~\ref{res:spowFibre} and $R$ the common
radius. Thus the saturated fibre commutes with $\iota$ even
for $s\in T$, including infinity. Common Frobenius roundings
and contraction give the same assertion for the completed flags.

For a sum $z$ of digits supported off $I$, both
$[z,D_t]$ and $[z,H_t]$ are nonnegative.
Indeed the single
pairings vanish by the product integral and nonnegativity
is preserved by cone addition.
More explicitly, for a direction
$d$ and covector $\phi$ with $\phi(d)\ne0$, take a basis
starting with $d$ and completed in $\ker\phi$.

Reversing
one line in the compatibility calculation of
Section~\ref{sec:onespec} negates the integral of the product
of the functions.
When $\phi(d)=0$ use two different coordinate
positions instead, whose pairing is zero.

The same argument
for both signs shows that lines belonging to disjoint
measurable pieces lie in one another's parallel sets.
Their
translations commute by the parallel set splitting there.
Thus $[z,L_t]\ge0$.

For opposite flags $L_i,L_j$ and any step $U$, concavity and
homogeneity give
\[
 [\one_U,L_i]+[\one_U,L_j]\le[\one_U,L_i\boxplus L_j]=0 .
\]
Take $(A,A')=(L_i,L_j)$ or $(V,V')$. In the second case
$[z,A],[z,A']\ge0$ also, by superadditivity applied to the
two defining sums. For the cuts $z_c$ put
\[
 h(c)=-[\one_{z_c},A]-[\one_{z_c},A']\ge0,\qquad
 \int_{\mathbb R}h(c)\,\dd c=-[z,A]-[z,A']\le0.
\]
Indeed the full step terms for $c<0$ cancel by opposition,
and the two integrals after subtraction converge absolutely
by Cauchy--Schwarz in the respective joint distributions.
For $c\uparrow b$,
$\|\one_{z_c}-\one_{z_b}\|^2=r(z_c)-r(z_b)\to0$
in the common apartment. Hence $h$ is left continuous and
$h(b)=0$ for every $b$, as required in
Proposition~\ref{res:jcenter}.

Write $\tau_c$ for translation by $c$ along $V$ in the
splitting of Lemma~\ref{res:sabsTrans}, normalized by
$\tau_1(0)=V$ (use the identity if $V=0$). We claim
\[
 \mathcal I_N((\tau_{c_v}z_v)_v;s)
 =\tau_{\sum_v c_v}\mathcal I_N(z;s).
\]
Split at finitely many continuity levels of $V$ with the
opposite cuts of $V'$. The vanishing of $h$ splits every
input step, hence also the Taylor conditions and saturation.
On a summand of constant approximating weight $\lambda$ the
shifts are $c_v\lambda$. In integral units write these as
$m_v$. In the rational section description the substitution
\[
 f(X)\longmapsto f(X)\prod_{v\in N}(X-v)^{-m_v}
\]
increases the pole allowance at $v$ by $m_v$ and the order
at infinity by $\sum_v m_v$. Its inverse gives the reverse
inclusion. After clearing denominators the common factors
disappear on saturation, so this degree shift holds on the
fibre even at a node. Thus each output step splits over the
same summands and the shift there is $\sum_v m_v$.

Round the scalar shifts on each summand with common Frobenius
denominators and pass to the limit by contraction. Clipping
the tails and refining the cuts gives convergence in second
moment to $V$. The corresponding translations converge in
the parallel set splitting, and compatibility of the output
with the cuts persists by continuity. This proves the claim.

This shift formula applies also to $w_v=\omega L_v\boxplus z_v$.
Indeed $L_v$ is parallel to $(V,V')$ by the plane identities,
and $z_v$ belongs to the same closed convex parallel set.
Thus $[w_v,V]+[w_v,V']=0$, and the integral argument for $h$
gives the required splitting of every cut of $w_v$.
Since $\tau_{\omega/2}w_v=\omega D_v\boxplus z_v$, we apply
\eqref{centerinterp} to $(w_v)_v$ and translate the result by
$k\omega V/2$. This gives
\[
 \left(\tfrac{k\omega-\Delta}2 V\boxplus
       \Delta D_{\sigma(s)}\right)\boxplus\mathcal I_N(z;s).
\]
Indeed the centered part consumes $\Delta V/2$ in returning
to $D_{\sigma(s)}$, and $\Delta\le k\omega$. Reassociation
here uses compatibility along the indicated line.
\end{proof}

\begin{proposition}[Evaluation on a digit plane]
Let\label{res:skerplane} $N$ consist of $k\ge3$ distinct finite rational nodes and
$f$ be bounded, nonnegative and measurable on $(1,p)$. At any
rational $s$, the evaluation of $(D_v(f))_{v\in N}$ has the
weights \eqref{eq:dirweight}, with extra direction given by
Lemma~\ref{res:skerdirection} wherever $\Delta>0$.
\end{proposition}
\begin{proof}
Suppose first that $f/y$ is simple. Write
\[
 f=\sum_{i=1}^m\omega_i\gamma_i,\qquad
 \gamma_i(y)=y\one_{I_i}(y),\qquad I_i\cap I_j=\varnothing\quad(i\ne j),
\]
with $\omega_i\ge0$. Put $f_j=\sum_{i=j}^m\omega_i\gamma_i$,
$f_{m+1}=0$ and $E_j=\mathcal I_N((D_v(f_j))_v;s)$.
At each node the direction is fixed, so
\[
 D_v(f_j)=\omega_jD_v(\gamma_j)\boxplus D_v(f_{j+1}).
\]
The second term vanishes on $I_j$. With $V_j=D_0(\gamma_j)
\boxplus D_\infty(\gamma_j)$ and $(\Delta_j,\sigma_j)$ attached
to $\omega_j$, Lemma~\ref{res:jpiece} gives
\[
 E_j=C_j\boxplus E_{j+1},\qquad
 C_j=\tfrac{k\omega_j-\Delta_j}{2}V_j
          \boxplus\Delta_jD_{\sigma_j(s)}(\gamma_j).
\]
Since $E_{m+1}=0$, backward induction gives
$E_1=C_1\boxplus(C_2\boxplus\cdots\boxplus C_m)$
with association from the right. Write $t_j=\sigma_j(s)$
when $\Delta_j>0$. Within $I_j$ use a basis consisting of
$t_j$ and any second direction. The plane identities express
$V_j$ in this basis, so its line and the line of
$D_{t_j}(\gamma_j)$ lie in each other's parallel sets.
Across distinct sets the same assertion holds for all the
lines involved by Lemma~\ref{res:jpiece}. Thus
Lemma~\ref{res:sabsTrans} allows us to collect first the
$V_j$ terms and then the remaining terms by direction.
The two weights on $I_j$ are
\[
 \tfrac12(k\omega_j-\Delta_j)y=\tfrac12(kf-y\Delta_j),
 \qquad y\Delta_j .
\]
Both vanish off the union of the $I_j$. Put
$a=(kf-y\Delta)/2$ and $b_t=y\Delta\one_{\sigma(s)=t}$,
taking $b_t=0$ at zero gap. Expanding the common sum in the
basis $0,\infty$ and adding functions in each fixed direction gives
\[
 E_1=(D_0(a)\boxplus D_\infty(a))\boxplus
       \left(\mathop{\boxplus}_{t\in\mathbb P^1(\mathbb F_p)}
         D_t(b_t)\right).
\]
This proves \eqref{eq:dirweight} with a fixed ordering and
right association in the last sum, including zero terms.

For the limit, $\Delta(\omega)$ is $k$-Lipschitz in the
common argument. So is each
$\Delta(\omega)\one_{\sigma(s)=t}$. To see the latter, if
the limiting positive directions differ, the large-stage
maps $F,F'$ are distinct. The determinant inequality at $A$
gives
\[
 R_A(F)+R_{A'}(F')\le R_{A'}(F')-R_A(F')
 \le k|A-A'|.
\]
Divide by $q$ and pass to the limit.
If either gap vanishes, or the two positive directions
coincide, the Lipschitz bound for the gap itself suffices.
Thus all the weighted pieces are measurable.
Round $f(y)/y$ down to
multiples of $\delta$.
Each input changes by at most
$p\delta\sqrt{\log p}$ in norm.

The output expression, written
as two common terms and at most $p+1$ directional terms, changes
in distance by at most $(p+3)kp\delta\sqrt{\log p}$.
The
evaluation itself changes by at most $kp\delta\sqrt{\log p}$
by successive single-node comparison.
Letting $\delta\downarrow0$
proves the rule for bounded measurable functions.
\end{proof}

\begin{lemma}[Equal data at several nodes]
Let\label{res:kermany} $N$ consist of $k\ge3$ distinct finite nodes over
$\mathbb F_p$, and take a finite rational evaluation point $s$.
Suppose $f$ is measurable, $0\le f(y)\le y$ on $(1,p)$ and $f=0$ above $H>0$.
For $g=\max(f-y/k,f/2)$ one has
\[
 d\left(\mathcal I_N((D_v(f))_{v\in N};s),
 D_s(kg)\boxplus D_\infty(k(f-g))\right)
 \le 2kH\sqrt{\log p}/p .
\]
\end{lemma}
\begin{proof}
Apply Proposition~\ref{res:skerplane} with $\omega=f(y)/y$.
For $q=p^r$ and $A=2\lfloor q\omega/2\rfloor$ we have
$A\le q$ since $0\le f(y)\le y$. At every node $v$,
$X^q-v=(X-v)^q$. Hence
\[
 q^{-1}R_A(X^q)=kA/q-2\longrightarrow k\omega-2.
\]
If $k\omega>2$ the score is eventually positive.
By the uniqueness following \eqref{score}, $X^q$ is then
the maximizing map. Thus $\Delta=k\omega-2$ and
$\sigma(s)=s$ for $s\in\mathbb F_p$.

If $k\omega\le2$ and the score is positive,
the map cannot be constant, since a constant fixes at most
one node.
With the notation of Section~\ref{sec:poly}, the degree
$p^jD_0$ satisfies
\[
 0<R_A\le kA-2p^jD_0\le 2q-2p^jD_0.
\]
Since $D_0\ge1$, we have $j<r$.

Indeed if $e_v$ is the contact order of the separable part
at $v$ (zero when it does not fix $v$), its Wronskian gives
$\sum_v e_v\le 2D_0-2+k$. Thus
\[
 R_A\le p^j\left(\sum_v e_v-2D_0\right)
       \le (k-2)p^j\le (k-2)q/p,
\]
using $2\min(A,p^je_v)-A\le p^je_v$. In particular
$\Delta\le k/p$ in this range.
The target weights at $s,\infty$ are
\[
 (kg,k(f-g))=
 \begin{cases}
 (kf-y,y)& k\omega>2,\\
 (kf/2,kf/2)& k\omega\le2 .
 \end{cases}
\]
They are exact in the first case. In the second case the common
weight is $a=kf/2-b/2$, with $0\le b\le Hk/p$. Extend this
error by zero, writing $b_0=b\one_{\{k\omega\le2\}}$.
For $t\in\mathbb P^1(\mathbb F_p)$ write
$b_t'=b_0\one_{\{\sigma(s)=t\}}$, extending by zero where
the gap vanishes. The pieces have disjoint supports. Their
directions, with either sign, pair to zero across pieces by
the calculation in Lemma~\ref{res:jpiece}. By
Lemma~\ref{res:sabsTrans} one may add the pieces successively
along their lines. Indeed each partial sum pairs nonnegatively
with both directions of the next line by superadditivity,
so both pairings vanish by opposition. Hence
\[
 \left\|\mathop{\boxplus}_t D_t(b_t')\right\|^2
 =\sum_t\|b_t'\|_2^2=\|b_0\|_2^2 .
\]
Use $s,\infty$ for the common sum. Split the directional
term at $s$ according to $k\omega>2$ and $k\omega\le2$.
The former part commutes with every remaining directional
term by disjointness and combines with the common sum as
in Proposition~\ref{res:skerplane}. Thus the evaluation is
\[
 \left(D_s(kg-b_0/2)\boxplus D_\infty(k(f-g)-b_0/2)\right)
 \boxplus\left(\mathop{\boxplus}_t D_t(b_t')\right).
\]
By nonexpansion of addition its distance to the target is at most
\[
 \|b_0\|_2+2\|b_0/2\|_2\le2kH\sqrt{\log p}/p,
 \qquad \|\cdot\|_2=\|\cdot\|_{L^2((1,p),\dd y/y)},
\]
also when $s$ is a node.
\end{proof}
We will use this estimate with $H=2u$.

\begin{lemma}[Three nodes and a truncated linear function]
Take\label{res:kertent} $N=\{0,2,3\}$, $p\ge7$, $s=6$ and $f=uU$ with
$2\le u$, $2u\le p$, $0\le U\le1$ and $U=1$ on $[u/2,2u]$.
Assume $U$ is measurable.
The evaluation divided by $u$ is the sum of two digit flags
in directions $2$ and $6$ with functions bounded by three.
The function $F$ in direction $6$ satisfies \eqref{eq:tentformula}
for every $0<\xi\le1/5$.
\end{lemma}
\begin{proof}
The coordinate $z=x/(2(3-x))$ sends $0,2,3,6$ to
$0,1,\infty,-1$, respectively. Thus $z\mapsto1/z$ permutes
the nodes and has precisely $2,6$ as fixed points in the
original coordinate. Conjugation preserves degree and permutes
the three orders of contact. By uniqueness each positive
maximizer commutes with this involution, so $\sigma(6)\in\{2,6\}$.
In the basis $2,6$, with $\omega=f/y$, we obtain
\[
 uF=(3f-y\Delta)/2+y\Delta\one_{\sigma(6)=6},
\]
where the last term vanishes at zero gap.

Thus \eqref{eq:dirweight} gives the two indicated directions.
We claim
\begin{equation}\label{eq:tentformula}
 (F-2+\xi/2)_+
 =\big(\min(1+\xi/2-y/u,\,2y/u-2+\xi/2)\big)_+ .
\end{equation}
In the open interval $u(1-\xi/4)<y<u(1+\xi/2)$ we have
$f=u$ and $2<3\omega<4$. Since $X^q$ has contact order $q$
at each node,
\[
 q^{-1}R_A(X^q)=6\min(A/q,1)-3A/q-2
 \longrightarrow \min(3\omega-2,4-3\omega)>0 .
\]
Thus $X^q$ eventually maximizes the score, $\sigma(6)=6$,
and $uF=\min(3u-y,2y)$, as asserted.

Here is a bound ruling out any further positive part.
Fix $1<y<p$. At a finite stage with positive score write
$A_v=A$, $q=p^r$. A constant map has score at most $-A$,
since it fixes at most one node. Factor the map as the $p^j$-th
power of a separable map of degree $D_0$ and put $t=A/p^j$.
Let $e_i$ be its contact orders with the three target constants,
using zero at a point it does not fix. The Wronskian bound
gives $\sum_i e_i\le 2D_0-2+\#\{i:e_i>0\}$.
This is the genus-zero Riemann--Hurwitz bound for the separable part,
valid also with wild ramification \cite[Tag~0C1F]{stacks}.

Therefore
\[
 0<R_A/p^j
   =\sum_i e_i-2D_0-\sum_i|t-e_i|
   \le1-\sum_i|t-e_i|.
\]
Thus all three points are fixed and
$|e_i-e_j|\le\sum_l|t-e_l|<1$. Hence $e_i=e$ for all $i$ and
$0<3e-2D_0\le1$, so $3e-2D_0=1$. If $e\ge2$,
\[
 R_A/p^j\le 1-3|t-e|\le t/e .
\]
Hence $yR_A/q\le yA/(eq)\le f/e\le u/2$ in this case.
If $e=1$, then $D_0=1$ and the separable part fixes three
points, so it is the identity. For $j<r$ we get
$yR_A/q\le y/p\le1\le u/2$. For $j>r$ positivity would
require $2/3<A/p^j\le\omega/p\le1/2$.

If $e=1$ and $j=r$ occur at infinitely many positive stages,
the normalized scores along this subsequence give
\[
 y\Delta=6\min(f,y)-3f-2y,\qquad
 uF\le(3f+y\Delta)/2=\min(3f-y,2y)\le\min(3u-y,2y).
\]
Otherwise all sufficiently late positive stages satisfy
$yR_A/q\le u/2$. Passing to the limit, including zero gap, gives
\[
 y\Delta\le u/2,\qquad
 uF\le(3u+y\Delta)/2\le7u/4.
\]
Thus outside the open interval $F\le2-\xi/2$, proving
\eqref{eq:tentformula} also at the endpoints. Both output
functions are bounded by three since $\Delta\le3\omega$.
\end{proof}

\section{The leading term and the height comparison}\label{split:interval}
We use the evaluations of Section~\ref{split:digitplane} to obtain the sharp coefficient on the upper interval. Summing over the cells gives the two height comparisons needed for \eqref{cost}.

\subsection{The leading coefficient for a smoothed interval}
\label{sec:sharpinterval}\label{part:249}
The rectangle estimate of Section~\ref{sec:familybounds} suffices
on the bottom interval. On the upper interval of Section~\ref{part:246}
we need coefficient one in $\log Q\int P_+\dd y$.
We therefore estimate the change in area at each increase of modulus.

Write $L=200\ell$ in this subsection, $N=\lceil4L\rceil$,
$K=20N$. Let $u$ be a dilation parameter in the range of the
translates used below, between $j_0/2$ and $4a$.
In Section~\ref{sec:moduli} include $(4a)^4$ among the
lower bounds for $G$ before choosing the auxiliary primes.
This is a fixed power bound since $a=\beta_*vm^{c+2}$ and
$v\le m^{2B}$. Then $S^{60}\le j_0/2\le u$, $u^4\le G$
and $u^2\le P$ at every test prime.
The estimates below allow a fixed power $L^C$, with $C$ fixed
before $\kappa$ is chosen. Choose an integer $b$ satisfying
\[
 8P S^{21}\le b\quad\text{at every test prime},\qquad
 \log b\le 24\ell,\qquad b\le Q .
\]

Take $b=\lceil8(\max P)S^{21}\rceil$. The logarithm bound
uses $\log(2Y_0),\log S\le\ell$, and the modulus margin
at depth one gives $b\le Q$. For a function $e$ on the
positive axis write
\[
 A(e)=u\int_0^\infty e(x)\dd x,\qquad
 \mathcal P e(x)=\max\{e(x)-x/K,e(x)/2\}.
\]
We prove that the layer $e(y/u)=\psi(y/u)$ on side $Q'$ of
\eqref{eq:qenlarged} has bound
\begin{equation}\label{eq:sharpbump}
 B\le A(\psi)\log Q'+uL^C,\qquad e_{\rm err}\le L^C/S.
\end{equation}

\paragraph{Evaluation in the ambient residue lattice.}
Let $\iota$ be the rank-preserving inclusion of the completed
lattice of reduced path steps into the ambient reduction, as
in the discussion following \eqref{eq:resind}. For distinct
finite nodes $N$ over $\mathbb F_P$, digit data $x_v$, ambient
data $z_v$ and any finite rational point $s$, we use
\[
 d\big(\mathcal I_N(z;s),\iota\mathcal I_N(x;s)\big)
 \le\sum_{v\in N}d(z_v,\iota x_v).
\]
To prove this, first use integral data with a common radius.
The Taylor conditions are inverse images under scalar matrices,
so $\iota$ carries each space $V_e$ to the corresponding space
for $(\iota x_v)_v$. Away from $N$ use \eqref{eq:satfibre}.
At $s\in N$ use Lemma~\ref{res:spowFibre}. Its proof by
division by a linear form requires only distinct nodes.
The span of the
products of $V_e$ with degree-$2R$ monomials, the inverse image
under multiplication by $L_s^{2R}$ and evaluation at $s$ all
commute with $\iota$, by preservation of finite sums and scalar
images and inverse images. Here $R$ is the common integral radius.
This proves equality for $z_v=\iota x_v$. Common Frobenius
roundings commute with $\iota$, so the equality extends by the
saturated evaluation bound of Section~\ref{split:digitplane}.
Applying that bound once more to $z$ and $\iota x$ proves the
inequality. The inclusion in this argument is applied after
reduction.

\paragraph{Starting at a small modulus.}
\begin{lemma}[Initial smoothing at a small modulus]
With\label{res:skerinitial} $u,b$ as above and $\xi=1/20$, the function $\psi_0(y/u)$
has a depth-one bound $(uL^{O(1)},900/(\xi S))$ at $b^6$.
Every iterate $\mathcal P^j\psi_0$ is supported in
$[1-\xi/4,1+\xi/2]$ and lies between zero and $\min(x,1)$.
\end{lemma}
\begin{proof}
First obtain a function $0\le U\le1$ equal to one throughout
$[u/2,2u]$. Use \eqref{eq:iterwindow} with $s=S$,
$G'=G$, $c=c_0$, $\lambda=8u$, $k=\lceil S^{c_0}\rceil$,
$t=8u/k$, $D=1$, $b_0=4$, $e=1/8$ and $n=13$.
Since $k\le k_0$, $c_0<\kappa$ and $u\ge j_0/2$,
\[
 k(kS)^{c_0}\le k_0(k_0S)^\kappa\le\sqrt{\beta_*}
 \le8u,\qquad (8u)^{c_0}\le(4aS)^\kappa\le Y_0.
\]

In particular $t\le u/2$. At the first step from zero,
\[
 h_i^{(1)}=\one_{i=0}\half(g/2-1/8)_+,\qquad
 g(y)=(1-y/(4u))_+\ge1/2\quad(u/2\le y\le2u).
\]
Thus the support and size conditions hold at both times and
$U=\min(1,16h_0^{(1)})$ has the required values.
Use the initial side
\[
 q_1=\left\lceil\max\{8(2Y_0)^{13}S^{40},b^6 d_S^2\}\right\rceil .
\]
In \eqref{eq:iterwindow} the parameter denoted there by $Y$
is the split prime $Y_0$, whereas $2Y_0$ bounds the sampled
primes. Thus $4(2Y_0)^{13}S^{20}\le q_1$.
Also $q_1\ge b^6d_S S^{20}$ and $\log q_1\le100L$ by
$\log d_S\le21\ell$ and $\log b\le24\ell$.
The auxiliary side and the remaining parameters of
\eqref{eq:iterwindow} satisfy
\[
 \begin{aligned}
 Q&=Y_0\max(q_1,(2Y_0)^{19})\lceil S^{20}\rceil,
 &d\log Q&=O_M(L)\le S/2,\\
 \max(S^{50},8u)&\le u^4\le G\le e^S,
 &G^{1000}&\le\Lambda .
 \end{aligned}
\]
In particular $\sigma^2=2d\log Q+2=O_M(L)$ and
$\rho^2=O_M(L^3)$ since $\log G\ll\ell$.
Write $\kappa_M$ for the field constant denoted by $\kappa$ in
Section~\ref{sec:step}. Then the constant in \eqref{eq:itercost} satisfies
\[
 C_*+4S^{30}=5S^{30}+32\kappa_M u\rho^2\log(2Y_0^2)
 \ll_M uL^4\le G
\]
for sufficiently large $m$, using $G\ge u^4$.
By \eqref{eq:itercost} the iteration contributes at most
$C_*+4S^{30}$ in height and $7/S$ in error.
Since $16h_0^{(1)}\le4$ and $16\cdot7/S\le1$, we can scale by
$16$ using \eqref{eq:familydilation}. To cap at one
by \eqref{splitcost} while retaining the side $q_1$, take
the auxiliary side $q_2'=\lfloor q_1/S^{20}\rfloor$. Then
\[
 4P^{13}S^{20}\le q_2',\qquad q_2'S^{20}\le q_1,\qquad
 2d\log q_1\le S^2 .
\]
Delete the excess on the independent box of side $q_2'$ by
the estimate after \eqref{eq:budgettail}. These two operations
add at most $2S^{30}$ in height and $2/S$ in error.
Then restrict to depth one.
For each $P$, couple the box first to a uniform residue modulo
$P^{13}$ by using complete periods in one coordinate with unit
coefficient. The mismatch is at most $P^{13}/q_1\le S^{-20}$.
Reduce this residue to its first digit.
All higher layers
are zero and comparison with another compatible first digit
contributes at most $4\Delta(2S^{-20},S)\le1/S$.

Only now decrease
the side to $b^6d_S$, which needs $b^6d_S\ge4PS^{20}$.
The total error is at most
$(16\cdot10+1+2+1+2)/S\le200/S$ and the height is still
$uL^{O(1)}$.

Use the three-point evaluation giving \eqref{eq:tentformula}.
Its exact input is $uU$ on $E_1+vE_2$ at $v=0,2,3$ for a
uniform pair of residues, evaluated at $6$. After division
by $u$ the two outputs are along $E_1+6E_2$ and $E_1+2E_2$.
The first function $F$ satisfies, on the residue interval,
\[
 (F(y)-2+\xi/2)_+
 =\left[\min(1+\xi/2-y/u,\,2y/u-2+\xi/2)\right]_+ .
\]
To lift this calculation take a uniform box $X$ of side
$q_1=b^6d_S$ and an independent box $Y'$ of side
$q_2=\lceil4(\max P)S^{20}\rceil$.
On the original basis
coordinates use $X+(v-6)Y'\bmod q_1$ for the input at $v$.

Each is uniform by conditioning on $Y'$. With $P_*=\max P$,
the two new sides satisfy
\[
 q_2\le 5P_* S^{20},\qquad
 q_1=b^6d_S\ge (8P_* S^{21})^6 S^{20}
 \ge\max(100P_*S^{60},q_2S^{40}).
\]
At a fixed $P$ couple $X,Y'$ separately to $E_6,E'$ in the chosen
conjugate direction. Indeed one basis coefficient is a unit,
since the integral basis spans a lattice containing $1$.
Conditional on all other coordinates, retain each full period
of this coordinate and redraw uniformly on the remainder.
Use independent redraws, so $(X,E_6)$ and $(Y',E')$ are independent.

Set
$E_2=E'$ and $E_1=E_6-6E'$ in the preceding calculation.
The disagreement probability at any node is at most
\[
 P/q_1+P/q_2+6d q_2/q_1\le S^{-20},
\]
where the last term bounds wraparound. Since $4$ is a unit,
for every $r\in\mathbb F_P$ we have
\[
 \Pr(E_6-4E'=r\mid X,E_6)=P^{-1}.
\]
Thus the second direction is independent even of the
retained box together with its chosen residue.

Here and in the modulus increase below we first reduce
the radius of each input to $100L^2$. Indeed for a single
layer bounded by one the proof of \eqref{eq:budgettail}
uses a normal variable of variance $\log P\le L$.
Clipping at $50L^2$ contributes at most
$2\sqrt L\exp(-(50L^2)^2/(8L))\le S^{-1}$ on the
target. Clip the rational flag and center. The height does
not increase and the mean error increases by at most $1/S$.

Multiply each clipped input by $u$ and round to integral
jumps by \eqref{rounding}, with error at most two in distance
and no increase in height.
The common integral radius can be
taken as $R=\lceil100uL^2+2\rceil$.

Translate the evaluation
point to zero, giving nodes $-6,-4,-3$.
With common comparison
flag zero and band width $R$, \eqref{eq:bandheight} bounds
the height by the sum of the three input heights plus
$O_M(R^2+R\log(2R))$.

After division by $u$ this gives
$uL^{O(1)}$.
By \eqref{eq:evdefect} and \eqref{eq:evweighted}
the reduction error before division is $\le1$ off weight
\[
 \ll_M R^2(u^2 L^{O(1)}+R^2\log(2R))/\Lambda\le S^{-9}.
\]
Here and below a fixed multiplicative constant is harmless
in the choice of the prime weight lower bound. By contraction
the mean of the three summed initial errors after division
is at most $3\cdot201/S$, with additional pointwise error
$\le7/u$ on the good primes. The mean of the evaluated
flag is the sum of the input means. Centering after division
reduces distance to the centered targets and gives radius
$\le6R/u<S^3$.

Delete the second direction by the projection argument after
\eqref{eq:budgettail}, retaining $X$. Indeed $E_6-4E'$ is
independent of $(X,E_6)$, while each permutation fixing $X$
changes $E_6$ with probability at most $2P/q_1$.
The input height after division is at most $4G$ since
$uL^{O(1)}=o(u^4)$. The projection is chosen once over $X$.
As in Section~\ref{sec:transfer}, the target functions may
depend on $P$, since the bound three and the coupling
estimates are uniform.

The two exceptional sets for interpolation and projection
each have weight at most $S^{-9}$. The final radius is at
most $S^3$ and the retained target has norm at most $3\sqrt L$.
Including the projection, change of coupling and final radius
cut, the height increases by at most $S^{30}$ and the mean
error before subtraction is at most
\[
 \frac{603}{S}+\frac7u+2S^{-9}(S^3+3\sqrt L)+\frac2S
 \le\frac{700}{S}.
\]

Denote it now by $F_P$
since the maximizing rational map was computed in characteristic
$P$.
Deletion needs only $0\le F_P\le3$.
The next operation
uses the same threshold at every prime, and Lemma~\ref{res:kertent}
gives
\[
 \xi^{-1}(F_P(y)-2+\xi/2)_+=\psi_0(y/u)\quad(1<y<P).
\]

Apply \eqref{splitcost} at $2-\xi/2$ with smaller side $b^6$.
Here $b^6\ge4PS^{20}$, $b^6S^{20}\le b^6d_S$ and only one
direction is used. Delete the capped term on the larger box,
leaving the excess on the smaller one. The resulting error is
at most $702/S$. Since $702/(\xi S)\le1$ for large $S$ and
the scaled function is bounded by one, \eqref{eq:familydilation}
gives
\[
 e_{\rm err}\le\frac{702}{\xi S}+\frac1S\le\frac{900}{\xi S}.
\]
The two increases of $S^{30}$ and the fixed factor $\xi^{-1}$
preserve the height bound $uL^{O(1)}$.
The inequalities
\[
 \operatorname{supp}\psi_0\subseteq[1-\xi/4,1+\xi/2],\qquad
 0\le\psi_0(x)\le\min(x,1)
\]
persist under $\mathcal P$.
\end{proof}

\begin{lemma}[Change of area under interpolation]
Suppose\label{res:kerstep} $b^4\le q$, $\log q\le S^{1/4}$, $D=\lfloor\sqrt q\rfloor$,
$q_0=Db$. Let $e$ be one of the preceding iterates.
If $e(y/u)$ has bound $(B,e_{\rm err})$ at $q_0$ with
$B\le uS$ and $e_{\rm err}\le S^{-1/2}$, then
$(\mathcal Pe)(y/u)$ at $q$ has a bound satisfying
\begin{align}
 B'&\le B+\log D\,(2A(\mathcal Pe)-A(e))+uL^{O(1)},\label{eq:sharpstep}\\
 e'_{\rm err}&\le e_{\rm err}+10/S.\notag
\end{align}
\end{lemma}
\begin{proof}

For a uniform random variable $Z$ of side $q$, first work in one coordinate
and put $q'=\lfloor q/D\rfloor$. Couple $Z$ to a uniform
$r+Dh$ on $[0,Dq')$, $0\le r<D$, $0\le h<q'$, with error
$\le D/q$. Take $a_0$ uniform on $[0,b)$ independently, all
these intervals being integer intervals. Then
\[
 X=r+Da_0,\qquad Y=h-a_0\bmod q'
\]
are independent uniform random variables of sides $q_0,q'$.
On the matched set $X+DY=Z$ unless $h<a_0$. For the least
nonnegative lifts,
\[
 \Pr(h<a_0)\le b/q',\qquad
 \Pr(\exists\,0\le j<K\text{ with }X-jY<0)\le Kq'/q_0 .
\]
Their sum is $O((K+1)/b)$ since $D\ge b^2$ and $D\le q'\le D+2$.
Perform the construction in all $d$ basis coordinates.
For any prescribed $Z$ one may take $r+Dh=Z$ in a coordinate
when $Z<Dq'$ there, using a fresh uniform choice on $[0,Dq')$
otherwise.

Take the extra choices and $a_0$ on fresh coordinates.
In particular the joint law of $(Z,X,Y)$ does not depend
on the test prime.
Given
$Z,r,h$ the vector $h-a_0$ has independent coordinates on
intervals of length $b$.

Its linear residue can be coupled
to a uniform $E_0$ independent of these conditioning variables
with error at most $P/b$, by varying one unit coefficient.
Couple the reduction of $Z$ to a uniform $E$ with error at
most $P/q$, drawing $E$ conditionally on $Z$ with randomness
independent of the other choices. Thus for $a,b'\in\mathbb F_P$,
\[
 \Pr(E_0=a,E=b'\mid Z,r,h)
 =P^{-1}\Pr(E=b'\mid Z).
\]
In particular $E_0$ is independent of $(Z,E)$. On the event
of matching lifts, no wrap and agreement of both residues,
\[
 \rho_P\bigl(\beta(\widetilde X-j\widetilde Y)\bigr)
 =E-(D+j)E_0\qquad(0\le j<K),
\]
where $\beta$ denotes the chosen field automorphism.
All these conditional choices have rational probabilities.
For example, on the complete periods in the varying coordinate
take the actual residue, and on the remaining part take a
fresh uniform residue.

Clearing the denominators of the
conditional laws realizes the choices on finite coordinates over
the given observations.
For every $j$, the box
$X-jY\bmod q_0$ is uniform by conditioning on $Y$, and
the residue pair $(E-(D+j)E_0,E_0)$ is uniform by the
invertible shear.
The total error per translated input is at most
\[
 d(D/q+b/q'+Kq'/q_0)+P/b+P/q\le S^{-20},
\]
since $q'\le D+2\le2D$, $q'\ge D\ge b^2$ and
\[
 d(D/q+b/q'+Kq'/q_0)+P/b+P/q
 \le\frac{d(2+2K)+2P}{b}\le S^{-20}
\]
for large $m$, using $d(K+1)\le S$ and $b\ge8PS^{21}$.

Put
\[
 f(y)=u e(y/u),\quad g(y)=u(\mathcal Pe)(y/u),\quad
 h(y)=f(y)-g(y)=\min(f(y)/2,y/K).
\]
In the rest of this calculation $h(y)$ denotes this function.
Use $K$ translated input data at nodes $-j$, $0\le j<K$,
and evaluate at $D$. Since $3\le K\ll L$, $S^{60}\le u$,
$u^2\le P$ and $\log P\le L$, the nodes are distinct modulo
every test prime for large $m$. Lemma~\ref{res:skerinitial}
gives $0\le f(y)\le\min(u,y)$ and support in $[1,2u]$.
In Lemma~\ref{res:kermany} take $H=2u$, $k=K$ and
$(E_1,E_2)=(E-DE_0,E_0)$, a uniform pair since the change of
coordinates has determinant one. At each integer $s$, including
the nodes, this gives the target
\[
 K\left(Z_P(g,E+(s-D)E_0)\boxplus Z_P(h,E_0)\right)
\]
with error at most $4Ku\sqrt{\log P}/P\le1$ before allowing
for errors in the data.
Here $Z_P(f,E)$ denotes the single
digit with function $f$.
In particular at a node the first
observation is the input form there.

For each $s$ the shear $(E,E_0)\mapsto(E+(s-D)E_0,E_0)$
preserves the product law. Write $X_j$ for the exact input
at $-j$ and $W_s$ for the displayed target. By
\eqref{eq:digitpair} and orthogonality on independent inputs,
\[
 [X_j,W_{-j}]=K\int_1^P fg\,\frac{\dd y}{y},\qquad
 \|W_D\|^2=K^2\int_1^P(g^2+h^2)\,\frac{\dd y}{y}.
\]
Thus the coefficient $\sum_{j<K}[X_j,W_{-j}]-\|W_D\|^2$
corresponding to $\log D$ in \eqref{eq:evalsingle} is
\begin{align*}
 K^2\int_1^P(fg-g^2-h^2)\frac{\dd y}{y}
 &=K^2\int_1^P h(g-h)\frac{\dd y}{y}\\
 &=K\int_1^P(2g-f)\dd y
 =Ku(2A(\mathcal Pe)-A(e)).
\end{align*}
Indeed where $h=f/2$ both integrands vanish, and elsewhere
$Kh=y$. The support lies in $[1,2u]\subset[1,P]$.
This identity accounts for the change of measure.

We detail the error terms in this calculation.
First clip to radius $100L^2$ as above and round the input
after multiplication by $u$.
For a reference uniform box
of side $q_0$ choose one such flag, then transport it to each
$X-jY\bmod q_0$ by a pattern permutation.

Pull any compatible residue back by the inverse permutation.
It has the same discrepancy probability for the reference box.
Equivariance of reduction and of the residue flag therefore
gives the same error function at every node, even though the
translated boxes need not be independent.
Thus
\[
 R\le100uL^2+4,\qquad
 \text{total height}\le KuB,\qquad
 \sum_P\omega(P)f_0(P)\le e_{\rm err}+1/S,
\]
with error $\le uf_0(P)+2$ for the rounded data at every good prime.

We need the reductions of $K$ saturated fibres and one ordinary
evaluation. Use the same integral radius
$R=\lceil100uL^2+2\rceil$ throughout. With $N_{\rm jet}=2KR$
and $H_0\le KuB$ in \eqref{eq:evalnode}, the total logarithmic
weight where any of the node distances exceeds one is
\[
 \ll_M K(2KR+1)^5\big(KuB+1+\log(4KR)\big).
\]
Indeed the sum of the squared distances dominates the indicator
of this event. Here we use the presentation of the saturated
fibres, since evaluation of $V_e$ alone at an input node need
not give its saturated fibre. For $D$ exclude the primes dividing
$\prod_{j<K}(D+j)$ and apply Lemma~\ref{res:saanUniform} to the
columns $(-j,1)^{\rm t},(1,0)^{\rm t}$, with determinant $-1$
and house at most $K$. The evaluation pair $(D,1)^{\rm t}$ is
primitive at every prime.

Put $n_0=KR$. As in \eqref{eq:allpoints}, away from collisions only
the defect of the Taylor conditions enters. Evaluation of the
reduced global kernel maps into the reduced global image. Equality
of means gives the reverse rank estimate after summation over cuts.
Thus the weight where the distance at $D$ exceeds one is bounded using
\[
 4n_0\sum_P(\log P)\Delta_P
 \ll_M n_0^2\left(KuB+n_0^2\log(2n_0K)\right),
\]
since the Taylor lines use only $-j$.

The primes dividing
a nonzero difference of two input nodes contribute at most
$K^2\log(2K)$, and those dividing $\prod_{j<K}(D+j)$
contribute at most $K\log(D+K)$.
Before normalization the total logarithmic weight lost is
\[
 \ll_M K(KR+1)^5(KuB+1+\log(2KR))+K\log(D+K).
\]
The weights on the auxiliary prime set of Lemma~\ref{thinprimes}
are $\omega(P)=(\log P)/\Lambda$.
The last bound divided by
$\Lambda$ is $\le S^{-9}$ by $K\ll L$, $R\ll uL^2$,
$B\le uS$, $\log D\le S^{1/4}$, $L\le S$, $u\le4a$ and
$\Lambda\ge(4aS)^\kappa$ for the stated sufficiently large
$\kappa$.

The field normalization contributes at most the fixed factor $d$.
Set $\delta_P=uf_0(P)+4$. Write $x_j,X_j$ for the reduced
input and its ideal value at $-j$, and $w_s,W_s$ for the
reduced evaluation and its ideal value at $s$. At a good prime,
first compare the reduced global evaluation to the interpolation
of the reduced data, with error at most one. The ambient residue
comparison at the start of this subsection gives the next error
$K(uf_0(P)+2)$. Lemma~\ref{res:kermany} contributes at most
one more. Consequently for $s\in\{D,0,-1,\ldots,1-K\}$,
\[
 d(x_j,X_j)\le\delta_P,\qquad
 d(w_s,W_s)\le K(uf_0(P)+2)+2\le K\delta_P .
\]
Since $g+h=f$ and $f\le u$ is supported on
$[u(1-\xi/4),u(1+\xi/2)]$, we have
\[
 \max\{\|X_j\|^2,K^{-2}\|W_s\|^2\}
 \le u^2\log\frac{1+\xi/2}{1-\xi/4}\le4u^2 .
\]
Lemma~\ref{res:netquad} and the triangle inequality now give
\[
 \begin{aligned}
 |[x_j,w_{-j}]-[X_j,W_{-j}]|
 &\le \delta_P\|w_{-j}\|+K\delta_P\|X_j\|
 \le K\delta_P(4u+\delta_P),\\
 \big|\|w_D\|^2-\|W_D\|^2\big|
 &\le K^2\delta_P(4u+\delta_P).
 \end{aligned}
\]
Write $z_j$ for the rounded input at $-j$ and $V(s)$ for the
evaluation over $M$, so that $x_j$ and $w_s$ are their reductions.
Reduction preserves norms and contracts distances. Hence the
coefficient in \eqref{eq:evalsingle} satisfies
\[
 \begin{aligned}
 \sum_{j<K}[z_j,V(-j)]-\|V(D)\|^2
 &\le \sum_{j<K}[x_j,w_{-j}]-\|w_D\|^2\\
 &\le Ku\big(2A(\mathcal Pe)-A(e)\big)
       +2K^2\delta_P(4u+\delta_P).
 \end{aligned}
\]
The second inequality follows from the two error estimates and
the area identity above.

For the height choose a good prime with $f_0(P)\le4S^{-1/2}$.
This is possible since the total excluded weight is at most
\[
 \frac{S^{-1/2}+S^{-1}}{4S^{-1/2}}+S^{-9}<1 .
\]
At this prime $\delta_P\le5uS^{-1/2}$ for large $m$.
Applying \eqref{eq:evalsingle} to the rounded inputs gives
\[
 \begin{aligned}
 \frac{\operatorname{ht}V(D)}{Ku}
 &\le B+(2A(\mathcal Pe)-A(e))\log D\\
 &\quad +\frac{2K\delta_P(4u+\delta_P)}{u}\log D
 +O_M\left(\frac{K^2R^2}{u}\log(4dK^2R)\right).
 \end{aligned}
\]
The last two terms are $O(KuS^{-1/4})$ and $O_M(uL^7)$,
respectively, since $K=O(L)$, $R\ll uL^2$, $\log u\le L$
and $\log D\le S^{1/4}$.

One good prime thus suffices for the height. For the distance
estimate we use all good primes with their respective $f_0(P)$.
Center and divide
the output by $Ku$.

Its radius is $\le2R/u<S^3$.
The error against the two output functions at $D$ is
$\le f_0(P)+4/u$.
Project onto the cone fixed by the stabilizer of $Z$.
The retained residue $E$ is compatible with $Z$, so the
stabilizer changes it with probability at most $2P/q$.

The second residue $E_0$ is independent of $(Z,E)$.
Thus the second resulting flag pairs to zero with every
test fixed over $Z$, including sums of such tests, as
required for deletion after \eqref{eq:budgettail}.

Only the
first residue needs to be coupled to a box in this application.
For the height hypothesis there, use $0\le 2g-f\le f$ and
$A(e)\le 2u$ to bound the height before projection by
\[
 B+2u\log D+O_M(uL^7)\le 2uS\le 4G .
\]
Here $\log D\le S^{1/4}$ and $G\ge u^4$. Use one rational
projection approximation over $Z$ for all primes. Exclude
weight at most $S^{-9}$ for reduction of the interpolant
and at most $S^{-9}$ for the projection. On the complement
the projection and clipping argument following \eqref{eq:budgettail}
extends the estimate for the chosen $E$ to every compatible
residue. On either exceptional set the final radius is at
most $S^3$ and the target norm at most $\sqrt L$. Hence
\[
 e'_{\rm err}\le e_{\rm err}+1/S+4/u+
2S^{-9}(S^3+2\sqrt L)+2/S\le e_{\rm err}+10/S .
\]
The $S^{30}$ height increase is absorbed by $u\ge S^{60}$.

This proves \eqref{eq:sharpstep}.
\end{proof}
\begin{proposition}[Height of a single smoothed function]
For\label{res:kerbump} $j_0/2\le u\le4a$ and the modulus $Q'$ of
\eqref{eq:qenlarged}, the function $\psi(y/u)$ at depth one
satisfies \eqref{eq:sharpbump} with $C=10$.
\end{proposition}
\begin{proof}
Start with $\psi_0$ at $b^6$ as in Lemma~\ref{res:skerinitial}.
By \eqref{eq:qenlarged} and the choice of $b$,
\[
 \max\{\log Q',6\log b\}\le\max\{2m\ell^2,144\ell\}\le S^{1/4}.
\]
Thus the modulus bound of Lemma~\ref{res:kerstep} holds both
in the descent from $Q'$ and in the cycles at $b^6$.
Set $E(e,q_0)=B-A(e)\log q_0$ and
$E(\mathcal Pe,q)=B'-A(\mathcal Pe)\log q$. Since $q_0=Db$,
Lemma~\ref{res:kerstep} gives
\[
 E(\mathcal Pe,q)-E(e,q_0)
 \le A(e)\log b+A(\mathcal Pe)\log(D^2/q)+O_M(uL^{O(1)})
 \ll_M uL^{O(1)}
\]
by $D^2\le q$, $A(e)\le2u$ and $\log b\le24\ell$.
Starting at $q^{(0)}=Q'$, replace $q$ by
$b\lfloor\sqrt q\rfloor$ while $q\ge b^4$. After $i$ replacements,
\[
 \log(q^{(i)}/b^2)\le2^{-i}\log(Q'/b^2)\le2^{-i}S^{1/4}.
\]
Since $N\ge4L$ and $\log S\le L$,
\[
 2^{-N}S^{1/4}\le\exp(-(4\log2-1/4)L)<2\log b.
\]
Thus the first $r$ for which $q^{(r)}<b^4$ satisfies $0\le r\le N$.
At every earlier step $q^{(i+1)}=b\lfloor\sqrt{q^{(i)}}\rfloor$
is exactly the input modulus of Lemma~\ref{res:kerstep}
for output $q^{(i)}$.

The final modulus lies in $[b,b^4)$, since
$b\lfloor\sqrt q\rfloor\ge b^3$ whenever $q\ge b^4$.
Every decrease used below goes from $b^6$ to a side
$q_*\in[b,b^4]$. Thus
\[
 q_* S^{20}\le b^6,\qquad q_*\ge4PS^{20},\qquad
 d\log(b^6 q_*)\le S^2 .
\]
Apply \eqref{splitcost} at zero and delete the zero entry on
the larger box, adding at most $2S^{30}$ and $2/S$ to the
height and error. For each missing iteration
use the cycle
\[
 b^6\xrightarrow{\text{reduction}}b^4
 \xrightarrow{\mathcal P}b^6,
 \qquad q=b^6,\quad D=b^3,\quad Db=b^4 .
\]
If the descent has length $r$, use $N-r$ such cycles.
Each cycle adds at most $uL^{O(1)}$ in excess and $12/S$
in error by \eqref{eq:sharpstep}. After one more decrease
from $b^6$ to $q^{(r)}$, apply that estimate in reverse
order along the recorded moduli. Thus the terminal function
at $Q'$ is $\mathcal P^{N}\psi_0$, and the total increase in
error is at most
\[
 \frac{12(N-r)+2+10r}{S}\le\frac{12N+2}{S}.
\]

Here are explicit bounds to check the induction and the order of
the choices.
At $b^6$ the height is $O_M(uL^4)$.
Indeed the
iteration contributes $O_M(uL^4)$, the three inputs after scaling
contribute $O_M(u^2L^4)$, and the remainder in
\eqref{eq:bandheight} is $O_M(u^2L^4)$ before division by $u$.

The factors $16,\xi^{-1}$ are fixed.
In an increase with
$B\le uS$, $e_{\rm err}\le S^{-1/2}$ the two remainders
after division by $Ku$ satisfy
\[
 \begin{aligned}
 \frac{K^2(uf_0(P)+4)(u+uf_0(P)+4)\log D}{Ku}
     &\ll Ku S^{-1/4},\\
 \frac{K^3R^2\log(4dK^2R)}{Ku}
     &\ll_M uL^7 ,
 \end{aligned}
\]
using $f_0(P)\le4S^{-1/2}$ at the selected prime,
$R\ll uL^2$ and $\log u\le L$.

We have $A(e)\log b\ll uL$. For each decrease of side the excess,
including deletion of the larger box after splitting at zero, is at most
$2S^{30}+6A(e)\log b\ll uL$. After $j\le N$ increases and the
intervening decreases the height and error are therefore bounded by
\[
 2u S^{1/4}+O_M(uL^4+(j+1)uL^7),\qquad
 \frac{900/\xi+12(j+1)}{S}.
\]
These are below $uS$ and $S^{-1/2}$ for large $m$, since
$N=O(L)$ and $L\ll_B\log m$.

The excess itself is
$O_M(uL^8)$, so $C=10$ suffices in \eqref{eq:sharpbump}.
\end{proof}
\begin{proposition}[Height of the smoothed intervals]
Under\label{res:kerinterval} the modulus and precision hypotheses of Section~\ref{part:246},
the $J$ layers $\one_{i=0}C_\alpha(P_\pm)$ admit the common
modulus bound $\mathcal R$ of the first item there, with
error $m^{-30}$ and coefficient $J\int P_\pm(y)\dd y$
on $\log Q$.
\end{proposition}
\begin{proof}
Return to the logarithmic mesh of step $h=m^{-40}$.

Put
\[
 u_j=(j_0/2)e^{jh},\qquad D_\psi=\sum_s\psi(e^{sh}).
\]
For $1-\xi/8\le x\le 1+\xi/4$ we have
\[
 \psi_0(x)\ge\tfrac14,\qquad
 \psi(x)\ge\psi_0(x)-Nx/K\ge\tfrac18.
\]
The logarithm of this interval has length $\asymp\xi$, so
$D_\psi\gg\xi/h$.
Consider
\[
 P^*(y)=D_\psi^{-1}\sum_{j=j_1}^{j_2-1}\psi(y/u_j).
\]
At $y=u_i$, $i\in\mathbb Z$, we have $u(y)=i$ in the notation of
Section~\ref{part:245}. Changing indices by $s=i-j$ gives
\[
 P^*(u_i)=\sum_s\pi_s\one_{[j_1,j_2)}(i-s)=P_{j_1,j_2}(u_i).
\]
The recurrence gives $\operatorname{Lip}(\psi)\le2/\xi+N/K$.
If either $\psi(y/u_j)$ or $\psi(u_i/u_j)$ is nonzero for
$u_i\le y<u_{i+1}$, then $|(i-j)h|\le\xi+h$ and
$|y-u_i|/u_j\le e^{\xi+h}(e^h-1)$. Hence at most
$O(\xi/h+1)$ summands change on this cell, each by $O(h/\xi)$
before division by $D_\psi$. Since $P_{j_1,j_2}$ is constant there,
$E=P^*-P_{j_1,j_2}$ is $O(h/\xi)$ there. It is supported
on an interval of logarithmic
length $\le(j_2-j_1)h+2\xi+4h$ and upper endpoint $\ll u_{j_2}$, with
\[
 \|E\|_\infty\ll h/\xi^2,\quad
 \|E\|_{L^1(\dd y)}\ll u_{j_2}h/\xi^2,\quad
 \|E\|_{L^2(\dd y/y)}\ll h\sqrt{1+(j_2-j_1)h}/\xi^2 .
\]

There are $j_2-j_1=O_\kappa(m^{40}\log m)\le S$ terms,
all on the same box of side $Q'$.
We have
$D_\psi^{-1}\ll h/\xi$, so $D_\psi^{-1}\le1$ eventually.
The sum of the functions after scaling is $O(1)$ by the
overlap bound. By \eqref{eq:familydilation} the error of
each scaled summand is at most
\[
 D_\psi^{-1} L^{10}/S+1/S\le1.
\]
Write $h_J=\log_2 J$. For a nonempty
interval the geometric sum gives
\[
 D_\psi^{-1}\sum_{j=j_1}^{j_2-1}u_j
 \le \frac{u_{j_2}}{D_\psi(e^h-1)}\ll u_{j_2}/\xi .
\]
Since $u_{j_2}=e^h u_{j_2-1}$, $u_{j_2-1}\ge S^{60}$ and
$\log Q'\le S^{1/4}$, the sum of the scaled heights plus
$S^{30}+h_JS^{46}$ is $o(u_{j_2-1}^4)\le G$ for large $m$.
This verifies the height hypotheses of
Lemmas~\ref{res:skeradd} and~\ref{res:skerdyadic}.

Write $A_j=u_j\int_0^\infty\psi(x)\dd x$. The dilation by
$D_\psi^{-1}$ preserves the leading coefficient, since
\[
 D_\psi^{-1}\sum_{j=j_1}^{j_2-1} A_j
 =\int_0^\infty P^*(y)\dd y .
\]
Thus the same-input sum of the scaled bounds in
Proposition~\ref{res:kerbump} contributes at most
\[
 \log Q'\int P^*(y)\dd y
    +O\left(L^C D_\psi^{-1}\sum_{j=j_1}^{j_2-1}u_j+S^{30}\right).
\]
Here one may take $C=10$ by the preceding bounds.
The geometric sum divided by $D_\psi$ is $O(u_{j_2}/\xi)$.
Write $n_0=j_2-j_1$ and retain $h=m^{-40}$ for the mesh.
By \eqref{eq:digitpair} the change from $P^*$ to the
piecewise constant $P_{j_1,j_2}$ adds at most the preceding
$L^2(\dd y/y)$ error at every prime. Thus the error $e_0$
before splitting satisfies
\[
 e_0\ll L^{10}(n_0+1)/S+h\sqrt{1+n_0h},
 \qquad n_0 h=O_\kappa(\log m),
\]
with $\xi=1/20$ fixed.

Since
$J\le2m^6$, $S=m^{40\kappa}$ and $L\ll_B\log m$,
\[
 J(e_0+3h_J/S)+1/S
 \ll_{M,B} m^{46-40\kappa}(\log m)^{11}
             +m^{-34}\sqrt{\log m}\le m^{-30}
\]
for sufficiently large $m$. This verifies the error hypothesis
of \eqref{eq:clipfamily} before applying it at $\Theta=1$.
Since $\log Q'-\log Q=O(\ell\log m)$ and $h\log Q'=o(1)$,
the resulting height is at most
\[
 J\left(\log Q\int P_{j_1,j_2}(y)\dd y+
                 u_{j_2} L^{O(1)}\right).
\]
In fact the area change, the change of logarithm and the rounding
contribute at most
\[
 O_M\big(u_{j_2}h\log Q'+u_{j_2}\ell\log m+
 S^{30}+\lceil\log_2 J\rceil S^{46}\big)=O_M(u_{j_2}L^{10})
\]
inside the parentheses. Since $D_*=L^\kappa$ with $\kappa\ge31$
and $u_{j_2}\le a$ or $M_1$, the remainder is at most $4aD_*$
or $2M_1D_*$ respectively. Use the zero flag for the empty interval.
\end{proof}

\subsection{Total error and height}\label{part:250}
For the three families of Section~\ref{part:246} we estimate the
error separately on either side of $j_0$. Lemma~\ref{res:kerswitch}
converts the resulting integral estimate into a distance bound.

\begin{proposition}[Ordinary heights of the two lists]
For\label{res:kerordinary} the indicator arrays of the upper and lower lists
defined in Section~\ref{part:251}, take the moduli and
admissible realizations of Section~\ref{part:246} with
the common endpoints of Lemma~\ref{res:kerendpoints}. There
are rational approximations of radius at most $S^3$ and
distance at most $\sqrt k/m^2$. Their respective heights are
at most
\[
 \sum_\nu A_\nu\log q_\nu+kaE,\qquad kaE .
\]
\end{proposition}
\begin{proof}
For the upper interval the modulus $q_\nu$ depends only on $l$,
since $n_\nu=\Phi_{\lambda_l}(x_0)$. Write it as $q(l)$.
For each fixed $l$, use Proposition~\ref{res:kerinterval}
on the $J$ inputs indexed by $\alpha$. These groups are disjoint.
By \eqref{endpoint},
\[
 \sum_l J\log q(l)\int P_+(y)\dd y
 \le\sum_{\alpha,l}A_\alpha\log q(l)+2a\sum_l\log q(l).
\]
Using $\log q(l)\le m\ell^2$ and Lemma~\ref{res:skeradd}
gives
\[
 \sum_\nu A_\nu\log q_\nu+2aJm\ell^2+4kaD_*+S^{31}
 \le\sum_\nu A_\nu\log q_\nu+kaE .
\]
Indeed the three error terms divided by $kaE$ have sum at most
\[
 \frac{2m\ell^2}{JE}+\frac{4D_*}{E}+\frac1{kE}=o(1).
\]
The first term in \eqref{errswitch} is at most $J(2+4J\eta)$,
since for each $l$ only digit zero occurs.

For the lower list take the common modulus $Q_*=q(2m)$.
Use Proposition~\ref{res:kerinterval} for $P_-$ at fixed $l$,
reversing the order of the $J$ inputs. Extend by zero to
depth $2m$. Reduction modulo $P$ of any compatible tuple
modulo $P^{2m}$ preserves its product law at depth one and
cannot increase the probability of disagreement.
Use Lemma~\ref{res:skeriterate} at fixed $\alpha$ and
Lemma~\ref{res:skerbottom} for each $(\alpha,l)$.
After the three separate additions on disjoint groups,
all three bounds refer to the same ordered tuple
$(X_{\alpha,l})_{\alpha,l}$. On this tuple add and cap at
one as in Section~\ref{part:246}, obtaining
\[
 s_\nu(i,y)=\min\{1,C_l(\widetilde V_{\alpha,i}(y)/\Omega)
      +\one_{i=0}C_{J-1-\alpha}(P_-(y))+B_\nu(i,y)\}.
\]
For the middle summand the bound per group is
\[
 J\left(\log Q_*\int P_-(y)\dd y+2M_1D_*\right)
 \le 2JM_1(m\ell^2+D_*)\le 5JaD_* .
\]
Thus the three contributions, in the order displayed in $s_\nu$, are
at most $kaD_*$, $5kaD_*$ and $kM_1$. The four additions of
families and the final truncation leave height at most
$6kaD_*+kM_1+4S^{31}\le kaE$.
Indeed $D_*/E=200^\kappa\ell^{\kappa-c}=o(1)$,
$M_1/a=1/m$ and $S^{31}\le a$.
The target is $\one_{\{i<f_\nu^-(y)\}}$ with the array extended
by zero outside the mesh. We detail the error estimate.

Suppose $0<y\le j_0$. If the middle summand is positive, then
$y>j_0/3$, whence $vy>vj_0/3\ge2a\ge A_\nu$.
If the first is positive, some $\widetilde\gamma_b(y)>0$.
Since $2\le b\le m'/4-1$ and $r_\alpha\le2$,
\[
 2r_\alpha w\le L_b\le 2mw,\qquad
 vy>\frac{vL_b}{2k_0}\ge8m^2r_\alpha w>A_\nu .
\]
In either case $y>A_\nu/v>\beta_*$ and $t_\nu(vy)=0$.
Consequently, whenever either term is positive,
\[
 f_\nu^-(y)=n_\nu,\qquad B_\nu(i,y)=\one_{\{i<n_\nu\}} .
\]

For $i\ge n_\nu$ the middle summand vanishes. Each modified
parameter reaches its maximum at $L_b/k_0\le j_0$. Writing
$\gamma_b(x)=(1+8e_b-4bx/m')_+$, we obtain
\[
 \widetilde\gamma_b(y)\le
 \widetilde\gamma_b(L_b/k_0)
 =\gamma_b\left(\frac{L_b}{k_0r_\alpha w}\right)
 \le\gamma_b(x_0),
 \qquad \frac{L_b}{k_0r_\alpha w}\ge\frac2{k_0}>x_0 .
\]
The iteration preserves order in its boundary parameter, so
$\widetilde V_{\alpha,i}(y)\le V_i(x_0)$.

Now $V_i(x_0)\le\lambda_l$ by definition of $n_\nu$ for $i<m'$,
and $V_i=0$ for $i\ge m'$ by \eqref{discsquare}.
Hence $C_l(\widetilde V_{\alpha,i}(y)/\Omega)=0$ for
$i\ge n_\nu$ since $J\lambda_l=l\Omega$.
If neither additional term is positive the clipped sum is
$B_\nu$ itself. This proves agreement below $j_0$, including
$y\le\beta_*$ where the zero extension is used.

For $y>j_0$, $vy>vj_0\ge A_\nu$ and
$k_0y>k_0j_0\ge 2mw\ge L_b$. Hence $t_\nu(vy)=0$ and
\[
 \widetilde\gamma_b(y)
 =\frac{b+5}{b+1}(1-2y/L_b)_+
 =\gamma_b(y/(r_\alpha w)),\qquad
 \widetilde V_{\alpha,i}(y)=V_i(y/(r_\alpha w)).
\]
For $y>H_\alpha$, $y/(r_\alpha w)\ge m/3$, so every
$\gamma_b$ vanishes there and hence every $V_i$ does also.
At $i=0$ the target above $j_0$ is $\one_{y\le H_\alpha}$.
On $(j_0,H_\alpha]$ the extra nonnegative term can only
decrease the error after clipping at one. On $(H_\alpha,\infty)$
it is zero. Thus the squared error at digit zero is bounded
by the second line of \eqref{endpoint} summed over $l$.

For $1\le i<m'$ and $j_0<y\le H_\alpha$ write
$y^-$ for the left endpoint of its cell and $U(y)=V_i(y/(r_\alpha w))/\Omega$.
Since the indices with $V_i>\lambda_{l+1}$ form an initial
interval and $i\ge1$,
\[
 i<f_\nu^-(y)\iff i<\Phi_{\lambda_{l+1}}(y^-/(r_\alpha w))
 \iff JU(y^-)>l+1 .
\]
For $i\ge m'$ both layers vanish by \eqref{discsquare} and
$\Phi_{\lambda_{l+1}}\le m'$.
Even at an integral threshold,
\[
 C_l(u)\ne\one_{\{Ju>l+1\}}\quad\Longrightarrow\quad l<Ju\le l+1,
\]
so at most one index differs. Using $U(y)\le U(y^-)$,
$\sum_l C_l(u)=J\min(1,u)$ and $|z|^2\le|z|$ for $|z|\le1$,
the triangle inequality gives
\[
 \sum_l|C_l(U(y))-\one_{\{JU(y^-)>l+1\}}|^2
 \le 1+J\big(\min(1,U(y^-))-\min(1,U(y))\big).
\]
Write $V(y)=\min(1,U(y))$. On the mesh the resulting integral satisfies
\[
 \int_{j_0}^{H_\alpha}\!\big(V(y^-)-V(y)\big)\frac{\dd y}{y}
 \le\eta\sum_{r=L}^{I_\alpha-1}\big(V(y_r)-V(y_{r+1})\big)
 \le\eta .
\]
Summing gives
\[
 J(2+2J\eta)+Jm\{\log(2M_1/j_0)+J\eta\}
 =o(km^{-4}),
\]
since $M_1/j_0=m^{c+1}$ and division by $km^{-4}$ gives
\[
 O_c\left(\frac{m^5\log m}{J}+m^5\eta\right)
 =O_c(m^{-1}\log m+m^{-35}).
\]

Both heights are $\le G$ by the choice in
Section~\ref{sec:moduli}, since $A_\nu\le2a$ and
$\log q_\nu\le m\ell^2$. In the upper construction the
averaged error is at most $Jm^{-30}+1/S$. In the lower
construction, counting the three disjoint additions, the
common addition, the cap and the deletion, it is at most
$2Jm^{-30}+km^{-38}+6/S$. Thus in either case
$\epsilon\le 2Jm^{-30}+km^{-38}+7/S$.
The comparison prime may be chosen separately for each list,
since \eqref{errswitch} concludes with a distance over the
ground field. In particular, since $m^6\le J\le 2m^6$ and $k=J^2$,
\[
 \frac{10^4k^2(\epsilon+e_{\rm sc})\,2m\ell}{km^{-4}}
 \ll m^{12+5-24}\ell=m^{-7}\ell=o(1).
\]
Lemma~\ref{res:kerswitch} therefore gives distance at most $\sqrt k/m^2$.
\end{proof}

\subsection{The two sums over cells}\label{part:251}
The lists of Section~\ref{part:250} split $t_\nu(y)-t_\nu(vy)$ at
$H_\nu$. We use the same truncation $s_{\nu p}$ in both sums and
subtract $s_{\nu p}\log p$ once.

For an array $f$ indexed by the mesh put
\[
 C_p(f,H,s)=\sum_{\substack{0\le i<K_*\\y_i\ge3H/p}}
                  \eta\min(y_i f(i),s).
\]

For $y_i<y\le y_{i+1}$ put
\[
 f_\nu^+(i)=\one_{\{H_\nu<y\le A_\nu\}},\qquad
 f_\nu^-(i)=\one_{\{y\le H_\nu\}}\bigl(t_\nu(y)-t_\nu(vy)\bigr).
\]
Indeed $v(y_i,y_{i+1}]=(y_{i+L},y_{i+L+1}]$ if $i+L<K_*$,
and otherwise $vy>y_{K_*}\ge A_\nu$. Thus both functions
are constant on each cell. Write
\[
 U_p=\sum_\nu \{C_p(f_\nu^+,A_\nu,s_{\nu p})+
                C_p(f_\nu^-,H_\nu,s_{\nu p})-s_{\nu p}\log p\}.
\]
For $\mathcal S=\{p\text{ prime}:32cm\le p\le Z\}$, the heights give
\begin{equation}\label{cost}
 \sum_{p\in\mathcal S}a_\sigma(p)(\log p)U_p
 \le \frac{\log q}{d}\sum_\nu A_\nu n_\nu+
        O_{M,B}(ka\ell^{c+6})
\end{equation}
for the truncations of Section~\ref{part:254}.
\section{Cancellation and the common auxiliary test}\label{split:copies}
We compare the extra observations in the two sums of
Section~\ref{split:interval}. Corollary~\ref{res:jsingle} allows
us to use one auxiliary test for all independent copies.
The second comparison requires the simultaneous estimate
\eqref{eq:jkerjoint}.

\subsection{Cancellation of the extra observations}\label{part:252}
To prove \eqref{cost} we compare shifted heights at two sets of
places. Those above $\mathcal S$ give the Frobenius weights of
Section~\ref{part:251}. Those above $\mathcal Q_0$ cancel the leading
contribution of $\log N_0$ in \eqref{commonrefund}.

In this calculation a place $v'$ over $p$ includes
a choice of residue embedding, with weight $\omega_{v'}=(\log p)/d$.
Write $\mathcal V$ for the embeddings over $\mathcal S$ where
$\sigma$ acts as the $p$-power map, and $\mathcal V_0$ for all
embeddings over $\mathcal Q_0$.

\begin{lemma}[Weights of residue embeddings]
For\label{res:skerweight} $\sigma\in G$ and $p\in\mathcal S$ the two sets of places
are disjoint and satisfy
\begin{equation}\label{weightaux}
 \sum_{\substack{v'\in\mathcal V\\v'\mid p}}\omega_{v'}
     =a_\sigma(p)\log p,\qquad
 \sum_{v'\in\mathcal V_0}\omega_{v'}=\log N_0 .
\end{equation}
\end{lemma}
\begin{proof}
For sufficiently large $m$ all primes of $\mathcal S$ exceed
the prime divisors of $D_M$ and the primes of $\mathcal Q_0$
exceed $Z$. An unramified prime ideal of degree $f$ gives $f$
embeddings with the same Frobenius element, since they differ
by powers of the $p$-power map. The decomposition group acts
faithfully on the residue field, so $f=\operatorname{ord}(\sigma)$
at every $v'\in\mathcal V$. Conjugation by $G$ acts transitively
on the prime ideals above $p$ and sends Frobenius to its conjugate.
Consequently each element of the Frobenius class occurs at the
same number of ideals and each such ideal contributes the same
number $f$ of embeddings. Thus
\[
 \#\{v'\in\mathcal V:v'\mid p\}=d\,a_\sigma(p),\qquad
 \#\{v'\in\mathcal V_0:v'\mid Q\}=d
 \quad(Q\in\mathcal Q_0).
\]
Multiplication by the respective weights gives \eqref{weightaux},
since $\sum_{Q\in\mathcal Q_0}\log Q=\log N_0$.
\end{proof}

Put $s_{\nu v'}=s_{\nu p}$ on $\mathcal V$
and $s_{\nu v'}=a_2=2a$ on $\mathcal V_0$.
Use $z=dm\ell^2$ and $\epsilon=m^{-2}$.

Fix one jointly uniform tuple
$(X_{\nu,r})_{\nu,\,1\le r\le N}$ of boxes of side $Q_*$.
In the following calculation write $X=X_{\nu,r}$.
For index $\nu$ set $M_\nu=N_0 2^{e(n_\nu)}$, $v'_\nu=Q_*/q_\nu$.
By Lemma~\ref{res:skermoduli} the latter is an integer.
Write the least representatives uniquely, coordinate by coordinate, as
\[
 X=D_0+m_0\big(D_1+M_\nu(D_2+v_1 D_3)\big),\qquad
 0\le D_i<b_i,\quad (b_0,b_1,b_2,b_3)=(m_0,M_\nu,v_1,v'_\nu).
\]
The product of the four side lengths is $Q_*$. This bijection
therefore gives independent uniform digits, jointly over all
entries and copies. In particular
\[
 X=(X\bmod q_\nu)+q_\nu D_3,
 \qquad (X\bmod q_\nu)\ \text{is independent of }D_3 .
\]
The two additional observations $\Phi_1,\Phi_2$ record
respectively $D_3$ and $(D_2,D_0)$ on all inputs. Together they
record the outside digits $R_\nu$, of entropy
\[
 h_\nu=d\log(m_0v_1v'_\nu)
\]
per copy.
Let $F_0$ observe $(D_1\bmod N_0,R_\nu)$ jointly on all
inputs.
At a place of $\mathcal V$ use the local image of the sum
of the observations $(\iota_{v'}(\widetilde D_1),R_\nu)$ scaled by
$s_{\nu p}$ on each input.

Here $\widetilde D_1$ is the integral
basis lift of $D_1$.
At a place of $\mathcal V_0$ use the local
image of $a_2 F_0$.
Write $n$ for the resulting system of tests. We use the original
local origins throughout this calculation, so that
\[
 b_{v'}(P)=b_{v'}(P,n_{v'}),\qquad
 H_n(P)=\operatorname{ht}(P)-\sum_{v'}\omega_{v'}b_{v'}(P).
\]
\begin{lemma}[Contribution of the outside digits]
For\label{res:skeroutside} the $N$ independent copies and the system $n$ above, the two
observations satisfy
\begin{equation}\label{outside}
 \sum_{v'}\omega_{v'}(b_{v'}(\Phi_1)+b_{v'}(\Phi_2))
 \ge N\sum_{v'}\omega_{v'}\sum_\nu s_{\nu v'} h_\nu .
\end{equation}
\end{lemma}
\begin{proof}
For independent observations $B_j$ on disjoint blocks write $F_j=\mathcal F(B_j)$
and $F=\mathcal F((B_j)_j)$. For any centered observation $U$
and invariant flag $P$, its defining partition is fixed by $G$,
so \eqref{eq:invtrace} gives
\[
 d[U,P]=\sum_{\sigma\in G}[U,\sigma P]=d\,m(U)m(P)=0 .
\]
Thus $\Pi U=0$. By \eqref{eq:disjointmetric},
\eqref{observation} and superadditivity,
\[
 \|\boxplus_jF_j\|^2=\sum_j H(B_j)=\|F\|^2,\qquad
 [F,\boxplus_j F_j]\ge\sum_j[F,F_j]=\|F\|^2 .
\]
Hence $F=\boxplus_jF_j$. Apply this identity to the independent
inputs for $\Phi_1,\Phi_2$ and, on $\mathcal V_0$, for $F_0$.
On a single input the local observation refines both $D_3$
and $(D_2,D_0)$. By \eqref{observation} their pairings with
its scaled flag sum to
\[
 s_{\nu v'}d\big(\log v'_\nu+\log(m_0v_1)\big)=s_{\nu v'}h_\nu .
\]
By \eqref{eq:disjointmetric} these pairings add over the inputs.
Now use \eqref{rayineq} at each place and sum with weights $\omega_{v'}$.
\end{proof}

Let $P_+,P_-$ here denote the sums of the realizations on $X\bmod q_\nu$
and $X$, respectively. By Proposition~\ref{res:kerordinary} each copy has
approximation radius $R=S^3$, distance error $\epsilon\sqrt k$
and respective height bounds
\[
 D_+=\sum_\nu A_\nu\log q_\nu+kaE,\qquad D_-=kaE .
\]

In particular $E$ here is the function error $\ell^c$.
For $v'\mid p$ in either set put
\[
 C^+_{\nu v'}=C_p(f_\nu^+,A_\nu,s_{\nu v'}),\qquad
 C^-_{\nu v'}=C_p(f_\nu^-,H_\nu,s_{\nu v'}).
\]
We first prove that there are rational approximants $Y_\pm$ with
\begin{align}
 \operatorname{dist}(Y_\pm,P_\pm)&\le 4C_M(\epsilon+T_1^{-1})\sqrt{kN},\notag\\
 N^{-1}H_n(Y_\pm)&\le D_\pm-\sum_{v'}\omega_{v'}\sum_\nu
 C^\pm_{\nu v'}+
 O\left(k\sum_{v'}\omega_{v'}\left(
 \frac{\beta_*}{T_1}+C_M\epsilon\bar s_{v'}\sqrt z\right)+\frac{E_1}N\right),
 \label{twoheight}
\end{align}
where $\bar s_{v'}=2ma/p$ on $\mathcal V$, $a_2$ on $\mathcal V_0$.
Here $T_1$ is the first inner scale in \eqref{eq:innerlevels} and
$E_1=(N R T_1\log(\beta_*G_1))^{c_0}$, with $R$ the radius bound,
$G_1$ the inner height bound and $c_0$ fixed. In particular the
shift is applied before eliminating the height.

\paragraph{Why both approximations admit the same shift.}
Fix a place, suppress its subscript,
and put $\Omega_\nu=m_0M_\nu$. For $\mathfrak p=\ker\iota_{v'}$
take the ideal
\[
 \mathfrak n=
 \begin{cases}
 m_0\mathfrak p&v'\in\mathcal V,\\
 m_0N_0\OO_M&v'\in\mathcal V_0 .
 \end{cases}
\]
For a box $W$, automorphism $\tau$ and independent auxiliary
observation $B$ the test on one entry is the partition given by
\[
 \left(\tau\widetilde W\bmod\mathfrak n,\
             \lfloor W/\Omega_\nu\rfloor,\ B\right).
\]
\begin{lemma}[Equality of the two local partitions]
For\label{res:skerpartition} $(W,\tau,B)=(X\bmod q_\nu,1,D_3)$ and $(X,\sigma,*)$,
where $*$ has one value, the displayed partitions coincide.
They record $R_\nu$ together with $\iota_{v'}(\widetilde D_1)$
on $\mathcal V$ and $D_1\bmod N_0$ on $\mathcal V_0$.
\end{lemma}
\begin{proof}
Write $X_+=X\bmod q_\nu$ and $X_-=X$. Since
$0\le D_0+m_0D_1<\Omega_\nu$ coordinatewise,
\[
 \lfloor X_+/\Omega_\nu\rfloor=D_2,\qquad
 \lfloor X_-/\Omega_\nu\rfloor=D_2+v_1D_3.
\]
With $B=D_3$ and $B=*$ respectively, the last two observations
therefore recover exactly $(D_2,D_3)$. Reduce the first
observation modulo $m_0\OO_M$ and undo $\tau$ to recover $D_0$.

Subtract the known contributions of $D_0,D_2$ and, for $X_-$
only, $D_3$. Writing $\mathfrak n=m_0\mathfrak a$, use the
additive isomorphism
\[
 \OO_M/\mathfrak a \longrightarrow m_0\OO_M/\mathfrak n,
 \qquad u\longmapsto m_0u .
\]
Its inverse recovers $\tau\widetilde D_1\bmod\mathfrak a$.
At a
place in $\mathcal V$ what remains is
$\iota_{v'}(\widetilde D_1)$ or its $p$th power.
These determine
one another.
At a place in $\mathcal V_0$, the automorphism
is invertible modulo $N_0\OO_M$ and the integral basis recovers
$D_1\bmod N_0$.

Conversely these data recover the test.
In
particular the equality is of partitions, even when $m_0$ is
not a unit at the chosen place.
\end{proof}

\subsection{A common auxiliary test for all copies}
Write $T=T_1$, $\beta=\beta_*$, $\lambda=C_M$. Fix either sign
and write $P_i$ for its whole list in copy $i$, $t_{iv'}$ for
the weighted observation of Lemma~\ref{res:skerpartition} before local mapping.
Write $b_{v'}(x;u)$ for the pairing with the local image of $u$.

We shall construct a centered
test $r_{v'}$ on independent uniform coordinates with
\begin{align}
 b_{v'}(P_i;t_{iv'}\boxplus r_{v'})&\ge
 \gamma_{v'}:=\sum_\nu C^\pm_{\nu v'}-k\beta/(2T),\label{eq:singlelower}\\
 \|t_{iv'}\boxplus r_{v'}\|,\ \|r_{v'}\|&\le
 L_{v'}:=10\min(\bar s_{v'},\beta T)\sqrt{kz}.\notag
\end{align}
Here and below our tests on independent coordinates have
zero invariant component. The size conditions on this application
include, for a fixed exponent $c_0$ and side $q'$ of $W$,
\[
 T^{c_0}(\mathrm N\mathfrak n)^{1/d}\le\Omega_\nu,\quad
 T^{c_0}\Omega_\nu\le q',\quad
 Y^n(\beta T)^{c_0}\le q',\qquad d\log q'\le z\le T .
\]
The first two follow from
$(\mathrm N\mathfrak n)^{1/d}\le m_0\max(p,N_0)$,
$M_\nu=N_0 2^{e(n_\nu)}$ and $q'/\Omega_\nu\ge v_1$,
with the exponents of Section~\ref{sec:moduli}.
The depths are $1$ and $2m$ for the upper and lower lists.
In both cases $k=J^2\le\mathcal T$ and
$d\log q'\le d\log Q_*\le dm\ell^2=z\le T$.

The auxiliary
integer vanishing at the place can be taken to be $p$ when
$p\mid N_0$.
On $\mathcal V$ Lemma~\ref{res:skermultiplier} below gives $\pi$
with $\mathfrak n\subseteq(\pi)$ and the houses of $\pi,\pi^{-1}$
bounded by $T$.
For clarity, since $N_0\ge X_0\ge4Z$, the required ratios satisfy
\[
 \frac{\Omega_\nu}{(\mathrm N\mathfrak n)^{1/d}}
 \ge 2^{e(n_\nu)}\ge\mathcal T^C,\qquad
 \frac{q'}{\Omega_\nu}\ge v_1\ge\mathcal T^C,\qquad
 \frac{q'}{Y^n}\ge\frac{X_0}{Y^{2m}}\ge(\beta\mathcal T)^{C(2m+2)} .
\]
Since $T=\mathcal T^{20}$ and $\beta\ge1$, $C\ge20c_0$
suffices for these three conditions. The logarithm of the
number of possible values of $B$ is $d\log v'_\nu$ or zero,
in either case at most $z$. On $\mathcal V$ the choice below
gives either $s_\nu=0$ or
\[
 \beta/\mathcal T\le s_\nu\le mA_\nu/p\le 2ma/p.
\]
On $\mathcal V_0$ use $s_\nu=2a$. In both cases every nonzero
cap lies in $[\beta/T,\beta T]$, since $2a\le y_{K_*}\le
\beta\mathcal T$ and $2m\le p$ on $\mathcal V$. Crucially \eqref{eq:singlelower} holds for
\emph{every} independent realization of the auxiliary test.
Take the same $r_{v'}$ for all $i$.

\paragraph{The test on one list.}
The minimum in \eqref{eq:singlelower} comes from the difference
of two arrays. Suppress $v'$ and write $s_\nu=s_{\nu v'}$,
$s_0=\min(\bar s_{v'},\beta T)$. In each entry let $f_i$ be
its integral depth on the cell $(y_i,y_{i+1}]$ and $H$ its
upper endpoint bound. Its original array is
$A_m=\one_{m<f_i}$ there. Put
\[
 u_i=\begin{cases}
 \min(y_i,s_\nu/f_i)& f_i>0,\quad y_i\ge3H/p,\\
 0&\text{otherwise},
 \end{cases}\qquad
 B^{(j)}_m=(f_i-m-j)_+u_i/s_\nu\quad(j=0,1)
\]
on that cell. If $s_\nu=0$, set both arrays and both auxiliary
terms to zero, retaining the original realization in $P_i$.
Then $C_p(f,H,0)=0$. If all weights vanish, the formula
\eqref{eq:actualr} below still gives $r(G)=s_0U(G)$ and
$t_{iv'}=0$. By independence,
$b_{v'}(P_i;r(G))\ge[P_i,r(G)]=0$ by \eqref{rayineq} and
\eqref{eq:disjointzero}. This proves the pairing bound in
this case.

\begin{lemma}[Truncated cell sums from consecutive layers]
For\label{res:skerstairs} integral depths $f_i\ge0$ and truncation $s_\nu\ge0$, both arrays
$B^{(j)}$ decrease weakly in $m$ and take values in $[0,1]$.
They satisfy \eqref{eq:twostairs}.
\end{lemma}
\begin{proof}
The bounds follow from $f_i u_i\le s_\nu$. On each cell
$s_\nu(B_m^{(0)}-B_m^{(1)})=u_i\one_{m<f_i}$, including
$s_\nu=0$. Summing with measure $\dd y/y$ gives
\begin{align}
 s_\nu\big(\langle A,B^{(0)}\rangle-m(B^{(1)})\big)
 &=s_\nu\sum_i\eta\sum_{m<f_i}
       \big(B^{(0)}_m-B^{(1)}_m\big)\big|_{(y_i,y_{i+1}]}\notag\\
 &=\sum_i\eta f_i u_i=C_p(f,H,s_\nu).
 \label{eq:twostairs}
\end{align}
Here $m(B)$ denotes total mass.
\end{proof}

\begin{lemma}[A multiplier in the prime ideal]
For\label{res:skermultiplier} $v'\in\mathcal V$, let $\mathfrak p=\ker\iota_{v'}$.
There is a nonzero $\pi\in\mathfrak p$ with
\[
 |\tau\pi|\asymp_M(\mathrm N\mathfrak p)^{1/d}
 \quad(\tau:M\hookrightarrow\C),\qquad m_0\mathfrak p\subseteq(\pi),
\]
where the integer $m_0$ can be fixed independently of $v'$.
\end{lemma}
\begin{proof}
Put
$b=(\mathrm N\mathfrak p)^{1/d}$.
Two vectors in
$\{0,\ldots,\lfloor b\rfloor\}^d$ agree modulo $\mathfrak p$.
Their difference $\pi\ne0$ has house $\ll_M b$, and since
$|N_{M/\Q}\pi|\ge b^d$ each conjugate has absolute value
$\gg_M b$.

Thus $(\pi)=\mathfrak p\mathfrak b$ with
$\mathrm N\mathfrak b\ll_M1$.
The additive group $\OO_M/\mathfrak b$ has order
$\mathrm N\mathfrak b$, hence
$(\mathrm N\mathfrak b)\OO_M\subseteq\mathfrak b$.
Choose $m_0$ initially divisible by every positive integer
up to the fixed bound for $\mathrm N\mathfrak b$ and by
the field integers already required. Then
$m_0\mathfrak p\subseteq\mathfrak b\mathfrak p=(\pi)$.
\end{proof}

At $\mathcal V_0$ take $\pi=p$, so
$\mathfrak n=m_0N_0\OO_M\subseteq(p)$.
In both cases $\iota_{v'}(\pi)=0$. The houses of $\pi$
and its inverse are at most $T$ for large $m$, since
$(\mathrm N\mathfrak p)^{1/d}\le p\le4Z\le\mathcal T$
and $T=\mathcal T^{20}$.
All coefficient operations below are in the basis specified by
the sign, including multiplication by $\pi$.

\paragraph{Auxiliary boxes.}
For each entry write $q'$ for its side. Choose the exponent
$c_S\ge1000$ for the local change of test below. Choose
$c_H\ge3c_S$ to cover the realization bounds at that precision,
and take $c_0\ge c_H+12c_S+316$.
\begin{lemma}[Auxiliary sides for a single list]
Under\label{res:skerboxes} the preceding bounds on $q'$ and $c_0$, there exist a common
integer $h$ and positive integer sides $D,Q_1$ for each entry with
$\Omega_\nu T^{50}\le D$ and
\begin{align*}
 T^{41}\le h\le2T^{41},\qquad
 Q_1T^{41}\le q',\quad T^{44}hD\le q',\quad
 q'&\le2DT^{12c_S+265},\\
 Y^n(\beta T^3)^{c_S}\le Dh^2,\qquad
 Dh^2 T^{3c_S}&\le Q_1 .
\end{align*}
\end{lemma}
\begin{proof}
Take
\[
 h=\lceil T^{41}\rceil,\qquad
 D=\left\lfloor q'/T^{12c_S+265}\right\rfloor,\qquad
 Q_1=\lfloor q'/T^{41}\rfloor .
\]
Since $q'\ge T^{c_0}$ and $c_0-12c_S-265\ge c_H+51$,
both arguments of the floors exceed two. Thus
\[
 \frac{q'}{2T^{12c_S+265}}\le D\le\frac{q'}{T^{12c_S+265}},
 \qquad \frac{q'}{2T^{41}}\le Q_1\le\frac{q'}{T^{41}} .
\]
Multiplying by $T^{82}\le h^2\le4T^{82}$ gives
\[
 Dh^2 T^{3c_S}\le 4q'T^{-9c_S-183}\le Q_1,\qquad
 Dh^2\ge q'T^{-12c_S-183}/2\ge Y^n(\beta T^3)^{c_S}.
\]

Indeed $q'\ge Y^n(\beta T)^{c_0}$ and $\beta\ge1$ give
\[
 \frac{q'T^{-12c_S-183}}{2Y^n(\beta T^3)^{c_S}}
 \ge\tfrac12 T^{c_0-15c_S-183}\ge1 .
\]
In fact $Dh^2\ge Y^n(\beta T)^{c_H}$, since
$c_0-12c_S-183\ge c_H+133$ and $\beta\ge1$.
Thus both auxiliary sides admit this lower bound, while
$d\log(Dh^2)\le d\log Q_1\le d\log q'\le T$.
The floor bounds and $q'/\Omega_\nu\ge T^{c_0}$ give
\[
 \begin{aligned}
 Q_1T^{41}&\le q',&
 T^{44}hD&\le2q'T^{-12c_S-180}\le q',\\
 q'&\le2DT^{12c_S+265},&
 D/\Omega_\nu&\ge\tfrac12 T^{c_0-12c_S-265}\ge T^{50}.
 \end{aligned}
\]
\end{proof}

With the sides of Lemma~\ref{res:skerboxes}, use
Section~\ref{sec:layers} at scale $T^3$ to realize the two
arrays on sides $Q_1,Dh^2$ by
$J_0,J_1$, respectively. They are decreasing, bounded by one
and constant on the original cells, so \eqref{rectsum} applies.

We specify a common tolerance for the first couplings, since
the original flag in $P_i$ has already been chosen.
Write
$T'=T^3$, $\tau_S=(T')^{-4a_S-4}$ with $a_S\ge1000$
as in the local change below.
Choose $a_*\ge a_S$ in
Section~\ref{sec:moduli}.

Denote by $D_{\rm rect}$ the
parameter $U_*^{4a_*+100}$ there, distinct from the side
$D$.
In the application over $\Q$ in
Section~\ref{sec:saveprime}, use instead the scalar
precision of Section~\ref{sec:primes} with
$b=b_{\rm f}=6c_{\rm h}+36$, where $c_{\rm h}$ denotes the
exponent $c$ of Section~\ref{sec:highproof}. Choose it so that
$40b>6a_S+100$. Thus $40b$ is the exponent denoted by $c$
in Section~\ref{sec:saveprime}.
Set
\[
 \tau''=\begin{cases}
    D_{\rm rect}^{-4}&\text{at the scales of \eqref{eq:innerlevels}},\\
    (T^{40})^{-4b-4}&\text{in Section~\ref{sec:saveprime}} .
 \end{cases}
\]
Thus $\tau''\le\tau_S\le T^{-40}$. Take $c_S\ge4a_S+140$
and in the scalar application also $c_S\ge160(b+1)+100$.
For $Q=q',Q_1,Dh^2$ we then have
\[
  16kdY^n/Q\le16kd(\beta T')^{-c_S}\le\tau'' .
\]
Indeed $16kd\le T^3$ for large $T$. In the first case
$\beta\ge U_*^{20a_*+2000}$ and
$\tau''=U_*^{-16a_*-400}$, so $T^3\beta^{-c_S}\le\tau''$.
In the scalar case $Y=Y_{\rm sc}$ and
$T^3(T')^{-c_S}=T^{3-3c_S}\le T^{-160(b+1)}=\tau''$.
This allows
full periods on all the inputs, even with an additional
coupling for each translated input.

For the original flag
use its given realization estimate on these periods.
For
the two new arrays use the same rectangle parameter on
their own sides.
In the first case the rectangle lower
bound follows from $c_S\ge C_0$ and the left endpoints
$\le\beta T$, and in the scalar case we include the fixed
side exponent of Section~\ref{sec:primes} in $c_S$.

Take the maximum of the height bounds for the three sides
before choosing the prime mass. The maps for the original
array stay fixed. For each sign and place fix one auxiliary
tuple $G$ independent of the entire list of copies. To
compare it with any other placement independent of copy $i$,
include the extra observation $B$ of that copy in the input.
Both joint laws are products with the same uniform law on
the auxiliary tuple. On a common finite refinement match
the fibres at each value of the input and auxiliary tuple.
The resulting permutation fixes the input and transports the
two placements into one another. Equivariance fixes $P_i$
and $t_{iv'}$ and transports the auxiliary test. Thus one
choice of $G$ works for all $i$, although the permutations
used in the comparisons may depend on $i$.

In the ordinary comparisons below we estimate redraws at
tolerance $\tau''$ separately from wraps. For the local
change use the continuity estimate from this first coupling
to the one at tolerance $\tau_S$. Only the auxiliary
flags enter that change.

Denote the independent
auxiliary uniform vectors, taken for every entry, by
\[
 G=(U,V,B,L),\qquad
 \text{respective sides }Q_1,\ h^2,\ h,\ D .
\]
With coordinatewise representatives put
$Y_G=D((V+B)\bmod h^2)+L$. This is uniform of side $Dh^2$,
independent of $U$. The required auxiliary flag is
\begin{equation}\label{eq:actualr}
 r(G)=\left(
    \left(\mathop{\boxplus}_\nu s_\nu J_{0,\nu}(U_\nu)\right)
    \boxplus
    \left(\mathop{\boxplus}_\nu s_\nu J_{1,\nu}(Y_{G,\nu})\right)
      \right)\boxplus s_0 U(G),
\end{equation}
where $U(G)$ denotes full partition, as distinct from the
first auxiliary vector.
\begin{lemma}[Norm of the common auxiliary test]
For\label{res:skernorm} every independent placement of $G$, the test $r(G)$ in
\eqref{eq:actualr} has zero invariant projection and satisfies
\[
 \max\{\|r(G)\|,\ \|t_{iv'}\boxplus r(G)\|\}\le10s_0\sqrt{kz}
\]
for every copy $i$.
\end{lemma}
\begin{proof}
By construction each realization is equivariant and has
zero invariant projection. The full partition $U(G)$ and
the observations in $t_{iv'}$ have zero invariant projection
by \eqref{eq:invtrace}, as in Lemma~\ref{res:skeroutside}.
Apply Proposition~\ref{res:sflsplit} to the indicated sums.

For $j=0,1$ the norm of $J_{j,\nu}$ on its uniform input
equals its norm after reduction at any good auxiliary prime $P$.
In \eqref{eq:digitpair} the squared norm of the target is
\[
 \sum_{m<n}\int_1^P (B^{(j)}_m)^2\,\frac{\dd y}{y}
 \le n\log P\le n\log Y\le\log q'\le z .
\]
Here $n$ is the depth of the respective list and in the scalar
application $Y=Y_{\rm sc}$. The realization error is at most one.
Thus $\|J_{j,\nu}\|\le2\sqrt z$. By \eqref{eq:disjointmetric}
the two sums in \eqref{eq:actualr} together have norm at most
$4s_0\sqrt{kz}$.
The entropy of $G$ is at most $4kz$,
since each of its four sides is at most $q'$ and
$d\log q'\le z$.

The observation defining $t_{iv'}$ in one entry is a function
of the input and the independent extra index, each of entropy
at most $z$. Consequently
\[
 \|t_{iv'}\|^2\le 2z\sum_\nu s_\nu^2\le2kzs_0^2,\qquad
 \|r(G)\|\le (4+2)s_0\sqrt{kz}.
\]
The triangle inequality now gives the claimed constant $10$.
The same digit norm estimate as above applies to each original
indicator array. In particular, for the sum on one copy,
\[
 \|P_i\|^2\le k(\sqrt z+1)^2\le4kz\le4T^2 .
\]
\end{proof}

\paragraph{From translation to observation.}
For fixed copy $i$ write $P=P_i$, $X_\nu$ for the original
input of side $q'$ and $E_\nu$ for the independent extra
index set in its observation. Use the local pairing $b=b_{v'}$.
Put
\[
 \begin{gathered}
 e=T^{-30},\qquad \eta_S=k\beta/T^3,\qquad u=8T^{-40}+2\tau'',\\
 \Phi=\sqrt{3u^{3/4}+2Tu},\qquad F=\sqrt{H_2(30T^{-40})+60T^{-39}} ,
 \end{gathered}
\]
where $H_2$ is binary entropy and $0\le\tau''\le T^{-40}$
is the common tolerance just specified.
The norm estimates in \eqref{eq:singlelower} are
Lemma~\ref{res:skernorm}. We compare the pairings in two steps.
\begin{enumerate}
\item On independent uniform lists $U,Y$ of sides $Q_1,Dh^2$,
replace $U$ by $U-\pi Y\bmod Q_1$ in the two realization
sums of \eqref{eq:actualr}, keeping the second sum fixed.
The distance of the local images is at most $\eta_S$.
Using this estimate we construct uniform vectors $Y_0,X''$ of sides $D,q'$,
respectively, with $(X'',Y_0,E,G)$ jointly uniform and
\[
 X=X''-\pi Y_0\bmod q'.
\]
Put
\[
 t''=\boxplus_\nu s_\nu U(X''_\nu).
\]
By Lemma~\ref{res:skerstairs} and the transport calculation below,
\begin{align*}
 \sum_\nu C^\pm_{\nu v'}-b(P;t''\boxplus r(G))
 &\le ks_0\{10^4\sqrt{2T}(e+\Phi)+400eT^2\}\\
 &\quad+3T\{\eta_S+ks_0(20e+20\Phi)\}\\
 &\quad+k(70e+40\Phi)10s_0\sqrt{kz}.
\end{align*}
We apply the auxiliary shift inside the realization sums before
introducing the full partition of $G$.
\item Lemma~\ref{res:skerboxpair} below gives
\[
 b(P;t''\boxplus r(G))-b(P;t_{iv'}\boxplus r(G))
 \le 200k^2s_0eT+6Tks_0 F.
\]
Its scale requirements are
$T^{50}(\mathrm N\mathfrak n)^{1/d}\le\Omega_\nu\le DT^{-50}$.
The triangular substitution $(X'',Y_0)\mapsto(X,Y_0)$ is a
bijection. In particular the original $X$ is independent of
$Y_0$ even though $X''$ and $X$ need not be independent.
\end{enumerate}
We prove the two comparisons below and add the errors in
Corollary~\ref{res:jsingle}.

\paragraph{The shift and its error.}
Independently in each entry choose fresh uniform $Y_0$ of side
$D$ and put
\begin{align*}
 Y&=DV+Y_0,& W&=DB+L-Y_0\bmod hD,\\
 Z&=X+\pi Y-U\bmod q',&
 X''&=Z+U-\pi DV\bmod q'.
\end{align*}
\begin{lemma}[Uniformity under the auxiliary translation]
Each\label{res:skershift} of $(Z,G,Y_0)$ and $(Z,U,Y,W)$ is jointly uniform,
and $X''=X+\pi Y_0\bmod q'$. The permutation $\gamma$ fixing
$Z,U,W$ and sending $Y$ to $Y^*=Y+W\bmod Dh^2$ satisfies
\[
 \Pr(Y^*\ne Y_G)\le d/h,\qquad
 \Pr(\gamma X\ne X-\pi W\bmod q')\le d/h
\]
in each entry.
\end{lemma}
\begin{proof}
For fixed $(G,Y_0,E)$ both $Z=X+\pi Y-U$ and
$X''=X+\pi Y_0$ modulo $q'$ are translates of the
independent uniform $X$. Thus each separately has uniform
law independent of $(G,Y_0,E)$.
Conversely the digit map on $(V,Y_0,B,L)$ has inverse
\[
 (V,Y_0)=(\lfloor Y/D\rfloor,Y\bmod D),\quad
 R=(W+Y_0)\bmod hD,\quad
 (B,L)=(\lfloor R/D\rfloor,R\bmod D).
\]
Thus $(Z,U,Y,W)$ has product law.

The extra index $E$ stays independent. Holding $Z,U,W,E$
fixed, translation $Y\mapsto Y^*=Y+W\bmod Dh^2$ is a
bijection and hence gives the required permutation $\gamma$ on a common finite refinement.
In each coordinate
\[
 Y+W=D(V+B)+L+hD\,\one_{\{DB+L<Y_0\}} .
\]
Thus $Y^*=Y_G$ unless $DB+L<Y_0$ in some coordinate. Also
$\gamma X=X-\pi W\bmod q'$ unless $Y+W$ wraps modulo
$Dh^2$. Each exception has probability at most $d/h$
per entry, since the first requires a zero coordinate of $B$
and in the second $Y$ is uniform independently of $W$.
\end{proof}

\subsection{Proof of the local change of test}
We estimate the change of the first realization in \eqref{eq:actualr}, keeping the second realization fixed.
\begin{lemma}[Translation of the first realization]
Under\label{res:skerlocal} the preceding size and precision bounds, take independent
uniform lists $U,Y$ of sides $Q_1,Dh^2$. Replacing $U$ by
$U-\pi Y\bmod Q_1$ while keeping the second realization fixed
changes the local image of the sum of the two realizations in
\eqref{eq:actualr} by distance at most $\eta_S$.
\end{lemma}
\begin{proof}
Put $T'=T^3$, $k'=\lceil(T')^{60}\rceil$. For a subset $I$
of the entries set
\[
 U^I_\nu=U_\nu-\one_{\nu\in I}\pi Y_\nu\bmod Q_{1,\nu},
\]
\[
 B_I=\left(\mathop{\boxplus}_\nu s_\nu J_{0,\nu}(U^I_\nu)\right)
       \boxplus
       \left(\mathop{\boxplus}_\nu s_\nu J_{1,\nu}(Y_\nu)\right).
\]
For fixed $Y$ the map $U\mapsto U^I$ is a bijection. Thus
$(U^I,Y)$ has the original product law. In passing from $I$
to $I\cup\{\nu\}$ with $\nu\notin I$, keep both coordinates of
every other entry fixed, including the already translated ones.
It suffices to prove
\[
 d(\iota_{v'} B_I,\iota_{v'}B_{I\cup\{\nu\}})\le\beta/T',
\]
since along any increasing chain adding one entry at a time
the total is at most $k\beta/T'=\eta_S$. We fix one such
step throughout the interpolation. Only the distance bound
is summed over the steps. Their auxiliary primes and couplings
need not be chosen simultaneously.

For the moving pair write
\[
 f_m=s_\nu B_m^{(0)},\qquad g_m=s_\nu B_m^{(1)},\qquad
 d_m=f_m-g_m.
\]
We have $f_m\ge g_m=f_{m+1}$. If $s_\nu=0$ or all $d_m=0$
there is nothing to prove. Otherwise, on the support of the
differences, with $l=\max(\beta,3H/p)$,
\[
 l\le y\le H,\qquad H/l\le p/3,\qquad
 \beta/T^2\le d_m(y)\le y\quad(d_m(y)>0).
\]
Indeed, on $(y_i,y_{i+1}]$, Lemma~\ref{res:skerstairs} gives
$d_m=u_i\one_{m<f_i}$, where $f_i$ denotes the integral cell
depth. For $d_m>0$,
\[
 1\le f_i\le T,\qquad
 \beta/T^2\le\min(y_i,s_\nu/f_i)=u_i\le y_i,\qquad
 f_m\le f_i u_i\le s_\nu\le\beta T .
\]
Since $H\le\beta T$, we have $k'd_m/y\ge k'/T^3>2$ there.

Apply the weighted change in Section~\ref{sec:alternating}
at the original origin.
We check explicitly the changes
from the single interval there to this list of cells.
Write $\tau$ for the automorphism of this list. If a tilde
denotes the original integral basis lift, the translated
form at $x$ in the chosen conjugate is
\[
 \tau\widetilde U+x\tau\widetilde Y
 =\tau(\widetilde U+\tau^{-1}(x)\widetilde Y).
\]
Thus $x=0,-\pi$ gives the two required forms, and
$\iota_{v'}(-\pi)=0$ in these coordinates. Use this basis
also for the modular additions below.
For the finite-point argument use just the $p$ lifts
$0,\ldots,p-1$, whose residues are distinct.
Choose $k'$
distinct integer interpolation nodes $c_i$ in $[-k'-2,-1]$
avoiding $-\pi$. Their reductions need only be distinct
at a good auxiliary prime $P$.

The total logarithm of the sizes of the moving and
constant boxes is bounded by $2kz\le T'$, and their digit
counts including conjugates are at most $2dkn\le T'$.
Write $D_\nu$ for the entrywise value of $D$ and
$D_{\min}=\min_\nu D_\nu$. The full-period construction gives
independent uniform residues at every auxiliary prime $P$,
with redraw probability at most $dP^n/(D_{\min}h^2)$ per box.

For a fixed lift or node $x$, condition on the second
box and write $w$ for the integral vector added to the first.
The fixed basis and the house bounds give
\[
 \Pr(\text{wrap at }x\mid Y)\le
 \sum_{j=1}^d\min(1,|w_j|/Q_1)
 \ll_M(k'+T)Dh^2/Q_1 .
\]
Fix $a_S\ge1000$ sufficient for
the estimates of Section~\ref{split:exchange} and set
$\tau_S=(T')^{-4a_S-4}$.

Choose $c_S\ge 4a_S+140$,
increasing it also for the rectangle estimates.
Indeed
$Dh^2\ge Y^n(\beta T')^{c_S}$ and
$Q_1\ge Dh^2(T')^{c_S}$ give
\[
\frac{2kdY^n}{D_{\min}h^2}+O_M\left((k'+T)\frac{Dh^2}{Q_1}\right)
       \ll_M (T')^{60-c_S}<\tau_S/8 .
\]
Here $Y=Y_{\rm sc}$ in the rational application. This is
the side estimate used in place of \eqref{eq:linkside}.

For a finite lift $a$ write $Y_1$ for the moving vector of
side $Dh^2$ and $U_a=U+aY_1\bmod Q_1$ for the moving first
coordinate. The pair $(U_a,Y_1)$ is uniform on the product
by translation in each fibre. Apply the period construction
to this pair. Explicitly, for a box of side $Q$, put
$m_P=P^n$, $b=\lfloor Q/m_P\rfloor$. On $[0,bm_P)^d$
write the vector as $m_P A+R$ with $0\le R_j<m_P$.
On its complement draw $(A,R)$ afresh from the uniform law on
\[
 \{0,\ldots,b-1\}^d\times\{0,\ldots,m_P-1\}^d .
\]
This is already the conditional law on the complete periods.
Use independent replacements in distinct boxes. Under the
splitting isomorphism write $E_a,F$ for the two residue tuples.
They are independent of the retained quotients. With
multiplication taken in each conjugate coordinate, put
\[
 E=E_a-aF,\qquad E_i=E+c_i F=E_a+(c_i-a)F .
\]
Both $(E,F)$ and $(E_i,F)$ are uniform by invertibility of
the shears. In particular the quotient for the inserted
coordinate is that of $U_a$, independent of $(E,F)$.
At infinity use $(U,Y_1)$ and retain the quotient for $Y_1$.

For each comparison with a node $c_i$, the wraps at $a,c_i$
and the redraws have total probability $\le\tau_S/2$.
Outside this event $E_i$ is the actual residue tuple of
$U+c_iY_1\bmod Q_1$.
The conditional entropy in either direction
for the inserted full partition and its residue and
quotient description is at most
$H_2(\tau_S/2)+2T'\tau_S$ by recording failure, then
the missing symbol on failure.

Use the proof of \eqref{eq:linktarget} after dividing the
functions by $\beta T$.
The first coupling is that of
Section~\ref{sec:moduli}, or, over $\Q$, the full periods
in \eqref{eq:scalarname} with the precision of
Section~\ref{sec:primes}.

We give the errors before restoring the factor $\beta T$.
For the first coupling the distance, rational approximation
error and exceptional weight per datum are all
$o((T')^{-a_S})$. Indeed, at the scales of
\eqref{eq:innerlevels} each is bounded by $U_*^{-2a_*}$
as in Section~\ref{sec:moduli}, with $T'\le U_*$.
In the rational application put
\[
 e=(T^{40})^{-b},\quad t_0=(T^{40})^6,\quad
 G_*=(Gt_0/e)^4
\]
with $G$ as in Section~\ref{sec:highproof}. There are
$2k\le T'\le t_0$ terms, with multipliers $s_\nu/(\beta T)\le1$.
The rounding and addition argument there, stopped before changing
residues, gives error $\le12t_0e$ and excludes weight at most
\[
 t_0\left(e+\frac{16t_0G G_*}{e^2\Lambda}\right)\le2t_0e,
\]
by $\Lambda\ge(\beta G_*)^{40}$. Here
$40(b-6)>3a_S$ by $40b>6a_S+100$ and $a_S\ge1000$.

The addition estimates are used only for the first coupling,
with the parentheses in $B_I$. Each new residue disagrees
with its first choice with probability at most
$\tau''+\tau_S/2\le2\tau_S$, by comparison with the same lift.
Indeed keep the actual boxes fixed and draw both couplings
over them by their conditional laws on a common refinement.
For a fixed node these boxes include the translated first
coordinate. No independence of the residues at different
nodes is used.
Contraction and continuity bound the further distance by
\[
 4T'\Delta(2\tau_S,T')
 \ll_{a_S} (T')^{1-3(a_S+1)/2}+(T')^{-2a_S-1/2}
 =o((T')^{-a_S}).
\]
For an inserted observation use \eqref{eq:obsdist} through
the joint refinement. Its error before multiplication by $t$
is at most
\[
 2\sqrt{H_2(\tau_S/2)+2T'\tau_S}
 \ll_{a_S}(T')^{-2a_S-3/2}.
\]
Thus for $t=l,H\le\beta T$ the distance after restoring the
multipliers is $o(\beta(T')^{-250})$ per datum. For each fixed
insertion the excluded weight is $o((T')^{60-a_S})$ by summing
over the $k'$ nodes. The other conjugate functions of the
moving pair are zero.

Write $Z_2$ for the sum of squared function norms with the
actual weights. The quantities in the norm and insertion
estimates are now
\[
 D_1=\sum_m\int_l^H d_m(y)\dd y,\qquad
 J(t)=\sum_m\int_l^H\min(t,y)d_m(y)\frac{\dd y}{y}.
\]
At $d_m>0$ put $\omega=d_m/y$. For $Q=P^r$ the
contact order of $X^Q$ at every ordinary node modulo $P$
is $Q$. Since $\omega\le1$, the target $2\lfloor Q\omega/2\rfloor$
is attained at each node. As in Lemma~\ref{res:kermany},
the normalized score tends to $k'\omega-2>0$. Uniqueness
in \eqref{score} therefore gives the gap $k'd_m/y-2$.
Where $d_m=0$ the gap is zero. Thus the integrand in
\eqref{eq:gradednorm}, including the factor $1/2$, equals
\[
 (k')^2(f_m^2+g_m^2)-2k'yd_m+2y^2\one_{d_m>0}.
\]
The last term contributes at most
$n\int_l^H 2y\,\dd y\le nH^2$ above $(k')^2 Z_2-2k'D_1$.

In the test for \eqref{eq:exinsert} take
$\rho_m=d_m$ at the ordinary nodes and $\rho_m=\min(t,y)$
on the positive cells at insertion.
At ordinary nodes use the interlacing case of \eqref{eq:singlecell}.
At insertion the functions are $(t,0)$ at every digit. Here
the second case applies since $\rho_m\le t$ and $\rho_m\le y$.

Normalize only the two functions defining the test by
$(\beta T)^{-1}$. Their differences are then at most one.
By homogeneity in the test, multiplying the resulting estimate
by $\beta T$ restores the original functions. Throughout,
the input to the jet and $\rho_m$ retain their actual values.
In particular, on a subinterval $U$ used in \eqref{eq:singlecell},
\[
 0\le \frac{\inf_U\rho_m}{\sup U}\le1
\]
in both applications.

The other entries contribute as in \eqref{eq:planeplus}.
In particular the inserted observation of the second
coordinate at infinity pairs to zero with those entries.
At a finite lift include their full partitions when
forming the complementary pair of tests.

On each independent
block this contributes $t$ times its function mass by
\eqref{eq:digitpair}.
To treat infinity use the projective coordinate system in the proof of
\eqref{eq:ordnorm}, avoiding all of the specified directions.

Write $(a,b)_P=\sum_m\int_1^P a_m b_m\,\dd y/y$ and
$m(a)=\sum_m\int_1^P a_m\,\dd y/y$. Before deducting the
degree, the ordinary plane term is bounded below, up to the
errors below, by
\[
 (f+g,g)_P+(f,f-g)_P=(f,f)_P+(g,g)_P
 .
\]
The inserted plane term is bounded below by
$t\,m(g)+(\rho,f-g)_P=t\,m(g)+J(t)$ up to the same errors.
The quotient observations and the other conjugates of the
moving coordinate are independent of the plane, so their
contribution is nonnegative by \eqref{eq:jetincrement} and
\eqref{eq:constanttest}. With the constant entries this gives
$Z_2$ at an ordinary node and $t$ times the mass of the second
moving array and included constant entries plus $J(t)$ at
insertion, up to the subdivision and auxiliary direction errors.
The latter are bounded by
$4n\sum_m\int\rho_m d_m\,\dd y/y$ divided by $(T')^{300}$.

For $t=l,H$ recall that $T'=T^3$. Take $n$ to be the
maximum depth of the arrays.
The logarithmic width of the support is at most $\log T$.
The $2k$ arrays have depth at most $n$ and values at most
$\beta T$. Thus
\[
 Z_2\le 2kn(\beta T)^2\log T\le\beta^2 (T')^2,\qquad
 D_1\le n\beta TH\le\beta^2 (T'),\qquad nH^2\le\beta^2 (T') .
\]
Take the subdivision error below $\beta^2 (T')^{-240}/2$
per node. The auxiliary direction error above is at most
$4n^2(\beta T)^2\log T/(T')^{300}$.

The elementary tests have total weighted degree at most
$(y,f-g)_P=D_1$, where the first argument is $y$ on every
digit. Write $A_t$ for the insertion contribution just found
and put $A_t=0$ if there is no insertion. For the combined
test $\chi$ and the corresponding ideal functional $\Phi_P$,
\eqref{eq:phiplus} and the argument of \eqref{eq:exinsert} give
\[
 \Phi_P(\chi)\ge k'Z_2+A_t-D_1-(k'+1)\beta^2(T')^{-240},
 \qquad \|\chi\|\le\sqrt{Z_2}+\beta(T')^{-250}.
\]
In particular the degree is deducted just once. The lower
bound $2k'\Phi_P(\chi)-(k')^2\|\chi\|^2$ for the squared
norm differs from $(k')^2Z_2+2k'(A_t-D_1)$ on the lower
side by a quantity
\[
 \ll (k')^2\big(\beta^2 (T')^{-240}
                 +\sqrt{Z_2}\,\beta (T')^{-250}\big).
\]
For the ordinary nodes let $y_i$ be the centered rational
approximation after dilation. Put $A=\beta(T')^4$ and let
$C_A$ denote clipping at $\pm A$. Apply
\eqref{eq:budgettail} to the jointly uniform residues after
division by $\beta T$. Each of the $2k$ boxes has side
$Q\ge P^n$, so $2kd n\log P\le 2kz\le T'$. The comparison
deviation after dilation is at most
$\beta T\sqrt{T'}\le\beta T'$. As in \eqref{eq:ordinputs}, at one good prime
contraction and preservation of the weight law give
\[
 d(y_i,C_A y_i)
 \le 2d(\bar y_{i,P},B_{c_i})
      +2^{3/4}\beta T'\exp(-(T')^6/8)
 =o(\beta(T')^{-250}),
\]
where $B_{c_i}$ denotes the ideal residue datum.
The mean of $C_A y_i$ has absolute value at most
$d(y_i,C_A y_i)$ since $y_i$ is centered. Center and round
with unit spacing as in \eqref{eq:ordinputs}, obtaining $z_i$
with $|m(z_i)|\le2$. Its radius is at most
$A+d(y_i,C_A y_i)+2\le2A$, and the distance to the ideal
datum after reduction at each good prime is at most
$\beta(T')^{-190}$. For the insertion the standard deviation is at most
$t\sqrt{T'}$. At radius $\lceil\beta^2(T')^6\rceil$ the
clipping error with two units left for rounding is bounded by
\[
 \frac{\sqrt3\,t^2 T'}{\lceil\beta^2(T')^6\rceil-2}
 \le 2\sqrt3\,(T')^{-3}.
\]
Thus rounding and clipping the insertion contribute at most
three. Let $W$ interpolate the fixed $z_i$, and $W_z$ the
interpolant with the rounded observation $z$ adjoined. To compare
either norm with its ideal value, evaluate at $p$, off the
negative nodes and the possible insertions $0,\ldots,p-1,\infty$.
With $n_0$ the sum of the input radii and $G_z$ the sum of
their heights, \eqref{eq:evdefect} and \eqref{eq:evweighted}
give an exceptional weight
\[
 \ll_M n_0^2\{G_z+n_0^2\log(2n_0(k'+T))\}/\Lambda
\]
for evaluation error greater than one. Here
$n_0\le 2k'A+\lceil\beta^2(T')^6\rceil$. This weight is
below $1/10$ by the height and prime mass choices, since
$G_z$ is bounded by a fixed power of $\beta U_*$ in the
number field application and $\ll k'\beta G_*+\beta(T')^2$
in the scalar application. The comparison can be made
separately for each insertion with the same $W$.
Evaluation preserves norms. Thus by contraction the total
norm error is at most
\[
 1+k'\beta(T')^{-190}+3+o(\beta(T')^{-250})
 \le\Delta_*:=3+(k'+1)\beta(T')^{-190}.
\]
The ideal norm is at most $k'\sqrt{Z_2}+t\sqrt{T'}$.
Consequently the change of squared norm is at most
\[
 \Delta_*\big(2k'\sqrt{Z_2}+2t\sqrt{(T')}+\Delta_*\big)
 =o(\beta^2),
\]
since $k'\le2(T')^{60}$ and $\beta\ge (T')^{1000}$.
In particular, with $E_0=\beta^2 (T')^{30}$, the preceding
errors and $nH^2$ are $O(E_0)$. Put $S_z=\sum_i\|z_i\|$.
By norm preservation and approximation at a good prime,
$S_z\le k'(\sqrt{Z_2}+\beta(T')^{-190})$. The argument of
\eqref{eq:exjet} now yields
\[
 \begin{aligned}
 2D(W)&\le S_z^2-\|W\|^2\le 2k'D_1+O(E_0),\\
 \ell_s(z,W)&\ge\tfrac12(\|W_z\|^2-\|W\|^2)-\|z\|^2
 \ge k'A_t-O(E_0),
 \end{aligned}
\]
where $s$ is the insertion point and
$\|z\|^2\le(t\sqrt{T'}+3)^2=o(E_0)$.

Write $M_1,M_2$ for the masses of the first and second
moving arrays and $M_c$ for the total mass of the constant
arrays, all in the actual units of \eqref{eq:twostairs}.
Then
\[
 J(H)=D_1,\qquad J(l)=l(M_1-M_2).
\]
The two insertions in the proof of \eqref{eq:finitejetloss}
observe $Y_1$ at infinity and the translated first box
together with all constant boxes at a finite lift.
The two observations are independent and determine the
joint input.

Write $C$ for the saturated reduction of the interpolant,
$R$ for the original full partition and $R_Y,R_b^*$ for
the two observations at infinity and at $b$, respectively.
Put $O_{\rm tot}=\sum_{j<p}O_j(q'')$. For $0\le b<p$,
\eqref{eq:ordinfty} and \eqref{eq:ordlocal} give
\begin{align*}
 H[C(\bar b),R_Y]&\ge k'HM_2+O_{\rm tot}-O_M(E_0),\\
 l[C(\bar b),R_b^*]&\ge k'l(M_1+M_c)-O_b(q'')-O_M(E_0).
\end{align*}
Indeed $k'J(H)$ cancels the degree bound in the first line,
and $l(M_2+M_c)+J(l)=l(M_1+M_c)$ in the second.
The complementary observations satisfy
$R_Y\boxplus R_b^*=R$ at every $b$. Let $T^-$ be the
opposite chosen in the original product splitting, with
reduction $R^-$. Then $R\boxplus R^-=0$. Evaluation and
superadditivity give
\[
 [C(\bar b),R_Y]+[C(\bar b),R_b^*]
 \le -[C(\bar b),R^-]\le -[C,\underline{R^-}].
\]
For each $i$ use the distance comparison of \eqref{eq:ordopp}
at a prime good for $z_i$. By \eqref{eq:fixedpos} on the
independent residue coordinates and $\|T^-\|\le\sqrt{T'}$,
\[
 [z_i,T^-]\ge -(M_1+M_2+M_c)
       -O_M(1+\sqrt{T'}\,\beta(T')^{-190}).
\]
The constant test inequality before evaluation gives
$[C,\underline{R^-}]\ge\sum_i[z_i,T^-]$ as in the proof
following \eqref{eq:exreturn}. Since
$k'H(1+\sqrt{T'}\,\beta(T')^{-190})=o(E_0)$, we obtain
\begin{align*}
 H\big([C(\bar b),R_Y]+[C(\bar b),R_b^*]\big)
 &\le -H[C,\underline{R^-}]\\
 &\le k'H(M_1+M_2+M_c)+O_M(E_0).
\end{align*}
Multiply the finite inequality by $H/l$ and add the one at
infinity. Averaging over the prime subfield gives
\[
 (1-H/(lp))\sum_{j=0}^{p-1}O_j(q'')
 \ll_M (1+H/l)E_0.
\]
Here we first use any common length
$q''\ge 2\lceil\beta^2(T')^6\rceil$, so \eqref{eq:ordlocal}
covers the rounded insertions at $l,H$.
Since $H/l\le\min(T,p/3)$ and the orders are nonnegative,
\[
 O_0(q'')\le\sum_{j=0}^{p-1} O_j(q'')
 \ll_M \tfrac32(1+T)E_0\ll_M T'E_0 .
\]
By monotonicity the same bound holds for every smaller jet length.

In \eqref{eq:ordaverage} and
\eqref{eq:ordmove} take $R_0=\lceil2\beta(T')^4\rceil$,
$q''=\lceil\beta/(T')^{14}\rceil$.
Both $0$ and $-\pi$ are off the interpolation nodes.
For $a_0=-\pi$ and $s=pi\ne a_0$ the difference $s-a_0$
is integral and has valuation $w\ge1$ at $v'$. Thus
$(s-a_0)^j$ has valuation $wj$ for each jet order $j$,
and the proof of \eqref{eq:ordmove} applies verbatim with the
unramified normalization. For $s=a_0$ the distance vanishes.

Let $n_a$ be the local image of the centered evaluation
$W(a)/k'$. By \eqref{eq:ordaverage} with $L=2R_0$ there is
one $s\in\{0,p,\ldots,(q''-1)p\}$ with
\[
 I_s\le4k'R_0q''+2R_0O_0(q'')/q''.
\]
Apply \eqref{eq:ordmove} twice at this same $s$. We get
\begin{align*}
 d(n_0,n_{-\pi})^2
 &\le2d(n_0,n_s)^2+2d(n_s,n_{-\pi})^2
 \le16R_0+8I_s/k'\\
 &\ll_M R_0+q''R_0+\frac{R_0 T'E_0}{k'q''}\\
 &\ll_M \beta(T')^4+\beta^2(T')^{-10}+\beta^2(T')^{-11}.
\end{align*}
Here $\beta\ge(T')^{1000}$. At either endpoint $a$ choose the
auxiliary directions in the proof of \eqref{eq:exreturn}
away from $\bar a$ as well. Since $D_1\le\beta^2T'$,
the contribution from the comparison with the ideal interpolant
in units of $\beta$ is bounded by
\[
 \frac{\sqrt{2k'D_1+O_M(E_0)}}{k'\beta}
 \ll_M \sqrt{T'/k'}+(T')^{15}/k'.
\]
More precisely the reduction comparison in the proof of
\eqref{eq:exreturn} uses spacing $(T')^{-20}$ and a rational
approximation within $(T')^{-190}$ to $B_I/\beta$ or
$B_{I\cup\{\nu\}}/\beta$. The preceding first-coupling
estimates give these approximations at the two endpoints.
Choose the good prime separately at each endpoint. In addition
to the exceptional sets above, evaluation, distance comparison
and collisions exclude at most
\[
 1/10+(T')^{-20}+O_M((k')^2\log(2k'T')/\Lambda)<1/2
\]
by the height and prime mass choices. The houses here are
$O_M(k'+T')$. As in \eqref{eq:exreturn}, the remaining
normalized error, including removal of the mean, is at most
$(k'\beta)^{-1}+3(T')^{-20}$. Hence each endpoint error
is at most $(T')^{-9}$ in units of $\beta$. Combining with
the displacement through $s$ gives
\[
 d(\iota_{v'}B_I,\iota_{v'}B_{I\cup\{\nu\}})
 \le 2\beta(T')^{-9}+O_M(\beta(T')^{-5})\le\beta/T'
\]
for large $T$.
This proves the local change by summing over the entries.
\end{proof}
\subsection{Transport of the ordinary pairings}

Use the permutation of Lemma~\ref{res:skershift} and the local
translation estimate of Lemma~\ref{res:skerlocal}.
Write $A_0(U),A_1(Y)$ for the two scaled realization sums in
\eqref{eq:actualr} and $M(Z)=\boxplus_\nu s_\nu U(Z_\nu)$.
Let
\[
 R_0=A_0(U-\pi Y\bmod Q_1),\qquad
 T_*=(A_0(U)\boxplus A_1(Y^*))\boxplus M(Z).
\]
The ordinary realization estimates at size $2T$ used here
are as follows. In the first line $P=P(X)$, and $U(W)^-$
is an opposite supported on the block for $W$.
\begin{align*}
 [P,(R_0\boxplus A_1(Y))\boxplus M(Z)]
 &\ge\sum_\nu s_\nu\langle A_\nu,B^{(0)}_\nu\rangle
           -10^4ks_0\sqrt{2T}(e+\Phi),\\
 d(\gamma P\boxplus U(W),P\boxplus U(W))
 &\le k(70e+40\Phi),\\
 d(A_1(Y^*),A_1(Y_G))&\le20ks_0(e+\Phi),\\
 [A_1(Y^*),U(W)^-]&\ge
 -\sum_\nu s_\nu m(B^{(1)}_\nu)-400ks_0eT^2 .
\end{align*}
Here $A_\nu$ in the integral denotes the original entry array.
We verify the four estimates one entry at a time. In the
residue calculations only, $P$ denotes the auxiliary prime
and $J(X)$ denotes the original entry of $P(X)$.
Omit the factor $s_\nu$ from the test in that entry.
The realizations and the full observations have zero invariant
projection on each of the independent entry blocks. Thus \eqref{eq:disjointassoc}
and \eqref{eq:disjointmetric} give the entrywise decomposition
of the distance and, by polarization, of the pairing.
For the opposite use the product of the negative paths
in the independent $W_\nu$ coordinates.
We detail the extension of \eqref{eq:twicereduce}
to these comparisons over $M$. Put
\[
 \epsilon_0=e/100,\qquad H_0=G_1/\epsilon_0,\qquad
 \Lambda\ge H_0^{20}.
\]
Use the height and prime choices after \eqref{eq:innerlevels}
with $G_1\ge 10^4 T$ and $G_1$ large enough to bound the
radii and heights of the original and auxiliary realization
approximants at precision $\epsilon_0$.

The full partitions
and their chosen opposites have variance $\le 2T$.
For them
use \eqref{eq:gaussianround} at spacing $\epsilon_0/2$,
clipping at $H_0/40$ and centering.
The tail contributes at most
$80\sqrt3\,T/H_0$ in norm.

Thus each of the individual flags
has a centered rational approximant with error $\le\epsilon_0$
and radius and height $\le H_0/10$.

For $x=(x_1\boxplus x_2)\boxplus x_3$ let $x(P)$ denote
the same sum of the three separate reductions. Apply the
two-summand calculation after \eqref{eq:retainres} to the first
two approximants, then to the resulting approximant and
the third. Use spacing parameter $\epsilon_0$ and size
parameters $H_0,H_0^2$ respectively. At both steps the radius
is at most $3H_0/10+2\epsilon_0\le H_0/2$. The final height is
at most
\[
 3H_0/10+30\lambda(H_0+1)\log H_0\le H_0^2
\]
for large $T$, since the field is fixed.

The intermediate
height satisfies the same bound. By contraction the two
errors are at most $3\epsilon_0,5\epsilon_0$, respectively,
both before reduction and in comparison with the sums of
the separate reductions off weight $2\epsilon_0$. In particular
the last approximant $w$ satisfies
\[
 d(x,w)\le5\epsilon_0,\qquad d(x(P),\bar w_P)\le5\epsilon_0 .
\]
This includes shorter sums by inserting zero terms.

For two such expressions $x,y$, compare the final approximants
by the distance estimate at size $H_0^2$ and precision
$\epsilon_0$. Off total weight $5\epsilon_0$ we have
\[
 |d(x,y)-d(x(P),y(P))|\le(10+1+10)\epsilon_0.
\]
The same holds for the norms by taking one expression zero.
In the comparisons below the sums on either side have norms
$\le4\sqrt{2T}$ by independence or the triangle inequality
and the single-array bounds.

Expanding the pairing in squared
distances thus contributes at most $20e\sqrt{2T}$.
For one comparison of a pairing, the distance and two norms
exclude weight at most $15\epsilon_0$ in all. Intersect
with the good sets for the individual arrays on their
reference periods. The excluded weights for this fixed
number of arrays are $O(e)$, hence the intersection is
nonempty for large $T$. We may make this choice separately
for each entry and comparison, since each resulting inequality
concerns the original flags.

For the first line take independent uniform residues
$Z',U',Y'$ of $Z,U,Y$ modulo $P^n$ by full periods.
Writing $\pi_P$ for the reduction in these coordinates, put
\[
 B'=U'-\pi_PY',\qquad X'=Z'+B'.
\]
The three variables $Z',B',Y'$ are jointly uniform.
The new residues for $U-\pi Y\bmod Q_1$ and $X$ may
disagree with the required lifts. For either one the
probability is at most
\[
 2\tau''+O_M(TDh^2/Q_1+Q_1/q')\le 2\tau''+8T^{-40}.
\]
Here we allow also the wrap in $X=Z+U-\pi Y\bmod q'$.
In fact a wrap at the first side contributes
$O_M(TDh^2/Q_1)$ and at the second it contributes
$O_M((Q_1+TDh^2)/q')$.
For the latter, condition on $U,Y$
and use the independent uniform $Z$.

The first probability
is $o(T^{-40})$ and the second is $O_M(T^{-41})$.
For the initial redraws and again for the final ones the
union bound gives $3dP^n/\min(Q_1,Dh^2,q')\le\tau''/2$.
Thus the estimate includes comparison with a separately
chosen compatible uniform residue for either translated box.

We apply the realization estimate only at the original
full-period couplings. For any subsequent change between
uniform residues $E,E'$ with $\Pr(E\ne E')\le u$,
Lemma~\ref{res:intcontinuity} gives, for $0\le C\le1$
decreasing in the digit index,
\[
 d(Z_P(C,E),Z_P(C,E'))\le4\sqrt{3u^{3/4}+un\log P}
 \le4\Phi .
\]
Thus a wrap need not have probability as small as $\tau''$.

Replace $Z'$ in $X'$ by the actual residue $z_P$ of $Z$,
at a further distance of at most $4\Phi$.
Indeed, conditionally on the entire box $Z$, for every pair
of residues $r,s$ in the chosen direction,
\[
 \Pr(B'+z_P=r,\ Y'=s\mid Z)=P^{-2n},
\]
since $(U',Y')\mapsto(B',Y')$ is a bijection. In particular
$Y'$ is independent of $(Z,B')$ before any exceptional
events are removed.
Set $E=B'+z_P$. In particular $E$ is uniform and independent
of $Z$, although $z_P$ itself need not be uniform.
Apply \eqref{eq:knowndigit} at bound one with observed index
$Z$, unit multiplier one and shift $z_P$. It gives
\[
 Z_P(B^{(0)},B')\boxplus U_P(Z)
 =Z_P(B^{(0)},E)\boxplus U_P(Z).
\]
Here $U_P(Z)$ observes the entire box. By independence of
$Y'$ from $(Z,B')$ we may separate the $Y'$ term before
this equality and restore it afterwards. Thus the test
on the residue side becomes
\[
 \big(Z_P(B^{(0)},E)\boxplus U_P(Z)\big)
          \boxplus Z_P(B^{(1)},Y').
\]
Pair it with $Z_P(A,E)$. The first term gives
$\langle A,B^{(0)}\rangle$ by \eqref{eq:digitpair},
since the arrays are supported in $(1,P)$. The other
two pairings vanish by \eqref{eq:resind}. Superadditivity
therefore gives the required lower bound.

There are three array occurrences, on $X$, $U-\pi Y\bmod Q_1$
and $Y$. Each requires at most two changes of residue.
The pairing error per entry, before multiplication by $s_\nu$,
is bounded by
\[
 20e\sqrt{2T}+6(e+4\Phi)\,4\sqrt{2T}
 \le 10^4\sqrt{2T}(e+\Phi).
\]
Restore the coefficients and add on independent entries.

For the second line $X$ is uniform independently of $W$.
Draw the full periods of $X$ with randomness independent of
$W$. Its uniform residue $E_X$ then satisfies
\[
 \Pr(E_X-\pi_P\widetilde W=r\mid W)=P^{-n}
\]
for each residue $r$ in the chosen direction.
Apply \eqref{eq:knowndigit} at bound one with observation
$W$ and shift $-\pi_P\widetilde W$. The translated residue
agrees with the lift of
$\gamma X$ except for the initial redraw, the event
$Y+W\ge Dh^2$ in some coordinate, and a wrap of $X-\pi W$
of probability $O_M(ThD/q')$.

The last two probabilities sum to at most $2T^{-40}$ since
$d/h\le T^{-40}$ and $ThD/q'\le T^{-43}$. Including the
two redraws gives at most $u$.
With $U_P(W)$ present the two residue targets coincide.
For the sums with $U(W)$ the distance comparison proved
above gives, per entry,
\[
 d\big(J(\gamma X)\boxplus U(W),J(X)\boxplus U(W)\big)
 \le 21\epsilon_0+2e+4\Phi\le70e+40\Phi .
\]
Add with the same parentheses on the independent entries.

For the third line use full periods separately for $Y^*$
and $Y_G$. Their residues differ with probability at most
$d/h+2\tau''\le u$ by Lemma~\ref{res:skershift}. Hence
\[
 d(J_1(Y^*),J_1(Y_G))
 \le21\epsilon_0+2e+4\Phi\le20(e+\Phi).
\]
For the fourth line choose an auxiliary prime good for
$J_1(Y^*)$ and the comparison with the negative path on
$W$. Its reduction is the negative path in the same
splitting, by reduction of the rounded steps and passage
to the limit as in \eqref{eq:ordopp}. Write $E_*$ for
the full-period residue of $Y^*$. Then
\[
 \begin{aligned}
 [J_1(Y^*),U(W)^-]
 &\ge [Z_P(B^{(1)},E_*),U_P(W)^-]
       -20e\sqrt{2T}-e\|U(W)^-\|\\
 &\ge -m(B^{(1)})-400eT^2
 \end{aligned}
\]
by \eqref{eq:fixedpos} and $\|U(W)^-\|\le\sqrt{2T}$.
This bound requires no independence between $E_*$ and $W$.
Restore $s_\nu$ and sum in the last two estimates.

The norm bounds are $\|T_*\|\le10s_0\sqrt{kz}$ and
$\|P\|\le3T$.

To see how these inequalities combine, first dominate the
ordinary pairing by the local one on centered flags.
Replace
$R_0\boxplus A_1(Y)$ by $A_0(U)\boxplus A_1(Y)$ after local
mapping, with error $\eta_S\|P\|$.

Adding $M(Z)$ on the
disjoint block preserves this distance.
To see this let
$u$ be one full partition in $M(Z)$, with its chosen opposite,
and let $x$ be on the remaining blocks.
The curve
$t\mapsto\iota_v(x\boxplus tu)$ for signed $t$ is a line.

Indeed
its Lipschitz bound is $\|u\|$ by contraction, and pairing
with $u$ by \eqref{eq:fullray} gives the reverse inequality
by the Lipschitz bound on $b_v$.
Two such lines for $x,x'$
stay at distance $\le d(x,x')$ for all real $t$.

By convexity this distance is constant. Repeat for the independent
observations in $M(Z)$. Before applying $\gamma$, put
\[
 T_0=(A_0(U)\boxplus A_1(Y))\boxplus M(Z).
\]
Use the product coordinates $(Z,U,Y),W$ for the full line
of $W$, choosing $U(W)^-$ in this splitting. Since $X$ is
determined by $(Z,U,Y)$, both $P$ and $T_0$ are supported on
the complementary block. Hence
\[
 [U(W),T_0]=[P,U(W)]=[P,U(W)^-]=0 .
\]
The permutation $\gamma$ fixes the positive partition $U(W)$
and sends $T_0$ to $T_*$. Superadditivity after
\eqref{eq:fullray}, \eqref{rayineq} and equivariance give
\[
 b(P;T_0)\le b(P\boxplus U(W);T_0)
          = b(\gamma P\boxplus U(W);T_*).
\]
The comparison for removing $W$ is
\begin{align*}
 b(P;T_*)&\ge b(P\boxplus U(W);T_*)+b(U(W)^-;T_*)\\
 &\ge b(\gamma P\boxplus U(W);T_*)-k(70e+40\Phi)\|T_*\|\\
 &\qquad+[A_1(Y^*),U(W)^-].
\end{align*}
The first inequality uses the superadditivity along a full
line proved with \eqref{eq:fullray}, translating back by
$U(W)^-$. The second uses the translation estimate with
$U(W)$ still present, then \eqref{rayineq} and superadditivity
of the global pairing. The opposite in the return step is the
one chosen for $P$ above. We do not apply $\gamma$ to this
opposite. The terms on $U,Z$ pair to zero with it by
independence.

Replace $A_1(Y^*)$ by $A_1(Y_G)$ with error
$20ks_0(e+\Phi)\|P\|$.
Adjoin $s_0U(G)$ to the test.
Put $A_G=A_0(U)\boxplus A_1(Y_G)$ and $H_G=s_0 U(G)$.
Use the opposite of $H_G$ in the splitting of $G$ from
$(Z,Y_0)$.

Then $A_G$ is supported on the $G$ block and $M(Z)$
on the other factor. By \eqref{eq:fullparallel},
independence and superadditivity, for $D_G=A_G\boxplus M(Z)$,
\[
 0=[A_G,H_G]+[A_G,H_G^-]
 \le[D_G,H_G]+[D_G,H_G^-]\le[D_G,H_G\boxplus H_G^-]=0 .
\]
Thus $D_G$ is parallel to this line.
Since $X$ is independent
of $G$, $[P,H_G]=0$.
Hence \eqref{eq:fullforward} gives
\[
 b(P;A_G\boxplus M(Z))\le
 b(P;(A_G\boxplus M(Z))\boxplus H_G).
\]
This step requires no parallelism of $P$ in the chosen splitting.

For $0<t\le s_0$ the product path of $M(Z)\boxplus H_G$
retains $(G,(Z_\nu)_{s_\nu\ge t})$, up to endpoint conventions.
Its partition is unchanged on replacing $Z$ by $X''$ because
$X''-Z=U-\pi DV$ is known modulo the respective sides from $G$.

Above $s_0$ both paths are trivial.
The product rule therefore
gives $M(Z)\boxplus H_G=M(X'')\boxplus H_G$.
Apply \eqref{eq:disjointassoc} to move $A_G$ outside this
sum in the splitting $G,Z$ and back in the splitting
$G,X''$.
This gives
\[
 \big((A_0(U)\boxplus A_1(Y_G))\boxplus M(Z)\big)
       \boxplus s_0 U(G)=M(X'')\boxplus r(G).
\]
Both $Z$ and $X''$ are uniform independently of $G$, so the
regrouping is on the corresponding independent factors.
Subtracting the mass term in the fourth line above from the
first integral gives \eqref{eq:twostairs}, and the remaining
errors are precisely those in the first comparison.

\subsection{Return to the original box}
To finish the proof of \eqref{eq:singlelower} we return from the translated input to the original box.
\begin{lemma}[Pairing after reduction to the original box]
Under\label{res:skerboxpair} the preceding bounds on the sides and tolerances, let
$X'',Y_0$ be the uniform variables of Lemma~\ref{res:skershift}.
For an independent placement of the test $r(G)$,
\[
 b(P;t''\boxplus r(G))-b(P;t_{iv'}\boxplus r(G))
 \le 200k^2s_0eT+6Tks_0 F .
\]
\end{lemma}
\begin{proof}
Work first with one entry. Write $Q=q'$,
$\Omega=\Omega_\nu$, $b=(\mathrm N\mathfrak n)^{1/d}$ and
$c$ for the field constant, with $d\le c$ and $c^{10}\le T$.
If $(e_l)_{l\le d}$ is the original integral basis, identify
$x$ with $\sum_l x_l\tau(e_l)$, where $\tau$ is the automorphism
of the chosen sign in Lemma~\ref{res:skerpartition}.
In particular, multiplication by $\pi$ below is expressed in
this basis, while the floor acts on the coefficients. The map
\[
 \varphi(x)=(x\bmod\mathfrak n,\lfloor x/\Omega\rfloor)
\]
is defined also for vectors outside the large box.
Choose representatives for $\OO_M/\mathfrak n$ of coefficient
norm at most $t=\lceil cb\rceil$.
The pigeonhole argument of Lemma~\ref{res:skermultiplier}, now
applied to $\mathfrak n$, gives $0\ne r\in\mathfrak n$ of house
$\ll_M b$.

For $z\in\OO_M$ write $z/r=\sum_l u_l\tau(e_l)$,
$u_l\in\Q$. Then
\[
 z-r\sum_l\lfloor u_l\rfloor\tau(e_l)
   =r\sum_l\{u_l\}\tau(e_l)\equiv z\pmod{\mathfrak n}.
\]
The house and hence the maximum coefficient norm of the
remainder are $\ll_M b$, uniformly in $\tau$. Choose one
such remainder per class and take the fixed $c$ large enough
that this norm is at most $t-1$.
This leaves room for nonintegral $\Omega$ in the scalar
application of Section~\ref{sec:saveprime}. For
$w=(\bar x,j)$ put $a_0=\lceil\Omega j\rceil$ coordinatewise
and choose
\[
 a(w)=a_0+\operatorname{rep}(\bar x-\bar a_0).
\]
Thus $x-a(\varphi(x))\in\mathfrak n$ and
$\|a(w)-\Omega j\|_\infty\le t$.
By $\mathfrak n\subseteq(\pi)$ we may put
\[
 Y'=Y_0+(X-a(\varphi(X)))/\pi\bmod D .
\]
For fixed $X$ this translates the uniform $Y_0$. The inverse is
\[
 Y_0=Y'-(X-a(\varphi(X)))/\pi\bmod D,\qquad
 X''=X+\pi Y_0\bmod Q .
\]
Thus $(X,Y')$ and $(X'',Y_0)$ are related by a bijection,
entry by entry, leaving $E,G$ unchanged.

We construct an index $C$ independent of $X''$ such that
each of $(X'',C)$ and $(\varphi(X),Y')$ determines the other
up to a small error. Fix $X''=x''$, and initially use
$x=x''-\pi y_0$ without reduction modulo $Q$. Partition the
$D$-box of $y_0$ by $\varphi(x)$. For each attained value $w$,
all $x$ in its cube and residue class have
$(x''-x)/\pi$ integral.

When the full fiber is inside the
$D$-box its size lies between
\[
 a_-=\left\lceil(\Omega-2t)^d/\mathrm N\mathfrak n\right\rceil,
 \qquad a_+=(\Omega+2t)^d/\mathrm N\mathfrak n .
\]
Indeed let $\mathcal D$ be the union of the translates of
$[0,1)^d$ by the chosen representatives. The disjoint
decomposition of $\Z^d$ into cosets of $\mathfrak n$
gives, for any $z\in\Z^d$,
\[
 \R^d=\bigsqcup_{x\in z+\mathfrak n}(x+\mathcal D),\quad
 |\mathcal D|=\mathrm N\mathfrak n,\quad
 \mathcal D\subseteq[-t,t]^d .
\]
The tiles centered in the cube cover its contraction by $t$
on both faces and lie in its expansion by $t$. Comparing
volumes and using integrality for the lower bound gives the claim.

Keep entire fibers inside the $D$-box with $(x''-a(w))/\pi$
also in that box. Multiplication by $\pi^{-1}$ has coefficient
norm $\le c^3T$. If one point $y_0$ belongs to the fiber,
then every point of the full fiber and $(x''-a(w))/\pi$ are
within $c^3T(\Omega+t)$ of $y_0$ in maximum norm.
Indeed all $x$ lie in the same half-open cube of side $\Omega$,
and $a(w)$ is within $t$ of its lower corner, also for real $\Omega$.
Thus a discarded fiber lies entirely in the boundary strips
of width $\lceil c^3T(\Omega+t)\rceil$.
In each remaining fiber of size $m$ the fraction discarded
on retaining $a_-$ points is $1-a_-/m\le1-a_-/a_+$.
Counting both faces in each of the $d\le c$ coordinates
bounds the total discarded proportion by
\[
 2c^4T(\Omega+t+1)/D+1-a_-/a_+ .
\]
Enumerate all $D^d$ points with the retained groups first.
Let $J$ be the index starting at zero and $C=\lfloor J/a_-\rfloor$.
The enumeration is bijective for each $x''$, hence
\begin{align*}
 \Pr(J=j\mid X''=x'')&=D^{-d} &&(0\le j<D^d),\\
 \Pr(C=i\mid X''=x'')&=
 D^{-d}\min(a_-,(D^d-ia_-)_+) &&(i\ge0).
\end{align*}
Thus $J$ is a uniform coordinate independent of $X''$, and $C$ is
a random variable of this coordinate. Its last fiber may be shorter.
The independence assertion uses all the points before any
exceptional event is removed.

For fixed $x''$ write $w_{x''}(i)$ for the index of retained
group $i$. The indices are distinct, so we have the inverse
$i_{x''}(w)$ on these groups. Use the two maps
\begin{align*}
 (x'',i)&\longmapsto
       (w,(x''-a(w))/\pi),\qquad w=w_{x''}(i),\\
 (w,y')&\longmapsto
       (x'',i_{x''}(w)),\qquad x''=a(w)+\pi y',
\end{align*}
extending each arbitrarily on inputs outside its indicated
domain. On a retained group and in the absence of a wrap
modulo $Q$ we have $w=\varphi(X)$ and
\[
 Y_0+(X-a(w))/\pi=(x''-a(w))/\pi\in\{0,\ldots,D-1\}^d .
\]
Thus both maps succeed there, with no reduction in the
last display.

Conditionally on $Y_0$, the vector $X''$ is uniform.
In coordinate $l$ the fraction crossing a face under
subtraction of $\pi Y_0$ is at most $|(\pi Y_0)_l|/Q$.
The operator norm of multiplication by $\pi$ is at most
$c^3T$ by the house bound, so summing gives at most
$c^4TD/Q$ for a wrap. Moreover $t\le2cb$ and
$\Omega\ge T^{50}b>2t$, so
\[
 1-\frac{a_-}{a_+}
 \le1-\left(1-\frac{4t}{\Omega+2t}\right)^d
 \le\frac{8c^2 b}{\Omega}.
\]
Hence the probability that either map fails is bounded by
\begin{align*}
 &10c^5\left(\frac{TD}{Q}+\frac{T(\Omega+b)}D+\frac b\Omega\right)\\
 &\le 10T^{1/2}(T^{-84}+2T^{-49}+T^{-50})
 \le30T^{-40},
\end{align*}
using $Q\ge T^{44}hD$, $h\ge T^{41}$ and $D\ge T^{50}\Omega$.
Each observation has at most $(QD)^d$ values since it is a
function of $(X'',Y_0)$. Its logarithmic size is at most $2T$.
Write $A=(X'',C)$, $B=(\varphi(X),Y')$ and $\delta=30T^{-40}$.
Conditioning first on the error indicator for each of the two
maps gives
\[
 \max\{H(A\mid B),H(B\mid A)\}\le H_2(\delta)+2T\delta=F^2 .
\]
Indeed on success the other observation is determined, and on
failure its conditional entropy is at most $2T$.
Comparing each path to the joint path $U(A,B)$ gives
\[
 d\big(U(X'',C),U(\varphi(X),Y')\big)\le2F .
\]

Restore the entry indices. Write $\psi(A)$ for
$b(P;(\boxplus_\nu s_\nu U(A_\nu))\boxplus r(G))$.
We have
\begin{align*}
 \psi(X'')+\sum_\nu s_\nu[P,U(C_\nu)]
 &\le\psi((X'',C))\\
 &\le\psi((\varphi(X),Y'))+2ks_0 F\|P\|\\
 &\le\psi(\varphi(X))+2ks_0 F\|P\|\\
 &\le\psi((\varphi(X),E))+2ks_0 F\|P\|.
\end{align*}

For the first line insert each $U(C_\nu)$ by
\eqref{eq:rayind} on the uniform coordinate $J_\nu$.
Indeed the entrywise permutations
$(X''_\nu,Y_{0,\nu})\mapsto(X''_\nu,J_\nu)$
preserve the product law with $G$. At each insertion $J_\nu$
is independent of the full tuple of $X''$, $G$ and the
previously inserted coordinates.

In particular $U(X''_\nu,C_\nu)=U(X''_\nu)\boxplus U(C_\nu)$
by the product path formula, also for a shorter last fiber.
By \eqref{eq:disjointassoc} in the splitting between
$(X'',G)$ and the $J_\nu$, the resulting test is the one
in $\psi((X'',C))$. The second inequality follows by
contraction and Lemma~\ref{res:raylip}, since
$\sum_\nu s_\nu\,2F\le2ks_0F$. For the third inequality
the product path formula and \eqref{eq:disjointassoc}
now give
\[
 \begin{aligned}
 &\left(\mathop{\boxplus}_\nu s_\nu U(\varphi(X_\nu),Y'_\nu)\right)
      \boxplus r(G)\\
 &\quad=\left(\left(\mathop{\boxplus}_\nu s_\nu U(\varphi(X_\nu))\right)
        \boxplus r(G)\right)\boxplus
        \left(\mathop{\boxplus}_\nu s_\nu U(Y'_\nu)\right).
 \end{aligned}
\]
Delete the $U(Y'_\nu)$ one by one by \eqref{eq:fullray}.

Indeed in the splitting $Y',(X,G)$
both $P$ and the remaining test are supported on the
second factor, since $\varphi(X)$ is a function of $X$.
Both are therefore parallel to the same full lines and
$[P,U(Y'_\nu)]=0$ for every $\nu$.

Insert the independent extra indices in the last line
by \eqref{eq:rayind}, using $[P,U(E_\nu)]=0$.
The resulting entry is $U(\varphi(X_\nu),E_\nu)$,
as required by Lemma~\ref{res:skerpartition}.

The norm comparison for one array and \eqref{eq:disjointmetric}
give $\|P\|^2\le k(\sqrt z+1)^2\le4T^2$. We also need
$[P,U(C_\nu)]\ge-200keT$.
Indeed $U(C_\nu)$ is an observation on the uniform coordinate
$J_\nu$, even if its last class is shorter. Its entropy is at most
$d\log D\le T$. Its path reduces to the same partition
by the argument of Lemma~\ref{res:sraymixed}.
Use \eqref{eq:gaussianround} and the ordinary
pairing comparison above for each entry $P_\mu$ of $P$.
At a good prime the residue target pairs nonnegatively with
the reduced observation by \eqref{eq:fixedpos}. Thus
\[
 [P_\mu,U(C_\nu)]\ge-20e\sqrt{2T}-e\sqrt T\ge-200eT .
\]
Superadditivity gives the claimed bound after summing in $\mu$.
Multiplying by $s_\nu$ and summing in $\nu$ contributes at
most $200k^2s_0eT$, and $2ks_0 F\|P\|\le6Tks_0 F$.
\end{proof}

\begingroup
\edef\insertnumber{\thetheorem a}
\renewcommand{\thetheorem}{\insertnumber}
\renewcommand{\theHtheorem}{jsingle}
\begin{corollary}[One auxiliary test for all independent copies]
Fix\label{res:jsingle} a place $v'$ and either sign. Under the size and
precision assumptions of Lemmas~\ref{res:skerlocal} and~\ref{res:skerboxpair},
the test $r_{v'}=r(G)$ of \eqref{eq:actualr} satisfies
\eqref{eq:singlelower} for every copy $i$ and every independent
placement of $G$.
\end{corollary}
\addtocounter{theorem}{-1}
\endgroup
\begin{proof}
Lemma~\ref{res:skernorm} gives both norm bounds and the vanishing
of the invariant projection. For the pairing write
\[
 \begin{aligned}
 \sum_\nu C^\pm_{\nu v'}-b(P;t_{iv'}\boxplus r(G))
 &=\left(\sum_\nu C^\pm_{\nu v'}-b(P;t''\boxplus r(G))\right)\\
 &\quad+b(P;t''\boxplus r(G))-b(P;t_{iv'}\boxplus r(G)).
 \end{aligned}
\]
Use the transport estimate for the first difference and
Lemma~\ref{res:skerboxpair} for the second.
Put $\mathcal E$ equal to the sum of the two upper bounds.
Since $u\le10T^{-40}$ and $H_2(v)\le3\sqrt v$ for $0\le v\le1/2$,
\[
 \Phi^2\le 3\cdot10^{3/4}T^{-30}+20T^{-39},\qquad
 F^2\le3\sqrt{30}\,T^{-20}+60T^{-39}.
\]
Thus $\Phi,F\le5T^{-10}$. Using $s_0\le\beta T$,
$\sqrt{2T},\sqrt{kz},k\le T$ and $\eta_S=k\beta/T^3$ gives
\[
 \begin{aligned}
 \frac{\mathcal E}{k\beta}
 &\le 3T^{-2}+(10^4+60+700)T^2(e+\Phi)+6T^2F+600T^3e\\
 &\le 3T^{-2}+10^5T^{-8}+1000T^{-27}
 \le(2T)^{-1}\qquad(T\ge100).
 \end{aligned}
\]
For each $i$ the proof may adjoin a fresh $Y_0$ independently
of $(X,E,G)$. The final pairing involves only $(X,E,G)$, whose
joint law is unchanged. Hence the same function $r(G)$ works
for every $i$ without any simultaneous choice of $X''$.
\end{proof}

\begin{proposition}[Shifted heights for independent copies]
For\label{res:kershift} either sign, assume the single-copy estimates of
Proposition~\ref{res:kerordinary} and \eqref{eq:singlelower}
for each independent placement of the auxiliary test.
Then the sum on $N$ independent copies admits a rational
approximant $Y_\pm$ satisfying both inequalities of \eqref{twoheight}.
\end{proposition}
\begin{proof}
Let
\[
 \delta=(NT^5)^{-1},\quad
 e_0=(\lambda+1)\epsilon\sqrt k+\delta,\quad
 S_0=N(\lambda R+2),\qquad \zeta=2k\sqrt T .
\]
Each entry of $P_i$ has norm at most $\sqrt z+1$ by the
single-entry norm comparison in Lemma~\ref{res:skernorm}.
Thus $\|P_i\|\le k(\sqrt z+1)\le\zeta$.
Use disjoint blocks for the $N$ inputs, including $D_3$ even
in the upper list. This can be done simultaneously for both
signs by matching the fibers of the joint uniform tuple with
those of its coordinate projections on disjoint copies.
Transport the tests by the same permutation and undo it at
the end by equivariance.

For each copy choose an approximant $y_i^0$ by
Proposition~\ref{res:kerordinary}. Since $\Pi P_i=0$,
\[
 j(y_i^0)\le d(y_i^0,P_i)\le\epsilon\sqrt k .
\]
Apply \eqref{eq:invfix} with tolerance $\delta$.
By the triangle inequality the resulting rational $y_i$
has radius at most $\lambda R$ and satisfies
\[
 \operatorname{ht}(y_i)\le D_\pm+\lambda R\log(2R/\delta),
 \qquad j(y_i)\le\delta,\qquad d(y_i,P_i)\le e_0.
\]

For each $i$ separately, exchange the supporting coordinates of
$y_i$ outside its own input block with a fresh copy disjoint
from all inputs and all other copies. This permutation fixes
$P_i$ and preserves height, radius, $j(y_i)$ and $d(y_i,P_i)$.
It need not fix $P_j$ for $j\ne i$, since we move only $y_i$.
After all exchanges, for each place $v'$ choose one tuple
$G$ on fresh coordinates independent of the union of the
enlarged blocks. For each $i$ the joint law of its input and
$G$ is the product law. On a common finite refinement the
fibres of this pair and of the pair used in
Corollary~\ref{res:jsingle} have equal cardinalities over
each value. Matching these fibres fixes the input and
transports the auxiliary test to $r_{v'}=r(G)$. Only the
inequality for $P_i$ is transported, before comparison with
$y_i$. Thus the permutation may depend on $i$ while $G$
is common to all $i$. This choice may depend on the
place and sign. The original local test
\[
 n_{v'}=\iota_{v'}\left(\mathop{\boxplus}_{j=1}^N t_{jv'}\right)
\]
is common to both signs by Lemma~\ref{res:skerpartition}.
For $u_{v'}=(\boxplus_{j=1}^N t_{jv'})\boxplus r_{v'}$ we have
\[
 b_{v'}(y_i;u_{v'})\ge
 b_{v'}(y_i;t_{iv'}\boxplus r_{v'})
 \ge\gamma_{v'}-e_0L_{v'} .
\]
For $j\ne i$ each observation $u$ in $t_{jv'}$ has
$\Pi u=0$ and support disjoint from $y_i$. Thus
$[y_i,u]=[\Pi y_i,\Pi u]=0$ by Lemma~\ref{lem:orth} and
\eqref{eq:perpsplit}. Insert these observations one at a time
by \eqref{eq:rayind}. At each insertion the next observation
is independent of the entire preceding test, including $G$.
Since all the summands on distinct blocks have zero invariant
projection, \eqref{eq:disjointassoc} identifies the result
with $u_{v'}$. For the second inequality use \eqref{eq:singlelower}
and Lemma~\ref{res:raylip} before the insertions, when the norm
of the test is at most $L_{v'}$.

Round each $y_i$ once by \eqref{rounding}, add in a fixed order
and center as in \eqref{combined}. Apply \eqref{gridshift} to
the same partial sums both with zero tests and with $u_{v'}$.
All partial radii before centering are $\le S_0$. In either
estimate the total increase allowed for projection and addition is
\[
 N\lambda R\log(2R/\delta)+(N-1)\lambda S_0\log(2S_0/\delta)
\le E_{\rm add}:=2N\lambda S_0\log(2S_0/\delta).
\]
The centered result $Y_\pm$ has radius at most $2S_0$ and
ordinary height at most $ND_\pm+E_{\rm add}$. Put
$y_i^\circ=y_i\boxplus(\Pi y_i)^-$ as in \eqref{eq:perpsplit}.
Since $\Pi P_i=0$ and the supports of the pairs are disjoint,
\eqref{eq:disjointmetric} gives
\[
 d\left(\mathop{\boxplus}_i y_i^\circ,P_\pm\right)^2
 =\sum_i d(y_i^\circ,P_i)^2\le Ne_0^2 .
\]
Restoring the projections contributes at most
$\sum_i j(y_i)\le N\delta$. Rounding and centering contribute at most
$2N\delta$ each by \eqref{rounding} and additivity of the mean.
Thus
\[
 d(Y_\pm,P_\pm)\le\sqrt N e_0+N\delta+4N\delta,\qquad
 \|P_\pm\|^2=\sum_i\|P_i\|^2\le N\zeta^2.
\]

Put $t=\boxplus_j t_{jv'}$. By \eqref{eq:singlelower} and
contraction, $\|t_{jv'}\|\le2L_{v'}$ and hence
\[
 \|u_{v'}\|\le(2N+1)L_{v'},\qquad
 d(\iota_{v'}u_{v'},n_{v'})\le d(t\boxplus r_{v'},t)
 \le L_{v'} .
\]
Write $H_{\iota u}$ for the shifted height with tests
$\iota_{v'}u_{v'}$ at the original origins, so the offsets
vanish. The grid choice in \eqref{rounding} depends only on
ordinary height. Centering each rounded flag changes it by at most
$2\delta$.
Thus Lemma~\ref{res:raylip} bounds the loss at $v'$ by
$4\delta\|u_{v'}\|$ per copy. Using \eqref{gridshift}
before centering and Lemma~\ref{res:smoffset} afterwards gives
\[
 H_{\iota u}(Y_\pm)\le ND_\pm+E_{\rm add}
 -\sum_{v'}\omega_{v'}\left(
 N\gamma_{v'}-(Ne_0+12N^2\delta)L_{v'}\right),
\]
since $4N(2N+1)\le12N^2$.
Remove the auxiliary flag only after summation.
By Lemma~\ref{res:raylip},
\[
 |b_{v'}(Y_\pm;u_{v'})-b_{v'}(Y_\pm,n_{v'})|
 \le\|Y_\pm\| L_{v'}
 \le(\sqrt N(\zeta+e_0)+5N\delta)L_{v'} .
\]
Since $12N^2+5N\le32N^2$, we obtain
\begin{align*}
H_n(Y_\pm)&\le ND_\pm+E_{\rm add}-\sum_{v'}\omega_{v'}
       (N\gamma_{v'}-A L_{v'}),\\
 A&=Ne_0+\sqrt N(\zeta+e_0)+32N^2\delta .
\end{align*}

In particular the contribution from removing the common test
is of order $\sqrt N$ up to the rounding loss.
Using $1\le k,\lambda,z\le T$, $T^9\le N\le\beta$ gives
\[
 A L_{v'}/N\le k\beta/(2T)+
              400\lambda k\epsilon\bar s_{v'}\sqrt z .
\]
Indeed
\[
 A/N\le4\lambda\epsilon\sqrt k+34/T^5+2k/T^4 .
\]
The first term times $L_{v'}$ is at most
$40\lambda k\epsilon\bar s_{v'}\sqrt z$ by \eqref{eq:singlelower}.
For the last two terms use $L_{v'}\le10\beta T\sqrt{kT}$.
Their contribution divided by $k\beta$ is at most
\[
 \frac{340}{\sqrt k\,T^{7/2}}+\frac{20\sqrt k}{T^{5/2}}
 \le \frac{340}{T^{7/2}}+\frac{20}{T^2}
 \le \frac{1}{2T}
\]
for large $T$. Since $S_0\le3NTR$ and $\delta^{-1}=NT^5$,
\[
 E_{\rm add}\le6N^2T^2R\log(6N^2RT^6)\le(NRT)^4\le E_1
\]
for large $T$, taking $c_0\ge4$ and $G_1\ge1$ in advance. Thus
\begin{align*}
 \gamma_{v'}-A L_{v'}/N
 &\ge\sum_\nu C^\pm_{\nu v'}-k(\beta/T+400\lambda\epsilon\bar s_{v'}\sqrt z),\\
 d(Y_\pm,P_\pm)
 &\le(\lambda+1)\epsilon\sqrt{kN}+6T^{-5}
 \le4\lambda(\epsilon+T^{-1})\sqrt{kN}.
\end{align*}
Substitution gives \eqref{twoheight}.
\end{proof}

Form the parenthesized sum
\[
 Y=(P_+\boxplus(P_-\boxplus\Phi_1))\boxplus\Phi_2 .
\]

For the second estimate we construct a centered
$\widehat Y$ within $T_2^{-5}\sqrt{kN}$ of $Y$ and a centered
filtration on independent variables whose sum with $\widehat Y$ is
denoted by $Z_1$. With $T_2$ the second inner scale, it gives
\begingroup
\edef\insertnumber{\theequation a}
\renewcommand{\theequation}{\insertnumber}
\renewcommand{\theHequation}{jkerjoint}
\begin{align}
 b_{v'}(Z_1)&\le N\sum_\nu\left[
 s_{\nu p}(\log p+h_\nu+3\eta)
 +400m\log(\beta_*T_2) H_\nu/p\right]+\beta_*/T_2
&&(v'\in\mathcal V),\notag\\
 [Z_1,F_0]&\le N\sum_\nu h_\nu+kN/T_2,\qquad
\|Z_1\|^2\le T_2^9 .\label{eq:jkerjoint}
\end{align}
\addtocounter{equation}{-1}
\endgroup

\section{The middle digit and the interval chain}\label{split:middle}
We construct $\widehat Y$ in \eqref{eq:jkerjoint} and prove
\eqref{eq:midaux} for the middle digit. Section~\ref{split:resdegrees}
completes the construction of $Z_1$ by proving \eqref{eq:jkerlocal}.

\subsection{The auxiliary estimate for the middle digit}
Set $T=T_2$,
$n=2m$ and $B_i=D_1$, $V_i=R_\nu$ for each of the $kN$ indices
$i$ (including the copy number). Let $J_i$ be the joint realization
on $B_i$ at side $M_\nu$ with array
\[
 g_{\nu,\tau}(j)=\one_{\tau=1} f_\nu^+(j)
                    +\one_{\tau=\sigma} f_\nu^-(j).
\]
Here and below the indicator array of depth $a(j)$ has
value $\one_{r<a(j)}$ on digit $r$ of cell $j$.
Thus the two summands use disjoint cells even when
$\sigma=1$.
Construct the maps of Section~\ref{sec:layers}
also at the intermediate sides and at depth $n$.

Whenever a lower depth suffices, extend the arrays by zeros.
A compatible coupling at depth $n$ gives a compatible one
at the original depth by reduction.
This allows us to keep
all previously chosen maps.
Write $J=\boxplus_i J_i$,
$V=\mathcal F((V_i)_i)$.
We take $\widehat Y=J\boxplus V$.

We give the two comparisons needed for this choice.
Take
$e=T^{-1000}$, $e'=T^2e$, with the original
precision small enough also for the refined comparisons
below.
For a fixed entry, start with the lower function.

When $\mathcal F(D_3)$ is present, the error from changing
from $Q_*$ to $q_\nu$ with input $X\bmod q_\nu$ is $\le50e$.
Indeed the lift on the larger box is the lift on the smaller
plus $q_\nu\widetilde D_3$.

Apply the proof of
\eqref{eq:modtransport} in the conjugate basis.
The same
full-period coupling is independent of $D_3$, and the lift
identity is exact.
The estimate \eqref{eq:twicereduce}
holds over $M$ with the same proof by \eqref{eq:retainres}.

The remaining two realizations at side $q_\nu$ are now
independent of $D_3$. In the presence of the observation of
$(D_2,D_0)$ their sum can be replaced by $J_i$ with error
$\le50e'$. In fact
\[
 \widetilde{X\bmod q_\nu}=m_0\widetilde B_i+
                  \widetilde D_0+m_0M_\nu\widetilde D_2 .
\]
At a split test prime $P$ use complete periods of length
$P^n$ in the $d$ coordinates of $B_i$, resampling the residue
tuple independently and uniformly on the remainder.
The integral basis matrix in the $d$ conjugate coordinates
is invertible modulo $P^n$ since $P$ is unramified and split.
Thus the tuple is uniform, independent of $(D_2,D_0)$,
with failure probability at most $dP^n/M_\nu$.
The side margin of Lemma~\ref{res:skerside} makes this
admissible. Since $m_0$ is fixed and $P$ tends uniformly
to infinity, translation by the known terms and multiplication
by $m_0$ give a uniform compatible tuple for $X\bmod q_\nu$.

The two targets on it add by \eqref{eq:digitpair}.
With the full partition retained, their sum agrees
with the target on $B_i$ by \eqref{eq:fulltranslate} at
the residue level.
For several coordinates use a fresh
independent digit in each coordinate of the proof of
\eqref{eq:modtransport}, keeping the translating index
only once.

The full tuple including that index is unchanged up to
a triangular bijection. To return, use Section~\ref{sec:moduli}
at $T_0=T$, with precision $e$, on each of the two expressions
before adjoining the partition of $(D_2,D_0)$. Keep the
prescribed parentheses in each expression. Its centered
approximation has error $o(e)$, radius $\le2S_0$ and height
$\le B_*$ in the notation of that section, and its reduction
has error $o(e)$ outside weight $o(e)$. The partition index
is uniform of entropy $\le d\log Q_*\le T$.
Take $G\ge\max(2S_0,B_*,T)$ in \eqref{eq:twicereduce},
increasing the fixed power of $\beta_*U_*$ in the lower bound
on $\Lambda$ if necessary. The exceptional weights sum to
less than one. At a common good prime contraction after
adjoining the partition gives a distance $o(e)$, hence a
distance $\le14e+o(e)\le50e'$ before reduction.

To see the order of the two comparisons, denote the two
original realizations of an entry by $P_i^+,P_i^-$, the
replacement of $P_i^-$ on the smaller side by $P_i^{-,0}$,
and the observations of $D_3,(D_2,D_0)$ by $F_3,F_{20}$.
The initial expression for this entry is
\[
 \big(P_i^+\boxplus(P_i^-\boxplus F_3)\big)\boxplus F_{20}.
\]
Replace $P_i^-$ inside its parentheses with error $\le50e$.
Now all the other terms are supported on the complement of
$D_3$ and have zero invariant projection. Twice using
\eqref{eq:disjointassoc} gives
\[
 \big((P_i^+\boxplus P_i^{-,0})\boxplus F_{20}\big)
       \boxplus F_3 .
\]
Replace the inner sum by $J_i\boxplus F_{20}$ with error
$\le50e'$. The result equals $J_i\boxplus\mathcal F(V_i)$
by the independent product formula. Across entries the same
identity \eqref{eq:disjointassoc} separates the original
parenthesized expression for $Y$. By
\eqref{eq:disjointmetric} the total error is
$\le50(e+e')\sqrt{kN}\le T^{-5}\sqrt{kN}$.

For the pairing with $F_0$ we will prove
\begin{equation}\label{eq:midaux}
 [J_i,\mathcal F(B_i\bmod N_0)]\le T^{-1}
\end{equation}
when the array is obtained from zero by $R\le n+1$ unit interval
increments, first at $\sigma$ and finally at the identity,
with all depths $\le n$ and each interval of length $b$ satisfying
$e^{b\eta}\le q(1-1/T)$. The size hypotheses include
\[
 (N_0,q)=1,\qquad T^{c_F}q^{R/d}\le M_\nu/N_0,\qquad
 Y^n(\beta_*T)^{c_F(n+2)}\le M_\nu,\qquad
 d\log M_\nu\le T
\]
where $c_F$ is chosen as in Section~\ref{sec:moduli} and $q\le T$
is completely split. Indeed $M_\nu=N_0\,2^{e(n_\nu)}$,
$q<Z$ and the primes dividing $N_0$ exceed $Z$.
The depth condition and the lower bound for $M_\nu/N_0$
in the application follow from Lemma~\ref{res:skerside}
and its proof with $R=n_\nu+1$.

\begin{lemma}[Decomposition of the middle digit into intervals]
For\label{res:skerchain} each $\nu$, the array $g_{\nu,\tau}$ above is obtained from
zero by $n_\nu$ unit interval increments in direction $\sigma$,
allowing empty intervals, followed by one in direction $1$.
Every length $b$ satisfies $e^{b\eta}\le q(1-1/T)$ and all
intermediate depths are $\le n$.
\end{lemma}
\begin{proof}
Write $t(j)$ for the mesh values of $t_\nu$
and $I,J_*$ for the indices at $H_\nu,A_\nu$. For $0\le r<n_\nu$
put $h(r)=\min\{j:t(j)\le r\}$, extending $t$ by zero.
For $0\le r\le n_\nu+1$ define the depth in direction $\tau$ by
\begin{align*}
 g^{(r)}_{\nu,\tau}(j)
  &=
 \one_{\tau=\sigma}\one_{j<I}
   \big(\min(r,t(j))-\min(r,t(j+L))\big)\\
  &\quad+\one_{\tau=1}\one_{r>n_\nu}\one_{I\le j<J_*}.
\end{align*}
The two contributions have disjoint supports in $j$ even if $\sigma=1$.
Monotonicity gives $0\le g^{(r)}_{\nu,\tau}\le n$, since
$t(j)\le n_\nu\le n$. For $r<n_\nu$ the first minimum
increases by $\one_{j<h(r)}$ and the second by
$\one_{j+L<h(r)}$. The increment in direction $\sigma$ is
therefore the indicator of
\[
          [\max(0,h(r)-L),\min(h(r),I)).
\]
The interval can be empty.
After $n_\nu$ steps the depth
is $\one_{\tau=\sigma}f_\nu^-(j)$ since $y_{j+L}=v y_j$.
The last increment is $f_\nu^+(j)$ in direction $1$ only.
Thus $g^{(0)}_{\nu,\tau}=0$ and
$g^{(n_\nu+1)}_{\nu,\tau}=g_{\nu,\tau}$ for every $\tau$.

Since $L\le I\le J_*\le2L$, all lengths are $\le L$.
Thus $e^{b\eta}\le v\le q(1-4/m)\le q(1-1/T)$.
\end{proof}

By Lemma~\ref{res:skerchain} take $R=n_\nu+1$ in the bound
for $2^{e(n_\nu)}$ of Section~\ref{sec:moduli}.
This explains both the extra one
and the factor $1/d$ in \eqref{digitlog}.

\subsection{The interval-chain bound}
To prove \eqref{eq:midaux}, we use the recursion of
Section~\ref{sec:residue}. Here the translations must produce
many independent residues modulo $N_0$.
For $R=0$ the function and its chosen
realization are zero.

Suppose $R\ge1$.
Fix the place over
$q$ and index the successive increment directions in reverse order by $\tau_i$, $0\le i<R$.
In particular $\tau_0=1$.
Let $\mathfrak q_i$ be the kernel of
the residue embedding composed with $\tau_i$.

Choose
$\pi_i\equiv q\bmod\mathfrak q_i^2$, $\pi_i\equiv1$ at every
other prime over $q$.
We can take the houses $O_M(q^2)$ by
reducing integral coordinates modulo $q^2$.
For $u=q^e$, $e\ge1$,
put $s=u^2$ and
\[
 L_i=\prod_{j=i}^{R-1}\pi_j,\qquad
 D=\sum_{i<R}s^i L_i,\qquad \mathfrak a=(D,s^R).
\]
\begin{lemma}[The ideal of the middle digit]
For\label{res:kerideal} $q$ completely split and $e\ge1$, the ideal $\mathfrak a$
defined above satisfies \eqref{eq:midindex}, with repetitions
of the $\mathfrak q_i$ allowed.
\end{lemma}
\begin{proof}
Fix $\mathfrak q\mid q$. By the congruences defining $\pi_j$,
\[
 \ord_{\mathfrak q}(s^iL_i)
 =2ei+\#\{j\ge i:j<R,\ \mathfrak q_j=\mathfrak q\}
 \ge\ord_{\mathfrak q}(L_0)+(2e-1)i .
\]
Thus the unique minimum occurs at $i=0$, and
\[
 \ord_{\mathfrak q}(D)=\ord_{\mathfrak q}(L_0)
 \le R<2eR=\ord_{\mathfrak q}(s^R).
\]
No prime away from $q$ divides $s^R$. Since $q$ splits completely,
\begin{equation}\label{eq:midindex}
 \mathfrak a=\prod_{i<R}\mathfrak q_i,\qquad
 \mathrm N\mathfrak a=q^R .
\end{equation}
\end{proof}
For the explicit choices use $T'=T^{20}$, with precision
$e'=(T')^{-a'}$, $a'\ge1000$ sufficiently large for the
local comparisons, and tolerance $\tau'=(T')^{-4a'-4}$.
Use this precision also for $J_0'$ below. The choice in
Section~\ref{sec:moduli} includes $a'\le a_*$ and
\[
 T'\le U_*=T^{30},\qquad
 (T')^{1000}\le U_*^{10a_*+1000}\le\sqrt{\beta_*}.
\]

In comparing
with $J_i$ we can and do require its realization errors
at most $e'$ by choosing the initial precision as in
Section~\ref{sec:moduli}.
Fix $c_2$ covering the side
and coupling exponents for these comparisons.

Choose $b_2$
large in terms of $c_2,a'$ and let $u$ be the least power
of $q$ above $(T')^{b_2}$.
Thus $u\le(T')^{b_2+1}$,
and we can require $u\ge(T')^{10c_2+500}/(\tau')^2$.
Take $l=\lceil T^8\rceil$ and set
\[
 R'=\lceil Y^n(\beta_*T')^{c_2}\rceil,\qquad
 B=u\left\lfloor\frac{M_\nu}{us^R}\right\rfloor,\qquad
 M_i'=s^{R-i}B,\qquad N_i'=M_i'/u\quad(i<R).
\]
Set $M_R'=B$. We have
\[
 B\ge u^3s^R R',\quad
 0\le d(M_\nu-M_0')\le dus^R\le\tau'M_\nu/4,\qquad
 l C_M^2 q^{R/d}N_0 T^{40}\le M_0'.
\]
Indeed $R\le n+1$ and $u^{4R+4}R'\le M_\nu/2$
by the third side condition above once $c_F$ is taken
larger than $200(b_2+c_2+2)$. Thus
\[
 \frac{dus^R}{M_\nu}\le\frac{d}{2u^{2R+3}R'},
 \qquad M_0'> M_\nu-us^R\ge M_\nu/2,\qquad
 B\ge M_\nu/(2s^R)\ge u^3s^R R'.
\]
The last bound on $M_0'$ in the preceding assertion follows
from the second side condition and $M_0'\ge M_\nu/2$.
Every side $Q$ of the recursions lies between $s^R R'$
and $M_\nu$. Thus at each auxiliary prime $P$,
$dn\log P\le d\log Q\le T$.
Here $c_F$ is fixed before the modulus exponent $C$ and
the exponent $W$ of $X_0$. These choices also give
$R/u\le T^{-40}$ and $24Rd\le T$. Indeed
$T\ge d\log M_\nu\ge d c_F(n+2)\log T$.
Write $A_i$ for the array after $R-i$ increments.

For independent uniform boxes $X_i$ of sides $N_i'$ and
$W_R$ of side $B$, take
\[
 W_i=X_i+sW_{i+1}\pmod {M_i'} .
\]
Here and below we use the least representatives in each
integral coordinate. Conditional on $X_i$, the second term
is uniform on the subgroup of multiples of $s$ by descending
induction, since $M_i'=sM_{i+1}'$. As $s\mid N_i'$, the
coset is uniform and hence so is $W_i$.

Let $J_0'$ be the realization of $A_0$ on $W_0$, and $P$ the
sum of the realizations of $A_i$ on $X_i$, $i<R$. By
\eqref{eq:digitpair} the squared norm of a single conjugate
target at an auxiliary prime $P_0$ is at most
$n\log P_0\le T$, since the digit functions are indicators.
Reduction preserves norms, so each realization has norm
$\le\sqrt T+e'$ and $\|P\|\le2Rd\sqrt T$.
Let $P'$ be $J_0'$ plus the sum on $W_i$, $0<i<R$, grouping
the latter together. Write $\mathcal L(P)$ for the local image
of $\beta_*P$ at the chosen place.

\emph{Translating the boxes.}
Take fresh independent $U_j$ of side $s^R R'$ and $Z_j$ of
side $B$, $1\le j\le l$.
The choices above give
$C_M^4\max_i\operatorname{house}(\pi_i)s^RR'\le B$
and $C_M^4\max_i\operatorname{house}(\pi_i)\le u$.

Use pattern permutations $g_j$ replacing $X_i$ by
$X_i+L_i\widetilde U_j\bmod N_i'$ and $W_R$ by $Z_j$.
Explicitly, keep the $U$ variables fixed, translate the
$X_i$ and interchange $W_R,Z_j$. Conditional on the $U$
variables this preserves the uniform product law.
For fixed
$j$ the probability of any wrap in the translations of the
$X_i$ is at most $R/u$.

Indeed write $h=R-i\ge1$. The house of $L_i$ is at most
$(\max_j\operatorname{house}(\pi_j))^h$. After increasing
$C_M$ to cover the integral basis and the factor $d$, every
coordinate of $L_i\widetilde U_j$ is bounded in absolute value by
\[
 d^{-1}u^{h-1}B\le d^{-1}u^{2h-2}B=N_i'/(du).
\]
For the first factor use the bound with $s^R R'$ and for
each subsequent factor the bound with $u$.
Off this event expand the recursion modulo $M_0'$.
Every intermediate reduction disappears since $s^i M_i'=M_0'$.
Thus $g_jW_0$ equals
\[
 B_j'=\sum_{i<R}s^i\widetilde X_i+D\widetilde U_j+
                    s^R\widetilde Z_j\pmod {M_0'}.
\]
Each $B_j'$ is uniform. Indeed $s\mid N_i'$ for $i<R$.
Write $\widetilde X_i=x_i+s z_i$. Given all the quotients
$z_i$, the $x_i$ are independent uniform digits. The map
\[
 (x_i)_{i<R}\longmapsto\sum_{i<R}s^i x_i\bmod s^R
\]
is bijective. Adding $\sum_{i<R}s^{i+1}z_i+D\widetilde U_j$
preserves uniformity conditionally on these quotients and $U_j$.
The independent $Z_j$ supplies a uniform lift to $M_0'=s^R B$.

Condition on the whole tuple of $X_i$.
Given arbitrary
$t_j=D\rho_j+s^R\zeta_j\in\mathfrak a$, translate $U_j$
by $\rho_j$ modulo $s^RR'$.
If the new representative
is $\widetilde U_j+\rho_j-s^RR'c_j$, translate $Z_j$
by $\zeta_j+DR'c_j$ modulo $B$.

These two operations
form a permutation and give $B_j'\mapsto B_j'+t_j$
modulo $M_0'$.
They act separately for each $j$, hence
the joint conditional law is invariant under
$\mathfrak a^l$.

Since $(N_0,q)=1$, every residue modulo $N_0$ has a representative
in $\mathfrak a$ with coordinates $O_M(q^{R/d}N_0)$.
Put $h=\lfloor q^{R/d}\rfloor$. By Lemma~\ref{res:kerideal}
the $(h+1)^d>q^R$ points of $[0,h]^d\cap\mathbb Z^d$
give two distinct elements congruent modulo $\mathfrak a$.
Their difference $\alpha$ has coordinates bounded by $h$.
The ideals $\mathfrak a$ and $(N_0)$ are coprime, so start
with a solution by the Chinese remainder theorem. Reduce it
into the parallelepiped spanned by $N_0\alpha\omega$ for
$\omega$ in the integral basis. These vectors lie in
$\mathfrak a\cap(N_0)$, span over $\mathbb Q$ since $\alpha\ne0$,
and have coordinates $O_M(N_0h)$ by the multiplication table
of the basis.

Let $\mu$ be the joint law of $(B_j'\bmod N_0)_{j\le l}$
using the least representatives modulo $M_0'$.
For any vector
$r$ of residues modulo $N_0$, translate the $B_j'$ by the
representatives of $r_j$ just constructed.

Their law modulo
$M_0'$ is unchanged.
Off the wraps, taking least representatives
and reducing modulo $N_0$ gives exactly the translate by $r$.
A union bound over the faces, using the unconditional uniformity
of each $B_j'$, therefore gives
\[
 d_{\rm TV}(\mu,\mu+r)\le l C_M^2 q^{R/d}N_0/M_0'.
\]
Write $\nu_0$ for the uniform product law and
$G_0=(\OO_M/N_0\OO_M)^l$. By convexity,
\[
 \nu_0=|G_0|^{-1}\sum_{r\in G_0}(\mu+r),\qquad
 d_{\rm TV}(\mu,\nu_0)\le\max_{r\in G_0}d_{\rm TV}(\mu,\mu+r).
\]
This comparison uses the unconditional law. It requires no
independence of the $B_j'$. Match $\nu_0$ on its
common mass with $\mu$ at each tuple and distribute the residual
mass using fresh coordinates. This couples the tuple to independent
uniform $Y_j$ modulo $N_0$ with probability of any mismatch
at most the same bound. Thus for each $j$,
\[
 \Pr(g_j(W_0\bmod N_0)\ne Y_j)
 \le R/u+l C_M^2 q^{R/d}N_0/M_0'\le2T^{-40}.
\]
We include the fixed coordinate constant in $C_M^2$.
This is where the $d$th root of the index enters.

\emph{Two triangular changes of variables.}
Here are the details behind the translation errors. Write $P(V)$
for the sum over $i<R$ and all directions with array $A_i$
on the $i$th observation $V_i$, using the corresponding box
sides. Thus $P=P(X)$. In addition to $W$ consider, for a fixed
$j$ and $c=0,1$, the recursions
\[
 H_R^c=c\widetilde U_j,\qquad
 H_i^c=(\widetilde X_i+\pi_i H_{i+1}^c)\bmod N_i'
 \quad(i=R-1,\ldots,0)
\]
with standard representatives. Given $U_j$ each transformation
of the $X_i$ is a permutation by backward substitution.
For $W$, the uniformity at each step follows by splitting
$X_i$ into its residue modulo $s$ and quotient, then adding
the quotient to the independent uniform $W_{i+1}$ modulo
$M_{i+1}'$. Indeed $s\mid N_i'$ since $u\mid B$.

Fix the same parentheses for the sum $P(V)$ at every
stage, for instance by adding the terms in order of increasing index.
Replace the inputs from right to left. At the $i$th replacement
the unaltered $X_i$ is independent of the earlier inputs and
the already transformed tail.
The two adjacent arrays differ
by one increment in direction $\tau_i$ on an interval of
length $b_i$. The assumed bound is
\[
 \exp(b_i\eta)\le q(1-1/T)\le q(1-1/T').
\]
Lemma~\ref{res:skerchain} gives the stronger upper bound
$q(1-4/m)$ in the application.

The multipliers
$s$ and $\pi_i$ both vanish under $\iota\circ\tau_i$.
For the
small recursion at the last step use $U_j$ and multiplier
$c\pi_{R-1}$.
The terminal array is zero.
For the large recursion fix one coordinate of $X_i$ at $x$.
Exactly $\lfloor x/s\rfloor$ of the $M_{i+1}'$ possible
values in that coordinate of $W_{i+1}$ produce a carry, since
$M_i'=sM_{i+1}'$. Hence
\[
 \Pr(\text{a carry}\mid X_i)
 \le d\,\frac{N_i'}{s M_{i+1}'}=d/u .
\]

For the small one
the probability is at most $1/u$.
Indeed, conditioning on the
tail, each coordinate of $\pi_i H_{i+1}^c$ has absolute value
at most $N_i'/(du)$ by the house bounds, using
$N_i'=u^2N_{i+1}'$ before the last step and $N_{R-1}'=uB$
at the last.

These are within the local translation tolerance.
For completeness we verify the local comparison for these
recursions, including the dependence of the $W_i$.
We apply
the proof of the local change of test above, with parameters
$T',\beta_*$ and $k'=\lceil(T')^{60}\rceil$.

The two functions multiplied by $\beta_*$ interlace since
the depth rises by at most one per cell.
Their positive
differences have size $\beta_*$ and are supported on
one interval $(L,H]$ with $H/L\le q(1-1/T)$.

They can occur at different digits on different cells.
To specify the point of evaluation, write $Y$ for the
translating box and $a$ for its multiplier in the original
basis.
Thus $a=s$ for $W$, $a=\pi_i$ at an interior
small step and $a=c\pi_{R-1}$ at the last small step.

At an auxiliary split prime $P$ write $E_\gamma,F_\gamma$
for the residues corresponding to the conjugates of $X_i,Y$.
Before a wrap, the translated coordinate in direction $\gamma$
has residue
\[
 E_\gamma+\rho_P(\gamma(a))F_\gamma\pmod {P^n}.
\]
This is the translate on the event that the coupled residues
are correct. For $\gamma\ne\tau_i$ the two functions agree.
By \eqref{eq:carry} the shear above preserves their sum,
also for nonunit multipliers.

In the moving plane the two
evaluation points are consequently $0$ and $\tau_i(a)$.
At the chosen place over $q$,
\[
 \iota(\tau_i(a))=0,
 \qquad
 \ord_{\ker\iota}(\tau_i(a)-qj)\ge1
 \quad\text{if }\tau_i(a)\ne qj .
\]
Indeed $q\mid s$ and $\pi_i\in\mathfrak q_i
=\ker(\iota\circ\tau_i)$. The other conjugate directions
need no such divisibility. If the
interval is empty, the two functions agree everywhere,
so the residue shear identity and the distance comparison
after \eqref{eq:retainres} suffice without interpolation.

As in the proof of \eqref{eq:digshift}, use two external
blocks, the unaltered earlier variables and the whole
remaining tail.
For the large recursion the latter has
independent underlying coordinates $(X_j)_{j>i},W_R$.

For each independent box of side $Q$ write
$D=P^n$ and $a_Q=\lfloor Q/D\rfloor$. Retain the input on
$[0,a_Q D)^d$ and otherwise draw a fresh uniform point of this
smaller box. The resulting point has the form $E+D J$, with
$E,J$ independent uniforms of sides $D,a_Q$, respectively,
and the probability of a change is at most $dD/Q$.
At the split prime the $d$ conjugate residues identify $E$.

For the large recursion, write $E_R$ for the residue of the
last box and form, modulo $D$,
\[
 F_R=E_R,\qquad F_j=E_j+sF_{j+1}\quad(i<j<R).
\]
The inverse $E_j=F_j-sF_{j+1}$ preserves the product counting
measure. Thus the $F_j$ are jointly uniform independently of
all quotients $J$. Outside the redraw and carry events they
are the residues of the $W_j$, and together with the quotients
they recover the underlying inputs. For the small recursion
apply the same decomposition directly to the transformed tail
and $U_j$, which are independent by backward substitution.

When $c=0$ the last term stands for
zero times $U_j$, so the terminal variable can be taken
uniform in both cases.
At each auxiliary prime the union
of the carry and redraw events has probability
\[
 \ll_M R/u+RdP^n/(s^R R').
\]

The smallest nonterminal side in the small recursion is
$uB\ge s^RR'$. Write $c_{\rm ext}$ for the exponent $c$
in \eqref{eq:coupleblocks} at $t=T'$. We take
$c_2\ge\max(2C_0,4a'+200,10c_{\rm ext}+200)$.
Since $P\le Y$, even including the wraps at all ordinary
nodes and finite insertions below we have
\[
 R/u+RdP^n/(s^RR')+(k'+q)^2/u
 \ll_M (T')^{1-c_2}+(T')^{120}/u
 =o\big(\min(\tau',(T')^{-7c_{\rm ext}})\big).
\]
In particular the first bound in \eqref{eq:coupleblocks} holds.
Indeed, writing $\delta$ for this probability, the two full
indices determine each other off the exceptional event, by
the inverse transformations above. Their logarithmic cardinalities
are $O_M((R+1)T)$ because the quotient and residue coordinates
together use at most the original number of patterns. Each
conditional entropy is therefore at most
$e_{\rm bin}(\delta)+O_M(\delta(R+1)T)$.
Apply \eqref{eq:obsdist} and contraction under reduction for
the second bound in \eqref{eq:coupleblocks}.

The side ratios are
\[
 \frac{N_i'}{M_{i+1}'}=u,\qquad
 \frac{N_i'}{N_{i+1}'}=u^2\quad(i+1<R),\qquad
 \frac{N_{R-1}'}{s^RR'}=\frac{uB}{s^R R'}\ge u^4.
\]
Thus each exceeds $(T')^{10c_{\rm ext}}$.

At the interpolation nodes and at $0,\ldots,q-1$ translate
in the original side of $X_i$.
The additional wrap probability
is $\ll_M(k'+q)/u$.
At the final lift use the new side
and the coupling already described.

For multiplier $s$ use side $M_i'$ and the same carry estimate
for uniform multiples of $s$. For matrix heights it suffices that
$\log(1+s)\le T'$. Choose the negative integer nodes to avoid
both lifts, using $k'$ of the integers $-1,\ldots,-k'-2$.
They are distinct modulo $P$ and disjoint from $0,\ldots,q-1$
since $P>2k'+q+2$. Taking norms of their differences from the lifts gives
\[
 \sum_{P\ {\rm with\ a\ collision}}\omega(P)
 \ll_M \frac{k'(T'+\log(2k'))}{\Lambda}.
\]

All these bounds fit the estimates in the proof
of \eqref{eq:digshift}.
In the finite-point calculation put
the mass of the earlier block with the first function and
that of the tail with the second.
The two masses sum to
the entire mass by the triangular coupling.

More explicitly,
if $E,F$ are the two moving residues in direction $\tau_i$,
the finite insertion at $b\in\{0,\ldots,q-1\}$ observes
$E+bF$ and the earlier block, while the insertion at infinity
observes the whole tail, including $F$.

Use $X_i+b\widetilde Y$
modulo $N_i'$ in the first observation, with $Y=W_{i+1}$ or
$H_{i+1}^c$.
Since every conjugate fixes $b$, the full partition uses $E_\gamma+bF_\gamma$ in each of the other
directions.

In those directions the functions on the pair are
equal, so the first observation contributes one copy of their
common mass and the observation at infinity contributes the
other, before multiplication by the respective weights.

At the last small step use $Y=U_j$ for both $c=0,1$.
Only the final lift there has multiplier $c\pi_{R-1}$.
For the insertion, draw the full periods of
$X_i+b\widetilde Y\bmod N_i'$ before recovering $E$ by
subtraction.

Conditional on the earlier block and the tail, this first box
is uniform, since translation by $b\widetilde Y$ is a
permutation modulo $N_i'$. The inverse translation recovers
$X_i$. Thus the full partition is the same for every $b$.
In the large recursion the tail observation consists of
$(X_j)_{i<j<R},W_R$, with the residue description given above.
We retain the prescribed parentheses. The product rule at the auxiliary prime
uses the joint uniformity of the transformed residues and
requires no independence of the $W_j$ themselves.

Here is the loss calculation for a nonempty increment.
Let $m_1,m_2$ denote the total masses before dilation of
the tail and of the earlier block together with $X_i$,
respectively. On $(L,H]$ write $r(y)$ for the digit added
at $y$. With the functions in the moving plane in dilated
units, their differences satisfy
\[
 d_r(y)=\beta_*\one_{(L,H]}(y)\one_{r=r(y)},\qquad
 D_1=\beta_*(H-L),\qquad
 J(t)=\beta_*\int_L^H\min(t,y)\frac{\dd y}{y}.
\]
Extend $r(y)$ arbitrarily off the interval.
In particular $J(H)=D_1$ and $J(L)=L\beta_*\log(H/L)$.
More precisely, denote the undilated masses on $E,F$ in
the moving direction by $\mu_E,\mu_F$. Then
$\mu_E-\mu_F=\log(H/L)$. At infinity the inserted term is
$H\beta_*m_1+J(H)$, with $J(H)$ cancelled by the degree
term. At a finite lift it is
\[
 L\beta_*(m_2-\mu_E+\mu_F)+J(L)=L\beta_*m_2.
\]
Indeed the other directions contribute their common masses
as above, and the independent quotient coordinates pair to
zero with the residue data.

Apply the calculation in the proof of Lemma~\ref{res:skerlocal}
on each cell with its own $r(y)$.
Indeed $\beta_*\le y\le\beta_* T$ there, so
$2<k'\beta_*/y\le k'$. The interlacing calculation gives
the norm remainder $\le nH^2$. For the inserted datum take
$\rho_r=\min(t,y)$ at the added digit and zero elsewhere.
The error from the auxiliary directions is at most
$4n\beta_*(H-L)/(T')^{300}$ for $t=L,H$.
For clipping in \eqref{eq:budgettail} the number of residue
digits gives $(R+1)dn\log P\le(R+1)T\le T'$. The logarithm
of the cardinality of the original input tuple is also
$\le(R+1)T$. Hence the calculation of
Lemma~\ref{res:skerlocal} applies with
\[
 Z_2=\beta_*^2(m_1+m_2)\le\beta_*^2(T')^2,\qquad
 nH^2\le\beta_*^2 T',\qquad
 \Delta_*=3+(k'+1)\beta_*(T')^{-190}.
\]
The change in squared norm and the subdivision error together
are bounded by
\[
 \Delta_*(2k'\sqrt{Z_2}+2H\sqrt{T'}+\Delta_*)
 +O_M\big((k')^2\beta_*^2(T')^{-240}\big)=o(\beta_*^2).
\]
Thus \eqref{eq:exnorm} and \eqref{eq:exjet} hold with error
$O_M(E_0)$, $E_0=\beta_*^2(T')^{30}$.

Let $C$ be the saturated reduction and $R_\infty,R_b$
the reductions of the tail observation and the first
observation at $b$, respectively. At a common jet length
$q''\ge 2\lceil\beta_*^2(T')^6\rceil$ put
$O=\sum_{j<q}O_j(q'')$.
For $0\le b<q$, \eqref{eq:ordinfty}, \eqref{eq:ordlocal}
and the two values of $J$ give
\begin{align*}
 H[C(\bar b),R_\infty]&\ge k'H\beta_*m_1+O-O_M(E_0),\\
 L[C(\bar b),R_b]&\ge k'L\beta_*m_2-O_b(q'')-O_M(E_0).
\end{align*}
The two observations give the same full partition for every
$b$. Its fixed opposite therefore gives, by \eqref{eq:ordopp},
\[
 H\big([C(\bar b),R_\infty]+[C(\bar b),R_b]\big)
 \le k'H\beta_*(m_1+m_2)+O_M(E_0).
\]
Multiply the second lower bound by $H/L$, add the first
and average over $b$. The $q$ rational lifts exhaust the
residue field at this split prime, giving
\[
 (1-H/(Lq))\sum_{j<q}O_j(q'')
       \ll_M (1+H/L)\beta_*^2(T')^{30}.
\]
The coefficient on the left is at least $1/T$ and
$q\le T$.
Hence $O_0(q'')\ll_M\beta_*^2(T')^{31}$
since $T^2\le T'$.
The stronger bound $4/m$ for that
coefficient is available for the particular chain used here.

By monotonicity the same bound holds at the shorter length
$q''=\lceil\beta_*/(T')^{14}\rceil$.
Put
$R_0=\lceil 2\beta_*(T')^4\rceil$.
Use jet depth $2R_0$ in \eqref{eq:ordaverage}, independently
of the interval endpoint $L$. For some $s_0=qj$, $0\le j<q''$,
\[
 I_{s_0}\le 4k'R_0q''+2R_0 O_0(q'')/q''.
\]
Apply \eqref{eq:ordmove} from this same point to $0$ and
$\tau_i(a)$, using distance zero in case of coincidence.
For either distinct endpoint $x$ we have $s_0-x=q^w v$ with
$w\ge1$ and $v$ a unit in the local ring, since $q$ splits
completely. At every integral depth the actions of $v$ and
$v^{-1}$ are given by mutually inverse residue scalars on
the chosen component of Section~\ref{part:142}. Thus both
preserve each integral jet lattice. Multiplication by $s_0-x$
therefore acts on these lattices by the depth shift $[w]$,
as required in \eqref{eq:jetlengthshift}. By the triangle
inequality through $s_0$ and \eqref{eq:ordmove}, the squared
distance of the two local evaluations after division by $k'$
is at most
$4(4R_0+2I_{s_0}/k')$, hence
\[
 \ll_M R_0(1+q'')+\frac{R_0\beta_*^2(T')^{31}}{k'q''}
 \ll_M \beta_*^2\big((T')^{-10}+(T')^{-11}\big).
\]
The return to each realization by \eqref{eq:exreturn}
contributes $\le\beta_*(T')^{-9}$. This gives the stated
$\beta_*/T'$ at either replacement. Adding the errors proves
\[
 \operatorname{dist}(\mathcal L(P(V)),\mathcal L(P))
 \le R\beta_*/T',\qquad V=W,H^0,H^1 .
\]

The permutation $h_0$ sending $X$ to $H^0$ fixes $U_j$.
In particular $(h_0g_j)X_i=H_i^0+L_i\widetilde U_j\bmod N_i'$.
Outside the union of the carry events in the two small recursions,
\[
 H_i^1-H_i^0=\pi_i(H_{i+1}^1-H_{i+1}^0)
              =L_i\widetilde U_j.
\]
Thus $h_0g_j X_i$ agrees with $H_i^1$ except on a set of
probability $\le2R/u<\tau'/4$.
Both lists are jointly
uniform.
Take a joint full-period tuple on the first list.
It is also compatible with the second.

Apply the comparison for fixed expressions in
Section~\ref{sec:moduli} at $T_0=T'$. The two reductions,
with the same parentheses, have distance $o(e')$ from
the same residue expression outside weight $o(e')$.
Their centered approximations have error $\le U_*^{-2a_*}$
and radius and height bounded by fixed powers of $\beta_*U_*$.
Hence the distance comparison after \eqref{eq:retainres}
at precision $e'$ gives distance at most $20R e'$ before
dilation.
Apply the isometry $h_0$ to both terms of the distance for
$g_j$, then go from $P(H^1)$ to $P(H^0)$ through $P$.

For the large recursion regroup $P(W)$ to isolate $J_0'$.
Indeed both groupings at a good auxiliary prime are within
$e'$ of the very same sum on the jointly uniform residue
tuple constructed above, since there the product metric
applies.

Indeed, construct the triangular tuple above starting
at $i=0$, including $F_0=E_0+sF_1$ in the recursion.
Apply Section~\ref{sec:moduli} separately to the two
expressions with their respective parentheses, and then
use the same distance comparison. This contributes at most
$20e'$ before dilation.

\emph{Averaging the pairings.}
Consequently, using $R\ge1$, we have
\begin{align*}
 \operatorname{dist}(\mathcal L(P'),\mathcal L(P))
     &\le\beta_*(R/T'+20e'),\\
 \operatorname{dist}(\mathcal L(g_jP),\mathcal L(P))
     &\le\beta_*(2R/T'+20Re').
\end{align*}

Let $F=\mathcal F(W_0\bmod N_0)$,
$h=[F,J_0']$.
The remaining $Rd-d$ individual summands of
$P'$ pair with $F$ to at least $-\kappa$ each with
$\kappa=1/(16RdT)$.
The observation need not be uniform. Put $V=g_1^{-1}Y_1$.
Then $V$ is uniform and
$\Pr(V\ne W_0\bmod N_0)\le2T^{-40}$. Thus by
\eqref{eq:obsdist},
$d(F,\mathcal F(V))=O(T^{-10})$, using
$d\log N_0\le T$ to bound the conditional entropies.

For each summand $J$ choose a good prime separately.
The residue target pairs nonnegatively with the reduced
partition of $V$ by \eqref{eq:fixedpos}. Apply the distance
comparison after \eqref{eq:retainres} to $\mathcal F(V),J$
with the rounded uniform partition as in the proof of
\eqref{eq:monofull}. Since
\[
 2[\mathcal F(V),J]=\|\mathcal F(V)\|^2+\|J\|^2
                      -d(\mathcal F(V),J)^2,
\]
norm preservation and the residue error $o(e')$ give
\[
 [F,J]\ge-O_M(e'\sqrt{T'}+T^{-10}\|J\|)\ge-\kappa.
\]
Thus $[F,P']\ge h-Rd\kappa$.
Use the observation lower bound
for $\mathcal L(P')$, then change to $\mathcal L(P)$, act by
$g_j$, and return from $\mathcal L(g_jP)$ to $\mathcal L(P)$.

Finally replace $g_j F$ by $\mathcal F(Y_j)$.
The observation
distance is $O(T^{-10})$ by \eqref{eq:obsdist} and the two
conditional entropy bounds with failure $2T^{-40}$ and
index set logarithm $d\log N_0\le T$.
Uniformly in $j$,
\[
 \beta_*^{-1} b_{v_q}(\mathcal F(Y_j);\mathcal L(P))
 \ge h-Rd\kappa-
  \sqrt{T'}\big(3R/T'+20(R+1)e'\big)-O(T^{-10})\|P\|.
\]

For the upper bound put $n_*=\mathcal L(P)$. The
$Y_j$ are independent, and their paths add to the full partition of the tuple. The midpoint argument in the
proof of \eqref{eq:rayind} gives
\[
 \sum_{j=1}^l b_{v_q}(\mathcal F(Y_j);n_*)
 \le b_{v_q}(\mathcal F((Y_j)_j);n_*)
 \le \sqrt{lT}\,\beta_*\|P\| .
\]
Indeed put $A=\mathcal F((Y_j)_{j<r})$ and
$B=\mathcal F(Y_r)$. The two paths are independent, so
$A\boxplus B=\mathcal F((Y_j)_{j\le r})$. At the original
origin the local image of $t(A\boxplus B)$ is the midpoint
of those of $2tA,2tB$ by Lemma~\ref{res:srayscalars}.
Apply \eqref{cat} at $n_*$ and take the limit in
\eqref{raylimit}. This proves superadditivity at every step.
It also holds after a change of origin by \eqref{eq:linkoff}
and Lemma~\ref{res:sraypaths}. The squared norm of the final
path is $ld\log N_0\le lT$.
Average the lower bounds and use $l\ge T^8$, $24Rd\le T$
and $\|P\|\le2Rd\sqrt T$. This gives
\[
 \begin{aligned}
 h&\le Rd\kappa+
 \frac1{l\beta_*}\sum_{j=1}^l b_{v_q}(\mathcal F(Y_j);n_*)
 +O_M(R/\sqrt{T'}+T^{-10}\|P\|)\\
 &\le \frac1{16T}+\sqrt{T/l}\,\|P\|+O_M(T^{-8})
 \le\frac1{16T}+\frac1{12T^2}+O_M(T^{-8})\le\frac1{2T}.
 \end{aligned}
\]
Here $T'=T^{20}$ and $e'\le(T')^{-1000}$.

The pairing $h$ depends only on the uniform law of $W_0$
by equivariance. We may therefore couple $W_0$ afresh with
the original box of side $M_\nu$, matching their common
part. The probability of mismatch is
\[
 1-(M_0'/M_\nu)^d\le d(M_\nu-M_0')/M_\nu\le\tau'/4 .
\]
At a sampled prime $P_0$ the full periods on the smaller side
add at most $dP_0^n/M_0'\le dY^n/R'\le\tau'/4$.
Thus the same residue tuple works on both sides at tolerance
$\tau'$ by the comparison following \eqref{eq:innerlevels}.

Compare the two realizations
at that tuple as above, with error $\le40d e'\sqrt{T'}$ in
distance.
The observation changes by $O(T^{-10})$ by the
same conditional entropy estimate.
Both norms are
$O_M(\sqrt T)$, so the pairing changes by at most $1/(2T)$.
This proves \eqref{eq:midaux}.

We now construct the second local input for the
whole list of $kN$ pairs $(B_i,V_i)$. For this estimate the
primes satisfy $\iota_{v'}\sigma=\iota_{v'}^p$,
$C_M<p$, $p^d\le T$ and
\[
 16e^{(J_*-I)\eta}=16A_\nu/H_\nu\le32cm\le p .
\]
The lower array vanishes from $I$ on, and the side bound above
is imposed with exponent also covering this input.
With $kN\le T$, $T^{-1}\le\eta$, $0\le s_{\nu p}\le\beta_*T$
and $\log|\operatorname{range}V_i|=h_\nu\le z\le T$,
we shall construct one centered auxiliary flag $W$ on fresh
independent coordinates, $\|W\|\le T^4$.

It has approximation bounds
$(T^{c_W},\beta_*T^{c_W},T^{-20})$ for a fixed sufficiently
large $c_W$.
Its local inequality is
\begingroup
\edef\insertnumber{\theequation a}
\renewcommand{\theequation}{\insertnumber}
\renewcommand{\theHequation}{jkerlocal}
\begin{align}
 b_{v'}((J\boxplus W)\boxplus V)
 &\le \beta_*/T+\sum_i\left\{
  s_{\nu p}(\log p+h_\nu+3\eta)
+200n\log(\beta_*T)\frac{\beta_*e^{I\eta}}p\right\}.
  \label{eq:jkerlocal}
\end{align}
\addtocounter{equation}{-1}
\endgroup
The variables for $W$ are independent of the joint input
for $J,V$. Apply \eqref{eq:disjointassoc} on these two blocks
with $(X,X',Y,Y')=(J,V,W,0)$. Their invariant projections
vanish, and hence
\[
 (J\boxplus W)\boxplus V=(J\boxplus V)\boxplus W
 =\widehat Y\boxplus W=Z_1 .
\]
Thus \eqref{eq:jkerlocal} gives the first bound in
\eqref{eq:jkerjoint} since $\beta_*e^{I\eta}=H_\nu$.
Independence gives exactly
\[
 [Z_1,F_0]=\sum_i[J_i,\mathcal F(B_i\bmod N_0)]+H((V_i)_i),
 \qquad \|Z_1\|^2=\|J\|^2+H((V_i)_i)+\|W\|^2 .
\]
Apply \eqref{eq:midaux} and $H((V_i)_i)=N\sum_\nu h_\nu$.
Finally $\|J\|\le 2kNd\sqrt T$, so
$\|Z_1\|^2\le4T^5+T^2+T^8\le T^9$.

\section{The local estimate at arbitrary residue degree}\label{split:resdegrees}
We prove \eqref{eq:jkerlocal} for the realization of
Section~\ref{split:middle}. Write $\beta=\beta_*$, $T'=T^{30}$
and $b=kN$. At a place above $p$ of residue degree $f$, the
direct bound for a residue with $p^f$ possible values is
$f\log p$ per unit weight. The subtraction in
\eqref{eq:jkerreduced} reduces this to $\log p$ up to the stated
errors. We use the same auxiliary flag at every place.

Keep $X_{i0}=B_i$. For each place and each $i$ introduce independent
uniform variables $X_{ij}$, $1\le j\le2n+1$, suppressing the place
in the notation. Let $\Gamma$ be the least power of $p$ at least
$(\beta T)^3$. Take sides
\[
 q_{i0}=M_\nu,\qquad q_{ij}=\Gamma^{n+3}
   \left\lfloor\frac{M_\nu}{\Gamma^{n+3+j}}\right\rfloor
   \quad(j>0).
\]
For $j=0$, $\Gamma q_{i1}\le M_\nu$. For $j\ge1$ use
$\Gamma\lfloor z/\Gamma\rfloor\le\lfloor z\rfloor$ with
$z=M_\nu/\Gamma^{n+3+j}$, obtaining
\[
 \Gamma q_{i,j+1}\le q_{ij}\quad(0\le j\le2n),\qquad
 \Gamma^{n+3}\mid q_{ij}\quad(1\le j\le2n+1).
\]
Since $p\le Z\le T$, minimality gives
$\Gamma<p(\beta T)^3\le(\beta T)^4$ as required in
Section~\ref{sec:moduli}.

For this residue calculation put $c_2=a_*$, independently of the
side exponent in the interval argument. Use the smaller tolerance
\[
 \tau'=(T')^{-4c_2-44}
       =\big((T')^{-c_2-10}/T'\big)^4 .
\]
Indeed $\beta^{-1}\le\tau'\le(T')^{-4c_2-4}$, so the
comparison following \eqref{eq:innerlevels} still applies.
We have
\[
 \max_{i,\,0\le j\le2n+1}
 \frac{d\Gamma^{n+4}}{q_{ij}}
 \le\frac{d}{Y^n(\beta T')^{a_*}}=o(\tau')
\]
by Lemma~\ref{res:skerside} and
$\beta\ge(T')^{10a_*+1000}$. This covers the fresh
translating boxes as well as the divisions of the original
sides used for changing lifts.

Put
\[
 l_i=\left(I-\left\lfloor\eta^{-1}\log(p/4)\right\rfloor\right)_+,
 \qquad a(r)=f_\nu^-(r).
\]
For $\sigma\ne1$, keep $f_\nu^+$ in direction $1$ through
$j=n$ and set it to zero thereafter. In direction $\sigma$ use
\[
 a_j(r)=
 \begin{cases}
 (a(r)-j)_+ & j\le n,\ r<l_i,\\
 a(r) & j\le n,\ r\ge l_i,\\
 0 & j>n,\ r<l_i,\\
 (a(r)-j+n+1)_+ & j>n,\ r\ge l_i .
 \end{cases}
\]
Thus $a_0=a$ and $a_{2n+1}=0$ since $a\le n$.
For $\sigma=1$ retain $f_\nu^++f_\nu^-$ at position zero
and set every additional function equal to zero.

With the mesh extended by
$\lceil\log T/\eta\rceil$ cells, the simultaneous realization
has sum $\Lambda=J\boxplus W$, $\|\Lambda\|\le T^3$, where $W$
has the independence and approximation bounds stated above.

Let $\mathcal I$ be the set of the $b=kN$ input indices, and set
\[
 \mathcal I^+=\mathcal V\times\mathcal I\times\{1,\ldots,2n+1\},
 \qquad \mathcal I_{\rm all}=\mathcal I\sqcup\mathcal I^+ .
\]
Position zero at \emph{every} place is the same index
$i\in\mathcal I$, with box $B_i$. Realize the boxes indexed by
$\mathcal I^+$ on fresh independent coordinates, taking their
product independently of the whole tuple $(B_i,V_i)_i$.
For instance choose one uniform coordinate of the required
cardinality per box coordinate. By Lemma~\ref{res:skerweight},
$|\mathcal V|\le dZ\le dT$.
Since $b,n\le T$, for large $T$ we have
\[
 \#\{\text{boxes}\}=b\bigl(1+(2n+1)|\mathcal V|\bigr)
 \le T^4,\qquad d\log q_{ij}\le T
\]
by $\log Q_*\le m\ell^2$. Lemma~\ref{res:skerside} gives
$q_{ij}\ge\Gamma^{n+4}Y^n(\beta T')^{c_2}$ for $j>0$,
and $q_{i0}\ge\Gamma q_{i1}$ gives the same lower bound
at position zero when $\mathcal V\ne\varnothing$.
If $\mathcal V=\varnothing$ we use the side estimate with
$\Gamma=1$ and take $W=0$.
For $K'=K_*+\lceil\log T/\eta\rceil$ we have
\[
 K'\le K_*+\lceil T\log T\rceil,\qquad
 y_{K'}\le e^\eta T y_{K_*}\le \beta T^3
\]
since $e^{K_*\eta}\le\mathcal T$ and $T=T_2$.
The extension leaves the old cell endpoints unchanged.

Use \eqref{rectsum} and the construction of
\eqref{eq:linktarget} on these boxes. Denote the flag of a
single box by $J_\gamma$, writing $\gamma=i$ at position zero
and $\gamma=(v',i,j)$ elsewhere. At position zero take
$J_\gamma=J_i$ with the original grouping. The added mesh
cells have coefficient zero there. At $j=2n+1$ both arrays
vanish since $a(r)\le n$, so take $J_\gamma=0$.
Set
\[
 W=\mathop{\boxplus}_{v',i,\,1\le j\le2n+1}J_{(v',i,j)},\qquad
 \Lambda=J\boxplus W ,
\]
where the added tuple is
independent of all $(B_i,V_i)$. Every permutation fixing
the added tuple fixes each added realization, hence $W$.
All summands have zero invariant projection. Applying
\eqref{eq:disjointassoc} on the independent coordinates
gives the displayed grouping, and
\eqref{eq:disjointmetric} gives the sum of squared norms.
On any single box \eqref{eq:digitpair}
bounds the squared norm of the target by $2n\log(T^3)$,
since at most two directions occur, on a mesh in
$[\beta,\beta T^3]$. The error $(T')^{-c_2}$ adds less than
one to this squared norm for large $T$. Consequently
\[
 \|W\|^2\le\|\Lambda\|^2=\sum_\gamma\|J_\gamma\|^2
 \le T^4(2n\log(T^3)+1)\le T^6 .
\]
For rational approximation there are at most
$2T^4 n(K_*+\lceil T\log T\rceil)\le(T')^2$
rectangles, each with coefficient at most one.

Use $c_2=a_*$ for this comparison, so the rectangle precision
parameter $D=(T')^{4c_2+100}$ is exactly the one fixed in
Section~\ref{sec:moduli} since $T'=U_*$.
Their radii and heights can be
bounded by $D^{C_0}$ and $\beta T^3D^{C_0}$, respectively,
with $C_0$ the fixed rectangle exponent.

With
$S_0=(T')^2(D^{C_0}+2)$, rounding and summing as after
\eqref{rectsum} gives radius $\le2S_0$, distance error
$\le 5(T')^2/D$ and height
\[
 \ll_M (T')^2(\beta T^3D^{C_0}+S_0\log(2S_0D)).
\]
For example, take $c_W=30(6+(4c_2+100)(C_0+1))$ as in
Section~\ref{sec:moduli}. Then $2S_0\le T^{c_W}$, the
height is at most $\beta T^{c_W}$, and the error is at
most $T^{-20}$ for large $T$.

Only now fix $v'\in\mathcal V$. Let $L$ be the reduction of
the entire $\Lambda$ there. The positions used at $v'$ are
\[
 \mathcal I\sqcup
 \bigl(\{v'\}\times\mathcal I\times\{1,\ldots,2n+1\}\bigr).
\]
Write $X^{(v')}$ for these boxes and $X^{\rm rem}$ for the
other boxes in $\mathcal I^+$. Their joint law is a product.
Each permutation used below on $X^{(v')}$ and fresh variables
extends by the identity on $X^{\rm rem}$. It fixes the summands
of $\Lambda$ indexed by $X^{\rm rem}$, by equivariance. We keep
these summands in $L$ throughout. In particular there is only
one choice of $W$ before reduction, even though the permutations
are chosen separately at each place. For a vector of
weights $t_i\in[0,1]$, let $D_j(t)$ be the reduced sum of
observations of $\iota_{v'}(\widetilde X_{ij})$ with weights
$t_i$. Let $B_j(s)$ be the local pairing of $\Lambda$ with
the local image of the corresponding observation sum with
weights $s_i=s_{\nu p}$. Put $s_*=\max_i s_i$ and
$t_i=s_i/s_*$, using zero if $s_*=0$.
We have
\begin{align*}
 b_{v'}(Z_1)&\le B_0(s)+\sum_i s_i h_\nu,\\
 B_j(s)&\le s_*[L,D_j(t)]+2T^3 .
\end{align*}
Indeed write $z_j$ for the weighted residue sum before
reduction with weights $s_i$.
The test at position zero is
$z_0\boxplus(\boxplus_i s_i\mathcal F(V_i))$ by the independent
product identity.
Put $H_i=\mathcal F(V_i)$ and take the opposite $H_i^-$ in
the original product coordinates. The observation defining $z_0$
and all summands of $\Lambda$ are on the complement of $V_i$.
By \eqref{eq:disjointzero} and the product decomposition,
\[
 [\Lambda,H_i]=[\Lambda,H_i^-]=0,\qquad
 [Z_1,H_i]=\|H_i\|^2=h_\nu .
\]
The same orthogonality holds for $z_0$ and for $H_j$ with
$j\ne i$ against both directions of this line. Hence we can
apply \eqref{eq:fullray} successively with directions $s_iH_i$,
omitting zero weights. This adds precisely $\sum_i s_i h_\nu$.

Write $V^-$ for the product opposite to $V$ in these coordinates.
Since $Z_1\boxplus V^-=\Lambda$, superadditivity in the first
argument after \eqref{eq:fullray} gives, with $\mathcal L$ denoting
local realization,
\[
 b_{v'}(\Lambda;\mathcal L(z_0))
 \ge b_{v'}(Z_1;\mathcal L(z_0))+b_{v'}(V^-;\mathcal L(z_0))
 \ge b_{v'}(Z_1;\mathcal L(z_0)).
\]
The term involving $V^-$ is nonnegative by \eqref{rayineq} and
$[V^-,z_0]=0$. This proves the first inequality.

For the second, the sum with weights $t_i$
is centered, and reduces to $D_j(t)$ by the product
splitting of the independent observations.
Apply
\eqref{eq:upperray} with scale $s_*$.
For $\sigma=1$, every residue satisfies $x^p=x$, hence $f=1$.

In this case we use position zero directly in the reduced
comparison \eqref{eq:jkerreduced}, as in
Lemma~\ref{res:jkerlocal} below.

Suppose $\sigma\ne1$. For each $0\le j<n$ pass from the list
at $j$ to that at $j+1$, one index $i$ at a time. At this step
the new index $(v',i,j+1)$ is unused. Only the $\sigma$
function changes, and
\[
 a_j(r)-a_{j+1}(r)=\one_{\{r<l_i,\ a(r)>j\}} .
\]
If $l_i>0$, the upper endpoint of each changed cell is at most
\[
 y_{l_i}=H_\nu\exp\big(-\eta\lfloor\eta^{-1}\log(p/4)\rfloor\big)
 \le 4e^\eta H_\nu/p\le 5H_\nu/p .
\]
For $l_i=0$ there is no changed cell.

\emph{The two residue classes in a single change.}
Use $x,y$
for the old and new indices, $X,Y$ for their independent boxes
of sides $Q_x,Q_y$, and write $\bar X,\bar Y$ for the residues
of their lifts.
Let $z$ be the whole weighted residue test before
the change.

Write $z_-$ and $z_y$ for the tests replacing $\bar X$
by $\bar X-\bar Y$ and $\bar Y$, respectively.
For brevity put
$\mathcal B(V,z)=b_{v'}(V;\mathcal L(z))$, where here
$\mathcal L$ denotes local realization without any further factor.

The shear $g_u$ adds $u\widetilde Y$ to $X$ modulo $Q_x$, fixing
$Y$ and the other boxes.
Put $\Lambda_u=g_u\Lambda$.
We have
\[
 \|\Lambda_u\|\le T^3,\qquad \|z\|\le\beta T^3,\qquad
 Q_x\ge\Gamma Q_y,\qquad p\mid Q_y.
\]
The second bound follows by summing at most $T$ terms of weight
$\le\beta T$ and norm $\le\sqrt{\log(p^d)}\le T$ before weighting.

Choose
\[
 T'=T^{30},\qquad A=\beta(T')^2,\qquad 4A<2^{K+1}\le8A.
\]
For a change confined to cells with upper endpoints $\le\lambda$
take $k=\lceil(T')^{60}\rceil$ negative integer nodes as
in Section~\ref{split:exchange}. Here $k$ counts interpolation
nodes only, and $b$ remains the original number of inputs.
Interpolate the integral roundings of $\beta\Lambda_{c_i}$
at these nodes, obtaining a filtration $h$ of sections. We claim that
\begin{align*}
 \operatorname{dist}\big(k^{-1}h(u)^\circ,\beta\Lambda_u\big)
 &\le\beta/(T')^9\qquad(0\le u\le8pA,\ u\in\Z),\\
 \frac{4(K+1)D(h)}{k\beta}
 &\le 6\log(8A)\lambda+24\beta T^{-870}.
\end{align*}
Here the circle denotes centering.

The two functions of the moving pair coincide outside direction
$\sigma$. In this direction they interlace. After dilation they
differ by $\beta$ on one digit of each changed cell and agree on
the other digits.

Thus for the union $\mathcal D$ of the
changed cells the calculation of \eqref{eq:exnorm} and
\eqref{eq:exjet} applies with
\[
 D_1=\beta\int_{\mathcal D}\dd y\le\beta\lambda,\qquad
 E_0=\beta^2(T')^{30}.
\]
To verify this for several cells, let $f_l(y),g_l(y)$ denote
the dilated arrays of $X,Y$ in direction $\sigma$ at digit $l$.
On a changed cell $r$ only $l=a_j(r)-1$ has
$(f_l,g_l)=(\beta,0)$. Since $\beta\le y\le y_{K_*}\le\beta T$,
the gap there is $k\beta/y-2$. All other digits have zero gap.
For $Z_2$ the squared norm of one ideal datum,
\eqref{eq:planeplus} thus bounds the squared norm of the
ideal interpolant $h^P$ by
\[
 k^2 Z_2-2kD_1+2\int_{\mathcal D}y\,\dd y,\qquad
 2\int_{\mathcal D}y\,\dd y\le\beta^2T^2=o(E_0).
\]
For the lower estimate use the simultaneous test on
page~\pageref{par:test}, with $\rho_l=f_l-g_l$. The supports
of the $\rho_l$ are disjoint and $\rho_l\le y$, so the total
weighted degree is at most
$\sum_l\int y\rho_l(y)\,\dd y/y=D_1$.
Use \eqref{eq:singlecell} after subdividing at the cell
endpoints, and add the common data on the independent
coordinates as in the proof of \eqref{eq:exinsert}.
The same test $\chi$ for all $k$ nodes gives
\[
 2k\Phi_P(\chi)-k^2\|\chi\|^2
 \ge k^2 Z_2-2kD_1-O_M(E_0)
\]
for the functional $\Phi_P$ of the ideal data. Thus
$d(h^P,k\chi)^2=O_M(E_0)$, also when $\mathcal D$ is empty.

For \eqref{eq:exreturn} the parameter in direction $\sigma$
is still $u$ because $u$ is rational.
Each evaluation is
off the nodes.
Conditional on $Y$, a wrap at any of the $k$ nodes or the
chosen evaluation puts the original $X$ within
$(k+2+8pA)Q_y$ of a face. The probability of their union is
\[
 \ll_M (k+8pA)/\Gamma
 \ll_M (T')^{60}\beta^{-3}+(T')^2\beta^{-2}
 =o(\tau')
\]
since $\beta\ge(T')^{10c_2+1000}$.

The total entropy of the independent boxes is at most
$T^5\le T'$. The probability of any redraw in the complete
periods at an auxiliary prime, writing $q_\gamma$ for each side, is bounded by
$T^4\max_{\gamma\in\mathcal I_{\rm all}}dY^n/q_\gamma=o(\tau')$ by the side bounds.
Consequently the simultaneous comparison following
\eqref{eq:innerlevels} applies at scale $T'$.
The logarithmic house in the matrix and collision estimates
is $O_M(\log(k+8pA))\le T'$ for large $T$.
Fix the nodes and their roundings once, hence also $h$.
For each $u$ separately choose an auxiliary prime as in
\eqref{eq:exreturn}. The exceptional weight therefore involves
only the nodes and one evaluation. The ideal squared norm
lies within $O_M(E_0)$ of $k^2Z_2-2kD_1$, and the same holds
for $\|h\|^2$ by the norm comparison in \eqref{eq:exnorm}.
Using the bound on $d(h^P,k\chi)$ in the proof of
\eqref{eq:exreturn} and contracting under centering gives
\[
 \frac{\operatorname{dist}(k^{-1}h(u)^\circ,\beta\Lambda_u)}{\beta}
\ll_M \frac{\sqrt{E_0}}{k\beta}
       +\frac1{k\beta}+(T')^{-20}
 \ll \frac{(T')^{15}}k+(T')^{-20}.
\]
The right side is $o((T')^{-9})$. Also $D(h)\le kD_1+O_M(E_0)$, so
\[
 \frac{4(K+1)D(h)}{k\beta}
 \le 6\log(8A)\lambda+
 O_M\big(\beta\log(8A)(T')^{-30}\big),
\]
where $4(K+1)\le6\log(8A)$ and $\log(8A)=o(T^{30})$.

Replace $\mathcal L(z)$ by a point $N$ of volume zero and
local bound $2A$ at distance at most
$\Delta=4\|z\|^2/A\le4\beta T^{-54}$.
Indeed the independent random variable sum has Gaussian weights of variance $\|z\|^2$.

Clip at $\pm A$ and center.
The squared clipping error is
at most $3\|z\|^4/A^2$ by the fourth moment, centering is
contractive and the local map is nonexpanding.
Centering the
clipped flag gives radius at most $2A$ and local volume zero.

For a step $\mathfrak b$ of $h$, the local degree estimate
proved below bounds the difference of the mean pairings on
\[
 \{pj:0\le j<2^{K-1}\},\qquad
 \{1+pj:0\le j<2^{K-1}\}
\]
by $4(K+1)D_b$. The required depth bound holds since
$4A<2^{K+1}$. Write $J_*=2^{K-1}$ and
$B(u)=b_{v'}(h(u);N)$. Integration over the steps gives
\[
 \min_{j<J_*}B(pj)
 \le J_*^{-1}\sum_{j<J_*}B(pj)
 \le J_*^{-1}\sum_{j<J_*}B(1+pj)+4(K+1)D(h).
\]
Indeed the full step contributes zero by the volume condition,
and the integral of the step degrees is $D(h)$. We have
$J_*=2^{K+1}/4\le2A$, so both progressions lie in $[0,8pA]$.
Choose $u_0$ minimizing in the first and $u_1$ maximizing in
the second. Thus a single pair works for the integrated bound,
\[
 b_{v'}(h(u_0);N)\le b_{v'}(h(u_1);N)+4(K+1)D(h)
\]
by integration of the step inequalities. Divide by $k\beta$. Centering contributes
nothing against $N$, and replacing the two evaluations and
then $N$ contributes in all at most
\[
 4(T')^{-9}(\Delta+\beta T^3)+4T^3\Delta .
\]
Together with $24\beta T^{-870}$ this is $\le\beta T^{-50}/2$
for large $T$. Hence
\[
 \mathcal B(\Lambda_{u_0},z)
 \le \mathcal B(\Lambda_{u_1},z)
       +6\log(8A)\lambda+\beta T^{-50}/2 .
\]

To transfer the inequality to the original coordinates use
\[
 \mathcal B(\Lambda,z)=\mathcal B(\Lambda_{u_0},g_{u_0}z),
 \qquad
 \mathcal B(\Lambda_{u_1},z)=\mathcal B(\Lambda,g_{u_1}^{-1}z).
\]
Off the carries $g_{u_0}z=z$ and $g_{u_1}^{-1}z=z_-$ since
$u_0\equiv0$ and $u_1\equiv1\bmod p$.
For either sign, conditioning on $Y$ bounds the failure by
$8dpA Q_y/Q_x\le T^{-1000}$, using the refined scale
$\beta\ge(T')^c$, $c\ge1000$, and $\Gamma\ge(\beta T)^3$.

Let $\delta_\pm$ be the distances in the two tests.
The entropy bound for observations taking at most $p^d$ values gives
\[
 \delta_\pm\ll\beta T^2
 \sqrt{T^{-1000}(1+d\log p+1000\log T)},\qquad
 2T^3(\delta_++\delta_-)\le \tfrac12\beta T^{-50}.
\]

Finally $\mathcal B(\Lambda,z_-)\le\mathcal B(\Lambda,z_y)$.
Indeed $\bar Y$ is uniform on the residue field independently
of $X$, so $\bar X-\bar Y$ is also independent of $X$.
The other observed positions avoid both indices. Adjoining the
full partition $F$ of $X$ with the weight of the changed coordinate
therefore gives
\[
 z_-\boxplus F=z_y\boxplus F,
\]
since either augmented observation determines the other.

For positive weight the opposite pair for $F$ is compatible
with $z_y$ and $\Lambda$. The former uses only the complementary
inputs, and each summand of the latter is fixed by the
stabilizer of its own box, hence belongs to the parallel set
for the $X$ coordinate. Compatibility is preserved by sums.
Writing $F^-$ for the opposite, we have
\begin{align*}
 \mathcal B(\Lambda,z_-)+[\Lambda,F]
   &\le\mathcal B(\Lambda,z_y\boxplus F),\\
 \mathcal B(\Lambda,z_y\boxplus F)+[\Lambda,F^-]
   &\le\mathcal B(\Lambda,z_y).
\end{align*}

For the first line choose product coordinates adapted to
$z_-$. Enumerate each fiber of the map $Y\mapsto\bar Y$
by the same set $J$, and denote its index by $j(Y)$.
The change of coordinates
\[
 (X,Y)\longmapsto (X,\bar X-\bar Y,j(Y))
\]
is a bijection onto a uniform product. Indeed, given $(x,c,j)$,
take the $j$th element of the fiber above $\bar x-c$ for $Y$.
All fibers have size $\operatorname{side}(Y)^d/p^f$ since
$p\mid\operatorname{side}(Y)$. No divisibility by $p$ is needed
for the side of $X$, including position zero. The change fixes
the unmarked inputs. The test $z_-$ uses only the last two
factors and the unmarked inputs.
Thus \eqref{eq:rayind}
gives $\mathcal B(F,z_-)=[F,z_-]=0$ and proves the first
line by \eqref{eq:rayplus}.

This use of independence does
not require the opposite of $F$ in the new coordinates.
In the second line translate back along the common line for
$z_y$ and $\Lambda$ by \eqref{eq:fullray}.
Parallelism gives
$[\Lambda,F]+[\Lambda,F^-]=0$.
For zero weight the tests
already coincide.

Combining the inequalities and using
$8A=8\beta T^{60}\le\beta T^{61}$ gives
\[
 \mathcal B(\Lambda,z)\le\mathcal B(\Lambda,z_y)
        +16\log(\beta T^{61})\lambda+\beta T^{-50}.
\]
Take $\lambda=5H_\nu/p$. Summing over the list and the first
$n$ changes gives
\begin{equation}\label{eq:firstn}
 B_0(s)\le B_n(s)+
 \sum_i n\left(80\log(\beta T^{61})H_\nu/p+\beta T^{-50}\right).
\end{equation}

\emph{Proof of the local degree estimate used above.}
We supply the dyadic argument since the logarithm in the term
comes from summing over depths. Put $J_*=2^{K-1}$ for this
calculation only, $E=2^{K+1}$ and $m=J_*+1$. Write $S_j$ for
the degree $<j$ sections of a saturated step $\mathfrak b$,
$r_b$ for its rank, and $D_b$ for its degree. By the definitions
before \eqref{eq:jetdeficit},
\[
 r(S_j)\ge j r_b-D_b,\qquad
 r(S_j)-r(S_{j-1})\le r_b\quad(j\ge1).
\]
Suppress the place on the depth shifts
and relative lengths of Section~\ref{sec:rays}.

For
$o\subseteq n\subseteq[-E]o$ put
\[
 C_n(S)=n^{\oplus j}\cap[-E]L_v(S)\quad(S\text{ in }j
 \text{ coordinates}),\qquad
 H_j=\ell(C_n(S_j),C_o(S_j)).
\]
\begin{lemma}[Length under a change of lattice]
Let\label{res:skerlength} $o\subseteq n\subseteq[-E]o$ and $S$ be a step in $j$
coordinates. Write $L=L_v(S)$ and $C=C_n(S)$. For $t\ge0$,
\begin{equation}\label{eq:changebasepure}
 C\cap[t]n^{\oplus j}=[t]C,\qquad
 \ell(C,[t]n^{\oplus j})=t\,r(S).
\end{equation}
\end{lemma}
\begin{proof}
We have $[t]n^{\oplus j}\subseteq[t-E]o^{\oplus j}$, and
purity at the origin gives
$[-E]L\cap[t-E]o^{\oplus j}=[t-E]L$.
Intersect with $[t]n^{\oplus j}$ to obtain the first identity.
For the second use $L\subseteq C\subseteq[-E]L$.
Compute the finite length $\ell(C,[t]L)$ through $L$ and
through $[t]C$. Since $\ell([t]C,[t]L)=\ell(C,L)$, this gives
\[
 \ell(C,[t]C)=\ell(L,[t]L)=t\,r(S).
\]

In particular $C_o(S)=L$. The same formula holds for $S$
a fiber in one coordinate.
\end{proof}

For an integer $u$ let $A_n(u)=\operatorname{ev}_u C_n(S_m)$
and define
\[
 \delta_n(u,t)=t r_b-\ell(A_n(u),[t]n),\qquad t\ge0 .
\]
\begin{lemma}[Error in evaluation at an integer]
For\label{res:skereval} the saturated step $\mathfrak b$, $o\subseteq n\subseteq[-E]o$
and every $u\in\Z$ we have
\begin{equation}\label{eq:evaldef}
 -\delta_o(u,E)\le
 \partial_v(\mathfrak b(u),n)-(H_m-H_{m-1})
 \le\delta_n(u,E).
\end{equation}
\end{lemma}
\begin{proof}
The change of coordinates
\[
 F\longmapsto \left(F(u),\frac{F(X)-F(u)}{X-u}\right)
\]
and its inverse $(c,G)\mapsto c+(X-u)G$ have integral
matrices. They therefore transport the lattices $C_\bullet$
in both directions by Section~\ref{sec:raybase}.
Intersect the transformed sections with the zero first
coordinate. By saturation this intersection is
$0\oplus S_{m-1}$. Since $C_\bullet$ preserves intersections
and direct sums, the kernel on either lattice is precisely
$(X-u)C_\bullet(S_{m-1})$. The same holds after translation
by $[t]$.
Subtracting kernel lengths from section lengths for the
pairs $(C_n,C_o)$ and $(C_n,[t]C_n)$, respectively, gives
\begin{align*}
 \ell(A_n(u),A_o(u))&=H_m-H_{m-1},\\
 \ell(A_n(u),[t]A_n(u))&=t\big(r(S_m)-r(S_{m-1})\big)
                    \le t r_b .
\end{align*}
In the second line we used Lemma~\ref{res:skerlength} and the
rank bound on the image of evaluation.

Abbreviate $A_n(u),A_o(u)$ to $A_n,A_o$. The images satisfy
\[
 A_n\subset F_n=C_n(\mathfrak b(u)),\qquad
 A_o\subset F_o=C_o(\mathfrak b(u)).
\]
The stationary cutoff in \eqref{intpair} gives
$\ell(F_n,F_o)=\partial_v(\mathfrak b(u),n)$.
By \eqref{eq:changebasepure},
\[
 \ell(F_n,A_n+[E]F_n)
   = E r_b-\ell(A_n,[E]n)=\delta_n(u,E)
\]
since $A_n\cap[E]F_n=A_n\cap[E]n$, and likewise for $o$.
For $A,B\subseteq F$, additivity
through $A+B$ gives
\[
 \ell(F,B)=\ell(F,A+B)+\ell(A,B).
\]
Use $(F,B,A)=(F_n,F_o,A_n)$ and $(F_o,[E]F_n,A_o)$.
Since $[E]F_n\subseteq F_o$, $[E]F_o\subseteq[E]F_n$
and $[E]A_n\subseteq A_o\cap[E]F_n$, we obtain
\begin{align*}
 \ell(F_n,F_o)&\le\ell(F_n,A_n+[E]F_n)+\ell(A_n,A_o),\\
 \ell(F_o,[E]F_n)&\le\ell(F_o,A_o+[E]F_o)+\ell(A_o,[E]A_n).
\end{align*}
The first line proves the upper estimate in \eqref{eq:evaldef}.
For the lower one, the second line reads
\[
 Er_b-\ell(F_n,F_o)
 \le\delta_o(u,E)+\ell(A_n,[E]A_n)-\ell(A_n,A_o).
\]
Use $\ell(A_n,[E]A_n)\le Er_b$ and cancel $Er_b$.
\end{proof}

\begin{lemma}[Sum of evaluation errors at dyadic depths]
For\label{res:skerdyads} $J_*=2^{K-1}$, $E=2^{K+1}$, $m=J_*+1$ and the lattices
above, every $a\in\Z$ satisfies
\begin{equation}\label{eq:dyaddef}
 \sum_{j<J_*}\delta_n(a+pj,E)\le 2J_*(K+1)D_b.
\end{equation}

\end{lemma}
\begin{proof}
Fix $1\le J\le m$ consecutive points $u_j=v+pj$, $0\le j<J$,
and let $R$ be the coefficient image of $C_n(S_m)$ under
remainder modulo $\prod_{j<J}(X-u_j)$. This polynomial is monic
and integral, so the remainder matrix is integral and
$R\subseteq n^{\oplus J}$. Put $P_t=[t]n^{\oplus J}$.
Padding a section of $S_J$ with zeros gives a section of
$S_m$, and its remainder is unchanged. Applying the same
integral maps to the lattices gives $C_n(S_J)\subseteq R$.
Consequently by purity
\[
 \ell(R,P_s)\ge s\,r(S_J)\ge s(Jr_b-D_b)
 \qquad(s\ge0)
\]
by applying the length identity for $C_n(S_J)$ at depth $s$.
For $J=1$ this gives
$\delta_n(v,2)\le2D_b$.

Let $V_{ji}=u_j^i$ for $0\le i,j<J$. Set
$c=p^{J-1}(J-1)!$, and form the matrix $L$ whose $j$th column
is the coefficient vector of
\[
         (-1)^{J-1-j}\binom{J-1}{j}
                  \prod_{0\le i<J,\ i\ne j}(X-u_i).
\]
Evaluation gives $VL=c\,1_J$, hence $LV=c\,1_J$ as well,
both identities over $\Z$. In what follows $V^{-1}$ on
submodules denotes inverse image. Put
\[
 a=\ord_p c=J-1+\ord_p((J-1)!),\qquad s\ge a,\qquad
 B=P_0\cap V^{-1}P_s,\quad X_0=R\cap B\cap V^{-1}P_{2s}.
\]
The only matrix operations on the local modules use $V,L$
themselves. By the integer action in Section~\ref{sec:locreal},
\[
 [a]X_0=c X_0=LVX_0\subseteq L P_{2s}\subseteq P_{2s},
 \qquad X_0\subseteq P_{2s-a}\subseteq P_s.
\]
Since $P_s\subseteq B\subseteq P_0$ and
$[s]B=P_s\cap V^{-1}P_{2s}$, this proves
\[
             (R\cap B)\cap[s]B=X_0.
\]
Put $R_s=R\cap P_s$. By additivity through $R\cap B$ and
$R_s$, respectively,
\[
 \ell(R\cap B,[s]B)-\ell(R,P_s)
 =\ell(R_s,[s]B)-\ell(R,B).
\]
Translation gives $\ell(R_s,[s]B)=\ell([-s]R\cap P_0,B)$.
This dominates $\ell(R,B)$ since $[s]R\subseteq R\subseteq P_0$.
Consequently
\begin{align*}
 \ell(R,P_s)&\le\ell(R\cap B,[s]B)
 =\ell(R\cap B,V^{-1}P_{2s})\\
 &\le\sum_{j<J}\big(\ell(A_n(u_j),[2s]n)
                       -\ell(A_n(u_j),[s]n)\big).
\end{align*}

For the last inequality the image of $R\cap B$ in each
coordinate under $V$ lies in
$A_n(u_j)\cap[s]n$. Taking all coordinates together modulo
$[2s]n$ gives at most the sum of their lengths.

Subtract from $sJr_b$ to get
\[
 \sum_{j<J}(\delta_n(u_j,2s)-\delta_n(u_j,s))\le sD_b .
\]
For $i=1,\ldots,K$ use
$s=2^i$, $J=2^{i-1}$. The factorial valuation is
$\sum_{h\ge1}\lfloor(J-1)/p^h\rfloor\le J-1$.
Thus $a\le 2(J-1)\le s$. Partition the progression into
$J_*/J$ consecutive blocks. Their total contribution is at
most $(J_*/J)sD_b=2J_*D_b$ at each doubling. Summing the
$K$ differences from depth $2$ to $2^{K+1}$ and adding
$\sum_{j<J_*}\delta_n(v+pj,2)\le 2J_*D_b$ proves
\eqref{eq:dyaddef}.
\end{proof}

Finally take $n=[-2A]N$, so $o\subseteq n\subseteq[-E]o$.
This shift adds the same $2Ar_b$ to each fiber degree. Use
the upper bound of Lemma~\ref{res:skereval} at $pj$ and the lower
bound at $1+pj$. The common $H_m-H_{m-1}$ cancels. Apply
Lemma~\ref{res:skerdyads} with $n$ and $o$, respectively, and divide
by $J_*$. This proves the asserted $4(K+1)D_b$ bound.

For the subsequent changes take the auxiliary one-layer function
in direction $\sigma$ on the cells
\[
 I+1\le r<I+\lfloor\eta^{-1}\log(p^{f-1})\rfloor-1.
\]
Use the empty set if the right endpoint is smaller. Thus
\[
 m_i=\eta\big(\lfloor(f-1)\log p/\eta\rfloor-2\big)_+
 \ge (f-1)\log p-3\eta.
\]
The cells fit in the extended mesh since $p^{f-1}\le p^d\le T$.

Let $U_j$ be the reduced auxiliary realization at position $j$.
Define $L'$ as for $L$, translating the $X_{in}$ modulo their sides
by independent uniform boxes of side $\Gamma^{n+4}$. We shall prove
\begin{equation}\label{eq:auxmoves}
\begin{aligned}
 [L,U_n]&\le[L,U_{2n+1}]+(n+1)b/T',\\
 [L,U_{2n+1}]&\le[U_n,L']+8b(T')^{-9}\|L\|.
\end{aligned}
\end{equation}
Write $E$ for the sum of these two errors. We also need
\begin{equation}\label{eq:auxgain}
 [U_n,D_n(t)]\ge\upsilon:=\sum_i t_i(m_i-(T')^{-4}).
\end{equation}
Lemma~\ref{res:jkerlocal} will combine these estimates with
\eqref{eq:firstn} and \eqref{eq:jkerreduced}.
\subsection{Changing the lift of an auxiliary residue}
We prepare the proof of \eqref{eq:auxmoves} and
\eqref{eq:auxgain} by changing the lift at a fixed place.
All realizations in this subsection are reduced at that place.
Put $P=p^{f-1}$, $h=p^f$.
The auxiliary function on one input is supported in
\[
 [e^\eta H_\nu,e^{-\eta}P H_\nu].
\]

If the auxiliary interval contains no cells, all $m_i$ and
$U_j$ vanish. Then \eqref{eq:auxmoves} holds with zero on
both sides apart from the errors, and the right hand side
of \eqref{eq:auxgain} is nonpositive. We may therefore assume
$f>1$, so $\sigma\ne1$, and the ratio of the upper to the
lower endpoint is $e^{-2\eta}P\le h/2$.

Here is the form of \eqref{eq:digshift} that we need.
In a product of inputs to the auxiliary sum, change one box
$D$ of side $Q$ to a box $D'$ of side $Q'$. Suppose that
$Z$ of side $Q_z$ is independent of the original list, that
the new list is jointly uniform and that
\[
 \Pr(\widetilde D'\ne\widetilde D+c\widetilde Z)\le\tau'/4,\quad
 \iota_{v'}(\sigma c)=0,\quad
 \log(1+\operatorname{house}(c))\le (T')^2,\quad
 \Gamma Q_z\le 2Q .
\]
Here $c\in\OO_M$, and we keep $\tau'=(T')^{-4c_2-44}$
with $c_2=a_*$. We use sides $\ge Y^n(\beta T')^{c_2}$
and $d\log Q,d\log Q',d\log Q_z\le T$. Then the distance of
the two sums is at most $8(T')^{-9}$.

Indeed use the interpolation of Section~\ref{split:exchange}
with $Z$ as second box of zero function, and use the parameter
$\sigma c$ for the additional lift.
Choose $a\in\OO_M$ representing each of the $h$ values of
$\iota_{v'}(\sigma a)$, taking $0,1$ for their own classes.
Reduction of the integral basis coordinates modulo $p$ gives
$\operatorname{house}(a)\ll_M p$. From the first $k'+h+1$
negative integers choose $k'=\lceil(T')^{60}\rceil$ nodes
avoiding all $\sigma a$ and $\sigma c$.

Fix the ordinary nodes and their rounded input flags once.
At a negative integer node $c_i$ the translating coefficient
is $c_i$ itself, since $\sigma c_i=c_i$. For a representative
$a$ put $D_a=(D+a\widetilde Z)\bmod Q$.
The maps
\[
 (D,Z)\longmapsto(D_a,Z),\qquad
 (D_a,Z)\longmapsto((D_a-a\widetilde Z)\bmod Q,Z)
\]
are inverse permutations. Thus $D_a,Z$ are independent uniform
boxes and their full joint partition is unchanged. Couple $D_a$
first and recover the auxiliary residues of $D$ by subtraction
as in \eqref{eq:exinsert}. At infinity couple $D,Z$ directly.

For the ordinary lifts we have wrap probability
$O_M((k'+p)Q_z/Q)$ and redraw probability at most
$dY^n/Q_\gamma$ for each side $Q_\gamma$.
The former is
$o(\tau')$ since $\Gamma\ge(\beta T)^3$ and we choose
$\beta\ge(T')^{10c_2+1000}$.

Take $c_2$ large enough for
the precision of \eqref{eq:exreturn}, and use the stronger
side margin $Y^n(\beta T')^{c_2}$ above.
Summing the
redraw bounds gives $r\le dT^4(\beta T')^{-c_2}$, below
both $\tau'/8$ and $(T')^{-900}$.

At the extra lift couple $D,Z$ and the unchanged boxes
first, as in \eqref{eq:digshift}. Write $E_\gamma,F_\gamma$
for the conjugate residues of $D,Z$ at an auxiliary split
prime $P_0$. For $D'$ take the residues
\[
 E_\gamma+\rho_{P_0}(\gamma c) F_\gamma\pmod {P_0^n}
 \qquad(\gamma\in\Gal(M/\Q)),
\]
where $\rho_{P_0}$ denotes reduction to the split factor at
depth $n$.
These residues, together with the untouched
ones, are uniform by the triangular change on the residue
tuple.
Their mismatch probability for $D'$ is at most $r+\tau'/4$.
In the same coupling the residues for the ordinary input
at $c_i$ are $E_\gamma+c_iF_\gamma$. The mismatch at any
of these inputs is contained in the union of the redraw
and ordinary wrap events, of probability $r+o(\tau')$.
Thus both comparisons use the same ideal plane at this
prime.

We need no independence of $D'$ and $Z$ on the boxes.
In fact $Z$ has zero function, and the extra lift is used
only for \eqref{eq:exreturn} and the comparison of values
at the same residue point.
The full partitions used to
bound the losses are inserted at the ordinary lifts and
at infinity.

To check the scale of the coupling error, apply the
comparison after \eqref{eq:innerlevels}
at $T_0=T'$ to the functions divided by $\beta$.
Both
the wrap and the redraw are then covered by $\tau'$,
giving distance $\le (T')^{-c_2}$ on the normalized list
outside weight $(T')^{-c_2}$.

Restoring the factor $\beta$
contributes at most $\beta(T')^{-c_2}$ in distance.
In particular
this fits the $\beta(T')^{-190}$ allowance before
\eqref{eq:exnorm}.
The logarithmic house bound contributes
$O_M((T')^2+\log k')$ per difference of nodes in the excluded
weight numerator and in the Taylor matrix estimates.

The collision bounds after \eqref{eq:innerlevels} absorb
this contribution. The auxiliary prime may be chosen
separately at each evaluation, since the interpolant over
$M$ and its reduction at $v'$ are already fixed.
For \eqref{eq:finitejetloss} use all $h$ points once each,
omitting the additional lift.
With $l,H$ the interval endpoints,
\[
 (1-H/(lh))\sum_{s\in\mathbb F_h}O_s(q'')
 \ll_M (1+H/l)\beta^2(T')^{30}.
\]
Thus every finite loss is $O_M(T\beta^2(T')^{30})$.
Here the comparison takes place in the residue space.
Keep the jet length $q''\ge 2\lceil\beta^2(T')^6\rceil$,
which covers both the rounded insertions and the rounding
of $W(s)/k'$ of radius at most $2\beta(T')^4+1$.

For $s=0,\sigma c$ the same point $0$ occurs on the
residue line.
Thus for the interpolant $W$ and its saturated
reduction $C$ the value estimate following \eqref{eq:exreturn}
gives
\[
 d\left(\frac{C(0)}{k'\beta},
           \frac{\overline{W(s)/k'}}{\beta}\right)^2
 \le \frac{2O_0(q'')+4\|W\|}{k'\beta^2}
 \ll_M T(T')^{-30}+\frac{T'}\beta .
\]
We used $\|W\|\ll k'\beta T'$. Since $\beta\ge(T')^{1000}$,
the distance is $o((T')^{-9})$. Applying \eqref{eq:exreturn}
at the two lifts and contracting under reduction proves the
bound $8(T')^{-9}$.

We spell out the independent variables used with this rule.
For sides $N,N_1$ divisible by $s$, take $A$ uniform of side
$N$ and $R$ independently uniform of side $N_1/s$. Set
coordinatewise
\[
 D=(A\bmod s)+sR,\qquad
 Z=(\lfloor A/s\rfloor-R)\bmod (N/s).
\]
The inverse formulas
\[
 A=(D+sZ)\bmod N,\qquad R=\lfloor D/s\rfloor
\]
give joint uniformity of $(D,Z)$. In fact the two product
sets have the same cardinality $N^d(N_1/s)^d=N_1^d(N/s)^d$.
Conditional on $D$, in coordinate $k$ exactly
$\lfloor D_k/s\rfloor$ of the $N/s$ choices of $Z_k$ give a wrap
when $N_1\le N$. The union bound gives
\[
 \Pr(\text{a wrap}\mid D)
 \le\frac{s}{N}\sum_{k=1}^d\lfloor D_k/s\rfloor\le dN_1/N .
\]
All independent outside entries are unchanged.

Take $N=q_{ij}$ with $j\ge n$, $s=\Gamma^2$ and
$N_1=N/\Gamma$.
Write $E=\iota_{v'}(\widetilde A)$.
We claim that the input $A$ can be replaced, at distance
$\le24(T')^{-9}$ in the reduced sum, by an input $A^*$ of
the same side whose only dependence on the original variables
is through $E$.

Pass from $A$ to $D$ by the inverse rule with $c=s$. Choose
$\pi$ of house $O_M(p^2)$ with
\[
 \pi\equiv p\bmod\mathfrak p^2,\qquad
 \pi\equiv1\bmod\mathfrak p'\quad(\mathfrak p'\mid p,\ \mathfrak p'\ne\mathfrak p),
 \qquad \mathfrak p=\ker\iota_{v'} .
\]
Indeed the displayed congruences can first be imposed modulo
$p^2\OO_M$ by the Chinese remainder theorem, then lifted by
reducing the integral basis coordinates modulo $p^2$.
Since $s$ is a power of $p$, only primes above $p$ enter
$(\pi,s)$. At $\mathfrak p$ the valuation of $\pi$ is one
by unramifiedness and at every other such prime it is zero.
Thus $(\pi,s)=\mathfrak p$.
Take $R'$ fresh of side $N/s$ and put
\[
 D'=(D+\pi\widetilde{R'})\bmod N_1,\qquad
 A^*=(D'+s\widetilde{Z'})\bmod N
\]
with $Z'$ fresh of side $N/s$.
Apply the comparison to $D\mapsto A$, $D\mapsto D'$ and
$D'\mapsto A^*$, reversing the first distance. In all three
applications $Q=N_1$, $Q_z=N/s$ and $\Gamma Q_z=N_1$.
The first and last wrap probabilities are at most $dN_1/N$.
For the middle one, conditional on $R'$, each coordinate of
$\pi\widetilde{R'}$ is $O_M(p^2N/s)$ in the integral basis.
Thus the wrap probability is
\[
 \ll_M\frac{p^2N}{sN_1}=\frac{p^2}{\Gamma}=o(\tau').
\]
Also $\iota_{v'}(\sigma\pi)=\iota_{v'}(\pi)^p=0$.

In fact $s\mid N_1$ and $s\mid N/s$ since
$\Gamma^{n+3}\mid N$ and $n\ge1$. Thus $A,D,D',A^*$
all have residue $E$ at $v'$ since $p\mid s$ and
$\pi\in\mathfrak p$.
The side margins follow from
$M_\nu\ge Y^n(\beta T)^{c_F(n+2)}$ and $\Gamma\le(\beta T)^4$
on increasing $c_F$.
In each application the input before
addition is uniform even conditionally on the translating
variable and the other entries of the list.

For the first
application this is the inversion above, for the other two
it follows by freshness and translation of a uniform variable
on the box group.
This checks the joint laws required for the
three distance bounds.

\begin{lemma}[Conditional distribution on a residue fiber]
In\label{res:skerfiber} the preceding construction let $\mathcal G$ contain the original
variables and $R$, with $(R',Z')$ independent of $\mathcal G$.
Then $A^*$ is conditionally uniform on the fiber of $E$.
For $x$ of side $N$,
\begin{equation}\label{eq:fiberrefresh}
 \Pr(A^*=x\mid\mathcal G)=
 \frac{h}{s^d}\left(\frac{s}{N}\right)^d
 {\bf1}_{\{\iota_{v'}(\widetilde x)=E\}} .
\end{equation}
\end{lemma}
\begin{proof}
Multiplication by $\pi$ on $\OO_M/s\OO_M$ has image
$\ker\iota_{v'}/s\OO_M$ of order $s^d/h$, and $R'$ is uniform
modulo $s$. This gives the first factor for the event
$D'\equiv x\bmod s$ in the indicated fiber. For each such
$D'$ there is exactly one $Z'$ modulo $N/s$ giving $x$.
In particular the index of $A^*$ within its fiber is uniform
and independent of $\mathcal G$.
\end{proof}

\subsection{The last position and the increase in the residue}
For the second inequality in \eqref{eq:auxmoves}, undo the fresh
translations in both arguments of the pairing on the right.
This gives the pairing of $L$ with the auxiliary list on
\[
 A_i=(X_{in}-\widetilde W_i)\bmod N_i,\qquad N_i=q_{in},
 \qquad W_i\ \text{of side }\Gamma^{n+4}.
\]
Use the preceding decomposition with $N=N_i$,
$N_1=q_{i,2n+1}$ and $s=\Gamma^{n+2}$ independently in
each coordinate. Since $s\mid N_i$ and $s\mid\Gamma^{n+4}$,
conditional on the original tuple $\mathbf X$ the residues
$A_i\bmod s$ are independent uniforms. Given $\mathbf X$,
for each $x_i$ of side $q_{i,2n+1}$ we must have
$A_i\bmod s=x_i\bmod s$ and $R_i=\lfloor x_i/s\rfloor$. Thus
\[
 \Pr((D_i)_i=(x_i)_i\mid\mathbf X)
 =\prod_i s^{-d}(q_{i,2n+1}/s)^{-d}
 =\prod_i q_{i,2n+1}^{-d}.
\]
for every tuple in the indicated boxes. For one index put
$z=M_\nu/\Gamma^{3n+4}\ge2$. Then
\[
 N=\Gamma^{n+3}\lfloor\Gamma^{n+1}z\rfloor,\qquad
 N_1=\Gamma^{n+3}\lfloor z\rfloor,
\]\[
 \Gamma N_1\le N,\qquad
 \Gamma N/s\le\Gamma^{n+3}z\le2N_1 .
\]
In the inverse change $D_i\mapsto A_i$ the translating box
has side $N/s$. The side bound follows from
$N/s\ge\Gamma^2Y^n(\beta T')^{c_2}$.
Here $p\mid s$, $\log(1+s)\le 2T$, and the carry probability
is at most $dN_1/N\le d/\Gamma\le\tau'/4$.
Unconditionally the $A_i$ are independent uniforms by
translation at fixed $(W_i)_i$. The inverse change therefore
gives the product law of the pairs $(D_i,Z_i)$, with uniform
independent components in each pair. For any $S$ excluding $i$,
\[
 \big((A_k)_{k\in S},(D_k)_{k\notin S\cup\{i\}},D_i,Z_i\big)
 \quad\text{has product law}.
\]
This is the law needed at the next change. The conditional
calculation above concerns only the $D_i$.
Writing $U(D)$ for the auxiliary sum after all changes gives
\[
 [L,U_{2n+1}]=[L,U(D)]
 \le [U_n,L']+8b(T')^{-9}\|L\|.
\]
Indeed use the same realization maps at the last sides for
both $U_{2n+1}$ and $U(D)$. Let $\mathcal A$ denote the tuple
of all active inputs of $L$, including those for the other places.
The last positions have zero functions in $L$. By the conditional
uniformity just proved and the independent choices across $i$,
\[
 \Pr((D_i)_i=x\mid\mathcal A)
 =\prod_i q_{i,2n+1}^{-d}
 =\Pr((X_{i,2n+1})_i=x\mid\mathcal A).
\]
On each fiber of $\mathcal A$ match the two inverse images of
each $x$ on a common finite refinement. The resulting permutation
fixes $L$ and carries $U_{2n+1}$ to $U(D)$ by equivariance.
The inequality then
follows by changing the entries from $D_i$ to $A_i$ in turn,
with distance at most $8(T')^{-9}$ each, and restoring the
translations in both arguments.

For \eqref{eq:auxgain} take $A=X_{in}$.
Write $A=(E,B)$
by indexing each residue fiber in a fixed order.
The
cardinality of every fiber is $N^d/h$, so $E$ and $B$
are independent uniform observations.
Denote full partitions after reduction by $R$ with the variable
as subscript.

Take the opposite $R_B^-$ adapted to the
product of $B$ with the independent tuple consisting of
$E$, the fresh fiber index of $A^*$ and the other entries.
By the full partition identities preceding
\eqref{eq:fullray},
\[
 R_E=R_A\boxplus R_B^-,\qquad
 [U_n,R_A]\ge m_i-(T')^{-5}.
\]
Indeed $R_A=R_E\boxplus R_B$ before reduction, and the
opposite cancels $R_B$ on this parallel set.
By Lemma~\ref{res:skerfiber} the complementary tuple for this
choice of opposite generates $A^*$ and the other inputs.

For the second pairing we use the full $A$ line with
opposite adapted to $A$ and the other original inputs.
Thus $U_n$ comes from a flag parallel to this latter line,
and the pairing is preserved.
Its value
before reduction is the function integral to the stated
accuracy, by \eqref{eq:exmasses} applied to the auxiliary
list.

Write $U_n^*$ for the sum with $A^*$ in place of $A$.
Independence and preservation on the $B$ line give
$[U_n^*,R_B^-]=0$. Since $\|R_B^-\|\le\sqrt{d\log N}$,
\[
\begin{aligned}
 [U_n,R_E]&\ge [U_n,R_A]+[U_n,R_B^-]\\
 &\ge m_i-(T')^{-5}-\|R_B^-\|d(U_n,U_n^*)\\
 &\ge m_i-(T')^{-5}-24\sqrt T(T')^{-9}\ge m_i-(T')^{-4}.
\end{aligned}
\]
Write $E_i$ for the residue of $X_{in}$. In the product
splitting of these independent observations, each partial sum
before reduction is perpendicular to both directions of the
next partition line. Applying Lemma~\ref{res:slocline}
successively gives $D_n(t)=\boxplus_i t_iR_{E_i}$.
Superadditivity and $t_i\ge0$ now give
\[
 [U_n,D_n(t)]\ge\sum_i t_i[U_n,R_{E_i}]
 \ge\sum_i t_i(m_i-(T')^{-4}),
\]
as required in \eqref{eq:auxgain}.

\paragraph{Moving the auxiliary function one position.}
For the first line of \eqref{eq:auxmoves}, insert zero functions
so that both sums use the same product of boxes. Move one auxiliary
entry from $j$ to $j+1$, $n\le j\le2n$.

Write $X,Y$ for these two consecutive
boxes, and $B$ for the remaining tuple.
Use the notation
of Section~\ref{sec:chainexchange} with $x_0=L$, $u_0$ the
current auxiliary sum and $u'$ the one after this change.

In particular $u_0$ uses the auxiliary function on $X$ and
zero on $Y$.
The other chosen auxiliary entries use neither
of these boxes.
For $a\in\OO_M$ put
$X_a=X+a\widetilde Y\bmod q_{ij}$.
Both moving sums use
this same $X_a$, so $[x_a,u_a]=[x_0,u_0]$.

The difference in depths of $X$ and $Y$ in the first list
is zero outside one direction and takes values in $\{0,1\}$
there. The following are enclosing intervals for this
difference, and the powers with which we pull back the two
tests, respectively.
\[
 \begin{array}{c|c|c|cc}
 j&\text{direction}&\text{interval}&x&u\\ \hline
 n&1 &[H_\nu,A_\nu]&P&1\\
 n+1,\ldots,2n&\sigma &[y_{l_i},H_\nu]&1&1
 \end{array}
\]
In fact at $n$ both lower depths agree, while at subsequent
steps the lower depth decreases by one wherever positive on
$r\ge l_i$. The intervals for the second list are contained in
$[e^\eta H_\nu,e^{-\eta}P H_\nu]$ in direction $\sigma$.

We verify the inputs to the two-interval calculation.
Use $\mathcal T=T'$ in \eqref{eq:exnorm}--\eqref{eq:exreturn}.
For an enclosing interval $[l,H]$ let $\mathcal D$ be the
union of the cells with unequal depths. In the notation there
replace $D_1,J(t)$ by
\[
 D_1=\beta\int_{\mathcal D}\dd y,\qquad
 J(t)=\beta\int_{\mathcal D}\min(t,y)\frac{\dd y}y.
\]
Partition $\mathcal D$ into the disjoint sets $\mathcal D_r$
where the differing digit is $r$. The two depths at each
height differ by at most one, the first being larger on
$\mathcal D$. Thus the two arrays interlace. In the notation
of \eqref{eq:singlecell} use
\[
 \rho_r(y)=
 \begin{cases}
 \beta\one_{\mathcal D_r}(y)&\text{at ordinary nodes},\\
 \min(t,y)\one_{\mathcal D_r}(y)&\text{at insertion}.
 \end{cases}
\]
The bound $\rho_r(y)\le y$ follows from $l\ge\beta$.
Since $k'\beta>2H$, the graded gap on the changed digit
is $k'\beta/y-2$. The remainder in \eqref{eq:exnorm} is
therefore bounded by
\[
 2\sum_r\int_{\mathcal D_r}y^2\,\frac{\dd y}{y}
 \le H^2-l^2 .
\]
The common term on the other digits and the constant tests
in \eqref{eq:exinsert} are unchanged.
In particular
$J(H)=D_1$ and $J(l)=l\beta(m_X-m_Y)$, also for an empty
difference.
All other functions of $X,Y$ coincide in the
other directions.

The bounds on sides, wraps, number of
digits and height of the lifts used for the change of
auxiliary residue apply here too, since $q_{ij}\ge
\Gamma q_{i,j+1}$.
The total logarithm of the box
cardinalities is at most $T^5$, and the number of conjugate
digits at most $dnT^4$, both below $T'$.
All endpoints
are between $\beta$ and $\beta T^2$.

For each list separately $H/l\le h/2$.
Indeed for the first
list use $A_\nu/H_\nu\le p/16$ and $y_{l_i}\ge4H_\nu/p$.
Thus the finite loss bound proved above gives
\eqref{eq:exfib}--\eqref{eq:exhigh} with errors
$O_M(T^{-250})$ in distances, squared norms, pairings and
jets divided by $\beta$, for jet arguments up to $\beta T^4$
in \eqref{eq:exhigh}.

Indeed, set $\xi=C/(k'\beta)$ and
$\Delta_{\rm f}=\max_{s\in\mathbb F_h} O_s(q'')/(k'\beta^2)$.
For the ordinary lifts $s_a$ the value estimate following
\eqref{eq:exreturn} gives
\begin{align*}
 \Delta_{\rm f}&\ll_M T(T')^{-30}=T^{-899},\\
 d(\xi(s_a),w_a)
 &\ll_M\sqrt{\Delta_{\rm f}+T'/\beta}+(T')^{-9}
 \ll_M T^{-270}.
\end{align*}
The observation and list norms are $\le T^3$. Thus in the
squared norms, pairings and self jets divided by $\beta$,
the substitution error is $O_M(T^3 T^{-270})$ by
\eqref{eq:jetmixed} and $t\le\beta$ in \eqref{eq:exself}.
For the full observation pairings repeat the calculation
of \eqref{eq:exmasses} with the precision following
\eqref{eq:innerlevels}. Each normalized array error is
$\le(T')^{-c_2}$, and
\[
 2\sqrt{H_2(\tau')+2(T')^2\tau'}=o((T')^{-c_2})
\]
bounds the change of a full observation on redrawing the
quotients and residues. The original sum is parallel to
the observed full line in the product coordinates.
Lemma~\ref{res:slocline} therefore preserves this pairing
both at $v'$ and at a good split prime with unchanged origin.
At the latter prime the residue sum pairs with the product
observation by \eqref{eq:digitpair}, giving the required mass.
Thus even a factor $T^6$ for
summation and norms leaves error $o(T^{-250})$.

For \eqref{eq:exinf} on the auxiliary side we need
$[R_X,u_1]$ small. Here $p\mid q_{ij},q_{i,j+1}$, so
\[
 \iota_{v'}(\widetilde X_1)
 =\iota_{v'}(\widetilde X)+\iota_{v'}(\widetilde Y)
\]
is uniform independently of $(X,B)$.
Apply Lemma~\ref{res:skerfiber} to $X_1$ with the original
variables including $(X,Y,B)$. Write $X_1^*$ for its new lift
and $N=q_{ij}$. For each $x$ in this box,
\[
 \Pr(X_1^*=x\mid X,B)=
 \frac h{N^d}\Pr\big(\iota_{v'}(\widetilde X_1)
               =\iota_{v'}(\widetilde x)\mid X,B\big)=N^{-d}.
\]
Thus $(X_1^*,B)$ is independent of $X$. Choose the opposite
for the full $X$ partition in this product splitting. By
Lemma~\ref{res:slocline} the auxiliary sum on $X_1^*$ and
the selected entries of $B$ pairs to zero with $R_X$ also
after reduction.

Thus $|[R_X,u_1]|\le24\sqrt T(T')^{-9}$.
The second mass
$m_Y$ in this list is zero.
With $\Delta_\infty=O_\infty(q'')/(k'\beta^2)$ the reverse
loss estimate following \eqref{eq:exreturn} gives
\begin{align*}
 \Delta_\infty
 &\le \frac H\beta\big(|[R_X,u_1]|+
       \|R_X\|d(\xi(1),u_1)\big)+O_M((T')^{-30})\\
 &\ll_M T^2\sqrt T\big((T')^{-9}+T^{-250}\big)
 \ll_M T^{-245},
\end{align*}
where $\xi$ now denotes the auxiliary test. Consequently
\[
 d(\xi(\infty),u')\ll_M
 \sqrt{\Delta_\infty+T'/\beta}+(T')^{-9}\ll_M T^{-122}.
\]
The self jet, after division by $\beta$, incurs an error
$\ll_M\Delta_\infty+T'/\beta+T^3 T^{-122}$.
This gives \eqref{eq:exinf} with errors $O_M(T^{-115})$.

For $j=n$ the finite nodes after pullback agree since
\[
 \iota_{v'}(\sigma a)^P=\iota_{v'}(a)^{p^f}=\iota_{v'}(a).
\]
For $j>n$ they already agree. Put $\theta=e^{-\eta}$.
Write $[L_1,H_1]$ and $[L_2,H_2]$ for the main and auxiliary
intervals after pullback. Set $L_0=\min(L_1,L_2)$,
$H_0=\max(H_1,H_2)$. The bounds used from \eqref{eq:exgap}
are separation and $H_0/L_0\le h/2$. Here we have
\[
 \begin{array}{c|cc}
 &\text{separation}&H_0/L_0\ \text{at most}\\ \hline
 j=n & H_2\le\theta L_1
        & P A_\nu/H_\nu\le h/16\\
 j>n & H_1\le\theta L_2
        & P H_\nu/y_{l_i}\le h/4 .
 \end{array}
\]
In the first line the auxiliary interval ends at most at
$\theta$ times the start of the pulled main interval.
In the second case the main interval ends at most at $\theta$ times
the start of the auxiliary interval.

To check the use of the ratio, put $r_0=H_0/L_0$ and use
the minimum $g_d$ over the $h$ finite points as in
Section~\ref{sec:chainexchange}.
Write $\xi,\zeta$ for the main and auxiliary tests after pullback. For each test let $b_0$ denote its pullback exponent, so $b_0=P$
for the main test at $j=n$ and $b_0=1$ otherwise. At a finite
point $v$ and at infinity the change of variable in
Proposition~\ref{res:intpull} gives, for the original test $\xi_0$,
\[
 \ell_v(tA,F_{b_0}^*\xi_0)=b_0\ell_{v^{b_0}}((t/b_0)A,\xi_0),
 \qquad D(F_{b_0}^*\xi_0)\le b_0\,D(\xi_0).
\]
Thus $L_0/b_0$ lies below or at the original lower endpoint,
$H_0/b_0$ lies above or at the upper endpoint and
$H_0/b_0\le\beta T^3$. The high jet at infinity may therefore
be tested at $H_0$ and every finite low jet at $L_0$.
Each error increases by at most $P\le T$, while the
constant pairings are unchanged. In the notation of
Lemma~\ref{res:slocfinite} we obtain
\[
 \begin{aligned}
 \sum_a g_a&\le H_0([R_Y,\chi(v_d)]-m_Y)+2o,\\
 H_0([R_Y,\chi(v_d)]-m_Y)&\le
 H_0(m_*-[R_d^*,\chi(v_d)])+2o,\\
 L_0(m_*-[R_d^*,\chi(v_d)])&\le g_d+2o .
 \end{aligned}
\]
Since $hg_d\le\sum_a g_a$, this gives
\[
 (h-r_0)g_d\le(4+2r_0)o,\qquad
 g_d\le(8/h+2)o\le10o .
\]
Thus the finite calculation uses only $r_0\le h/2$.
The estimate involving $\sqrt h$ for the narrower intervals
in \eqref{eq:exgap} is unnecessary here.
In the separated comparison let $\psi$ denote the test on
the higher interval and $\omega$ the other test. Use
\[
 (s,w,\psi,\omega,L,P_s)=
 \begin{cases}
 (0,\infty,\xi,\zeta,L_1,P),&j=n,\\
 (\infty,0,\zeta,\xi,L_2,1),&j>n.
 \end{cases}
\]
The jet of $\psi$ at $s$ uses $L$ and $P_s\beta$, hence
the original lower endpoint and $\beta$ before pullback.
The high jet of $\omega$ uses $\theta L$, between the
upper endpoint of its interval and $H_0\le\beta T^3$.
Thus both comparisons stay in their proved ranges.

After pullback the finite errors are at most
$T^{-240}$ in the same units.
In the notation following
\eqref{eq:exgap}, $H_0\le\beta T^3$, so we may take
$o/\beta=O_M(T^{-237})$, $o_1=O_M(T^{-240})$ for
the finite calculation.
For $\delta=T^{-40}$,
\[
 \frac{\delta(N+U)}2+\frac{12o}{\delta^2\beta}
    +\frac{2o_1}{\delta}
 \ll_M T^{-34}+T^{-157}+T^{-200}.
\]

For the separated intervals $\|R_s\|\le\sqrt T$ by
$d\log q_{ij}\le T$. Hence $\|z\|/\beta\le T^{7/2}$.
The errors in \eqref{eq:exinf} give
$e_s,e_w\ll_M T^{-115}$ and, including the mass errors,
\[
 \frac{g}{\beta},\quad
 \frac{|B_+-B_-|}{\beta},\quad
 \frac{\|z\|e_w}{\beta},\quad o_1
 \ll_M T^{-110}.
\]
Here $o_1$ allows also the exchanged norm.
Put $\epsilon=(1-\theta)P_s\beta$. Since
$\beta/\epsilon\le1/(1-\theta)\le1+T$, the bound after
\eqref{eq:jetresidual} gives
\[
 \begin{aligned}
 [\psi,\omega]-[y,y']
 &\le\frac{|B_+-B_-|+\|z\|e_w}{\epsilon}
 +\|y\|e_w+\|\omega\|\sqrt{o_1+2g/\epsilon}\\
 &\ll_M (1+T)T^{-110}+T^{-112}
 +T^3\sqrt{(1+T)T^{-110}} .
 \end{aligned}
\]
Here $(y,y')$ is $(x_0,u')$ or $(u',x_0)$, respectively.
Both this error and the finite error are $o(T^{-30})$.
Adding the two inequalities and using $T'=T^{30}$ proves
\[
 [x_0,u_0]\le[x_0,u']+1/T'.
\]
Order the $b$ entries and write $U_{j,r}$ for the auxiliary sum
with the first $r$ entries at $j+1$ and the others at $j$.
For $0\le r<b$ the next entry uses a pair of boxes disjoint
from all the other selected boxes. Hence the preceding bound
applies with $u_0=U_{j,r}$ and $u'=U_{j,r+1}$. Since
$U_{j,b}=U_{j+1,0}$,
\[
 [L,U_n]-[L,U_{2n+1}]
 =\sum_{j=n}^{2n}\sum_{r=0}^{b-1}
 \big([L,U_{j,r}]-[L,U_{j,r+1}]\big)
 \le (n+1)b/T'.
\]
This proves the first line of \eqref{eq:auxmoves}.

\subsection{The subtraction in the reduced pairing}
We combine \eqref{eq:auxmoves} and \eqref{eq:auxgain} to prove
the reduced comparison \eqref{eq:jkerreduced}.
Write $y=L$, $u=U_n$, $a=D_n(t)$.
For the identity case use $u=0$, $a=D_0(t)$, $E=0$.
In either case denote the selected independent boxes by $X_i$
and the fresh translating boxes by $W_i$.

Use product coordinates for the full tuple of old boxes
(including the unselected ones), the independent $V_i$ and
the fresh boxes. Indeed the joint tuple is uniform, so on
a common finite uniform refinement each fibre has the same
size. Numbering its elements supplies an independent index
which we leave fixed. The conditional bijection
\[
 (X_i,W_i)\longmapsto ((X_i+W_i)\bmod\operatorname{side}(X_i),W_i)
\]
defines a pattern permutation $g$ fixing all other inputs.
In particular $gF=F$ for the full partition of the fresh
tuple. Choose the opposites to the two full partitions in
these product coordinates, before translating.
For $\sigma\ne1$ it gives $gy=L'$.
In the reduced model let $F,G$ be the full partitions
of $(W_i)_i,(X_i)_i$, respectively. Write $a'$ for the residue
observation of $(W_i)_i$ with weights $t_i$.

Write $\omega$ for the side of $W_i$. Since $p\mid\omega$,
the coordinates of $W_i$ modulo $p$ are uniform on
$(\mathbb Z/p\mathbb Z)^d$. In the chosen integral basis
the map to the residue field is the quotient
$\OO_M/p\OO_M\twoheadrightarrow\OO_M/\mathfrak p$ at the
prime $\mathfrak p$ corresponding to $v'$. Each residue thus has
$\omega^d/p^f$ preimages in the box. Number these preimages
in each fiber. The residue and the resulting index are
independent uniforms and together determine $W_i$.
Give the residue weight $1-t_i$ and the index weight one.
For the sum $C$ of these observations, the product splitting
on residues and indices gives
\[
 [F,C]=\sum_i\left((1-t_i)f\log p+
                      \log(\omega^d/p^f)\right).
\]
In particular
\[
 a'\boxplus C=F,\qquad [F,C]=\|F\|^2-K,\qquad
 K=\sum_i t_i f\log p .
\]
Here $0\le t_i\le1$. Write $Q_i$ for the side of $X_i$.
In the two cases
\[
 (Q_i,\omega)=
 \begin{cases}
 (M_\nu,\Gamma)&\sigma=1,\\
 (q_{in},\Gamma^{n+4})&\sigma\ne1 .
 \end{cases}
\]
The side bounds give $d\omega/Q_i\le\tau'/4$ at $T'=T^{30}$.
In particular
\[
 \|F\|^2=bd\log\omega\le\sum_i d\log Q_i\le bT,\qquad
 \|a\|^2\le\sum_i t_i^2 f\log p\le bT .
\]
Here the bound on $\|a\|^2$ uses only the cardinality of
the residue field. In particular, for $\sigma=1$ we require
no uniformity of $\bar X_i$ modulo $p$.
Outside a set of probability at most $d\omega/Q_i$ for each
$i$, the translated residue equals $\bar X_i+\bar W_i$.
Consequently
\[
 \operatorname{dist}(ga\boxplus G,a'\boxplus G)\le r,\qquad
 r(2T^3+T^2)\le(T')^{-10},\qquad [F,a]\ge0 .
\]
To verify this, let $E_i=\bar X_i+\bar W_i$ in the
residue field. Conditional on the entire tuple $X$, the
$E_i$ are independent uniform variables. If $G_i$ denotes
the full partition of $X_i$, then
\[
 t_i\mathcal F(E_i)\boxplus G_i
 = t_i\mathcal F(E_i,X_i)\boxplus(1-t_i)G_i
 = t_i\mathcal F(\bar W_i)\boxplus G_i .
\]
Here all observations are in the reduced model.

The first equality splits the full partition of $(E_i,X_i)$
on independent coordinates. For the second use the bijection
$(E_i,X_i)\leftrightarrow(\bar W_i,X_i)$ and split again.
The reduced observations on different blocks $(X_i,W_i)$
are independent with zero invariant projection, so the
product identity sums these equalities over $i$.
Replacing the actual translated residues by $E_i$
contributes at most
\[
 r=2b\sqrt{e_{\rm bin}(\tau'/4)+(\tau'/4)\log(p^d)}
\]
by \eqref{eq:obsdist} and contraction of addition. Indeed, with
$\xi=\tau'/4=(T')^{-4c_2-44}/4$,
\[
 e_{\rm bin}(\xi)\le\xi\log(e/\xi),\qquad
 r\le 2T\sqrt{\xi\bigl(\log(e/\xi)+T\bigr)}
 \ll_{c_2}T^{3/2}(T')^{-2c_2-22}.
\]
This gives the asserted bound for $T'=T^{30}$. Finally
the original observations defining $F$ and $a$ are independent,
so their pairing is zero. Reduction preserves norms and contracts
distance, hence $[F,a]\ge0$.

We next show that for $z=y,u$
\[
 [z,F]=0,\quad [z,C]\ge0,\quad
 \operatorname{dist}(g(z\boxplus F),z\boxplus F)\le o=50e',
 \qquad 2o(3T^3+T^2)\le(T')^{-10}.
\]
Here $e'=(T')^{-c_2}$ for sufficiently large fixed $c_2$.
Let $F^-,G^-$ denote the chosen opposites after reduction.
We also need parallelism to these lines, namely
\[
 [z,F]+[z,F^-]=0,\qquad
 [w,G]+[w,G^-]=0\quad(w=y,u,F,a').
\]
These identities suffice for reassociation and additivity
along the respective lines by Lemma~\ref{res:sabsTrans}.

\emph{Verification of the individual flag estimates.}
Write $\rho_p$ for reduction and $\widetilde F$ for the
observation of the translating boxes before reduction.
In both cases $z=\rho_p Z$ with $Z$ a centered realization
on independent variables disjoint from the translating boxes.

For $y$ this is the full array.
For nonzero $u$ use the
auxiliary realization restricted to the selected positions.
This is legitimate since projection
of the joint uniform tuple to those positions is uniform, their
sides have the required divisibility, and the other entries of
the auxiliary array are zero.
The zero flag is immediate.

The full tuple of old inputs fixes $Z$ in the sense that every
permutation fixing those inputs fixes $Z$.
Thus
$[Z,\widetilde F]=0$ by independence.
Moreover $Z$ is compatible
with the opposite pair of the translating boxes since it is
supported on their complement.

For the full line of the selected tuple, each summand of $Z$
is supported either on that tuple or on its complement. In the
first case apply \eqref{eq:fullparallel}, and in the second use
orthogonality to both directions. To see explicitly why this
passes to the sum, let $H,H^-$ be either of the two opposite
pairs before reduction and write $Z=\boxplus_\gamma Z_\gamma$.
By \eqref{eq:superpair},
\[
 0=[Z,H\boxplus H^-]\ge[Z,H]+[Z,H^-]
 \ge\sum_\gamma\big([Z_\gamma,H]+[Z_\gamma,H^-]\big)=0 .
\]
Thus both pairings are preserved by Lemma~\ref{res:slocline}.
For $F,a'$ use their support on the complement of the selected
tuple to obtain the same conclusion for the $G$ line.

This gives
$[z,F]=0$ by the argument preceding \eqref{eq:fullray}.
For each function $h$ of the translating boxes the original
pairing with its observation is also zero.
The pairing can
only increase on reduction by the rank inequality for
intersections.

Now $C$ is a sum of such reduced observations
with nonnegative weights, so $[z,C]\ge0$ by superadditivity.

To bound the displacement, denote all original boxes by
$V_\gamma$ of sides $Q_\gamma$, and the joint translating
tuple by $D_{\rm tr}=(W_i)_i$. Then
\[
 \widetilde{gV_\gamma}=\widetilde V_\gamma+\kappa_\gamma(D_{\rm tr})
\]
except with probability $\le\tau'/4$ per coordinate of the list,
where $\kappa_\gamma$ is the corresponding lift on the selected
positions and zero elsewhere.
Fix an auxiliary split prime $P$
of the realization and let $h$ be its digit depth.

Couple the
coordinates of each old box to uniform residues modulo $P^h$
by retaining complete blocks of length $P^h$ and resampling on
the incomplete block.
The joint uniform residues can be taken
independent of $D_{\rm tr}$, with error per box
$dP^h/Q_\gamma\le\tau'/4$ since $h\le n$, $P\le Y$ and
$Q_\gamma\ge Y^n(\beta T')^{c_2}$.

Splitting identifies the resulting ring residue with the list
of residues in all conjugate directions.

Call this uniform array $E$.
Add the conjugate residues of
$\kappa_\gamma(D_{\rm tr})$ to obtain $E'$.
Conditionally on $D_{\rm tr}$ this is a permutation.
For the entire list, the probability of an incomplete block
or a wrap in any box is at most
\[
 \sum_\gamma\frac{dP^h}{Q_\gamma}
 +\sum_i\frac{d\omega}{Q_i}
 \le 2dT^4(\beta T')^{-c_2}=o(\tau')
\]
by the side bounds and $\beta\ge(T')^{10c_2+1000}$.
Thus the same coupling has error at most $\tau'/2$ for
both arrays together.
Write $R(E)$ for the residue flag and $U_P$ for a full
residue observation. For a fresh independent uniform array
$D$ on the same product of residue groups, put $k=E'-E$.
Conditional on $D_{\rm tr}$ the pair $(E',D-k)$ has the
same product law as $(E,D)$, independent of $D_{\rm tr}$.
Since $(D-k,D_{\rm tr})$ and $(D,D_{\rm tr})$ determine
one another, the two translations in the proof of
\eqref{eq:fulltranslate} give, for $B=U_P(D,D_{\rm tr})$,
\[
 R(E)\boxplus B=R(E+D)\boxplus B
 =R(E'+D-k)\boxplus B=R(E')\boxplus B .
\]
Indeed every digit weight is at most one, so \eqref{eq:carry}
applies with upper array one in each translation.
At the two ends $D$ is independent of $(E,D_{\rm tr})$
jointly, and $E'$ is a function of this tuple. Consequently
$U_P(D)$ splits off in both expressions in the same product
coordinates. Since $\Pi U_P(D)=0$, the distance between the
two expressions is unchanged on removing this common summand
by the calculation following \eqref{eq:resind}. Thus
\[
 R(E)\boxplus U_P(D_{\rm tr})=R(E')\boxplus U_P(D_{\rm tr}).
\]
Hence at a prime good for both realizations the distance
after adjoining this single full observation is at most $2e'$
by contraction of addition and the triangle inequality.

The rational approximation used here must be accurate to
$e'$, even though the later height argument for $W$ requires
only $T^{-20}$. For either list the rectangle construction
above gives
\[
 5(T')^2/D\le e',\qquad G_*=\beta T^{c_W}+100T'
\]
as bounds for the distance and for both height and radius,
respectively. Here we center the rational sum once at the end
as after \eqref{rectsum}. For $\ell\le(T')^2$ rounded terms the
distance before centering is at most $3\ell/D$, and the mean
has absolute value at most $2\ell/D$. Subtraction of this mean
preserves height and leaves the radius at most $2S_0$ with
$S_0=(T')^2(D^{C_0}+2)$. A permutation gives the same bounds
for $gZ$.
The lower bound $(G_*/e')^{20}$ for the auxiliary prime
parameter is a fixed power bound in $\beta T'$ and is
imposed with the height requirements of
Section~\ref{sec:moduli}. Also $n\log Y\le T'$ and
$\tau'\le(e'/T')^4$. For this fixed $Z$ the exceptional
weights for the two lists and Lemma~\ref{res:sfltwice}
sum to at most $2e'+3e'<1$. We may therefore apply
\eqref{eq:twicereduce} at a common good prime, obtaining
\[
 \operatorname{dist}(gZ\boxplus\widetilde F,
                           Z\boxplus\widetilde F)
\le 2e'+14e'\le50e'
\]
since the translating tuple has entropy at most
$bd(n+4)\log\Gamma\le T'$ for large $T$.

Finally independence gives
$\rho_p(Z\boxplus\widetilde F)=z\boxplus F$
by preservation on the $\widetilde F$ line and
\eqref{eq:redsumerr}. Since $g$ fixes $D_{\rm tr}$ and reduction
is equivariant and nonexpanding, applying $\rho_p$ to the two
arguments of the last distance proves the claim.
This argument only commutes reduction
with a sum containing the independent random variable.

\emph{Combining the two flags.}
Set $P=(y\boxplus u)\boxplus F$. For $H=F,G$ the equality
$[w,H]+[w,H^-]=0$ is preserved under $\boxplus$ by
\eqref{eq:superpair} and opposition. Hence $P$ is parallel
to both lines. In the splitting along $F$ we have
$[y\boxplus u,F]=[y,F]+[u,F]=0$, so
\[
 [P,F]=\|F\|^2,\qquad
 \|P\|^2=\|y\|^2+2[y,u]+\|u\|^2+\|F\|^2.
\]
Translation along this line gives
\[
 P=(y\boxplus F)\boxplus u=y\boxplus(u\boxplus F),\qquad
 [P,y\boxplus F]=\|y\|^2+[y,u]+\|F\|^2.
\]
For the pairing identity use
$[A\boxplus u,A]=\|A\|^2+[u,A]$ at $A=y\boxplus F$
and $[u,A]=[u,y]$ in the splitting. Moreover
\[
 [gP,A]\ge[gP,gA]-o\|P\|=[P,A]-o\|P\|,\qquad
 [g(u\boxplus F),u]\ge\|u\|^2-o\|u\|.
\]
Use $P=A\boxplus u$ in the second argument and
$gP=gy\boxplus g(u\boxplus F)$ in the first.
Superadditivity gives
\begin{align*}
 [gP,P]&\ge[gP,y\boxplus F]+[gP,u]\\
 &\ge[P,y\boxplus F]+[gy,u]+[g(u\boxplus F),u]-o\|P\|\\
 &\ge\|y\|^2+\|F\|^2+[y,u]+[y,u]-E+\|u\|^2
          -o(\|P\|+\|u\|)\\
 &=\|P\|^2-E-o(\|P\|+\|u\|).
\end{align*}
Indeed $[gy,u]\ge[y,u]-E$ is precisely the comparison obtained
by changing positions. Therefore
$\operatorname{dist}(gP,P)^2\le2E+2o(\|P\|+\|u\|)$.
By superadditivity,
$[P,a]\ge[y,a]+[u,a]+[F,a]\ge[y,a]+\upsilon$,
using \eqref{eq:auxgain} for $\sigma\ne1$ and taking
$\upsilon=0$ for $\sigma=1$. Thus
\begin{align*}
 [y,a]+\upsilon&\le[P,a]=[gP,ga]
   \le [P,ga]+\|a\|\operatorname{dist}(P,gP),\\
 [P,ga]+[P,G]&\le[P,ga\boxplus G]
 \le[P,a']+[P,G]+r\|P\|,\\
 [P,a']&\le[P,F]-[P,C]
          \le\|F\|^2-[F,C]=K .
\end{align*}
In the second line, $P$ and $a'$ are compatible with the
$G$ pair, so $[P,a'\boxplus G]=[P,a']+[P,G]$.
The last line uses $a'\boxplus C=F$, $[P,F]=\|F\|^2$ and
$[P,C]\ge [y,C]+[u,C]+[F,C]$.
Cancelling $[P,G]$ therefore gives
\[
 [y,a]\le K-\upsilon+r\|P\|
 +\|a\|\sqrt{2E+2o(\|P\|+\|u\|)} .
\]
Substitute $\|a\|\le T$, $\|P\|\le2T^3+T^2$, $\|u\|\le T^3$
and the bounds on $r,o$ to obtain
\begingroup
\edef\insertnumber{\theequation a}
\renewcommand{\theequation}{\insertnumber}
\renewcommand{\theHequation}{jkerreduced}
\begin{equation}\label{eq:jkerreduced}
 [y,a]\le K-\upsilon+T\sqrt{2E+(T')^{-10}}+(T')^{-10}.
\end{equation}
\addtocounter{equation}{-1}
\endgroup
In the identity case both $E$ and $\upsilon$ vanish.

\begingroup
\edef\insertnumber{\thetheorem a}
\renewcommand{\thetheorem}{\insertnumber}
\renewcommand{\theHtheorem}{jkerlocal}
\begin{lemma}[Local estimate at all residue degrees]
For\label{res:jkerlocal} the simultaneous realization
$\Lambda=J\boxplus W$ constructed above, the same $W$ gives
\eqref{eq:jkerlocal} at every $v'\in\mathcal V$ and hence
$Z_1=\Lambda\boxplus V$ satisfies \eqref{eq:jkerjoint}.
\end{lemma}
\addtocounter{theorem}{-1}
\endgroup
\begin{proof}
Fix $v'\mid p$. Put $j=0$ for $\sigma=1$ and $j=n$ otherwise.
We claim
\[
 [L,D_j(t)]\le\sum_i t_i(\log p+3\eta)+T^{-10}.
\]
For $\sigma=1$, use $f=1$ and $E=\upsilon=0$ in
\eqref{eq:jkerreduced}. The remaining error is
$T(T')^{-5}+(T')^{-10}\le T^{-10}$.
For $\sigma\ne1$, \eqref{eq:auxmoves} gives
\[
 [L,U_n]\le[U_n,L']+E,\qquad
 E=(n+1)b/T'+8b(T')^{-9}\|L\|=O(T^{-28}),
\]
since $b,n\le T$, $\|L\|\le T^3$ and $T'=T^{30}$.
By \eqref{eq:auxgain} and $m_i\ge(f-1)\log p-3\eta$,
\[
 K-\upsilon\le\sum_i t_i(\log p+3\eta)+b(T')^{-4}.
\]
The claim follows from \eqref{eq:jkerreduced} since
$b(T')^{-4}+T\sqrt{2E+(T')^{-10}}+(T')^{-10}=O(T^{-13})$.

Returning to $B_j(s)$, use $s_*t_i=s_i$ even when $s_*=0$.
As $s_*\le\beta T$ and $\beta\ge T^{39}$,
\[
 B_j(s)-\sum_i s_i(\log p+3\eta)
 \le s_*T^{-10}+2T^3\le\beta/(4T).
\]
For $j=n$ use \eqref{eq:firstn}, and for $j=0$ use $B_0(s)=B_j(s)$.
In either case, since $b,n\le T$ and $\log\beta\ge39\log T$,
\begin{align*}
 80\log(\beta T^{61})&\le200\log(\beta T),\\
 B_0(s)-\sum_i s_i(\log p+3\eta)
 &\le200n\log(\beta T)\sum_i H_\nu/p
       +\frac{\beta}{4T}+bn\beta T^{-50}.
\end{align*}
The last two terms sum to at most $3\beta/(4T)$.
Thus in both cases
\[
 b_{v'}(Z_1)\le B_0(s)+\sum_i s_i h_\nu
 \le\frac{\beta}{T}+\sum_i
 \left(s_i(\log p+h_\nu+3\eta)+200n\log(\beta T)H_\nu/p\right).
\]
The reduction, the translating variables and the comparisons
at split primes were local to this proof. The resulting
inequality involves the same $J,W,V$ for all $v'\in\mathcal V$.
For any numbers $c_\nu$ independent of the copy index,
$\sum_i c_{\nu(i)}=N\sum_\nu c_\nu$. Apply this to the two
terms inside the sum, keeping the single error $\beta/T$
outside it. With $n=2m$ this gives the first bound in
\eqref{eq:jkerjoint}. The two others
follow from \eqref{eq:midaux} and the independence identities
following \eqref{eq:jkerlocal}.
\end{proof}

\begin{lemma}[Removing an independent summand]
Let\label{res:kerremove} $W^0$ be a rational grid
flag on coordinates disjoint from a fixed finite set $I$, of height
$\le B$, radius $\le R$ and spacing $\tau$, where
\[
 R\ge1,\qquad B\ge0,\qquad 0<\delta\le1,\qquad
 s=(B+3)/\delta,\qquad 0<\tau\le1/s .
\]
There is a rational grid flag $U$ of the same spacing and radius
$\le R+1$, supported outside $I$, with
$d(U,W^0)\le\delta$ and $\operatorname{ht}(U)\le B+1$,
such that every rational grid flag $x$ on $I$ of spacing
$\tau$, radius $\le R$ and $j(x)\le1/s$ satisfies
\begin{equation}\label{eq:dropaux}
 \operatorname{ht}(U)\le\operatorname{ht}(U\boxplus x)
                  +O_M(R\log^2(2R/\tau)).
\end{equation}
\end{lemma}
\begin{proof}
Among rational grid flags $u$ of spacing $\tau$ and radius
$\le R+1$ supported outside $I$, choose $U$ with
\[
 \operatorname{ht}(U)+s\,d(U,W^0)
 \le 1+\inf_u\{\operatorname{ht}(u)+s\,d(u,W^0)\}.
\]
Since $W^0$ is admissible and height is nonnegative,
\[
 \operatorname{ht}(U)+s\,d(U,W^0)\le B+1,\qquad
 d(U,W^0)\le\frac{B+1}{B+3}\delta<\delta .
\]
This fixes $U$ before $x$ is chosen. For every admissible
competitor $u$, subtracting $s\,d(U,W^0)$ and using the
triangle inequality gives
\[
 \operatorname{ht}(U)\le\operatorname{ht}(u)+1+s\,d(u,U).
\]
Fix $x$ as in the statement. Move its support by a permutation
exchanging $I$ with fresh coordinates outside $I$ and the
support of $U$. Starting with this copy $x_0$, choose $g_i$
exchanging the support of $x_i$ with fresh coordinates outside
both fixed sets, and put $x_{i+1}=x_i\boxplus g_i x_i$.
Thus all $x_i$ are supported outside both sets and $g_iU=U$.
With $D_i=2^i$ we have
\[
 \|x_i\|^2\le D_i R^2+D_i^2/s^2,\qquad
 D_{i+1}U\boxplus x_{i+1}
 =(D_iU\boxplus x_i)\boxplus g_i(D_iU\boxplus x_i).
\]
Indeed $\Pi(g_i x_i)=\Pi x_i$ and additivity gives
$\Pi x_i=D_i\Pi x$. By the disjoint support formula following
Lemma~\ref{lem:orth},
$[x_i,g_i x_i]=\|\Pi x_i\|^2=D_i^2j(x)^2$. Hence
\[
 \|x_{i+1}\|^2=2\|x_i\|^2+2D_i^2j(x)^2,\qquad
 \|x_i\|^2=D_i\|x\|^2+D_i(D_i-1)j(x)^2 .
\]
For the identity apply \eqref{eq:disjointassoc} with the two
copies of $D_iU^\circ$ on one block and $x_i^\circ,g_i x_i^\circ$
on the union of their supports, disjoint from the first block.
Add the invariant components by \eqref{eq:perpsplit}.

The radius of $x_i$ is at most $D_iR$ by induction. The
integer dilation $D_iU$ still has spacing $\tau$, so
$V_i=D_iU\boxplus x_i$ has that spacing and radius at most
$2D_i(R+1)\le4D_iR$. Apply \eqref{gridshift} with no places
to $V_i,g_iV_i$. Since their heights agree,
\[
 \frac{\operatorname{ht}(V_{i+1})}{D_{i+1}}
 \le\frac{\operatorname{ht}(V_i)}{D_i}
 +2\lambda R\log(8D_iR/\tau).
\]
Take $l$ least with $D_l\ge(R/\tau)^2$. Summing and using
homogeneity gives
\[
 \operatorname{ht}(U\boxplus D_l^{-1}x_l)
 \le \operatorname{ht}(U\boxplus x)+
O_M\big(lR\log(8D_lR/\tau)\big).
\]
Here moving the first copy off $I$ preserves the initial height
because it fixes $U$.
By nonexpansion and $D_l\ge(R/\tau)^2$,
\[
 d(U\boxplus D_l^{-1}x_l,U)^2
 \le D_l^{-2}\|x_l\|^2\le R^2/D_l+s^{-2}
 \le 2s^{-2}.
\]
Put $V=D_l^{-1}V_l$. For this possibly noncentered flag
the sampling identity in the proof of Lemma~\ref{res:rounding}
still gives
\[
 \tau^{-1}\int_0^\tau\operatorname{ht}(V^{[v]})\,\dd v
 =\operatorname{ht}(V),\qquad d(V^{[v]},V)\le2\tau .
\]
Choose a sample of at most the average height and clip its
weights to $[-r,r]$, $r=\tau\lfloor(R+1)/\tau\rfloor$.
Clipping discards nonnegative contributions to the height
integral. It fixes $U$ and is nonexpanding by the common
relative weight distribution. Sampling and clipping preserve
support outside $I$. The resulting competitor $u$ satisfies
\[
 \operatorname{ht}(u)\le\operatorname{ht}(V),\qquad
 1+s\,d(u,U)\le1+2s\tau+\sqrt2\le3+\sqrt2 .
\]
Since $\tau\le1/s\le1/3$ and $D_l<2(R/\tau)^2$,
\[
 l\le1+2\log_2(R/\tau),\qquad
 \log(8D_lR/\tau)\le\log(16(R/\tau)^3).
\]
Thus the accumulated error and $3+\sqrt2$ are both
$O_M(R\log^2(2R/\tau))$. Substitution in the comparison for
$U$ gives \eqref{eq:dropaux}.
\end{proof}
\section{Summation and the one-sided prime estimate}\label{split:summation}
We apply Lemma~\ref{res:jkerlocal} to the two sets of places and sum the errors in \eqref{cost}. After choosing the cap we integrate the resulting inequalities to prove \eqref{one} of Section~\ref{zero}.

\paragraph{Application to the two sets of places.}
Put $\rho=\lceil T_2^{10}\rceil$, $\delta=T_2^{-20}$,
$\Theta_n=\sum_{v'}\omega_{v'}|n_{v'}|$ and
$b_{v'}(P)=b_{v'}(P,n_{v'})$.
Here we work at the original
origins, so all offsets are zero.
Approximate
$\Phi_1,\Phi_2,\rho F_0$ within $\delta$ by centered rational
flags of radius $\le T_2^{52}$ and heights at most $B_1,B_1,B_2$
respectively, with $B_i\ll T_2^{11}$.

By independence and $\log Q_*\le m\ell^2$ their standard deviations
satisfy $\sigma\le\rho\sqrt{kNz}\le2T_2^{11}$. Apply
\eqref{eq:gaussianround}, rescaling the weights for $\rho F_0$.
For each centered normal weight $X$ the fourth moment
gives
\[
 \|X\one_{\{|X|>T_2^{50}\}}\|_2
 \le T_2^{-50}(\mathbb E X^4)^{1/2}
 \le \sqrt3(2T_2^{11})^2T_2^{-50}.
\]
A grid of spacing $\delta/10$ allows for centering.

For $W$ use the approximation constructed for
\eqref{eq:jkerlocal} with $T=T_2$. Thus one centered rational $W_1$
satisfies, simultaneously for the entire system of places,
\[
 d(W_1,W)\le\delta,\qquad R(W_1)\le T_2^{c_W},\qquad
 \operatorname{ht}(W_1)\le\beta_*T_2^{c_W}.
\]
Let $R_0,B_0$ be the maxima of one and the respective radii
and ordinary heights of $Y_\pm$, the three approximations and $W_1$.
Round $Y_\pm$ and the first two approximations at spacing
$\delta$, add with precisely the parentheses of $Y$, and center.
By \eqref{rounding}, \eqref{gridshift} and contraction, the
result $y$ has radius $\ll R_0$, ordinary height
$\ll_M B_0+R_0\log(2R_0/\delta)$, and
\begin{align*}
 H_n(y)&\le H_n(Y_+)+H_n(Y_-)
 -\sum_{v'}\omega_{v'}(b_{v'}(\Phi_1)+b_{v'}(\Phi_2))+2B_1\\
 &\hspace{12mm}+O_M(R_0\log(2R_0/\delta)+\delta\Theta_n),\\
 d(y,\widehat Y)&\le E_0:=
 8C_M(\epsilon+T_1^{-1})\sqrt{kN}+30\delta+T_2^{-5}\sqrt{kN}.
\end{align*}
Indeed the three additions have input radii at most
$R_0+2\delta,2(R_0+2\delta),4(R_0+2\delta)$.
Apply \eqref{gridshift} first with zero tests and then with $n$.
For the distance, centering is contractive and fixes $\widehat Y$.
The two approximations to $\Phi_i$ and the four roundings give
\[
 d(y,\widehat Y)\le
 \sum_{\pm}d(Y_\pm,P_\pm)+2\delta+4\cdot2\delta+d(Y,\widehat Y)
 \le E_0
\]
by \eqref{twoheight} and the choice of $\widehat Y$.
Write $f$ for the approximation to $\rho F_0$. The flags
$\widehat Y,\rho F_0$ have zero invariant projection, by
the realization and observation properties. Hence
$j(y)\le E_0$, $j(f)\le\delta$. Apply \eqref{eq:invfix} to
$y,f$ with accuracy $\tau=\delta/(10(B_0+3))$, then
\eqref{rounding} at the same spacing. The resulting grid flags
$y_1,f_1$ satisfy
\begin{align*}
 j(y_1)+j(f_1)&\le6\tau,\qquad
 d(y_1,\widehat Y)+d(f_1,\rho F_0)\ll_M E_0+\delta,\\
 H_n(y_1)&\le H_n(y)+O_M(R_0\log(2R_0/\tau)+(E_0+\delta)\Theta_n),\\
 \operatorname{ht}(f_1)&\le B_2+O_M(R_0\log(2R_0/\tau)).
\end{align*}

Indeed for either input $a=y,f$, let $a'$ be the centered
output of \eqref{eq:invfix} and $a_1$ its grid representative.
Before centering the grid we have
\[
 j(a_1)\le j(a')+d(a_1,a')\le\tau+2\tau.
\]
Since centering fixes $a$, the following bounds hold both
before and after centering the grid,
\[
 d(y_1,y)\le\lambda E_0+3\tau,\qquad
 d(f_1,f)\le\lambda\delta+3\tau .
\]
The local pairings therefore contribute at most
$(\lambda E_0+3\tau)\Theta_n$ to the increase of $H_n(y_1)$.
As in Section~\ref{sec:global}, evaluate all pairings on
the centered flags while keeping grid sums on their original mesh.

We explain the support requirement in \eqref{eq:dropaux}.
Place the original inputs and the independent variables of $W$
on disjoint blocks $I_0,J_0$ by matching equal fibers on
a common refinement, moving all flags and tests together.

Let $D$ support $y_1,f_1$ and $D'$ support the rational approximation
$W_1$ of $W$. Choose disjoint copies $D_1,D_2$ of $D\setminus I_0$
and $D'\setminus J_0$ outside the four sets. Let $g,g'$ exchange
the respective sets with their copies. Then
\[
 \begin{aligned}
 g\widehat Y&=\widehat Y,\qquad gF_0=F_0,\qquad g'W=W,\\
 H_n(gy_1)&=H_n(y_1),\qquad
 d(g'W_1,W)=d(W_1,W)\le\delta .
 \end{aligned}
\]
Indeed $g$ fixes the inputs of every test and local realization
is equivariant.
Both permutations preserve height, radius,
spacing and the norm of the invariant projection.
Hence we
may use $gy_1,gf_1,g'W_1$ in place of the three approximants.

The first two are supported on $I=I_0\cup D_1$ and the third
on $J_0\cup D_2$, disjoint from $I$.
Use \eqref{rounding} on the third approximation at spacing
$\tau$ to obtain $W^0$ with $\operatorname{ht}(W^0)\le B_0$.
Keep the original grid representatives in
$x=y_1\boxplus f_1$. With $s=(B_0+3)/\delta$,
\[
 j(x)\le j(y_1)+j(f_1)\le6\tau=\frac{3}{5s}.
\]
By \eqref{eq:invfix} and \eqref{rounding} the radii of
$y_1,f_1,W^0$ are $O_M(R_0)$. Take $R$ to be twice the
maximum of these radii and one. By
Proposition~\ref{res:gridshift}, $x$ is a grid flag of
spacing $\tau$ and radius at most $R$. Since
$\tau=1/(10s)$, Lemma~\ref{res:kerremove} with $B=B_0$
gives $U$ supported outside $I$ with
\[
 d(U,W)\le d(U,W^0)+d(W^0,g'W_1)+d(g'W_1,W)
 \le 2\delta+2\tau .
\]

Write $b_D=\sum_{v'\in D}\omega_{v'}b_{v'}$ and
$H_D=\operatorname{ht}-b_D$. Put $P=U\boxplus y_1$,
$Q=P\boxplus f_1$ and $L_0=R_0\log^2(2R_0/\tau)$.
To see $Q=U\boxplus x$, write $V^\perp$ for the component
in $\ker\Pi$ in \eqref{eq:perpsplit}. By \eqref{eq:disjointassoc},
\[
 (U^\perp\boxplus y_1^\perp)\boxplus(0\boxplus f_1^\perp)
 =U^\perp\boxplus(y_1^\perp\boxplus f_1^\perp).
\]
Restore the common invariant component
$\Pi U+\Pi y_1+\Pi f_1$. Apply \eqref{gridshift} with
radius $R+1$ and all the tests, then with radius $2(R+1)$
and the tests on $\mathcal V_0$ only. Since
$H_{\mathcal V_0}(P)=H_n(P)+b_{\mathcal V}(P)$, this gives
\begin{align*}
 H_n(P)&\le H_n(U)+H_n(y_1)+O_M(L_0),\\
 H_{\mathcal V_0}(Q)&\le H_n(P)+b_{\mathcal V}(P)
               +\operatorname{ht}(f_1)-b_{\mathcal V_0}(f_1)+O_M(L_0).
\end{align*}

On the other hand, \eqref{eq:dropaux} with $Q=U\boxplus x$
gives $\operatorname{ht}(Q)\ge\operatorname{ht}(U)-O_M(L_0)$.
Thus after cancellation of
$\operatorname{ht}(U)$ we have
\begin{align*}
 0\le{}& H_n(y_1)+\operatorname{ht}(f_1)
      -b_{\mathcal V\cup\mathcal V_0}(U)+b_{\mathcal V}(P)\\
 &+b_{\mathcal V_0}(Q)-b_{\mathcal V_0}(f_1)+O_M(L_0).
\end{align*}
Write $n_{v'}$ as the local image of $T_{v'}$.
The observation property gives $\Pi T_{v'}=0$. Since
$W$ and $T_{v'}$ have disjoint supports,
\eqref{eq:perpsplit} and \eqref{eq:disjointzero} give
\[
 b_{v'}(W)\ge[W,T_{v'}]=[W^\perp,T_{v'}]=0 .
\]
Put $d_U=d(U,W)$, $d_y=d(y_1,\widehat Y)$,
$d_f=d(f_1,\rho F_0)$. Contraction gives
\[
 d(P,Z_1)\le d_U+d_y,\qquad
 d(Q,Z_1\boxplus\rho F_0)\le d_U+d_y+d_f .
\]
The coefficient of the distance error at a place in
$\mathcal V$ is at most $d_U+(d_U+d_y)$, and at a place
in $\mathcal V_0$ at most $d_U+(d_U+d_y+d_f)+d_f$.
These sets are disjoint. Thus replacing $U,P,Q,f_1$ by
$W,Z_1,Z_1\boxplus\rho F_0,\rho F_0$ in the pairings gives an error at most
\[
 (2d_U+d_y+2d_f)\Theta_n\ll_M(E_0+\delta)\Theta_n .
\]

In particular the error involves no product of $d_y$ with $\rho$.
At each auxiliary place the test is the image of $a_2F_0$.
By \eqref{perturb} and Lemma~\ref{res:skerweight},
\[
 b_{\mathcal V_0}(Z_1\boxplus\rho F_0)-b_{\mathcal V_0}(\rho F_0)
 \le a_2\log N_0\left([Z_1,F_0]+\frac{\|Z_1\|^2}{2\rho}\right).
\]
Dropping the nonpositive term $-b_{\mathcal V\cup\mathcal V_0}(W)$
and substituting the upper bounds for $H_n(y_1)$ and $\operatorname{ht}(f_1)$ gives
\begin{align*}
 0\le {}& H_n(Y_+)+H_n(Y_-)
-\sum_{v'}\omega_{v'}\bigl(b_{v'}(\Phi_1)+b_{v'}(\Phi_2)\bigr)
 +b_{\mathcal V}(Z_1)\\
 &+a_2\log N_0\left([Z_1,F_0]+\frac{\|Z_1\|^2}{2\rho}\right)
 +\mathcal E_0,\\
 \mathcal E_0\ll_M{}& B_1+B_2+L_0+(E_0+\delta)\Theta_n .
\end{align*}
Apply Lemma~\ref{res:jkerlocal}. In \eqref{eq:jkerjoint}
the outside digits contribute
\[
 N\sum_{v'\in\mathcal V}\omega_{v'}\sum_\nu s_{\nu p}h_\nu
 +Na_2\log N_0\sum_\nu h_\nu
 =N\sum_{v'\in\mathcal V\cup\mathcal V_0}\omega_{v'}
                         \sum_\nu s_{\nu v'}h_\nu .
\]
By \eqref{outside} the remainder from these terms is
\[
 \Delta_{\rm out}
 =\sum_{v'}\omega_{v'}\left(
 N\sum_\nu s_{\nu v'}h_\nu-b_{v'}(\Phi_1)-b_{v'}(\Phi_2)\right)
 \le0 .
\]
Thus we may discard $\Delta_{\rm out}/N$.
After division by $N$ the remaining terms of \eqref{eq:jkerjoint},
including the quadratic term of \eqref{perturb}, are bounded above by
\[
\begin{aligned}
 &\sum_{v'\in\mathcal V}\omega_{v'}\sum_\nu s_{\nu p}\log p\\
 &+\sum_{v'\in\mathcal V}\omega_{v'}\left(
 \frac{\beta_*}{NT_2}+
 \sum_\nu\left(3\eta s_{\nu p}+
 \frac{400m\log(\beta_*T_2)H_\nu}{p}\right)\right)\\
 &+a_2\log N_0\left(\frac{k}{T_2}+\frac{T_2^9}{2N\rho}\right).
\end{aligned}
\]
Denote the sum of the last two lines by $\mathcal R$.
Substitute \eqref{twoheight} for each sign and subtract the
first sum from the cell sums as in Section~\ref{part:251}. Then
\begin{align*}
 &\sum_{v'\in\mathcal V}\omega_{v'} U_p
 +\sum_{v'\in\mathcal V_0}\omega_{v'}
           \sum_\nu(C^+_{\nu v'}+C^-_{\nu v'})
 \le D_++D_-+\mathcal E .
\end{align*}
Here $p$ lies below $v'$ in the first sum, and
\[
 \mathcal E\ll_M \mathcal R+
 \frac{|\mathcal E_0|+E_1}{N}
 +k\sum_{v'}\omega_{v'}\left(
 \frac{\beta_*}{T_1}+C_M\epsilon\bar s_{v'}\sqrt z\right).
\]

At each $Q\in\mathcal Q_0$ we have $3A_\nu/H_\nu\le6cm<Z<Q$
and $a_2\ge A_\nu$, so
\[
 C^+_{\nu v'}=\sum_{I_\nu\le i<J_\nu}\eta y_i
 =\frac\eta{e^\eta-1}(A_\nu-H_\nu)
 \ge(1-\eta)(A_\nu-H_\nu),\qquad C^-_{\nu v'}\ge0 .
\]
Indeed $\eta/(e^\eta-1)\ge e^{-\eta}\ge1-\eta$ since
$1-e^{-\eta}\le\eta$. Summing with \eqref{weightaux} gives
\begin{equation}\label{commonrefund}
 \sum_{p\in\mathcal S}a_\sigma(p)(\log p)U_p
 \le D_++D_--(1-\eta)\log N_0\sum_\nu(A_\nu-H_\nu)+\mathcal E .
\end{equation}
The term $-s_{\nu p}\log p$ in $U_p$ comes from the ordinary
place estimate for $Z_1$.

We now check the size of the error with the simultaneous choices
in \eqref{eq:innerlevels}. The entropy of a single observation
is at most $z$ since it is a function of $X$. Orthogonality
across inputs gives
\[
 |n_{v'}|^2\le Nz\sum_\nu s_{\nu v'}^2,\qquad
 \Theta_n\le\sqrt{kNz}\sum_{v'}\omega_{v'}\bar s_{v'}.
\]

In particular, since $kN\ge1$ and $T_1^{-1},T_2^{-5},\delta\le\epsilon$,
\[
 E_0+\delta\le
 (16C_M+32)\epsilon\sqrt{kN},\qquad
 \frac{\sqrt{kN}\sqrt{kNz}}{N}=k\sqrt z .
\]
Consequently
\[
 \frac{(E_0+\delta)\Theta_n}N
 \ll_M k\epsilon\sqrt z\sum_{v'}\omega_{v'}\bar s_{v'}
\]
by $T_1^{-1},T_2^{-5},\delta\le\epsilon$. For the other
errors put $R=S^3$. From the bounds in the sum of copies
and the approximation of $W$ we may take
\begin{align*}
 R_0&\ll_M N(R+1)+T_2^{c_1+52},\\
 B_0&\ll_M N(G+1)+E_1+(\beta_*+1)T_2^{c_1+52}.
\end{align*}
Here $G$ covers both single-copy bounds. Indeed the two radii
are at most $2N(\lambda R+2)$ and the ordinary heights are at
most $ND_\pm+E_{\rm add}$ in the proof of
Proposition~\ref{res:kershift}. We have $c_W\le c_1$ by the
choice following \eqref{eq:innerlevels}. Since $G,G_1$ are fixed
powers of $\beta_*\mathcal T$, the preceding bounds imply
\[
 \log(2R_0/\tau)
 =\log(20R_0)+\log(B_0+3)+20\log T_2
 \ll_{M,B}\log m,\qquad
 \log(\beta_*G_1)\ll_{M,B}\log m .
\]
It follows that
\[
 E_1+B_1+B_2+L_0
 \ll_{M,B} (NRT_1)^{c_0}(\log m)^{c_0}
       +(N(R+1)+T_2^{c_1+52})(\log m)^2\le\beta_* .
\]

For the last inequality take $b_1'$ in Section~\ref{sec:moduli}
larger than twice the degrees in $\mathcal T$ on the right,
increasing it further to cover the other lower bounds there.
Only the constants in the logarithm estimates can then change.

Since $\rho\ge T_2^{10}$ and $\log N_0\le\mathcal T$, the
auxiliary terms from the two scales satisfy
\[
 \begin{aligned}
 a_2\log N_0\left(\frac{k}{T_2}+\frac{T_2^9}{2N\rho}\right)
 &\le \frac{3ka_2\mathcal T}{2T_2}\le ka_2,\\
 \frac{k\beta_*\log N_0}{T_1}&\le k\beta_* .
 \end{aligned}
\]
The additive error $\beta_*/T_2$ in \eqref{eq:jkerjoint}
occurs once at each place. After division by $N$ it contributes
\[
 \frac{\beta_*}{NT_2}\sum_{v'\in\mathcal V}\omega_{v'}
 \le \sum_{v'\in\mathcal V}\omega_{v'}\sum_\nu
                      \frac{\beta_*}{\mathcal T}.
\]
Combining the estimates yields
\begin{align*}
 \mathcal E\ll_M {}&
 \sum_{v'\in\mathcal V}\omega_{v'}\sum_\nu
 \left(\frac{\beta_*}{\mathcal T}
 +C_M^2\epsilon\bar s_{v'}\sqrt z+
 \eta s_{\nu p}+ m\log(\beta_*T_2)H_\nu/p\right)\\
 &+k(C_M^2\epsilon a_2\sqrt z\log N_0+a_2+\beta_*).
\end{align*}

\subsection{Summing the errors}\label{par:sumkernel}\label{part:253}
The cancellation between \eqref{commonrefund} and the height
bounds reduces a possible contribution of order $kam\ell^2$
to $O(ka\ell^2)$. Chebyshev's
bound controls the remaining prime sums with Frobenius weights.

\begin{proposition}[Weighted cell inequality]
For\label{res:kercost} every $\sigma\in G$, the sums $U_p$ satisfy \eqref{cost}
with the moduli of Section~\ref{sec:moduli}, the arrays of
Proposition~\ref{res:kershape} and the truncations of
Section~\ref{part:254}.
\end{proposition}
\begin{proof}
By Proposition~\ref{res:kerordinary} the two height bounds in
\eqref{commonrefund} satisfy
\begin{align*}
 &D_++D_--(1-\eta)\log N_0\sum_\nu(A_\nu-H_\nu)\\
 &\qquad=2kaE+\sum_\nu A_\nu\log(q_\nu/N_0)
 +\log N_0\sum_\nu\big(\eta A_\nu+(1-\eta)H_\nu\big).
\end{align*}
Since $N_0\mid Q_*$, Lemma~\ref{res:skermoduli} gives
$\log N_0\le m\ell^2$. Hence
\[
 \log N_0\sum_\nu(\eta A_\nu+(1-\eta)H_\nu)
 \ll k(\eta a+a/m)m\ell^2\ll ka\ell^2 .
\]
Since $C_M\le\ell$ and $\log(\beta_* T_2)\ll_M\ell$, the local and
global errors for each $\nu$ are $O_M(L_{\nu p})$ and $O_M(G_\nu)$,
respectively, where
\begin{align*}
 L_{\nu p}&=\frac{\beta_*}{\mathcal T}
 +\ell^2m^{-2}\frac{ma}{p}\sqrt{dm\ell^2}
 +\eta s_{\nu p}+\frac{m\ell H_\nu}p,\\
 G_\nu&=\ell^2m^{-2}a\sqrt{dm\ell^2}\log N_0+a+\beta_* .
\end{align*}

By \eqref{weightaux} the local weights over $\sigma$ sum to
$a_\sigma(p)\log p$. We use $s_{\nu p}\le2ma/p$, $H_\nu\le ca/m$,
$a_\sigma(p)\le1$ and Chebyshev's bound \cite[(III)]{zagier} with partial summation
\[
 \sum_{p\le Z}\log p\ll Z,\qquad
 \sum_{p\le Z}\frac{\log p}{p}\ll\log Z\le\ell .
\]
Consequently, uniformly in $\nu$,
\begin{align*}
 \frac1a\sum_{p\in\mathcal S}a_\sigma(p)(\log p)L_{\nu p}
 &\ll_{M,c}\frac{\beta_* Z}{a\mathcal T}
       +\frac{\ell^4}{\sqrt m}+\eta m\ell+\ell^2,\\
 \frac{G_\nu}a&\ll_M
       \frac{\ell^3\log N_0}{m^{3/2}}+1+\frac{\beta_*}a
       \ll_M 1+\frac{\ell^5}{\sqrt m}.
\end{align*}
In \eqref{digitlog} the extra digit and rounding contribute at most
$2ka(d^{-1}\log q+(2C+3)\ell)$. Hence
\begin{align*}
 &
 \frac1{ka}\left(\sum_{p\in\mathcal S}a_\sigma(p)(\log p)U_p
 -\frac{\log q}{d}\sum_\nu A_\nu n_\nu\right)\\
 &\qquad\le 2E+O_{M,B}\left(\ell^2+\frac{\ell^5}{\sqrt m}\right)
 \ll_{M,B}\ell^{c+6},
\end{align*}
since $\eta m\le1$, $Z\le\mathcal T$ and $\beta_*\le a$.
This proves \eqref{cost}.
\end{proof}
\subsection{Choosing the cap}\label{part:254}
We truncate at $D(Y)$ for $Y=A_\nu/p$, setting the
truncation to zero when $D(Y)$ is below $\beta_*/\mathcal T$.
Since $\log(A_\nu/Y)=\log p$, the constant part of the integral
cancels the subtraction in Section~\ref{part:251}.

For the comparison with $W_4$, suppress $\nu$ and write
$A'=r_\nu a$, $H=H_\nu$, $t=t_\nu$, $F=F_\nu$. Set
\[
 Y=A'/p,\qquad
 D(y)=y\,[F(\max(y,j_0))-t(vy)]_+,\qquad
 s=\begin{cases} D(Y),&D(Y)\ge\beta_*/\mathcal T,\\
                 0,&\text{otherwise}.\end{cases}
\]
\begin{lemma}[Truncation at an individual prime]
For\label{res:kercap} $p\in\mathcal S$ and each $\nu$, the choice $s_{\nu p}=s$
above satisfies $0\le s\le mA'/p$ and gives \eqref{depth}.
\end{lemma}
\begin{proof}
On $(0,j_0]$ we have $t(y)=n_\nu$ and
$F(j_0)\le t(j_0)=n_\nu$. Hence $[F(j_0)-t(vy)]_+$ is
nondecreasing and vanishes for $y\le\beta_*=j_0/v$.
For $j_0<y\le A'$ we have $vy>vj_0\ge A'$. Thus
$D(y)=yF(y)$ is nondecreasing there by Section~\ref{part:240}
and $D(y)\ge j_0F(j_0)\ge D(j_0)$. Since $F(y)\le t(y)$
on $[j_0,A']$, we obtain
\[
 0\le D(y)\le y(t(y)-t(vy))\quad(0<y\le A'),\qquad s\le mY.
\]
This choice can be made simultaneously for all $\nu,p$
before the height comparison. Indeed, if $s>0$ then
\[
 \frac{\beta_*}{\mathcal T}\le s\le\frac{mA'}p
 \le\frac{2ma}p\le 2a\le y_{K_*}\le\beta_*\mathcal T,
\]
using $4a\le y_{K_*}$ and $K_*\le2L$ from
Section~\ref{sec:moduli}, with $v^2\le q^2\le\mathcal T$.
Thus the same truncations are admissible at both scales
in \eqref{eq:innerlevels}. Since $p\ge32cm$,
\[
 Y\le\frac{2a}{32cm}\le\frac H{16}.
\]
Hence all cells in $(H,A']$ satisfy the cutoff $y_i\ge3Y$
for $C_p(f^+,A',s)$, and $t(y)-t(vy)=1$ there.

Discarded lower cells have right endpoint $\le3e^\eta H/p\le4H/p$.
Their contribution is at most
\[
 \int_0^{4H/p}\min\{y(t(y)-t(vy)),s\}\frac{\dd y}y
 \le\int_0^{4H/p}n_\nu\dd y=4n_\nu H/p .
\]
On a retained cell $(y_i,y_{i+1}]$ the value
$f=t(y)-t(vy)$ is constant. Indeed $vy$ runs through the cell
with index $i+L$, or lies beyond $y_{K_*}$ where $t$ vanishes.
Thus $f=f^+(i)$ above $H$ and $f=f^-(i)$ below $H$.
Since $\min(yf,s)\le (y/y_i)\min(y_i f,s)$,
\[
 0\le\min(yf,s)-\min(y_i f,s)\le(e^\eta-1)s\le2\eta s .
\]
The interval $(\beta_*,A']$ is a union of mesh cells and
$D$ vanishes on $(0,\beta_*]$. Each retained cell has logarithmic
length $\eta$, so
\[
 \int_0^{A'}\min(D(y),s)\frac{\dd y}{y}
 \le C_p(f^+,A',s)+C_p(f^-,H,s)+2\eta s K_*\eta+4n_\nu H/p.
\]
Subtracting $s\log p$ gives
\begin{align}
 &C_p(f^+,A',s)+C_p(f^-,H,s)-s\log p\notag\\
 &\qquad\ge\int_0^Y D(y)\frac{\dd y}{y}
 -4n_\nu H/p-2\eta s K_*\eta
 -(\beta_*/\mathcal T)\log(A'/\beta_*).\label{depth}
\end{align}
Indeed, if $s=D(Y)$, monotonicity gives
\[
 \int_0^{A'}\min(D(y),s)\frac{\dd y}{y}
 =\int_0^Y D(y)\frac{\dd y}{y}+s\log(A'/Y),
 \qquad A'/Y=p.
\]
If $s=0$, monotonicity and $D|_{(0,\beta_*]}=0$ give
\[
 \int_0^Y D(y)\frac{\dd y}y
 \le(\beta_*/\mathcal T)\max\{0,\log(Y/\beta_*)\}.
\]
\end{proof}
\subsection{Integration of the function inequalities}\label{part:255}
Summing Lemma~\ref{res:kercap} over $\nu$ and applying \eqref{shape}
gives a lower bound involving $g_4(y/w)-g_4(vy/w)$. Integration yields
the two kernels of Section~\ref{part:234}. We then pass to real $X$
by taking $m=\lceil\sqrt X\rceil$.

\begin{proposition}[One-sided prime estimate]
For\label{res:kerone} every $0<\alpha<1/2$ there exists $A=A(M,\alpha)\ge1$
such that, for any fixed $B>A$ and all sufficiently large $X$,
each completely split prime $X^A\le q\le X^B$ and each
$\sigma\in G$ admit $Z\ge(qX)^2$ and
$(1-X^{-\alpha})qX\le X'\le qX$ satisfying \eqref{one}
with $c=\sigma$.
\end{proposition}
\begin{proof}
Take $A=c+c'+3$ as in Section~\ref{sec:moduli}, independently
of $B$. First let $m$ be a sufficiently large integer and
$m^{2A-1}\le q\le m^{2\lceil B\rceil}$ a completely split prime.
We use the parameters of that section with upper exponent
$\lceil B\rceil$. All bounds below are uniform in $q$ and $\sigma$.

The function $g_4(y)=4\int_0^1(1-uy)_+^3\dd u$ decreases
and satisfies $0\le4-g_4(y)\le6y$. For $0<z<2j_0$ we have
$j_0\le z_\nu:=\max(r_\nu z,j_0)\le2r_\nu j_0$. Hence
\[
 F_\nu(z_\nu)\ge F_\nu(2r_\nu j_0)-10,\qquad
 t_\nu(r_\nu z)\le n_\nu .
\]
Apply Proposition~\ref{res:kershape} at $2j_0$. Since
$b_*j_0/w\le m^{1-c}\le1$, we obtain
\[
 \begin{aligned}
 \sum_\nu r_\nu F_\nu(\max(r_\nu z,j_0))
 &\ge R_* b_*g_4(2j_0/w)-kE-10R_*\\
 &\ge R_* b_*g_4(z/w)-kE-22R_*,\\
 \sum_\nu r_\nu t_\nu(r_\nu z)
 &\le 4R_* b_*+kE\le R_* b_*g_4(z/w)+kE+12R_* .
 \end{aligned}
\]
For $z\ge2j_0$ use \eqref{shape} directly. Apply the lower
estimate at $z=y$ and the upper at $z=vy$. Since $R_*\le2k$,
for all $y>0$ we obtain
\[
 \sum_\nu r_\nu [F_\nu(\max(r_\nu y,j_0))-t_\nu(vr_\nu y)]_+
\ge R_* b_*[g_4(y/w)-g_4(vy/w)]-k(2E+100).
\]
Write $D_\nu$ for the function $D$ of Lemma~\ref{res:kercap}
at index $\nu$. Each $D_\nu(u)/u$ is measurable and bounded by $m$
on $u>0$, and vanishes on $(0,\beta_*]$. Thus the integrals
are finite. Since $A_\nu=r_\nu a$, the substitution $u=r_\nu y$
makes the upper limit independent of $\nu$ and gives
\begin{align*}
 \sum_\nu\int_0^{A_\nu/p}D_\nu(u)\frac{\dd u}{u}
 &=\int_0^{a/p}\sum_\nu r_\nu
 [F_\nu(\max(r_\nu y,j_0))-t_\nu(vr_\nu y)]_+\,\dd y\\
 &\ge R_* b_* w\{W_4(m^2/p)-v^{-1}W_4(vm^2/p)\}
        -k(2E+100)a/p .
\end{align*}
Indeed $a=m^2w$ and, for $b=1,v$,
\[
 \int_0^{a/p}g_4(by/w)\,\dd y
 =\frac wb W_4(bm^2/p)=aK_{bm^2}(p).
\]
Thus \eqref{depth} yields, for $p\in\mathcal S$,
\begin{align*}
 U_p&\ge R_* b_* a\{K_{m^2}(p)-K_{vm^2}(p)\}-\mathcal E_p,\\
 \mathcal E_p&=\frac{k(2E+100)a}{p}
 +\sum_\nu\left(\frac{4n_\nu H_\nu}{p}
 +2\eta s_{\nu p}K_*\eta
 +\frac{\beta_*}{\mathcal T}\log\frac{A_\nu}{\beta_*}\right).
\end{align*}
Since $s_{\nu p}\le 2ma/p$, $n_\nu H_\nu\ll_c a$,
$K_*\eta\le 2\log v$ and $\log(A_\nu/\beta_*)\le\ell$,
\begin{align*}
 \mathcal E_p
 &\ll_c k\left(\frac{a(E+1)}p+
         \frac{\eta ma\ell}p+\frac{\beta_*\ell}{\mathcal T}\right),\\
 \sum_{p\in\mathcal S}a_\sigma(p)(\log p)\mathcal E_p
 &\ll_c ka(E+1+\eta m\ell)\log Z
       +k\beta_*\ell Z/\mathcal T
 \ll_c ka\ell^{c+3}.
\end{align*}
Here $A_\nu\le y_{K_*}$ gives
$\log(A_\nu/\beta_*)\le K_*\eta\le2\log v\le\log Z\le\ell$.
Partial summation of Chebyshev's bound gives the first term,
and $\beta_*\le a$, $Z\le\mathcal T$ and $m\eta\le1$
give the last inequality.
By \eqref{shape} the main term on the right of \eqref{cost} satisfies
\[
 \frac{\log q}{d}\sum_\nu A_\nu n_\nu
 \le \frac{4\log q}{d} R_* b_*a+\frac{\log q}{d}kaE.
\]
By Proposition~\ref{res:kercost}, after division by $R_* b_*a\ge kma/(2\ell^c)$
the combined error $\mathcal R$ satisfies
\[
 |\mathcal R|\ll_{M,B}\frac{\ell^c}{m}
  \left(\ell^{c+6}+\ell^{c+3}+E\log q\right)
 \ll_{M,B}\frac{\ell^{2c+6}}m .
\]
We obtain
\[
 \sum_{p\in\mathcal S} a_\sigma(p)\log p\,
 [K_{m^2}(p)-K_{vm^2}(p)]
 \le\frac4d\log q+O_{M,B}(\ell^{2c+6}/m).
\]
For $y>0$ we have $g_4(y)\le\min(4,1/y)$, so
$W_4(y)\le4+\log^+y$. Moreover
\[
 K_u(p)=\frac1p\int_0^1 g_4(tu/p)\dd t
\]
decreases in $u$. Using $0\le a_\sigma(p)\le1$ and
Chebyshev's bound, we get
\[
 0\le\sum_{p<32cm}a_\sigma(p)(\log p)
 [K_{m^2}(p)-K_{vm^2}(p)]
 \ll\frac{\log m}{m^2}\sum_{p<32cm}\log p
 \ll_c\frac{\log m}m .
\]

Finally take $m=\lceil\sqrt X\rceil$. For large $X$,
\[
 \frac{m^{2A-1}}{X^A}
 \le\frac{(1+X^{-1/2})^{2A-1}}{\sqrt X}\le1,\qquad
 X^B\le m^{2\lceil B\rceil}.
\]
Hence the construction applies throughout the required range,
with $Z=(qm^2)^2\ge(qX)^2$.
Since $0\le m^2-X<2m$ and $6m\le12\sqrt X\le X^{1-\alpha}$ eventually,
\[
 X-X^{1-\alpha}\le m^2-6m\le vm^2/q\le m^2-4m\le X.
\]
Set $X'=vm^2$.

For the first kernel put $y=u/p$. Monotonicity of $g_4$ gives
\[
 0\le -u\frac{\partial}{\partial u}K_u(p)
 =\frac{W_4(y)/y-g_4(y)}p\le\frac4p .
\]
Integrating over $X\le u\le m^2$ and applying partial summation
to Chebyshev's bound gives
\[
 0\le\sum_{p\le Z}a_\sigma(p)\log p\,[K_X(p)-K_{m^2}(p)]
 \ll (\log Z)\log(m^2/X)\ll_B \frac{\log m}{m}.
\]
Here $\log Z=2\log q+4\log m\ll_B\log m$ and
$\log(m^2/X)\le2\log(1+X^{-1/2})\le2X^{-1/2}$.
Since $\ell\ll_{M,B}\log m$,
\[
 X^\alpha\frac{\ell^{2c+6}+\log m}{m}
 \ll_{M,B}X^{\alpha-1/2}(\log X)^{2c+6}=o(1).
\]
This proves \eqref{one} uniformly in $q$ and $\sigma$.
\end{proof}
\section{Proof of Artin holomorphy and the divisor formula}\label{sec:finish}
In this section we verify the two hypotheses of
Proposition~\ref{res:twoestimates} and deduce
Theorem~\ref{thm:main}. The order matters. The estimate of
Proposition~\ref{res:kerone} first gives zero exclusion, which we
then use for the complementary intervals in the short block
argument. Corollary~\ref{res:smquotient} gives the application to
$\zeta_L/\zeta_K$, and Corollary~\ref{res:smsimple} treats simple zeros.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
First let $M/\Q$ be an arbitrary finite Galois extension.
Fix $0<\alpha<1/2$. By Proposition~\ref{res:kercost} we have
\eqref{cost}. Proposition~\ref{res:kerone} then gives an exponent
$A=A(M,\alpha)$ for which \eqref{one} holds for every fixed
$B>A$ once $X$ is sufficiently large in terms of $M,\alpha,B$.
The choices of $Z,X'$ may depend on $c\in G$.
Lemma~\ref{res:kerincrement} removes this dependence from the
increment bound. Section~\ref{zero} gives, for each $c$,
\[
 \left.\begin{gathered}
 \eqref{eq:totalrate}\\
 \eqref{lowerE}
 \end{gathered}\right\}
 \quad\Longrightarrow\quad
P_c(s)-\frac{1}{d(s-1)}\ \text{is holomorphic for }\Re s>1-\alpha .
\]

Indeed, by Lemma~\ref{res:kerseparate},
$\sum_{c'}E_{c'}(t)=S(t)-C$. Hence \eqref{lowerE} gives
\[
 -C_4e^{-\alpha t}\le E_c(t)
 \le S(t)-C+(d-1)C_4e^{-\alpha t}
\]
for all sufficiently large $t$. By \eqref{eq:totalrate},
$\int_0^\infty |E_c(t)|e^{\sigma t}\dd t<\infty$ for $0<\sigma<\alpha$.
Putting $z=s-1$ in \eqref{laplace} gives on $0<\Re z<1$
\[
 P_c(1+z)=\frac{1}{J(z)}
 \left(\frac4{dz^2}+\frac{C_c}z+H_c(z)\right).
\]
The two integrals defining $H_c$ in Proposition~\ref{res:kerzero}
are holomorphic on $-\alpha<\Re z<1$, and \eqref{mult}
gives $J(z)^{-1}=z/4+O(z^2)$ at zero. Thus the only polar
term is $1/(dz)$ and the extension agrees with the original
series on the overlap.
Uniqueness on overlaps gives a single continuation to
\[
 \bigcup_{0<\alpha<1/2}\{s:\Re s>1-\alpha\}=\{s:\Re s>\half\},
\]
since all the continuations agree on $\Re s>1$.
Proposition~\ref{res:kerzero} gives \eqref{Z} for every
$E=M^J$. Taking $M$ to be the normal closure of an arbitrary
number field proves \eqref{Z} in its full generality.

Now fix $L/K$ and $M$ as in \eqref{ind}. In particular
\eqref{Z} holds for both fields in every cyclic extension
$M^{\ker\lambda_j}/E_j$ in the Brauer expressions.
Lemma~\ref{res:anData} supplies \eqref{data} with the bounds
needed in Lemma~\ref{weak}. Thus Lemma~\ref{mixed} applies
to the complementary intervals.

Fix $0<\beta\le1/10$ and use the common realizations of
Section~\ref{sec:primes}. By \eqref{rationalbudget},
Lemmas~\ref{slicelemma} and~\ref{res:saanMain}, and \eqref{DF},
we have \eqref{profile} and \eqref{upperH}.
Proposition~\ref{res:combination} gives \eqref{addH}.
For the lower bound the local estimates \eqref{localthree}
and \eqref{localQ}, Lemmas~\ref{res:jsplit} and~\ref{res:smweights},
and the approximations of Section~\ref{part:207} give
\eqref{discrete} by Proposition~\ref{res:discretelower}.
Here Section~\ref{sec:linknet} bounds $\log(2+\Theta)$
before the power in $h$ is chosen. Lemmas~\ref{res:saanMesh}
and~\ref{mixed} now give \eqref{lowerH} in
Proposition~\ref{res:saanLower}.

In Section~\ref{part:22} the constants
$c_*=c_0/2$, $C=C_0+1$ and $k$ are independent of
$\epsilon,\delta,T_0$. For these last three parameters choose
$T=\log x\ge T_0$ and the functions $P_{\tau,b,n}$ before
specifying the list. With the repetitions of that section,
\eqref{mass} gives
\[
 \frac{\log q}{hx}\sum_i r_iH_{s_i}W_i
 =(\log q)\sum_j D(F_j).
\]
The leading terms of \eqref{upperH} and \eqref{lowerH}
therefore cancel after substitution of \eqref{addH}.
The pairwise independent assignment gives \eqref{finiteB}
with the quantifiers of Theorem~\ref{block}.

By Proposition~\ref{res:saanPositive}, $Q_t\ge0$ for every
$t\in\R$. For $0\ne z\in\operatorname{im}\Pi_\chi$,
Lemma~\ref{res:anDiag} gives
$n_\chi(t)=\chi(1)Q_t(z)/\|z\|_2^2$. Thus
\[
 \ord_{\half+it}L(s,\chi)=n_\chi(t)\ge0
 \quad\text{for all }\chi\in\Irr(G),\ t\in\R .
\]

Proposition~\ref{res:anOrders} now shows that each
$f_\chi(s)=(s-1)^{m_\chi}L(s,\chi)$ is entire.
Decomposing $W$ into irreducibles gives
\[
 W\simeq\bigoplus_{\chi\in\Irr(G)}W_\chi^{\oplus r_\chi},\qquad
 \sum_\chi r_\chi m_\chi=\dim W^G=\dim V^\Gamma .
\]
By \eqref{ind}, for $\Re s>1$ the entire product satisfies
\[
 \prod_\chi f_\chi(s)^{r_\chi}
 =(s-1)^{\dim V^\Gamma} L_\Q(s,W)
 =(s-1)^{\dim V^\Gamma}\prod_v P_v(q_v^{-s})^{-1}.
\]
By Lemma~\ref{res:anEuler} the local polynomials are independent
of the choices and the logarithmic series converges absolutely.
Exponentiating its sums over finite sets of primes gives the
product limit in \eqref{prod}. For nontrivial irreducible $V$,
the invariant subrepresentation $V^\Gamma$ is zero, so the
entire product on the left gives the required function.
We have proved both \eqref{Z} and \eqref{strong}. The argument
on page~\pageref{par:mainzeros} now gives the assertions about
the zeros of $\Lambda(s,\rho,L/K)$ and $\zeta_K(s)$.
\end{proof}

\subsection*{The divisor for an arbitrary representation}
We now include the archimedean factors of Section~\ref{part:6}
to compute the orders at the nonpositive integers and at $1$.
Retain $W$ from \eqref{ind} and put
\[
 m=\dim V^\Gamma,\qquad
 a^\pm=\dim\ker(W(c_\infty)\mp 1),\qquad
 N(t)=\sum_\chi r_\chi n_\chi(t).
\]
Here $W(c_\infty)$ denotes the operator on the induced representation.
Write $f_\rho$ for the continuation of $(s-1)^mL_K(s,\rho)$.

\begin{corollary}[Divisor of an Artin function]
We\label{cor:divisor} have $f_\rho(1)\ne0$. With negative orders for poles,
\[
 \ord_s L_K(\,\cdot\,,\rho)=
 \begin{cases}
 -m          &s=1,\\
 N(t)        &s=\half+it,\quad t\in\R,\\
 a^+-m       &s=0,\\
 a^+         &s=-2j,\quad j\ge1,\\
 a^-         &s=1-2j,\quad j\ge1,\\
 0           &\text{otherwise}.
 \end{cases}
\]
In particular $L_K(s,\rho)$ is entire if and only if
$V^\Gamma=0$.
\end{corollary}
\begin{proof}
Index the Brauer expressions for all the constituents of $W$
by $(\chi,j)$ and put $e_{\chi j}=r_\chi b_{\chi j}$.
The exponents in \eqref{completion} add according to
\[
 \sum_\chi r_\chi(m_\chi,a_\chi,d_\chi)=(m,a^+,a^-)
\]
by additivity of invariant dimensions and of both eigenspace
dimensions. Multiplying the meromorphic identities gives
\[
 f_\rho(s)=
 \left(\prod_{\chi,j} A_{\chi j}^{e_{\chi j}}\right)^{-s/2}
 \frac{\prod_{\chi,j}\Xi_{\chi j}(s)^{e_{\chi j}}}
      {s^m\Gamma_\R(s)^{a^+}\Gamma_\R(s+1)^{a^-}} .
\]
Put $D_\rho(s)=\prod_{\chi,j}\Xi_{\chi j}(s)^{e_{\chi j}}$.
This product is meromorphic and not identically zero since each $\Xi_{\chi j}$
is entire and nonzero off the critical line by
Proposition~\ref{res:anOrders}. By additivity of orders,
including for negative $e_{\chi j}$, and \eqref{ord},
\[
 \ord_s D_\rho=
 \begin{cases}
 N(t)\ge0&s=\half+it,\\
 0&\Re s\ne\half .
 \end{cases}
 \qquad
 \ord_s(1/\Gamma_\R)=\one_{\{0,-2,-4,\ldots\}}(s).
\]
In particular $D_\rho(1)\ne0$. Both gamma factors are finite
and nonzero there, so $f_\rho(1)\ne0$.
Since $f_\rho(s)=(s-1)^mL_K(s,\rho)$,
\begin{align*}
 \ord_s L_K(\,\cdot\,,\rho)
 &=\ord_s D_\rho-m\one_{\{0,1\}}(s)\\
 &\quad+a^+\one_{\{0,-2,-4,\ldots\}}(s)
       +a^-\one_{\{-1,-3,-5,\ldots\}}(s).
\end{align*}
At $s=0$ we have $a^+-m\ge0$ by $W^G\subseteq W^{c_\infty=1}$.
\end{proof}

\begin{lemma}[Archimedean multiplicities over the base field]
For\label{res:smreal} a real
place $v$ let $c_v\in\Gamma$ be a conjugation above $v$, with
$c_v=1$ if $v$ has a real extension to $L$. If $r_2(K)$ is the number
of conjugate pairs of complex embeddings, then
\[
 a^\pm=r_2(K)\dim V+
    \sum_{v\ {\rm real}}\dim\ker(\rho(c_v)\mp1).
\]
\end{lemma}
\begin{proof}
Fix an embedding $M\hookrightarrow\C$ inducing $c_\infty$. The identification
$G/H\simeq\operatorname{Emb}_{\Q}(K,\C)$, $gH\mapsto g|_K$,
takes $c_\infty$ to complex conjugation. For a fixed coset,
$g^{-1}c_\infty g\in H$ restricts to $c_v$ on $L$ and
acts on the corresponding summand by $\rho(c_v)$.
The $r_2(K)$ orbits of size two each carry an involution
$(x,y)\mapsto (T^{-1}y,Tx)$ for an isomorphism $T$.
Its two eigenspaces $\{(x,\pm Tx):x\in V\}$ both have
dimension $\dim V$.
\end{proof}
For example, Corollary~\ref{cor:divisor} and Lemma~\ref{res:smreal}
give $\ord_0\zeta_K=r_1(K)+r_2(K)-1$ and $\ord_1\zeta_K=-1$.

\begin{corollary}[Aramata--Brauer]
For\label{res:smquotient} the Galois extension $L/K$ the quotient $\zeta_L/\zeta_K$ is
entire and nonzero at $1$ \cite{aramata,brauerzeta}.
\end{corollary}
\begin{proof}
Put $V_0=\ker(\C[\Gamma]\xrightarrow{\;\sum\;}\C)$ and
$J=\Gal(M/L)$. Inflation of the regular representation
to $H$ gives $\C[H/J]$. Since
$\Ind_H^G\C[H/J]\simeq\C[G/J]$, \eqref{ind} applied over
$K$ and $L$ gives
\[
 \C[\Gamma]=\one\oplus V_0,\qquad
 \zeta_L(s)=\zeta_K(s)L_K(s,V_0),\qquad V_0^\Gamma=0 .
\]
Apply Corollary~\ref{cor:divisor} to $V_0$.
At $1$ the quotient has the nonzero value given by
the ratio of the residues.
\end{proof}
In particular, Corollary~\ref{res:smquotient} gives
$\ord_s\zeta_K\le\ord_s\zeta_L$ at every zero of $\zeta_K$.

\subsection*{The multiplicities in the regular representation}
The trace of the operator associated to $Q_t$ gives the order
of $\zeta_M$ at $\rho_t=\half+it$. We use the isotypic decomposition
of Section~\ref{part:7} on $\C[G]$ with its counting inner product.

\begin{proposition}[Traces over intermediate fields]
Let\label{res:smtrace} $A_t$ represent $Q_t$ and let $e_J$ be averaging over $J\le G$
in the regular action defining the projections $\Pi_\chi$. Then
\[
 A_t=\sum_{\chi\in\Irr(G)}\frac{n_\chi(t)}{\chi(1)}\Pi_\chi
 \ \ge 0,\qquad
 \tr A_t=\sum_{\chi\in\Irr(G)}\chi(1)n_\chi(t)
       =\ord_{\rho_t}\zeta_M .
\]
More generally, $\tr(e_J A_t)=\ord_{\rho_t}\zeta_{M^J}$.
\end{proposition}
\begin{proof}
By Lemma~\ref{res:anDiag} and \eqref{psd} we have the asserted
formula and positivity of $A_t$. Write $R=\rho_R$ for the
right regular action. Its $\chi$-isotypic space is
$W_\chi^{\oplus\chi(1)}$. Thus
\[
 \tr(e_J\Pi_\chi)=\chi(1)\dim W_\chi^J ,
\]
since $e_J$ projects onto the fixed vectors in every copy.
Indeed on a single copy Frobenius reciprocity gives
\[
 e_J=\frac1{|J|}\sum_{g\in J}R(g),\qquad
 \tr(e_J|_{W_\chi})=\dim W_\chi^J
 =\langle\chi,\operatorname{Ind}_J^G\one\rangle_G .
\]
Thus
\[
 \tr(e_J A_t)=\sum_\chi(\dim W_\chi^J)n_\chi(t)
             =\ord_{\rho_t}\zeta_{M^J},
\]
by \eqref{ind} applied to the trivial character of $J$.
Taking $J=\{1\}$ gives the formula for $\tr A_t$.
\end{proof}

\begin{corollary}[Multiplicity at a simple zero]
For\label{res:smsimple} every $\chi\in\Irr(G)$,
\[
 0\le \chi(1)n_\chi(t)\le\ord_{\rho_t}\zeta_M .
\]
If $\rho_t$ is a simple zero of $\zeta_M$, exactly one character
contributes and it has degree one.
\end{corollary}
\begin{proof}
By Section~\ref{sec:average} and Proposition~\ref{res:smtrace},
\[
\ord_{\rho_t}\zeta_M=\sum_\chi\chi(1)n_\chi(t),\qquad
 n_\chi(t)\in\Z_{\ge0}.
\]
If the sum equals one, exactly one summand is nonzero and both
of its factors equal one.
\end{proof}
This recovers the linear character in Stark's proof
\cite[Theorem~3, pp.~144--145]{stark}.

\appendix
\section{Order of the arithmetic arguments}\label{sec:proofguide}\label{part:259}
We trace the two prime estimates of Proposition~\ref{res:twoestimates}
back to their common arithmetic inputs. In the diagrams below,
an arrow points from a hypothesis to a conclusion. The indices
$j$ and $j+1$ denote successive digit depths.

\subsection{Where the deferred estimates are proved}\label{sec:deferred}
For each assertion in the left column, the right column lists the
results used to prove it. In particular, the proof of
\eqref{eq:singlelower} precedes both applications and uses
neither \eqref{one} nor \eqref{finiteB}. Parenthesized numbers
refer to equations. Other numbers refer to named results unless
a section is specified.

{\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.315\linewidth}>{\raggedright\arraybackslash}p{.65\linewidth}@{}}
\toprule
\textbf{Assertion used}&\textbf{Proof and preceding results}\\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{2}{@{}l}{\textit{The finite obstruction and the limiting model}}\\*
Joint law in \ref{res:netlimits} & \ref{res:netcomplete} supplies the law. Changes of variables use \eqref{eq:indprod} and \eqref{eq:copyrank} in Section~\ref{sec:changelimits}.\\
Tensor inequality \eqref{tensorCAT} & \ref{res:snetdivide}, \ref{res:snetsquare} and \ref{res:snetsegments}. The extension in Section~\ref{sec:extension} uses \ref{res:snetinf}.\\
Tests \eqref{eq:diaglinetest} and \eqref{eq:router} & \ref{res:snetclose} and \ref{res:snetsplit} give the line construction in Section~\ref{sec:simline}. Section~\ref{sec:router} gives the routing.\\
Pair and consistency estimates \eqref{eq:pairbox}, \eqref{eq:consbox} & \ref{res:netpacked}, applied in Sections~\ref{sec:globalpair} and~\ref{sec:consrec}. The composition is \eqref{eq:cellcompose}.\\
Simulation \eqref{eq:prodtest} & \ref{res:netaddress} fixes the addresses. Results \ref{lem:triple}, \ref{res:netassignment}, \ref{res:netrounds} and \ref{res:snetlocal} give \ref{res:netsimulation}.\\
Graph incompatibility \ref{res:netgraphincompat} & Section~\ref{sec:simscales} gives \eqref{eq:rankmargin}. Apply \ref{prop:rankcontradiction} in Section~\ref{sec:networkfinish}.\\
Strict inequality \ref{strictfour} & First use \ref{res:netseparation} and \ref{res:netgraphincompat} in the cubic case. Then \ref{res:nettangent} and Section~\ref{sec:gridrate} exclude \eqref{cross} in the general case.\\
Grid bound \eqref{eq:gridfour} & Sections~\ref{sec:gridrate} and~\ref{sec:squarecompare}, followed by \ref{res:smodaux} and \eqref{eq:lioucert} for the conclusion in Section~\ref{part:110}.\\
Tensor identity \eqref{tensorlink} & \ref{res:smodperim} proves \eqref{eq:perim} independently. Use \ref{res:smodjump}, \ref{res:smodidentity}, \ref{res:modstep} and \ref{res:smodlayers}.\\
Matrix bound \eqref{matrixentropy} & \eqref{eq:ampcong} and \ref{res:smodvaluation} give \eqref{eq:localtensor}, then \eqref{subg} and the change of limits in Section~\ref{sec:changelimits}.\\
Exact joins \eqref{joinexact} & \ref{res:smodtwo}, \eqref{eq:twocol}, \eqref{eq:localcompat} and \ref{res:modpure}. Only matrix bounds are needed here.\\
Degree inequality \ref{degword} & \ref{res:modcompose} and \ref{res:smoddelete} give \eqref{cutcert} and \eqref{injcert}. Use \ref{res:moddelete}, \ref{res:modgap} and \ref{res:smoduniform} for \eqref{capacity}, then \ref{finiteconsistency}.\\
Rounding and the grid & Apply \ref{degword} in \ref{res:modgraph}, \ref{res:modround} and \ref{res:flscalar}. Both \ref{res:modgrid} and \ref{res:smmerge} use \ref{res:jmodchains}.\\
\midrule
\multicolumn{2}{@{}l}{\textit{Digit filtrations and interpolation}}\\*
Initial split primes \ref{thinprimes} & \ref{res:kercheb} is independent of \eqref{one} and \eqref{Z}.\\
Compatible directions & \ref{res:sabsSplit}, \eqref{eq:planehalf}, \eqref{eq:crossplane} and \eqref{eq:invarplane}.\\
Digit weights \eqref{eq:dirweight} & Use \ref{res:jcenter} first for a reproducing family, then \ref{res:absmeasure}, \ref{res:jpiece} and \ref{res:skerplane}.\\
Passage to the next digit \eqref{eq:carry}, \eqref{eq:gradedres}, \eqref{eq:resgram} & \eqref{eq:gradeconv}, \ref{res:absaux}, \eqref{eq:tentlift}, \eqref{eq:cutvariance} and \eqref{eq:liftdone}, with \ref{res:sabsExtend} and \ref{res:sabsMetric}.\\
Lower bound \eqref{eq:variatlower} & \eqref{eq:singlecell} and the remaining coordinate estimates following it. The initial comparison \ref{res:intinitial} uses \eqref{eq:gradednorm}.\\
One draw \eqref{onedraw}, \eqref{comparephi}, \eqref{evalgap} & \eqref{eq:threeobs}, \ref{res:sitphi} and \ref{res:siteval}, respectively.\\
Node estimate \eqref{nodeest} & \ref{res:sitomit}, \eqref{gapest} and \ref{res:juncmean}. Sum by \eqref{eq:itercost}, \eqref{strips} and \eqref{rectsum} to obtain \eqref{names}.\\
Triangular changes \eqref{eq:rectcong}, \eqref{eq:highonly} & \eqref{eq:ordaverage}, \eqref{eq:ordmove}, \eqref{eq:ordsmall} and \eqref{eq:ordreturn} yield \eqref{eq:orddone}. Then use \eqref{eq:largechange}, \eqref{eq:smallchange} and \eqref{eq:highaverage}.\\
Flag comparisons \eqref{eq:topflags}, \eqref{eq:botflags} & For the first use \eqref{eq:polyent} and \eqref{eq:polyrecover}. For the second use \eqref{eq:largecontact}, \eqref{eq:pairtransport} and \eqref{eq:boxrecovery}.\\
Derivative hypothesis \eqref{eq:derivupper} & At fixed depth use \eqref{eq:freshfirst}, \eqref{eq:polyrecover} and \eqref{eq:directsmall} for \eqref{eq:freshsecond} in Section~\ref{sec:freshupper}. For varying depth use also \eqref{eq:arrayjet} and \eqref{eq:pairresidue}.\\
Lower comparison of Section~\ref{sec:returnlower} & Apply \eqref{eq:derivlower} at $h=r=n$ with \eqref{eq:largefromrow}, \eqref{eq:boxpositive} and \eqref{eq:directpair}. Only then combine the two comparisons in \eqref{eq:between}.\\
\midrule
\multicolumn{2}{@{}l}{\textit{Local estimates and their two applications}}\\*
Observation \eqref{eq:stabres} & For $a_f$, \ref{res:locincrement} proves \eqref{eq:resample}. Then \ref{res:loclift} and \ref{res:locsample} give stability, extended by \ref{res:locorder}.\\
Exchange \eqref{eq:exswap} & \ref{res:slocinsert}, \eqref{eq:exjet}, \eqref{eq:exreturn} and \ref{res:slocloss} give the bounds \eqref{eq:exfib}--\eqref{eq:exhigh}. Apply \ref{res:slocunit} for \eqref{eq:exinf}.\\
Stability \ref{res:locstab} & Use \ref{res:locincrement} and \ref{res:locorder} at total depth. Then \eqref{eq:excount} gives \eqref{eq:chaincut} before passage to maximum chain depth in \ref{res:jlocdisjoint}.\\
Ordinary bounds \eqref{localthree} & In order, \ref{res:locclass}, \ref{res:slocinput} and \ref{res:locflat} give the first, \ref{res:locobs} the second, and \ref{res:slocmerged} the third using \ref{res:locmerge}, \ref{res:locstab} and \ref{res:locmass}.\\
Auxiliary bounds \eqref{localQ} and hypotheses of \ref{res:entropy} & \ref{res:slocpiece} and \ref{res:locobs} give \eqref{localQ}. Use \ref{res:jsplit} for $[Z,F]$ and \ref{res:smweights} for the other bounds. The latter uses \ref{res:locweights} and \eqref{chainmass}.\\
Original grid \eqref{eq:ratshift} & \ref{degword} and \eqref{placebound} give \ref{res:supermod}. Use \ref{res:smmerge} and \ref{res:rayint} in \ref{res:smoriginalgrid} at $M=Q$.\\
Shifted estimate \eqref{eq:walkupper} & \ref{res:srayoffset}, \ref{res:gridshift} and \ref{res:pureoffset} apply before the endpoint is selected. For \eqref{eq:invfix} use \ref{res:invfix} without tests or offsets.\\
One place \eqref{eq:singlelower} & \eqref{eq:twostairs}, \ref{res:skerboxes}, \ref{res:skernorm}, \ref{res:skerlocal} and \ref{res:skerboxpair} give \ref{res:jsingle}. Use the original origin for \eqref{eq:saveprime}, and \ref{res:kerordinary} and \ref{res:kershift} for \eqref{twoheight}.\\
Simultaneous realization \eqref{eq:jkerjoint} & \ref{res:skerchain} and \ref{res:kerideal} give the construction for \eqref{eq:midaux}. Use \eqref{eq:firstn}, \eqref{eq:auxmoves}, \eqref{eq:auxgain} and \eqref{eq:jkerreduced} in \ref{res:jkerlocal}.\\
First prime estimate \eqref{one} & From \eqref{commonrefund} use \ref{res:kercost} for \eqref{cost}, then \ref{res:kercap} and \ref{res:kerone}.\\
Zero estimate \eqref{Z} and data \eqref{data} & Apply \ref{res:kerrate}, \ref{res:kerseparate} and \ref{res:kerzero} to \eqref{one}, then \ref{res:anOrders}, \ref{res:saanCount} and \ref{res:anData}.\\
Intermediate depths \eqref{eq:midcap} & \eqref{eq:varydepth} gives \eqref{eq:midreturn}. Combine with \eqref{eq:midupper} for \eqref{eq:midsecond}, then use \eqref{eq:saveheight} and \eqref{eq:aftercap}.\\
Adjacent powers \eqref{adjacentcost} & Combine \eqref{eq:adjdist} and \eqref{eq:adjsubtract} with \eqref{eq:adjmean}, \eqref{eq:adjfinite}, \ref{res:powLoss} and \eqref{eq:auxlength} in Section~\ref{sec:adjfinish}.\\
Rational estimate \eqref{rationalbudget} & \ref{res:anPasses}, \ref{res:anShortMass} and \ref{res:anExcess} give \eqref{growexp}. Apply \ref{res:anScalar} and \ref{res:saanModulus}.\\
Interpolation \eqref{DF} & \ref{res:intaffine} and \eqref{eq:arrayjet} enter \ref{interpprofile}. Use \ref{res:anHeight}, \ref{res:anReduction}, \ref{res:saanFourth}, \ref{res:saanUnit}, \ref{res:saanBoxes} and \ref{res:saanRound}.\\
Upper bound \eqref{upperH} & \eqref{rationalbudget}, \ref{slicelemma}, \ref{res:saanMain} and \eqref{DF}.\\
Discrete comparison \eqref{discrete} & \ref{res:twotests} gives \eqref{twoglobal}. Use \ref{res:entropy} and \ref{res:discretelower}, with the approximants of \ref{res:smcomplement}.\\
Lower bound \eqref{lowerH} & \eqref{data} gives \ref{weak}, used in \ref{mixed}. Combine with \ref{res:saanMesh} and \eqref{discrete} in \ref{res:saanLower}.\\
Combination \eqref{addH} and \eqref{finiteB} & \ref{res:combination} gives \eqref{combined}. Apply the pairwise independent assignment in Section~\ref{part:22} with \eqref{upperH} and \eqref{lowerH}.\\
\end{longtable}
}

\subsection{Order of the two applications}\label{sec:twoapplications}
We trace the common inputs of \eqref{one} and \eqref{finiteB}
through the table in Section~\ref{sec:deferred}. The point at
which the two arguments separate is Corollary~\ref{res:jsingle}.

\paragraph{Common constructions.}
The finite contradiction is proved under the two graph
hypotheses of Section~\ref{sec:obstruction}. Discharging these
hypotheses excludes \eqref{cross} for arbitrarily large $N$
with the stated bounds on the number of summands. This
obstruction gives the strict inequality used in constructing
the model.
\[
\begin{gathered}
 \eqref{eq:starstep},\,\eqref{eq:reset}
 \longrightarrow\eqref{eq:finalnet}\longrightarrow\eqref{eq:prodtest},\\
 \eqref{eq:prodtest},\,\eqref{eq:pairbox},\,\eqref{eq:consbox}
 \longrightarrow\text{Section~\ref{sec:cellpass}}
 \longrightarrow\text{application of Proposition~\ref{prop:rankcontradiction}},\\
 \text{finite incompatibility}\longrightarrow\text{failure of }\eqref{cross}
 \longrightarrow\text{the model of Section~\ref{split:ranks}}
 \longrightarrow\eqref{joinexact}.
\end{gathered}
\]
The abstract rank identities precede their use in the field
model. In particular the verification at split primes
transports \eqref{joinexact} to the chosen local ranks.
The induction in Section~\ref{split:carry} has the form
\[
 \text{flags through depth }j
 \longrightarrow\eqref{eq:carry},\,\eqref{eq:gradedres}
 \longrightarrow\text{comparison at depth }j+1 .
\]
The argument on a single digit is given below.

\paragraph{The two uses of the local estimates.}
The following diagram separates the two applications of the
same insertion inequality.
\[
\begin{gathered}
 \eqref{eq:gradednorm},\,\eqref{eq:singlecell}
 \longrightarrow\eqref{eq:exinsert}
 \longrightarrow\eqref{eq:finitejetloss},\\
 \eqref{eq:finitejetloss},\,\eqref{eq:linktarget}
 \longrightarrow\eqref{eq:singlelower}
 \begin{cases}
 \longrightarrow\eqref{twoheight}\longrightarrow\eqref{commonrefund}
       \longrightarrow\eqref{cost}\longrightarrow\eqref{one},\\
 \longrightarrow\eqref{eq:saveprime}\longrightarrow\eqref{eq:saveheight}
       \longrightarrow\eqref{rationalbudget},
 \end{cases}\\
 \eqref{one}\longrightarrow\eqref{Z}\longrightarrow\eqref{data}
 \longrightarrow\text{Lemma~\ref{weak}}
 \longrightarrow\text{application of Lemma~\ref{mixed}} .
\end{gathered}
\]
For \eqref{commonrefund} we also use \eqref{eq:midaux}
and \eqref{eq:firstn}. The last implication applies the estimate for
prime powers to the complementary intervals in
Lemma~\ref{mixed}. The initial supply of split primes in
Lemma~\ref{thinprimes} precedes both applications.

\paragraph{Why two estimates are needed.}
The distinction between the two prime estimates is already
visible in a cyclic factorization. For a Brauer summand as
in Section~\ref{sec:orders}, write $m_j(t)$ for the order of
its Hecke function at $\half+it$. Then
\[
 0\le m_j(t)\le\ord_{\half+it}\zeta_{M^{\ker\lambda_j}},
 \qquad n_\chi(t)=\sum_j b_jm_j(t),\qquad b_j\in\Z .
\]
By \eqref{one}, \eqref{Z} and reflection, all nontrivial zeros
of these factors lie on $\Re s=\half$. Since the $b_j$ can have
either sign, we still need \eqref{finiteB}. For $0\ne z=\Pi_\chi z$,
Section~\ref{sec:average} gives
\[
 0\le Q_t(z)=\frac{\|z\|_2^2}{\chi(1)}\sum_j b_jm_j(t),
 \qquad\text{hence}\qquad n_\chi(t)\ge0 .
\]

\paragraph{Interpolation on one digit.}
Start with the polynomial calculation of
Section~\ref{sec:transfer}, the construction of the functional
in Section~\ref{sec:node} through \eqref{eq:offjet}, and the
abstract formula \eqref{centerinterp} through the removal of
atoms.

The formula assumes a reproducing family.
The proof of
that formula uses neither a function measure nor a bound for the
random nodes.
In Section~\ref{sec:onespec} apply it first to
systems of directions satisfying $(*)$.

Identification of the
measure then gives the hypothesis for the application to
$y\one_I$ in Section~\ref{split:digitplane}.
The implication
\[
 \text{three-point reproduction}
 \ \xRightarrow{\ \eqref{centerinterp}\ }\ 
 \eqref{eq:dirweight}
 \ \Longrightarrow\ \eqref{eq:gradednorm}
\]
concerns interpolation in a residue field.
In particular
the proof of \eqref{centerinterp} on page~\pageref{centerinterp}
starts with the reproducing family and the rank-two
polynomial calculation.
It requires no prime sum estimate.

For the induction in Section~\ref{split:carry}, at depth $j$
the available data are the interval flags through $j$ and
the ordinary digit vector of the candidate lift.
Use
\eqref{eq:gradeconv} for abstract flags and apply
\eqref{eq:dirweight} only to the single digit remaining in
\eqref{eq:auxcompare}.

For \eqref{eq:cutvariance} the part of
Section~\ref{sec:rescut} needed here ends with the estimate of
the variance in \eqref{eq:meancut}.
For an interval flag $X$ already constructed,
Lemma~\ref{res:abscut} makes $T_c(rX)$ and $cX$ lifts of the
same data for $r\ge c>0$. The isometry of
Section~\ref{sec:reslift} gives their equality. The simultaneous
nesting proved in Section~\ref{split:carry} suffices for
Proposition~\ref{res:sabsExtend}.

Thus \eqref{eq:carry} and \eqref{eq:gradedres} are available
at the next depth before one invokes the norm bound
\eqref{eq:gradednorm} there.

\paragraph{Rational approximations.}
The simultaneous tests on page~\pageref{par:test} give
lower bounds complementary to \eqref{eq:gradednorm}. The
estimate for random nodes in Section~\ref{sec:poly} enters
\eqref{nodeest}. The consecutive operations are
\[
 \eqref{nodeest}\ \Longrightarrow\ \eqref{eq:itercost}
 \ \Longrightarrow\ \eqref{strips}\ \text{with a height bound}
 \ \Longrightarrow\ \eqref{rectsum}\ \text{with the errors of }\eqref{names}.
\]
The same iteration at different parameters is used for
the fourth-power kernel. In either application one first
fixes the auxiliary prime measure, then chooses the nodes
by averaging the error against that measure.

\paragraph{The local estimate used twice.}
The calculation of \eqref{eq:singlelower} on
page~\pageref{eq:singlelower} uses the interpolation and
jet estimates of Sections~\ref{sec:resorder}
and~\ref{split:exchange}.
In particular, the input from the
calculation of \eqref{eq:exinsert} is the estimate for a
single moving pair with the other blocks kept constant.

Its proof for \eqref{eq:planeplus} uses only the fact that
the other blocks are independent of the pair and have zero
invariant projection.
The arrays in \eqref{eq:twostairs}
enter that calculation only as examples.

The same argument
uses the addition estimate in \eqref{eq:linktarget} on the
original boxes with their full periods.
It precedes the
change of origin for the short blocks.
Over $\Q$ take $\pi=p$,
$\mathfrak n=(p)$ and the cap $ny_K$ on the selected
entries.

Then \eqref{eq:twostairs} counts every occupied
digit.
Averaging over copies and then over integer levels
gives \eqref{eq:saveprime} and the subtraction in
\eqref{eq:saveheight}.
Over $M$ keep the minimum in
\eqref{eq:twostairs}.

The same test gives \eqref{twoheight}. In the sum use
\eqref{eq:midaux} and \eqref{eq:firstn}.

\paragraph{Elimination of the heights.}
For \eqref{one}, the terms $Ns_{\nu v'}h_\nu$ in \eqref{outside}
and the upper bounds for $Z_1$ cancel entry by entry at each place.
Equation~\eqref{commonrefund} removes the common factor $N_0$ of
the moduli. For \eqref{finiteB}, \eqref{mass} gives
\[
 \frac{H_{s_i}W_i\log q}{hx}
   =(\log q)\sum_{\nu\in\mathcal L_i} D(f_\nu).
\]
After repetition the leading terms in \eqref{upperH} and
\eqref{lowerH} cancel. The missing mass $S(f)$ in \eqref{complement}
gives the product of integrals up to the error in \eqref{masscomp}.

\paragraph{The two analytic conclusions.}
We use the implications in this order.
\[
 \begin{gathered}
 \eqref{commonrefund}\ \Longrightarrow\ \eqref{cost}\
 \Longrightarrow\ \eqref{one}\ \Longrightarrow\
 \eqref{Z}\ \Longrightarrow\ \eqref{data},\\
 \eqref{rationalbudget},\ \eqref{DF}\ \Longrightarrow\
 \eqref{upperH},\qquad
 \eqref{discrete}\ \Longrightarrow\ \eqref{lowerH},\\
 \eqref{upperH},\ \eqref{addH},\ \eqref{lowerH}\
 \Longrightarrow\ \eqref{finiteB}.
 \end{gathered}
\]
The first line permits Lemma~\ref{weak} in the complementary
intervals of \eqref{discrete}. Lemma~\ref{thinprimes} uses only
the unconditional distribution on a full dyadic interval.
Thus \eqref{one} is independent of Lemma~\ref{weak} and of the
signs of the orders on the critical line.

\medskip
\noindent Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA\par
\noindent\href{mailto:liu2053@purdue.edu}{\texttt{liu2053@purdue.edu}}
\end{document}